\documentclass[10pt,a4paper,reqno]{amsart}

\usepackage[OT1]{fontenc}
\usepackage{amsmath,amssymb,mathrsfs}
\usepackage{tikz-cd,needspace}
\usepackage[margin=27mm,top=26mm,bottom=27mm,headheight=16pt]{geometry}
\usepackage{color}
\usepackage[hyphens]{url}
\definecolor{deepblue}{rgb}{0.086,0.267,0.408}
\usepackage[unicode,hypertexnames=false,colorlinks=true,linkcolor=deepblue,citecolor=deepblue,urlcolor=deepblue]{hyperref}

\let\S\secmark
\hypersetup{pdftitle={Kato's main conjecture I: The residually irreducible case},pdfauthor={Fan Yangyu, Wan Xin}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\newcommand{\proofpart}[2]{\par\medskip\Needspace{6\baselineskip}
  \phantomsection\addcontentsline{toc}{section}{\protect\textbf{#1. #2}}
  \noindent{\color{deepblue}\rule{\linewidth}{.7pt}}\par
  \smallskip\noindent{\small\scshape Proof stage #1}\par
  \smallskip\noindent{\Large\bfseries #2}\par\medskip\noindent}
\title[Kato's main conjecture I]{Kato's main conjecture I: The residually irreducible case}
\author{Fan Yangyu}
\author{Wan Xin}
\date{}
\theoremstyle{plain}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\newtheorem*{mainD}{Theorem D}
\begin{document}
\begin{abstract}
We prove Kato's integral cyclotomic main conjecture for
cuspidal newforms of weight at least two at odd primes
with globally absolutely irreducible residual representation,
on every tame branch and for every local type at $p$.
The unit property of the determinant coordinate is invariant
under residual congruence. In even weight we deduce a
$p$-adic Birch--Swinnerton-Dyer formula up to units
for the minimal interpolation of our earlier paper,
for any Hodge section. The vanishing order is at least the
Bloch--Kato Selmer rank plus the height corank; we compute
the coefficient in degree equal to the rank.
At supercuspidal primes the canonical inertia-polar height
gives equality with Mordell--Weil rank for elliptic curves.
\end{abstract}
\maketitle

\section*{Introduction}\label{intro:problem}

\subsection*{The main conjecture}
The conjecture is an integral statement about a global
cohomology class, independent of any choice of Hodge section.
Let $f$ be a normalized cuspidal newform of weight
$\kappa\ge2$ and level $N$. At an odd prime $p$ let $E$,
$\mathcal O$, $\mathbf k$ denote the coefficient field, its integers
and residue field. Write $\epsilon=\omega\Psi$ for the
arithmetic cyclotomic character, decomposed into Teichm\"uller
and principal parts. Put $\Gamma=1+p\mathbf Z_p$ and
$\Lambda=\mathcal O[[\Gamma]]$.
Put $\gamma=1+p$, $X=[\gamma]-1$, and $Q(\Lambda)=\operatorname{Frac}\Lambda$. Write
$V_{f,\mathrm{ar}}=V_1(f)^\vee\simeq V_1(f^*)(\kappa-1)$.
For a stable lattice $T_{f,\mathrm{ar}}\subset V_{f,\mathrm{ar}}$
and $b\in\mathbf Z/(p-1)\mathbf Z$, set
$T=T_{f,\mathrm{ar}}\omega^{-b}$ and
\[
 C_b=C(T)=R\Gamma\bigl(G_{\mathbf Q,S},
  T\otimes_{\mathcal O}\Lambda(\Psi^{-1})\bigr).
\]
Here $S$ contains $p,\infty$, the primes dividing $N$ and all
ramified primes. The action on the variable is $g\mapsto[\Psi(g)]^{-1}$.
Use Kato's class $z_{S,b}$ with primitive input in $T^-$ at
arithmetic index $j=1$, of sign $(-1)^{\kappa+b}$ before
transport. The Euler multiplier at a finite $q\in S\setminus\{p\}$
is
\[
 P_{f,q}\bigl(q^{-1}\omega(q)^{-b}[\Psi(\operatorname{Fr}_q)]^{-1}\bigr),
 \qquad P_{f,q}(Z)=\det(1-Z\operatorname{Fr}_{q,\rm geom}
                                      \mid V_1(f)^{I_q}).
\]
In the argument of $\Psi$, $\operatorname{Fr}_q$ is arithmetic
Frobenius. These conventions are common to both papers; the
arbitrary-index convention is in \S\ref{sec:kato}.

Choose a basis
of $\det^{-1}_\Lambda C_b$. When the generic cohomology is
concentrated in degree one of rank one, let $w_T$ denote its
image under the determinant identification. Thus
\[
\begin{tikzcd}[column sep=large]
 \det^{-1}_\Lambda C_b \arrow[r] \arrow[d] &
 (\det^{-1}_\Lambda C_b)\otimes Q(\Lambda)
      \arrow[d,"\sim"]\\
 Q(\Lambda)w_T \arrow[r,equal] &
 H^1(C_b)\otimes Q(\Lambda).
\end{tikzcd}
\]
Here the first vertical map is the generic determinant map
with its image viewed in the line $Q(\Lambda)w_T$.
In a two-term model $w_T$ is the signed maximal-minor vector.
Writing $z_{S,b}=U_{f,b}w_T$, Kato's conjecture
\cite[Conjecture~12.10]{Ka} asks that $U_{f,b}$ be a unit,
including at the prime above $p$.

\subsection*{Main results}\label{intro:results}
\begin{mainA}\label{th:mainA}
Suppose that $\bar\rho_{f,\mathrm{ar}}$ is absolutely irreducible as a
representation of $G_{\mathbf Q}$. For every $b$ as above,
\[
 z_{S,b}=U_{f,b}w_T,\qquad U_{f,b}\in\Lambda^\times .
\]
In particular $z_{S,b}\in H^1(C_b)$ and
\[
 \operatorname{char}_{\Lambda}\bigl(H^1(C_b)/\Lambda z_{S,b}\bigr)
       =\operatorname{char}_{\Lambda} H^2(C_b).
\]
This includes the \emph{supercuspidal} case, principal series
and twists of Steinberg at $p$. There is no restriction on CM,
analytic rank or the residual representation at $p$.
\end{mainA}

The companion paper \cite{FWII} treats globally reducible residual semisimplifications at odd supercuspidal primes. Its proof is not used here.

For the comparison let $U(f,j,b)$ denote the coordinate for
$T_{f,\mathrm{ar}}(1-j)\omega^{-b}$, with the Betti input
transported as in \S\ref{sec:sstatement}. Take a common
coefficient ring and common support.
\begin{mainB}\label{th:mainB}
Let $f_1,f_2$ be normalized cuspidal newforms of weights at least
two. Suppose that for integers $j_i$ and tame branches $b_i$ the
two representations
\[
  \bar\rho_{f_i,\mathrm{ar}}(1-j_i)\bar\omega^{-b_i}
\]
are isomorphic and absolutely irreducible over $G_{\mathbf Q}$.
Both $U_i=U(f_i,j_i,b_i)$ belong to $\Lambda$, and
$(\bar U_1)=(\bar U_2)$ in $\mathbf k[[\Gamma]]$.
In particular $U_1$ is a unit if and only if $U_2$ is a unit.
\end{mainB}
This is Corollary~\ref{cor:threeall}. The formulation in ideals
allows independent choices of determinant bases.

\subsection*{The \texorpdfstring{$p$}{p}-adic Birch--Swinnerton-Dyer formula}
For $\kappa=2c$ put $a=c-1$. In the BSD calculation use the coordinate
$X=[\gamma]-1$ with $\gamma=\exp(p)$, a change of generator of $\Gamma$. On the component of $x^a$ the specialization
at $\theta$ sends $X$ to $\gamma^{-a}\theta(\gamma)-1$.
The minimal interpolation $L^{\min}_{p,\mathfrak s}$ of
\cite[Theorem~2.1]{FWI} is characterized by its $p$-depleted
critical values, growth, central Taylor data from $z_p$
and a Fourier condition. The section $\mathfrak s$ of the
Hodge quotient is arbitrary. Write $L_p^{\min}$ when we
take the canonical inertia-polar section
\cite[Theorem~1.1(a)]{Height} at a supercuspidal prime.
The depletion determines the local Euler factor; at primes
admitting refinements this need not be the classical
refined function. For elliptic curves use
\cite[\S3.1]{FWI}.

The regulator $R_{\mathfrak s,\log}$ is the determinant
of the corresponding height for $\log\chi_{\rm cyc}$ on integral
bases, with empty determinant one. Let $\rho$ be the corank of
the pairing over the coefficient field. Write $(b)$ for the
principal fractional ideal generated by $b$, allowing $(0)$.

\begin{mainC}[Elliptic curves]\label{th:mainC}
Let $E/\mathbf Q$ be an elliptic curve with $E[p]$ absolutely
irreducible over $G_{\mathbf Q}$. Use $V=V_pE$, a N\'eron
differential and the period of a primitive real cycle.
Put $r=\operatorname{rank} E(\mathbf Q)$ and take the height
on $E(\mathbf Q)$ modulo torsion. Then
\begin{align*}
 \operatorname{ord}_{s=1}L^{\min}_{p,\mathfrak s}(E,s)&\ge r+\rho,\\
 \big([(s-1)^r]L^{\min}_{p,\mathfrak s}(E,s)\big)
 &=\left(P_{E,p}(p^{-1})\,R_{\mathfrak s,\log}
   \frac{\#\mathrm{Sha}(E/\mathbf Q)[p^\infty]\prod_{q<\infty}c_q}
        {(\#E(\mathbf Q)_{\rm tors})^2}\right).
\end{align*}
Here $P_{E,p}(p^{-1})=L_p^{\rm loc}(E,1)^{-1}$ and $c_q$ is
the Tamagawa number. At a supercuspidal prime, with the polar
section, $P_{E,p}=1$, $\rho=0$ and
$\operatorname{ord}_{s=1}L_p^{\min}(E,s)=r$.
\end{mainC}

\begin{mainD}[Modular forms of even weight]\label{th:mainD}
Let $f$ satisfy Theorem A with $\kappa=2c\ge2$ and arbitrary
nebentype. For coefficient field $E$ with integers $\mathcal O$ put
\[
 T=T_{f,\mathrm{ar}}(1-c),\quad V=T[1/p],\quad
 T^\dagger=\operatorname{Hom}_{\mathcal O}(T,\mathcal O(1)),\quad
 M=H^1_f(\mathbf Q,T),\quad M^\dagger=H^1_f(\mathbf Q,T^\dagger).
\]
The Bloch--Kato groups $M,M^\dagger$ have the same rank $r$.
Take the height on $M^\dagger\times M$. The discrete Selmer group
of $T^\dagger\otimes_{\mathcal O}(E/\mathcal O)$ modulo its
maximal divisible subgroup is finite. Denote it by
$\mathcal X^\dagger$. For the period in \cite[(2.5)]{FWI} and
the local ideals in \eqref{eq:hw-tam},
\begin{align*}
 \operatorname{ord}_{s=c}L^{\min}_{p,\mathfrak s}(f,s)&\ge r+\rho,\\
 \big([(s-c)^r]L^{\min}_{p,\mathfrak s}(f,s)\big)
 &=\big((c-1)!\,R_{\mathfrak s,\log}\big)
       \operatorname{Fitt}_{\mathcal O}(\mathcal X^\dagger)
       \mathfrak c_{p,\alpha}\prod_{q\ne p}\mathfrak c_q .
\end{align*}
The product runs over finite primes. In particular $r=0$ if and
only if $L(f,c)\ne0$.
\end{mainD}

The coefficient is the $r$th derivative divided by $r!$.
The order is $r$ exactly when the height is perfect,
in which case the correction length $h$ of
\cite[(2.12)]{FWI} is $r$. The leading-coefficient
calculation holds for any section; the polar section
supplies perfectness in supercuspidal weight two by
\cite[Theorem~1.1(b)]{Height}. For higher even weight no
comparison with algebraic cycles is needed.

\subsection*{Relation to earlier work}
We start from Kato's rank, nonvanishing and Euler system
results \cite[Theorems~12.4--12.5]{Ka} and the zeta
morphism \cite[Appendix~A]{Na}. Kato's integral assertion has an extra image hypothesis.
Fouquet--Wan \cite[Theorems~1.7--1.8]{FoW} already prove the
cyclotomic and family main conjectures for arbitrary local
types at $p$ in their setting: trivial nebentype, the
exclusion of a residual pair $\bar\chi\oplus\bar\epsilon\bar\chi$
at $p$, and the specified ramified extension at a prime
$\ell\Vert N$. Thus supercuspidality itself is not the
new range here; the assertion concerns the removal of those
residual and tame restrictions. Compare
\cite[Theorem~1.6]{Fo} for a minimal deformation problem
and \cite[Theorem~2.1]{KLP} for fixed small weight, prime-to-$p$
level, large image and vanishing $\mu$. Our integral global
determinant comparison is distinct from Zhou's local
comparison over a field \cite[Theorem~0.1]{Zhou}.
We use the geometry and unfolding of \cite{CLW22},
not a signed main conjecture.

\subsection*{Proof strategy}\label{intro:argument}
The integral cofactor comparison (Theorem~\ref{th:orders})
gives the nonscalar transfer in \S\ref{sec:hecke} and the scalar
transfer (Theorem~\ref{th:strans}), hence Theorem B.
For Theorem A, choose the comparison form and nearby weights
(Theorem~\ref{th:fichoice}, Proposition~\ref{prop:ftcoleman}).
The analytic bounds (Theorems~\ref{th:fqd}--\ref{th:fqleading})
and the integral boundary bound (Theorems~\ref{th:facolumn},
\ref{th:spglobal}, \ref{th:sptate}) have a common period normalization.
Compare them in \eqref{eq:threesqueeze} at fixed character depth
and increasing weight; apply Theorem B to transfer the resulting
unit assertion (\S\ref{sec:spfinish}).
Theorem A at the central twist and the local row of \cite{FWI}
give the height determinant and Theorem D
(\S\ref{sec:hw-descent}), which specializes to Theorem C
(\S\ref{sec:curve}).

\subsection*{Conventions}\label{intro:guide}
We use arithmetic Frobenius, geometric reciprocity for Hecke
characters and $v(p)=1$. In the CM calculations $K$ is the
quadratic field; $Q(R)$ denotes the fraction field of a domain $R$.

\medskip
\tableofcontents

\proofpart{I}{Determinants over finite orders}
Theorem~\ref{th:orders} divides a cochain column by signed minors over a finite order. Section~\ref{sec:hecke} applies this to the nonscalar local case.

\section{Cofactor divisibility from auxiliary lifts}\label{sec:algebra}

For a matrix $B$ of size $d$ by $d+1$, write $w(B)$ for the
column with $i$th entry $(-1)^{i-1}$ times the minor omitting
column $i$. Thus $Bw(B)=0$ and $w(B)=(1)$ for $d=0$.
The following argument works with a singular coefficient ring.

\begin{theorem}\label{th:lift}
Let $(S,\mathfrak m,k)$ be a commutative Noetherian local ring
of residue characteristic $p>0$. Fix
$A\in\operatorname{Mat}_{d,d+1}(\mathfrak m)$ and $x\in S^{d+1}$.
For a positive integer $n$ let
\[
 S_n=S[t_1,\ldots,t_r]/\big((1+t_i)^{p^n}-1:1\le i\le r\big).
\]
Suppose $B,y$ over $S_n$ lift $A,x$ at $\mathbf t=0$, with $By=0$.
Write $L(\mathbf t)$ for the linear part of $B\bmod\mathfrak m$.
Suppose the entries of $w(L)$ generate a nonzero ideal with
no common nonconstant factor in $k[\mathbf t]$. Then
\[
 x\in S w(A)+\mathfrak m^{\,n} S^{d+1}.
\]
If such lifts exist for unbounded $n$, then $x\in S w(A)$.
The number of variables, the linear parts and the lifts may
all depend on $n$.
\end{theorem}

\begin{proof}
Write $P=S[\mathbf t]$, $\mathfrak a=(\mathfrak m,\mathbf t)$.
Every defining relation belongs to $\mathfrak a^{n+1}$.
Indeed $(1+z)^p-1\in\mathfrak a^{j+1}$ for $z\in\mathfrak a^j$,
$j\ge1$, since $p\in\mathfrak m$. Lift $B,y$ to polynomials,
using the same letters. We have $By\in\mathfrak a^{n+1}$.
In the graded ring
$\operatorname{gr}_{\mathfrak a}P=G[\mathbf t]$ with
$G=\operatorname{gr}_{\mathfrak m}S$, the degree-one matrix of
$B$ is $D=A_1+L$, where $A_1$ has entries in $G_1$.

We claim that every homogeneous column $v$ of total degree $j$
killed by $D$ is a multiple of $w(D)$ by a homogeneous scalar
of degree $j-d$, taken as zero in negative degrees.
First, over $k[\mathbf t]$, $\ker L=k[\mathbf t]w(L)$.
Over its fraction field this follows from the nonzero maximal
minor. A denominator in lowest terms would divide every entry
of $w(L)$, so is a unit. For general $v\ne0$, take its part
$v_a$ of highest degree $a$ in $\mathbf t$. Then $Lv_a=0$.
Expanding in a $k$-basis of $G_{j-a}$ gives
$v_a=b\,w(L)$ with $b$ of $\mathbf t$-degree $a-d$ and
coefficients in $G_{j-a}$. In particular $a\ge d$.
The top $\mathbf t$-part of $w(D)$ is $w(L)$.
Subtracting $b\,w(D)$ lowers $a$ and preserves the equation.
This proves the claim by descent without dividing in $G$.

Start with $j=0$. If a residual column $y'$ lies in
$\mathfrak a^j P^{d+1}$ and $By'\in\mathfrak a^{n+1}$,
then for $0\le j<n$ its degree-$j$ class is killed by $D$.
Lift the scalar in the claim to $\mathfrak a^{j-d}$ when
$j\ge d$, taking zero otherwise. Subtract that scalar times
$w(B)$ from $y'$. The new column lies in $\mathfrak a^{j+1}$
and its product by $B$ has not changed. Repeating through $n-1$
and setting $\mathbf t=0$ proves the estimate.
Krull intersection in the finite module $S^{d+1}/S w(A)$
proves the last assertion.
\end{proof}

\begin{lemma}\label{lem:pencil}
Over a field $k$, let $\mathscr B$ be a set of $d$ by $d+1$
matrices. Suppose its linear span contains a pair $B_1,B_2$
such that $s B_1+t B_2$ has maximal minors forming a basis of
$k[s,t]_d$, the forms of degree $d$. Then a finite list from
$\mathscr B$ has a linear combination with independent variables
satisfying the hypothesis on $L$ in Theorem~\ref{th:lift}.
For $d\ge1$ one can take at most $d(d+1)$ members.
The condition on the pair is nonempty and Zariski open in
the space of all pairs. It is unchanged by independently
rescaling the two matrices by nonzero constants.
\end{lemma}

\begin{proof}
Take a basis of the span from $\mathscr B$ and specialize its
variables linearly to $s,t$ to recover the indicated pencil.
A nonconstant common factor of the homogeneous minors can be
taken homogeneous of positive degree. Its specialized image
would be zero or would still have positive degree. Neither
is compatible with obtaining a basis, since $s^d,t^d$ have
no nonconstant common divisor. The coefficient determinant
of the minors gives the open condition, which holds for
$[s I_d\mid 0]+[0\mid t I_d]$ by direct expansion. Rescaling
is a change of variables. For $d=0$ the only minor is $1$,
and an empty list suffices.
\end{proof}

\section{Two auxiliary pairings}\label{sec:pairing}

Let $p$ be odd, $\mathcal O$ the integers of a finite extension $E$
of $\mathbf Q_p$, $\varpi$ a uniformizer and $\mathbf k$ the residue field.
Write $\Gamma=1+p\mathbf Z_p$, $\Delta=\mu_{p-1}$ and
$\chi_{\rm cyc}=\omega\Psi$ for the cyclotomic character decomposed
into these two factors. Choose a topological generator $\gamma$ of
$\Gamma$ and set
\[
 X=[\gamma]-1,\quad \Lambda=\mathcal O[[X]],\quad
 D=\Lambda_{(\varpi)},\quad R={\mathbf k}[[X]],\quad Q(R)={\mathbf k}((X)).
\]
We use arithmetic Frobenius for Galois actions. Let $S$ be a finite set
of places of $\mathbf Q$ containing $p$ and $\infty$, and
$G_S=G_{\mathbf Q,S}$. Take an odd absolutely irreducible representation
$W$ of $G_S$ of dimension two over $\mathbf k$. A fixed finite branch is
already included in $W$. We allow either of the two pairs
\[
 (F,M)=({Q(R)},W\otimes_{\mathbf k} {Q(R)}(\bar\Psi^{-1}))
       \quad\hbox{or}\quad ({\mathbf k},W).
\]
Here $\bar\Psi$ denotes the group-ring character with
$\gamma$ represented by $1+X$. Write $M'=M^\vee(1)$ over $F$.
In the case $F={\mathbf k}$ assume
\begin{equation}\label{eq:old}
             H^0(\mathbf Q_v,M')=0\qquad(v\in S,\ v<\infty).
\end{equation}
For $F={Q(R)}$ this is automatic, for $M'$ and also for $M$.
Away from $p$ take a positive power of a Frobenius lift killing the
finite action. At $p$ take an inertia element killing that action with
nontrivial projection to $\Gamma$. The remaining scalar $(1+X)^c$,
$0\ne c\in\mathbf Z_p$, is nonconstant, as its first nonconstant
term has degree $p^{v_p(c)}$. The same argument also shows that
the local complexes away from $p,\infty$ are acyclic over $Q(R)$,
using local duality and the Euler formula.

We use continuous cochains, finite local and global duality, the
global Euler formula, and the perfect-complex formalism with derived
base change for compact free coefficients as in \cite[\S3]{FW}.
At infinity take the acyclic Tate complex. Over $Q(R)$ one first works
over $R$ and then inverts $X$. Each continuous cochain with values
in $M$ is bounded in the $X$-adic topology by compactness, so this
gives the same complexes as continuous $Q(R)$-valued cochains.
The perfect cup pairings over $R$ follow from their reductions
by derived Nakayama, with the invariant trace extended coefficientwise.
Use the same argument for the Euler formula by taking alternating
ranks of finite free models. These inputs apply since $p>2$, the
groups have finite $p$-cohomological dimension and finite cohomology
on finite $p$-primary modules, and the compact modules before
localization are free over complete Noetherian local rings with
finite residue field. In particular
$H^2(\mathbf Q_v,M)=0$ at all old finite places.

\subsection{The rectangular and the square complex}

Either take no local row ($e=0$), or take a nonzero linear form
$L:H^1(\mathbf Q_p,M)\to F$ ($e=1$). Put
\[
 C^e=\operatorname{Cone}\big(R\Gamma(G_S,M)\longrightarrow
                           F^e[-1]\big)[-1],
 \qquad a\longmapsto L(a_p)\quad (e=1).
\]
In this section $L$ may be extended from local degree-one cycles to
degree-one cochains by any linear extension killing boundaries.
All other degrees of the arrow are zero. Over a field this represents
the derived map uniquely up to homotopy. Use the convention that
a degree-one boundary in the target degree two of the cone is
$(da,L(a_p))$, omitting the second component if $e=0$.

Let $U=H^1(C^e)$, regarded as the global classes satisfying the row
condition. For $e=1$ let $V$ be the space of global classes in
$H^1(G_S,M')$ zero at the old finite places other than $p$, with
\[
 \operatorname{inv}_p(t\cup y_p)=c_y L(t)
           \qquad(t\in H^1(\mathbf Q_p,M))
\]
for some $c_y\in F$. For $e=0$ take $V$ to consist of the everywhere
locally trivial classes and put $c_y=0$. We have
\begin{equation}\label{eq:dim}
 H^2(C^e)=V^\vee,\qquad \dim_F V=h,\qquad \dim_F U=h+1-e
\end{equation}
where $h$ depends on the choice of the fibre and the row.
Here is a cochain description. For a degree-two cycle $(a,t)$,
choose local one-cochains $s_v$ with $ds_v=a_v$. Pair it with
$y$ by
\begin{equation}\label{eq:pair}
 \operatorname{tr}_c\big((a,(s_v)_v)\cup y\big)
           +c_y\big(t-L(s_p)\big).
\end{equation}
Omit the second term when $e=0$. We take
$d(a,s)=(da,a_v-ds_v)$ on the compact cone, with the trace on
a purely local representative the sum of invariants.
Changing the $s_v$ adds cancelling terms by the definition of $c_y$.
Adding a cone boundary changes $s_v$ by the corresponding restricted
cochain, leaving the expression unchanged. The compact cup product
with a global class here is $(a\cup y,s_v\cup y_v)$.
For $e=0$ the description is Poitou--Tate since \eqref{eq:old}
identifies compact degree one of the dual with strict classes.
For $e=1$ the cone exact sequence adds the cokernel of the global
row in degree two. By Poitou--Tate the multiples of $L$ that
annihilate all global restrictions are exactly the multiples
obtained from $V$ via $y\mapsto c_y L$, with kernel the strict
classes. The pairing on the additional terms is $(t,c_y)\mapsto c_y t$.
This proves perfectness in both cases. Degree zero vanishes and
the global Euler characteristic is $-1$, proving \eqref{eq:dim}.

\subsection{Frobenius calculation}

Call a prime $\ell\notin S$ admissible at depth $a\ge1$ if
\begin{equation}\label{eq:admissible}
 \ell\equiv1\pmod{p^a},\quad
 \det(1-W(\mathrm{Fr}_\ell))\ne0,\quad
 q\in(\mathbf F_\ell^\times)^{p^a}\quad(q\in S,\ q<\infty).
\end{equation}
Let $H_\ell$ be the order $p^a$ quotient of
$(\mathbf Z/\ell)^\times$, choose a generator $\delta$, put
$u=\delta-1$ and write $\lambda_\ell$ for the exponent in this
generator modulo $p$. The quotient is trivial on all old local
groups. At $\ell$ both $M,M'$ have zero local cohomology and adding
$\ell$ does not change the old cohomology by inflation. Indeed
Frobenius minus one on the residue term $M(-1)$ is invertible
already on reducing the $R$-lattice modulo $X$, and likewise for
the dual. The same argument applies to the untwisted invariants
at $\ell$.

The deformation by $1-u\lambda_\ell$ over $F[u]/u^2$, with the
row extended constantly at $p$, gives a connecting map
$B^e_\ell:U\to V^\vee$. Its value on $x\in U$ is represented
by $(-\lambda_\ell\cup x,0)$. Indeed the coefficient of $u$ in
the lifted global coboundary at $(g,g')$ is
$-\lambda_\ell(g)g x(g')$. The local deformation at $p$ is
trivial and a constant cochain lift does not change the row.
This description is unchanged by homotopies of the local row.

Choose linear cocycle representatives and bilinearly choose
one-cochains $b=b(x,y)$ on $G_S$ with
\[
                          db=x\cup y .
\]
The product is locally zero in cohomology by the row condition
and the definition of $V$. Localization is injective on
$H^2(G_S,F(1))$. For $\mathbf F_p(1)$ its kernel is dual to
everywhere locally trivial additive characters, which vanish since
$\mathbf Q$ has no nontrivial everywhere unramified cyclic extension.
Extend scalars to $\mathbf k$, and for $Q(R)$ work coefficientwise in $R$
and invert $X$. Fix a vector-space basis of $F(1)$. For $g$ with
$M'(g)-1$ invertible define
\begin{equation}\label{eq:Z}
 D_y=(M'(g)-1)^{-1}y(g),\qquad
 Z_g(x,y)=b(g)+\langle x(g),g D_y\rangle .
\end{equation}

\begin{lemma}\label{lem:Z}
For any choice of Frobenius representative $g$ at an admissible
prime, the matrix $B^e_\ell$ in the indicated pairings equals
$Z_g$ times a common scalar in $\mathbf F_p^\times$, using a basis
of the Tate line defined over $\mathbf F_p$.
Let $J=\ker(W,\chi_{\rm cyc})$ in $G_S$. For $v,w\in J$ one has
\[
 Z_{[v,w]g}-Z_g
   =-\langle x(v),y(w)\rangle+\langle x(w),y(v)\rangle
   =:R(v,w)(x,y),
 \qquad [v,w]=vwv^{-1}w^{-1}.
\]
Differences add for products of commutators.
\end{lemma}

\begin{proof}
In \eqref{eq:pair} we may take $s_v=0$ at all old places,
since $\lambda_\ell$ is zero there as a cochain. Thus the term
involving $c_y$ vanishes even for a non-strict dual class.
At $\ell$ we have $y_\ell=dD_y$ since the cocycle is unramified.
Subtract the compact boundary of $(\lambda_\ell\cup b,0)$ from the
compact product. Since $d(\lambda_\ell\cup b)=-\lambda_\ell\cup x\cup y$,
the global term vanishes and only the local term at $\ell$ remains.
There $s_\ell\cup dD_y$ is cohomologous to $ds_\ell\cup D_y$, so
the result is the negative invariant of
$\lambda_\ell\cup (b+x\cup D_y)$. The second factor is an
unramified cocycle since $d(x\cup D_y)=-x\cup y$ locally.
Its Frobenius value is \eqref{eq:Z}. The unramified lines for
$\mathbf F_p$ and $\mathbf F_p(1)$ annihilate one another by
residue field cohomological dimension one, and are exact annihilators
by local duality. Since $\lambda_\ell$ is nonzero on inertia the
resulting scalar is nonzero, and remains the same after extension
of scalars. This proves the formula.

On $J$ both representations and the Tate character are trivial.
The restrictions of $x,y$ are additive. Expanding
$b(vw)=b(v)+b(w)-\langle x(v),y(w)\rangle$ on
$vw=[v,w]wv$ gives the difference formula. The correction term
in \eqref{eq:Z} is unchanged because $x,y$ vanish on commutators
of $J$. Continuity gives the same additive law on the closed
commutator subgroup.
\end{proof}

The admissible set has positive natural density. Indeed choose
$g_0\in\ker\chi_{\rm cyc}$ with $1-W(g_0)$ invertible. Otherwise
the characteristic polynomials on this normal subgroup would be
those of $\mathbf1\oplus\det W$. Its restriction over $\overline{\mathbf k}$
is semisimple because its nonzero socle is globally stable, so
Brauer--Nesbitt would give a nonzero invariant, hence all invariants.
This contradicts absolute irreducibility through an abelian quotient.
Replacing $g_0$ by $g_0^{p^a}$ preserves invertibility and fixes
the $p^a$-th roots of all finite $q\in S$, as the Kummer action
on the cyclotomic kernel is additive. These Kummer extensions are
unramified outside $S$. The conditions \eqref{eq:admissible}
describe a nonempty clopen conjugation-stable subset $\mathcal A_a$
of $G_S$, by requiring trivial action on the corresponding splitting
fields and the displayed residual condition. It is stable by left
multiplication by the closed commutator subgroup of $J$.
Chebotarev proves the density assertion.
\section{The distribution of transverse directions}\label{sec:density}

We use the spaces and pairings of \S\ref{sec:pairing}. Relative
densities are taken among the primes in \eqref{eq:admissible},
at a fixed depth. Matrices below use fixed bases independent of
$\ell$. Write $\operatorname{ord}_X 0=+\infty$.

\begin{theorem}\label{th:density}
Over $F={Q(R)}$ the following hold without any finite-place restriction
on $W$.
\begin{enumerate}
\item For $e=0$ the $Q(R)$-span of the $B^0_\ell$ at each depth is
the entire matrix space, even after discarding finitely many primes.
In particular a list of at most $h(h+1)$ primes suffices for
Lemma~\ref{lem:pencil} if $h>0$.
\item For $e=1$ the square map $B^1_\ell$ is invertible at relative
density one. For $e=0$ the same holds for its restriction to any
one prescribed hyperplane of $U$. Denote the indicated square
matrix by $B_\ell^\square$. If $h>0$, there are integers $C$ and
$s>0$ independent of the depth $a$ such that for every integer
$t\ge1$,
\begin{equation}\label{eq:tail}
 {\rm dens}_{a}
 \{\ell:\operatorname{ord}_X\det B_\ell^\square\ge C+t\}
       \ \le\ h p^{-\lceil t/(hs)\rceil}.
\end{equation}
For $h=0$ the determinant is $1$.
\end{enumerate}
\end{theorem}

\begin{proof}
The joint image of the evaluations on $J$ spans
\[
  \operatorname{Hom}_{Q(R)}(U,M)\oplus\operatorname{Hom}_{Q(R)}(V,M').
\]
Indeed the projection of $\ker W$ to the cyclotomic group is open.
Take an element of $\ker W$ projecting to $\gamma^{p^j}$ for some
$j\ge0$ and use its central image in $G_S/J$. It acts on $M,M'$
by $z^{-1},z$, respectively, with $z=(1+X)^{p^j}$. Both scalars
differ from one and from one another. Restriction of degree-one
classes to $J$ is injective on both sides by inflation-restriction
and the central element identity $(c-1)x(g)=(g-1)x(c)$ on a quotient
where $c$ is central. The modules are absolutely simple and
nonisomorphic. The span is stable under $G_S$ by conjugation. A
proper span would be killed by a nonzero equivariant linear map to
$M$ or $M'$, since the ambient module is semisimple. By Schur's
lemma this contradicts the restriction assertion.

Write $s_0=z+z^{-1}-2$, so $s=\operatorname{ord}_X(s_0)=2p^j$.
The joint additive image is compact and stable under the sum of the
actions of the central element and its inverse. Hence it is stable
under multiplication by $\mathbf F_p[[s_0]]$. In particular it
is Zariski dense, since it contains the grid with entries in this
infinite ring in a $Q(R)$-basis. These arguments use the cyclotomic
variable as in \cite[\S4]{FW}.

Let $\mathcal D$ denote the closed commutator subgroup of $J$.
Lemma~\ref{lem:Z} gives a continuous additive map
$\mathcal D\to\operatorname{Hom}_{Q(R)}(U,V^\vee)$,
$d\mapsto Z_{dg}-Z_g$, independent of $g$. Its compact image
$\mathcal B$ is Zariski dense in the whole matrix space. Indeed
over the full joint evaluation space the two inputs in $R(v,w)$
may be supported on opposite summands and on one coordinate each,
giving every matrix unit times an arbitrary scalar. Sums of
$\dim U\dim V$ such differences suffice. Applying this polynomial
map to the dense product of actual joint images proves density.
Moreover $\mathcal B$ is stable under $\mathbf F_p[[s_0]]$ by
bilinearity in either input to each commutator and compactness.

On $\mathcal A_a$ the function $Z$ is continuous. For all $g$ in
this set a Frobenius representative can be found arbitrarily close
to $g$ by Chebotarev in finite quotients, avoiding any finite set.
By Lemma~\ref{lem:Z} and closedness of linear subspaces, the span
in part (1) contains $Z_g$ for every such $g$, hence also $\mathcal B$.

Restrict matrices to the prescribed hyperplane in the rectangular
case. For $h>0$, choose $B\in\mathcal B$ with $\det B^\square\ne0$
and let $C=\operatorname{ord}_X\det B^\square$. The function
$\operatorname{ord}_X\det Z_g^\square$ on $\mathcal A_a$ has
conjugation-invariant threshold sets. To see this first on
Frobenius representatives, changing the representative changes
the choices of places in the compact pairing, and the intrinsic
connecting map is unchanged. By Lemma~\ref{lem:Z} the possible
common scalar is an $X$-unit. For a fixed threshold the set is
clopen, so the assertion extends by continuity: for any fixed
conjugating element approximate $g$ by those representatives and
conjugate the same sequence. Chebotarev identifies the relative
densities of these sets with normalized Haar measure on
$\mathcal A_a$.

For each $b\in\mathbf F_p[[s_0]]$ the law of $Z_g$ on this Haar
space is invariant under addition of $b B$. This follows by left
translation by any preimage in $\mathcal D$. Average over $b$
with its additive Haar probability. For each fixed $g$ the
polynomial
\[
               \det(Z_g^\square+b B^\square)
\]
has degree $h$ and leading coefficient of order $C$. Write
$\alpha_1,\ldots,\alpha_h$ for its roots with multiplicities.
If its value has order at least $C+t$, factorization gives
$\sum_i\operatorname{ord}_X(b-\alpha_i)\ge t$, with the
valuation extended to the algebraic closure. Thus some summand
is at least $t/h$, even if other summands are negative. The intersection of each such ball with
$\mathbf F_p[[s_0]]$ is empty or a coset of
$s_0^{\lceil t/(hs)\rceil}\mathbf F_p[[s_0]]$. Its probability
is at most $p^{-\lceil t/(hs)\rceil}$. The union bound and Fubini
give \eqref{eq:tail}. The upper relative density of singular
matrices is bounded by all these tails, hence is zero.
\end{proof}

\section{Integral coordinates over a tame group ring}\label{sec:group}

Retain $W,\Lambda,D,{Q(R)}$ of \S\ref{sec:pairing}, with no assumption
\eqref{eq:old} at the finite fibre. Let $T$ be a free
$\mathcal O$-lattice lifting $W$. Fix a finite abelian $p$-group
quotient $H$ of a product of groups $(\mathbf Z/q)^\times$ at
distinct primes outside $S$. Include all these primes in $S_*$.
The cyclotomic projection to $H$ is denoted by $\theta_H$. Put
\[
 A_H=\Lambda[H],\qquad
 C_H=R\Gamma(G_{S_*},T\otimes_{\mathcal O} A_H((\Psi\theta_H)^{-1})).
\]
The action on the second factor is by
$[\Psi(g)]^{-1}[\theta_H(g)]^{-1}$. We allow $H=1$ and an
enlarged support. The original primes defining $H$ need not
satisfy \eqref{eq:admissible}.

The ring $A_H$ is local, finite free over $\Lambda$, because
${\mathbf k}[H]$ has nilpotent augmentation ideal with quotient $\mathbf k$.
By perfection and derived base change as in \S\ref{sec:pairing}
the complex has a finite free model. In a minimal model the
degrees and ranks are read from the derived residual fibre.
Global degree zero there vanishes, and the Euler characteristic
is $-1$. Thus we may write the model as
\[
     A_H^{d+1}\xrightarrow{A} A_H^d \quad\text{in degrees }1,2.
\]
For a coefficient quotient we use its base-changed complex.
When an admissible prime is forgotten, returning to the smaller
support is a quasi-isomorphism. The residue complex is governed by
Frobenius minus one with twist $-1$, invertible on the residual
fibre and hence invertible over the smaller ring.
A derived identification of bounded minimal free models can
be represented by a chain homotopy equivalence. It is termwise
invertible by reduction modulo the maximal ideal and Nakayama.
Thus bases can be fixed first at augmentation and then lifted.

\begin{theorem}\label{th:group}
Let $x_H\in H^1(C_H)$. Suppose that for unbounded depths $n$
and arbitrary finite lists of new primes admissible at depth $n$
relative to $S_*$, this class admits integral lifts to the complexes
for $H$ times the product of the new cyclic quotients, up to an
augmentation multiplier in $A_H^\times$. Then
\begin{equation}\label{eq:vert-group}
                   x_H\in D[H]\,w(A)
\end{equation}
inside the model tensored with $D$. Suppose also that after
scalar extension to split $H$, on each character component $\theta$
the matrix has full generic row rank, and away from $p$
\begin{equation}\label{eq:awayineq}
 \operatorname{length} H^2(C_\theta)
 \ \le\ \operatorname{length}
          (H^1(C_\theta)/\Lambda_\theta x_\theta)
\end{equation}
at every height-one localization of the corresponding scalar
power series ring $\Lambda_\theta$. Here $C_\theta$ and $x_\theta$
are derived specialization and the induced class, and the quotient
is assumed torsion. Then
\begin{equation}\label{eq:fullgroup}
             x_H=U_H w(A),\qquad U_H\in A_H
\end{equation}
with a unique scalar. Specialization of $U_H$ is the determinant
coordinate of $x_\theta$ in the induced bases. In particular the
characteristic ideal equality holds for all characters if it holds
for one of them, including the trivial character.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{th:orders} below with $B=\mathcal O[H]$,
$\mathcal T=T\otimes\mathcal O[H](\theta_H^{-1})$ and support $S_*$.
Its proof does not use this special case. The ring $B$ is reduced
by the characteristic-zero character decomposition, and its residue
field is $\mathbf k$. The hypotheses on its geometric factors are precisely
\eqref{eq:awayineq} and the full-rank and torsion conditions.
\end{proof}

The distinction between \eqref{eq:vert-group} and \eqref{eq:fullgroup}
matters. Separate integral coordinates on the character components
need not interpolate integrally across a finite $p$-group. The
passage through $D[H]$ is what removes this ambiguity.
\subsection{Finite coefficient rings and simultaneous congruences}
\label{sec:orders}

There is a useful extension in which the singularity of the
coefficient ring records congruence information. Let $B$ be a
commutative local finite flat $\mathcal O$-algebra with residue
field $\mathbf k$, and let $\mathcal T$ be a rank-two free $B$-representation
of $G_S$ reducing to $W$. Put
\[
 B_X=B[[X]],\qquad B_D=B\otimes_{\mathcal O}D,\qquad
 C_B=R\Gamma(G_S,\mathcal T\otimes_B B_X(\Psi^{-1})).
\]
The notation for the character on the second factor is the same as
above. In particular $B$ can include the entire tame group ring,
with its inverse tautological action included in $\mathcal T$ and
with its prime divisors in $S$.

\begin{theorem}\label{th:orders}
Suppose $x_B\in H^1(C_B)$ admits integral lifts, up to unit
augmentation multipliers, for unbounded depths and arbitrary lists of
new admissible primes relative to $S$. In a minimal free model with
differential $A_B$, one has $x_B\in B_D w(A_B)$ after localization.
Suppose also that $B$ is reduced and that on each geometric factor of
$B[1/p]$ the differential has full generic row rank, the quotient of
degree one by the specialized class is torsion, and \eqref{eq:awayineq}
holds at height one away from $p$ for the specialized matrix and class.
Then
\begin{equation}\label{eq:orders}
              x_B=U_B w(A_B),\qquad U_B\in B_X
\end{equation}
with a unique scalar. This formula specializes under every quotient
of coefficient rings, even when the specialized scalar is no longer
characterized by that formula. Characteristic ideal equality on one
geometric factor is equivalent to equality on all of them.
\end{theorem}

\begin{proof}
As above, the minimal presentation has ranks $d+1,d$.
The ring $B_D$ is local with residue field $Q(R)$: the fibre
$(B/\varpi B)\otimes_{\mathbf k} {Q(R)}$ is Artinian local with nilpotent
radical and quotient $Q(R)$. Cancel unit pivots of $A_B$ over
$B_D$, leaving a matrix of size $h$ by $h+1$, where
$h=\dim_{Q(R)} H^2(G_S,W\otimes {Q(R)}(\bar\Psi^{-1}))$.
Lift these basis changes and cancel the same pivots on the
enlarged complexes. Cycles have zero coordinates on the
identity block, and the signed-minor vector changes by a
unit and the induced basis change. Divide each lifted cycle
by its augmentation multiplier (lifted constantly).
In the remaining minimal matrix the coefficient of $u_i$
modulo the maximal ideal is the connecting map
$B^0_{\ell_i}$: base change to ${Q(R)}[u_i]/u_i^2$ gives exactly
the deformation in \S\ref{sec:pairing}. By
Theorem~\ref{th:density}(1) and Lemma~\ref{lem:pencil}
one can choose a list whose linear matrix satisfies
Theorem~\ref{th:lift}. Applying it over $B_D$ proves
$x_B\in B_D w(A_B)$, including $h=0$.

If $B$ is reduced then $B[1/p]$ is a finite product of finite
separable extensions of $E$. After a finite splitting extension,
its scalar extension is the product indexed by the geometric factors.
The corresponding product description for $B_X[1/p]$ follows by
tensoring the finite-dimensional algebra with the scalar power series
ring with $p$ inverted. On each factor the coordinate is unique
generically, and is integral away from $p$ by Smith reduction at
the height-one primes and normality. It agrees generically with
the image of the first coordinate. Faithful flatness for the
splitting extension puts the latter in $B_X[1/p]$. For any
$\mathcal O$-basis of $B$ the intersection identity needed now
is just the coordinatewise identity
\[
                        B_X[1/p]\cap B_D=B_X
\]
inside $B\otimes_{\mathcal O}\operatorname{Frac}(\Lambda)$.
This proves existence, and uniqueness follows from generic
uniqueness on the factors and scalar torsion-freeness.
The specialization assertion follows by applying a ring map
$B_X\to B'_X$ to the identity in the free term. Indeed
cofactors are polynomial, and the bases are induced:
\[
\begin{tikzcd}[column sep=large]
 B_X \arrow[r,"1\mapsto w(A_B)"] \arrow[d] &
 B_X^{d+1} \arrow[r,"A_B"] \arrow[d] & B_X^d \arrow[d]\\
 B'_X \arrow[r,"1\mapsto w(A_{B'})"'] &
 (B'_X)^{d+1} \arrow[r,"A_{B'}"'] & (B'_X)^d .
\end{tikzcd}
\]
In particular $x_B=U_Bw(A_B)$ specializes without dividing
by a possibly vanishing cofactor.
All maps to the valuation rings of the factors induce injections
of the residue field $\mathbf k$ into the corresponding residue fields.
Thus the constant term of $U_B$ is a unit if and only if its
image is a unit on any one of them. Smith reduction gives the
claimed equivalence.
\end{proof}

For example, for $n\ge1$ the ring
\[
 B_n=\mathcal O\times_{\mathcal O/\varpi^n}\mathcal O
\]
is free over $\mathcal O$ with basis $(1,1),(0,\varpi^n)$,
and generic algebra $E^2$. An identity \eqref{eq:orders} over
this ring gives
\begin{equation}\label{eq:highcong}
                       U_1\equiv U_2\pmod{\varpi^n\Lambda}
\end{equation}
in bases obtained from the common free model. No cancellation
of a common minor in a ring with zero divisors is involved.
In arbitrary determinant bases the two principal ideals agree
in $\Lambda/\varpi^n$. If $U_i\ne0$, write
$\mu_i=v_{(\varpi)}(U_i)$ and
$\lambda_i=\operatorname{ord}_X\overline{\varpi^{-\mu_i}U_i}$.
Then $\min(n,\mu_i)$ is independent of $i$. If the common value
is $m<n$, both $\lambda_i$ agree and the monic distinguished
polynomials of the two series agree modulo $\varpi^{n-m}$.
Indeed after division by $\varpi^m$ their principal ideals agree
modulo $\varpi^{n-m}$. Their reductions have the same order.
Weierstrass division by the first monic polynomial, reduced
modulo $\varpi^{n-m}$, now shows equality of the two polynomials
of the same degree.

\section{Kato classes, tame twists and change of support}\label{sec:kato}

Let $f$ be a normalized cuspidal newform of weight $\kappa\ge2$,
level $N$. Let $p$ be any odd prime. We use the
cohomological realization $V_1(f)$ of \cite[Appendix A]{Na},
so that
\[
 V_{f,\mathrm{ar}}=V_1(f)^\vee
             \simeq V_1(f^*)(\kappa-1),\qquad
 P_{f,q}(Z)=\det(1-Z\,{\rm Fr}_{q,\rm geom}\mid V_1(f)^{I_q}).
\]
At a good prime arithmetic Frobenius on $V_{f,\mathrm{ar}}$
has polynomial $1-a_q(f)Z+q^{\kappa-1}\varepsilon_f(q)Z^2$
in this convention. Choose a stable lattice $T_{f,\mathrm{ar}}$,
and assume its reduction absolutely irreducible. We may extend
coefficients throughout. Put $S=\{p,\infty\}\cup\{q:q\mid N\}$.
For integers $j,b$ let
\[
 T=T_{f,\mathrm{ar}}(1-j)\omega^{-b},\qquad W=T/\varpi .
\]
The arithmetic index in Theorem A is $j=1$. The finite
branch is evaluation $[\delta]\mapsto\delta^b$ on $\Delta$.
All integral twists of the whole tower are transported with
their inputs. This gives isomorphic Iwasawa problems after the
induced change of variable and branch. Oddness is preserved.

Take $m$ squarefree, prime to $Np$, and let $H$ be any $p$-group
quotient of $(\mathbf Z/m)^\times$. Use the support $S_*$ obtained
by adding the prime divisors of $m$ to $S$. Write $x_H$ for the
following class in $C_H$ of \S\ref{sec:group}. Start with
$\mathbf z_m^{\rm Ka}(f^*)$ of \cite[Theorem A.1]{Na} on a
primitive Betti sign generator in the lattice of $V_1(f^*)$
transported from $T_{f,\mathrm{ar}}$. Use the simultaneous
Tate twist $\kappa-j$ of the output and the corresponding
transport of the input, then the branch $b$, and corestrict
to $H$. Equivalently use Definition A.4 of \cite{Na} and
twist its output by $-j$. The untwisted Kato input has complex
conjugation sign $(-1)^{b+\kappa-j+1}$, by
\cite[Theorem 12.5(1)]{Ka} or \cite[Remark A.6]{Na}.
The Betti maps are extended linearly to the $p$-adic field.
The simultaneous transport can be expressed by the diagram
\[
\begin{tikzcd}[column sep=huge]
 \text{Betti sign line for }f^* \arrow[r,"\mathbf z_m^{\rm Ka}"]
       \arrow[d,"\text{input transport}"'] &
 H^1_{\rm Iw}(f^*) \arrow[d,"\text{twist, branch and corestriction}"]\\
 T^- \arrow[r,"\text{transported zeta map}"'] &
 H^1(C_H)\otimes Q(\Lambda).
\end{tikzcd}
\]
The lower map here is before multiplying by the tame Euler
factors. Multiply by
\begin{equation}\label{eq:euler}
 E_{S,H}=\prod_{q\mid N,\ q\ne p}
      P_{f,q}\big(q^{-j}\omega(q)^{-b}
           [\Psi({\rm Fr}_q)]^{-1}[\theta_H({\rm Fr}_q)]^{-1}\big).
\end{equation}
For $m=1$ this is the class $z_{S,b}$ of the introduction,
with $C(T)=C_b=C_1$ and $z_{S,b}=U_{f,b}w_T$ in generic degree one.
Dependence on $j$ is suppressed. Our assertion $\mathrm{MC}(f,j,b)$ is
\[
 \operatorname{char}_\Lambda(H^1(C_b)/\Lambda z_{S,b})
                  =\operatorname{char}_\Lambda H^2(C_b).
\]

We use Kato's rank and spanning results and, at the auxiliary
points of weight greater than two, his rational inequality
\cite[Theorems 12.4, 12.5(1)--(3), Remark 12.7]{Ka}.
We also use the auxiliary interpolation, integrality and norm relations
\cite[Theorem A.1, Remark A.2, Lemma A.3,
Definition A.4 and Remark A.6]{Na}. In particular the integral
assertion used at auxiliary conductors is precisely Remark A.2.
It requires odd $p$ and absolute residual irreducibility, including
after dualizing and twisting. Simultaneous rescaling of lattice
and input has no effect on the assertion, since the map is linear.
All stable lattices are homothetic here by absolute residual
irreducibility. This is an assertion for one representation at a
time. The comparison of the primitive input under a tame twist
is proved in Lemma~\ref{lem:twist}.

For a new good prime $\ell$ the corestriction multiplier for
these classes is $P_{f,\ell}$ at the argument in
\eqref{eq:euler} with $q=\ell$. Indeed twisting a class by $i$
carries $[\sigma]$ to $\chi_{\rm cyc}(\sigma)^{-i}[\sigma]$,
by tensoring the compatible system with a Tate generator.
Apply this with $i=-j$ to Remark A.6. Corestriction corresponds
under Shapiro to summing over the kernel of the quotient map.
There is no division by the group order. At primes admissible
for $S_*$ this multiplier is a unit in $A_H$, as its residual
value is $\det(1-W({\rm Fr}_\ell))$. The same holds successively
for any list of such primes. Rational norm equalities between
integral classes suffice, because degree one embeds in a free
term over the group algebra.

\subsection{Changing support}\label{sec:commonsupport}

The local computation below is independent of the residual representation;
the global surjectivity argument at the end of this subsection uses absolute residual irreducibility.
We record the comparison of determinant bases when a prime is
removed from the open curve. Work over a scalar ring after
any required coefficient extension. At $q\ne p$ write
$\mathbb T=T\otimes\Lambda(\Psi^{-1})$. The singular local
quotient which compares $j_*$ and the open support is
\[
        R\Gamma(\mathbf F_q,H^1(I_q,\mathbb T))[-1].
\]
Indeed the inertia cohomology in degree zero gives the
unramified extension, and inertia has $p$-cohomological dimension
one. Equivalently this is the localization triangle for the
underived extension $j_*$ and $Rj_*$ at the finite cyclotomic
levels passed to compact inverse limits. The support convention is
that of \cite[\S\S8.2, 12.2]{Ka}. One first works modulo $\varpi^r$,
then passes to compact limits. Exactness for inverse limits of the
finite groups, or compactness at each cyclotomic level, gives the
claimed comparison. In particular the possible discrepancy between
inertia invariants modulo $\varpi^r$ and the reduction of the
invariant lattice is not discarded. The local extensions
away from $p$ in this tower are unramified. The sum over places
with the trace transitions is represented by the inverse group-ring
action of Frobenius as in Shapiro's lemma.

The kernel of the tame pro-$p$ quotient of inertia has
$p$-cohomological dimension zero. Taking its invariants
and computing degree one of the tame $\mathbf Z_p(1)$ by a
generator identifies $H^1(I_q,T)[1/p]$ with
$(T[1/p])_{I_q}(-1)$. Integrally
$H^1(I_q,\mathbb T)$ is $H^1(I_q,T)\otimes\Lambda$ with the
indicated Frobenius twist. On the torsion filtration and on the
free quotient, Frobenius minus one is injective, since on the
residual graded pieces its determinant is a polynomial with
nonzero constant term evaluated at a nonconstant group element.
The torsion part therefore contributes only finite cokernel. Here nonconstant elements of ${\mathbf k}[[X]]$
are transcendental over $\mathbf k$, since a Laurent series algebraic over
a finite field is fixed by a power of Frobenius and must be constant.
The determinant on the rational part is, up to a unit,
\[
        P_{f,q}\big(q^{-j}\omega(q)^{-b}
                          [\Psi({\rm Fr}_q)]^{-1}\big).
\]
This follows by dualizing $V_1(f)^{I_q}$ and applying the
twist $1-j-1=-j$. Use the polynomial for the actual twisted
form if the coefficient representation is changed.

Consequently degree one does not change and the extra degree-two
characteristic factor is exactly the polynomial displayed above.
For surjectivity onto the local degree-two terms in codimension
one, use global duality. Over a height-one DVR the global Tate
dual complex has zero degree zero and free degree one, by the
two-term model and absolute residual irreducibility. Thus compact
degree three is zero by duality with shift $-3$. The local degree
two maps isomorphically to the degree two of the singular quotient
by residue-field cohomological dimension one. This proves the
claimed comparison, including at the vertical prime. In particular
a common deletion of Euler factors has the same effect on a Kato
class and on a determinant generator, up to a unit. Indeed their
respective factors have the indicated valuations at every height-one
prime and $\Lambda$ is normal.

\subsection{Specialization at a tame character}\label{sec:twist}

The following comparison keeps track of the Betti lattice. An
unspecified scalar after inverting $p$ would not suffice for the
integral transfer.

\begin{lemma}\label{lem:twist}
Let $\theta$ be a character of $H$, of primitive conductor $n\mid m$,
and put $g=f\otimes\theta^{-1}$, in newform notation. After extending
coefficients, identify $V_{g,\mathrm{ar}}$ with
$V_{f,\mathrm{ar}}\otimes\theta^{-1}$ and use the transported
lattice. Then the specialization of $x_H$ at $\theta$ is the
common-support Kato class for $g$ at the same $j,b$, up to a
unit for the choice of primitive Betti input.
\end{lemma}

\begin{proof}
First reduce to $m=n$ by corestriction and the norm relation.
For $q\mid m/n$ the factors so introduced are exactly the deleted
good factors of $g$ on $S_*$. At primes of $n$ the twisted local
representation has no inertia invariants. At the old bad primes
the twist is unramified and \eqref{eq:euler} is the required
polynomial for $g$. It remains to compare the primitive classes.
The trivial character case is immediate.

We give the geometric comparison for the cohomological realization
before Tate translation. The character $\theta$ is even, since it
has odd order. The conductor of $g$ is $Nn^2$. Indeed at each
prime of $n$ both unramified Weil dimensions acquire a ramified
character of conductor exponent one. The other exponents are unchanged.
The newform $g^*$ has coefficients $\theta(r)a_r(f^*)$, extended
by zero when $(r,n)>1$, by the primitive twist formula, or by
the good Euler polynomials and the trivial local factors at $n$.

We spell out the isogeny, since using a different rational model
of the level without transforming the input can reverse the character.
Use the marked point $Y_1(L)=Y(1,L)$ and coefficient system
$\operatorname{Sym}^{\kappa-2}R^1\lambda_*$ of
\cite[\S\S2.1, 8.3]{Ka}, where $\lambda$ is the universal elliptic curve.
For $N<4$ work on a full auxiliary level of order at least three
prime to $Nnp$, and take invariants over the coefficient field
as in \cite[\S\S5.4, 8.3]{Ka}. The isogeny below transports
this marking since its degree is prime to the auxiliary level.
It commutes with changes of that marking, so its pullback
descends. No averaging on an integral lattice is involved.
For subsequent use, let $L$ be
divisible by both $Nn$ and $n^2$ (here $L=Nn^2$).
For a marked point $P$ of order $L$ put
$P_2=(L/n^2)P$, $P_1=nP_2$. Fix the Weil pairing
root $\xi=e_n(\tau/n,1/n)$ and choose $Q\in\mathcal E[n]$
with $e_n(Q,P_1)=\xi$. For $a\in(\mathbf Z/n)^\times$
let
\[
 C_a=\langle P_1,Q+aP_2\rangle.
\]
It is independent of $Q$ modulo $\langle P_1\rangle$,
has order $n^2$ and intersects $\langle P\rangle$
in $\langle P_1\rangle$ by independence of $Q,P_1$.
Quotient by $C_a$ and mark the image of $(L/(Nn))P$,
of order $N$. With $P=1/L$ and $Q=\tau/n$ the
isogeny is multiplication by $n$ onto
$\mathcal E_{\tau+a/n}$ with marking $1/N$.
The finite 'etale quotient is algebraic over
$\mathbf Q(\mu_n)$.

Write $t_a^*$ for the resulting cohomological pullback, including
pullback by the isogeny on the coefficient system. For $\sigma$ with
$d=\chi_{\rm cyc}(\sigma)\bmod n$, the conjugate construction uses
$\xi^d$ and so replaces $Q$ by $dQ$ modulo $\langle P_1\rangle$.
Since $\langle P_1,dQ+aP_2\rangle=C_{a d^{-1}}$, this proves
\begin{equation}\label{eq:conjugation}
                  {}^\sigma t_a^*=t_{a d^{-1}}^*.
\end{equation}

Take the operator
\[
                  \Phi=\sum_{a\in(\mathbf Z/n)^\times}\theta^{-1}(a)t_a^*
\]
from the $f^*$ summand to the $g^*$ summand, composing with the
newform projectors. Here and below the coefficient field is fixed
in the geometric conjugation. We use the characteristic-zero
newform realization, where the new eigenspace identifies with the
Hecke quotient by multiplicity one. The projectors are taken for
Hecke operators away from the levels, so act in all realizations
and commute with Galois. On holomorphic differentials with the weight
coefficient system, $t_a^*$ is translation by $a/n$ times
the factor $n^{\kappa-2}$ in the differential trivialization,
since $dz$ pulls back to $n\,dz$ on the fibres and
$d(\tau+a/n)=d\tau$.
Finite Fourier inversion gives a nonzero multiple of
$G(\theta^{-1})g^*$ on $f^*$, where
$G(\theta^{-1})=\sum_a\theta^{-1}(a)\zeta_n^a$.
Thus $\Phi$ is nonzero. By \eqref{eq:conjugation},
$\vphantom{\Phi}^\sigma\Phi=\theta^{-1}(\sigma)\Phi$. In particular
it gives a Galois isomorphism
\[
         V_1(f^*)\otimes\theta^{-1}\ \simeq\ V_1(g^*)
\]
by irreducibility. Its Betti map commutes with complex conjugation.
Its de Rham and Betti maps satisfy
$\operatorname{per}_{g^*}\Phi_{\rm dR}
 =\Phi_{\rm B}\operatorname{per}_{f^*}$ on the Hodge line
after the fixed complex embedding, by functoriality. This uses
the same correspondence in both realizations.

Let $\beta$ be a Betti input defined over a number field.
Write $\Omega_{\beta,m_p}$ for the Hodge-line value at cyclotomic
level $p^{m_p}$ in Theorem A.1 of \cite{Na} for the tame conductor
$n$ and the form $f^*$. Apply the Tate twist by one as in that
theorem. Under specialization and $\Phi$, the corresponding
Hodge-line value for the resulting class is
\begin{equation}\label{eq:trace}
     \Phi_{\rm dR}
        \left(\sum_{\sigma\in {\rm Gal}(\mathbf Q(\mu_n)/\mathbf Q)}
                    \theta^{-1}(\sigma)\sigma\Omega_{\beta,m_p}\right).
\end{equation}
Indeed restriction of a Shapiro class to the tame field has
coefficient at $[h]$ equal to $h^{-1}$ applied to its coefficient
at $[1]$ for inverse tautological action. Evaluation at $\theta$
therefore gives the displayed sum. The same formula for a quotient
follows by summing over its kernel first. Restriction and the
dual exponential commute, including on the product of completions
above $p$. Over the tame field $\Phi$ is a geometric map, and
the expression descends because the sum transforms by $\theta$
while $\Phi_{\rm dR}$ transforms by $\theta^{-1}$.
Thus the formula does not require $p$ to split in the tame field.

Apply the $\eta$-weighted sum of cyclotomic conjugates of
Theorem A.1 to \eqref{eq:trace} and then the signed period map,
for any character $\eta$ of $(\mathbf Z/p^{m_p})^\times$.
The operator $\Phi$ is defined over the tame field. By the
period identity the result is
\[
 L_{\{p\},n}(f,\theta^{-1}\eta,\kappa-1)
              (\Phi_{\rm B}\beta)^{\eta(-1)}
  =L_{\{p\},1}(g,\eta,\kappa-1)
              (\Phi_{\rm B}\beta)^{\eta(-1)} .
\]
The superscript is the sign projection. By uniqueness in that
theorem at tame level one, the projected class is the Kato
class of $g^*$ with input $\Phi_{\rm B}\beta$. For this use of
uniqueness the support includes all primes of $n$, since they
divide the level of $g$. Extend the identity linearly in $\beta$.
Betti--\'etale comparison carries the Betti map to the same
$\Phi$. Write $T_f^*$ for the chosen lattice of $V_1(f^*)$ and
put $T_g^*=\Phi(T_f^*\otimes\mathcal O(\theta^{-1}))$. This is a
stable lattice by \eqref{eq:conjugation}. As $2$ is a unit and
$\theta(-1)=1$, the projectors $(1\pm c)/2$ for complex conjugation
$c$ identify the two sign lattices under this very map. Thus the
image of a primitive sign vector generates the corresponding sign
lattice in $T_g^*$. By \cite[Remark~A.2]{Na}, any other stable
lattice is $aT_g^*$ and the zeta morphism preserves that lattice.
Transport by $a$ multiplies both the input and the output by $a$.
Only a unit remains from the choice of generator. This argument uses
no integrality of the newform projectors on the full cohomology.
Tate translation and branch projection give the assertion.
\end{proof}

\section{An integral determinant over the fixed tame level Hecke algebra}
\label{sec:hecke}

We now allow all local types at $p$. In this section assume
\begin{equation}\label{eq:genericCW}
 W\ \text{absolutely irreducible over }G_{\mathbf Q},\qquad
 W|_{G_{\mathbf Q_p}}\ \text{not a scalar representation}.
\end{equation}
In particular a nonsplit local self-extension is allowed.
Take full tame level $N_0$ prime to $p$ and
$S=\{p,\infty\}\cup\{q:q\mid N_0\}$. Work with a single local
factor $\mathbb T$ of the completed Hecke algebra $T(N_0p^\infty)$
in \cite[\S15]{CW}, with residual representation $W$ and rank-two
free representation $\mathbb V$. Enlarge the coefficient ring
$\mathcal O$ so that the residue field is $\mathbf k$. If the product
indexed by Teichm\"uller characters in loc.\ cit.\ is used, take
the projection onto the original factor, including in the presence
of a self-twist. Here an integral point means a continuous local
homomorphism $x:\mathbb T\to\mathcal O_x$ into the ring of integers
of a finite extension.

The global input from the $p$-adic Langlands correspondence is the
integral system of \cite[Theorems~15.31 and~17.10]{CW}.
Indeed \eqref{eq:genericCW} is the generic case of
\cite[Remark~0.3(i)]{CW}. Write the system as
\begin{equation}\label{eq:cwsystem}
 \mathbf Z_M:\mathbb V\longrightarrow
 H^1(G_{\mathbf Q(\mu_M),S_M},\mathbb V),\qquad (M,N_0p)=1,
\end{equation}
where $S_M$ adds the primes dividing $M$. We use the classes
before adjoining an external cyclotomic variable. In particular
the norm relations are supplied by Theorem 15.31(ii), referring
to the relations of Theorem 15.25(iii). No $\mu$-hypothesis of
Theorem 15.25(i) or (ii) is imposed. Choose a basis $v^-$ of
the minus summand for complex conjugation, free of rank one since
$p$ is odd and $W$ is odd. Put $z_{\mathbb T}=\mathbf Z_1(v^-)$.

By the fixed-level description in \cite{CW}, $\mathbb T$ is
profinite and topologically generated over $\mathcal O$ by
traces of arithmetic Frobenius outside $S$, even on omitting any
further finite set. Indeed one takes the closed Hecke image on
the tower, with the finite-level actions modulo powers of $\varpi$.
The arithmetic trace identity follows from Eichler--Shimura,
and the determinant is recovered from traces since $2$ is a unit.
The ring is Noetherian. To see this, let $J=\ker W$ in $G_S$.
Its maximal pro-$p$ quotient is topologically finitely generated,
by finiteness of $H^1(J,\mathbf F_p)$ for the finite extension
with the induced finite support and the pro-$p$ basis theorem.
The image of $J$ on $\mathbb V$ is pro-$p$ by the congruence
filtration on finite local quotients. Take the matrices of finitely
many lifts of generators and of coset representatives. Their entries,
after subtracting lifts of their residues, are topologically
nilpotent. The continuous map from a power series ring over
$\mathcal O$ in these finitely many entries has compact, hence closed,
image. It contains the entries of the inverse matrices too, by
inverting unit determinants by a geometric series. It therefore
contains all the traces, proving surjectivity. In particular the
topology is the complete local topology. This argument concerns
one fixed tame level throughout.

By perfection and base change as in \S\ref{sec:pairing}, take a
minimal free model for $R\Gamma(G_S,\mathbb V)$ with differential
$A_{\mathbb T}$ in degrees $1,2$ of ranks $d+1,d$. We use the
same notation for a class and its cycle in degree one. Recall from
\cite[\S15.1, descent to $T_0$]{CW} the decomposition
$\mathbb T=\mathbb T_0[[\Gamma]]$ with $\mathbb V$ the twist
of the representation over $\mathbb T_0$ by the \emph{direct}
tautological character. Denote its group elements by $[a]_0$.
Define the continuous homomorphism
\begin{equation}\label{eq:heckediag}
 d_X:\mathbb T\longrightarrow\mathbb T[[X]],\qquad
 [a]_0\longmapsto[a]_0 [a]^{-1},\qquad d_X|_{\mathbb T_0}=\mathrm{id},
\end{equation}
where $[\gamma]=1+X$. Thus pullback amounts to twisting by the
inverse tautological character on $\Gamma$. Write
$A(X)=d_X(A_{\mathbb T})$ and $z(X)=d_X(z_{\mathbb T})$.

\begin{lemma}\label{lem:separate}
Fix any weight $\kappa_*>2$. The classical integral points of
this weight separate elements of $\mathbb T$.
\end{lemma}

\begin{proof}
Pass first to a sufficiently deep principal tame level,
and descend by averaging in characteristic zero.
Use the function model and continuous quotient description
in the proof of Lemma~\ref{lem:sdensity} below (which is
independent of this lemma). Matrix coefficients of the
fixed algebraic type $(\kappa_*,1)$ times locally constant
functions span a dense subspace of the coefficient module:
on a finite clopen cover one of these coefficients is
nonvanishing, and division followed by locally constant
approximation proves density. Their images remain dense
in completed cohomology. By the locally algebraic
decomposition of \cite[(7.5), Proposition~7.6]{CW},
after non-Eisenstein projection these images lie in sums
of classical eigenspaces of weight $\kappa_*$. Their
eigenvalues give integral continuous points by the bounded
Hecke action on the finite-level lattices.

An element vanishing at them kills the rational completed
cohomology. The integral completion is torsion-free:
at finite sufficiently deep levels $H^1$ with constant
coefficients is given by homomorphisms from the fundamental
groups, so a class modulo $\varpi^{n+1}$ killed by
$\varpi$ reduces to zero modulo $\varpi^n$.
The same holds in the direct limit over levels and
hence in the inverse limit over $n$. Faithfulness of
the defining Hecke image proves the claim.
\end{proof}

Say that a point $x$ lies over $(f,j,b)$ if, in characteristic
zero,
\begin{equation}\label{eq:overf}
 \mathbb V_x[1/p]\simeq V_{f,\rm ar}(1-j)\omega^{-b}
                  \simeq V_1(f^*)(\kappa-j)\omega^{-b}
\end{equation}
and $f$ occurs at this full tame level with arbitrary $p$-level.
We always allow scalar extension. By the classical description in
\cite{CW} a form with weight parameter $(\kappa,i+1)$ gives
$m_{\rm et}(\pi)=V_1(f^*)(i)$, for $i\in\mathbf Z$.
In particular the points in Lemma~\ref{lem:separate} have the form
\eqref{eq:overf}. Conversely if the right side of \eqref{eq:overf}
reduces to $W$, such a point exists. In fact choose
$s\equiv-b\bmod p-1$, take the classical point with
$i=\kappa-j+s$ and twist it by $\Psi^{-s}$ using the internal
$\Gamma$ factor. The classical point is in this local factor
since the twist does not affect the reduction. The point $x$
is determined by the traces, so the choice of $s$ is immaterial.

\begin{lemma}\label{lem:cwspec}
At a point over $(f,j,b)$ the cycle $x(z(X))$, with $x$ applied
coefficientwise, is the Kato class of \S\ref{sec:kato} on the
support $S$, up to an integral unit in $\mathcal O_x[[X]]$.
Here the definition of the class uses the same twists and
deletes all finite Euler factors in $S$ away from $p$, with
no condition on the type at $p$.
\end{lemma}

\begin{proof}
Fix \eqref{eq:overf} and take the image lattice. In the
description of $\mathbb V$ by the internal character, its pullback
under $x\circ d_X$ identifies integrally with
$\mathbb V_x\otimes\mathcal O_x[[X]](\Psi^{-1})$.
The image of $v^-$ is a generator of the minus line. Relative
to a fixed integral generator it differs by a power series unit.
Divide the cycle by this unit for the rest of the proof.

For every integer $s\equiv-b\bmod p-1$, set $1+X=\gamma^{-s}$.
Then $\omega^{-b}\Psi^s=\chi_{\rm cyc}^s$, and the resulting point
is the classical point with $i=\kappa-j+s$. By
\cite[Theorem~15.31(iv), note~39, and Theorem~17.10(ii)]{CW} the value of the cycle
is the non-Iwasawa Kato map there, on the indicated generator,
multiplied by
\[
                     \prod_{q\in S\setminus\{p,\infty\}}
                                 P_{f,q}(q^{-j+s}).
\]
Indeed the polynomial of \cite{CW} at $1$ is computed with
geometric Frobenius on the inertia invariants of the Tate dual
of $\mathbb V_x(\Psi^s)$, namely $V_1(f)(j-s)$. These are
exactly the specializations of the factors in \eqref{eq:euler}.
The classical Kato map in \cite[\S14]{CW} is defined for integral
$i$ by the simultaneous Tate transport of the input and output of
\cite[Theorem 12.5(1)]{Ka}, followed by augmentation. No
noncritical interpolation of complex values is required here.
The untwisted input has sign
$(-1)^{\kappa-j+s+1}=(-1)^{\kappa-j+b+1}$, independent of $s$.
The evaluation of the Iwasawa class in our inverse convention
is precisely the same Tate transport and augmentation. In fact
on the full cyclotomic group the evaluation character is
$\omega^b\Psi^{-s}=\chi_{\rm cyc}^{-s}$, so simultaneous
translation by $s$ gives this evaluation by the twisting rule
of \S\ref{sec:kato}. Scalar ambiguity in the chosen Galois
isomorphism cancels because the same map transports the input
and the output, and the zeta morphism is linear.

Consequently the two cycle columns agree after these evaluations
in characteristic zero. Equality of classes gives equality of
columns since the base-changed free complex has no term in
degree zero. Their difference has entries in
$\mathcal O_x[[X]][1/p]$. Each vanishes at infinitely many
distinct points of the open unit disk and so is zero by
Weierstrass preparation. Finally every other stable lattice is
homothetic, by absolute residual irreducibility, and simultaneous
rescaling again has no effect.
\end{proof}

\begin{theorem}\label{th:hecke}
Under \eqref{eq:genericCW} there is a unique
$\mathcal U\in\mathbb T$ for the chosen bases such that
\begin{equation}\label{eq:bigcof}
                    z_{\mathbb T}=\mathcal U w(A_{\mathbb T}).
\end{equation}
The unique solution of $z(X)=U w(A(X))$ over $\mathbb T[[X]]$
is $U=d_X(\mathcal U)$. At every point over $(f,j,b)$ this last
element specializes to the integral determinant coordinate
$U_{f,b}$ up to a unit. In particular
\begin{equation}\label{eq:onecheck}
  \mathrm{MC}(f,j,b)\quad\Longleftrightarrow\quad
     \mathcal U\bmod\mathfrak m_{\mathbb T}\ne0 .
\end{equation}
\end{theorem}

\begin{proof}
For any finite nonempty set $F$ of points of
Lemma~\ref{lem:separate} put
\[
 B_F=\operatorname{im}\Bigl(\mathbb T\longrightarrow
                             \prod_{x\in F}\mathcal O_x\Bigr).
\]
It is local with residue field $\mathbf k$ as a quotient of $\mathbb T$,
and reduced finite flat over $\mathcal O$ as a subalgebra of the
product. The geometric factors of $B_F[1/p]$ come from the
listed points or their coefficient conjugates. Indeed their kernels
intersect in zero, so every field factor is seen by some projection.

Over $B_F[[X]]$ consider the image of $z(X)$ with differential
the image of $A(X)$. To provide the lifts of
Theorem~\ref{th:orders}, apply the same base change to
$\mathbf Z_M(v^-)$ with $M$ the product of any list of admissible
primes. Use corestriction to the desired subextension and Shapiro
with the inverse action on the group ring. This gives integral
cycles. Augmentation is corestriction without averaging. The norm
relations of \eqref{eq:cwsystem} make the augmented cycle equal
to our cycle times a unit. Indeed each Euler multiplier for a
new prime $\ell$ at total augmentation and on the residual fibre
is
\[
       \det(1-W({\rm Fr}_{\ell}))\ne0 .
\]
Here the Euler polynomial uses the Tate dual and geometric
Frobenius, $\ell\equiv1\bmod p$, and all introduced group elements
specialize to $1$. Forgetting these primes at augmentation is the
quasi-isomorphism of \S\ref{sec:group}. No comparison of primitive
periods at $M>1$ is used.

On each geometric factor Lemma~\ref{lem:cwspec} identifies the
class. The full generic rank and spanning assertions follow from
\cite[Theorems 12.4 and 12.5(1)--(2)]{Ka}. By Theorem 12.5(3)
there, the rational inequality holds since $\kappa_*>2$.
The support computation in \S\ref{sec:kato} applies verbatim
because it only concerns primes different from $p$ and the
residual global hypothesis holds. Thus Theorem~\ref{th:orders}
gives a unique integral solution over $B_F[[X]]$.

In the compact space $\mathbb T[[X]]$ the condition on $U$ that
$z(X)=U w(A(X))$ hold after projection to $B_F[[X]]$ is closed.
It is nonempty by coefficientwise lifting. These closed sets have
the finite intersection property, by taking unions of the sets $F$.
An element of their intersection solves the equation since
Lemma~\ref{lem:separate} applies coefficientwise. The same lemma
and uniqueness on every $B_F[[X]]$ prove uniqueness upstairs.

Evaluation at $X=0$ gives \eqref{eq:bigcof}. Conversely applying
$d_X$ to any solution of \eqref{eq:bigcof} gives the unique solution
over $\mathbb T[[X]]$, and $d_X$ has the left inverse $X=0$.
This proves both uniqueness statements. Now specialize to any
point over $(f,j,b)$. Only the generic rank and spanning assertions
are needed for this step, so it includes the weight-two special
type as well. The support comparison and Lemma~\ref{lem:cwspec}
give the asserted identification. The constant term of
$x(d_X(\mathcal U))$ is $x(\mathcal U)$. Its being a unit is
equivalent to $\mathcal U$ being a unit in the local ring.
Smith reduction at height one gives \eqref{eq:onecheck}.
\end{proof}

\begin{corollary}\label{cor:arbitrarycong}
For $i=1,2$ take $f_i,j_i,b_i$ with a common reduction $W$ of
\eqref{eq:overf} satisfying \eqref{eq:genericCW}. Work over a common
coefficient ring. Suppose for almost every prime $q$ that
\[
 a_q(f_1)q^{1-j_1}\omega(q)^{-b_1}\equiv
 a_q(f_2)q^{1-j_2}\omega(q)^{-b_2}\pmod{\varpi^n},\qquad n\ge1 .
\]
Then the integral coordinates in compatible bases agree modulo
$\varpi^n$, and their principal ideals in arbitrary bases agree
modulo $\varpi^n$. The conclusions of \S\ref{sec:orders} for the
truncated $\mu$-invariant, $\lambda$ and the distinguished
polynomial hold. In particular equality in the main conjecture
for either triple implies equality for the other. The reduced
order $\nu_b=\operatorname{ord}_X\bar U_{f,b}$, possibly infinite,
depends only on the isomorphism class of $W$.
\end{corollary}

\begin{proof}
Choose a common sufficiently divisible full tame level.
The two points on the same local factor have congruent values
on the indicated topological generators by the arithmetic
trace formula, hence on all of $\mathbb T$. Apply this to the
coefficients of $d_X(\mathcal U)$. The changes to individual
supports and primitive generators cost only units, which can
be absorbed into the determinant bases. Apply the argument after
\eqref{eq:highcong}. The assertion for the reduced order uses
$n=1$, when the trace hypothesis is automatic.
\end{proof}

The comparison here is for the twisted residual representation.
Changing $b$ for one fixed newform need not preserve it.
Also, separation by classical points does not itself give the
nonvanishing in \eqref{eq:onecheck}.

\proofpart{II}{Comparison in completed cohomology}

\section{The transfer theorem at scalar local reduction}
\label{sec:sstatement}

Use the conventions of \S\ref{sec:kato} for a triple $(f,j,b)$
with $j\in\mathbf Z$ and $b\bmod p-1$. Work over a common finite
extension $E/\mathbf Q_p$ with integers $\mathcal O$, uniformizer
$\varpi$ and residue field $\mathbf k$. Choose the coordinate $[1+p]=1+X$
on $\Lambda$. For the lattice $T$ with absolutely irreducible
reduction $W$ write
\[
 V=T[1/p]=V_1(f^*)(\kappa-j)\omega^{-b},\qquad C(T)=C_b.
\]
On a common support $S$, enlarged as needed in \S\ref{sec:spacket},
write $z^S(T)$ for the class $z_{S,b}$ of \S\ref{sec:kato}
with $m=1$, viewed initially in $H^1(C(T))[1/p]$. Its transported
input generates the minus line $T^-$ for complex conjugation.
At each finite $l\in S$ other than $p$ the multiplier is
\begin{equation}\label{eq:seuler}
 P_{f,l}\bigl(l^{-j}\omega(l)^{-b}[\Psi(\operatorname{Fr}_l)]^{-1}\bigr),
 \quad P_{f,l}(Z)=\det(1-Z\operatorname{Fr}_{l,\mathrm{geom}}
                                   \mid V_1(f)^{I_l}).
\end{equation}
The Frobenius in $\Psi$ is arithmetic. In a minimal model
$\Lambda^{d+1}\xrightarrow{A}\Lambda^d$ in degrees one and two,
write $z^S(T)=Uw(A)$ in generic cohomology. By the rank and
spanning results in \S\ref{sec:kato} and Smith reduction at
height one, the forward divisibility is $U\in\Lambda$ and
\begin{equation}\label{eq:smc}
 \mathrm{MC}(V)=\mathrm{MC}(f,j,b)
        \quad\Longleftrightarrow\quad U\in\Lambda^\times .
\end{equation}
Here the main conjecture includes integrality of the class.
The ideal of $U$ is unchanged by a basis change or enlargement
of $S$.

\begin{theorem}[Transfer at scalar reduction]\label{th:strans}
Let $p$ be odd. Suppose two triples $(f_i,j_i,b_i)$ as
above give a common absolutely irreducible global
residual representation $W$ after coefficient extension
and $W|_{G_{\mathbf Q_p}}$ is scalar. Then
\[
       U_i\in\Lambda,\qquad
       (\bar U_1)=(\bar U_2)\quad\text{in } {\mathbf k}[[X]].
\]
In particular $\mathrm{MC}(V_1)$ is equivalent to
$\mathrm{MC}(V_2)$.
\end{theorem}

We use Theorem~\ref{th:orders} over finite orders.
For the construction of a bounded operator we use
weights at least six and a supercuspidal type at $p$.
We recognize its action on the two prescribed points
by continuity and the classical Rankin identity.
Finally we detect a putative splitting of the lattice
at a single ordinary maximal ideal, where the result
of \cite{CaII} on inertia invariants applies. We
require no integral factorization in the scalar
case from \cite{CW}.

\section{Coordinates on finite sums of classical subspaces}
\label{sec:spacket}

Enlarge $S$ once, if necessary, so that tame levels can
be taken neat. In groups of finite adeles a subscript $S$
only uses the finite places of $S$. Let $G=\mathrm{GL}_2$,
${K_p}=G(\mathbf Z_p)$ and use the adelic group $G(\mathbf Q_S)$.
Write $\mathscr H$ for the completed compact support cohomology
in degree one of the tower at $S$, with its integral lattice.
We use the non-Eisenstein summand for $W^\vee(1)$. More
explicitly one localizes at each fixed tame level for the
system of traces away from $S$, with the indicated Galois
convention, and takes the closure of the union. A level
where the summand is absent contributes zero. Pullbacks
are saturated on this summand. Indeed $H^0_c$ of an open
curve is zero, so degree one at a lower level identifies
with invariants at a higher level by Hochschild--Serre,
also with finite coefficients. The boundary and $H^2_c$
are Eisenstein. Use a cofinal system of
torsion-free covers throughout. In particular each
fixed tame level used integrally can be taken inside
a marked level with prime-to-$p$ marking of order
greater than four. For descent to such a level both
curves are schemes. The compact support spectral
sequence in degree one uses only the zero in
geometric degree zero, even for an index divisible
by $p$. In particular
$\mathscr H$ has an isometric action of $G(\mathbf Q_S)$ and the
compact and ordinary cohomology lattices coincide on this
summand. We write $\mathscr H_E=\mathscr H[1/p]$.

By a classical subspace we mean the image of
\begin{equation}\label{eq:salg}
 V_i^\vee(1)\otimes\pi_{i,S}^{\rm alg}
             \otimes v_i^{]S[}\ \longrightarrow\ \mathscr H_E .
\end{equation}
Here $m_{\rm et}(\pi_i)=V_i^\vee(1)$ in the notation of
\cite[\S\S7,14]{CW}, and $v_i^{]S[}$ is the spherical
line outside $S$. The algebraic factor at $p$ is included in
$\pi_{i,S}^{\rm alg}$. This is the classical, locally algebraic
map. It involves no assertion on a unit ball in a $p$-adic
local Langlands representation. We allow all integral determinant
twists and finite order characters, including at $p$. As
explained in \S\ref{sec:stwist}, multiplication by a character
of the components gives the indicated map also for a twist.
The multiplicity space in \eqref{eq:salg} occurs once by
classical multiplicity one and comparison with local systems.
We give more details on this use of classical vectors in
\S\ref{sec:sdensity}.

\subsection{One choice of bases for all finite sets}

Fix the residual basis with complex conjugation $c_\infty$
diagonal, the minus line first. Choose $g_0$ such that the
upper right entry of $W(g_0)$ is nonzero, and scale to make
it one. A lift has a basis of the same kind with the same
normalization, unique up to common scalar, so that its
matrices are uniquely determined. Let $R$ be the unrestricted
deformation ring of $W$ for $G_{\mathbf Q,S}$ with coefficient
ring $\mathcal O$, with its normalized universal representation
$\mathcal V$. We only use representability for an absolutely
irreducible residual representation, finiteness of the tangent
space, and the following elementary trace property. For
$e_\pm=(1\pm c_\infty)/2$, the diagonal entries of $g$ are
$\operatorname{tr}(e_\pm g)$. The lower left entry is read
from $\operatorname{tr}(e_-g_0e_+g)$. Reading
$\operatorname{tr}(e_-g e_+g_1)$ and dividing by the lower
left entry of $g_1$ recovers the upper right entry, where
$g_1$ is chosen with this entry a residual unit.
Thus the normalized matrices are over the trace algebra.
Equivalently the trace algebra gives a deformation with
these matrices, so it topologically generates $R$ by
universality.

Fix a minimal free model
\begin{equation}\label{eq:sR}
 R[[X]]^{d+1}\xrightarrow{\mathcal D} R[[X]]^d
 \quad\text{for}\quad
 R\Gamma(G_{\mathbf Q,S},\mathcal V\otimes_R R[[X]](\Psi^{-1})).
\end{equation}
Use global perfection and derived base change as in
\S\S\ref{sec:pairing} and \ref{sec:group}. The shape follows by reduction at the
closed point since $H^0(W)=0$ and the Euler characteristic
is $-1$. The first basis vector of $\mathcal V$ is used as
minus input throughout. A matrix identification at a point
is unique up to homothety, which acts on input and output
together. We write $w_i$ for the specialization of
$w(\mathcal D)$ and $U_i$ for the coordinate in these bases.
All these choices precede the choice of a finite set of points.

Let $F$ be a nonempty finite set of distinct classical
representations $V_i$ lifting $W$, with coefficient field
enlarged to contain their fields of definition. Write $T_i$ for
the specialization of the fixed universal lattice to $V_i$. Form the order
\[
 B=B_F=\operatorname{im}\bigl(R\widehat\otimes_{\mathcal O}
        \mathcal O'\longrightarrow\prod_{i\in F}\mathcal O'\bigr),
\]
where $\mathcal O'$ is the new coefficient ring. We suppress
the primes on coefficients henceforth. The order is finite
flat over $\mathcal O$, local with residue field $\mathbf k$ since
all residual maps agree, and $B[1/p]=\prod_{i\in F}E$.
For the last assertion traces separate the points, by absolute
irreducibility and the normalization. Write $V_B$ for the
free rank-two representation over $B$.

Let $H_F$ be the intersection with the integral lattice of the
closed $E$-span of the subspaces \eqref{eq:salg} for $F$, and set
\[
                 M_F=H_F^\vee(1),\qquad
      H_F^\vee=\operatorname{Hom}_{\mathcal O,\mathrm{cts}}
                                      (H_F,\mathcal O).
\]
We use the compact topology of pointwise convergence on the
dual. The lattice $H_F$ is complete, torsion-free and
saturated. A basis modulo $\varpi$ lifts to an orthonormal
basis in the sense of a completed direct sum. In particular
$M_F$ is a product of copies of $\mathcal O$ as a topological
module after forgetting the twist. An inclusion $F\subset F'$
gives a surjection on compact duals, by extending such a
basis modulo $\varpi$.

\begin{lemma}\label{lem:sorder}
There is a canonical description, with the above basis,
\[
       M_F=V_B\otimes_B P_F,\qquad P_F=e_-M_F .
\]
Here $G_{\mathbf Q,S}$ acts only on the first factor and
$G(\mathbf Q_S)$ only on the second. The order
\begin{equation}\label{eq:sorder}
 A_F=\{a\in\textstyle\prod_{i\in F}E\mid aP_F\subset P_F\}
\end{equation}
is a finite flat reduced $\mathcal O$-algebra between
$B$ and $\prod_{i\in F}\mathcal O$, with the same generic
fibre. Locality of $A_F$ is not assumed.
\end{lemma}

\begin{proof}
On each classical subspace the Galois group acts on the
two-dimensional factor. The algebra spanned over $\mathcal O$
by its matrices on the dual contains the matrix units.
Indeed $e_-g_0e_+$ is the upper matrix unit. The reverse
corner from $g_1$ has a unit entry at every point. Multiplying
the two corners and using the inverse of this diagonal entry
in its corner gives the other matrix unit. This inverse is an
integral polynomial on the finite set by the characteristic
polynomial with unit constant term. Taking corners gives all
the matrix entries and hence this algebra is $M_2(B)$.
Every relation can be tested on the dense classical sum
by duality. Thus the integral matrix units act continuously
on $M_F$, giving the assertion by the two inverse corner maps.
In particular the construction uses no flatness of $P_F$
over $B$.

The rational projections to the individual factors have
bounded denominators since $B$ is an order of full rank.
For each factor the image of $P_F$ is nonzero and bounded
between two constant multiples of the intersection lattice.
An element preserving this image has integral coordinate,
as is seen by taking all its powers on a nonzero vector.
This proves the claimed inclusions and hence finiteness,
flatness and reducedness. Multiplication by an element of
$A_F$ is continuous on the compact lattice, by clearing its
bounded denominator over $B$. The description is compatible
with restriction to a subset and finite coefficient extension.
For the latter assertion about lattices one can take a free
basis of the extended ring of integers and use saturation,
or tensor the orthonormal basis descriptions above.
\end{proof}

\subsection{Coordinates with a compact multiplicity module}

Let $m$ be a squarefree product of new admissible primes
as in \S\ref{sec:group}, with $m=1$ allowed.
Write $S_m=S\cup\{l:l\mid m\}$, and let $\Delta$ be a product
of the prescribed cyclic $p$-power quotients at these primes.
The character from the Galois group to $\Delta$ is denoted
by $\theta_m$. Use the group ring $\mathcal L_m=\Lambda[\Delta]$
with the inverse tautological action in both variables.
At this support take a minimal free model over $R[[X]][\Delta]$
for the corresponding twist of $\mathcal V$, inflated to
$G_{\mathbf Q,S_m}$. The augmented model can be identified
with \eqref{eq:sR} by the admissibility quasi-isomorphism
of \S\ref{sec:group}. Indeed the residual Frobenius minus
one on the new local complex is invertible. Choose compatible
bases by lifting a chain isomorphism of minimal models.

For a countably based profinite $B$-module $P$ in place of $P_F$, form
$P[\Delta][[X]]$ with the product topology on coefficients.
The degree-one classes with coefficients
\[
       V_B\otimes_B P[\Delta][[X]]((\theta_m\Psi)^{-1})
\]
identify functorially with the kernel in the first free
term of the above model tensored with $P[\Delta][[X]]$.
Indeed pass first to finite coefficient quotients, use
derived base change with the finite free model, then take
inverse limits. The finite systems are Mittag--Leffler,
with zero degree zero by the residual filtration. For
compact coefficients the continuous cochains are the
inverse limit of the cochains at finite quotients. One
may take countable cofinal systems here, using the countable
towers and the product descriptions. Surjectivity on
cochains for a finite quotient transition follows by
choosing a set-theoretic lift on its finite image. This
proves the claim. In particular the first-term column is
intrinsic in our fixed model. No choice of a cocycle on a
specialized representation changes it.

\section{A single edge and the two smoothing factors}
\label{sec:smeasure}

\subsection{The integral map before factorization}

Take the finite idele $a$ equal to $u=1+p$ at $p$ and
$1$ elsewhere. Use $c=d=a$ in the smoothed measure of
\cite[\S16]{CW}. If $\mathscr H^{\rm all}_{S_m}$ denotes
the full compact support cohomology at $S_m$ we obtain
\begin{equation}\label{eq:sraw}
 b_m\in H^1(G_{\mathbf Q,S_m},
                   (\mathscr H^{\rm all}_{S_m})^\vee(1)).
\end{equation}
The coefficient rings of the dual in this formula are
integral. The support convention is that only the finite
places enter the adelic test and $\infty$ remains in
the Galois support.
Here the map to the indicated dual, before restricting to
any classical packets, matters. We detail its integral origin.

The two integral Kummer distributions in \cite[pp.~166--168]{CW}
are obtained by applying $c_p^2-(c)$ and $d_p^2-(d)$ to the
two Siegel distributions. The construction allows profinite
units, by approximation in $\widehat{\mathbf Z}^\times$.
Their cup product is an integral measure on
\[
 G(\mathbf Q_p)\times
                {\rm M}_2(\mathbf A_f^{\,p}).
\]
For a compactly supported test on $G(\mathbf Q_{S_m})$,
extend by zero on the missing singular matrices at the
finite places of $S_m$ and multiply by
$\mathbf1_{{\rm M}_2(\widehat{\mathbf Z}^{\,S_m})}$
outside $S_m$. The extension is continuous since the support
is compact inside the open set. No condition on the determinant
is imposed outside $S_m$. Thus the measure remains integral.
Equivalently use the direct construction on congruence boxes
in \cite[Remark~16.12]{CW}, with both smoothed Kummer classes
at levels supported on $S_m$. This gives the class over the
group with ramification restricted to $S_m$.

Use the second integral Hochschild--Serre map in
\cite[\S16.4.1, p.~170]{CW}, with coefficients in measures
on $G(\mathbf Q_{S_m})$ and twist two. We use its direction
from the smoothed class to geometric degree one. Restrict
the latter to measures on $G(\mathbf Z_{S_m})$ as in
\cite[p.~177]{CW}. This is evaluation in the identity
coset in Shapiro's map. In fact, on the union of compact
open cosets a measure on compactly supported tests is a
tuple of measures, with no finite support condition on
the tuple. Evaluation, inflation and restriction to the
modular group in that map are integral.

We give the trace calculation in detail, including at three.
Keep the whole frame tower until after applying the
functional. Use full levels $n$ supported on $S_m$,
divisible by $p$ and cofinal under divisibility. Push a
measure on $G(\mathbf Z_{S_m})$ to its masses on the
frames modulo $n$. There is a map on geometric degree
one to
\[
   H^1_{\rm et}(Y(n)_{\overline{\mathbf Q}},\mathcal O)(2).
\]
Indeed the push is to the finite permutation module.
Each stabilizer in $\mathrm{SL}_2(\mathbf Z)$ is a
conjugate of the principal congruence group, and the
Shapiro map is the finite covering identification.
Equivalently use the finite \'etale local system on
the moduli stack and then the neat scheme upstairs.
The maps commute with Galois, since Galois permutes the
frames and acts on the coefficient twist. Adding masses
under a change of level is the trace on that local system,
hence corestriction upstairs.

No vanishing of higher cohomology for \emph{arbitrary}
integral modules of an elliptic group of order three
is being used here. In the frame calculation the
restriction to that group is a sum of regular modules.
Concretely, after dividing by the central sign, the
order-three matrix acts freely even modulo $p$. Its norm
has kernel equal to the image of the first difference.
These assertions persist for the inverse limit of masses
by using a fixed clopen transversal lifted from level
$p$. An invariant measure under the geometric group is
zero, by subdivision under the upper unipotents with
parameter in $\mathbf Z_p$. In particular the usual
geometric computation at full level causes no elliptic
denominator. For the finite-level description one can
also work with the edge map directly after pushing to
the frame system. The geometric open curve upstairs
has zero degree two. Thus the edge from total degree
two to bidegree $(1,1)$ is defined on the full group,
annihilates the part coming from degree zero on the
curve, and is compatible with trace.

Pair the resulting geometric classes by the integral
cup product with compact support followed by the sum
of the traces of the components. The transition is
\[
    \langle \mu_{n'},\operatorname{res} h_n\rangle_{n'}
    =\langle\operatorname{cor}\mu_{n'},h_n\rangle_n
               \qquad(n\mid n').
\]
This gives an integral functional on the union, hence
on its completion. It is a continuous map to the dual
with the pointwise topology, as is seen by testing first
at fixed level and then using the common integral bound.
The trace has values in $\mathcal O(-1)$, giving
$\mathcal O(1)$ after the twist by two. Apply this map on
the coefficient of Galois degree one. This constructs
\eqref{eq:sraw}.

To compare the rational normalization, use
\cite[\S\S6.2.6--6.2.7, (6.2), Lemma~6.4 and (6.5)]{CW}.
The pairing in (6.5) is the eventually constant
finite-level pairing just used, and Lemma~6.4 sums
the integrals on all components. In particular there
is no division by the order of the diamond group.
For a polynomial moment the map on the measure and the
map on the test are transpose by contraction, as in
\cite[Lemma~16.11]{CW}. This is precisely the use of
(6.5) in the proof of \cite[Proposition~17.1]{CW}.
Thus the pairing in the classical Rankin calculation
uses the same trace. The separate perfect-duality
assertion up to $6$-torsion in \cite[Proposition~4.14]{CW}
is unnecessary. We give a direct check of the numerical
factor of its group presentation at $p=3$ in
\S\ref{sec:threepair}.

\subsection{Introducing the variable on the test side}

On the determinant components use the universal character
$\xi$ whose Galois character is
\[
          \xi_{\rm Gal}(g)=[\theta_m(g)]^{-1}[\Psi(g)]^{-1}
                                      \in\mathcal L_m^\times .
\]
The convention for the character of the ideles is
$\xi_{\rm Gal}(g)=\xi(\epsilon_{\rm full}(g))$ on the
full cyclotomic units as in \cite[\S1]{CW}. At a finite
group ring quotient multiply a test $h$ pulled up from $H_F$
by $\xi\circ\det$. This is an integral map to the full
tower at $S_m$ with group ring coefficients. Indeed the
component function is locally constant at each finite
quotient, and multiplication commutes with the action on
the left of $G(\mathbf Q)$. The Galois action on the
multiplier is $\xi_{\rm Gal}^{-1}$, since the function on
components is acted on by inverse translation. Compare
\cite[\S7, end of the discussion of character twists]{CW}.
This convention is also seen on the Weil pairing of the two
level points. For right translation by $g$ on the test side
the multiplier contributes $\xi(\det g)$.

Pair $b_m$ with this map, extending the functional linearly
over the finite group ring. Passing to the limit gives an
integral class in
\[
 H^1\bigl(G_{\mathbf Q,S_m},M_F[\Delta][[X]]
                                    ((\theta_m\Psi)^{-1})\bigr)
\]
and hence a column
\begin{equation}\label{eq:sB}
 \mathfrak b_{F,m}\in (P_F[\Delta][[X]])^{d+1}.
\end{equation}
The target carries the inverse tautological action, since
the source of the test map has the opposite character.
No projection onto a character of a $p$-group, and no
division by its order, was used. Nor is saturation required
for the map into the higher tower. These columns restrict
to smaller $F$ and commute with coefficient extension.

\subsection{The sign of the edge}

Let $\delta$ denote integration along the oriented
edge $(0,\infty)$ at the identity component, with the
normalization on p.~132 of \cite{CW}. Fix a Tate basis
$\zeta_{\rm B}$ and define
\[
         \delta_F=e_-(\delta|_{H_F}\otimes\zeta_{\rm B})\in P_F.
\]
As an ordinary functional this is restriction to $H_F^+$,
extended by zero on $H_F^-$. Put
$D_1=\operatorname{diag}(u,1)_p$ and
$D_2=\operatorname{diag}(1,u)_p$.
Then the smoothed positive functional on our test maps is
\begin{equation}\label{eq:sBdelta}
 \delta^{\rm sm}_F=\mathcal B(X)\delta_F,\qquad
 \mathcal B(X)=
    \bigl(u^2-(1+X)D_1\bigr)\bigl(u^2-(1+X)D_2\bigr),
\end{equation}
with the matrices acting on the compact dual.

In fact, on the edge at the identity, right translation by
$\operatorname{diag}(-1,1)$ at the finite places has the
same effect as complex conjugation. On the complex modular
curve, conjugation changes the component from the upper
to the lower half-plane. The rational matrix
$\operatorname{diag}(-1,1)$ returns it to the upper
half-plane and fixes each endpoint and the orientation
from $0$ to $\infty$. Thus $B_\infty$ in \cite[p.~178]{CW}
gives the displayed sign. The component multiplier is one
at the identity and also on this sign operator, since both
variable groups have odd pro-order. On the dual the factors
$D_i$ evaluate a test at $D_i^{-1}$. Hence the character
contribution is $\xi(u_p)^{-1}=1+X$ for both. This proves
\eqref{eq:sBdelta}. It uses the diagonal ideles supported
at $p$, even when there are extra primes in the support.

\begin{lemma}\label{lem:sedge}
The $\mathcal O$-span of the $G(\mathbf Q_S)$-translates of $\delta_F$
is dense in $P_F$.
\end{lemma}

\begin{proof}
A nonzero quotient of the compact module by that closed
span has a nonzero continuous quotient over $\mathbf k$. By
duality this gives a nonzero $\bar h\in H_F^+/\varpi$
annihilated by all the translates. This last identification
uses the orthonormal basis description and the fact that
$2$ is a unit. Saturation embeds $\bar h$ in the mod
$\varpi$ cohomology of the full tower. Since the translations
commute with complex conjugation, all translates of $\bar h$
are killed by the original $\delta$.

At a finite level a compactly supported class is a relative
cohomology class for the compact curve with its cusps.
The translates of the edge at the identity detect every
such class. To see this, choose the determinant component
by a unit at the primes of the level. On this component the
Farey tessellation gives a relative cell decomposition with
edges the images of the $\mathrm{SL}_2(\mathbf Z)$-translates
of $(0,\infty)$. Passing to a neat level removes elliptic
stabilizers. The rational matrices act by finite right
translations on edge evaluations, by \cite[Lemma~14.3]{CW}.
Their entries outside $S$ give integral invertible matrices,
which act trivially at full level there. Thus only $G(\mathbf Q_S)$
translations are required. The relative one-cycles are
generated by these edges since all vertices are cusps.
The assertion remains valid in the direct limit modulo
$\varpi$ by injectivity of pullback in degree one with
compact support. It forces $\bar h=0$, a contradiction.
\end{proof}

\begin{lemma}[Cancellation]
\label{lem:scancel}
For a tuple $q$ of series with bounded denominators,
\[
 q\in\Big(\prod_{i\in F}\mathcal O\Big)[\Delta][[X]][1/p],
\]
the following implication holds.
\[
 q\mathcal B(X)\delta_F\in P_F[\Delta][[X]]
             \quad\Longrightarrow\quad q\in A_F[\Delta][[X]].
\]
\end{lemma}

\begin{proof}
Modulo $\varpi$, up to multiplication by a unit operator,
each factor in \eqref{eq:sBdelta} is $X-N$ with
$N=D_i^{-1}-1$. The closure of the powers of $D_i$ is
pro-$p$. On the compact vector space
$(P_F/\varpi)[\Delta]$ the powers of $N$ tend uniformly
to zero in each finite quotient. Indeed replace the kernel
of the quotient by an invariant open subspace inside it
using compactness of the acting group, then use nilpotence
on the resulting finite representation. If $(X-N)\sum a_rX^r=0$,
then $a_r=N^t a_{r+t}$ for every $t$, so every $a_r=0$.
The product of the two factors is therefore injective
modulo $\varpi$.

The rational vector $q\delta_F$ has a bounded denominator
relative to $P_F$, since $B$ has finite index in the product
of the integer rings. Clear the least power of $\varpi$.
If positive, reduction gives a nonzero vector killed by
$\mathcal B(X)$, a contradiction. Hence $q\delta_F$ is
integral. Every coefficient of $q$ acts continuously with
bounded denominator and commutes with $G(\mathbf Q_S)$. By
Lemma~\ref{lem:sedge} each coefficient preserves $P_F$,
which is the desired assertion.
\end{proof}

\begin{remark}
This cancellation concerns a compact module of measures.
For a fixed specialization of $X$, either factor can have a
kernel. The free variable and integrality before specialization
are essential.
\end{remark}

\section{Testing the normalization at ramified moments}
\label{sec:stwist}

We need a classical specialization formula for an individual
map. It will be used on algebraic test vectors only.
High conductor twists at $p$ let us treat even a branch
which contains no critical integral power.

\subsection{Twists within the cyclotomic tower}

\begin{lemma}\label{lem:sptwist}
Let $\nu$ be a finite character of conductor $n=p^r$
with $r$ sufficiently large relative to a newform $f$.
Its order need not be a power of $p$. Put
$g=(f\otimes\nu)_{\rm prim}$. Transport the Kato map of
$f^*$ through the twist of the output representation
$V_1(f^*)$ by $\nu$, with the corresponding twist of the
input. In the cyclotomic tower this gives the Kato map of
$g^*$ under any one isomorphism
$V_1(f^*)\otimes\nu\simeq V_1(g^*)$ used for both input
and output. The same statement holds with the common
Euler deletions after transport of the variable.
\end{lemma}

\begin{proof}
For $r$ large the local factors at $p$ of the two
primitive twists $g,g^*$ are one, since the inertia
representations in their Weil--Deligne parameters have
no invariants. Away from $p$ the twist is unramified.
Thus
\[
               g^*=\sum_{p\nmid t}\nu^{-1}(t)a_t(f^*)q^t .
\]
Use the pullbacks $t_a^*$ of Lemma~\ref{lem:twist} at level
$Nn^2$, where $N$ is the level of $f$. Their construction
and \eqref{eq:conjugation} still apply when $p\mid N$.
Indeed $P_2=NP$ has order $n^2$ and $Q,nP_2$ form a basis
of the $n$-torsion, the only properties needed for the kernel
calculation. The isogeny still sends $z$ to $nz$ over
$\tau\mapsto\tau+a/n$.

Let $\Phi$ be $\sum_a\nu(a)t_a^*$ on the indicated
summands. If $Nn^2$ is higher than the new level, identify
the copy given by the first degeneracy map. Indeed on the
Hodge line the sum gives $n^{\kappa-2}G(\nu)g^*$ by
finite Fourier inversion. This is that copy, since the
$q$-expansion is the one just displayed. The same conclusion
holds on the whole Galois representation. Equation~\eqref{eq:conjugation}
gives $\vphantom{\Phi}^\sigma\Phi=\nu(\sigma)\Phi$ with the
coefficient field held fixed. Its image is a two-dimensional
irreducible subrepresentation after twisting. Its intersection
with the specified copy is nonzero by comparison on the
Hodge line and exactness of the de Rham functor over the
field of definition. Thus $\Phi$ identifies the two copies.
Betti and de Rham comparison commute with
$\Phi$, and complex conjugation changes the Betti sign by
$\nu(-1)$.

For $h\ge r$ the restriction of the twisting character to
$G_{\mathbf Q(\mu_{p^h})}$ is trivial. In the inverse
limit description of Iwasawa cohomology this twist is
therefore realized at the cofinal levels by tensoring with
its fixed basis and applying $\Phi$. It commutes with the
transition traces there. If $\Omega_h$ is the Hodge-line
value of \cite[Theorem~A.1]{Na} for the input $\beta$ of
$f^*$, the twisted value is $\Phi_{\rm dR}\Omega_h$.
For a character $\alpha$ of the level, its weighted trace
is
\[
 \sum_\sigma\alpha(\sigma)\sigma(\Phi_{\rm dR}\Omega_h)
 =\Phi_{\rm dR}\sum_\sigma(\alpha\nu)(\sigma)\sigma\Omega_h.
\]
Consequently after applying the period map with the sign
$\alpha(-1)$ this gives
\[
 L_{\{p\}}(f,\alpha\nu,\kappa-1)
      (\Phi_{\rm B}\beta)^{\alpha(-1)}
 =L_{\{p\}}(g,\alpha,\kappa-1)
      (\Phi_{\rm B}\beta)^{\alpha(-1)} .
\]
The identities at lower levels follow by trace, or one may
apply the injectivity in the proof of \cite[Theorem~A.1]{Na}
on the cofinal levels. This proves the assertion by uniqueness.
The comparison is rational, but the Gauss sum and the isogeny
scalar affect input and output by the same isomorphism. In
particular any scalar multiple of this isomorphism gives
the same transported map. At $l\ne p$ the multiplier is
changed by $\nu(l)$ in the argument of the polynomial of
$f$, which is precisely the polynomial of $g$.
\end{proof}

\begin{lemma}\label{lem:snonvan}
For any normalized cuspidal newform $g$ of weight
$\kappa\ge2$ and any fixed Teichm\"uller
branch there are characters $\alpha$ of arbitrarily high
$p$-power conductor on the branch with
$L^{]S[}(g\otimes\alpha,\kappa-1)\ne0$.
There are likewise such characters with
$L^{]S[}(g\otimes\alpha,1)\ne0$.
\end{lemma}

\begin{proof}
Take $S$ to contain all level primes and $p$. In
weight two the claim at the single endpoint is
Rohrlich's theorem in \cite[Theorem~13.5(2)]{Ka}.
The characters of a fixed tame branch contain infinitely
many distinct primitive characters of $p$-power conductor.
For $\kappa\ge3$ use Jacquet--Shalika in
\cite[Theorem~13.5(1)]{Ka} on the primitive twists,
since $\kappa-1\ge(\kappa+1)/2$. The functional
equation for the conjugate form twisted by the inverse
character gives the nonzero primitive value at $1$.
At high conductor the local factor at $p$ is one.
Deleting a factor at $l\ne p$ can introduce a zero only
for one of finitely many values of $\alpha(l)$, since
the twists are unramified there. Each such value
excludes only finitely many characters on the chosen
branch, as $\Psi(l)$ generates an open subgroup of
$\Gamma$. This proves both assertions.
\end{proof}

\subsection{The particular specializations}

Let $(f_i,j_i,b_i)$ describe $V_i$, and for
$\vartheta\in\widehat\Delta$ put
$f_{i,\vartheta}=(f_i\otimes\vartheta^{-1})_{\rm prim}$.
At newly ramified primes the local Euler polynomial is one
if the twist there is ramified. In the formulas below
$S_m$ is retained for every $\vartheta$. Use the bounded
Kato column $z_{i,\vartheta}$ for $f_{i,\vartheta}$,
with the chosen minus input in $V_i\otimes\vartheta^{-1}$.
The identification with the twisted representation uses
the same map on both sides. These columns are in
$\mathcal O_\vartheta[[X]][1/p]^{d+1}$ in the specialized
minimal model, by \cite{Ka,Na}. The support is
$S_m$ and the multipliers are those of \eqref{eq:seuler}
for the twisted form.

For an integer $J$ with $1\le J\le\kappa_i-1$, put
$s=j_i-J$ and use the specializations
\begin{equation}\label{eq:smoment}
  1+X=u^{-s}\alpha(u)^{-1},\qquad
  \nu=\omega^{-b_i-s}\alpha ,
\end{equation}
where $\alpha$ runs through finite characters of $\Gamma$.
Then $V_i$ with the two variable actions becomes
\[
 V_{f_{i,\vartheta},\mathrm{ar}}(1-J)\nu
       \simeq V_1(g^*)(\kappa_i-J),\qquad
 g=(f_{i,\vartheta}\otimes\nu)_{\rm prim}.
\]
In fact the variable acts by $\Psi^s\alpha$, so
$\omega^{-b_i}\Psi^s\alpha=\epsilon^s\nu$.
At sufficiently high conductor Lemma~\ref{lem:sptwist}
and simultaneous Tate transport identify $z_{i,\vartheta}$
at \eqref{eq:smoment} with the classical Kato class
for $g^*$, twisted by $\kappa_i-J$, with the stated support.
The input becomes the negative line in that representation.
The exponent of the original untwisted sign is
$\kappa_i-j_i+b_i+1$ modulo two, independent of $\alpha$.
At $l\ne p$ the argument in the polynomial becomes
$l^{-J}\nu(l)$ for the already tame-twisted form.

In the convention of \cite[\S7 and (14.11)]{CW} take
$k_0=\kappa_i-2$, $j_{\rm CW}=J$, $f_\pi=g^*$.
Then $m_{\rm et}(\pi)=V_1(g)(J)$ and
$\check m_{\rm et}(\pi)=V_1(g^*)(\kappa_i-J)$.
The class just obtained is the map on
$\check m_{\rm et}(\pi)$ with the product of Euler
polynomials of its Tate dual evaluated at one.
This uses the classical definition of the map, independently
of any assertion on specialization of a family.

\section{Two uses of the classical Rankin calculation}
\label{sec:stest}

The following distinction is useful. We need the
factorization on all algebraic vectors for a dense collection
of supercuspidal points. At an ordinary point we only need
to recognize the scalar in a factorization already obtained
by continuity. The latter requires much less of the
local Langlands correspondence.

Use $J=1$ in \eqref{eq:smoment}. We will keep a
common sign $\varsigma$ in the classical calculation.
Only its independence of the point and of the test matters. Write $\pi$ for the
resulting classical representation and abbreviate $S_m$
to $S'$ in the calculation. Choose a minus input $x$
in $\check m_{\rm et}(\pi)$ and a dual plus test $y$
in $m_{\rm et}(\pi)$. In Betti notation
$x=\check\gamma^-\otimes\zeta_{\rm B}^2$, $y=\gamma^+$,
normalized by
\[
     \langle\check\gamma^-,\gamma^+\rangle_{\rm B}
                                     \otimes\zeta_{\rm B}=1.
\]
These formulas can first be applied to rational Betti
bases and then extended linearly. In particular the input
used in \S\ref{sec:spacket} is allowed. Write $z(x)$ for
the common-support Kato class and
$\delta^{\rm sm}(y,v)$ for the smoothed positive edge
on a test $y\otimes v$ with the outside spherical vector
understood. Let $b(v)$ denote the class obtained from $b_m$
by the classical Tate-dual map at $v$. Thus
$b(v)\in H^1(G_{\mathbf Q,S'},\check m_{\rm et}(\pi))$.

\begin{lemma}[A test without a local irreducibility assumption]
\label{lem:stest}
Let $v=\phi Y^{-J}$ in the algebraic Kirillov model of
\cite[\S17]{CW}, where $Y$ denotes its polynomial variable.
There is a single sign $\varsigma\in\{1,-1\}$, independent
of all varying data, with the following property.
Write $L_p^{\rm test}$ for localization paired with
$\exp(\iota^-_{{\rm dR},\pi})$. Then
\begin{equation}\label{eq:srequired}
      \varsigma L_p^{\rm test}(b(v))
       =\delta^{\rm sm}(y,v)\, L_p^{\rm test}(z(x)).
\end{equation}
In particular this identity holds without assuming an
extension of the given classical embedding to a Banach
representation. When $S'=S$, one can choose $v$ with
$\delta^{\rm sm}(y,v)\ne0$. For infinitely many
specializations in \eqref{eq:smoment},
$L_p^{\rm test}(z(x))\ne0$.
\end{lemma}

\begin{proof}
We record the classical inputs explicitly. With a smooth
unit character $\eta$ on $\mathbf Z_{S'}^\times$ take
$\phi\in\pi_{S'}[\eta]$. Such tests span the smooth part.
Set
\begin{align*}
 A_\infty &=1+(-1)^J\eta(-1),\\
 A_p &=(u^2-u^J\eta(a^{-1}))
       (u^2-u^{J-k_0}\eta(a)\widetilde\omega_\pi^{-1}(a)),\\
 L_1&=L^{]S'[}(f_\pi^*,J),\qquad
 L_2=L(v_\pi^{]S'[}\otimes\phi Y^{-J},0).
\end{align*}
Here $\widetilde\omega_\pi$ is the unit character of the
smooth central character as in \cite{CW}.
Theorem~17.3 of \cite{CW} gives
\[
       L_p^{\rm test}(b(v))=\lambda(\pi) A_\infty A_p L_1 L_2 .
\]
This is evaluation on the vector
$(e_2^*)^{k_0}/(k_0!(e_1^*\wedge e_2^*)^J)$, before
using any density assertion. We verify the other two
factors at the level of classical cohomology, keeping a
single orientation sign throughout. In particular we
will not invoke the conclusion of \cite[Theorem~17.6]{CW}.

\emph{The edge.}
Write $h=k_0$, $J=1$, $\phi'=v_\pi^{]S'[}\otimes\phi$.
Denote by $e_{\rm path}\in\{1,-1\}$ the sign relating
the evaluation of the Eichler--Shimura cocycle to integration
from $0$ to $i\infty$. This sign is fixed once for the
whole tower. Indeed a primitive on the upper half-plane
vanishing at infinity changes under the inversion matrix by
the integral between its two cusps, up to the direction of
the coboundary. Evaluation on the relative cocycle is minus
its value at this matrix. Its determinant is one. In the
coefficient contraction at the identity the algebraic
matrix coefficient is just evaluation at the given dual
vector. Thus changing either orientation convention switches
the same sign at every weight and level. Equivalently one
can take the first displayed integral of
\cite[Proposition~14.5]{CW} as the orientation
$e_{\rm path}=1$. Put $\varsigma=-e_{\rm path}$.

The polynomial contraction of $(\tau e_2-e_1)^h$ is
$\tau^h/h!$ here. In the normalization of
\cite[\S7, definition of $\iota_{{\rm dR},\pi}^+$]{CW}
the holomorphic integral is
\begin{align*}
 I&=\frac{(-2\pi i)^{h+1-J}}{h!}
    \int_0^\infty
    \sum_{n\in\mathbf Q_{>0}} n^{h+1-J}\phi'(n)
                 e^{-2\pi n y}(iy)^h i\,dy\\
  &=\frac{(-2\pi i)^{h+1-J}i^{h+1}}{(2\pi)^{h+1}}
               L(\phi',J)
   =(-1)^J L(\phi' Y^{-J},0).
\end{align*}
In the second line use the Mellin transform initially
with an extra $y^s$ in the half-plane of absolute
convergence and then evaluate at $s=0$. There is
exponential decay at both cusps, also when $h=0$.
The last equality uses exactly the definition
$L(\phi'Y^{-J},0)=(2\pi i)^{-J}L(\phi',J)$
of \cite[\S14, before Proposition~14.6]{CW}.
For the displayed path integral the scalar at $J=1$ is
$i/(2\pi)$, the negative of $1/(2\pi i)$. This keeps
track of a sign in passing from the Mellin computation to
the printed Corollary~14.7 and (14.16). Only $J=1$ is
used, even as the original triples vary.

Under complex conjugation the polynomial test acquires
$(-1)^J$ and $\phi'$ is evaluated at the negative argument.
Indeed the rational matrix $\operatorname{diag}(-1,1)$
returns the lower path to the upper one, fixes $e_2^*$,
and negates the determinant. Thus the plus projection
contributes $A_\infty/2$. The inverse first diagonal at
$a$ acts on the test by $u^J\eta(a^{-1})$ and the inverse
second diagonal by
$u^{J-h}\eta(a)\widetilde\omega_\pi^{-1}(a)$, by the
algebraic character of this monomial and the smooth central
character. The outside vector is fixed by unit diagonals.
The extra finite sign projector on a plus test is idempotent,
since $(A_\infty/2)^2=A_\infty/2$. Therefore
\[
 \delta^{\rm sm}(y,v)
    =\varsigma\,\tfrac12 A_\infty A_p
                               \Omega^+_\pi(y)L_2 .
\]
In particular the factor $1/2$ from the surviving sign
projector is retained. This argument uses the definitions
preceding the Banach comparison in \cite[\S14]{CW} and
works in the full classical tensor product. It needs no
$\Pi_p$-compatibility.

\emph{The periods.}
Let $P,\check P$ be the two positive de Rham
vectors of \cite[\S7]{CW} evaluated on the new vectors,
and $w$ the action at infinity interchanging the half-planes.
With the de Rham pairing trivialized by $\zeta_{\rm dR}$,
\[
 \langle\check P,wP\rangle=\lambda(\pi)^{-1},\qquad
 \langle w\check P,P\rangle=-\lambda(\pi)^{-1}.
\]
The first equality defines the negative vector on the
$\pi$ side, the second follows by orientation reversal.
The two same-type pairings vanish. Pair
$(\check P-w\check P)/2$ with $(P+wP)/2$ and use the
Betti comparison in \cite[(6.2) and Lemma~7.4]{CW}
with the specified Tate bases. This gives
\[
  1=\frac{2\pi i}{2\lambda(\pi)}
       \Omega^-_{\check\pi}(\check\gamma^-)
                        \Omega^+_\pi(y).
\]
These identities only require a cohomological cuspidal
representation and a dual pair of Betti sign vectors.

Finally use \cite[Proposition~14.12]{CW} for
$\check\pi\otimes|\ |_{\mathbf A}^{-2}$ with
$j'=h+2-J=h+1$, $r=0$, and the characteristic function
of the $p$-units. In fact $1-j'=-h\le0=h+1-j'$,
including $h=0$, the sign selected is minus and the
argument of the $L$-value is $h+2-j'-r=1$.
The period under this even twist acquires $(2\pi i)^2$
by \cite[Lemma~7.7]{CW}, while the formula contributes
$(2\pi i)^{-1}$. Incorporating the deleted factors
of the Tate dual gives
\[
 L_p^{\rm test}(z(x))=2\pi i\,\Omega^-_{\check\pi}
                                      (\check\gamma^-)L_1 .
\]
Multiplication proves \eqref{eq:srequired}, with
$\varsigma$ independent of the level, the weight,
all the characters and the two triples. All use of this
sign below is through the one rescaling of the integral
class by the same sign. The choice between the two
orientations has no effect on any coordinate ideal.

For the nonvanishing of the edge take the functions
supported on units at each place of $S$, with $\eta$
trivial away from $p$ and $\eta(-1)=(-1)^J$.
They are available in the smooth Kirillov model after
coefficient extension. The rationality convention can
insert a nonzero Gauss sum. By the calculation on
pp.~176--177 of \cite{CW}, $L_2$ is a nonzero constant
times $L^{]S[}(f_\pi\otimes\eta,\kappa_i-1)$, since
the only positive $S$-unit supported by this tensor is
one. Choose $\eta$ by Lemma~\ref{lem:snonvan}.
Each smoothing factor excludes at most one value of
$\eta(u)$, hence only finitely many characters with
fixed tame part. The period of a nonzero sign generator
is nonzero. Finally $L_1=L^{]S'[}(g,1)$ is nonzero for
infinitely many of the characters $\alpha$ by the
second assertion of that lemma, applied to
$f_{i,\vartheta}$.
\end{proof}

\begin{remark}[Range of the classical input]\label{rem:srange}
The input used here is the statement of
\cite[Theorem~17.3]{CW} with $J=1$, where the range
on pp.~174--175 is $1\le J\le k_0+1$.
There are different ranges in the preparatory text on
pp.~171--172, including $0\le J\le k_0$ in
Theorem~16.15, and again at the start of \S17.2.
In particular, the latter range alone would not justify
an application in weight two. The check at the end of
the interval is as follows. On the identity box of
full level $M$ divisible by $p$ the two smoothed
Siegel units are those at $(1/M,0)$ and $(0,1/M)$,
in that cup order, by \cite[p.~167]{CW}.
For $\kappa=2$, the symmetric power is trivial and the
moment is the inverse determinant twist. In \cite[\S8.4,
Theorem~9.5]{Ka} this is $r=r'=1$ with the two levels
equal to $M$. The tensor inserted is just
$\zeta_{p^n}^{-1}$ at the finite stage. The first case
of Theorem~9.5 applies, with no additional $p$-factor.
In the first formula of \cite[\S4.2]{Ka} the scalar
is $-M^{-2}$ and the two factors are the smoothed
$F^{(1)}_{1/M,0}$ and $E^{(1)}_{0,1/M}$. These are
exactly the power and factors in \cite[Proposition~17.1]{CW}
for $k_0=0,J=1$, with $c=d$. The approximation by
integer units can be made simultaneously at all primes
dividing $6pM$. More generally $r=1$, $r'=\kappa-1$
gives $-M^{\kappa-4}$ and
$F^{(\kappa-1)}_{1/M,0} E^{(1)}_{0,1/M}$ with smoothing,
including weight three when $M\ge2$. This comparison
explains the original critical range used for the Rankin
test. The later factorization on all vectors below
will only use weights at least six.
\end{remark}

\begin{lemma}[The dense set of local types]\label{lem:shigh}
Suppose every $V_i$ in $F$ has weight $\kappa_i\ge6$
and is supercuspidal at $p$. Assemble the columns
$z_{i,\vartheta}$ by rational Fourier inversion in
$\Delta$ into a tuple
\[
  Z_{F,m}\in
  \left((\textstyle\prod_{i\in F}\mathcal O)[\Delta][[X]]
                                            [1/p]\right)^{d+1}.
\]
Then
\begin{equation}\label{eq:sidentity}
                 \varsigma\mathfrak b_{F,m}=Z_{F,m}\,\mathcal B(X)\delta_F .
\end{equation}
\end{lemma}

\begin{proof}
After a finite extension there are only finitely many
characters of $\Delta$ to consider. The tuple has bounded
denominator since the individual columns do and $\Delta$
is finite. It descends by compatibility of the rational
maps with change of coefficient field. Fix $i,\vartheta$.
At \eqref{eq:smoment} the determinant multiplier on the
test realizes the classical twist of \eqref{eq:salg} by
\cite[\S7.3, p.~89]{CW}. This follows also by multiplying
the classical pairing there by $\xi\circ\det$. The two
Gauss factors in its formula cancel each other. At new
primes the test is the twist of the outside spherical
vector. It need not be the new vector after twisting.
The calculation above allows arbitrary smooth test vectors
there. At the identity the multiplier is one,
as in \cite[Remark~14.2]{CW}. Thus the resulting positive
edge is exactly \eqref{eq:sBdelta} evaluated at the
character. A change of normalization of the classical
embedding multiplies both functionals by the same scalar.

At $p$ the Weil--Deligne representation stays irreducible
after these twists. Hence so does the local $p$-adic
representation. We use the density argument on
pp.~179--180 of \cite{CW}. Specifically, by \cite[Remark~14.14(ii)]{CW} the classical
map extends at $p$. For a fixed smooth test away from $p$, take the
whole smooth factor $\pi_p$ tensored with the line
\[
     E(e_2^*)^{k_0}(e_1^*\wedge e_2^*)^{-J}.
\]
This is precisely the set of monomials under test, up to
the fixed coefficient $1/k_0!$. The smooth Kirillov space
of a supercuspidal representation consists of compactly
supported functions on $\mathbf Q_p^\times$. In fact the
classical identity used here tests every vector in
$\pi_p$, irrespective of support. For the action on columns
in \cite[\S4, definition of $W_{k,j}^\vee$]{CW},
this tensor subspace is stable under the \emph{lower}
triangular Borel. Its diagonal part preserves the line,
the lower unipotents fix $e_2^*$, and the whole group
preserves the smooth factor. In the upper triangular
Kirillov formula an upper translation can create higher
powers through $e^{b_pY}$, so that formula alone would
not give the desired stability. Topological irreducibility
on the upper Borel for the absolutely irreducible local
Galois representation, as cited in \cite[p.~179]{CW},
implies topological irreducibility on its conjugate by
the Weyl element. The indicated nonzero subspace is
therefore dense. The twisted embedding and both functionals
are continuous there after extension to the Banach
representation. For the class-valued functional this
also follows by pairing a continuous cocycle on a compact
Galois group with the test, followed by the continuous
projection to finite-dimensional cohomology.

This is the $p$-adic local Langlands input. Therefore
\eqref{eq:srequired} holds after pairing with every algebraic
vector. For all but finitely many of the
\eqref{eq:smoment} the global degree one is one-dimensional,
since a maximal minor of the differential is nonzero by
\cite[Theorem~12.4]{Ka} and has only finitely many roots
in the open disk. For infinitely many of these choices the
test detects the Kato class by Lemma~\ref{lem:stest}.
The equality of pairings is then equality of classes
\[
                      \varsigma b(v)=z(x)\delta^{\rm sm}(y,v).
\]
This argument uses the nonvanishing only where global
degree one is already known to be one-dimensional.

There is no degree-zero term in the specialized minimal
complex. Equality of classes is equality of columns. Pair
the difference in \eqref{eq:sidentity} at $i,\vartheta$
with a fixed classical plus vector and clear the bounded
denominator. In each entry we have an integral power
series vanishing at infinitely many distinct points
\eqref{eq:smoment}. Weierstrass preparation forces it to
vanish. These test vectors are dense in the corresponding
closed span by definition, and the rational projections
to the individual factors separate the dual. Rational
Fourier inversion now proves \eqref{eq:sidentity}.
\end{proof}

\section{A bounded determinant coordinate on completed cohomology}
\label{sec:sdensity}

\subsection{Simultaneous integrality on the dense set}

Call a classical point high if it is supercuspidal at $p$
and has weight at least six. We first work with finite sets
of high points.

\begin{proposition}\label{prop:shigh}
For each finite set $F$ of high points the tuple
$(U_i)_{i\in F}$ lies in $A_F[[X]]$.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:scancel} applied to \eqref{eq:sidentity}
gives the integral column $Z_{F,m}$ over
$A_F[\Delta][[X]]$, annihilated by the differential
(check on the rational factors). Augmentation gives
\[
 \operatorname{aug}(Z_{F,m})=Z_{F,1}\prod_{l\mid m} E_l,
 \quad E_l=\det(1-[\Psi(\operatorname{Fr}_l)]^{-1}
                 \operatorname{Fr}_l\mid V_B(-1)).
\]
Here Frobenius is arithmetic, and the extra factors
\eqref{eq:seuler} are units by admissibility.
The augmented model has the chosen original bases.
This supplies the lifts of Theorem~\ref{th:orders}
on each local factor of $A_F$ (residue field $\mathbf k$ since
$B\subset A_F\subset\prod_i\mathcal O$).
Its other hypotheses are Kato's rank, nonvanishing and
rational inequality \cite[Theorems~12.4--12.5,
Remark~12.7]{Ka}, with the support convention of
\S\ref{sec:kato}. The coordinate given by
Theorem~\ref{th:orders} specializes to $U_i$ in the
common bases \eqref{eq:sR}. Recombine the local factors.
\end{proof}

In particular no choice of a congruence between two
modular symbol lattices has entered. The order has been
obtained from the lattice of their sum.

\subsection{Removing low algebraic degrees from the density argument}

\begin{lemma}\label{lem:sdensity}
At each fixed tame level the span of the high subspaces,
allowing finite scalar extensions and descent, is dense
in the non-Eisenstein completed cohomology over $E$.
\end{lemma}

\begin{proof}
Let $\tau$ be a cuspidal irreducible representation of
$\mathrm{GL}_2(\mathbf F_p)$, inflated to $K_p$ over a
finite coefficient extension. Consider the matrix
coefficients of
\begin{equation}\label{eq:stypes}
 \tau\otimes\operatorname{Sym}^nE^2\otimes\det^h,
 \qquad n\ge4,\ h\in\mathbf Z.
\end{equation}
With all $n\ge0$ these span densely $\mathcal C({K_p},E)$:
algebraic coefficients span the regular functions, dense
by polynomial approximation, and the coefficients of
$\tau$ generate the unit ideal (use its inverse matrix).
For $v=\left(\begin{smallmatrix}1&p\\0&1\end{smallmatrix}\right)$,
$(v-1)^4$ kills the omitted degrees and preserves the
others. Its image is dense: a bounded measure invariant
under $v$ is invariant under the closed $\mathbf Z_p$
it generates, and the cosets of each principal congruence
subgroup subdivide into orbits of arbitrarily large
$p$-power size under an open subgroup. Every mass is
therefore zero. By duality $v-1$, hence its fourth power,
has dense image. This proves density for \eqref{eq:stypes}.

Use the function model of \cite[\S4.3 and
Proposition~4.20]{CW} at sufficiently deep principal tame
level. Its component group is a torsion-free finite index
subgroup of the modular group, free of finite rank.
Thus the one-vertex free resolution presents completed
cohomology as a continuous equivariant quotient of finitely
many copies of $\mathcal C({K_p},E)$; the finite-coefficient
degree-zero invariants lift since the tame principal
group surjects onto $\mathrm{SL}_2(\mathbf Z/p^a)$.
The projection to the non-Eisenstein summand is continuous,
and compact support agrees there. The images of
\eqref{eq:stypes} are classical of weight $n+2$ by
\cite[(7.5), Proposition~7.6]{CW}. Restriction to the
first principal subgroup recognizes the algebraic factor
by Zariski density; the remaining smooth factor contains
$\tau$. It must be supercuspidal, since the first-principal
invariants of a principal series or its subquotient come
from a finite Borel induction (Iwasawa decomposition and
exactness of characteristic-zero invariants). Averaging
in characteristic zero descends the density to any fixed
tame level.
\end{proof}

\begin{remark}
The density argument does not amount to holding the weight
fixed. It keeps a fixed smooth type while allowing both
algebraic exponents to vary. In particular it does not
require a statement on components of a local deformation
space in the scalar case.
\end{remark}

\subsection{Extension of the coefficients}

\begin{proposition}\label{prop:sext}
There are integral continuous operators $U_r$ on
$\mathscr H$, $r\ge0$, commuting with $G(\mathbf Q_S)$, Galois
and the Hecke operators away from $S$, which act on each
high subspace as the coefficients of $U_i(X)$.
On every classical subspace they act by scalars.
\end{proposition}

\begin{proof}
On a high subspace the scalar is intrinsic in
\eqref{eq:sR}: the column is determined by
\eqref{eq:sidentity} at $m=1$, since its testing factor
$\mathcal B(X)\delta_{\{i\}}\ne0$, and the generic
coordinate is unique. This also proves compatibility
with twists describing the same classical multiplicity
space and coefficient conjugation. On every finite
sum (after a finite normal coefficient extension)
Proposition~\ref{prop:shigh} gives norm at most one
by preservation of $P_F$ and duality of the matrix
units in Lemma~\ref{lem:sorder}. Descend by conjugation;
the consistent operators extend on the dense span of
Lemma~\ref{lem:sdensity} by continuity, as do the
commutations. At other classical points they preserve
locally algebraic and smooth vectors and the Hecke
eigenspaces by multiplicity one. In the decomposition
\cite[(7.5)]{CW} they are scalar by irreducibility
of the Galois, algebraic and smooth factors after
coefficient extension.
\end{proof}

Write $U_{\rm op}=\sum_r U_r X^r$. For any finite set
$F$ of classical points, including low weights and ordinary
points, the scalar series $U_{{\rm op},i}$ form a tuple in
$A_F[[X]]$. Indeed the operators are integral on the whole
lattice and preserve the closed spans defining $H_F$.

\section{Recognition on the remaining classical points}
\label{sec:scont}

\begin{proposition}\label{prop:sall}
On every classical subspace the specialized series
$U_{{\rm op},i}$ is $U_i$ in the fixed bases.
\end{proposition}

\begin{proof}
Only $m=1$ is needed. For each finite $F$ form
\begin{equation}\label{eq:sdefect}
 D_F=\varsigma\mathfrak b_{F,1}
      -w(\mathcal D)_F U_{{\rm op},F}\mathcal B(X)\delta_F
                       \in(P_F[[X]])^{d+1}.
\end{equation}
The columns are integral and compatible with restriction:
use the kernel functor of \S\ref{sec:spacket} and the
single model \eqref{eq:sR}. Lemma~\ref{lem:shigh}
and Proposition~\ref{prop:shigh} give $D_F=0$ for high sets.
For any integral classical plus vector $h$ at $i$,
approximate modulo $\varpi^t$ by $h'$ in a finite high sum
using Lemma~\ref{lem:sdensity}; work in a common finite
extension. For $F$ containing $i$ and that sum,
$(h-h')/\varpi^t\in H_F^+$ by saturation. Every coefficient
of $D_F$ vanishes on $h'$ and hence on $h$ modulo
$\varpi^t$. Let $t\to\infty$ to get $D_{\{i\}}=0$.

At the infinitely many nonzero moments of
Lemma~\ref{lem:stest}, with $J=1$, discard the finite
rank-drop set. The degree-one fibre is one-dimensional.
The test vector with $\delta^{\rm sm}(y,v)\ne0$ gives
$\varsigma b(v)=\delta^{\rm sm}(y,v)(w_iU_{{\rm op},i})_{\rm sp}$.
Apply the nonzero $L_p^{\rm test}$ on that line and
\eqref{eq:srequired} to obtain
$(w_iU_{{\rm op},i})_{\rm sp}=z(x)$.
Bounded denominators and Weierstrass preparation give
$w_iU_{{\rm op},i}=z^S(T_i)$, and Kato's generic rank
makes the cofactor nonzero. This proves recognition
without the rational inequality at low points.
\end{proof}

\begin{remark}
For recognition we did not apply the rational inequality
to an ordinary point. That inequality is used to produce
a bounded operator on the high points. Neither the
arguments on completed cohomology nor the test at the
ordinary point use a residual multiplicity-one theorem.
\end{remark}

\section{An ordinary summand at the first level}
\label{sec:siordinary}

The scalar case has an integral obstruction. A projection
on the rational classical spectrum might preserve the lattice
even when its two parts have identical residual traces.
We first exclude such a splitting in a particular ordinary
space. We use $p$ odd and an integer $N>4$ prime to $p$.
We may enlarge the coefficient integers $\mathcal O$
as necessary.

Use the modular curve of level $\Gamma_1(Np)$ and its
compact degree-one cohomology $H$ with constant coefficients
in $\mathcal O$, in the sense of the smooth proper curve.
For comparison with \cite{CaII} take the
$[\mu_{Np}]$-model over $\mathbf Q$. Over the algebraic
closure this is the marked-point curve by choosing a
primitive root. The Galois actions differ by diamond
operators under this identification, as follows by applying
Galois to that root. In particular a map commuting with
diamonds and Galois in one convention commutes in the other.

Write $T$ for Hecke correspondences acting on cohomology
by the convention giving the usual $q$-expansion action
on differentials. This includes the diamonds and $U_l$
for $l\mid Np$. Write $T^*$ for their transposes under
Poincar\'e duality. The prime on an ordinary projector
removes the trivial character of the $p$-diamond group
$\mathbf F_p^\times$. Let $e'$ be this projector for
$U_p$ and $e^{*'}$ the corresponding one for $U_p^*$.
Thus the two projected lattices are in perfect duality
with the usual Tate twist. We retain all tame level
operators, including those at primes of imprimitive level.
See \cite[\S\S1.4, 2.2]{CaI} and \cite[pp.~25--26]{CaII}
for the Hecke conventions.

\begin{lemma}\label{lem:sione}
Let $\mathfrak n$ be a maximal ideal of the full Hecke
image on $e'H$, with residue characteristic $p$,
where full refers to the commutative algebra generated by
the operators just specified. On $(e'H)_{\mathfrak n}$
an integral idempotent commuting with these operators
and with global Galois is zero or one.
\end{lemma}

\begin{proof}
We first describe the inertia invariants of $e^{*'}H$.
Use the notation
\[
 \Lambda_{\rm wt}=\mathbf Z_p[[1+p\mathbf Z_p]],\qquad
 \mathfrak a=\ker(\Lambda_{\rm wt}\longrightarrow\mathbf Z_p)
\]
in the weight variable, and let $\mathfrak H$ be the
inverse limit of the unstarred cuspidal Hecke algebras
in \cite{CaII}. In this paragraph start with
$\mathbf Z_p$-coefficients. Put $D=D_\infty^{\rm et}$
in that reference. Here $p>2$, $p\nmid N$ and $Np>4$.
We work throughout on the nontrivial $p$-diamond summand.
By \cite[Corollary~1.2.5]{CaII}, after adjoining $\mu_N$
we can identify $D$ with $e'\mathfrak H$ as
Hecke modules, $T^*$ corresponding to multiplication by
$T$. We forget the extra Galois action in that comparison.
Theorem~1.2.6, equation (1.2.5a), of \cite{CaII} identifies
the base change of $D$
to the completed unramified coefficient ring with that
of the inertia invariants of the adjoint ordinary tower.
These base changes can be made together since $p\nmid N$.

For passage to the first level we use the control theorem
for inertia invariants. Specialize at $\mathfrak a$. By
\cite[Corollary~1.2.8, (1.2.6a)]{CaII} with
$r=1$, and by the compatibility of the operators,
we obtain an isomorphism for the Hecke action
\begin{equation}\label{eq:sireg}
  (e^{*'}H)^{I_p}\otimes_{\mathcal O}\mathcal O'
     \simeq
  (e'\mathfrak H/\mathfrak a e'\mathfrak H)
                   \otimes_{\mathbf Z_p}\mathcal O' .
\end{equation}
Here we have restored the coefficient extension and
$\mathcal O'$ may be taken to be the integers of the
completed maximal unramified extension of the coefficient
field. On taking this extension the two Iwasawa coefficient
rings in the comparison specialize to the indicated
coefficient ring. Invariants of finite free lattices commute
with this flat extension. Indeed the rows of all $g-1$
for $g\in I_p$ span a finitely generated submodule of
the dual, so a finite system suffices. The weight parameter
can be inverted under adjunction, which fixes the
augmentation ideal.

The right side of \eqref{eq:sireg} is a regular module
for the algebra acting on it. In fact the images of the
$T$ generate that quotient as an algebra after scalar
extension. To check generation, the algebra on the tower
is topologically generated by the compatible operators,
by finite-level generation and the inverse limit topology.
The displayed quotient before the unramified extension is
finite over $\mathbf Z_p$ by the comparison and freeness
of $D$ in \cite[Theorem~1.2.1]{CaII}, with faithfully
flat descent for the finite unramified extension.
An algebra generated inside this finite module over
$\mathbf Z_p$ is closed. Thus no identification of
an a priori larger abstract Hecke algebra with a
finite-level order is needed. The algebra of operators
on the invariants is a quotient of the one on $e^{*'}H$.
Over a finite local factor with residue field equal to
the coefficient residue field this quotient remains local
after the indicated unramified extension. Indeed modulo
the uniformizer the maximal ideal is nilpotent with scalar
quotient. In general we can split the residue fields by
a finite unramified extension first. The resulting factors
over one original maximal ideal are conjugate, and the
idempotent before extension has conjugate restrictions.
On a local regular module any commuting idempotent is
multiplication by zero or one.

We explain why both pieces of a nontrivial equivariant
splitting would be detected on these invariants.
By \cite[Corollaries~1.2.8 and 1.2.14]{CaII} at $r=1$,
\[
     2\operatorname{rank}(e^{*'}H)^{I_p}
                =\operatorname{rank}e^{*'}H.
\]
After inverting $p$ the global representation on the
compact curve is a direct sum of irreducible
two-dimensional cuspidal representations with
multiplicities, by the classical decomposition.
For the $[\mu_{Np}]$ model the diamond change
can only introduce finite character twists on
diamond eigenspaces. Each constituent has nontrivial
determinant on inertia, since its determinant is a finite
character times the cyclotomic character or its inverse.
Thus every Galois summand has inertia invariants of
dimension at most half its dimension. Additivity and
the displayed total equality force equality on each
summand. This argument uses the characteristic-zero
Galois representations.

Transpose the proposed splitting, extended by zero on
the other local factors, to the adjoint space using
the perfect pairing. The corresponding adjoint local
factor is defined by the same abstract eigenvalues
with $T$ replaced by $T^*$. Both nonzero images in
a nontrivial splitting there would meet the invariants
in positive rank. This contradicts \eqref{eq:sireg}
on that factor and proves the lemma. This conclusion
is independent of switching the names of the two
transpose actions when passing from correspondences
on the curve to endomorphisms of its Jacobian.
Indeed we have proved it on the adjoint side of
\cite{CaII} first and hence on both sides.
\end{proof}

\section{Detecting both summands on the same ordinary factor}
\label{sec:sidetect}

We keep the compact support convention and the tower of
\S\ref{sec:spacket}. To avoid a condition on smooth
representations at tame primes, we use the following
precise form of the assertion about idempotents.

\begin{proposition}\label{prop:sidet}
Suppose the residual representation $W$ of this tower
is absolutely irreducible globally and scalar at $p$.
Let $P$ be an integral continuous idempotent commuting
with $G(\mathbf Q_S)$, Galois and Hecke outside $S$. Suppose it
acts by scalars on each classical subspace
\eqref{eq:salg}. Then these scalars are all equal.
\end{proposition}

\begin{proof}
Suppose two classical subspaces have opposite values
of $P$. Choose one integer $L>4$ prime to $p$, supported
at the tame places of $S$ and divisible by every such
prime, large enough that both have invariants under
the tame $\Gamma_1(L)$ level. As in
\S\ref{sec:spacket} we can add a prime at the outset.
Existence of these tame invariants follows from
the new vector theorem, also for a twist. The two
summands at this tame level are nonzero. Their lattices
are saturated in completed cohomology. Both reductions
are nonzero, since a nonzero vector in either rational
space can be rescaled to have norm one.

\emph{The residual weight.}
Use in this proof the marking convention with a full
basis of $E[p]$ viewed as a map from a fixed two-space
$D$ over $\mathbf F_p$ to $E[p]$. Frame changes are on
the right, and functions are acted on by pullback.
For a prime $l$ outside $S$ take the action by the sum
over cyclic isogenies, with the marking carried forward
and a pullback on cohomology. These are compatible actions
throughout the tower. Write $R$ for the absolutely
irreducible residual representation in the arithmetic
trace convention for these $T_l$. In particular $R$ is
scalar at $p$. To see the convention independently of a
choice of contragredient, the geometric Frobenius
eigenvalues on the marked-point cohomology correspond
to the Hecke roots with sum $T_l$ by Eichler--Shimura.
Thus the arithmetic representation for these traces is
the dual of the residual cohomology representation. If
one uses the opposite correspondence, duality changes
the trace by the determinant and the degree factor.
These changes preserve scalarity and the argument uses
the same convention on both summands.

On each reduction take a simple subrepresentation of
${K_p}=\mathrm{GL}_2(\mathbf Z_p)$ in the simultaneous
residual eigenspace away from $S$. Indeed any nonzero
vector lies at finite $p$-level modulo $\varpi$.
That finite-dimensional space is stable under the good
operators and these act through a local algebra on
the chosen residual part. Its nonzero intersection with
the summand has nonzero socle for this algebra. One
can use full $p$-level for $K_p$-stability. The simple
$K_p$-representation factors through
$\mathrm{GL}_2(\mathbf F_p)$ since the first principal
subgroup is pro-$p$. After extending the residue field
it is
\[
        \sigma=\operatorname{Sym}^r D\otimes\det^s,
   \qquad 0\le r\le p-1,\quad s\bmod p-1
\]
with coefficients understood, by Steinberg's classification
\cite[\S13, Theorem~43]{SteinbergRep} on $\mathrm{SL}_2(\mathbf F_p)$.
Each restricted symmetric power extends to $\mathrm{GL}_2(\mathbf F_p)$;
the cyclic determinant quotient of order $p-1$ gives all its
determinant twists. This includes both endpoint weights.

We make explicit which Hecke system this detects.
On $Y_1(L)$ write $\mathscr V=E[p]^\vee\otimes {\mathbf k}$
for the universal dual torsion system. A $K_p$-map from
$\sigma$ into the reduction at this tame level gives a
class in
\begin{equation}\label{eq:sisym}
  H^1_c\bigl(Y_1(L)_{\overline{\mathbf Q}},
       \operatorname{Sym}^r\mathscr V
                  \otimes(\wedge^2\mathscr V)^s\bigr).
\end{equation}
In fact the image lies in first principal invariants,
which are precisely cohomology of the full frame cover
modulo $p$ with coefficients $\mathbf k$. Pullback identifies
that cohomology with the invariants in the higher tower
by compact support Hochschild--Serre and $H^0_c=0$.
Here reduction of the completed lattice is the direct
limit with residue coefficients by the saturated
description in \S\ref{sec:spacket}. Apply the same
degree-one argument on the frame torsor with the
constant factor $\sigma^\vee$ to get \eqref{eq:sisym}.
In concrete terms a covector in that system is evaluated
on the marked vectors. Transport of the frame under an
isogeny gives pullback on covectors. In particular a
degree-$l$ isogeny contributes $l^s$ from the determinant
by the Weil pairing. Choose $0\le s<p-1$ and remove
this determinant on the geometric curve. The resulting
good traces are those of $R\bar\omega^{-s}$.

This system in symmetric degree $r$ occurs in
characteristic zero after lifting the Hecke eigenvalues.
Indeed for the integral local system
$\operatorname{Sym}^r H^1_{\rm et}(E,\mathbf Z_p)$
the degree-two compact support group has no $p$-torsion.
For $r>0$ its reduction vanishes by duality and full
$\mathrm{SL}_2(\mathbf F_p)$ monodromy at level $L$,
since the dual simple factor has no invariants.
For $r=0$ the degree-two group is a Tate line.
The degree-one compact support group is torsion-free
by vanishing of degree zero with finite coefficients.
These assertions also follow on the complex curve.
Reduction therefore commutes with degree one, and
every maximal ideal of the finite Hecke image there
lifts, since that image is finite flat over the
coefficient integers. The same argument applies
including $T_p$ and all tame Hecke operators. Boundary
systems are excluded by absolute irreducibility.
By Eichler--Shimura the lifted systems come from
cuspidal forms of weight $r+2$ and level dividing $L$,
using both signs. The residual representation of
any such system is $R\bar\omega^{-s}$ by equality of
traces away from the finite set and absolute
irreducibility.

Apply the Deligne and Fontaine alternatives in
\cite[Theorems~2.5 and 2.6]{Ed}. They apply also to
the reduction of a normalized characteristic-zero
eigenform of this weight and prime-to-$p$ level.
The nonordinary alternative is locally irreducible,
so is impossible. At $p=3$, the three possible
weights $2,3,4$ all lie in the stated range of the
two theorems. In the ordinary alternative the
two residual inertia characters are $1,\bar\omega^{r+1}$
and the unramified quotient has arithmetic Frobenius
value $\bar a_p$. Scalarity gives
\begin{equation}\label{eq:siwt}
       r=p-2,\qquad R|_{I_p}=\bar\omega^s\,1_2,
       \qquad \bar a_p=\alpha ,
\end{equation}
where $\alpha$ is the common Frobenius value of
$R\bar\omega^{-s}$ at $p$. Thus the same $s$ occurs
on both sides. At the resulting good system on
symmetric powers the operator $T_p$ has only the
residual eigenvalue $\alpha\ne0$. No semisimplicity
modulo $p$ is required.

\emph{One twist and evaluation on the marked point.}
On the entire tower multiply by the inverse $s$-th
Teichm\"uller power of the determinant component at $p$,
and conjugate $P$ by this integral isometry. In frame
coordinates that component modulo $p$ is the Weil
pairing of the two columns, measured against a fixed
primitive root. It transforms by the determinant
under frame change and by $l$ under a good cyclic
isogeny of degree $l$. This removes the same determinant
from the two $K_p$-types and the factor $l^s$ from both
good systems. The conjugated idempotent $P_0$ still
commutes with all tower actions under consideration.
Indeed on components of the full tower each translation
multiplies this character by a scalar, as does Galois.
For a nonintegral translation this follows also from
the determinant on
$\mathbf Q_{>0}^\times\backslash\mathbf A_f^\times
\simeq\widehat{\mathbf Z}^\times$. Both summands now
contain the indicated type $\operatorname{Sym}^{p-2}D$
with the same good system.

For each of the two embeddings take the image of
$e_1^{p-2}$, with $e_1$ the first column of $D$.
The resulting nonzero class is at level
$\Gamma_1(Lp)$ and is the evaluation of the class
of \eqref{eq:sisym} after untwisting at the marked
point $A$ of order $p$. This follows from the torsor
description by passing to the stabilizer of $e_1$,
again using $H^0_c=0$. The $p$-diamond character is
the nontrivial power $p-2$ in the point convention.
For $r=p-2$ this evaluation satisfies
\begin{equation}\label{eq:siup}
      U_p\,\mathrm{ev}_A=\mathrm{ev}_A\,T_p
                          \quad\text{modulo }\varpi .
\end{equation}
Indeed the correspondence for $T_p$ on the base
has all $p+1$ cyclic isogenies. After pullback to
the marked curve the part with kernel $\langle A\rangle$
gives zero, since evaluation is on the $r$-th power
of the image of $A$ and $r>0$. The other part is
exactly the correspondence taking the marking to
its image, with the same trace. This proves the
identity on cohomology by base change of finite
correspondences in characteristic zero with residue
coefficients. The normalization on the base is
the sum with pullback on the symmetric powers,
which gives the classical $T_p$ on weight $r+2$.
For instance at a complex lattice the $p$ isogenies
of differential one have base differential $1/p$
and the last isogeny of differential $p$ has base
differential $p$, giving the usual $p^{r+1}$ term.

By \eqref{eq:siwt} and \eqref{eq:siup} both classes
are in the ordinary projection with the same residual
$U_p$ eigenvalue. Their good and diamond eigenvalues
agree. For the tame diamonds this follows also from
the residual determinant, since the good prime classes
run through all units modulo $Lp$. Compactly supported
and proper cohomology agree on this non-Eisenstein
part, integrally and on reduction. The two pieces of
$P_0$ on the integral first-level lattice therefore
have nonzero rational images in these residual factors.
Here the operator on the finite-level lattice is the
restriction to level invariants. It commutes with all
level correspondences since pullbacks are inclusions
in the tower and traces there become sums of translates.
It may be extended by zero from the chosen away-from-$S$
factor on that lattice.

\emph{The tame operators.}
We arrange the same residual values at every remaining
prime without any hypothesis on the tame conductor of
$R$. Take a characteristic-zero simultaneous eigenpacket
in each of these two images at level $Lp$, allowing
a finite coefficient extension. Localize first for
the good system, diamonds and $U_p$ just obtained,
and then take a common eigenvector for the commuting
operators in the resulting nonzero rational image.
Put
\[
                         N=L\prod_{l\mid L} l .
\]
At each such $l$ raise the level by $l$ and take
the vector with zero $U_l$ eigenvalue. More explicitly,
for eigenvalue $\beta_l$ use the two degeneracy images
corresponding on differentials to $h(z)$ and $h(lz)$,
and take $h(z)-\beta_l h(lz)$. The latter translate
uses the pullback divided by $l$, which is allowed.
Since $l$ already divides the level, $U_l$ on the
second image is the first and on the first it acts
by $\beta_l$. These images give a nonzero combination
as seen from the first nonzero Fourier term. This
calculation holds also on the other complex summand
by conjugation. Equivalently it can be checked on
complex cohomology and transported to each simultaneous
eigenspace by comparison, since the degeneracy maps
and Hecke operators are defined over the rational
numbers and their eigenvalues are algebraic.
All other eigenvalues, with the inflated diamonds,
are preserved. The two images remain on their
respective sides of $P_0$ since the maps are induced
by tower translations and inclusions.

We have obtained nonzero rational vectors at level
$Np$ in opposite images with a common maximal ideal
of the full ordinary Hecke image. This contradicts
Lemma~\ref{lem:sione} applied to $P_0$ at that ideal.
The proposition follows.
\end{proof}

\section{Transfer at odd primes}
\label{sec:sconclusion}

\begin{proof}[Proof of Theorem~\ref{th:strans}]
Let $u_{ir}$ be the $r$-th coefficient of the series
at $i$ in Proposition~\ref{prop:sall}. Enlarge the initial
coefficient field to define the two points. For a fixed $r$
and $a\in\mathcal O$ form
\[
                   (U_r-a)^{\,t!},\qquad t=1,2,\ldots.
\]
All these operators preserve the completed lattice by
Proposition~\ref{prop:sext}. On any classical subspace
the sequence has limit zero if $u_{ir}-a$ is a nonunit
and one if it is a unit. Indeed the scalar belongs to
some finite extension, and the assertion for a unit
follows from the finite unit groups modulo every power
of the uniformizer. Thus the sequence converges pointwise
on a dense subspace. To see convergence on the whole lattice
write $P_t=(U_r-a)^{t!}$. For a lattice vector $z$ approximate
it by a vector $z'$ in the classical span. The bound one gives
\[
 \|(P_t-P_{t'})z\|\le\max\big\{\|z-z'\|,\|(P_t-P_{t'})z'\|\big\}.
\]
This proves the Cauchy assertion and bounds the limit by one.
The limit is an idempotent by density. On every classical
subspace its scalar is zero or one. It commutes with
Galois, $G(\mathbf Q_S)$ and Hecke outside $S$, so
Proposition~\ref{prop:sidet} applies.
With $a=u_{1r}$ its scalar is zero on the first point.
It is therefore zero also on the second. This gives
$\bar u_{2r}=\bar u_{1r}$. Varying $r$ gives equality of
the two reduced series in the simultaneous bases and
equality of ideals in arbitrary bases. The unit criterion
gives the asserted equivalence. For that equivalence
alone it suffices to take $r=0$ and $a=0$.
\end{proof}

\begin{corollary}\label{cor:threeall}
For odd $p$ suppose the two triples in
Theorem~\ref{th:strans} have the same globally absolutely
irreducible residual representation, with arbitrary
local restriction. Then both coordinates are integral
and their reduced ideals agree in ${\mathbf k}[[X]]$. In
particular a unit at one triple gives a unit at the other.
\end{corollary}

\begin{proof}
In the scalar case use Theorem~\ref{th:strans}.
In the other case use Theorem~\ref{th:hecke} and Corollary~\ref{cor:arbitrarycong} with $n=1$. Their hypothesis is
that the actual restriction be nonscalar and that
$p$ be odd. In that argument the density step uses
characteristic-zero coefficients. After passage to
a common tame level the two traces at all good primes
agree modulo the uniformizer by hypothesis. The common
support convention and the primitive input are the
ones of \eqref{eq:seuler}. Finally the maximal ideal
of the cyclotomic ring is $(\varpi,X)$, so unitness
is detected by the reduced constant term.
\end{proof}

This comparison supplies no unit on its own. The
ordinary period comparison and the lower bound on
the Eisenstein boundary at three are separate
arithmetic questions.

\section{The integral trace and the elliptic orbit of order three}
\label{sec:threepair}

In this section take $p=3$. The question here is whether the presentation of the modular
group requires a denominator at $p=3$ in the passage from
measures to linear forms. We compare two normalizations
explicitly. The distinction matters for a primitive input.

Let $\mathcal O$ be the integers in a finite extension of
$\mathbf Q_3$. Put
\[
 D=\mathrm{PSL}_2(\mathbf Z)=\langle s,u\mid s^2=u^3=1\rangle,
 \qquad t=su,\qquad B=\langle t\rangle .
\]
Use the generators in \cite[\S4.4]{CW}, so $B$ is a cusp
group. Give the relative fundamental class the orientation
with boundary $-[t]$. Let $X$ be a finite $D$-set on which
both cyclic factors act freely. Use the permutation lattice
$M=\mathcal O[X]$ and its dual $M^\vee$ with contragredient
action. Either the delta masses or the point indicators may
be used for a permutation basis. Write $N=1+u+u^2$.

\begin{lemma}\label{lem:threepair}
There are natural descriptions
\[
 \begin{aligned}
 H^1(D,M)&=M/(M^s+M^u),\\
 H^1(D,B;M^\vee)&=\{a\in M^\vee\mid (1+s)a=Na=0\}.
 \end{aligned}
\]
For the first line use an absolute cocycle $b$ with
$b(s)=0$ and $b(u)=(u-1)m$. For the second line use a
relative cocycle $A$ with $A(s)=A(u)=a$. The pairing
on the oriented relative fundamental class is perfect
over $\mathcal O$ and is given by
\begin{equation}\label{eq:threepair}
               (A,b)\longmapsto \langle a,m\rangle .
\end{equation}
In this orientation the expression in the presentation
preceding \cite[Proposition~4.14]{CW} is
\begin{equation}\label{eq:threesix}
       2\langle a,(1-u^2)b(u)\rangle=-6\langle a,m\rangle .
\end{equation}
In particular its division by $-6$ has an integral
interpretation for these coefficients.
\end{lemma}

\begin{proof}
One can arrange $b(s)=0$ by changing $b$ by a coboundary
since $2$ is a unit. On every free $u$-orbit the kernel
of the sum of coefficients is the image of $u-1$ by
successive differences. Hence $\ker N=(u-1)M$ and
$M^u=NM$. A choice of $m$ is unique modulo $M^u$.
The remaining change by a coboundary adds an element of
$M^s$. For relative cohomology use the cone of restriction
to $B$, shifted by $-1$. One can set the degree-zero
component on $B$ to zero by a unique coboundary at
the cochain level. Thus $A(t)=0$. The cocycle equation
and $s^2=1$ give $A(u)=A(s)$, with exactly the two
relations in the statement. Since $M^u=NM$ and
$M^s=(1+s)M$, they say that $a$ annihilates the
denominator of the first line.

This denominator is saturated. Form the bipartite graph
with the $s$- and $u$-orbits as its two sets of vertices
and the elements of $X$ as its edges. The sums of basis
vectors over the orbits generate the image of the
incidence coboundary on vertex functions, orienting
all edges from the first set to the second. One can
kill the entries of an edge function on any spanning
forest by solving successively for the vertex functions
over $\mathcal O$. The remaining values are independent
of the solutions since their differences are constant
on each component. Hence the quotient is free, and
evaluation on it is perfect.

To compute the trace with its scalar, work temporarily
over the fraction field in the normalized bar complex.
The relative cycle
\[
 C=[s\mid u]-\tfrac12[s\mid s]
              -\tfrac13\bigl([u\mid u]+[u\mid u^2]\bigr)
\]
has boundary $-[t]$ since
$\partial[g\mid h]=[h]-[gh]+[g]$. This characterizes
its rational class, as $H_i(D,\mathbf Q)=0$ for $i=1,2$
by the free product description. Evaluate the cup
cochain $[g\mid h]\mapsto\langle A(g),g b(h)\rangle$.
The first term gives $-\langle a,(u-1)m\rangle$,
the second vanishes, and the sum of the two evaluations
inside the parentheses is
\[
       \langle a,(u^2+1-2u)m\rangle=-3\langle a,um\rangle .
\]
The result is \eqref{eq:threepair}. Also
$(1-u^2)(u-1)=N-3$, proving \eqref{eq:threesix}
directly over $\mathcal O$. This computation uses
the plus sign on $N$ in the group ring identity.
The term containing $N$ vanishes in the pairing.
\end{proof}

\begin{corollary}\label{cor:threepair}
On the full modular tower at $3$, the sum of the
ordinary traces of cup products on the smooth curves
at neat levels gives an integral map from degree one
with measure coefficients to the continuous dual of
completed compactly supported degree one, with the
geometric Tate twist. In the effective group convention
it is given by \eqref{eq:threepair} with the stated orientation.
It is compatible with pushforward of measures and
pullback of functions.
\end{corollary}

\begin{proof}
Take the finite frame sets at levels $n$ divisible
by $3$, and divide the frames by the central sign.
At a full level these sets have the form
$\mathrm{GL}_2(\mathbf Z/n)/\{\pm1\}$.
The images of $s,u$ have orders $2,3$ already modulo
$3$ in the effective group, so the orbit condition
holds. Equivalently one can take the central invariants
on functions and the dual projection to coinvariants
on masses. This identification uses only the unit $2$.

For each transitive set, let $D_0$ be a stabilizer.
It is torsion free since any finite order element of
a free product of finite groups is conjugate into
a factor. Shapiro identifies the relative group with
the cohomology of the covering surface relative to its
cusps. To fix the normalization, transfer the chain $C$
to $D_0$. Each orbit of $t$ on the sheets contributes
one peripheral loop, since the successive lifted paths
around the base cusp concatenate to the loop of
the corresponding cusp width. Consequently the boundary
is the sum of the oriented peripheral loops with
coefficient one. This is the relative fundamental
class of the cover, as $H_2(D_0,\mathbf Q)=0$.
Evaluation with the permutation pairing sums over
all sheets, which is the evaluation on this transferred
chain. Thus there is no division by the degree of
the cover. The result holds on the union of components
by summing traces. Equality over the fraction field
gives equality on the integral lattices by the lemma.

Under refinement of level the map on masses adds
coefficients in a fibre, and the map on functions
is precomposition. These maps are adjoint and
equivariant. In \eqref{eq:threepair} one may push
$m$ forward itself since the map commutes with
$u-1$. For a cocycle with values in the inverse
limit of the mass lattices, the scalar on any
finite-level compactly supported class is therefore
well defined. The resulting functional has norm
at most one and extends to the completion. The same
construction with finite coefficients follows from
the orbit and graph descriptions, which commute with
reduction. Comparison with the finite-level
\'etale cup product gives the trace in $\mathcal O(-1)$.
Twisting the measure by two gives values in
$\mathcal O(1)$ as required.
\end{proof}

The assertion concerns the geometric trace. To use a
factorization stated with an algebraic group pairing one
must compare its normalization with the finite-level
trace in the reciprocity formula. In particular an
integral isomorphism at three cannot be inferred from
an isomorphism up to $6$-torsion alone.

\proofpart{III}{Strict determinants and Hecke operators}
The strict local condition and the Dirichlet factor give the two
Fitting generators in the boundary estimate. We work on the
plus and minus lines with coordinates $X,Y$, and recover the
cyclotomic line at $Y=0$.

\section{Boundary norms at characters of high order}
\label{sec:ftnorm}

Write $v(p)=1$ and $|x|=p^{-v(x)}$ on $\mathbf C_p$.
Use $Z=z-1$ on the open disc $|z-1|<1$.
Write $\mathscr B$ for the ring of power series over
$\mathbf C_p$ with bounded coefficients, and put
\[
 \|f\|_r=\max_i |f_i| r^i,\qquad
 \|f\|=\sup_i |f_i|,\qquad
 f=\sum_{i\ge0} f_i Z^i,\quad 0<r<1 .
\]
The second norm is the limit of the first and is
multiplicative. We use both $f(\zeta-1)$ and the
notation $f[\zeta]$ for evaluation at a $p$-power
root of unity $\zeta$. Put $M=\mu_{p^\infty}$,
$M_n=\mu_{p^n}$ and $d_n=p^{n-1}(p-1)$ for $n\ge1$.

\begin{lemma}\label{lem:ftnorm}
Let $f_1,\ldots,f_s\in\mathscr B$ be nonzero.
There are levels $n\to\infty$ and primitive
$\zeta_n\in M_n$ for which
\[
             |f_i[\zeta_n]|\longrightarrow\|f_i\|
                        \qquad (1\le i\le s).
\]
One may avoid any sets of $o(d_n)$ primitive roots
at level $n$. In particular the coefficient supremum
can be tested outside the zeros of any finite list of
nonzero bounded series. The supremum need not be attained
by a coefficient.
\end{lemma}

\begin{proof}
By multiplicativity and the individual upper bounds it
suffices to treat the product $f$. Removing a power of
$Z$ does not affect the assertion since
$v(\zeta-1)=1/d_n$ for a primitive root of order $p^n$.
Suppose $f(0)\ne0$. For $r$ in the value group,
Weierstrass preparation on $|Z|\le r$ gives
\[
        |f(0)|=\|f\|_r\prod_{|\alpha|\le r}
                              \frac{|\alpha|}{r},
\]
where the zeros are counted with multiplicities.
Indeed a unit on the closed disc has constant absolute
value and each displayed linear factor has norm $r$.
Letting $r$ increase to one gives
\[
             \sum_\alpha v(\alpha)
                   =\log_p\big(\|f\|/|f(0)|\big)<\infty
\]
by monotone convergence. In particular, if $b_n$ counts
the zeros of valuation $1/d_n$, then
$\sum_n b_n/d_n<\infty$. There are infinitely many
levels along which $n b_n/d_n\to0$, by divergence of
the harmonic series.

Put $r_n=p^{-1/d_n}$. At each of these levels, for
each zero $\alpha$ of modulus $r_n$ remove one primitive
root $\zeta_\alpha$ minimizing $|\zeta-1-\alpha|$.
For another primitive root $\zeta$ one has
\[
       v(\zeta-1-\alpha)\le v(\zeta-\zeta_\alpha).
\]
The sum of the right hand side over all other roots in
$M_n$ is $n$, by differentiating $T^{p^n}-1$.
For a remaining primitive root the deficit
$\log_p(\|f\|_{r_n}/|f[\zeta]|)$ is the sum of
$v(\zeta-1-\alpha)-1/d_n$ over the zeros on this
circle. Zeros strictly inside the circle contribute
zero. Thus the total deficit is at most $n b_n$.
After the additional allowed exclusions there are
$d_n-o(d_n)$ roots left. The minimum deficit tends
to zero, as required. Finally the zeros among primitive
roots have cardinality at most $b_n=o(d_n)$ at every
level, including levels outside the chosen subsequence.
\end{proof}

\begin{remark}\label{rem:ftnorm}
In particular, if $f,g\in\mathscr B$ and
$|f[\zeta]|\le C|g[\zeta]|$ outside those exclusions
at every sufficiently high level, then
$\|f\|\le C\|g\|$. This argument uses all sufficiently
high levels for the inequality. For nondiscrete
coefficients the subsequence in Lemma~\ref{lem:ftnorm}
cannot simply be prescribed by the application.
\end{remark}

\section{A square presentation with a strict local trivialization}
\label{sec:ftstrict}

Here $\mathcal O$ is the ring of integers of a finite
extension of $\mathbf Q_p$, $p$ odd. Use
$A=\mathcal O[[X]]$ or $\mathcal O[[X,Y]]$.
Let $L$ be $\mathbf Q$ or an imaginary quadratic
field $K$ in which $p$ splits, and let $v$ be one
place over $p$. Write $G=G_{L,S}$, where the finite
support contains all places above $p$, the infinite
places and at least one finite place other than $v$.
Let $V$ be finite free over $A$ with continuous
$A$-linear action of $G$. Over $\mathbf Q$ suppose
complex conjugation acts by $-1$ on $V$.
Use the following conventions:
\begin{align*}
 A^*&=\operatorname{Hom}_{\rm cont}
                    (A,\mathbf Q_p/\mathbf Z_p),
       & (a\phi)(x)&=\phi(ax),\\
 M&=V\otimes_A A^*,&
 C&=\operatorname{fib}\big(R\Gamma(G,V)
                               \longrightarrow R\Gamma(L_v,V)\big).
\end{align*}
The action on $M$ is on $V$. We use continuous
cochains and Pontryagin duals with transposed scalar
action throughout. Write $C_{\rm d}$ for the fibre with
discrete coefficient $M$ and put
\[
 \mathscr X(V)=H^1(C_{\rm d})^*,\qquad
 X_{\rm ur}(V)=
 \ker\big(H^1(G,M)\longrightarrow H^1(I_v,M)\big)^* .
\]
Here $I_v$ is inertia in the absolute local group.

We use the usual finiteness and perfect base change for
global and local Galois cochains over these Iwasawa
algebras, including the complexes with finite quotient
coefficients. More explicitly, the compact complexes
are perfect and their derived tensors with finite
$A$-modules compute cochains with the corresponding
tensor coefficients. We also use local Tate duality,
Poitou--Tate and the Euler characteristic formulas
for finite modules, with the archimedean terms in
Poitou--Tate taken in Tate cohomology.

\begin{proposition}\label{prop:ftsquare}
There is a finite free model
\[
              C\simeq [\,A^r\xrightarrow{P}A^r\,]
                    \qquad\text{in degrees }1,2.
\]
Consequently $\mathscr X(V)\simeq\operatorname{coker}P^t$
and $\operatorname{Fitt}_{A,0}\mathscr X(V)=(\det P)$.
If $\mathscr X(V)$ is torsion, then
\[
         H^1(G,M)\longrightarrow H^1(L_v,M)
                               \quad\text{is surjective}.
\]
\end{proposition}

\begin{proof}
Reduce a minimal finite free model of the fibre modulo
the maximal ideal, writing $W$ for the reduction of $V$.
Degree zero of the fibre vanishes by injectivity of
restriction on invariants. For degree three, the last
part of Poitou--Tate gives exactness at the middle of
\[
 H^2(G,W)\longrightarrow\bigoplus_{s\in S_f} H^2(L_s,W)
                 \longrightarrow H^0(G,W^\vee(1))^* .
\]
Here $W^\vee(1)$ denotes the finite Tate dual.
The map to the last term from any one summand is
surjective, being dual to restriction on invariants.
Prescribe an arbitrary class at $v$ and cancel its
image using a different finite place in $S$. It
follows that the projection of global degree two
onto the $v$ summand is surjective. Higher terms
vanish by $p$-cohomological dimension. If $W$ has
dimension $d$ over the residue field, the global
Euler characteristic is $-d$ in both cases, by
oddness over $\mathbf Q$ and the single complex
place over $K$. The local one is $-d$ since
$L_v=\mathbf Q_p$. Thus the two remaining free
terms have equal ranks by minimality.

The discrete fibre is computed by tensoring this
model with $A^*$. Indeed $A^*$ is a filtered union of
the duals of the finite quotients by powers of the
maximal ideal. Continuous cochains into discrete
modules commute with this union by compactness.
Dualizing termwise gives $P^t$ in degrees $-2,-1$
by compact biduality. This proves the presentation.
If its cokernel is torsion then $\det P\ne0$, so
$P^t$ is injective. This says $H^2(C_{\rm d})=0$.
The asserted surjectivity follows from the fibre
sequence.
\end{proof}

\begin{theorem}[Cancellation at a local coincidence]\label{th:ftcancel}
Suppose $H^0(G,M)=0$ and $(M^{I_v})^*$ is torsion over
$A$. If $X_{\rm ur}(V)$ is torsion, then
\begin{equation}\label{eq:ftfit}
       \operatorname{Fitt}_{A,0}\mathscr X(V)
               =\operatorname{char}_A X_{\rm ur}(V).
\end{equation}
This holds even at height-one primes in the support
of $(M^{I_v})^*$.
\end{theorem}

\begin{proof}
Write $B=M^{I_v}$ and let $\phi$ be arithmetic
Frobenius on $B$. The dual $B^*$ is finite over $A$
as a quotient of a finite free module. With $S_0$
the kernel of localization from $H^1(G,M)$ to
$H^1(L_v,M)$, the fibre and inflation--restriction
give
\begin{align*}
 0&\longrightarrow B^{\phi=1}\longrightarrow H^1(C_{\rm d})
                           \longrightarrow S_0\longrightarrow0,\\
 0&\longrightarrow S_0\longrightarrow X_{\rm ur}(V)^*
                           \longrightarrow B/(\phi-1)B .
\end{align*}
For the last term we used continuous cohomology of
the procyclic residue group on a discrete $p$-primary
module. These sequences already imply torsion of
$\mathscr X(V)$ by the two torsion assumptions.
Proposition~\ref{prop:ftsquare} now gives surjectivity
at the right of the second sequence. In fact every
unramified local class has a global lift, which
automatically belongs to the displayed kernel on
inertia.

On dualizing and localizing at any height-one prime,
the two outer corrections are the cokernel and the
kernel of the same endomorphism $(\phi-1)^*$ of a
finite-length module. They have equal length.
Consequently $\mathscr X(V)$ and $X_{\rm ur}(V)$
have the same characteristic ideal. The zeroth
Fitting ideal of $\mathscr X(V)$ is principal by
Proposition~\ref{prop:ftsquare}, and its generator
has exactly those valuations by Smith reduction.
This proves \eqref{eq:ftfit} as an equality of ideals.
\end{proof}

\begin{lemma}[Evaluation on strict cocycles]\label{lem:ftstrict}
Let $A'$ be a commutative $A$-algebra and $N$ a
finite $A'$-module. Suppose a cocycle
$z:G\to V\otimes_A N$ vanishes identically on the
local group at $v$. Suppose its coordinates on all
group elements generate $N$ over $A'$ and that it
is continuous into $V\otimes_A N_f$ for a finite
$A$-submodule $N_f\subseteq N$ with the maximal-ideal
topology of $A$. Then
\[
                  \mathscr X(V)\otimes_A A'
                                    \twoheadrightarrow N .
\]
Local invariants need not vanish.
\end{lemma}

\begin{proof}
A discrete fibre cocycle is a pair $(b,m)$ with
$b|_{G_{L_v}}=dm$. Subtracting $(dm,m)$ gives its
unique representative with zero second coordinate,
since boundaries have the form $(dx,x)$. For
$\ell\in N_f^*$ the assignment
$n\mapsto(a\mapsto\ell(an))$ is a continuous
$A$-linear map $N_f\to A^*$ with discrete target.
It kills a power of the maximal ideal times $N_f$.
Applying it to $z$ with the zero trivialization
gives a map $N_f^*\to H^1(C_{\rm d})$.
Dualize it to $\mathscr X(V)\to N_f$. Evaluation of
the unique representative at a group element, in
one coordinate and then at $1\in A$, is an element
of $\mathscr X(V)$ whose image is the corresponding
coordinate of $z$. Extending scalars and mapping
$N_f\otimes_A A'\to N$ proves the assertion.
\end{proof}

\subsection{The Dirichlet generator at all primes}
\label{sub:ftdir}

Put $\epsilon=\chi_{\rm cyc}$, $\omega$ its Teichm\"uller
part, and $\Psi=\epsilon/\omega$. Use geometric
reciprocity, so principal units map by $\Psi$ to
themselves. Let $\xi$ be a finite even Galois character
of $\mathbf Q$ with values in $\mathcal O^\times$.
Let $\Sigma$ be a nonempty finite set of rational
primes away from $p$, containing every ramified prime
of $\xi$ away from $p$. Let $A_+=\mathcal O[[\Gamma]]$,
$\Gamma=1+p\mathbf Z_p$, $[\gamma]=1+X$ for
$\gamma=1+p$. For $A=A_+$ or $A_+[[Y]]$ put
\[
           \kappa=\epsilon\xi[\Psi]^{-2},\qquad
           Q_\Sigma=\left.G^{\Sigma\cup\{p\}}_\xi
                        \right|_{[\gamma]\mapsto[\gamma]^2}.
\]
The notation for $G$ uses the Dirichlet character
corresponding to $\xi$ as in \cite[\S\S2.1--2.2,
3.4.3]{SU}. In particular its character on integers
has value $\xi(\operatorname{Fr}_{l,\rm geom})$ at
an unramified prime $l\ne p$. Take the global support
to be $\Sigma$ together with $p$ and infinity.

\begin{proposition}\label{prop:ftdir}
Under the cochain hypotheses of
Proposition~\ref{prop:ftsquare},
\begin{equation}\label{eq:ftdir}
      \operatorname{Fitt}_{A,0}
          \mathscr X_{\mathbf Q}(A(\kappa))=(Q_\Sigma).
\end{equation}
In particular this equality imposes no condition
on the restriction of the finite part to tame
inertia at $p$.
\end{proposition}

\begin{proof}
First take $A=A_+$. Apply the Dirichlet case of
Mazur--Wiles in \cite[Theorem~3.22, pp.~47--48]{SU}
with the lattice $\mathcal O(\epsilon\xi)$, positive
subspace zero and the set $\Sigma\cup\{p\}$. The
character $\xi$ is even, the coefficient field is
finite and contains its values, and $p$ is odd.
By \cite[\S3.1.3 and Proposition~3.4, pp.~20--21,
24--25]{SU} the discrete group there uses restriction
to inertia at $p$ and the inverse tautological
twist. Its dual uses transposed scalar action.
Indeed evaluation at $1$ identifies
$\operatorname{Hom}_A(N,A^*)$ with $N^*$ for
a discrete module of this kind, with inverse
$\ell\mapsto(n\mapsto (a\mapsto \ell(an)))$.
The automorphism $[\gamma]\mapsto[\gamma]^2$
thus gives
$\operatorname{char} X_{\rm ur}(A(\kappa))=(Q_\Sigma)$.
For the trivial character the nonempty set
$\Sigma$ makes $H^{\Sigma\cup\{p\}}_1=1$ on p.~44
of \cite{SU}.
In general evaluate at a positive even weight greater
than one with finite twist of larger $p$-conductor
than $\xi$. The resulting even character is ramified
at $p$. Its negative critical value is nonzero by
the primitive functional equation and absolute
convergence on the other side. The displayed tame
deletions on p.~44 are nonzero there. Thus $Q_\Sigma$
is nonzero and the module is torsion.

Complex conjugation acts by $-1$, so global discrete
invariants vanish. Inertia contains an element $g$
with $\Psi(g)=\gamma$ and the dual of its invariant
module is killed by the nonzero series
$\epsilon(g)\xi(g)[\gamma]^{-2}-1$. Hence the
inertia-invariant dual is torsion. Apply
Theorem~\ref{th:ftcancel}. Finally the compact
square presentation extends to $A_+[[Y]]$ by flat
base change. This follows also by first reducing
modulo powers of $Y$ and of the maximal ideal
of $A_+$, then passing to the inverse limit of
the finite coefficient complexes. Its transpose
presents the new discrete dual, so Fitting base
change gives \eqref{eq:ftdir}.
\end{proof}

Here is an explicit comparison with the classical
boundary scalar. Write $\omega_{\mathbf Z}$ for
the usual Teichm\"uller character on integers. Suppose
the Dirichlet character of $\xi$ on integers is
$\chi_N^{-1}\omega_{\mathbf Z}^{\,2e-d_0}$,
where $\chi_N$ is primitive of conductor $N_\chi$
prime to $p$. In particular its parity is that of
$d_0$. The integer $e$ here indexes a tame branch.
Take $m>4$ divisible by $2(p-1)$, put $d=m-2$,
let $N$ be a power of $p$ and take $m$ divisible
by $N$. Choose a finite-order character $\psi_0$
of $\Gamma$, set $\psi=\psi_0^N$ and use
$\psi$ on integers via the principal part. Set
\[
  \nu=\omega_{\mathbf Z}^{\,1+e}\psi,\qquad
  \vartheta=\omega_{\mathbf Z}^{-d_0}\nu^2,\qquad
  \Theta=\chi_N^{-1}\vartheta .
\]
Take the order sufficiently high that $\vartheta$
has conductor $p^n$ with $n\ge2$. Define
\[
 \mathfrak g(\chi)=\sum_{a\bmod f_\chi}\chi(a)\exp(2\pi i a/f_\chi)
\]
at primitive conductor,
using $1$ at conductor one. Put
\begin{align}
 Q_{\rm bd}
 &=\frac{\Gamma(d)}{(2\pi i)^d}\,
     \chi_N(p)^{-n}p^{n(d-1)}\mathfrak g(\vartheta)
       L(d,\Theta^{-1})\,
          \prod_{\substack{l\in\Sigma\\ l\nmid N_\chi}}
                    (1-\Theta^{-1}(l)l^{-d}).
                         \label{eq:ftbd}
\end{align}
This definition fixes the ramified multiplier used
for the boundary. In an automorphic application
the occurrence of this particular scalar in the
boundary computation has to be verified separately.

\begin{lemma}\label{lem:ftbd}
At $1+X=\gamma^{-1}\psi_0(\gamma)^N\gamma^{m/2}$
one has
\[
   Q_\Sigma(X)=2N_\chi^{d-1}\vartheta(N_\chi)
                 \mathfrak g(\chi_N^{-1})\,Q_{\rm bd}
                       \ne0 .
\]
The multiplier of $Q_{\rm bd}$ is a $p$-unit.
At fixed $m$ it is a constant times a power by
an element of $\mathbf Z_p$ of $\psi_0(\gamma)$.
\end{lemma}

\begin{proof}
After the square map the argument is
$\gamma^d\psi(\gamma)^2$. On p.~44 of \cite{SU}
the character on $\Gamma$ defining the finite
twist takes the inverse finite value. Thus its
value on geometric Frobenius at $l\ne p$ is
$\psi(l)^2$, since the principal part of geometric
Frobenius is $\langle l\rangle^{-1}$. The Galois
$\omega^d$ on ideals contributes
$\omega_{\mathbf Z}^{-d}$ by \cite[\S2.2.4]{SU}.
As $d\equiv-2\bmod p-1$, the resulting character
is $\Theta$. The interpolated value is therefore
\[
      L(1-d,\Theta)
          \prod_{\substack{l\in\Sigma\\l\nmid N_\chi}}
                    (1-\Theta^{-1}(l)l^{-d}).
\]
The primitive character $\Theta$ is even. The Fourier
expansion
\[
B_d(x)=-d!(2\pi i)^{-d}
 \sum_{k\ne0}\exp(2\pi i kx)k^{-d}
\]
in the generalized Bernoulli formula for
$L(1-d,\Theta)$ gives
\[
       2\frac{\Gamma(d)}{(2\pi i)^d}
        (N_\chi p^n)^{d-1}\mathfrak g(\Theta)
                       L(d,\Theta^{-1}).
\]
Here the two signs contribute equally, and the finite
Fourier transform contributes $\Theta^{-1}(k)$.
By the Chinese remainder theorem
\[
 \mathfrak g(\Theta)=\chi_N(p)^{-n}\vartheta(N_\chi)
              \mathfrak g(\chi_N^{-1})\mathfrak g(\vartheta).
\]
This proves the equality, read after the usual
algebraic identification. The value is nonzero
since $d>1$. The tame Gauss sum is a $p$-unit
by the product formula with its inverse character.
Only $\psi_0(\langle N_\chi\rangle)^{2N}$ varies
in the multiplier, which proves the last assertion.
\end{proof}

\section{An operator with prescribed eigenvalue}
\label{sec:fthecke}

We give a congruence argument over a complete base,
including completions in codimension two.
Take $A=\mathcal O[[X,Y]]$ as in
\S\ref{sec:ftstrict}, and take $K$ as there.
Use one rational support containing all ramification,
including that of $K$, and its inverse image over $K$.
Write $G=G_{K,S}$ and
$G_{\mathbf Q,S}=G\rtimes\langle c\rangle$, with $c$
complex conjugation. Its decomposition group at $p$
is identified with the one at $v$ in $G$. Fix
continuous $A$-representations
\[
        \sigma_0=\mathsf a'\oplus\rho\oplus\mathsf a,
 \quad \dim\rho=2,\quad
 \mathsf a'=\epsilon(\mathsf a^c)^{-1},\qquad
 V=\rho\mathsf a^{-1}.
\]
The two outer representations are characters and
$\mathsf a^c(g)=\mathsf a(cgc)$. Assume
$\mathsf a'/\mathsf a$ extends to the odd character
$\kappa$ over $\mathbf Q$. Suppose the middle block
admits a perfect bilinear pairing over $A$ for which
the adjoint of $\rho(g)$ is
$\epsilon(g)\rho(cg^{-1}c)$. Use the strict
presentations of Proposition~\ref{prop:ftsquare} and
write
\[
       (\Delta)=\operatorname{Fitt}_{A,0}\mathscr X_K(V),
 \qquad (Q)=\operatorname{Fitt}_{A,0}
                    \mathscr X_{\mathbf Q}(A(\kappa)).
\]
The notation allows the zero ideal.

Let $\mathbb T$ be a commutative $A$-algebra with
an $A$-character $\lambda:\mathbb T\to A$ and a
quotient $\mathbb T\to R_0$ finite and torsion-free
over $A$. In the application $R_0$ is the image on
the cuspidal module. Write
\[
    J=\lambda(\ker(\mathbb T\to R_0)),\qquad
    I_0=\operatorname{im}(\ker\lambda\to R_0).
\]
Then $R_0/I_0=A/J$. For a prime $\mathfrak p$
of $A$ containing $J$, put
$A'=\widehat{A_{\mathfrak p}}$. Keep the unique
local factor $R$ of $R_0\otimes_A A'$ on which the
quotient by $I_0$ is nonzero, and put $I=I_0R$.
Indeed the quotient $A'/JA'$ is local and the
finite algebra over $A'$ splits into complete
local factors. Thus
\[
              R/I=A'/JA'.
\]
The algebra $R$ is finite torsion-free over $A'$,
by flat base change from an embedding into a finite
free module. Write $k'$ for the common residue field
of $R,A'$.

\begin{theorem}\label{th:ftoperator}
Use the above data at $\mathfrak p$. Assume the following.
\begin{enumerate}
\item[(i)] The generic algebra of $R$ is a product of
fields. On each factor, over its algebraic closure,
there is a semisimple four-dimensional representation
$\sigma$ of $G$, with a nondegenerate symmetric
pairing such that
\[
                \sigma(g)^*=\epsilon(g)\sigma(cg^{-1}c).
\]
The tuple of traces belongs to $R$, agrees with that
of $\sigma_0$ modulo $I$ and comes from a continuous
function $G\to R_0$ in the maximal-ideal topology
of $A$. If $3$ is not invertible in $R$, assume the
same integrality and congruence of all characteristic
coefficients on group elements.
\item[(ii)] Over $k'$ the three global blocks of
$\sigma_0$ are absolutely irreducible and pairwise
distinct. On inertia at $v$ the last character is
distinct from every simple constituent of the other
two blocks after scalar extension.
\item[(iii)] On every generic factor there is a nonzero
vector on which inertia at $v$ acts by $\mathsf a$.
No global stable line on that factor has that
inertia character.
\end{enumerate}
Then
\begin{equation}\label{eq:ftop}
                       \Delta Q\in J_{\mathfrak p}.
\end{equation}
In particular, if the hypotheses hold at the maximal
ideal of $A$, there is a single
$T\in\ker(\mathbb T\to R_0)$ with
$\lambda(T)=\Delta Q$. It acts by zero on any
cuspidal module with action through $R_0$.
The same conclusion holds
trivially for $J=A$.
\end{theorem}

\begin{proof}
Let $\mathcal S$ be the image of $R[G]$ in the
product of generic endomorphism rings. We give the
details needed to use this algebra over a base of
dimension greater than one.

\smallskip\noindent
\emph{Finiteness and reduction.}
The global trace-algebra argument of Lemma~\ref{lem:threetrace} below
embeds $\mathcal S$ into a finite free $R$-module by trace coordinates.
It also gives the surjective evaluation on the prescribed three-block
sum modulo $I$, preserving traces, and shows that every characteristic
polynomial belongs to $R[Z]$ and reduces to the polynomial on that sum.
In particular the characteristic polynomial assertion holds even at $p=3$
under the distinct-block hypothesis. We retain the explicit hypotheses
of the theorem.

\smallskip\noindent
\emph{Idempotents and corners.}
The adjoint preserves $\mathcal S$ by (i), and on the
prescribed quotient it exchanges the outer blocks
and preserves the middle block. This follows from
the group formula, the middle pairing and
$\mathsf a'=\epsilon(\mathsf a^c)^{-1}$.
Lift the last block projector to $T_0\in\mathcal S$.
Use the clusters of $(T_0-T_0^*)/2$ at
$-1/2,0,1/2$. Their characteristic factors are
coprime modulo the maximal ideal for every odd $p$.
Hensel factorization and the Chinese remainder
projectors give orthogonal idempotents
$e_1,e_m,e_4$ of generic ranks $1,2,1$. They evaluate
to the specified projectors, since the element on
the prescribed sum acts by the exact scalars there.
As negation exchanges the two outer factors,
$e_1^*=e_4$. Split $e_m$ in its corner by lifting
a middle diagonal matrix unit and projecting to its
simple root near one. This gives $e_2,e_3$ of rank
one, evaluating to the indicated matrix units.

Choose bases on the four generic lines. Let $S_{ij}$
be the scalar entries of $e_i\mathcal S e_j$ in
the product of algebraically closed fields. We
have $S_{ii}=R$ by the trace. Lift the two opposite
middle matrix units in their corners. The trace of
their product is one modulo $I$, so rescale one
by its inverse to obtain inverse transports between
the two middle lines. Choosing bases compatibly gives
$S_{23}=S_{32}=R$ and the middle entries evaluate
by reduction of their scalars. For different global
blocks $S_{ij}S_{ji}\subset I$ by taking the trace
of their products. Write
\[
 B=S_{24}=S_{34},\qquad D_1=S_{14},\qquad
 C_1=S_{21}=S_{31},\qquad E_1=S_{12}=S_{13}.
\]
These modules are finite, with
$C_1 E_1\subset I$, $C_1D_1\subset B$ and
$E_1 B\subset D_1$. The adjoint fixes $D_1$
pointwise. Indeed the outer lines are orthogonal
to the middle, and the symmetric pairing on them
has matrix $\left(\begin{smallmatrix}0&a\\a&0\end{smallmatrix}\right)$
with $a\ne0$ in each factor.

\smallskip\noindent
\emph{A local splitting.}
Choose an element of the inertia group algebra
which acts by one on the last residual character
and by zero on each other simple constituent.
The image on the residual modules is a
finite-dimensional algebra. Modulo its radical
the simple factor of the last character is separate
by (ii), so one may lift its central idempotent.
This argument only requires nilpotent action on
the other residual blocks. Lift the element over
$R$ and project to the simple cluster at one.
The resulting idempotent $e$ evaluates to the
last projector over $R/I$. Indeed its value on
the complement reduces to zero and is idempotent.
In each generic factor its image is the full
$\mathsf a$-eigenspace on inertia. The eigenvector
in (iii) gives an eigenvalue of the lifted element
in $R$ reducing to one, so belongs to the simple
cluster. Normality of inertia and invariance of
$\mathsf a$ under local conjugation give stability
of this line under the whole decomposition group.
Its local character is
$\operatorname{tr}(e\sigma(g))\equiv\mathsf a(g)\bmod I$.

\smallskip\noindent
\emph{The two extensions.}
Use the last column
\[
             \mathcal S e_4=D_1\oplus B^{\oplus2}\oplus R .
\]
Its last coordinate after reduction by $I$ is
a quotient of character $\mathsf a$, by the
products of opposite corners. In its kernel kill
the first coordinate and its images, or kill the
middle coordinates and their images. The two
resulting kernels are $\rho\otimes B^\flat$ and
$\mathsf a'\otimes D^\flat$, with
\[
      B^\flat=B/(IB+C_1D_1),\qquad
      D^\flat=D_1/(ID_1+E_1B).
\]
These formulas follow by corner multiplication.
Dividing the extension columns of $\sigma(g)$ by
$\mathsf a(g)$ gives cocycles in $V\otimes B^\flat$
and $\kappa\otimes D^\flat$ over $G$. Their
coordinates span over $A'$, because the group
images span $\mathcal S$ over $R$ and $R/I=A'/JA'$.

Before changing the last section the outer cocycle
$d(g)=\sigma(g)_{14}/\mathsf a(g)$ in its quotient
satisfies
\[
                d(g)=\kappa(g)d(cg^{-1}c)=-d(cgc).
\]
The first equality follows by taking the adjoint
in the corner $D_1$ and the second by the cocycle
law. Since $\kappa(c)=-1$, setting $d(c)=0$
extends it to $G_{\mathbf Q,S}$. Project the old
last vector by $e$ in the column. Its last entry
is one modulo $I$, and it is a local eigenlift on
every generic factor, hence in the torsion-free
column. The induced change of section makes the
cocycles strict. For the descended class use the
same coboundary on $G_{\mathbf Q,S}$.

These changes preserve spanning. If the old section
is changed by $u$ in a kernel, the value of $e_4-1$
on the new section is $-u$. As this operator comes
from the group algebra and annihilates the last
quotient, the coordinates of $u$ belong to the span
of the new extension columns. The old coordinates
therefore lie in that span as well.

For continuity in Lemma~\ref{lem:ftstrict}, take
in $R_0^t$ the $A$-span of the continuous tuples
lifting the trace coordinates of $\sigma(g)$.
It is a finite $A$-module and has its induced
topology by Artin--Rees. Its image in $R^t$ lands
in the displayed copy of $\mathcal S$, so mapping
to the corners and their quotients gives continuous
functions into finite $A$-submodules. Here a linear
map between finite $A$-modules is continuous. Include
the finitely many section corrections and use the
original continuous matrices and scalar characters
over $A$ for their coboundaries. The descended
formula is continuous on the two cosets separately.
This verifies continuity without treating $A'$ as
a profinite ring. Lemma~\ref{lem:ftstrict} gives
\[
       \mathscr X_K(V)\otimes_A A'\twoheadrightarrow B^\flat,
 \qquad \mathscr X_{\mathbf Q}(A(\kappa))\otimes_A A'
                                      \twoheadrightarrow D^\flat .
\]

\smallskip\noindent
\emph{Simultaneous relations.}
Use lists of generators $\mathbf b,\mathbf d$ of
$B,D_1$ over $R$. On their quotient images over
$R/I$, take any two square arrays of relation rows,
lifting them to $P_1,P_2$ over $R$. We can write
\[
 P_1\mathbf b=I_1\mathbf b+H_1\mathbf d,\qquad
 P_2\mathbf d=I_2\mathbf d+H_2\mathbf b
\]
with entries of $I_i$ in $I$ and entries of
$H_1,H_2$ in $C_1,E_1$. In
\[
          \det\begin{pmatrix}
             P_1-I_1&-H_1\\ -H_2&P_2-I_2
          \end{pmatrix}
\]
each mixed term has the same number of entries
from each off-diagonal block. Since $C_1 E_1\subset I$,
the determinant lies in $R$ and reduces to
$\det(P_1)\det(P_2)$ modulo $I$. It vanishes on
each generic factor. Otherwise the two generator
lists would both vanish there, making the global
last line stable. Such a line would be the local
line above, since $\operatorname{tr}(e e_4)$ is a
unit by evaluation, and $e$ acts on a stable line
by zero or one. This contradicts (iii).
Hence the determinant is zero in $R$. The argument
allows an empty list, with determinant one.

All products of these relation minors vanish in $R/I$.
By Fitting base change and the two surjections,
the image of $\Delta Q$ in $A'/JA'$ vanishes.
Faithfully flat descent from $A'$ to $A_{\mathfrak p}$
proves \eqref{eq:ftop}. At the maximal ideal this
is membership in $J$ itself, which gives $T$ by
the definition of $J$.
\end{proof}

\section{The character exclusion and the split variables}
\label{sec:ftlocal}

Write $D_v$ for the local decomposition group and
$I_v$ for its inertia. The group letters here are
independent of the symbols for determinants.
The classical criterion below uses the following exclusion.
\begin{equation}\label{eq:ftpairs}
\begin{gathered}
 \text{There is no pair of distinct constituents }
             \theta,\ \epsilon(\theta^c)^{-1}\\
 \text{with }\dim\theta=1,\qquad
                  \theta|_{I_v}=\mathsf a|_{I_v}.
\end{gathered}
\end{equation}

\subsection{Coordinates at the two split primes}\label{sub:ftmultipliers}
Take an imaginary quadratic field $K$ with split odd
$p$, and a prime $q\ne p$ ramified in $K$. Put
$A=\mathcal O[[\Gamma_K]]$ for the free abelian
pro-$p$ quotient unramified outside $p$. Use plus
and minus generators with group elements $1+X,1+Y$.
On the plus factor take the generator mapping to
$\gamma=1+p$ by $\Psi$. This is possible because
the product of the two local principal unit groups
has open image by class field theory, conjugation
interchanges the factors, and $\Psi$ maps either
factor onto $\Gamma$. Write
\[
   V_v=[u_v],\quad W_w=[u_w],\quad
   V_v=(1+X)(1+Y)^{r_0},\quad
   W_w=(1+X)(1+Y)^{-r_0},\quad
                0\ne r_0\in\mathbf Z_p ,
\]
for the two images of $\gamma$ under geometric
reciprocity. Here $v=\bar P$ and $w=P$.
The minus generator may be chosen with $r_0$
a power of $p$.

\section{The character exclusion for classical eigensystems}
\label{sec:ftclass}

Here Hodge--Tate numbers are indexed as in
\cite[p.~8]{BLGGT}, so that $\epsilon$ has number
$-1$. Geometric Frobenius is used in Hecke
polynomials. Denote by $t$ a good split rational
prime different from $p$. At the place over $t$
specified by the split projection of similitude
one, use the spherical double cosets $T_j$ of
$\operatorname{diag}(t1_j,1_{4-j})$, with maximal
compact volume one. Their normalized polynomial is
\begin{equation}\label{eq:ftpoly}
              1+\sum_{j=1}^4(-1)^j
                      t^{-j(5-j)/2}T_j Z^j.
\end{equation}
Indeed the normalized Satake transform sends $T_j$
to $t^{j(4-j)/2}$ times the $j$-th elementary
symmetric polynomial, so the four roots in the
convention $\prod(1-\alpha_i Z)$ are $t^{-1/2}z_i$
for normalized parameters $z_i$.

\subsection{A classical criterion}
\label{sub:ftclass}

Take a cohomological cuspidal representation of the
unitary similitude group over $\mathbf Q$ defined by
a Hermitian form of signature $(3,1)$ over $K$.
Use the two split projections at $p$ in the order
$w,v$ for the standard base change, so that the
second standard parameter is the contragredient
of the first. Suppose the infinitesimal character in
the standard factor at $w$, in the normalization of
\cite[Theorem 1.1(iii)]{Shin}, is
\[
          (1/2,-1/2,k_1-3/2,-k_2+3/2)
\]
and at $v$ it is the negative. Take $k_1< -3$ and
$k_1+k_2>6$. More generally one can use
$(t_0+1/2,-t_0-1/2,k_1-3/2,-k_2+3/2)$ with
$t_0\ge0$ integral, $k_1<-t_0-3$, $k_1+k_2>6$.
The four numbers at $w$ are distinct.

Write $\Pi_w$ for the representation on the split
$\mathrm{GL}_4$ factor at $p$. Let $N$ be the
radical of the upper parabolic of type $(3,1)$,
$N_0=N(\mathbf Z_p)$ and
$a=\operatorname{diag}(1,1,1,p^{-1})$. Require
that there be a nonzero $N_0$-fixed vector fixed by
$\operatorname{diag}(1,1,1,\mathbf Z_p^\times)$
which is an eigenvector of
\begin{equation}\label{eq:ftminus}
           U^-=p^{k_2}\int_{N_0}\Pi_w(n a)\,dn,
           \qquad \operatorname{vol}(N_0)=1
\end{equation}
with unit eigenvalue. One can equally take a
generalized eigenvector with unit eigenvalue, as
this operator preserves both invariances.
This condition specifies the normalization needed
from classical control.

\begin{proposition}\label{prop:ftclass}
With these hypotheses there is a continuous
semisimple four-dimensional Galois representation
$\sigma$ over $\overline{\mathbf Q}_p$ unramified
away from $p$, the level and the primes of bad
reduction of the group, with the following properties.
\begin{enumerate}
\item Its geometric Frobenius polynomial at each
good split place is \eqref{eq:ftpoly}. It has a
nondegenerate symmetric pairing with
$\sigma(g)^*=\epsilon(g)\sigma(cg^{-1}c)$.
\item At $p$ it is de Rham, with numbers
\[
 H_w=\{-t_0-1,t_0,1-k_1,k_2-2\},\qquad
 H_v=-1-H_w .
\]
It has a $D_v$-stable line of inertia character
$\epsilon^{k_2-1}$.
\item There is no pair of distinct constituents
$\theta,\epsilon(\theta^c)^{-1}$ with $\theta$
one dimensional and
$\theta|_{I_v}=\epsilon^{k_2-1}|_{I_v}$.
\end{enumerate}
For the local compatibility at $p$ use either the
Iwahori case of \cite[Theorem 2.1.1(4)]{BLGGT} if
$\Pi_w$ has Iwahori invariants, or the
semisimplified result of
\cite[Theorem 1.2.1]{AHTW} in general.
\end{proposition}

\begin{proof}
Use \cite[Theorem 1.1(i)--(v)]{Shin} with
$F=E=K$, $F^+=\mathbf Q$. Its hypotheses require
a cohomological discrete representation of the
similitude group and allow this Hermitian form.
In particular the assertion at split places
includes the place of the refinement even at bad
level. The standard base change is an isobaric sum
of conjugate self-dual discrete representations.
By the discrete spectrum classification for general
linear groups their cuspidal supports are strings
\[
         \pi_i|\det|^b,\qquad
 b=-(h_i-1)/2,\ldots,(h_i-1)/2,\qquad
            \sum_i d_i h_i=4,\quad d_i=\deg\pi_i .
\]
Here each $\pi_i$ is conjugate self-dual by
uniqueness of this support. The cuspidal
representation
\[
          \pi_{i,b}=\pi_i|\det|^{s_b},\qquad
                    s_b=b+(d_i-4)/2
\]
is regular algebraic. Indeed the corresponding
entries of the infinitesimal character in degree
four are distinct and in $1/2+\mathbf Z$, and
shifting by $(d_i-4)/2$ puts them in
$(d_i-1)/2+\mathbf Z$ at both embeddings. It is
polarized by the rational character
$|\cdot|_{\mathbf Q}^{2s_b}\epsilon_K^{d_i}$,
where $\epsilon_K$ is the character of $K$.
The quadratic factor is trivial after norm
pullback and supplies $(-1)^{d_i}$ at $-1$ at
infinity as required in \cite[p.~32]{BLGGT}.

Using a fixed $\iota:\overline{\mathbf Q}_p\simeq
\mathbf C$, take the sum of
\[
                 \sigma_{i,b}=r_{p,\iota}(\pi_{i,b})(2)
\]
from \cite[Theorem 2.1.1]{BLGGT}. The total
norm shift from $\pi_i$ is
$s_b+(1-d_i)/2+2=b+1/2$.
At good places all members of the local cuspidal
support are unramified, giving the unramified
assertion and \eqref{eq:ftpoly}. In the notation
of that theorem the Hodge--Tate numbers in
degree $d_i$ are the negatives of the infinitesimal
entries plus $(d_i-1)/2$. Including the preceding
shift $(d_i-4)/2$ and the Tate twist gives the
negatives of the four original entries minus
$1/2$. This proves the weight formula.

For $b=0$ the multiplier on $G_K$ is
$\epsilon^{1-d_i+2s_b+4}=\epsilon$, and total
oddness in \cite[p.~31]{BLGGT} supplies a
symmetric pairing. For $b\ne0$ the terms $b,-b$
are conjugate duals with multiplier $\epsilon$
by the same normalization at unramified places
and Chebotarev. Pair them by evaluation and its
transpose. The resulting orthogonal sum has the
stated sign. More generally the multiplier for
$\sigma_{i,b}$ on $G_K$ is $\epsilon^{1+2b}$.
Parts (2) and (3) of the same theorem give purity
of weight $-1-2b$ at good places. In fact the
multisets of Hodge--Tate numbers at conjugate
embeddings add in reverse order to $-1-2b$ by
this multiplier, which determines the weight in
part (3) after the Tate twist.

We verify the local line using only one operator.
If our eigenvector $f$ had zero image in the
unnormalized Jacquet module for $N$, it would be
a finite sum of differences $\Pi_w(n_i)f_i-f_i$.
The normalized average over $a^{-j}N_0a^j$ would
kill it for large $j$. Yet
\[
         (U^-)^j f=p^{j k_2}\Pi_w(a^j)
             \int_{a^{-j}N_0a^j}\Pi_w(n) f\,dn
\]
with probability measures, by the nested subgroups
and invariance of Haar measure. This contradicts
the eigenvalue. In the normalized Jacquet module
a constituent therefore has a last unramified
character $\alpha$ with
\[
                p^{k_2-3/2}\alpha(p)^{-1}
                              \quad\text{a unit}.
\]
Indeed the modulus at $a$ is $p^{-3}$ and the
last unit group fixes the original vector.
The normalized Jacquet module has finite length,
so the indicated character occurs on a simple
subquotient by filtering the module. This is a
member of the cuspidal support at $w$.

The semisimple local Weil parameter at $v$ thus
contains the unramified character of geometric
Frobenius value $p^{-1/2}\alpha(p)^{-1}$, of
slope $1-k_2$. For this passage use compatibility
on each regular algebraic cuspidal twist just
constructed. In the Iwahori case all members
have Iwahori invariants since each cuspidal support
is a submultiset of unramified characters up to
unramified twist. Otherwise apply
\cite[Theorem 1.2.1]{AHTW} over the CM field $K$.
The representation there agrees with the one above
before the final twist by unramified compatibility
and semisimplicity. The Tate normalization is
$\operatorname{rec}(\,\cdot\,|\det|^{(1-d_i)/2})$.
Only semisimple Weil parameters are used.

For details on the slope argument, pass to a finite
Galois extension of the local field giving
semistability and use normalized Newton slopes.
The lowest Newton subspace is stable under descent
and monodromy, as monodromy lowers slopes by one.
Weak admissibility on this subspace bounds its
slope below by the smallest Hodge number $1-k_2$.
The indicated eigenvalue gives equality. The
subspace has rank one, since the minimum Hodge
number occurs only once and a subspace of higher
rank has strictly larger average induced Hodge
number. These inequalities hold at each embedding
above $v$ and hence after normalized averaging.
Equality makes this line weakly admissible, giving
a subrepresentation by the equivalence for
potentially semistable representations with descent.
Its Weil inertia is trivial, because the single
lowest slope came from the unramified character.
Thus it is crystalline of number $1-k_2$, as
claimed.

Finally any putative $\theta$ in part 3 has Hodge
numbers $a_0,b_0$ at $w,v$ with $b_0=1-k_2$.
A one-dimensional de Rham character has, at a
good split rational prime $t$ outside its conductor,
geometric Frobenius of complex absolute value
$t^{(a_0+b_0)/2}$. Indeed its restriction to
sufficiently small local units at $p$ consists of
powers $-a_0,-b_0$, and the other inertia images
are finite by local class field theory. Principalize
a ray class power of the prime to kill the finite
characters and apply reciprocity. The two complex
absolute values of the generator equal the square
root of the norm of that power. This proves the
formula, also showing algebraicity of the Frobenius
value. By the purity calculation for the summand
containing $\theta$,
\[
              |a_0+b_0+1|=|2b|\le h_i-1\le3 .
\]
But $a_0$ and $-1-b_0=k_2-2$ must be different
entries of $H_w$ if both distinct characters
occur, since all multiplicities are one. Every
other entry has distance greater than three from
$k_2-2$. This is a contradiction. No gap between
the two middle entries is needed.
\end{proof}

\section{The power cover and the sequence of weights}\label{sec:ftgerm}

We now take odd $p$. Fix an integer $N$ which is a
power of $p$, possibly one, and $\gamma=1+p$.
Let $u_j\in 1+\mathfrak m_{\mathbf C_p}$ be distinct
and tend to one, and $0\ne y_j\to0$ with $|y_j|<1$.
Here and below powers by $\mathbf Z_p$ on principal
units are the binomial powers. Use the substitutions
\begin{align}
 X_j(z)&=\gamma^{-1}z^N u_j^{N/2}-1,
       & X_0(z)&=\gamma^{-1}z^N-1,\label{eq:ftcover}\\
 z^\dagger_j&=c/(u_jz),\quad c^N=\gamma^2,
       & 1+X_j(z^\dagger_j)&=(1+X_j(z))^{-1}.
       \notag
\end{align}
Choose one such $c$ in $1+\mathfrak m_{\mathbf C_p}$.
Use subscript $j$ on a series in the two variables
for substitution $(X_j(z),y_j)$, with $Z=z-1$ the
disc coordinate. The subscript $0$ on $X$ denotes
the limit. The analytic involution $z\mapsto
z^\dagger_j$ preserves the open disc and induces an
isometry on bounded series, by the integral binomial
expansion and its inverse.

Choose $N$ divisible by $r_0$ of \S\ref{sec:ftlocal} and
large enough that the $N$-th powers in $\Gamma_K$ lie in
the image of the two principal unit groups. We use
\[
 m_j=2(p-1)N^2p^j,\qquad u_j=\gamma^{m_j/N},\qquad
 y_j=\gamma^{m_j/(2r_0)}-1 .
\]
Thus $(1+y_j)^{r_0}=u_j^{N/2}$. Reflection inverts the
plus coordinate and fixes the minus coordinate.
The choice of the character on this sheet is given in
\S\ref{sub:ftreflection}.

\proofpart{IV}{The comparison form and the full ordinary boundary}
The weight-two representative has a prescribed special sign. Proposition~\ref{prop:threebudget} translates the boundary estimate into a bound on two leading invariants. The tame level $L$ here is unrelated to the clearing series $L(Y)$.

\section{A weight-two realization with a cyclotomic shift}
\label{sec:fireduce}

Let $p$ be odd and write $\bar\omega$ for the
mod $p$ cyclotomic character. Use arithmetic
Frobenius. For a normalized cuspidal newform
$f$ of weight $k\ge2$ and any level, assume
that its residual representation is absolutely
irreducible. Fix a branch $b$ and put
\[
      W=\bar\rho_{f,\rm ar}\bar\omega^{-b}.
\]
All residue fields in finite constructions
can be enlarged. Use singular cohomology of
complex modular curves with the geometric
Hecke action for which holomorphic
eigenvalues are $a_\ell$.

\begin{proposition}\label{prop:fireduce}
Choose $L>4$ prime to $p$ divisible by
the prime-to-$p$ part of the level of $f$.
There are an integer $c$ modulo $p-1$ and
a normalized cuspidal newform $h$ of weight
two and level dividing $Lp$ for which
\[
              \bar\rho_{h,\rm ar}=W\bar\omega^c
\]
up to isomorphism. No restriction on the
inertial type of $f$ is required.
\end{proposition}

\begin{proof}
Take $n\ge1$ with the original level dividing
$Lp^n$. Work at first on the open curve
$Y_1(Lp^n)$ with coefficients
$\operatorname{Sym}^{k-2}\mathscr H$,
where $\mathscr H$ is first cohomology
of the universal elliptic curve. Over a finite
extension of $\mathbf Q_p$ the given Hecke
system occurs in degree one by
Eichler--Shimura. On passing to the integers
we may quotient by torsion and take a
primitive vector in a simultaneous eigenspace.
Its reduction is present as a subquotient in
degree one with residue coefficients. Indeed
the integral group modulo the uniformizer
surjects onto the corresponding reduction of
its torsion-free quotient and injects into
cohomology with residue coefficients. The
curve is open and the group torsion free,
so there is also no degree-two obstruction.
Throughout this argument it suffices to keep
the $T_\ell$ for primes $\ell\nmid Lp$.

Push the coefficient system to $Y_1(L)$
by the finite covering. At a marked elliptic
curve $E$ the resulting fibre is
\[
 \operatorname{Fun}\big(E[p^n]_{\rm exact},\mathbf k\big)
        \otimes\operatorname{Sym}^{k-2}
                        (E[p]^\vee\otimes\mathbf k),
\]
where $\mathbf k$ is the residue field and
the first argument denotes points of exact
order $p^n$. The two markings at $L$ and
$p^n$ combine by the Chinese remainder
theorem. Degree-one cohomology of this
pushforward is the original cohomology.
For the correspondence at $\ell$ the map
on fibres is given by precomposition with
the cyclic isogeny on torsion and pullback
on first cohomology. Indeed every marked
point at the source is carried to the
corresponding point at the target, with
the same sum over kernels as on the base.
This also checks the Hecke action in the
covering identification.

For the pullback
action of changes of torsion frame, every
factor in a composition series is of the form
\[
       \operatorname{Sym}^{r}(E[p]^\vee\otimes\mathbf k)
       \otimes\big(\textstyle\bigwedge^2
                         (E[p]^\vee\otimes\mathbf k)\big)^s,
 \qquad 0\le r\le p-1,\quad s\bmod p-1.
\]
In fact the kernel of reduction from
$\mathrm{GL}_2(\mathbf Z/p^n)$ is a
normal $p$-group and hence acts trivially
on every simple factor. Apply the finite-group classification in
the proof of Proposition~\ref{prop:sidet}. The symmetric powers
in the indicated range are simple on $\mathrm{SL}_2(\mathbf F_p)$.

We use the dual
standard representation with pullback,
so all determinant twists occur. A stable
filtration of the frame representation
gives a filtration of local systems compatible
also with the prime-to-level isogenies,
since these are isomorphisms of torsion
modules. The long exact sequences show that
the chosen system occurs in degree one
of some factor. This uses only subquotients
over the finite-dimensional commutative
Hecke image. The determinant line is constant
on the complex curve by the Weil pairing,
and pullback on that line for degree $\ell$
is multiplication by $\ell$. Removing the
determinant power therefore multiplies the
eigenvalues by $\ell^{-s}$. For clarity,
in the untwisted symmetric-power system
the pullback and trace give the usual
$T_\ell$ on weight $r+2$. In the analytic
uniformization the kernel of roots of unity
gives $\ell^{r+1}\langle\ell\rangle V_\ell$
from the fibre and base differentials.
The other kernels contribute the sum at
$(\tau+a)/\ell$ divided by $\ell$.

We now pass from this single symmetric
power to constant coefficients. Put
$\mathscr A_r=\operatorname{Fun}_r(E[p]\setminus
\{0\},\mathbf k)$, with the subscript denoting
homogeneity of degree $r$ under scalars.
Evaluation on nonzero vectors injects
$\operatorname{Sym}^r\mathscr H_{\mathbf k}$
into $\mathscr A_r$. Indeed restriction to
$(x,1)$ gives a polynomial of degree at most
$p-1$ vanishing on $p$ arguments only if
it is zero. The map in degree one is also
injective, as follows.

For $0\le r\le p-1$ the quotient is the dual of
$\operatorname{Sym}^{p-1-r}\mathscr H_{\mathbf k}$
as a frame representation. Pair the two
homogeneous function spaces by summing
the pointwise product over the projective
line. This is a perfect pairing and the
two polynomial subspaces are orthogonal.
The sum of every homogeneous monomial
of degree $p-1$ over $(x,1)$ and $(1,0)$
vanishes, including both end monomials.
The dimensions of the two subspaces add
up to $p+1$. The monodromy contains
$\mathrm{SL}_2(\mathbf F_p)$ by reduction
of $\Gamma_1(L)$ and the Chinese remainder
theorem. For $0<r<p-1$ the dual
complementary module has
no invariants, by simplicity of symmetric
powers of degrees between one and $p-2$.
This proves the desired injectivity by
the exact sequence. For $r=0$ the constant
functions split off by the average over
$p+1$ points. For $r=p-1$ the image is
exactly the zero-sum subspace by the
monomial calculation and dimension, and
again splits off. These assertions include
the upper endpoint without a weight-lowering
exception. Evaluation is compatible with
the same isogenies, so the degree-one
injection is Hecke equivariant.

The space $\mathscr A_r$ is a summand of
the covering for $Y_1(Lp)$ by its scalar
action of order $p-1$. We have thus found
the eigenvalues $\ell^{-s}a_\ell(f)$
modulo the uniformizer in weight two
cohomology with constant coefficients.
The integral degree-one group here is free
and commutes with reduction. Its Hecke
image is finite torsion free over the
coefficient integers. Lifting the system
using a minimal prime under the given
maximal ideal therefore gives a system
in characteristic zero. A boundary system
has eigenvalues of the form
$\chi_1(\ell)+\ell\chi_2(\ell)$ for Dirichlet
characters by the classical Eisenstein
description. This would make the reduction
reducible by Chebotarev and the trace
criterion in dimension two, since $p$ is
odd. Thus the system is cuspidal. By
Eichler--Shimura and newform theory it comes
from a primitive weight-two form $h$ of
the asserted level. Complex conjugate
systems also occur among holomorphic forms
by coefficient conjugation. Comparing
good traces gives the result with $c=b-s$.
\end{proof}

\section{An auxiliary prime with a prescribed sign}
\label{sec:fiihara}

For a prime $q\nmid B$ let
\[
       \Gamma=\Gamma_1(B),\qquad
       \Gamma'=\Gamma_1(B)\cap\Gamma_0(q),
       \qquad \alpha=\begin{pmatrix}q&0\\0&1\end{pmatrix}.
\]
Use the two maps $X_{\Gamma'}\to X_\Gamma$
induced by $\tau\mapsto\tau,q\tau$ and
write $i_1,i_2$ for their pullbacks on
cohomology. All curves in this section
are compact. We include the saturation
argument to allow $p\mid B$ and nontrivial
diamonds simultaneously.

\begin{lemma}\label{lem:fiihara}
For $B>4$, $q\nmid B$ and a finite field
$\mathbf k$ of odd characteristic $p$
with $p\ne q$, the map
\[
    (i_1,i_2): H^1(X_\Gamma,\mathbf k)^2
                       \longrightarrow H^1(X_{\Gamma'},\mathbf k)
\]
is injective.
\end{lemma}

\begin{proof}
Set $A=\mathbf Z[1/q]$ and let
$\Gamma_A$ be the subgroup of
$\mathrm{SL}_2(A)$ with the $\Gamma_1(B)$
congruences. We use the action on the
Bruhat--Tits tree at $q$. The two vertices
for $\mathbf Z_q^2$ and
$\alpha^{-1}\mathbf Z_q^2$ are adjacent,
with stabilizers in $\Gamma_A$ equal to
$\Gamma$ and $\alpha^{-1}\Gamma\alpha$.
Indeed the condition at $q$ imposes
integrality there in the respective bases,
and conjugation by $\alpha$ preserves the
congruences away from $q$. Their intersection
is $\Gamma'$. The action preserves types,
and the indicated edge is a fundamental
domain. To see the last assertion,
$\Gamma_A$ is dense in $\mathrm{SL}_2(\mathbf Q_q)$
since it contains upper and lower
unipotents with entries in $BA$ and these
are dense in the two root groups. The
local group acts transitively on edges
oriented by type and edge stabilizers are
open. By the amalgam description for a
group acting on a tree, $\Gamma_A$ is the
amalgam of the two vertex stabilizers
over $\Gamma'$.

Cohomology in degree one on the compact
curves identifies with homomorphisms from
the corresponding groups to the additive
group of $\mathbf k$ killing cusp stabilizers.
Indeed the groups are torsion free and
one fills in the punctures. A pair in the
kernel, after changing the second sign and
conjugating, therefore gives two characters
agreeing on the intersection. They extend
to $\lambda:\Gamma_A\to\mathbf k$ by the
amalgam. In particular $\lambda$ vanishes
on the elementary matrices
$u(1),v(B)$, with $u$ upper and $v$ lower
unipotent. Both are parabolic in $\Gamma$.

Use Serre's congruence subgroup theorem
for $\mathrm{SL}_2$ over $A$, as stated in
\cite[Proposition~1 and \S2.3]{PRcsp}.
The places are $\infty,q$, so there are
two places and a noncomplex place.
The kernel of $\lambda$ has finite index
in $\mathrm{SL}_2(A)$ and therefore contains
a principal congruence subgroup. We may take
its modulus to be a multiple of $B$ prime
to $q$. In the corresponding finite quotient
the image of $\Gamma_A$ is generated by
the images of $u(1),v(B)$. Indeed use the
Chinese remainder theorem on their powers.
At a prime $r\nmid B$ we obtain both full
elementary groups, which generate over the
local residue ring. At $r\mid B$ we get
$u(x)$ for arbitrary $x$ and $v(y)$ for
$y\in B$ times that ring. In a matrix
satisfying the prescribed congruences the
upper left entry $a$ is a unit, and
elimination by these two groups reduces
it to $\operatorname{diag}(a,a^{-1})$.
For this diagonal use
\[
       u(1)v(a-1)u(-1/a)v(-a(a-1))
                           =\operatorname{diag}(a,a^{-1}).
\]
Thus the vanishing on the two parabolics
forces $\lambda=0$, proving the lemma.
\end{proof}

\begin{proposition}\label{prop:firaise}
Let $h$ be a cuspidal weight-two newform of
level dividing $B>4$, with absolutely
irreducible reduction. Suppose $q\nmid Bp$,
$q\equiv-1\bmod Bp$ and $a_q(h)$ reduces
to zero. For each $\eta\in\{1,-1\}$ there
is a primitive weight-two form $h_\eta$ of
level dividing $Bq$, new at $q$, with
\[
    \bar\rho_{h_\eta,\rm ar}
                \simeq\bar\rho_{h,\rm ar},\qquad
    a_q(h_\eta)=\eta .
\]
Its character is unramified at $q$. At $p$,
if $p\Vert B$, one can keep the same
character on the units at $p$.
\end{proposition}

\begin{proof}
Let $\mathcal O$ be sufficiently large
finite coefficient integers with uniformizer
$\varpi$ and residue field $\mathbf k$.
Let $i=(i_1,i_2)$ and let $j$ be the two
traces from $X_{\Gamma'}$. The integral
cohomology groups are free with perfect
alternating pairings and $j$ is adjoint
to $i$. Lemma~\ref{lem:fiihara} and
duality therefore make $j$ surjective.
In particular $\ker j$ commutes with
reduction. Over characteristic zero it is
the $q$-new space in cohomology by
Eichler--Shimura and the trace description
of newforms.

Here $\langle q\rangle=1$ on $X_\Gamma$
since $q\equiv-1\bmod B$. The standard
degeneracy relations in weight two are
\[
     ji=\begin{pmatrix}q+1&T_q\\T_q&q+1\end{pmatrix},
 \qquad
   U_q i_1=i_1T_q-i_2,\qquad U_q i_2=q i_1 .
\]
The diagonal traces count the $q+1$
subgroups and the off-diagonal operators
are the Hecke correspondence and its
transpose, equal since the diamond is
trivial. On holomorphic differentials
$i_2=qV_q$, so the last two relations
follow from Fourier expansion. They hold
on the antiholomorphic space by conjugation
and integrally by torsion freeness.
All good Hecke operators and diamonds at
$B$ commute with both degeneracies. On
$\ker j$ the operator $U_q$ preserves the
lattice, since it preserves the characteristic
zero new space and this kernel is saturated.

Take a primitive integral vector in the
system of $h$ at level $B$. Its reduction
$x$ is a nonzero eigenvector for $T_q$
of eigenvalue zero and for the good
operators and diamonds. Since $q=-1$
in $\mathbf k$, the vector
$i_1 x-\eta i_2 x$ belongs to the reduction
of $\ker j$ and has eigenvalue $\eta$ for
$U_q$. It is nonzero by the lemma. Lift
this system in the finite torsion-free
Hecke image on $\ker j$ as in the previous
section, retaining $U_q$ and the diamonds.
The characteristic zero space is cuspidal.
By newform theory every constituent has
conductor exponent one at $q$ with
unramified character, hence is an
unramified twist of Steinberg there.
Its weight-two eigenvalue satisfies
$a_q^2=\chi(q)=1$ for the resulting
even character $\chi$ modulo $B$. Thus
the lifted sign is exactly $\eta$, since
$p$ is odd. At $p\Vert B$ the diamond
group there has order prime to $p$,
so the residual character determines
its lift. Good traces give the asserted
isomorphism by absolute irreducibility.
\end{proof}

\section{Choice of the comparison data}
\label{sec:fichoice}

Use characters on integers evaluated at
arithmetic Frobenius. We write $\omega$ for
the lift of $\bar\omega$ and $\epsilon$ for
the $p$-adic cyclotomic character.

\begin{theorem}\label{th:fichoice}
In the setting of Proposition~\ref{prop:fireduce}
there exist a prime $q>5$, the field
$K=\mathbf Q(\sqrt{-q})$, and a weight-two
cuspidal newform $G$ of exact tame level $M$,
together with $a,e$ modulo $p-1$ and
$d_0\in\{0,1\}$, with the following properties.
\begin{enumerate}
\item $q\equiv-1\bmod 8Lp$, $q\Vert M$,
      and every other prime of $M$, as well
      as $p$, splits in $K$. One can avoid
      any given finite set in choosing $q$.
\item The character of $G$ is
      $\chi_N\omega^{2a+d_0}$, with
      $\chi_N$ of conductor dividing $M/q$.
      The component at $p$ has conductor
      exponent at most one. At exponent
      zero choose a simple stabilization.
      One can arrange a $U_p$-slope below
      one in every case.
\item The component at $q$ is an unramified
      twist of Steinberg. For the primitive
      twist $g_0=G\otimes\omega^{-a}$ we have
      $a_q(g_0)=-(-1)^e$. The opposite sign
      can also be prescribed.
\item $\bar\rho_{G,\rm ar}\bar\omega^{-a-e}
      \simeq W$ and $W$ is unramified at $q$.
      It remains absolutely irreducible over $K$.
\end{enumerate}
The tame character is allowed to be the
one supplied by the lift, including any
$p$-power part. Its reduction is fixed by
the determinant.
\end{theorem}

\begin{proof}
Take $h,c$ of Proposition~\ref{prop:fireduce}
and set $B=Lp$. By Chebotarev take $q$
outside the excluded set with Frobenius
conjugate to complex conjugation in the
compositum of the field cut out by $W$
and $\mathbf Q(\mu_{8Lp^2})$. Thus
$q\equiv-1\bmod 8Lp^2$, $W$ is unramified
there and its Frobenius has trace zero by
oddness. The trace for $h$ also vanishes
on reduction. Write the character of $h$
at $p$ on the units as $\omega^r$ in
Dirichlet notation. If $r=0$ take
$a=d_0=0$. Otherwise take $d_0$ of
the parity of $r$ and solve
$2a+d_0=r\bmod p-1$. Set $e=c-a$.
By Proposition~\ref{prop:firaise} choose
$H=h_\eta$ with
$\eta=-(-1)^c$, changing the initial sign
if desired. It has character
$\chi_N\omega^r$ with $\chi_N$ of conductor
dividing $L$. In particular $\chi_N(-1)=(-1)^r$.
Put $g_0=H\otimes\omega^{-a}$ primitively.
This form has character $\chi_N\omega^{d_0}$
and $a_q(g_0)=\eta(-1)^a=-(-1)^e$
for the indicated choice.

First suppose $r\ne0$. The conductor
exponent at $p$ is exactly one, and the
local representation is principal series
with just one ramified character. The
primitive twist $H'=H\otimes\omega^{-r}$
interchanges the ramified and unramified
slots, leaving the tame level unchanged.
Both eigenvalues at $p$ are nonzero and
\[
                a_p(H)\,a_p(H')=p\chi_N(p).
\]
Indeed, normalize the two local inducing
characters unitarily, using uniformizer
values for Euler factors. The unramified
one gives $a_p(H)/\sqrt p$. The ramified
one gives $a_p(H')/\sqrt p$, since the
twist at $p$ has uniformizer value one
and removes the ramified unit character.
Their product is the finite central
character at the uniformizer, namely
$\chi_N(p)$. This is the conductor-one
principal series case of classical local
newform theory. By integrality the two
slopes are nonnegative and sum to one.
Use $G=H$ if its slope is below one.
Otherwise take $G=H'$ and replace $a$ by
$a-r$, keeping $d_0,e$ fixed. Now
$2(a-r)+d_0=-r\bmod p-1$ and the same
$g_0$ results after untwisting. The
identity of residual representations
persists since $a+e=c$ before this change
and the twist subtracts $r$ from both
exponents.

For $r=0$ put $G=H$. At conductor exponent
one the component is special and the
weight-two $U_p$ eigenvalue is a unit by
the local newform formula. At good level
the two slopes are nonnegative and sum
to one, and the roots are distinct.
For the last point one can use the
weight-two semisimplicity argument directly.
The form occurs in the first cohomology
of the modular Jacobian at its prime-to-$p$
level, of good reduction at $p$. Frobenius
on this crystalline cohomology is
semisimple. Indeed the Frobenius endomorphism
of the special fibre is central in its
rational endomorphism algebra over
$\mathbf F_p$, which is semisimple by
complete reducibility. Its minimal
polynomial there is separable, and it
acts on crystalline cohomology by the
linear Frobenius over $\mathbf Q_p$.
The same semisimplicity holds on the
two-dimensional realization after
extending coefficients and, if needed,
dualizing. Repeated roots would therefore
give scalar Frobenius, so the nontrivial
Hodge line would be Frobenius stable.
In the cohomological convention the Hodge
numbers are $0,1$ and the Newton slope
would be $1/2$. On the line of filtration
degree one this contradicts weak admissibility.
Thus one can always use a simple
stabilization of slope at most $1/2$.

The tame level has the form $M=qM^+$
with $M^+\mid L$, by newness at $q$ and
unramified twisting away from $p$.
All character assertions at $q$ follow
from the chosen congruences and
Proposition~\ref{prop:firaise}.
Since $q\equiv7\bmod8$, the discriminant
of $K$ is $-q$ and $2$ splits. For each
odd prime dividing $Lp$ we have
$-q\equiv1$ modulo that prime, so it
splits as well. Also $p\nmid q(q-1)$.
In particular at $p=3$ the congruence is
$q\equiv2\bmod3$, so the tame diamond group
at $q$ still has order prime to $3$. For this prime $p=3$
and $r\ne0$ one can initially take $r=d_0=1$ and
$a=0$, with $a$ changed to $-1$ if the two slots
are exchanged. This includes both possible
parities of the target branch at $p=3$. For general
odd $p$, $a$ may vary among solutions of the
displayed congruence, and $e=c-a$ accounts for
the full tame branch.
Finally $I_q$ surjects onto
$\operatorname{Gal}(K/\mathbf Q)$ and acts
trivially on $W$. Thus the image of
$G_K$ on $W$ equals the full image.
\end{proof}

\begin{corollary}\label{cor:threedistinct}
For the prime $q$ and field $K$ of Theorem~\ref{th:fichoice},
the three residual blocks
\[
      (\det W)|_{G_K},\qquad W|_{G_K},\qquad \mathbf 1
\]
are pairwise nonisomorphic and absolutely irreducible.
Both signs in the construction of
Proposition~\ref{prop:firaise} can be obtained at a single
prime for all $p-1$ branches.
\end{corollary}

\begin{proof}
The middle block is absolutely irreducible by the
image calculation. Since $W$ is odd and $p\ne2$,
$\det W$ is nontrivial on the full image. The image
calculation applies to this character as well.
For another branch change $b$ and $c$ by the same integer in Proposition~\ref{prop:fireduce}, retaining
the same $h$. The cyclotomic character is
unramified at $q$, so all choices of $W$ have
the same vanishing trace there. The two required
signs are available by the same degeneracy argument.
There is no assertion that the residual representations for different
branches are isomorphic.
\end{proof}

\section{From trace congruences to characteristic polynomials}
\label{sec:threetrace}

\begin{lemma}\label{lem:threetrace}
Let $(R,\mathfrak m,k)$ be a complete Noetherian local
ring embedded in a finite product of algebraically closed
fields $F_\lambda$ of characteristic zero. Individual
projections of $R$ may have kernels. Let $I\subseteq
\mathfrak m$, $B=R/I$ and let $G$ be a group.
Suppose $\sigma_\lambda$ are semisimple representations
of $G$ of common dimension $n$ over $F_\lambda$, and
\[
 \sigma_B=\bigoplus_{a=1}^h \sigma_a,\qquad
         \sigma_a:G\longrightarrow {\rm GL}_{n_a}(B),
          \qquad \sum_{a=1}^h n_a=n ,
\]
has pairwise nonisomorphic absolutely irreducible
residual blocks. Assume for every $g\in G$ that
$(\operatorname{tr}\sigma_\lambda(g))_\lambda$ belongs
to $R$ and reduces to $\operatorname{tr}\sigma_B(g)$
modulo $I$. Then for every $z\in R[G]$ the tuple
\[
             \big(\det(1-Z\sigma_\lambda(z))\big)_\lambda
\]
belongs to $R[Z]$ and reduces to
$\det(1-Z\sigma_B(z))$ in $B[Z]$. There is no
restriction on the residue characteristic relative
to $n$.
\end{lemma}

\begin{proof}
Write $\mathcal S$ for the simultaneous image of $R[G]$
and $t$ for the trace on it. It is finite over $R$.
Indeed, on each field factor the span of the group
matrices has nondegenerate trace pairing. It is a product
of full matrix algebras and the weights on their usual
traces are the positive multiplicities, nonzero in
characteristic zero. Choose finitely many group elements
whose images span on every factor, by taking the union
of spanning lists. The tuple of traces against these
elements embeds $\mathcal S$ into a finite free
$R$-module, proving finiteness by Noetherianity.

The evaluation of $R[G]$ on $\sigma_B$ surjects onto
$\mathcal B=\prod_a M_{n_a}(B)$. Modulo $\mathfrak m$
this follows by density on the pairwise distinct
absolute simple modules, and one then applies
Nakayama's lemma. For an element of the kernel of
$R[G]\to\mathcal S$, its evaluation pairs to zero
against all of $\mathcal B$ by the trace congruences
on products. The ordinary matrix trace pairing on this
product is perfect over $B$ by the matrix units. We
thus have a surjection
$\mathcal S\to\mathcal B$ carrying $t$ to the sum
of the matrix traces modulo $I$.

Consider the $n$ individual diagonal matrix units in
$\mathcal B\otimes_B k$. They admit simultaneous
orthogonal idempotent lifts $e_1,\ldots,e_n$ to
$\mathcal S$ with sum one. To see this, first reduce
$\mathcal S$ modulo $\mathfrak m\mathcal S$. In the
semisimple quotient of that finite-dimensional algebra
the surjection to the indicated product is projection
to some of the factors. Extend the diagonal projectors
to the other factors by putting their whole identity
in the first projector and zero in the others. Lift
through the nilpotent radical and then through the
$\mathfrak m$-adic filtration. For either lift, if
$x^2-x$ belongs to the error ideal, replacing $x$ by
$3x^2-2x^3$ squares the order of the error and preserves
the reduction. One lifts successively in the corners
complementary to the preceding lifts, taking the last
complement itself. Completeness here follows from
finiteness over $R$.

Each $t(e_i)$ reduces to one in $k$, hence is a unit
of $R$. Therefore $e_i$ has positive rank in
\emph{every} field factor. There are $n$ such mutually
complementary projectors in dimension $n$, so all
their ranks are one. The evaluations in $\mathcal B$
are also rank-one projectors on $B^n$. Their images
are projective over the local ring $B$, with
one-dimensional reductions. This argument only used
the reductions of the chosen lifts modulo
$\mathfrak m$. No exact choice of their entries
modulo $I$ was required.

For $s\in\mathcal S$, a nonempty subset $J$ of
$\{1,\ldots,n\}$, and a permutation $\pi$ of $J$ put
\[
 P_\pi(s)=
   \prod_{(i_1\,\ldots\,i_d)\ \mathrm{cycle\ of}\ \pi}
        t(e_{i_1}s e_{i_2}s\cdots e_{i_d}s).
\]
Include the one-cycles. In bases of the rank-one
summands this product is
$\prod_{i\in J}s_{i,\pi(i)}$ by matrix multiplication.
The same formula holds over $B$, with its own bases
of the projected lines. Consequently the coefficient
of $(-Z)^j$ on all factors is represented in $R$ by
\[
       \sum_{|J|=j}\ \sum_{\pi\in\mathfrak S(J)}
                 \operatorname{sgn}(\pi) P_\pi(s).
\]
For $j=0$ the term is one. Reduction carries this
expression to the sum of the corresponding principal
minors over $B$, which proves the assertion.
\end{proof}

For the dimensions $1,2,1$ at $p=3$, the lemma
supplies the characteristic coefficients of every
element of the image algebra from the trace data
alone. In particular it gives the extra coefficient
condition in Theorem~\ref{th:ftoperator} whenever the
other hypotheses there hold and the local coefficient
ring is as in the lemma. It also applies when the
ordinary quotient has base torsion, as in the next
section. The argument does not assert such a trace
criterion for repeated residual blocks.

\section{Using all four coordinates of the local line}
\label{sec:facolumn}

The last coordinate of an ordinary vector need
not generate the unit ideal. We keep the entire
vector and include the change of local section
among the generators of the two modules of
relations. This removes the need to separate
inertia characters when the local eigenvalue
is recorded in the algebra.

Use the complete local setting of
Theorem~\ref{th:ftoperator} at the maximal ideal of
$A=\mathcal O[[X,Y]]$, with $p$ odd.
Thus $G=G_{K,S}$, $G_{\mathbf Q,S}=G\rtimes
\langle c\rangle$, and $D_v$ denotes the
absolute local group at the chosen prime above
$p$ acting through $G$. On the prescribed sum
the three blocks, in order, are
\[
   \mathsf a',\quad \rho,\quad \mathsf a,\qquad
   \mathsf a'=\epsilon(\mathsf a^c)^{-1},
   \quad V=\rho\mathsf a^{-1},
   \quad \mathsf a'/\mathsf a=\kappa|_G .
\]
Keep the pairing of the middle block, the odd
extension $\kappa$ to $\mathbf Q$, and the
strict presentations over $K$ and $\mathbf Q$
with generators $\Delta,Q$ of the zeroth
Fitting ideals. Use the same support and the
same normalizations of the pairings as there.
The commutative operator algebra $\mathbb T$
has an $A$-character $\lambda$ and a quotient
$R_0$ finite over $A$. We allow $A$-torsion
in this quotient. Define $J,I_0$ as in \S\ref{sec:fthecke}.
When $J$ is proper, keep the unique local factor
$R$ meeting the quotient $R_0/I_0=A/J$ and
set $I=I_0R$. Then $R/I=A/J$.

\begin{theorem}\label{th:facolumn}
Suppose $R$ embeds in a finite product of
algebraically closed fields of characteristic
zero. The maps of $A$ into these fields need
not be injective. On each factor take a
semisimple representation of $G$ of dimension
four with a nondegenerate symmetric pairing
under which
$\sigma(g)^*=\epsilon(g)\sigma(cg^{-1}c)$.
The tuple of traces lies in $R$, is continuous
there for the maximal-ideal topology and agrees
modulo $I$ with the trace of the prescribed sum.
The three residual
global blocks are to be absolutely irreducible
and pairwise distinct. On each field
factor assume that there is no pair of distinct
constituents $\theta,\epsilon(\theta^c)^{-1}$
with $\theta$ a character of inertia
$\mathsf a|_{I_v}$, meaning that $\theta$ is
a global character with this restriction.
Suppose there is a character
\[
   \chi:D_v\longrightarrow R^\times,\qquad
   \chi\equiv\mathsf a\pmod I,\qquad
   \chi|_{I_v}=\mathsf a|_{I_v},
\]
occurring on a line on every field
factor. Then $\Delta Q\in J$. In particular one
operator kills the whole cuspidal image and has
boundary eigenvalue exactly $\Delta Q$.
There is no residual local separation condition.
If $J=A$ the conclusion holds directly.
\end{theorem}

\begin{proof}
Assume $J$ proper and write $\sigma$ for the tuple of given
representations. Apply the global algebra construction in the proof of
Theorem~\ref{th:ftoperator} (finiteness and reduction; idempotents and corners).
These steps use neither flatness over $A$ nor local separation: $R$ is complete local
and Noetherian, the trace coordinates embed the image $\mathcal S$ of $R[G]$ in
a finite free $R$-module, and evaluation on the prescribed sum over $R/I$
factors through $\mathcal S$. The group map into $\mathcal S$ is continuous
by Artin--Rees and continuity of its trace coordinates.
Lemma~\ref{lem:threetrace} supplies the characteristic polynomials here,
including at $p=3$. The same Hensel projectors have ranks $1,2,1$,
with $e_1^*=e_4$; split the middle projector into $e_2,e_3$ as there.
Choose bases using the inverse middle transports.
With $S_{ij}$ the scalar entries in $e_i\mathcal S e_j$, we have
$S_{ii}=S_{23}=S_{32}=R$ and may write
\[
 B=S_{24}=S_{34},\quad D_1=S_{14},\quad
 C_1=S_{21}=S_{31},\quad E_1=S_{12}=S_{13}.
\]
The trace evaluation gives $C_1E_1\subset I$, and the adjoint fixes $D_1$
pointwise by symmetry on the outer pair.

Choose in each factor a nonzero vector on the
given local line and let $x=(x_1,x_2,x_3,x_4)^t$
be the tuple, without rescaling its last entry.
Set
\[
        L_i=(\mathcal S x)_i,\qquad
        L_m=L_2=L_3,\qquad x_m=(x_2,x_3)^t .
\]
These are finite $R$-modules, even if some
coordinates of $x$ have denominators. Each
$S_{ij}$ sends $L_j$ into $L_i$, by the
idempotents. Define
\[
  N_m=L_m/(I L_m+C_1L_1),\qquad
  N_1=L_1/(I L_1+E_1L_m).
\]
Both are modules over $A/J$. The generators
surviving in $N_m$ come from $x_2,x_3,Bx_4$.
Those surviving in $N_1$ come from $x_1,D_1x_4$.
This follows by expanding the rows of
$\mathcal S x$.

For $g\in G$ put
\[
   b(g)=\sigma_{m4}(g)x_4/\mathsf a(g),\qquad
   d(g)=\sigma_{14}(g)x_4/\mathsf a(g)
\]
in the respective quotients, with $m$ denoting
both middle rows. They are cocycles for
$V\otimes_A N_m$ and $\kappa\otimes_A N_1$.
Indeed in a product of two group matrices the
term through the other block disappears by
the cross term in each denominator, the two
diagonal blocks act by their prescribed values
and $\sigma_{44}$ acts by $\mathsf a$ modulo $I$.
For the second cocycle the adjoint gives
$d(g)=\kappa(g)d(cg^{-1}c)=-d(cgc)$.
Consequently it extends by $d(c)=0$ to
$G_{\mathbf Q,S}$ since $\kappa(c)=-1$.

Now make the changes of section
\[
 \widetilde b(g)=b(g)+(V(g)-1)x_m,\qquad
 \widetilde d(g)=d(g)+(\kappa(g)-1)x_1 ,
\]
using the latter formula on the full rational
group. These cocycles vanish on $D_v$. Indeed,
for either indicated row the formula on $G$ is
the corresponding coordinate of
$\sigma(g)x/\mathsf a(g)-x$ in its quotient.
For $g\in D_v$ this is zero by the congruence
of $\chi$ with $\mathsf a$. All maps here are
continuous, since applying any row to the
fixed $x$ gives a linear map on the finite
module $\mathcal S$, and passing to the
quotients and adding the coboundaries preserve
continuity.

The coordinates of each changed cocycle span
its whole target module of coefficients.
To see this take a lift of $e_4$ in $R[G]$,
say $\sum r_g g$. Then $\sum r_g\mathsf a(g)=1$
modulo $I$. Summing the changed cocycles with
coefficients $r_g\mathsf a(g)$ recovers
$-x_m$ and $-x_1$ respectively in the quotients,
since the first three rows of $e_4x$ vanish.
In each case this shows the old coordinates
are also in the span. They span the images
of $Bx_4$ and $D_1x_4$ respectively by
$R$-linear generation of $\mathcal S$ by group
matrices. The $R$-span on these quotients
is already the $A$-span. By
Lemma~\ref{lem:ftstrict} we therefore have
surjections
\[
     \mathscr X_K(V)\twoheadrightarrow N_m,
     \qquad
     \mathscr X_{\mathbf Q}(A(\kappa))
                      \twoheadrightarrow N_1.
\]
Here it is essential that the strict cochains
carry their local trivializations.

Apply the simultaneous-relation determinant calculation
in the proof of Theorem~\ref{th:ftoperator}, now to
$L_m,L_1$ with the denominators of $N_m,N_1$.
For lifted relation matrices $P_m,P_1$ the resulting block
matrix has diagonal $P_m-I_m,P_1-I_1$ and off-diagonal
entries in $C_1,E_1$. Its determinant is in $R$, reducing
to $\det(P_m)\det(P_1)$ modulo $I$ because $C_1E_1\subset I$.
In each field factor at least one of the generator lists
is nonzero: otherwise $\mathcal Sx$ is the stable last
line of character $\theta$ restricting to $\mathsf a$
on inertia, and the adjoint supplies the distinct
conjugate-dual constituent (distinguished by $e_4^*=e_1$),
contrary to the exclusion. Thus the same block determinant
vanishes in $R$, allowing an empty list as before.

All products of the two zeroth Fitting ideals
over $R/I$ thus vanish. By the surjections and
Fitting base change their product contains
the image of $\Delta Q$. Since $R/I=A/J$,
this proves the theorem.
\end{proof}

\begin{corollary}\label{cor:fakernel}
Instead of recording $\chi$, suppose in each
field factor a $D_v$-stable line of inertia
$\mathsf a$ exists
and
\[
  \big((\bar\rho\oplus\bar{\mathsf a}')
             \bar{\mathsf a}^{-1}\big)^{I_v}=0 .
\]
With all the global hypotheses of
Theorem~\ref{th:facolumn} the same conclusion
holds. In particular the occurrence of the
last inertia character only as a quotient of
a nonsplit local middle block need not
cause a loss.
\end{corollary}

\begin{proof}
On each of the other residual global blocks
$M$ the stacked maps
$\bar\sigma_M(i)-\bar{\mathsf a}(i)$ for
$i\in I_v$ are jointly injective. A finite list
suffices, and the stacked matrix admits a left
inverse over the residue field. By surjectivity
on the product of all global blocks, choose
$T_i\in\mathcal S$ lifting the component maps
of these left inverses independently. Thus
\[
        P=\sum_i T_i(\sigma(i)-\mathsf a(i))
\]
evaluates residually to the identity on the
first two blocks and zero on the last one.
Its characteristic polynomial has a simple
cluster at zero. The corresponding Hensel
projector $e$ evaluates modulo $I$ to the last
projector since the other blocks reduce to
idempotents zero and the last to one. The
given local lines are annihilated by $P$,
so they are precisely the images of $e$.
Thus $g\mapsto\operatorname{tr}(e\sigma(g))$
on $D_v$ is their common character with values
in $R$, multiplicative by the given embedding,
and congruent to $\mathsf a$ modulo $I$.
Apply the theorem.
\end{proof}

\begin{corollary}\label{cor:fafinite}
One can use any single integral weight or any
finite collection of integral weights with
finitely many systems of eigenvalues at each.
Precisely, let every weight be a continuous
algebra map $A\to\mathcal O_t$ to finite
coefficient integers and every system a map
$\mathbb T\to\mathcal O_t$ above that weight.
Use any fixed boundary character $\lambda$
over $A$. Assume the residual global conditions
on the prescribed sum. On each system take
a continuous semisimple four-dimensional
representation over a finite extension of
$\mathbf Q_p$ with the pairing and exclusion
in Theorem~\ref{th:facolumn}. Assume the traces
on a dense set of conjugacy classes are given
simultaneously by operators with the prescribed
boundary traces. Suppose the local lines have
the specialized inertia character $\mathsf a$.
Fix a lift $F_v$ of geometric Frobenius.
Either assume the invariant vanishing of
Corollary~\ref{cor:fakernel} or include one
operator $U$ giving the local line eigenvalues
of $F_v$ on all the systems and
$\lambda(U)=\mathsf a(F_v)$.
Then there is one operator zero on those systems
with boundary eigenvalue $\Delta Q$ in $A$.
\end{corollary}

\begin{proof}
Use the image $R_0$ in the product of the
$\mathcal O_t$. It is a finite $\mathcal O$-module
and hence finite over $A$. Its topology induced
by the product is the maximal-ideal topology
from $A$, since it is finite over $\mathcal O$
and $R_0/\varpi R_0$ is Artinian, with the
maximal ideal of $A$ acting nilpotently.
The joint image in $R_0\times A$ including
$\lambda$ is closed as an $A$-submodule of a
finite module. Hence the trace tuple together
with the prescribed trace lies in this joint
image on the whole group by continuity. In
particular the trace congruence holds over
$R/I$ when $J$ is proper. Retain the coordinates
on which the idempotent for $R$ acts as one.
They give the required embedding of $R$.

In the recorded case $U$ maps to a unit in
$R$ since its image modulo $I$ is the prescribed
unit. The map $n\mapsto (U/\mathsf a(F_v))^n$
in $R^\times$ extends from $\mathbf Z$ to
$\widehat{\mathbf Z}$ by the finite unit groups
of the Artinian quotients. Inflate this unramified
character using geometric Frobenius and multiply
by $\mathsf a$. This is $\chi$ as required,
since the local characters agree on inertia and
the chosen lift in every retained coordinate.
Use Theorem~\ref{th:facolumn}, or its preceding
invariant criterion without $U$. The conclusion
is immediate for an empty list of systems.
\end{proof}

\section{One ordinary operator after raising the parallel weight}
\label{sec:faclass}

At an odd split prime we use the Hermitian similitude group of signature
$(3,1)$ and the split projections of \S\ref{sec:ftclass}.
Write $w$ for the positive projection at $p$ and $v$
for its conjugate, with $K_w=K_v=\mathbf Q_p$.
We use geometric reciprocity $\operatorname{rec}$,
so $\epsilon(\operatorname{rec}(z))=z$ for
$z\in\mathbf Z_p^\times$ and
$\epsilon(\operatorname{rec}(p))=1$.
Fix a lift $F_v$ of $\operatorname{rec}_v(p)$
under abelianization. Hodge--Tate numbers are
indexed with $-1$ for $\epsilon$.

On holomorphic cusp forms take the scalar bundle
\[
   \mathcal L_{h,t}=(\det\omega^+)^h(\omega^-)^t,
       \qquad h\ge0,\quad t>0,\quad h+t>6
\]
for $h,t$ even. Use the usual adelization trivial on
the positive real scalar centre. Use similitude-one
operators throughout. In particular put
\begin{equation}\label{eq:faminus}
  a=\operatorname{diag}(1,1,1,p^{-1}),\qquad
  U^-=p^t\int_{N_0} R(n a)\,dn ,
\end{equation}
where $N_0$ is the integral upper unipotent radical
of type $(3,1)$, with probability measure.
See \cite[(2.8.8), (3.0.6)]{CLW22} for the exponent.
We use the smaller radical in \eqref{eq:faminus}
even at levels where the upper triangular group
on the first three entries does not fix the forms.
Let $\delta_v$ be a finite character of
$\mathbf Z_p^\times$, extended by one at $p$.
We use the same notation for its pullback by
inverse geometric reciprocity to the local group.

\begin{proposition}\label{prop:faclass}
Consider a fixed finite level cuspidal space as
above, or a subspace stable under the operators
below. Require its vectors to be fixed by $N_0$
and to transform under right translation by
$\operatorname{diag}(1,1,1,d)$ for
$d\in\mathbf Z_p^\times$ by $\delta_v(d)^{-1}$.
Assume stability under $U^-$ and the good split
spherical operators in both orientations. On the
sum of generalized eigenspaces of $U^-$ with
unit eigenvalue these operators are simultaneously
semisimple. For each joint system with $U^-$
eigenvalue $u$ there is a continuous semisimple
representation $\sigma$ of $G_{K,S}$ in dimension
four over a finite extension of $\mathbf Q_p$,
where $S$ contains $p$, the bad places of the group
and the level. It has the following properties.
\begin{enumerate}
\item At every good split prime $\ell$ the
geometric Frobenius polynomial in the indicated
orientation is
\[
    1+\sum_{i=1}^4(-1)^i\ell^{-i(5-i)/2}T_i Z^i,
\]
where $T_i$ denotes the eigenvalue of the double
coset of $\operatorname{diag}(\ell 1_i,1_{4-i})$
with compact volume one. There is a nondegenerate
symmetric pairing with
$\sigma(g)^*=\epsilon(g)\sigma(cg^{-1}c)$.
\item The representation is de Rham at $p$, with
numbers
\[
   H_w=\{-h-1,-h,1-h,t-2\},\qquad H_v=-1-H_w .
\]
There is a $D_v$-stable line of character
\begin{equation}\label{eq:faline}
          \epsilon^{t-1}\delta_v\,\mathrm{unr}(u),
          \qquad \mathrm{unr}(u)(F_v)=u .
\end{equation}
\item No distinct pair of constituents
$\theta,\epsilon(\theta^c)^{-1}$ occurs with
$\theta$ a global character of inertia
$\epsilon^{t-1}\delta_v$ at $v$.
\end{enumerate}
\end{proposition}

\begin{proof}
Fix an identification $\overline{\mathbf Q}_p
\simeq\mathbf C$ compatible with the chosen
embeddings. Work first in one irreducible
cuspidal representation contributing at infinity.
We spell out the weight change from
Proposition~\ref{prop:ftclass}. In the standard
projection the holomorphic lowest compact type
has weight $(h,h,h,-t)$. Indeed the compact
elements $(A,d)$ on the two orthogonal spaces
act on the two parts of the complex tangent
space of the PEL abelian variety by $A$ and
$\bar d=d^{-1}$. Evaluating a differential
tensor on the translated tangent frames gives
the right type $\det(A)^h d^{-t}$. The scalar
holomorphic discrete series condition is
$h+t\ge4$ in \cite[\S2.7]{CLW22}. For the
holomorphic ordering with positive noncompact
roots $e_i-e_4$ for $1\le i\le3$, the compact
and noncompact half sums are $(1,0,-1,0)$ and
$(1/2,1/2,1/2,-3/2)$. Adding the first and
subtracting the second from the lowest type
gives the Harish--Chandra parameter
\[
          (h+1/2,h-1/2,h-3/2,-t+3/2).
\]
The conjugate standard parameter has opposite
entries. These are distinct half integers, and
the discrete series is cohomological. Indeed
subtracting the full half sum gives a dominant
integral weight, and its central character on
the compact scalar circle has even exponent
$3h-t$, allowing an algebraic extension trivial
on the positive real scalars.

Apply the global construction in the proof of Proposition~\ref{prop:ftclass}
to these regular half-integral infinitesimal entries, using
\cite[Theorem~1.1]{Shin} and \cite[Theorem~2.1.1]{BLGGT}.
The strings $\pi_i|\det|^b$ of degree $d_i$ are twisted there by
$s_b=b+(d_i-4)/2$ and the resulting Galois representations by Tate twist two.
The net norm shift is $b+1/2$, so the Hodge numbers are the negatives of the
displayed infinitesimal entries minus $1/2$. The same normalization gives
the good polynomial, purity of weight $-1-2b$, and the symmetric pairing
(from total oddness at $b=0$ and evaluation on the paired opposite terms).
The finite coefficient fields of these representations admit a finite
common extension; all good traces and hence all traces by density are
defined over a finite extension.

For the local factor $\Pi_w$, the averaging identity in the proof of
Proposition~\ref{prop:ftclass} (with exponent $t$) shows that every vector
in the kernel of the projection to the unnormalized Jacquet module is
killed by an iterate of $U^-$. Hence the projection is injective on every
generalized eigenspace with nonzero eigenvalue. Since the parabolic modulus
at $a$ is $p^{-3}$, the normalized Jacquet operator is $p^{t-3/2}$ times
the action of $a$.

A unit eigenvalue $u$ therefore requires a
degree-one character $\alpha$ of the normalized
cuspidal support of $\Pi_w$ with
\[
          \alpha|_{\mathbf Z_p^\times}
                  =\delta_v^{-1},\qquad
           u=p^{t-3/2}\alpha(p)^{-1}.
\]
Indeed take the normalized Jacquet module in
the geometric lemma for induction of the
supercuspidal support. The given irreducible
representation is a subquotient and Jacquet
restriction is exact. The nonzero layers are
indexed by choices of a single degree-one
factor for the last slot. Splitting any
higher degree factor between the two slots
would require a proper Jacquet module of a
supercuspidal. The other factors occur in
their original order on the first block,
induced there. On each such layer the last
factor acts by its character.

By the semisimplified compatibility of
\cite[Theorem~1.2.1]{AHTW} applied to the same
regular algebraic cuspidal twists over $K$,
the Weil parameter at $v$ contains
$\alpha^{-1}|\cdot|^{1/2}$, using contragredience
and the net shift. This constituent has geometric
Frobenius $p^{1-t}u$. Its normalized Newton slope
$1-t$ is the least Hodge number at $v$. The lowest-slope argument in the proof of Proposition~\ref{prop:ftclass}
applies with least Hodge number $1-t$: after a finite Galois extension giving
semistability, the lowest Newton subspace is stable under descent and
monodromy, has rank one by regularity and weak admissibility, and determines
a potentially semistable rank-one subrepresentation. Its Weil character is
the one just found, by multiplicity one.
Removing $\epsilon^{t-1}$ removes the unramified
Weil factor of value $p^{1-t}$. The remaining
finite inertia and Frobenius value give
\eqref{eq:faline} by rank-one compatibility.

In particular only one layer, counted with
multiplicity, can give this unit slope.
The generalized $u$-part on the normalized
Jacquet module is acted on by the scalar $u$
for the normalized operator. Indeed the
product of the linear factors from the layers
kills the module and $u$ is a simple root.
This descends to all subquotients. Injectivity
of the Jacquet projection proves semisimplicity
on the unit part before projection as well.
The cuspidal decomposition is a direct sum
with multiplicities and the good spherical
operators act by scalars there. Thus the joint
assertion follows, including on invariant
subspaces by restriction.

Finally, a global character $\theta$ as in part
three has numbers $a_0,1-t$ at $w,v$.
The ray class argument of the proof of Proposition~\ref{prop:ftclass} uses only these two numbers
and finite residual factors on local units.
It gives weight $a_0+1-t$ at good split places.
Thus $|a_0-(t-2)|=|2b|\le3$ by purity.
The distinct paired constituent would have
number $t-2$ at $w$, forcing $a_0$ to be
a different entry because of regularity.
But even $1-h$ is at distance $h+t-3>3$
from $t-2$. This proves the exclusion.
\end{proof}

\section{Lifting a congruence at all ordinary cusps}
\label{sec:falift}

Fix a neat tame level and good split odd prime $p$.
Use the PEL moduli space for the Hermitian
similitude group of signature $(3,1)$, of
rational rank one modulo centre, with self-dual
lattice at $p$. Let $X\to Y$ be the toroidal
to minimal morphism at hyperspecial level at $p$.
Here $X,Y$ are schemes, unrelated to the
Iwasawa variables. Work over finite coefficient
integers $\mathcal O$ with uniformizer $\varpi$.
Write $\mathcal I$ for the ideal of the reduced
relative toroidal boundary and
$\omega=\det\omega^+\otimes\omega^-$ for the
parallel Hodge line. Take a lift $E$ of a power
of the Hasse invariant, of weight $k_E$ divisible
by $p-1$, from $Y$. Denote the nonvanishing open
by $Y^\circ$, with pullback $X^\circ$.
We use the standard good reduction PEL
compactification, Hasse and ordinary torsion
descriptions as in \cite[\S\S2.2--2.5,4.2,4.7]{CLW22}.
In particular $X$ is smooth, the boundary is a
relative Cartier divisor, $\omega$ is pulled
back from an ample line and $Y^\circ$ is affine.

On the $\varpi$-adic completion of $X^\circ$
take the full multiplicative frames of exponent
$d\ge1$, a finite \'etale cover $\mathscr T_d$.
These frame the multiplicative group of level
$p^d$ by
$\mu_{p^d}\otimes D_0$, with ranks three and one
on the positive and negative sides. Write
$\mathscr T_{d,r}$ for reduction modulo
$\varpi^r$. In the generic interior take level
\[
    K_d=\{g\in G(\mathbf Z_p)\mid
          g|_{D_0}=1\pmod {p^d}\}.
\]
Thus, writing the split coordinates as $(g^+,\nu)$,
we require
\[
     g^+\equiv
          \begin{pmatrix}1_3&*\\0&d_4\end{pmatrix},
            \qquad \nu/d_4\equiv1\pmod {p^d}.
\]
The first congruence is also modulo $p^d$.
In particular we mark the actual negative
multiplicative frame. Allow a finite extension
of the coefficients containing $\mu_{p^d}$ and
fix a generator, so that these frames give
ordinary generic level structures. The action
of $D=(\mathbf Z/p^d)^\times$ is the right
action from the last diagonal in the positive
matrix, of similitude one. It multiplies the
negative frame by the inverse unit and leaves
the positive frames unchanged. We let this
action operate by pullback on sections.

\begin{theorem}\label{th:falift}
Take a character $\eta:D\to\mathcal O^\times$,
an even $m\ge0$, and $r\ge1$ with
$p^d\in(\varpi^r)$. Given a section
\[
   f_r\in H^0(\mathscr T_{d,r},
              \mathcal I\,\mathcal L_{0,m})[\eta]
\]
where brackets mean the specified eigencharacter,
there exist classical cusp forms of bundle
$\mathcal L_{h,m+h}$, level $K_d$ at $p$ and
the same tame level, transforming by $\eta$.
Their restrictions are integral on the ordinary
formal cover and there agree modulo $\varpi^r$
with $E^{h/k_E} f_r$. We can use all sufficiently
large $h$ divisible by a suitable multiple of $k_E$,
and require any additional fixed divisibility of
$h$. In the differential frames the congruence
is simply with $f_r$. The assertion includes the
case $p\mid\#D$.
\end{theorem}

\begin{proof}
We give the geometric and approximation steps
separately.

\emph{Lifting in the ordinary open.}
The quotient of $\mathscr T_d$ by $D$ is finite
\'etale over the completed base, and the map
to the quotient is a $D$-torsor. Equivariant
sections descend to a line bundle on this
quotient by the character law. This is ordinary
faithfully flat descent, valid on every
thickening with no character projector. The
bundle before imposing vanishing on the boundary
reduces to a bundle from a finite local system
on the special fibre. Indeed the character
line has this description and the Hodge factors
are trivialized modulo $p$ by the full frames
through invariant differentials on the
multiplicative group. The frame changes are
constant matrices. Denote the bundle on the
special fibre of the quotient by $\mathcal M$.

We recall why tensoring by $\mathcal I$ gives
$H^1=0$ there. The morphism from this special
fibre to $Y^\circ$ modulo $\varpi$ is proper
and finite off the cusps. The geometric reduced
fibres at the cusps are disjoint unions of
abelian varieties after choosing origins. In
fact the rank-one boundary at neat level is
a torsor under an abelian variety over the
zero-dimensional definite Shimura variety,
and a connected finite \'etale cover of an
abelian variety over an algebraically closed
field is again an abelian variety. The finite
stabilizers on the torus data are trivial by
neatness.

The conormal line on each such component is
ample. Here is the positivity argument in the
rank-one torus chart. The character line for
the first positive index is the conormal line,
since the cone is a ray. In the usual PEL
description by the Poincar\'e biextension, a
positive multiple of this index is given by
a nonzero period lattice element $y$ paired
with its image under the polarization map
$\phi$ to the character lattice. Indeed the
Hermitian index lattice has rank one, and
one may clear the finite level denominators.
The associated line, up to inversion convention
for functions on a torsor, is the pullback of
the Poincar\'e bundle by
\[
           (c^\vee(y),c(\phi y))
               =(c^\vee(y),\lambda_B c^\vee(y)),
\]
where $B$ is the abelian part,
$c^\vee,c$ are the period and extension maps
and $\lambda_B$ is its polarization. This follows
by evaluating the trivialization of the pulled
back biextension in the torus datum at
$(y,\phi y)$. Evaluation at $y$ is an isogeny
up to translation and level isogenies, since
the period module has rank one over $\mathcal O_K$
and a nonzero $y$ generates up to finite index.
The polarization graph pulls the Poincar\'e
bundle back to an ample line by the theorem of
the square. Thus the conormal or its inverse
is ample, also after finite \'etale pullback.
Only the former is possible. A nonzero local
function at the contracted cusp vanishing at
that point and nonzero generically on the
adjacent interior pulls back with a finite
positive order along the component. Its initial
form is a nonzero section of a positive power
of the conormal line on that component, excluding
an anti-ample line. Here one works on the
corresponding component of the minimal space,
using that the contraction is an isomorphism
on the interior before the finite cover.

The local system on a geometric boundary
component has a filtration by characters after
extension of the residue field, since the
\'etale fundamental group is abelian. The
resulting line bundles are torsion. Each
positive power of the conormal line tensored
by any of them is ample, and ample lines on
an abelian variety have no higher cohomology.
This also follows by translating to a symmetric
line, pulling back by prime-to-$p$ multiplication
and using Serre vanishing and the trace
splitting. Hence the sheaves
$\mathcal M\otimes\mathcal I^j/\mathcal I^{j+1}$
have no higher cohomology for $j\ge1$.
The point ideal and boundary ideal define
cofinal filtrations near each fibre because
their radicals agree there. Formal functions
for the proper contraction, using the successive
boundary quotients just considered, gives
vanishing of the higher direct images of
$\mathcal I\mathcal M$. Affineness proves the
claimed vanishing.

The descended bundle with the boundary ideal
is flat over $\mathcal O$ on the formal quotient.
Its consecutive reduction kernels are copies of
$\mathcal I\mathcal M$. Thus $f_r$ lifts successively
to a compatible integral section with its exact
character on $\mathscr T_d$.

\emph{The ordinary factor.}
Normalize $X$ in the generic interior cover
of level $K_d$, obtaining a finite map $X_d\to X$
by excellence. This normalization is only used
to approximate sections. We check that over the
completion of $X^\circ$ the ordinary frame cover
is an open and closed factor. On an affine chart
of the base completed along $\varpi$, the finite
normalization algebra remains normal, by regularity
of completion for excellent rings. The finite
\'etale frame algebra is normal as well.

To see the generic inclusion over this chart,
the compatible multiplicative embeddings on
the thickenings give a group scheme embedding
over the complete ring into the semiabelian
scheme. Indeed one may work on completed affine
charts small enough that some affine open of
the semiabelian scheme contains the identity
over the chart. On the special fibre the source
is supported on its identity section. Maps
from the finite source on all thickenings
therefore take values in this affine open and
give a map over the complete ring. Equalities
of the group maps follow by separatedness and
completeness on the finite source and its
products. The map is a closed immersion by
surjectivity of the affine ring map modulo
$\varpi$ and Nakayama applied to its finite
module cokernel. The same construction works
over the finite frame algebra. Isotropy on
the interior follows from the multiplicative
subgroup description, or by triviality of
pairings from a multiplicative group to its
\'etale dual on the thickenings of interior
charts. For the latter check, restriction from
the completed chart to completed interior is
injective on functions since the local equation
of the flat boundary is a nonzerodivisor on
every reduction.
For an identity on the algebraic interior of
the completed chart, localize by the boundary
equation before this restriction. The source
coordinate algebras are finite flat, so the
same injectivity holds there.

On the characteristic-zero interior a frame
gives a level structure by the chosen root of
unity and completion of an isotropic basis.
In split coordinates the three positive
vectors span a direct summand and the negative
vector generates its annihilator, so extensions
form exactly one $K_d$-orbit. The frame is
recovered from the orbit. Thus this is an
inclusion of finite \'etale covers, hence a
direct factor at the fraction fields. The
two normal finite algebras on that factor are
the integral closure of the same base in
these fraction fields. This identifies them
on each completed chart. The identifications
glue and are $D$-equivariant by their specified
restriction on the generic interior.

\emph{Approximation and clearing.}
Extend the lifted section by zero on the other
formal factors. On $X_d$ use the pullback of
$\mathcal L_{0,m}$ times the extended ideal
$\mathcal I\mathcal O_{X_d}$. Push forward to
$Y$ and take the kernel of the simultaneous
operators $g-\eta(g)$ for $g\in D$ on this
coherent sheaf. Over the affine $Y^\circ$,
formal functions for $X_d\to Y$ and exact
completion of finite modules identify sections
on the formal scheme with character $\eta$
with the completion of this kernel on the open.
Consequently approximation modulo $\varpi^r$
is possible by an algebraic section on the open
with the exact character. Multiplication by a
sufficiently high power of $E$ extends it to
$Y$ with the corresponding parallel twist, by
localization at a section of an ample line.
All higher powers work by further multiplication.
The projection formula gives sections on $X_d$.

On the generic fibre pull these sections back
to the compatible toroidal compactification
of the indicated level. Its map to $X$ factors
through the normalization by normality and
the generic level map. All its boundary divisors
map into the hyperspecial boundary, so the
extended ideal imposes cuspidality at every
cusp. The sections still restrict to the
indicated approximations on the ordinary
factor. Finally, the Hasse invariant in the
multiplicative differential frames is one in
characteristic $p$, by Verschiebung on the
multiplicative group. The frames give
differential bases modulo $\varpi^r$ because
$p^d\in(\varpi^r)$. Thus a sufficiently
$p$-divisible power of $E$ evaluates to one
modulo $\varpi^r$ by the binomial theorem.
This proves the weight and congruence assertions.
\end{proof}

\section{The integral action on ordinary restrictions}
\label{sec:fatrace}

Use $K_d$ and the full frame cover of
\S\ref{sec:falift}. Keep the convention of
\S\ref{sec:faclass} on the real centre.
By an integral restriction of a classical section
we mean that its restriction to the ordinary
formal factor extends integrally there in its
Hodge bundle. All classical sections below are
holomorphic at the boundary.

\begin{proposition}\label{prop:fatrace}
The good split spherical operators of similitude
one and $U^-$ of \eqref{eq:faminus} preserve
level $K_d$, the last-unit eigenspaces, and
integrality of ordinary restrictions. On reducing
modulo $\varpi^r$ with $p^d\in(\varpi^r)$ and
using the full frames to evaluate sections, their
actions on restrictions are independent of the
even scalar weights $(h,h,h;t)$ of
\S\ref{sec:faclass}. In particular congruences of
the evaluated functions, even in different
weights, are preserved by these operators.

At each fixed weight and level, over a finite
coefficient extension, the image of the classical
space on the ordinary factor has a full stable
lattice of integral restrictions. The assertion
holds also for its cuspidal image.
\end{proposition}

\begin{proof}
For the level at $p$ write the compact subgroup
by block elimination as $N_0 M_d\overline N_d$
with $M_d$ in the Levi and lower entries in
$p^d\mathbf Z_p$. The Levi normalizes $N_0$ and
commutes with $a$. The domain of the integral
in \eqref{eq:faminus} gives representatives
$n(u)$ with $u\in(\mathbf Z/p)^3$, where $n(u)$
has last column $(u,1)^t$. Indeed
$a^{-1}n(u)a=n(u/p)$. The subgroup
$K_d\cap a K_d a^{-1}$ contains $M_d$ and
$\overline N_d$ and meets $N_0$ in $N(p\mathbf Z_p)$.
Thus the normalized sum over the representatives
preserves level, and the last diagonal units
normalize the summation and the level.
All operators preserve cuspidality by right
translation.

There is a preliminary extension observation.
Every classical section has bounded denominators
on the formal factor. In characteristic zero the
toroidal compactification at level $K_d$ is the
finite normalization above the hyperspecial
toroidal compactification. In fact it is normal,
the map is proper and finite on the interior,
and on the rank-one boundary it is finite by
the finite map of cusp labels and the isogenies
of the abelian torsors induced by changing level.
There is only one ray, so no subdivision is
needed. This proves finiteness by properness and
quasi-finiteness. The generic Hodge bundles are
pullbacks under change of level. Thus multiplying
by a power of $\varpi$ gives an integral section
on the finite normalization, by clearing on
finitely many trivializations. To check
integrality and congruences on the ordinary
factor it suffices to do so on its formal
interior. Indeed a local equation of the boundary
is regular modulo every $\varpi^s$ by flatness
of the boundary, also on the \'etale covers.
This gives injectivity on sections of the bundles
under restriction on every reduction. Apply this
to sections after clearing denominators, including
to check any required divisibility by $\varpi^s$.

The good split operators are sums over prime-to-$p$
quasi-isogenies with their transports of frames.
Their similitudes are one. Each transport identifies
multiplicative groups at $p$ and their invariant
differentials, so these sums preserve integrality
and give the same operation on functions in the
frames. More explicitly one can first add the
finite \'etale level at the good prime needed to
label the cosets and then descend the sum.

For the $p$-correspondence let $A$ now denote the
ordinary abelian scheme on a formal interior chart.
Write $M^\pm$ for its multiplicative $p$-divisible
groups and $B^\pm$ for the \'etale quotients,
of heights $(3,1)$ and $(1,3)$ respectively,
in positive and negative order. Consider the
subgroups $C^+\subset A[p^2]^+$ containing
$M^+[p]$ such that $C^+/M^+[p]$ is the image
of a splitting of
\[
 0\longrightarrow M^+[p^2]/M^+[p]\longrightarrow
 A[p^2]^+/M^+[p]\longrightarrow B^+[p^2]
                   \longrightarrow0.
\]
Set $C^-$ equal to the annihilator of $C^+$
in $A[p^2]^-$ and put $C=C^+\oplus C^-$.
These choices form a finite flat cover of
degree $p^3$. Indeed after trivializing the
\'etale group one lifts one generator fppf
locally, and any lift gives a splitting since
the middle group is killed by $p^2$. The
differences form the group of homomorphisms
from $\mathbf Z/p^2$ to $M^+[p^2]/M^+[p]$,
locally $\mu_p^3$ after framing.

Write $\pi:A\to A/C$ for the quotient.
The new polarization pulls back to $p^2$ times
the old one by maximal isotropy. The negative
annihilator meets $M^-$ trivially by perfection
against $B^+[p^2]$, since $C^+$ surjects onto
that quotient. Its image in $B^-$ is precisely
$B^-[p]$ by annihilation of $M^+[p]$ and the
rank $p^3$. In particular the quotient is
ordinary. On multiplicative groups the maps
to the new ones are multiplication by $p$ on
the positive part after identifying
$M^+/M^+[p]$ with $M^+$, and the identity on the
negative part under the induced identification.
These identifications transport frames at
exactly level $d$. In particular division of
the positive map by $p$ here is the canonical
factorization through $[p]$ on the divisible
group and needs no choice of a level-$d+1$
marking. This defines the second projection
on the ordinary correspondence.

For the first projection the trace divided by
$p^3$ on functions is integral. Fppf locally
the splitting torsor is $\mu_p^3$. In the basis
of monomials of exponents from $0$ to $p-1$
in its three coordinates the trace of multiplication
is $p^3$ times the constant coefficient, since
each nonidentity monomial permutes the basis
without fixed points. This divided map descends,
either on flat trivializations before reduction
or by invariance of the constant coefficient
under translations of the torsor. In particular for $p=3$ the descended operation
is integral already on the flat base. If a change of
the \'etale generator or of the multiplicative
coordinates changes the monomial basis, it permutes
the character indices fixing the identity. A
translation multiplies each monomial by a unit and
fixes the constant. Thus descent identifies the
constant-coefficient maps on the overlaps.
Its reduction
is defined even when $p^3$ is zero in the base.

We check that this calculation gives the
adelic normalization, including the centre.
In the generic interior, in a Tate basis adapted
to the multiplicative groups, the quotient
lattices are given by the matrices
\[
   b_u=p^{-1} n(u)a
\]
in the positive factor with similitude $p^{-2}$.
Indeed the first three vectors are divided by
$p$ and a lift of the last \'etale vector, changed
by the three entries of $u$, is divided by $p^2$.
These give exactly the splitting choices, and
the negative lattices are forced by duality.
The induced markings are the frames just
described. This agrees with the matrices in
\cite[(2.8.3)--(2.8.6)]{CLW22}.

Here are the scalars in the comparison. For
finite lattice marking $g_f$ set
\[
        c(g_f)=\prod_\ell \ell^{-v_\ell(\nu(g_\ell))},
                         \qquad k=3h+t .
\]
In the complex lattice description, evaluate
the differential tensor on the real-place
translated tangent frames and multiply by
$(\nu(g_\infty)c(g_f))^{-k/2}$. This is the
adelic convention fixed above. Indeed rational
left multiplication transports the lattice
and frames, multiplying $c$ by the inverse
rational similitude and $\nu(g_\infty)$ by
that similitude. Real scalar multiplication
by $r>0$ scales the evaluation by $r^k$, which
the displayed factor cancels. Replacing $g_f$
by $g_f b_u$ multiplies $c$ by $p^2$ and
keeps the real frames. The lattice inclusion
is the quotient map $\pi$, so the corresponding
right translation uses $p^{-k}\pi^*$ on
differentials. This comparison of algebraic
correspondences applies over the coefficient
field as well, with the above choice of roots
for the finite frames.

Let $z^p$ be the central finite element equal to
$p^{-1}$ away from $p$ and one at $p$. Since the
real positive scalar acts trivially and the
rational scalar $p^{-1}$ acts trivially globally,
\[
             R(n(u)a)=R(z^p) R(b_u).
\]
The tame translation is integral and independent
of weight, being just a change of prime-to-$p$
marking by units. Thus $U^-$ is this translation
times the divided trace of the second pullback
with the line map $p^{-3h}\pi^*$, since
$p^t p^{-k}=p^{-3h}$. In the transported
multiplicative frames the ordinary differential
pullback has factor $p^{3h}$, by the maps on
$M^\pm$. To check the divided line map before
reduction one can trivialize the multiplicative
groups to arbitrarily high level and take
compatible differential bases in the limit.
Equivalently the invariant differentials of the
abelian scheme and its multiplicative group
agree on the formal ordinary base, by the
isomorphisms on all reductions. Division then
leaves exactly the identification of the two
bases, already defined modulo $\varpi^r$ from
level $d$ for $p^d\in(\varpi^r)$. The divided
trace calculation proves integrality and
weight independence on the interior and hence
the asserted congruences. We use $p^{-3}$ for
this trace throughout, as in (2.8.6) of
\cite{CLW22}, in view of the different exponent
printed on the last trace arrow on p.~13 there.

Finally the integral restrictions in any one
finite-dimensional image over a finite coefficient
field contain a lattice by bounded denominators
of each basis element. They contain no nonzero
vector divisible there by every power of $\varpi$,
by separatedness of the formal sections.
They are bounded as well. Otherwise there would
be a sequence of primitive vectors in a fixed
lattice belonging to $\varpi^j$ times the
integral restrictions for arbitrarily large $j$.
A convergent subsequence has primitive limit
by compactness, and every one of these submodules
$\varpi^j$ times the integral restrictions is
closed since it contains an open lattice.
This contradicts separatedness. The integral
restrictions therefore form a full lattice.
The same calculations kill the restrictions
of any image-zero vectors under each operator,
so the actions descend to the images and
preserve these lattices.
\end{proof}

\section{The two strict determinants for odd primes}
\label{sec:threeblocks}

Take an odd prime $p$, a newform $f$ of weight at least two
and a branch $b$ with $W=\bar\rho_{f,\rm ar}\bar\omega^{-b}$
absolutely irreducible. Use the data of
Theorem~\ref{th:fichoice}. In this section $G$ denotes
the auxiliary modular form, and the group in
Theorem~\ref{th:facolumn} is $G_{K,S}$. Enlarge the
coefficient integers $\mathcal O$ as necessary. Fix a
rational support $S$ containing infinity, $p,q$,
the ramification and all bad primes of the levels
and group used below. Over $K$ take all places above $S$.

Let $\Gamma_K$ be the maximal free abelian pro-$p$
quotient of the Galois group of $K$ unramified outside
$p$. Write $\Psi_K$ for the projection. The two local
principal unit groups map into $\Gamma_K$ with finite
cokernel and trivial kernel. Indeed the ray class sequence
has finite class group quotient and the global units
$\{\pm1\}$ contribute no principal units. Thus their
product maps injectively to the pro-$p$ group before
passing to its free quotient and intersects its finite
torsion subgroup trivially. Conjugation interchanges the
two factors. As two is invertible, $\Gamma_K$ has the
direct product decomposition into plus and minus lines.
The plus line maps isomorphically to
$\Gamma=1+p\mathbf Z_p$ by the principal cyclotomic
character $\Psi=\epsilon/\omega$. This map is onto since
it takes the local principal generator $\gamma=1+p$
at $v$ to $\gamma$. Use this plus generator and a minus
generator in $A=\mathcal O[[\Gamma_K]]=\mathcal O[[X,Y]]$,
with the two group elements denoted by $1+X,1+Y$.
We can normalize the minus generator so that the images
of $\gamma$ at $v,w$ by geometric reciprocity are
\[
       (1+X)(1+Y)^{r_0},\qquad
       (1+X)(1+Y)^{-r_0}
\]
respectively, with $r_0$ a nonnegative integral power
of $p$. The exponent before normalization is nonzero
by independence of the two images. For an element of
the rational Galois group use $[\Psi]$ for its
principal character embedded in the plus line. Then
$[\Psi_K][\Psi_K^c]=[\Psi]^2$ on $G_{K,S}$.

Let $\zeta_{\rm ar}=\chi_N\omega^{d_0}$ in the arithmetic
Frobenius convention. The character is even. There is a
finite Galois character $C$ over $K$, trivial on both
principal unit groups above $p$, satisfying
\[
               C C^c=\zeta_{\rm ar}^{-1}|_{G_{K,S}}.
\]
Indeed all conductor primes of $\zeta_{\rm ar}$ split.
Under geometric reciprocity prescribe the restriction
of $\zeta_{\rm ar}^{-1}$ on the first unit group at
each such prime and the trivial character on the
second. Take the trivial character on all other
finite unit groups. This kills $\{\pm1\}$ by evenness
and extends to a finite ray class character by taking
roots over the finite class quotient. Its restriction
to rational ideles agrees with $\zeta_{\rm ar}^{-1}$
on all finite units, hence everywhere since the
narrow class group of $\mathbf Q$ is trivial.
Multiplying each idele by its conjugate now proves
the assertion by compatibility with norm.

Put
\[
 \rho_0=T_{G,\rm ar}\omega^{-a},\qquad
 \rho=C\rho_0|_{G_{K,S}},\qquad
 \mathsf a=C\omega^e[\Psi_K],\qquad
 \mathsf a'=\epsilon(\mathsf a^c)^{-1}.
\]
Here $T_{G,\rm ar}$ is a stable rank-two lattice in
the arithmetic Galois representation with determinant
$\epsilon\chi_N\omega^{2a+d_0}$. One has
\[
 \begin{split}
 V&=\rho\mathsf a^{-1}
   =(T_{G,\rm ar}\omega^{-a-e})|_{G_{K,S}}[\Psi_K]^{-1},\\
 \kappa&=\epsilon\zeta_{\rm ar}\omega^{-2e}[\Psi]^{-2},
 \qquad \mathsf a'/\mathsf a=\kappa|_{G_{K,S}} .
 \end{split}
\]
In particular $\kappa$ is odd. The perfect symmetric
pairing on the middle block is
$(x,y)\mapsto\det(x,\rho_0(c)y)$ after choosing
a generator of the determinant line. Symmetry follows
from $\rho_0(c)^2=1$ and $\det\rho_0(c)=-1$.
Evaluating at $(\rho(g)x,\rho(cgc)y)$ multiplies
the pairing by $C(g)C^c(g)\det\rho_0(g)=\epsilon(g)$.
This is the required adjoint rule. The outer blocks
pair by the hyperbolic form. Dividing the prescribed
sum by $\mathsf a$ and reducing at the maximal ideal
of $A$ gives the three blocks of
Corollary~\ref{cor:threedistinct}.

Take the strict complexes of \S\ref{sec:ftstrict}, at $v$
over $K$ and at $p$ over $\mathbf Q$. The other
finite prime $q$ belongs to the support. Thus the
square presentations there give
\[
 (\Delta_0)=\operatorname{Fitt}_{A,0}\mathscr X_K(V),
 \qquad
 (Q)=\operatorname{Fitt}_{A,0}\mathscr X_{\mathbf Q}(A(\kappa)).
\]
The generators need not be nonzero for the finite
inequality. We use $v(0)=+\infty$ for the valuation
normalized by $v(p)=1$, distinguishing it from the place
$v$ by its argument.

\section{A finite congruence criterion for the reverse inclusion}
\label{sec:fafinal}

Keep the prescribed sum
$\sigma_0=\mathsf a'\oplus\rho\oplus\mathsf a$,
common support, generators $(\Delta_0,Q)$ and
local coordinates of \S\ref{sec:threeblocks}.
Choose a neat tame level as in \S\ref{sec:falift}
and include its bad primes in the support.
For $j\ge1$, with $N$
a power of $p$ divisible by $r_0$ let
\[
 \begin{split}
   m=m_j&=2(p-1)N^2p^j,\qquad y_j=\gamma^{m/(2r_0)}-1,\\
   x=x(j,\zeta)&:\quad
       (1+X,Y)\longmapsto
                       (\gamma^{m/2-1}\zeta^N,y_j).
 \end{split}
\]
Here $\zeta$ has exact order $p^n$ with $n\ge1$ and
$d_n=(p-1)p^{n-1}$. Use
$\operatorname{rec}_v$ and $F_v$ of
\S\ref{sec:faclass}. On inertia define
$\delta_v=\mathsf a_x\epsilon^{1-m}$.
This is a finite character of the local unit
group since the value of $[\Psi_K]_x$ at the
local principal generator is
$\gamma^{m-1}\zeta^N$. Extend it by one at $p$.

Let $\mathbb T$ be the polynomial algebra over
$A$ on $U$ and one good split trace operator in
each orientation for each good split prime
outside $S$. Act by $U^-$ and $\ell^{-2}T_1$
respectively. Define $\lambda:\mathbb T\to A$
by
\[
    \lambda(U)=\mathsf a(F_v),\qquad
    \lambda(\ell^{-2}T_1)=
        \operatorname{tr}\sigma_0(\mathrm{Fr}_{\mathfrak l}).
\]
Here $\mathfrak l$ indicates the chosen orientation
and Frobenius is geometric. These prescriptions
define a character of an abstract polynomial
algebra independently of any eigenform.

\begin{theorem}\label{th:facriterion}
Fix a point $x$ as above, a finite coefficient
extension with integers $\mathcal O_x$ containing
its values, uniformizer $\pi_x$ and ramification
index $e_x$. Fix $r\ge1$ and take $d$ so that
$p^d\in(\pi_x^r)$, $\delta_v$ factors through
$(\mathbf Z/p^d)^\times$ and the frame convention
of \S\ref{sec:falift} is defined, enlarging
coefficients and scaling $r$ by the relative
ramification index if needed.

Suppose on the full ordinary cover there is
a section
\[
   f_r\in H^0(\mathscr T_{d,r},
           \mathcal I\,\mathcal L_{0,m})[\delta_v^{-1}]
\]
whose image in the Hodge line modulo $\pi_x$ is
nonzero. On the formal interior, evaluated in
the frames modulo $\pi_x^r$, require it to satisfy
the eigenrelations $\lambda_x$ for the good
split trace operators and $U^-$ of weight
$(0,0,0;m)$, with actions as in
\S\ref{sec:fatrace}. Then
\begin{equation}\label{eq:facrit}
                   v(\Delta_{0,x}Q_x)\ \ge\ r/e_x .
\end{equation}
The eigenrelations are only required modulo
$\pi_x^r$. There is no residual separation
assumption at $p$ in this inequality.
\end{theorem}

\begin{proof}
Choose a large even $h$ as in
Theorem~\ref{th:falift}, divisible also by
$(p-1)p^s$ for sufficiently large $s$ that
$\gamma^h\equiv1\bmod\pi_x^r$. Put $t=m+h$.
Let $x'$ be given by keeping $Y=y_j$ and
multiplying $x(1+X)$ by $\gamma^h$. Then
$x'\equiv x\bmod\pi_x^r$ on all of $A$,
and
\[
   \mathsf a_{x'}=\mathsf a_x\Psi^h,\qquad
   \mathsf a_{x'}|_{I_v}=\epsilon^{t-1}\delta_v,
                 \qquad
   \mathsf a_{x'}(F_v)=\mathsf a_x(F_v).
\]
Indeed the plus direction is the cyclotomic
one, $\omega^h=1$, and $\Psi(F_v)=1$.

Take the classical cuspidal lift $g$ of
Theorem~\ref{th:falift}. Use its ordinary
restriction in the finite-dimensional image at
weight $(h,h,h;t)$ with right character
$\delta_v^{-1}$ and let $M$ be the stable
lattice of Proposition~\ref{prop:fatrace} in
this image. Its reduction injects into sections
modulo $\pi_x^r$ in the sense
\[
        M/\pi_x^r M\ \lhook\joinrel\longrightarrow\
                    H^0(\mathscr T_{d,r},\mathcal L_{h,t}).
\]
Indeed a section reducing to zero is divisible
in the integral sections by $\pi_x^r$, by
flatness and gluing of the unique local quotients.
The quotient is still in the given rational
image. The same argument works for every
smaller exponent. By weight independence in
Proposition~\ref{prop:fatrace} and the Hasse
trivialization, the reduction of $g$ in $M$
is primitive and satisfies all the required
eigenrelations modulo $\pi_x^r$. It suffices
to check them on the formal interior. Use $x'$
for the scalar action of $A$ on $M$. Then the
relations give the character $\lambda_{x'}$
at the same precision.

Project $g$ by the ordinary idempotent
$\lim_a(U^-)^{a!}$ on the finite free lattice $M$.
This exists by finite-monoid periodicity modulo each
precision (equivalently the invertible and nilpotent
parts of the finite-dimensional operator).
Since the reduction has unit eigenvalue it is unchanged
modulo $\pi_x^r$. Call its projection $g_0$.

The unit eigensystems in the rational image are
among the finitely many classical cuspidal
systems of Proposition~\ref{prop:faclass},
and their action there is semisimple. Indeed
the image is an operator quotient and the
generalized eigenspace decomposition passes
to quotients. All eigenvalues on this image
are integral by stability of $M$, and belong
to a common finite extension by finite
dimensionality of the algebra of commuting
operators. At each system use $x'$ for the
map on the base. The two orientations give
the required dense trace data by Chebotarev
applied to normal closures over $\mathbf Q$.
Proposition~\ref{prop:faclass} supplies the
sign, absence of paired characters, and the
local line of inertia $\mathsf a_{x'}$ with
geometric Frobenius value the recorded $U$.
On the prescribed sum, after division by the
last character, the residual blocks are
\[
            (\det W)|_{G_K},\qquad W|_{G_K},
                            \qquad\mathbf 1 .
\]
The middle one is absolutely irreducible since
inertia at $q$ maps onto $\operatorname{Gal}
(K/\mathbf Q)$ and acts trivially on $W$.
The determinant is odd over $\mathbf Q$ and
unramified at $q$, so its restriction to
$G_K$ is nontrivial. The pairing and strict
presentations were verified in \S\ref{sec:threeblocks}.
Consequently Corollary~\ref{cor:fafinite}
gives one $\mathcal T\in\mathbb T$ killing
these systems with $\lambda(\mathcal T)
=\Delta_0 Q$. By semisimplicity it kills
$g_0$. Its polynomial action on the primitive
reduction gives
\[
       0=\mathcal T g_0
         \equiv (\Delta_0 Q)_{x'} g_0
         \equiv (\Delta_0 Q)_x g_0
                              \pmod{\pi_x^r M}.
\]
A primitive vector in a free lattice has a
unit coordinate, proving \eqref{eq:facrit}.
This argument requires no control of the size
of the classical spaces as $r,d,h$ vary.
\end{proof}

\subsection{An estimate entirely on the Eisenstein side}

For an integral nonzero ordinary restriction
of a classical vector $E_x$ in weight
$(0,0,0;m)$ let $c(E_x)$ be the greatest
valuation by which it can be divided while
remaining integral in the Hodge line. Define
$c(\partial E_x)$ in the same way after
restriction to the entire ordinary toroidal
boundary, with value $+\infty$ for zero.
We use finite coefficient fields, allowing a
scalar normalization, and put
\[
                     b(E_x)=c(\partial E_x)-c(E_x).
\]
This difference is invariant under rescaling.
It is unchanged upon enlarging the coefficient
field or increasing the frame level by pullback,
since the reductions are detected by faithfully
flat base change and the frame transition is
finite \'etale surjective.

\begin{corollary}\label{cor:fabound}
Fix one of the indicated points $x$.
Let $E_x$ be a classical vector as above,
of some level $K_d$ with fixed neat tame level,
right character $\delta_v^{-1}$, satisfying the
eigenrelations $\lambda_x$ and having nonzero
ordinary restriction. Then
\[
              v(\Delta_{0,x} Q_x)\ge b(E_x).
\]
\end{corollary}

\begin{proof}
Rescale the restriction to be primitive. Reduce
at any positive integral precision $r$ with
$r/e_x\le b(E_x)$, after increasing $d$ and
extending coefficients as needed. Increasing
level preserves the eigenrelations by the
integral defining $U^-$ and unchanged tame
operators. The reduction belongs to the boundary
ideal by flatness of the boundary and the exact
sequence of the closed immersion. It meets
the hypotheses of Theorem~\ref{th:facriterion}.
This proves the inequality, since finite
contents are in the discrete value group,
value zero is automatic by integrality of
$\Delta_0 Q$, and infinite content would force
$(\Delta_0 Q)_x=0$.
\end{proof}

\subsection{What precision is needed from the analytic side?}

Here is a conditional test for the two leading
coefficients. It separates the finite inequality
from any interpolation theorem.
Suppose $Q,\Delta_0,L,T$ are nonzero integral
series over a fixed finite extension of $\mathbf Q_p$,
with $L$ a series in $Y$ and the others in $X,Y$.
Put
\[
   D=L\Delta_0,\qquad F=HT,\qquad R=sD,\qquad
   B_x=F_xQ_x/L(y_j).
\]
Assume $H,s$ are nonzero one-variable analytic germs
at $Y=0$ with $H(0)\ne0$. Write $t=\operatorname{ord}_Y s$
and $s_t=[Y^t]s$. For a nonzero series $P$ denote
its first nonzero $Y$-coefficient by $P^\circ$.
Write $\mu$ for the least valuation of the
coefficients of a one-variable series and $\lambda$
for its first index of that valuation, when they exist.
Assume
\[
 \begin{gathered}
 \operatorname{ord}_Y R=\operatorname{ord}_Y T,\qquad
 m_*=\mu(T^\circ)-\mu(R^\circ)\ge0,\qquad
 l_*=\lambda(T^\circ)-\lambda(R^\circ)\ge0,\\
           t=0\quad\Longrightarrow\quad v(H(0)s_t)\ge0.
 \end{gathered}
\]
The minima exist since $R^\circ=s_tD^\circ$ and
$D,T$ have discrete coefficients.

\begin{proposition}\label{prop:threebudget}
At the above points with both $j$ and $n$ sufficiently
large, $B_x$ is defined and nonzero. For any classical
vector satisfying Corollary~\ref{cor:fabound} one has
\[
 t\,v(y_j)+v(H(0)s_t)+m_*+\frac{Nl_*}{d_n}
                \ \le\ v(B_x)-b(E_x).
\]
The same conclusion holds with $b(E_x)$ replaced
by $r/e_x$ for a single primitive section as in
Theorem~\ref{th:facriterion}. Consequently if the
right side is strictly less than $N/d_n$ along
one sequence with $j,n\to\infty$, then
\[
      s(0)\ne0,\qquad v(H(0)s(0))=0,\qquad m_*=l_*=0.
\]
No analytic construction or comparison of these
numbers with Kato coordinates is assumed in the
finite boundary inequality.
\end{proposition}

\begin{proof}
For any of the integral series $P=D,T,L,Q$ we have
\[
  v(P_x)=\operatorname{ord}_Y(P)v(y_j)
                  +\mu(P^\circ)+\frac{N\lambda(P^\circ)}{d_n}
\]
for independently large $j,n$. Indeed
$v(x(X))=N/d_n$ for $d_n>N$ by the valuation of a
primitive root and $\gamma^{m/2-1}\in1+p\mathbf Z_p$.
After removing the initial $Y$-power, the term of
index $\lambda(P^\circ)$ in the constant coefficient
has strictly least valuation for large $n$. Later
indices have larger valuation and the finitely many
earlier nonzero coefficients have a fixed positive
gap. The terms divisible by $Y$ have valuation at
least $v(y_j)$, which tends to infinity independently.
Also $v(H(y_j))=v(H(0))$ for large $j$. Consequently
\[
 v(D_x/F_x)=-t v(y_j)-v(H(0)s_t)-m_*-\frac{Nl_*}{d_n}.
\]
Use $D_x/F_x=(\Delta_{0,x}Q_x)/B_x$ and the
finite bound to obtain the inequality. The proposed
strict upper bound forces first $t=0$, next
$v(H(0)s_t)=m_*=0$ by nonnegativity, and last
$l_*<1$. The last number is a nonnegative integer.
\end{proof}

Equality with $N/d_n$ would allow $l_*=1$.
In particular a fixed positive valuation loss in a
normalization cannot be discarded in this test.

\addtocontents{toc}{\protect\newpage}

\proofpart{V}{Theta tests and simultaneous auxiliary twists}
Theorem~\ref{th:fajoint} chooses the two CM types at the same conductors. The lattice calculation will also detect the first Jacobi coefficient.

\section{Theta values and the auxiliary characters}\label{sec:fttest}

\subsection{Uniformity for one lattice coset}

We work in the rational position model with two coordinates.
All complex theta values below are compared at $p$
only after the indicated normalization has given
algebraic numbers. Fix an embedding of the algebraic
numbers into $\mathbf C_p$.

\begin{lemma}\label{lem:fttheta}
Let $\Omega(\mathbf Z+\tau\mathbf Z)$, $\Im\tau>0$,
be the period lattice of an algebraic elliptic curve
with good reduction at the chosen odd prime and
a primitive invariant differential in the good model.
Put
\[
  \vartheta_{r,s}=\sum_{k\in\mathbf Z}
        \exp\big(\pi i(k+r)^2\tau+2\pi i(k+r)s\big),
       \qquad r,s\in\mathbf Q .
\]
Then $\vartheta_{r,s}/\vartheta_{0,0}$ is algebraic
and integral at $p$, without a restriction on the
denominators of $r,s$. Also
$(\pi/\Omega)\vartheta_{0,0}^2$ is an algebraic
$p$-unit.
\end{lemma}

\begin{proof}
Use the Jacobi theta function $\vartheta(z)$ with
characteristics zero in the coordinate of periods
$1,\tau$. Its simple zero is
$P=(1+\tau)/2$ modulo periods. Put $T=r\tau+s$
and take $d>0$ clearing both denominators. Write
\[
 R(z)=e^{\pi i r^2\tau+2\pi i r(z+s)}
                \frac{\vartheta(z+T)}{\vartheta(z)} .
\]
Its multipliers under $1,\tau$ are
$e^{2\pi i r}$ and $e^{-2\pi i s}$, so $R^d$ is
elliptic with divisor $d([P-T]-[P])$. The product
of $R(z+jT)$ for $0\le j<d$ is
$e^{\pi i d(d+1)rs}$, by telescoping and
quasiperiodicity. In particular it is a root of
unity. All torsion points in the divisor are
algebraic. A rational function for this divisor
over the algebraic numbers exists by the group
law on the elliptic curve, since $dT=0$. Comparing
the translated product of that function with the
one for $R^d$ shows that the proportionality
constant is algebraic as well.

Pass to a finite extension with all these data
defined. The good elliptic model has a single
irreducible special fibre and translation by $T$
extends to it. All translated functions have the
same vertical order, whose sum is zero by the
product formula just proved. The only possible
horizontal pole of $R^d$ is at $P$, disjoint from
the origin even in the special fibre by injectivity
of reduction on two-torsion. Regularity of the model
therefore gives integrality at the origin. Since
$R(0)=\vartheta_{r,s}/\vartheta_{0,0}$ this proves
the first assertion, also when the value is zero.

For the second, the Jacobi identity for the half-period
values of $\wp$ identifies
$(\pi/\Omega)^2\vartheta_{0,0}^4$ with a difference
of two distinct roots of the Weierstrass cubic,
up to sign. With the given differential these
differences are units. Indeed complete the square
in an integral good equation, with $2$ invertible.
The discriminant is a unit and the three roots are
integral. Passing to the $\wp$ coordinate only
translates the roots and scales their differences
by a unit because the differential is primitive.
Taking the square root proves the assertion.
\end{proof}

Use Haar measure giving $\mathbf Z_p$ volume one
and an additive character trivial exactly on
$\mathbf Z_p$. Write $\mathcal F_p$ for the Fourier
transform in both coordinates, with the dot product.
A standard translate with modulation is the function
\[
        1_{v+\mathbf Z_p^2}(x)\,\psi_p(w\cdot x),
                     \qquad v,w\in\mathbf Q_p^2 .
\]
Its Fourier transform is of the same form up to
a root of unity, by integration on $\mathbf Z_p^2$.

Consider a normalized theta sum, linear in its local
test, at points of a definite unitary group $U$ in
two variables, split at $p$. We make the following
model assumptions explicit.
\begin{enumerate}
\item[(T1)] After the fixed twists the sum is left
$U(\mathbf Q)$-invariant and right $U(\mathbf R)$-invariant.
In rational position coordinates at the identity
of the real group it is the sum over $x\in\mathbf Q^2$
of the product of its finite tests times
\[
       (\pi/\Omega)\exp\big(\pi i\tau(x_1^2+x_2^2)\big),
\]
up to integral constants. A $p$-adic unit multiplying
the normalized answer is also permitted.
\item[(T2)] At the primes $l\ne p$ the test at any
finite argument has compact open support and locally
constant integral values, with the standard lattice
at almost all primes. At $p$ passage to rational
position takes the standard vector and its
Heisenberg translates to standard translates with
modulation up to units. The action at $p$ is smooth.
\item[(T3)] Allow two separate rows with their own
unramified $\ell$ satisfying $v(\ell(p))=1/2$.
For the first, the action is
$\ell(\det g)|\det g|_p^{1/2}f(xg)$.
For the second, on the input $f$ to the Fourier
transform the action is
$\ell(\det g)^{-1}|\det g|_p^{-1/2}f(x\,{}^tg^{-1})$.
On the resulting test it is thus
$\ell(\det g)^{-1}|\det g|_p^{1/2}(\mathcal F_p f)(xg)$
by change of variables. Moving a local group action
to the finite argument is allowed by equivariance.
\end{enumerate}

\begin{proposition}\label{prop:ftcoset}
Under \textup{(T1)--(T3)} the normalized theta value
has absolute value at most one at every finite
argument for either of the following tests, $s\ge1$,
$a\in\mathbf Z_p^\times$:
\[
 1_{a+p^s\mathbf Z_p}(x_1)1_{\mathbf Z_p}(x_2),
 \qquad
 \mathcal F_p\big(1_{\mathbf Z_p}(x_1)
                          1_{a+p^s\mathbf Z_p}(x_2)\big).
\]
In the first case use the first model and in the
second case apply the action in the second model
before Fourier transformation, transporting it by
$\mathcal F_p$ to the model of the theta sum.
\end{proposition}

\begin{proof}
In the first case apply $\operatorname{diag}(p^{-s},1)$
to the standard coset with shift $(a/p^s,0)$.
In the second model before transformation apply
$\operatorname{diag}(1,p^s)$ to the coset with
shift $(0,a/p^s)$. In each case the multiplier
is $p^{s/2}\ell(p)^{-s}$, a unit. Move this
translation into the definite argument. In the
second case the remaining Fourier transform of
a standard coset is a standard vector with
modulation. In particular no factor $p^{-s}$
has been estimated separately.

We can arrange that the $p$-part of the new argument
fixes the remaining test. Indeed $U(\mathbf Q)$
is dense in $U(\mathbf Q_p)$ by the Cayley transform
from skew-adjoint matrices. The rational affine
space is dense locally and the open on which the
inverse transform exists is dense, its complement
being a proper algebraic hypersurface in the split
group. Approximate the inverse of the local argument
modulo the open stabilizer and use (T1). Changes at
other finite places are allowed by (T2).

At a tame prime split the compact support into
cosets of $\mathbf Z_l^2$ and express the function
within each such coset by finite Fourier inversion
on the lattice modulo $l^b$ for a sufficiently large
$b$. All denominators are $l$-powers. Thus it
suffices to use one standard coset with modulation
at every finite place. By rational approximation
in the finite adeles modulo $\widehat{\mathbf Z}^2$
the summation set is $r+\mathbf Z^2$ with
$r\in\mathbf Q^2$. The finite modulation on this
coset is a root of unity times a character on
$\mathbf Z^2$ of rational frequency $s'\in\mathbf Q^2$.
The answer is a root of unity times
\[
       (\pi/\Omega)\,
         \vartheta_{r_1,s'_1}\vartheta_{r_2,s'_2}.
\]
Lemma~\ref{lem:fttheta} gives the bound on each
term and hence on the whole sum.
\end{proof}

\subsection{The anticyclotomic factor and finite sheets}
\label{sub:fths}

We verify the norm required of one auxiliary factor.
Take a prime $q>5$, $q\equiv7\bmod8$,
$q\equiv-1\bmod p$, with $p$ odd, and let
$K=\mathbf Q(\sqrt{-q})$. Write $p=P\bar P$ and
assume these are distinct. Let $\pi$ be the unitary
representation of a weight-two cuspidal newform
with finite central character $\omega_\pi$.
Suppose its only nonsplit conductor prime is $q$,
where $\pi_q=\mathrm{St}\otimes\chi_q$ with
$\chi_q$ unramified and $\chi_q^2=1$.
Let $\beta$ be a unitary Hecke character of $K$
with
\[
  \beta|_{\mathbf A_{\mathbf Q}^\times}=\omega_\pi^{-1},
  \qquad \text{infinity type }(-1,1)
                         \text{ in the order }(P,\bar P).
\]
Suppose $\beta$ is ramified at $q$ and unramified
at every other nonsplit prime. Use the CM type
$\{\bar P\}$ and the complex and $p$-adic periods
of \cite[p.~711]{Hsi}. Assume absolute
irreducibility of the residual representation of
$\pi$ restricted to $G_K$ at the chosen valuation
over $p$. Dualizing or twisting this representation
does not change the condition.

Use the free anticyclotomic group
$\Gamma^-_{K,p}\simeq\mathbf Z_p$. Let
$i:\Gamma^-_{K,p}\to\Gamma=1+p\mathbf Z_p$ be a
continuous homomorphism with open image.
For $\zeta\in M$ write $\psi_\zeta(\gamma)=\zeta$
and let $\phi_\zeta$ be the finite Hecke character
of avatar $\psi_\zeta\circ i$, by geometric
reciprocity. Set $\beta_\zeta=\beta\phi_\zeta$
and $\rho_\Omega=2\pi i\Omega_p/\Omega_\infty$.

\begin{proposition}\label{prop:fths}
Under these hypotheses, using Theorems A and B
of \cite{Hsi}, there is an integral $a\in\mathscr B$
of norm one whose value at every sufficiently
high-order $\zeta$ is
\begin{equation}\label{eq:fths}
  a[\zeta]=u\zeta^b
   \frac{\rho_\Omega^4}{(2\pi i)^3}
   \varepsilon(1/2,\pi_p\otimes\beta_{\zeta,P},\psi_p)
                  L(1/2,\pi_K\otimes\beta_\zeta),
\end{equation}
where $|u|=1$ and $b\in\mathbf Z_p$. Use the
same additive character as in (0.2) there.
Complex values with periods are read by the
algebraic comparison in that theorem.

Let $\ell$ be another odd split prime, away from
$pq(q-1)$ and the conductors of $\pi,\beta$, with
residual absolute irreducibility over $K$ at a
chosen valuation over $\ell$. Given any finite
subset $S_1\subset M$, one can replace $\beta$ by
$\beta\varphi$, with $\varphi$ of arbitrarily large
order on $\Gamma^-_{K,\ell}$, so that the resulting
series has norm one and is nonzero at every point
of $S_1$. The second assertion concerns the actual
series, using the complete local multiplier at
low-conductor points.
\end{proposition}

\begin{proof}
For the local sign at $q$, write
$\lambda_q=\beta_q(\chi_q\circ N_{K_q/\mathbf Q_q})$.
This character is ramified and trivial on rational
scalars, so $\lambda_q^c=\lambda_q^{-1}$.
The special parameter twisted by this character
has no inertia invariants. Its epsilon factor at
the centre is the square of the root number of
$\lambda_q$, by the two opposite half-shifts.
Use a trace additive character, which is invariant
by conjugation. The functional equation gives this
square as $\lambda_q(-1)=1$. The central correction
$\omega_{\pi,q}(-1)$ is one. This verifies Hypothesis A
at the only nonsplit level prime. The nonsplit
conductor of $\pi$ is squarefree. The order of the
local unit image at $q$ divides a power of $q$
times $q-1$, since the residue field there has
order $q$. This is prime to $p$. These arguments
also hold after finite anticyclotomic twists from
the indicated split towers. They are unramified
at $q$ and trivial there, since conjugation fixes
its prime class and their order is odd.

The type relative to $\bar P$ is $(1,-1)$.
The CM type is ordinary, the ground field
$\mathbf Q$ is unramified at $p$, and the residual
hypothesis and the local unit-image condition of
Theorem B hold. For the polarization parameter take
$\delta=\pm1/(2\sqrt{-q})$ with the appropriate
sign. Its polarization ideal is the unit ideal
and $\operatorname{Im}\delta$ is a $p$-unit.
Apply Theorems A and B. The coefficient norm of
the square of the measure is one. Indeed if the
norm were less than one, a small common positive
power $p^\alpha$ could be factored from all
coefficients. This would force positive $\mu$
also with the infimum definition on p.~712.
The measure is integral and multiplicativity also
gives this assertion for its square when the
invariant is defined on the square root.

Push the square forward by $i$. In generators this
substitutes $(1+Z)^t-1$ with $0\ne t\in\mathbf Z_p$.
The norm is preserved. The forward inequality
follows from integral coefficients, and every
point on the open disc has a preimage by taking
a principal-unit power and a $p$-power root.
The supremum of values on the disc is the coefficient
norm, by closed-disc Gauss norms or
Lemma~\ref{lem:ftnorm}. This gives $a$.

The inertia image at $P$ in the anticyclotomic
group is open. Indeed otherwise it would be zero
and so would its conjugate, giving an infinite
unramified abelian extension, contrary to class
field theory. Thus the conductors at $P$ tend to
infinity. The local standard factor is one eventually,
since a fixed Weil representation has trivial action
on sufficiently deep inertia. The factor (0.2) of
\cite{Hsi} uses $P$, opposite the CM type, in all
three places. At increment zero the ratio to the
displayed expression without $u\zeta^b$ is
\[
 \frac{(2\pi i)^3[\mathcal O_K^\times:\mathbf Z^\times]^2}
      {(\operatorname{Im}\delta)^2(4\pi)^3}
       \,\beta_{\zeta,P}^{-2}(-2\delta)\,
                         \phi_\zeta(\mathfrak F^{-1}),
\]
where $\mathfrak F$ is the fixed split ideal of
Theorem A. This is a unit times a power of $\zeta$,
since $-2\delta$ is a unit at $P$, $q>5$ and the
two character arguments are fixed. This proves
\eqref{eq:fths} with all conductor dependence retained.

The final assertion is a consequence of the stronger
Proposition~\ref{prop:ftwitt} below, whose proof uses only
the norm and interpolation assertion just established.
\end{proof}

\begin{remark}
In the two-variable power cover let $g^N=(u,v')$
in the open subgroup of local principal units
at $P,\bar P$. Then $g\mapsto u/v'$ kills the
plus group and induces such an $i$ on the minus
quotient. It sends $(t,t^{-1})$ to $t^{2N}$.
In particular all $N$-th roots of unity may be
used for $S_1$ simultaneously. This construction
does not imply that an unrelated Katz value is a
unit for the same auxiliary twist.
\end{remark}

\subsection{An auxiliary twist in an infinite prescribed set}
\label{sub:ftwitt}

\begin{proposition}\label{prop:ftwitt}
With the two-prime hypotheses stated above, for every sufficiently
high order character $\varphi$ of $\Gamma^-_{K,\ell}$
the series for $\beta\varphi$ has norm one at $p$
and is nonzero at every point of $S_1$.
In particular the twist can be chosen from \emph{any}
infinite set of such finite order characters.
\end{proposition}

\begin{proof}
Fix $\zeta\in S_1$, work at $\ell$ and put
$\lambda=\beta\phi_\zeta$, $\Gamma_\ell=\Gamma^-_{K,\ell}$.
We need the square-root measure of \cite[Definition~5.6]{Hsi}
over a discretely valued coefficient ring, not merely a
bounded $\mathbf C_\ell$-valued measure.
In the proof of \cite[Theorem~6.1, p.~756]{Hsi}, on each
coset of $\Gamma'=\operatorname{rec}_{\Sigma_\ell}(1+\ell\mathbf Z_\ell)$
the restriction series is a finite linear combination of
$(F_{u,a}|[a])(t^{v_{u,a,b}})$, with
$v_{u,a,b}=\langle ab^{-1}\rangle u^{-1}\in\mathbf Z_\ell^\times$;
see also Proposition~5.5 and (5.9) there.
All translated forms are defined over a common finite
extension of $\mathbf Q_\ell$, and their Serre--Tate expansions
over the corresponding extension of $W(\overline{\mathbf F}_\ell)$.
The finitely many character values and constants, including
$\widetilde\lambda(b)$ and the square root in (5.9), are
algebraic: the unit characters have finite image and the
remaining idele values follow from principalization and
the algebraic infinity type. Adjoin them to the fraction
field of this Witt ring. The resulting valuation ring $R$
is a complete DVR. Substitution by $t^v$ preserves
$R[[t-1]]$; one scalar clears the finitely many denominators.

These are additive restriction series:
their coefficients are integrals of $\binom{x}{n}$,
with $x\in1+\ell\mathbf Z_\ell$ via reciprocity,
extended by zero to $\mathbf Z_\ell$. Mahler expansion
of compact open indicators therefore bounds their masses
in one fractional ideal of $R$. Reciprocity identifies
this principal-unit group with $\Gamma'$; paste the
finitely many cosets to obtain a scalar multiple of
the measure in $R[[\Gamma_\ell]]$.

By Theorems A and B of \cite{Hsi}, applied at $\ell$ to
$\beta\phi_\zeta$ with its original complex CM type, the
measure is nonzero (the residual and nonsplit conditions
are those checked in the proof of the interpolation assertion above).
Divide the cleared series by its greatest common
uniformizer power. Weierstrass preparation leaves
finitely many zeros in the open disc, for each $\zeta$.
Outside the finite union, interpolation at $\ell$
gives nonzero complex central values: sufficiently deep
twists have nonzero local multipliers. At $p$ the full
interpolation factors are finite and nonzero by unitarity
and temperedness, even at low-conductor points. Hence the
series for $\beta\varphi$ is nonzero on $S_1$; its norm is
one by the norm calculation in the proof above.
An infinite set of finite characters has unbounded order.
\end{proof}

\begin{remark}
This argument uses the construction of the measure
in addition to the nonvanishing theorem. It imposes
no disjointness condition on two arbitrary infinite
sets of characters. If a second condition on
$\varphi^d$ holds on an infinite set, with
$0\ne d\in\mathbf Z_\ell$, it can also be imposed
here. The power map on the group of finite order
characters of the tower is surjective with finite kernel.
\end{remark}

\subsection{Choosing the second valuation prime}
\label{sub:ftprime}

\begin{lemma}\label{lem:ftprime}
Suppose $g$ is a weight-two cuspidal newform with
a special component at $q$, twisted by an unramified
character. Suppose its residual representation at an
odd $p\ne q$ is absolutely irreducible over $\mathbf Q$.
For a quadratic field $K$ ramified at $q$ it remains
absolutely irreducible over $K$. Moreover, given
the fixed data at $p$ in Proposition~\ref{prop:fths}
with $\pi$ attached to $g$, one can
choose the auxiliary split prime $\ell$ of
Proposition~\ref{prop:ftwitt} outside any given
finite set. One can require complete splitting in
any fixed number field as well.
\end{lemma}

\begin{proof}
Use the usual Galois representations of the newform.
At any odd coefficient prime away from $q$ the
trace on inertia at $q$ is two, by local--global
compatibility for the unramified twist of the
special representation. This remains true after
reduction and semisimplification. If an absolutely
irreducible two-dimensional representation became
reducible over $K$, a stable line over the algebraic
closure and its translate by any element outside
$G_K$ would be distinct. Every element outside $G_K$
would exchange these two lines and have trace zero.
Inertia at $q$ meets this coset. This proves the
first assertion and also applies at $\ell$ once
global absolute irreducibility is known.

For the auxiliary prime, let $E$ be the Hecke field of $g$.
The weight-two modular abelian variety is a primitive abelian
variety of $\mathrm{GL}_2$-type over $\mathbf Q$ with endomorphism
algebra $E$ over $\mathbf Q$; see \cite[\S3]{RibGL2}.
By \cite[Lemma~3.7]{RibGL2}, its residual representation at
every coefficient place outside a finite set is absolutely
irreducible. Choose $\ell$ outside these primes and the excluded
conductors, and splitting completely in the compositum of
$E$, $K$, and the prescribed fields, by Chebotarev.
The first part of the proof applies to the chosen residual
representation over $K$.

\end{proof}

\subsection{Two Katz units on the same auxiliary tower}
\label{sub:ftkatz}

At a split prime $p$ use geometric reciprocity for
Hecke characters. An algebraic character $D$ of type
$(d_1,d_2)$ has avatar
$\widehat D(x)=D_f(x)x_P^{d_1}x_{\bar P}^{d_2}$
on finite ideles, with the algebraic values read in
$\mathbf C_p$. Let $\Gamma_K$ be the torsion-free
quotient of the maximal abelian pro-$p$ extension
group of $K$ unramified away from $p$. In the setting
of Proposition~\ref{prop:fths}, reciprocity identifies
the product of the two principal unit groups with an
open subgroup of $\Gamma_K\simeq\mathbf Z_p^2$.
Indeed the units of $K$ have order two and the
class group is finite, so the product injects with
finite index already in the pro-$p$ group and is
torsion free. Passage to the free quotient preserves
this injection.

Fix $\Sigma=\{w\}$, where $w=P$ or $\bar P$,
and order the places as $(w,\bar w)$ when specifying
weights relative to $\Sigma$. For a character $D$
with prime-to-$p$ conductor dividing $\mathfrak C$ put
\[
      \mathcal K_{\Sigma,D}=
      \operatorname{pr}_{\Gamma_K,*}
            \big(\widehat D\,\mathcal L_{\mathfrak C,\Sigma}\big)
                 \in \mathcal O_{\mathbf C_p}[[\Gamma_K]],
\]
using the integral Katz measure in
\cite[\S4.8]{Hmu}. Thus at a character $\delta$
of $\Gamma_K$ its value is the Katz integral of
$\widehat D\delta$. We take the same CM elliptic
curve and primitive N\'eron differential in
\cite{Hmu} and \cite{He} for each type.

\begin{proposition}\label{prop:ftkatz}
Let $K,p,q$ be as in Proposition~\ref{prop:fths}.
Take an odd split prime $\ell\nmid p q h_K$.
Suppose $D$ is algebraic, unramified over $\ell$,
with the following properties.
The only possible nonsplit conductor prime
is the prime over $q$. The restriction to
$\mathbf Z_q^\times$ is unramified, that is,
trivial on these rational units.
For either specified $\Sigma$ there are finite
characters $\varphi$ of $\Gamma^-_{K,\ell}$ of
arbitrarily high order for which
$\mathcal K_{\Sigma,D\varphi}$ is a unit, using the
prime-to-$p$ conductor of $D\varphi$ enlarged
at split primes to the maximum exponent on
both sides. Choose a ramified side first in
each split pair, of maximal actual exponent.
One may impose simultaneously any fixed finite list
of conditions
\[
        P_{\mathfrak l}
          \big(\overline{\varphi(\operatorname{Fr}_{\mathfrak l})}\big)
                        \ne 0
\]
with nonzero Laurent polynomials over
$\overline{\mathbf F}_p$ at split primes away
from $\ell$, including the places over $p$.
In the setting of
Proposition~\ref{prop:ftwitt} one may also require
the series for $\beta\varphi$ to have norm one
and to be nonzero on all of $S_1$.
\end{proposition}

\begin{proof}
Write $(d'_1,d'_2)$ for the two tame exponents of
$\widehat D$ in the order $(w,\bar w)$, that is,
its powers on the two groups $\mu_{p-1}$ of local
units. Choose $k,r>0$ with
\[
 k\equiv d'_1+d'_2,\qquad r\equiv-d'_2\pmod{p-1}.
\]
There exists a character $\delta$ of $\Gamma_K$
such that $\widehat D\delta$ is the avatar of an
algebraic character $D'$ of type $(k+r,-r)$
relative to $\Sigma$, unramified at both places
over $p$. To construct it, divide the desired
powers on principal units by the given avatar
and extend the quotient from the open subgroup
by elementary divisors, taking $p$-power roots
in $1+\mathfrak m_{\mathbf C_p}$. The resulting
avatar on local units is exactly the desired pair
of powers, including the tame part. Removing the
two algebraic powers at $p$ gives a smooth finite
idele character. Its values on units are algebraic.
The product formula on principal ideles and
principalization of powers of ideals give algebraic
values on all finite ideles. Reinstating the specified
infinite component gives $D'$. No prime-to-$p$
unit character changed.

Apply \cite[Theorem 1.5(1)]{He} to
$D'\widehat{\Gamma^-_{K,\ell}}$, with the hat on
the group denoting finite characters. The base field
is $\mathbf Q$, $p$ is odd and split, and the
rational restriction at $\ell$ is unramified since
the twists are anticyclotomic of odd order.
In Definition 1.1(ii) the residual rational
restriction times $\bar\omega^{-1}$ is trivial
on $\mathbf Z_q^\times$. The quadratic character of
$K$ is ramified there and is still nontrivial
modulo $p$. This rules out residual self-duality
for the entire family. Criterion (i) on p.~3
of \cite{He} gives $\mu_p=0$, since the residue
field at the only possible nonsplit conductor
prime has cardinality $q$ and $p\nmid q-1$.
Theorem 1.5(1) gives a Zariski dense set. We only
need infinitude, which follows since the tower
has rank one. We may take the twists deep enough
to be ramified on both sides of $\ell$, by openness
of inertia and conjugation. For
$\lambda=D'\varphi$ the conclusion is that
\begin{equation}\label{eq:ftkatz}
 \frac{\pi^r\Gamma(k+r)}
       {(\operatorname{Im}\vartheta)^r\Omega_\infty^{k+2r}}
                         L_f(0,\lambda)
                   \quad\text{is a $p$-unit}.
\end{equation}
Here $L_f$ denotes the finite part and
$2\vartheta=\pm\sqrt{-q}$ with the sign of the CM type.
The unramified Gauss factor over $p$ is one,
$D_{\mathbf Q}=1$ and the polarization ideal of
\cite[\S3.1]{Hmu} is the unit ideal.

We spell out the comparison with
\cite[(4.16), Proposition 4.9]{Hmu}.
All places in the actual tame conductor have
trivial local $L$-factor. Use the enlarged modulus
above, allowed in \S4.1 of that paper. At a place
in this modulus unramified for $\lambda$, the
extra deletion is $1-\lambda_{\mathfrak l}(\pi_{\mathfrak l})$
for a uniformizer $\pi_{\mathfrak l}$. This is a
unit for all sufficiently deep twists by the
split-prime argument below, since this place
is away from $p\ell$ and
$D'_{\mathfrak l}(\pi_{\mathfrak l})$ is a fixed
$p$-unit. At each split pair use the indicated
orientation in \S3.1 of that paper. The modified
factor on the selected side
is a unit. Indeed the local character is ramified,
the argument $2\vartheta_w$ is a unit at this
place, and the Gauss sum and its dual have
product a root of unity times a power of the
residue characteristic. Both sums are integral
at $p$ and the unramified scaling uses only
$p$-units, since the avatar is unit valued.
There is no such multiplier at the nonsplit
conductor prime. Over $p$, insert
\[
   \operatorname{Eul}(\lambda_w)
    =\lambda_w(2\vartheta_w)
         \frac{L(0,\lambda_w)}
          {\varepsilon(0,\lambda_w,\psi)L(1,\lambda_w^{-1})}
\]
into the formula with $L^{(p\mathfrak C)}$, now
taking $\mathfrak C$ for the enlarged modulus.
The additive
character has conductor zero and the multiplicative
character is unramified. Relative to the full
finite value in \eqref{eq:ftkatz} the remaining
factors at $p$ are exactly
\[
       (1-p^{-1}\lambda_w(p)^{-1})
       (1-\lambda_{\bar w}(p)).
\]
The valuations of $\lambda_w(p),\lambda_{\bar w}(p)$
are $-k-r,r$ respectively, since the avatar is
unit valued. Thus both factors are units, using
$k+r>1$ and $r>0$. The remaining ratio consists
of $\Omega_p^{k+2r}$, the unit index and the power
of two $t_K$ of Proposition 4.9, all units.
This checks the factorial in \eqref{eq:ftkatz}
without discarding its possible $p$-divisibility.

The integral $\mathcal K_{\Sigma,D\varphi}(\delta)$
is therefore a unit. Its difference from the
augmentation has positive valuation since $\delta$
has compact image in $1+\mathfrak m_{\mathbf C_p}$.
The constant coefficient is a unit, proving the
claim in the power series ring. In particular
pullback by a continuous homomorphism of free
pro-$p$ groups preserves the unit assertion.

To check the additional conditions, principalize
$\mathfrak l^d=(x)$ for a split prime
$\mathfrak l$ away from $\ell$. Its Frobenius has
infinite order in $\Gamma^-_{K,\ell}$. Otherwise
the principal-unit part of the ratio of the two
$\ell$-components of $x$ is one by reciprocity.
Indeed local principal units give the free
anticyclotomic quotient by taking their ratio,
since $\ell\nmid 2h_K$. Thus $x/x^c$ is a root
of unity in $\mathbf Q_\ell$ and hence also in
$K$, contrary to the two distinct ideals.
For a fixed nonzero element of $\mathbf Z_\ell$
the order of its value under a character of order
$\ell^n$ is $\ell^{n-a}$ for a fixed $a$ and
$n>a$. Reduction preserves this order as $\ell\ne p$.
This avoids the roots of every indicated polynomial
for all large $n$. The last assertion now follows
from Proposition~\ref{prop:ftwitt}.
\end{proof}

\begin{corollary}\label{cor:ftpair}
Let $D_{5,0},D_{6,0}$ satisfy the assumptions of
Proposition~\ref{prop:ftkatz} for the respective
types $\bar P,P$. Fix a character $\beta$ as in
Proposition~\ref{prop:fths}, and the two-prime
hypotheses of Proposition~\ref{prop:ftwitt}.
Choose the two twists $\varphi_A,\varphi_B$ at
$\ell$ independently. They can be chosen with
arbitrarily large successive conductor bounds so
that
\begin{enumerate}
\item both Katz series for $D_{5,0}\varphi_A$ and
$D_{6,0}\varphi_B$ are units, even after finitely
many additional deletions over split primes
away from $p\ell$,
\item the series for $\beta\varphi_B$ has norm one
and no zeros on the prescribed finite set,
\item for any fixed finite list of $p$-units $c_i$
the series
\begin{equation}\label{eq:ftbarp}
       1-c_i\varphi_B(\operatorname{Fr}_{\bar P})[g_i]
\end{equation}
are units for any $g_i$ in a free pro-$p$ abelian
group of finite rank, with brackets denoting group
elements.
\end{enumerate}
The first twist may be required to avoid any given
finite set. If an additional deletion at the prime
over $q$ is needed for the fifth series, it preserves
the assertion provided $D_{5,0}$ is ramified there
or its unramified value on a uniformizer has reduction
different from one.
\end{corollary}

\begin{proof}
First apply Proposition~\ref{prop:ftkatz} to $D_{5,0}$
and then to $D_{6,0}$. The additional split deletions
at unramified places have reductions of the form
$1-cZ$ with $c\ne0$, using the character value
as variable and reducing the principal-unit
parameters to one. At ramified places there is
nothing to delete. At $q$ the unramified odd order
anticyclotomic twist has value one. The new point
in \eqref{eq:ftbarp} is that $\bar P$ itself is a
split prime away from $\ell$. Apply the same argument
at this prime to $1-\bar c_i Z$, where $\bar c_i$
denotes reduction. A group element has augmentation
one. Thus all these series have unit constant term,
independently of the group elements. This also works
with inverse Frobenius.
\end{proof}

\begin{remark}\label{rem:ftrealize}
The independent choices are compatible with the
product constraint on two finite characters.
Suppose initially
$A_0=\chi_{h,0}\chi_{\theta,0}^c$,
$B_0=\chi_{h,0}\chi_{\theta,0}$ with both characters
unramified over $\ell$. Take
$R=(\varphi_B/\varphi_A)^{1/2}$, uniquely of
$\ell$-power order. Let $\alpha$ be a Dirichlet
character unramified away from $\ell$ with unit
character at $\ell$ inverse to that of $R$ at
the first place. Such a character exists since the
prescribed character is trivial at $-1$. Put
\[
   \chi_\theta=\chi_{\theta,0}R(\alpha\circ N_{K/\mathbf Q}),
   \qquad \chi_h=A_0\varphi_A\chi_\theta^{-c}.
\]
Then $\chi_h\chi_\theta^c=A_0\varphi_A$ and
$\chi_h\chi_\theta=B_0\varphi_B$ since $R^c=R^{-1}$.
The change in the unit pair of $\chi_\theta$ at
$\ell$ is $(1,R_1^{-2})$ with $R_1$ the first
local unit character. The second component has
the conductor of $\varphi_B$ there if this exceeds
that of $\varphi_A$. Elsewhere the unit pairs
are unchanged. This gives the same twists for the
Katz data and the toric data when the definitions
multiply $A_0,B_0$ by fixed characters.
\end{remark}

\subsection{The Euler factor at the opposite place}
\label{sub:ftopposite}

Write $[g]$ for the tautological group element also
on a power cover. Let $N$ be a power of $p$ with
$\Gamma_K^N$ contained in the product of the two
local principal unit groups. For $g\in\Gamma_K$
write $g^N=(u,v')$ in the order $(P,\bar P)$.
Let $x$ be a character of the two local principal
unit groups. For fixed characters and twists as in
Corollary~\ref{cor:ftpair} consider
\begin{align*}
 \widehat D_5(g)&=\widehat{D_{5,0}\varphi_A}(g)\,x(u,v'),\\
 \widehat D_6(g)&=\widehat{D_{6,0}\varphi_B}(g)\,
                    x(v',u)x(u,1)x(v',1)^{-1}.
\end{align*}
In this notation the left sides and the fixed
avatars are evaluated on an idele, and $g$ is
its image in $\Gamma_K$. Only the variable parts
are required to factor through $\Gamma_K$.
The second variable part is $x(u,u)$.

At classical points let $m>3$ be an integer, $d=m-2$.
Suppose $D_5$ has type $(-1,m-1)$, ramified at both
places over $p$, and $D_6$ has type $(d,0)$,
ramified at $P$ and unramified at $\bar P$.
Use a finite set $S$ of tame rational primes
containing the support of the two tame moduli,
such that every additional deletion preserves
the unit in Corollary~\ref{cor:ftpair} for each
series. For a type $w$ put
$\rho_w=2\pi i\Omega_{p,w}/\Omega_{\infty,w}$.
Take the additive character in \cite[(4.16)]{Hmu}
and put
$\gamma(s,\chi)=\varepsilon(s,\chi)L(1-s,\chi^{-1})/
L(s,\chi)$. Define
\begin{align*}
 L_{5,x}&=\rho_{\bar P}^{m}
      \frac{\Gamma(m-1)}{(2\pi i)^{m-1}}
      \gamma(0,D_{5,\bar P})^{-1}
                       L^{[S\cup\{p\}]}(0,D_5),\\
 L_{6,x}&=\rho_P^{d}
      \frac{\Gamma(d)}{(2\pi i)^d}
      \gamma(0,D_{6,P})^{-1} L(0,D_{6,\bar P})
                       L^{[S\cup\{p\}]}(0,D_6).
\end{align*}
Brackets delete all places over the indicated
primes. The two periods in each row are those
of that row's CM type.

\begin{proposition}\label{prop:ftopposite}
The choices in Corollary~\ref{cor:ftpair} can be
made so that both systems $L_{5,x},L_{6,x}$ are
values of units on the cover. In particular the
factor $1-D_{6,\bar P}(p)$ is itself the value of
a unit on the diagonal, even when the chosen
classical points have unbounded weight.
\end{proposition}

\begin{proof}
Let $g_{\bar P}$ be the projection of the local
idele $p$ at $\bar P$ and
$g_{\bar P}^N=(u_0,v_0)$. The second weight of
$D_6$ is zero, so its local value at $p$ is
already its avatar value. Therefore
\[
   1-D_{6,\bar P}(p)
    =1-c\,\varphi_B(\operatorname{Fr}_{\bar P})
                                        x(u_0,u_0),
   \qquad
     c=\widehat D_{6,0}(\operatorname{rec}_{\bar P}(p)).
\]
Here Frobenius is geometric. The fixed avatar is
unit valued regardless of the original second
weight. Use this $c$ in \eqref{eq:ftbarp}.
The formula proves the last assertion and makes the
extra $L(0,D_{6,\bar P})$ the value of a unit.

Apply \cite[Proposition 4.9]{Hmu} to each row.
For the fifth use $(k,r)=(m-2,1)$ with type
$\bar P$ and for the sixth $(k,r)=(d,0)$ with
type $P$. In both rows (4.16) gives the displayed
inverse gamma times evaluation at $2\vartheta_w$,
a local unit. The tame factors on the selected
sides are fixed Gauss factors times powers of
unramified parameters, since the unit characters
and the conductor exponents are fixed. This follows
directly by factoring out the unramified character
in Tate's formula for a ramified epsilon factor.
Each parameter is a fixed $p$-unit times a group
element, as are the evaluations at $2\vartheta_w$.
The Gauss factors are units as above. The additional
deletions are precisely the prescribed unit factors.
For the fifth row the ratio of the displayed
archimedean and period multiplier to the multiplier
of Proposition 4.9, omitting the unit index and
$t_K$, is $2i\operatorname{Im}\vartheta$. For the
sixth it is one. In particular no power of a
period with varying exponent remains. The two
Katz units pull back along the displayed variable
maps and give the claimed units after these
adjustments.
\end{proof}

\section{A common set of conductors}
\label{sec:faorbit}

The addendum \cite[\S1, Theorems~1.0.1--1.0.2]{CLWadd}
explains why the earlier horizontal nonvanishing inputs
alone do not furnish all three units simultaneously.
Our argument uses only the arithmetic-progression density
of \cite[Corollary~2.12]{HidRev}: it applies one product
of $j$-lines to the finite collection of tests, rather
than intersecting unrelated infinite sets of characters.
The two-family method in the addendum is different.

Let $K=\mathbf Q(\sqrt{-q})$ with $q>5$ prime,
$q\equiv7\bmod8$. Take distinct odd primes $p,\ell$
split in $K$, with $\ell\nmid h_K$. Work with one
CM type and a fixed place over $p$. Put
\[
  O_n=\mathbf Z+\ell^n\mathcal O_K,\qquad
  C_n=\operatorname{Pic}(O_n),\qquad
  C_\infty=\varprojlim C_n,\qquad
  \overline{\mathbf k}=\overline{\mathbf F}_p.
\]
Use the ordering $K_\ell=\mathbf Q_\ell\times
\mathbf Q_\ell$ and write $i(t)$ for the class of
the idele $(t,1)$ at $\ell$, trivial elsewhere.
Write $C_{\rm alg}$ for the image of the group
of fractional ideals prime to $\ell$ in $C_\infty$.
It is the image itself, with no closure.
We use the convention that a finite idele $a$
represents the lattice with completion
$a\widehat O_n$. Denote by $j_n(A)$ the reduction
of the $j$-invariant for the lattice of $A\in C_n$.

Since the units of $K$ are $\{\pm1\}$, the order
class sequence gives
\[
  1\longrightarrow \mathbf Z_\ell^\times
      \xrightarrow{i} C_\infty\longrightarrow C_0
              \longrightarrow 1 .
\]
Indeed the kernel at level $n\ge1$ is the quotient
of the two local unit groups by pairs equal modulo
$\ell^n$, via their ratio. Write $U_j=1+\ell^j
\mathbf Z_\ell$ for $j\ge1$. The pro-$\ell$ factor
of $C_\infty$ is $i(U_1)$, by $\ell\nmid h_K$.
Write $\sigma(a)\in U_1$ for the projection to
this factor in the indicated coordinate.
In particular $\sigma(i(t))=\langle t\rangle_\ell$
for $t\in\mathbf Z_\ell^\times$, with brackets
denoting the principal part. Use a set $\mathscr A$
of representatives of $C_0$ by finite ideles
trivial at $\ell$, with representative $1$ for
the trivial class. They can have norm identically
one and be trivial at a prescribed finite list
of places. In fact $h_K$ is odd by genus theory,
so each class is a square, represented by
$b/b^c$ for a suitable ideal representative $b$
prime to the list, viewed as an idele.
Let $\mathscr E$ represent $\mu_{\ell-1}/\{\pm1\}$
in $\mathbf Z_\ell^\times$.

\begin{lemma}\label{lem:fadense}
The elements
\[
     \delta_{a,\tau}=[a]^{-1}
                             i(\sigma(a)\tau^{-1}),
          \qquad (a,\tau)\in\mathscr A\times\mathscr E,
\]
are pairwise distinct modulo $C_{\rm alg}$.
Let $b_\ell$ be the class of $(1,\ell^{-1})$
at $\ell$, trivial elsewhere. For a sufficiently
large fixed $J$ there is an integer $m>0$ such
that, as $n$ runs through all sufficiently large
multiples of $m$, the tuples
\begin{equation}\label{eq:fadense}
   \left(j_n\big(b_\ell^n i(y^{-1})
                        \delta_{a,\tau}\big)\right)_{a,\tau},
                    \qquad y\in U_J ,
\end{equation}
are Zariski dense in the product of affine
$j$-lines over ${\overline{\mathbf k}}$. One may increase $J$ and
choose $m$ anew.
\end{lemma}

\begin{proof}
For $t\in\mathbf Z_\ell^\times$, membership of
$i(t)$ in $C_{\rm alg}$ requires
$t=\xi_1/\xi_2$ for some $\xi\in K^\times$
in the two local embeddings. Indeed the ideal
representing this element must be principal
in $C_0$. Dividing a representative by its
fixed generator leaves the ratio of the two
local components, up to taking the inverse,
and global units have ratio one.

Suppose two indicated classes coincide modulo
$C_{\rm alg}$. Put $d=a/a'$ and write $\mathfrak d$
for its ideal. If $\mathfrak d^{h_K}=(\alpha)$,
then
\[
       \sigma(d)^{h_K}
                 =\langle\alpha_2/\alpha_1\rangle_\ell .
\]
By the preceding characterization
$\sigma(d)\tau'/\tau$ is a ratio of conjugates
of an element $\xi\in K^\times$. Raising to
$h_K$ shows that $(\xi/\xi^c)^{h_K}$ equals
$\alpha^c/\alpha$ times a root of unity in
the first embedding. This root of unity then
belongs to $K$. On ideals we obtain that
$\mathfrak d^c/\mathfrak d$ is principal,
using torsion freeness of the ideal group.
Thus $[\mathfrak d]^2=1$ in $C_0$, giving
$a=a'$. Now $\tau'/\tau$ itself is a root
of unity in $K$, so is $\pm1$, giving
$\tau=\tau'$.

Apply \cite[Corollary~2.12]{HidRev} to this
finite set of translates. The base is $\mathbf Q$,
$p$ is unramified and the CM type is ordinary.
The class group of the base is trivial.
The required independence is exactly the
one just proved, by the definition on pp.~2
and 9 there. Use a progression of sufficiently
large multiples of $m$, with $\ell^m$ the
norm of a generator of a principal power of
a split prime over $\ell$. This is possible
by taking a multiple of its class order.
In using the progression at fixed finite level,
the unit congruences away from $\ell$ in
\S2.4 there may equally be imposed by taking
a further multiple. Take $J$ in the range of
the corollary and the initial exponent greater
than $J$. We may also take $m$ divisible by
the order of $b_\ell$ in $C_J$. At level $n$
the elements $b_\ell^n i(y^{-1})$ in the display
then range over $\ker(C_n\to C_J)$.
Thus the corollary gives density upon projection
to the product of $j$-lines, since forgetting
level on a modular curve component is dominant.
If using inverse ideal labels, invert all the
translates and the kernel in this application.
The density used here is only that for the
whole progression.
\end{proof}

\subsection{The finite trace and the product of the tests}

Let $\chi:\mathbf Z_\ell^\times\to {\overline{\mathbf k}}^\times$
be trivial on $\mu_{\ell-1}$ and of exact
conductor $\ell^n$. Equivalently $\chi$ gives
a character of the free anticyclotomic group at
$\ell$, with value $\chi(\sigma(a))$ on $a$.
These are also the reductions of the corresponding
finite order characters in characteristic zero.

We give a criterion for a finite collection
of sums, indexed by $d$. Set
\begin{equation}\label{eq:fasum}
  S_{d,n}(\chi)=
      \sum_{a\in\mathscr A} c_{d,a}
      \sum_{u\in(\mathbf Z/\ell^n)^\times}
        \chi(\sigma(a)u) F_{d,n}(a,u),\qquad
                         c_{d,a}\in {\overline{\mathbf k}}^\times .
\end{equation}
For each $d$ choose $P_d$ a power of $p$ fixing
its coefficients $c_{d,a}$, with $P_d\equiv1\bmod\ell$.
Put $r_d=v_\ell(P_d-1)$. Make the following
assumptions for all large $n$.
\begin{enumerate}
\item The functions $F_{d,n}$ are even in $u$
and, for a unit $\rho_{d,n}\in\mathbf Z_\ell^\times$
independent of $a,u$, satisfy
\begin{equation}\label{eq:fafrob}
       F_{d,n}(a,u)^{P_d}=F_{d,n}(a,\rho_{d,n}u).
\end{equation}
\item Choose one sufficiently large $J\ge\max_d r_d$
as in Lemma~\ref{lem:fadense}.
Write $r=r_d$ and let $\xi\in {\overline{\mathbf k}}$ be any primitive
$\ell^r$-th root. At $y\in U_J$, put
$u_0=\tau y/\sigma(a)$ for each $(a,\tau)$.
The sums
\begin{equation}\label{eq:faadd}
    \sum_{w\bmod\ell^r}\xi^w
       F_{d,n}\big(a,u_0(1+\ell^{n-r}w)\big)
\end{equation}
are values of fixed regular functions on curves
above the respective coordinates of
\eqref{eq:fadense}. More precisely, for each
$d,\xi,a,\tau$ allow a finite list of irreducible
curves over ${\overline{\mathbf k}}$ with a dominant morphism to the
$j$-line and a regular function on each. One
can use any point of the indicated fibre from
one of these curves to realize the value, in
the sense that at least one such point must
exist. For one index $(a,\tau)$ for each $d,\xi$,
all functions in its list must be nonconstant.
The lists are independent of $n,y$.
\end{enumerate}

\begin{theorem}\label{th:fasim}
Under these hypotheses there are arbitrarily
large $n$ for which \emph{every} character
of exact conductor $\ell^n$ as above satisfies
\[
                       S_{d,n}(\chi)\ne0
                                      \quad\text{for all }d.
\]
One can impose divisibility of $n$ by any fixed
positive integer.
\end{theorem}

\begin{proof}
Fix $d$ and suppress it. Suppose $S_n(\chi)=0$.
Raising to the power $P$ and reindexing the
inner sum using \eqref{eq:fafrob} gives
$S_n(\chi^P)=0$, since the extra factor
$\chi^P(\rho_n^{-1})$ is common and nonzero.
Thus the same vanishing holds for all
$\chi^{P^i}$. For $n>r+1$, the powers of $P$
modulo $\ell^{n-1}$ range over the full subgroup
$1+\ell^r\mathbf Z_\ell$ modulo $\ell^{n-1}$,
since $\ell$ is odd. Multiply each equation
for $\chi^{P^i}$ by $\chi^{P^i}(y^{-1})$ and
average over this finite group of exponents.
Its order is a power of $\ell$, invertible in ${\overline{\mathbf k}}$.
The average of $\chi^{P^i}(t)$ equals $\chi(t)$
if $\chi(t)^{\ell^r}=1$ and equals zero
otherwise, by a geometric sum. For
$t=\sigma(a)u/y$ the surviving $u$ have exactly
the form
\[
       u=\tau y\sigma(a)^{-1}(1+\ell^{n-r}w)
                               \pmod{\ell^n},
\]
with $\tau\in\mu_{\ell-1}$ and $w\bmod\ell^r$.
Indeed $\chi$ is faithful on $U_1/U_n$.
For $n\ge2r$ its restriction on the last factor
is $\xi^w$ for a primitive $\ell^r$-th root $\xi$.
The sign pair gives twice the same contribution,
by evenness. As $p\ne2$ we obtain a relation
\begin{equation}\label{eq:farel}
           \sum_{(a,\tau)\in\mathscr A\times\mathscr E}
                        c_a G_{a,\tau}=0
\end{equation}
where $G_{a,\tau}$
denotes \eqref{eq:faadd}. This relation holds
for every $y\in U_J$.

For fixed $d,\xi$ and one choice of curve in
each list take their product. Its dimension
is $s=|\mathscr A||\mathscr E|$ and it is
irreducible over the algebraically closed field.
The left side of \eqref{eq:farel} is a nonzero
regular function there. Indeed vary just the
coordinate with a nonconstant function and
nonzero coefficient. Its zero set has dimension
at most $s-1$, as does the Zariski closure
of its image on the product of $j$-lines.
Take the union of these proper closed sets
over the finitely many choices of curves,
roots and tests. It is still a proper closed
subset of the same irreducible product.

Whenever even one test fails for even one
character at a given large $n$, all tuples
\eqref{eq:fadense} for that $n$ lie in this
fixed closed subset. Its containment of the
tuples for every sufficiently large multiple
of $m$ contradicts Lemma~\ref{lem:fadense}.
We may enlarge $m$ by the requested factor
at the outset.
\end{proof}

This proves a simultaneous assertion without
assuming that an arbitrary infinite subset of
conductors carries a dense orbit. The use of
one product of $j$-lines is essential. Infinitude
of the good conductors for each of several
unrelated tests would not give the assertion.

\section{Split unipotent translates}
\label{sec:fageom}

Here we verify the mechanism for ordinary CM
points on modular curves. Write
\[
       n_\ell(x)=\begin{pmatrix}1&x\\0&1\end{pmatrix}
\]
at $\ell$, with other components trivial.
Use the adelic convention of
\cite[\S\S4.1--4.6]{Hsi}. Thus lattices are
row lattices, the right level change by $g$
uses multiplication of the standard rows by
$g'=\det(g)g^{-1}$ before the old identification,
and the right action on functions is evaluation
at the point with changed level. Use a modular
curve of finite level away from $\ell$, allowing
a finite Igusa level on the ordinary locus at
$p$. One can refine the fixed level to remove
automorphisms. Work in characteristic $p$ with
regular functions on this ordinary locus.

Take one test at a time. Use the CM elliptic
curves $x(a)$ of lattice class $[a]^{-1}$
with maximal order, and compatible levels.
More explicitly the finite frames are those
of $\iota(a)\varsigma$ with the frame for
$\varsigma$ giving $\widehat{\mathcal O}_K$.
Here $\iota$ is multiplication by $K$ and $a$
has norm one and is trivial at $p,\ell$.
The adjugate of multiplication by $a$ acts
by $a^c$. At $\ell$ take $\varsigma$ so that
the rows correspond to $b_1 e_1,b_2 e_2$,
where $e_1,e_2$ are the two idempotents of
$K_\ell$ in the chosen order and $b_i$ are
$\ell$-adic units. These data are fixed as
$n$ varies. Put $c=-b_1/b_2$ and set
\begin{equation}\label{eq:fapoint}
      x_n(a,u)=x(a)n_\ell(cu/\ell^n).
\end{equation}
The points use the good reductions of the
ordinary CM curves, with all changes at $\ell$
realized by prime-to-$p$ isogenies. Let $f$
be a fixed regular function of this finite
level, spherical at $\ell$, and put
$F_n(a,u)=f(x_n(a,u))$.

\begin{proposition}\label{prop:fageom}
Suppose the values are even in $u$ and that
the following Fourier condition holds on the
geometric component containing $x(1)$, before
adding level at $\ell$. Use a cusp with
$\ell$-frame the identity, with expansions
in the ordinary trivialization at $p$.
For each $r\ge1$ and each unit class modulo
$\ell^r$ there is a positive Fourier index
in that class with nonzero coefficient in ${\overline{\mathbf k}}$.
Indices may have denominators prime to $\ell$.
Then the two hypotheses for this test in
Theorem~\ref{th:fasim} hold for any fixed
nonzero coefficients $c_a\in {\overline{\mathbf k}}$. The same
conclusion holds if the test is reindexed
by $\chi\mapsto\chi^{-1}$ in the sense that
the simultaneous conclusion is unchanged.
\end{proposition}

\begin{proof}
The new local lattice is generated by
$b_2 e_2$ and $b_1 e_1-cu\ell^{-n}b_2 e_2$.
Its class at $\ell$ is represented by
$(1,u\ell^{-n}) O_{n,\ell}$, as is seen by
multiplying the standard generators $(1,1)$,
$(0,\ell^n)$ and scaling both by the unit
$b_1$. Elsewhere the class is unchanged.
At $u=u_0=\tau y/\sigma(a)$ the underlying
$j$-value is therefore exactly the coordinate
in \eqref{eq:fadense}. The normalizing $c$
in \eqref{eq:fapoint} allows the two frame
constants to differ between tests.

Take a common power $P$ of $p$ over which the
fixed function, the finitely many marked
$x(a)$ at level away from $\ell$, their CM
actions, the prime-to-$p$ isogenies from one
to the others and the coefficients $c_a$
are defined. Such isogenies come from ideals
prime to $p\ell$ using the same CM type.
Take a further power so $P\equiv1\bmod\ell$.
On the $\ell$-adic Tate modules the $P$-power
Frobenius acts by the same element of
$K_\ell^\times$ for all $a$. Indeed it
commutes with the maximal order and the
chosen isogenies intertwine the actions.
It is thus diagonal with two unit entries
in the fixed idempotent frames. Conjugating
$n_\ell(cu/\ell^n)$ by this diagonal changes
$u$ by a fixed unit ratio, and the remaining
diagonal is absorbed on the right at the
spherical level. Equivalently, prime-to-$p$
level change commutes with Frobenius and
Frobenius on the starting full $\ell$-frame
is this diagonal change of basis. This gives
\eqref{eq:fafrob} with a ratio independent of
$a$. The inverse convention for the frame
would only invert the ratio.

For $r=v_\ell(P-1)$ and $J\ge r$, the sum
\eqref{eq:faadd} is the evaluation at
$x_n(a,u_0)$ with its induced $\ell$-frame
of the function
\begin{equation}\label{eq:faproject}
       \sum_{w\bmod\ell^r}\xi^w
                f\big|n_\ell(c\tau w/(\sigma(a)\ell^r)) .
\end{equation}
In fact the unipotents add, $y\equiv1\bmod
\ell^r$ and right integral translations at
$\ell$ fix $f$. The function has fixed finite
level. For instance conjugating the principal
group of level $\ell^{2r}$ by any of these
unipotents gives integral matrices. We may
use the finitely many geometric components
of this cover above the component of $x(a)$,
since the determinant of every
$n_\ell(cu/\ell^n)$ is one. These are curves
dominant over the $j$-line. Here we use the
standard description of components of ordinary
modular curves by the prime-to-$p$ determinant
level and geometric irreducibility of the
Igusa tower over each component. Equivalently
one can first take full tame level and use
the irreducible ordinary Igusa cover there.

For $a=1$ take the cusp in the assumption.
In each component above it use a lift with
$\ell$-frame $\operatorname{diag}(d,1)$ for
a suitable unit $d$, which runs through the
determinant classes at the new level. At this
cusp the translates on a term of index $b$
multiply it by
\[
            \psi_\ell(bdc\tau w/\ell^r)
\]
with a fixed additive character of conductor
$\mathbf Z_\ell$. Indeed move the integral
diagonal to the right using sphericity and
apply the translation formula at the cusp.
This formula also follows from the Tate
parameter, where a translation changes the
chosen root of that parameter by a root of
unity. Reversing the additive convention
changes the sign throughout. Orthogonality
in \eqref{eq:faproject} selects one unit
class modulo $\ell^r$, with multiplier
$\ell^r\ne0$ in ${\overline{\mathbf k}}$. The hypothesis gives
a nonzero coefficient of positive index on
each such component, proving nonconstancy.
This verifies the second hypothesis with
the coordinate $(1,\tau)$ for any fixed
$\tau$. Inversion permutes all characters
of each conductor, proving the assertion
about reindexing.
\end{proof}

\section{The toric test at the valuation prime}
\label{sec:fatoric}

We keep the field, the two split primes and the
choices preceding Lemma~\ref{lem:fadense}. Assume
$p\nmid q-1$. Write $\Gamma^-_{K,v}$ for the free
anticyclotomic $\mathbf Z_v$-quotient at a rational
prime $v$ split in $K$. In particular at $\ell$ this
is the factor $U_1$ used above. Use geometric
reciprocity for avatars, consistently on the finite
ideles and the local units. We use the same ordinary
CM type $\Sigma$ in this section and the next, with
one embedding into $\mathbf C_p$.

Let $\pi$ be the unitary representation of a
weight-two cuspidal newform, unramified at $\ell$,
of finite central character $\omega_\pi$. Its only
nonsplit level prime is $q$, with
$\pi_q=\mathrm{St}\otimes\nu$ for an unramified
character $\nu$ of square one. Let $\beta$ be unitary,
of type $(1,-1)$ relative to $\Sigma$, restricting
to $\omega_\pi^{-1}$ on rational ideles. Suppose it
is unramified above $\ell$, ramified at the prime
above $q$, and unramified at every other nonsplit
prime. We allow conductor over $p$ in both data.
Write $\mathscr P_{\beta}$ for the integral
\emph{square root} distribution on $\Gamma^-_{K,p}$
of \cite[Definition~5.6]{Hsi}. We distinguish it
from its square throughout. We use the construction
and normalizations of that paper, including the
$p$-modified local vector at $p$.

\begin{theorem}\label{th:fatoric}
There are arbitrarily large $n$ such that for
every finite character $\varphi$ of
$\Gamma^-_{K,\ell}$ of exact conductor $\ell^n$,
\[
               \mathscr P_{\beta\varphi}(1)
                       \in\mathcal O_{\mathbf C_p}^{\times}.
\]
Here $1$ is the trivial character at $p$.
This conclusion holds simultaneously for any
fixed finite list of such data. Equivalently, each
of these integral distributions has unit constant
term. Its square and any pullback of the series
by a continuous group homomorphism are then units.
\end{theorem}

\begin{proof}
First, the nonsplit conductor of $\pi$ is squarefree.
At $q$ the character $\beta_q(\nu\circ N)$
is ramified and trivial on rational scalars, so is
taken to its inverse by conjugation. The special
parameter twisted by this character has no inertia
invariants. Its root number is the square of the
character root number, since the two half-shifts
cancel. Use a trace additive character. By
conjugation invariance and the epsilon functional
equation the square equals the value at $-1$,
which is one. The central correction is also one.
This checks Hypothesis A of \cite{Hsi}. The twists
are trivial at all nonsplit places, since they are
unramified there, are taken to their inverses and
have odd order. These verifications hold for every
twist. The ordinary condition in that construction
concerns $K$ and its CM type.

Choose $\vartheta=(q+\sqrt{-q})/2$ with the sign
of the square root chosen for $\Sigma$. It generates
the full ring over $\mathbf Z$ and is a uniformizer
at the ramified prime. The polarization ideal is
trivial. In \cite[(3.3)--(3.5)]{Hsi} take the basis
at the nonsplit places from $\vartheta,1$ with
different generator one for the base. Thus the
nonsplit matrices $\varsigma_v$ are the identity.
At $\ell$ order the two places as $(\bar w,w)$ in
the notation of that paper, so the conjugated
torus is $\operatorname{diag}(t_{\bar w},t_w)$.
We use exactly these two places for the idempotents
in Proposition~\ref{prop:fageom}. Indeed the rows of
$\varsigma_\ell'$ in the basis $\vartheta,1$ are
unit multiples of these idempotents, by (3.3).
The label $w$ at $\ell$ can be fixed in advance,
since the twisted conductor there has equal
exponents. Keep all other choices fixed as well.

The class of the prime at $q$ is trivial, generated
by $\sqrt{-q}$. Hence the representatives in (5.9)
of \cite{Hsi} can be taken to be $\mathscr A$, of
norm one and trivial at $p,\ell$ and at all other
places in the fixed levels. At weight increment
zero and trivial character, Proposition~5.5 and
(5.9) of that paper give
\begin{equation}\label{eq:faP}
 \mathscr P_{\beta\varphi}(1)
  = C_\pi(\beta\varphi)^{-1/2}
     \sum_{a\in\mathscr A}
        \beta(a)\varphi(a)\,
        \widehat f_{\beta\varphi}^{\,*}(x(a)).
\end{equation}
Hats on modular forms denote evaluation in the
ordinary trivialization. The constant is a unit
by (3.27) and Proposition~5.2 there. The factors
$\beta(a)$ are units since the avatar is unit
valued and the $p$-component of $a$ is trivial.

\smallskip\noindent\emph{Local translation.}
Write $\chi(u)=\varphi(i(u))$ in characteristic
zero for now. At $\ell$ the new first local
unit character is $\chi$. In the Kirillov model
the old vector is spherical with value one on
units and support in $\mathbf Z_\ell$. The new
vector is
$\mathbf 1_{\mathbf Z_\ell^\times}(t)\chi^{-1}(t)$
by \cite[\S3.6.2]{Hsi}, since the old data were
unramified and the new local twist is ramified.
With $c$ the frame constant of \eqref{eq:fapoint},
\begin{equation}\label{eq:faGauss}
 \sum_{u\bmod\ell^n}^{\times}
        \chi(u)\psi_\ell(tcu/\ell^n)
   =G_\chi\,\chi^{-1}(t)
                 \quad(t\in\mathbf Z_\ell^\times)
\end{equation}
and the sum vanishes for nonunits in
$\mathbf Z_\ell$. Here $\psi_\ell$ has conductor
$\mathbf Z_\ell$ and $G_\chi$ is the value at one.
Primitivity proves the vanishing, and $G_\chi$ is
a $p$-unit by the Gauss sum product with its dual.
As translation multiplies the Kirillov function
by the additive phase, this proves the required
identity of vectors. Away from $\ell$ a split
unramified twist does not change the vector,
by \S3.6.2 and (3.10) there, and at nonsplit
places the twist is trivial. The normalization
(3.28) only uses nonsplit places and the unipotents
have determinant one. Thus
\begin{equation}\label{eq:fatrans}
 G_\chi\,\widehat f_{\beta\varphi}^{\,*}(x(a))
   =\sum_{u\bmod\ell^n}^{\times}
        \chi(u)\widehat f_\beta^{\,*}(x_n(a,u)).
\end{equation}
This also follows by applying (3.24) and (5.1)
before taking the ordinary avatar. The change of
level is away from $p$ and transports the
trivialization there. In particular no normalization
of multiplicative Haar measure on the finite units
enters this equality.

\smallskip\noindent\emph{Evenness.}
Put $\alpha=\sqrt{-q}$. At all split places it is
a unit and at $q$ the full nonsplit torus acts.
Let $T_\alpha=\varsigma_f^{-1}\iota(\alpha)\varsigma_f$.
At $\ell$ conjugation by it negates the unipotent
parameter. For $g=\iota(a)\varsigma_f$ and
$h=n_\ell(t)$ we have
\[
     \iota(\alpha)g h=g\, n_\ell(-t)T_\alpha .
\]
On the left, modularity at the fixed parameter
$\vartheta$ multiplies the value at $g h$ by
$\alpha^2/q^2$, using (5.1), since the automorphy
factor is $\alpha$ and the rational determinant
is $q$. On the right (5.3), summed over the
$p$-components of the form, gives the eigenvalue
$\beta_f(\alpha)^{-1}q^{-1}=\alpha^2/q^2$.
The two unipotent translates therefore agree.
This calculation with the holomorphic form gives
the same equality on its avatar. Equivalently one
can apply the two translated forms to the single
CM object $x(a)$, using the same differential for
both, and then change that differential to the
one supplied by the $p$-level. The two forms have
the same weight.

\smallskip\noindent\emph{Fourier support.}
We prove the condition in Proposition~\ref{prop:fageom}.
The form is integral by Propositions~3.19 and 5.3
of \cite{Hsi}, so its reduced avatar is regular
at finite ordinary level. We can use the standard
cusp adjusted to the component of $x(1)$ by
$\operatorname{diag}(d_v,1)$ at the split tame
level primes distinct from $\ell$, where the units
$d_v$ match the determinants of $\varsigma_v$.
There is no adjustment at nonsplit primes, and
the ordinary Igusa level does not require a
determinant adjustment at $p$. At the split
primes this right action is by units by Lemma~3.2.
We can take any extra tame refinement needed for a
fine level at split primes outside the given set.

At $q$, the local character in (3.29) there is
nontrivial modulo the maximal ideal on units.
Indeed its restriction is that of $\beta_q$,
nontrivial of order dividing a power of $q$ times
$q-1$, prime to $p$. Proposition~3.19(4) gives
$\eta\in\mathbf Q_q^\times$ where the normalized
local coefficient is a unit. This persists on a
neighborhood. Put $s=v_q(\eta)$ and take an index
\[
                     b=q^s R
\]
with $R$ a positive prime outside all bad places.
Choose $R$ in a prescribed unit class modulo a
sufficient power of $q$ so that $b$ is in that
neighborhood. Independently prescribe $R$ modulo
$\ell^r$ to put $b$ in any requested unit class.
We can require the residual Galois representation
of the newform to be the identity at Frobenius
at $R$. To see this, in the compositum of its
finite residual field of definition (the fixed
field of its kernel) with the two cyclotomic
extensions, inertia at $\ell$ maps onto the
$\ell$-cyclotomic factor and is trivial on the
other two. Inertia at $q$ acts unipotently in
the residual representation, by local--global
compatibility for the unramified special twist.
Every such matrix has order dividing $p$.
Taking $p$-th powers therefore kills this action
while still surjecting on the $q$-cyclotomic
factor, as $p\nmid q(q-1)$. The $\ell$-cyclotomic
factor is unramified at $q$. Multiply these
elements and apply Chebotarev, using arithmetic
Frobenius for the congruences. Inverting Frobenius
preserves triviality of the residual image.

The good coefficient at $R$ is consequently a
unit by the unramified Whittaker formula, since
the trace reduces to two, up to unit factors.
All other places away from $q,R,p$ see units as
arguments and give units by \S3.6.2, Lemma~3.17
and (5.6) there. The factor at $p$ in
Proposition~5.3 is nonzero and a unit, since $b$
is a $p$-unit. The tame level can be enlarged
once to accommodate the fixed denominator of
$q^s$. This proves the Fourier condition.

Reduce \eqref{eq:faP} and \eqref{eq:fatrans}.
The norm-one representatives contribute the
fixed nonzero coefficients $\overline{\beta(a)}$
and the varying term
$\overline{\varphi(a)}=\overline\chi(\sigma(a))$.
Thus, up to a nonzero scalar, the reduction is
exactly \eqref{eq:fasum}. Proposition~\ref{prop:fageom}
and Theorem~\ref{th:fasim} give the assertion
for the whole list. A series with unit constant
term is invertible and augmentation is preserved
by a group homomorphism, proving the last assertion.
\end{proof}

The argument uses the ramified special prime for
the local Fourier coefficient and for the choice of
$R$. It uses neither a residual large image theorem
nor Theorem C of \cite{Hsi}.

\section{The Katz test on the same CM points}
\label{sec:fakatz}

Assume again $p\nmid q-1$ in the setting of
Lemma~\ref{lem:fadense}. Let $D$ be an algebraic
Hecke character of $K$, unramified above $\ell$.
Suppose its only possible nonsplit conductor prime
is the prime above $q$ and its finite component is
trivial on $\mathbf Z_q^\times$. We place no
restriction on its two weights or the conductor at
$p$. We use the integral measure $\mathcal L_{\mathfrak C,\Sigma}$
of \cite[\S4.8]{Hmu} and write
\begin{equation}\label{eq:fakatz}
  \mathcal K_{\Sigma,D\varphi}
   =\operatorname{pr}_{\Gamma_K,*}
      \big(\widehat{D\varphi}\,\mathcal L_{\mathfrak C,\Sigma}\big),
\end{equation}
where $\Gamma_K$ is the free quotient of the abelian
pro-$p$ extension group unramified outside $p$.
Use the actual prime-to-$p$ conductor of $D\varphi$
with split pairs enlarged to equal exponents,
choosing a side of maximal conductor for $w$ in
\cite[\S3.2]{Hmu}. At $\ell$ both exponents are
$n$ and we choose $\bar w$ first in the ordering
$(\bar w,w)$ of the local algebra. In particular
the first idempotent of the split frame of
\cite[\S3.3]{Hmu} is the same as in
\eqref{eq:fapoint}. Our argument works with either
choice there provided the order is kept fixed.

\begin{theorem}\label{th:fakatz}
There are arbitrarily large $n$ such that
$\mathcal K_{\Sigma,D\varphi}$ is a unit for
every free anticyclotomic character $\varphi$ of
conductor $\ell^n$. For the same CM type and the
same ordered idempotents at $\ell$, this is a test
of the form \eqref{eq:fasum} satisfying
Proposition~\ref{prop:fageom}. Thus it can be imposed
together with any fixed finite list of other such
tests, at the same conductors. The assertion allows
different choices of $\varphi$ among the primitive
characters at each of those conductors.
\end{theorem}

\begin{proof}
\emph{A holomorphic character on the branch.}
Fix an integer $k_0\ge3$. For clarity, write
$\lambda$ for an algebraic character of type
$(k_0,0)$ relative to $\Sigma$ with
$\widehat\lambda=\widehat D\delta$ for a character
$\delta$ of $\Gamma_K$. Such a choice is possible
because we permit finite ramification at $p$.
Indeed, the two principal unit groups embed as an
open subgroup in $\Gamma_K\simeq\mathbf Z_p^2$,
by the ray class sequence, finiteness of the class
group and the fact that the global units are
$\{\pm1\}$. Passing from the pro-$p$ group to the
free quotient is injective on this torsion-free
subgroup. Prescribe $\delta$ there by dividing the
power $x_\Sigma^{k_0}$ by $\widehat D$. Extend by
elementary divisors, taking $p$-power roots in
$1+\mathfrak m_{\mathbf C_p}$. Remove the indicated
power from $\widehat D\delta$ on finite ideles at
$p$. The remainder is smooth on units and takes
algebraic values there. On principal ideles its
value is determined by the infinite power, so by
principalization of powers of ideals all its values
are algebraic. This gives $\lambda$, with the same
unit characters away from $p$ as $D$.

The measure is integral. The values at $1$ and at
$\delta$ of \eqref{eq:fakatz} therefore agree upon
reduction. In fact $\delta$ has compact image in
$1+\mathfrak m_{\mathbf C_p}$, so the norm of
$\delta-1$ is strictly less than one. It suffices
to test the Katz integral of
$\widehat{\lambda\varphi}$. This choice avoids any
differential operator in (4.17) of \cite{Hmu}.

Choose $\vartheta=\sqrt{-q}/2$ with the sign for
$\Sigma$. The polarization ideal is one. In
\S\S3.1--3.4 of \cite{Hmu} take $\theta_q=\vartheta$
and the base different generator one at $q$.
The frame there is the identity. At each split
level prime and at $p$ the indicated matrix (3.1)
has determinant one. At $\ell$ we use the same
frame for the original and the twisted forms,
even when $\ell$ is outside the original level.
It is an allowed integral basis at that prime.
Use the same norm-one representatives $\mathscr A$
as in \eqref{eq:fasum}, trivial also at the fixed
levels. The class of the ramified prime is trivial,
so (4.17) gives
\begin{equation}\label{eq:faE}
  \mathcal K_{\Sigma,D\varphi}(\delta)
    =\sum_{a\in\mathscr A}
       \lambda(a)\varphi(a)\widehat E_{\lambda\varphi}(x(a)).
\end{equation}
Here $E_\lambda$ denotes the normalized holomorphic
Eisenstein series of (4.8), with the corresponding
tame modulus omitting $\ell$ when the character is
untwisted. All $\lambda(a)$ are $p$-units by the
avatar formula.

\smallskip\noindent\emph{The split section.}
We detail the change at $\ell$. In the notation of
(4.3)--(4.4) of \cite{Hmu} the old Schwartz function
is $\Phi_0(X,Y)=\mathbf 1_{\mathbf Z_\ell^2}(X,Y)$.
The new first and second unit characters of the
Hecke character are $\chi$ and $\chi^{-1}$,
where $\chi(u)=\varphi(i(u))$. Thus the new
Schwartz function is
\[
 \Phi_\chi(X,Y)=
 \mathbf 1_{\mathbf Z_\ell^\times}(X)\chi^{-1}(X)
    \int_{\mathbf Z_\ell^\times}
              \chi^{-1}(t)\psi_\ell(Yt)\,dt .
\]
The integral is additive, with volume one for
$\mathbf Z_\ell$. It vanishes unless $v_\ell(Y)=-n$.
For $Y=\ell^{-n}z$ with $z$ a unit it is $\chi(z)$
times a fixed $p$-unit, by primitivity and the
Gauss sum formula, including the factor $\ell^{-n}$.
For the frame constant $c$ of \eqref{eq:fapoint},
\begin{equation}\label{eq:faPhi}
 \sum_{u\bmod\ell^n}^{\times}\chi(u)
      \Phi_0(X,Y+cuX/\ell^n)
                    =B_\chi\Phi_\chi(X,Y)
\end{equation}
with $B_\chi$ a $p$-unit. Indeed for unit $X$ the
left side selects $u=-z/(cX)$ modulo $\ell^n$
on the indicated support and is zero elsewhere.
For $X$ integral and not a unit, the condition
depends only on $u$ modulo $\ell^{n-1}$, so its
sum vanishes by primitivity. For nonintegral $X$
both sides vanish.

Apply the Godement integral (4.3) to
\eqref{eq:faPhi}. Right translation acts on its
row as in that equation and the rational restriction
of the character has not changed. This gives an
identity of sections, initially in the domain of
convergence and then by continuation. The remaining
sections are unchanged. At split bad primes they
use only the unit characters and the rational
restriction, at the nonsplit places the twist is
trivial, and the other spherical sections use just
the rational restriction. Thus the normalized forms
satisfy
\[
 B_\chi\widehat E_{\lambda\varphi}(x(a))=
     \sum_{u\bmod\ell^n}^{\times}
          \chi(u)\widehat E_\lambda(x_n(a,u)).
\]
The archimedean normalization (4.8) is fixed and
the ordinary trivialization commutes with the
changes at $\ell$ by (2.6)--(2.7). In particular
the $p$-part of $\lambda$ causes no varying scalar.

For evenness use $\alpha=\sqrt{-q}$, lying in the
torus of (4.11) at all finite places, and
$T_\alpha=\varsigma_f^{-1}\rho(\alpha)\varsigma_f$
with the embedding $\rho$ there. At
$g=\rho(a)\varsigma_f$ one has
$\rho(\alpha)g n_\ell(t)=g n_\ell(-t)T_\alpha$.
On the left modularity in (4.8) at the fixed
parameter multiplies the value at $g n_\ell(t)$
by $\alpha^{k_0}$, and on the right (4.11) gives
$\lambda_f(\alpha)^{-1}=\alpha^{k_0}$.
This proves evenness of the values. The equality
for the avatars follows by evaluating the two
translated forms on $x(a)$ and using the same
differential for both.

\smallskip\noindent\emph{A local unit at the ramified
prime.}
Use the factor $L(0,\lambda_q)A_b(\lambda_q)$ in
(4.7) and (4.9) of \cite{Hmu}, where
\[
    A_b(\lambda_q)=\int_{\mathbf Q_q}
         \lambda_q^{-1}(x+\vartheta)\psi_q(-bx)\,dx .
\]
Here $\lambda_q$ is the character over $q$ and
$\psi_q$ has conductor $\mathbf Z_q$. Use the
stable integral for $b\ne0$. On sufficiently
large outer shells its integrand without the
phase is constant on each shell, since the
character is trivial on rational units, and the
phase integrates to zero there. In particular
$A_b$ is locally constant away from zero.

If $\lambda_q$ is unramified put
$A=\lambda_q(\vartheta)$. This is a $p$-unit
different from one, since the square of the
ramified prime is $(q)$ and the absolute value
of its character on a uniformizer is
$q^{-k_0/2}$ in the complex embedding. For
$v_q(b)=-1$ the shells outside $\mathbf Z_q$
give zero, the unit shell gives $-1/q$, and
$q\mathbf Z_q$ gives $A^{-1}/q$. Thus
\begin{equation}\label{eq:faq}
        L(0,\lambda_q)A_b(\lambda_q)
           =\frac{A^{-1}-1}{q(1-A)}
           =\frac1{qA}.
\end{equation}
This calculation is made before reduction.

If $\lambda_q$ is ramified its unit character
remains nontrivial after reduction since the
unit quotients have order dividing a power of
$q$ times $q-1$. The function
$H(x)=\lambda_q^{-1}(x+\vartheta)$ takes $p$-unit
values and is nonconstant modulo the maximal ideal.
Indeed every element of $K_q^\times$ outside
$\mathbf Q_q^\times$ is a rational multiple of
$x+\vartheta$. Suppose the reduction of $H$ were
constant. Taking $x$
of arbitrarily large negative valuation then
forces $\overline{\lambda_q}(q)=1$ by comparing
consecutive shells, and the constant must be one.
Thus the reduction would be trivial on rational
scalars and then also on all $x+\vartheta$, a
contradiction.

Choose an additive translate difference
$H(x+h)-H(x)$ nonzero after reduction. It is
locally constant and compactly supported since
the ratio of the arguments tends to one at
infinity. Some finite Fourier coefficient of the
reduction is nonzero, by inversion on a finite
additive $q$-group. The coefficient at zero
vanishes by translating a sufficiently large
ball containing $h$ and the support. For a nonzero
frequency $b$ the coefficient is the reduction
of $(\psi_q(bh)-1)A_b(\lambda_q)$, with the
same volume normalization up to a power of $q$.
Consequently some $A_b$ is a unit, and the
$L$-factor in this case is one.

\smallskip\noindent\emph{Fourier support.}
By Proposition~4.4 of \cite{Hmu} the form is
integral and its reduced avatar is regular on
a finite ordinary level. Use the standard cusp
on the component of $x(1)$, possible by the
determinants checked above. Any extra tame
refinement can be taken at good split primes
with a basis of determinant one. At $q$ choose
a neighborhood of a nonzero argument with unit
local factor as just proved and let $s$ be its
fixed valuation. As in the preceding local
calculation we can use indices with denominator
a fixed power of $q$, enlarging the level once
if necessary. Take $b=q^s R$ where $R$ is a good
rational prime. Prescribe $R$ in unit classes
modulo powers of $q$ and $\ell$ so that $b$ is
in the chosen neighborhood and in any desired
unit class modulo $\ell^r$. Require also that
$R\equiv1\bmod p$ and that $R$ be congruent to
one modulo the conductor of the finite unit
part of $\lambda_+=\lambda|_{\mathbf A_{\mathbf Q}^\times}$.
The latter modulus is prime to $q\ell$.
Such $R$ exist by Dirichlet's theorem.
In (4.9) the factor at $R$ is
$1+R\lambda_{+,R}(R)=1+R^{1-k_0}$, reducing to
two. The remaining factors in (4.9)--(4.10)
away from $q,R$ are units, since $b$ is a unit
at all the other finite primes, and the sum over
the $p$-components selects exactly one of them.
This proves the required support.

Substitution in \eqref{eq:faE} and reduction now
give \eqref{eq:fasum} up to a nonzero scalar,
with coefficients $\overline{\lambda(a)}$. This
proves the theorem by Proposition~\ref{prop:fageom}
and Theorem~\ref{th:fasim}.
\end{proof}

\section{Joint choices and the factor on the cover}
\label{sec:fajoint}

Take $q\equiv-1\bmod p$ as in \S\ref{sec:fttest}.
Write $p=P\bar P$ and use the order $(P,\bar P)$
for the two infinity components. Use the CM type
$\Sigma=\{\bar P\}$ for the toric test. Thus $\beta$
has type $(-1,1)$ in this order. Let $D_{5,0}$
and $D_{6,0}$ satisfy the assumptions of
Theorem~\ref{th:fakatz}, for CM types $\{\bar P\}$
and $\{P\}$, respectively. Write $L_f$ for the
finite part of an $L$-function.

\begin{theorem}\label{th:fajoint}
Use the data of Theorem~\ref{th:fatoric} and the
two Katz data above. The choices of frames for
the two types can be made so there are arbitrarily
large $n$ such that \emph{every} free
anticyclotomic character $\varphi$ of conductor
$\ell^n$ gives three units
\[
  \mathscr P_{\beta\varphi},\qquad
  \mathcal K_{\{\bar P\},D_{5,0}\varphi},\qquad
  \mathcal K_{\{P\},D_{6,0}\varphi}.
\]
One may take different primitive characters in
these three positions at the same conductor.
One may also first choose a twist $\varphi_A$
for the fifth factor and then one $\varphi_B$ of
arbitrarily greater conductor for \emph{both} the
toric and sixth factors. A finite list of nonzero
Laurent polynomials modulo $p$ in the individual
twist values at split primes away from $\ell$,
including the places over $p$, may simultaneously
be required to have nonzero values there.

Let $i:\Gamma^-_{K,p}\to\Gamma=1+p\mathbf Z_p$
have open image and put
\[
   a=i_*\big(\mathscr P_{\beta\varphi_B}^{\,2}\big)
       \in\mathcal O_{\mathbf C_p}[[Z]],\qquad
   1+Z=[1+p].
\]
For a $p$-power root $\zeta$, let $\phi_\zeta$
have avatar $\psi_\zeta\circ i$ with
$\psi_\zeta(1+p)=\zeta$. Set
$\beta_\zeta=\beta\varphi_B\phi_\zeta$.
For sufficiently high orders,
\begin{equation}\label{eq:faunit}
 a(\zeta-1)=u\,\zeta^b
   \frac{\rho_\Omega^4}{(2\pi\mathrm i)^3}
     \varepsilon(1/2,\pi_p\otimes\beta_{\zeta,P},\psi_p)
                          L_f(1/2,\pi_K\otimes\beta_\zeta)
\end{equation}
with $|u|=1$, $b\in\mathbf Z_p$ fixed and
$\rho_\Omega=2\pi\mathrm i\Omega_p/\Omega_\infty$
for the periods of \cite{Hsi}. Use the additive
character of (0.2) there. In particular the first
unit coefficient of $a$ has index zero, and
$|a(z-1)|=1$ for \emph{every} $|z-1|<1$.
\end{theorem}

\begin{proof}
For the opposite CM type transport the Katz
calculation by the field automorphism $c$ of $K$.
Regard $K$ with embedding $\Sigma\circ c$ as
identified with $K$ with embedding $\Sigma$ by $c$.
Transport the ideal, the ordered idempotents,
$\vartheta$, the finite frames and the CM action,
including the ordinary trivialization. In the
common embedding the lattices of $a$ for the
opposite type are the lattices of $a^c$ for the
original type. This follows in the row description
of \cite[\S3]{Hmu} by sending each basis vector
of $K$ to its conjugate. The rational matrix
entries in the transported bases are unchanged.
In (4.3)--(4.6) there the character is relabelled
by $c$, with the auxiliary weight adjustment
transported in the same way. Thus (4.17) for
the holomorphic test is the same sum with the
ideles relabelled. We take the representatives
of the opposite type to be $\mathscr A^c$ and
its ordered pair at $\ell$ to be the conjugate
pair, allowed by equality of conductor exponents.
The varying character then becomes
$\varphi^c=\varphi^{-1}$. Inversion permutes the
primitive characters at each conductor. There
is no conjugation of the coefficient valuation.

The proofs of Theorems~\ref{th:fatoric} and
\ref{th:fakatz} now verify the hypotheses of
Proposition~\ref{prop:fageom} with one product of
$j$-lines. Apply Theorem~\ref{th:fasim} once to
the three tests. This gives the common conductors.
Using two of these conductors successively gives
the assertion about $\varphi_A,\varphi_B$.

For a split prime $\mathfrak l$ away from $\ell$,
its Frobenius in $\Gamma^-_{K,\ell}$ is nonzero.
Indeed, principalize $\mathfrak l^h=(x)$. If the
projection vanished, the ratio of the $\ell$-adic
components of $x$ would be a root of unity, by the
order class sequence. Then $x/x^c$ would be a root
of unity in $K$, contradicting the distinct ideals.
For a nonzero element of $\mathbf Z_\ell$ the
orders of its values under all characters of order
$\ell^{n-1}$ tend uniformly to infinity. Reduction
preserves these orders. This avoids the roots of the
finitely many polynomials.

For \eqref{eq:faunit} use the increment-zero computation in the proof of
Proposition~\ref{prop:fths}, specifically \eqref{eq:fths}, applied now
to the fixed character $\beta\varphi_B$. The hypotheses were checked in
Theorem~\ref{th:fatoric}; inertia at $P$ is open in the anticyclotomic tower,
so its local twist has conductor tending to infinity and the standard local
factor is eventually one. The CM type is $\{\bar P\}$, with the same
normalization of Theorem~A of \cite{Hsi}. In that theorem $m=0$ is the
weight increment, whereas $m$ in the type preceding (5.10) is one.
The ratio computed in Proposition~\ref{prop:fths} is again a unit times
$\zeta^b$, since $2\delta$ is a unit above $p$ and the split ideal is
fixed after $\varphi_B$ is chosen.
The assertion on the entire open disc uses
augmentation in Theorem~\ref{th:fatoric} and
integrality, independently of the threshold in
the interpolation formula.
\end{proof}

\begin{corollary}\label{cor:faproduct}
Suppose the fixed finite characters have
$A_0=\chi_{h,0}\chi_{\theta,0}^c$ and
$B_0=\chi_{h,0}\chi_{\theta,0}$, with both
characters unramified above $\ell$. The successive
twists of Theorem~\ref{th:fajoint} can be realized
as the changes in these products, with
$n_B\ge 2n_A$ for the two conductor exponents
and with the change of $\chi_\theta$ unramified
on the first side at $\ell$. They preserve all
unit characters away from $\ell$. The three
unit conclusions persist after the variable
substitutions of \S\ref{sec:fttest}. Extra deletions
at any fixed finite list of split primes away
from $p\ell$ can preserve the two Katz units.
An extra unramified deletion at $q$ requires the
reduction of its Euler value to differ from one.
\end{corollary}

\begin{proof}
Apply Remark~\ref{rem:ftrealize} to the successive twists in
Theorem~\ref{th:fajoint}. The change in the unit pair of $\chi_\theta$
is $(1,R_1^{-2})$ there; the second conductor exponent is $n_B$,
since $n_B>n_A$. We may require $n_B\ge2n_A$ by unboundedness of the
available conductors.

The substitutions are induced by continuous
group homomorphisms. In particular with
$g^N=(u,v')$ on the two principal groups, the
second Katz substitution on $x$ is
$x(v',u)x(u,1)/x(v',1)=x(u,u)$ and the toric one
uses $u/v'$. All preserve units. Extra split
deletions at an unramified place have reductions
at augmentation of the form $1-c_0 Z^{\pm1}$
with $c_0\ne0$ and $Z$ the reduced twist value.
Use the polynomial assertion of
Theorem~\ref{th:fajoint}, also for the opposite
Euler denominator $1-D_{6,\bar P}(p)$ when the
second weight is zero. Indeed its unramified
parameter is the avatar at the local uniformizer,
hence a fixed unit times the twist and a group
element. At a ramified character there is no
factor to delete. At $q$ the varying twist is
trivial, explaining the separate condition.
\end{proof}

These choices address the two Katz values and
the indefinite toric factor. A definite
quaternionic period is a different input. The
corollary makes no assertion about such a period
or the comparison of its integral lattice with
a geometric boundary map.

\proofpart{VI}{Ordinary periods and the CM family}
The period computation begins with a geometric
pairing at finite level. A cyclotomic test fixes the
higher moments once the weight-two scale is known.
We use the coefficient ring of the ordinary tower
only on the indicated tame component. In the application
the integer $m$ is one less than the modular weight
of the theta family. Corollary~\ref{cor:ftcmperiod}
controls the product at weight one.

\section{The ordinary cup product at a higher moment}
\label{sec:kacup}

Let $p$ be odd, $N\ge5$ prime to $p$, $R_r=Np^r$ for $r\ge1$,
$Y_r=Y_1(R_r)$ in the marked-point model, and $X_r$ its smooth
compactification over $\mathbf Q$. We work geometrically, using
the comparison of singular and \'etale cohomology and compatible
roots of unity $\xi_n=\exp(2\pi i/p^n)$ to write scalar traces.
Write $\mathscr H=T_p E=R^1\pi_*\mathbf Z_p(1)$ for the Tate
module of the universal elliptic curve. Use
$\operatorname{TSym}^k=(\mathscr H^{\otimes k})^{\mathfrak S_k}$
with pure powers denoted by $v^{[k]}$. Pair the two copies by
restricting the product of the alternating pairings on the
tensor factors. Thus
\[
            [v^{[k]},u^{[k]}]_k=\det(v,u)^k .
\]
On $\mathbf C/(\mathbf Z\tau+\mathbf Z)$ use the basis
$e_1=\tau,e_2=1$ of integral cycles, with determinant in that
order. We choose the sign of the Tate identification accordingly.
Changing the alternating convention introduces only $(-1)^k$.
This calculation does not require a perfect integral pairing of
two divided power lattices in degree $k$.

Put $\Gamma_r=\Gamma_1(R_r)$, $\rho:Y_{r+1}\to Y_r$ the level
map, $\sigma:Y_{r+1}\to Y_r$ the map of argument $p\tau$, and
$W_r$ the cohomological Fricke pullback for
$\left(\begin{smallmatrix}0&-1\\R_r&0\end{smallmatrix}\right)$.
The Hecke operators $U,U'$ are the ordinary Fourier operator
and its transpose, respectively, in the convention of
\cite[\S2.4]{KLZ}. Write $d_a=\langle a\rangle_p$ for the
diamond pullback, with trivial tame component. Set
\[
 \begin{split}
 H_r&=e' H^1(X_r,\mathbf Z_p(1)),&
 H&=\varprojlim_{\rho_*} H_r,\\
 V_{k,r}&= e' H^1_{\rm par}
           (Y_r,\operatorname{TSym}^k\mathscr H(1))
                      \otimes\mathbf Q_p .
 \end{split}
\]
Here $e'$ denotes the ordinary projector for $U'$ and parabolic
means image from compact support. In all finite-level formulas
we extend coefficients if needed. On $H$ use
$\Lambda_D=\mathbf Z_p[[\mathbf Z_p^\times]]$ with $[a]$
acting as $d_{a^{-1}}$. Let $x_{k,r}$ denote the degree-$k$
moment at level $r$ of $x\in H$. Cup products below include
the geometric trace and coefficient pairing just specified.

At level $r$ the deeper markings above $P$ are the inverse
system of $Q$ with $p^{b-r}Q=P$ at levels $b\ge r$.
The vector at level $b$ is $NQ$ of order $p^b$.
The corresponding space of Tate vectors at the complex base
point is
\[
                      e_2+p^r\mathbf Z_p^2 .
\]
The moment is obtained by integrating $v^{[k]}$ against these
coefficients. This is precisely the marking normalization in
\cite[\S\S4.4--4.5]{KLZ}. Equivalently one multiplies by the
marked power at arbitrarily high level modulo each fixed precision
and takes trace. These descriptions agree by finite pushforward
of the constant sheaf along the covering. They give
$\rho_*x_{k,r+1}=x_{k,r}$, commute with $U'$ and the transposed
tame Hecke operators, and satisfy
\begin{equation}\label{eq:kadiam}
            (d_a x)_{k,r}=a^{-k}d_a x_{k,r}.
\end{equation}
Here $a$ in the scalar is the full $p$-adic unit. Indeed changing
the marked point by $a$ rescales its lifts by $a$, so returning
a lift to the original fibre inserts $a^{-1}$ on its vector.
The compatibility with $U'$ follows also from the dual isogeny
for the matrix $\operatorname{diag}(p,1)$, which sends the new
horizontal marked vector to the old one. At every finite depth
the same verification applies before passing to the limit.

For clarity, compactly supported lifts can be used in this
description. At every level the map from degree one with compact
support to degree one on the compact curve surjects. A compatible
system of lifts exists by compactness, since any finite list of
levels can be lifted at its highest level and traced down.
Moments of the lifts restrict to the stated ordinary moments
by functoriality, so these belong to the parabolic image.
The same compactness argument or finite cellular cochains on
a surface with boundary justify the measure-coefficient
description. In the latter model take a finite triangulation of
the surface obtained by truncating all cusps, with relative
cochains for compact support. Cochains in a fixed degree at each
level are finite sums of free modules on the sheets with the
local transports, and transition on sheets adds coefficients.
The limit therefore has measure coefficients. Compatible
classes admit compatible cocycles by compactness and the same
finite-level lifting argument. Equality in the limit of classes
implies equality modulo coboundaries by the analogous compactness
argument on primitives. The resulting cup products are computed
by the ordinary local-system cup product.

\begin{theorem}\label{th:kacup}
For $x,y\in H$ define the scalar at $a\bmod p^r$ by
\[
  M_r(a;x,y)=
       \big\langle x_{0,r}, W_r^{-1}(U')^r d_{a^{-1}}y_{0,r}
                                              \big\rangle_{0,r}.
\]
These values add under refinement and
\[
       \mathcal C(x,y)=\varprojlim_r
          \sum_{a\bmod p^r}^* M_r(a;x,y)[a^{-1}]
                     \in\Lambda_D
\]
is bilinear over $\Lambda_D$. For every $k\ge0$ and finite
character $\varepsilon$ of conductor dividing $p^r$, the
specialization $[z]\mapsto z^k\varepsilon(z)$ satisfies
\begin{equation}\label{eq:kacup}
 \mathcal C(x,y)(\mathcal I^k\varepsilon)=
  \sum_{a\bmod p^r}^*\varepsilon^{-1}(a)
    \big\langle x_{k,r},
       W_r^{-1}(U')^r d_{a^{-1}}y_{k,r}\big\rangle_{k,r},
\end{equation}
where $\mathcal I(z)=z$. In particular there is no factorial
or power of $p$ multiplying the right side. On a nontrivial
tame $p$-diamond component the pairing $\mathcal C$ is perfect.
On such a component, after taking the inverse-diamond
$\varepsilon$-projection, the moment map from the
characteristic-zero weight fibre to $V_{k,r}$ is injective
and its image is nondegenerate for the indicated specialization.
\end{theorem}

\begin{proof}
First we check exact trace compatibility in arbitrary degree.
In this paragraph the operators are defined over $\mathbf Q_p$.
On cohomology with the indicated coefficients we have
\[
 \rho^* W_r^{-1}=W_{r+1}^{-1}\sigma^*,\qquad
 \rho^*U=U\rho^*,\qquad
 U W_r^{-1}=W_r^{-1} U',\qquad
 \sigma^*\rho_* = U'\sum_{b\equiv1\bmod p^r} d_b .
\]
The sum uses the $p$ lifts of one at level $r+1$.
The first identity follows from multiplication of the Fricke
matrix by $S=\operatorname{diag}(p,1)$ on the right, the
second from the unchanged upper coset list, and the third from
interchange of the two diagonal double cosets. For the last
identity write $\rho_*$ as the sum over
$\Gamma_{r+1}\backslash\Gamma_r$. The matrices for $U'$
at level $r+1$ are $S L_j$,
$L_j=\left(\begin{smallmatrix}1&0\\R_{r+1}j&1\end{smallmatrix}\right)$,
$0\le j<p$. This follows by intersection with
$S^{-1}\Gamma_{r+1}S$. Take lifts $D_b$ for $d_b$ in
$\Gamma_r$ with lower left entry divisible by $R_{r+1}$.
The matrices $D_b S L_j S^{-1}$ run over the required cosets
since the bottom rows modulo $R_{r+1}$ give exactly all lifts
of $(0,1)$ modulo $R_r$. Thus the two sums of pullbacks agree,
including their local coefficient actions. These matrix
identities use the full Fricke matrix. They do not use a
factorization into separate operators at $N$ and $p$.

For $x_{k,r}=\rho_*x_{k,r+1}$ and similarly for $y$, move
the first trace to the other side as a pullback. The displayed
identities give
\[
  \rho^* W_r^{-1}(U')^r \rho_*
       = W_{r+1}^{-1}(U')^{r+1}
                  \sum_{b\equiv1\bmod p^r}d_b .
\]
One may apply this with any lifted diamond on $y$. This proves
the refinement identity for the scalars in every degree,
so the right side of \eqref{eq:kacup} is unchanged at any higher
level. In degree zero all operations are integral, since Fricke
is an isomorphism on the curve and the coefficients are constant.
The diamond adjoint is its inverse and Fricke exchanges a diamond
with its inverse. Thus applying $[u]$ in either variable changes
$M_r(a)$ to $M_r(au)$. This proves the claimed bilinearity.

We next compute the scalar in degree $k$ modulo $p^b$ at a
level $b\ge r$. At that level and for a fixed unit lift of $a$,
replace the second moment input by the ordinary tower element
$y'=(U')^b d_{a^{-1}}y$. By \eqref{eq:kadiam} its moment is
$a^k (U')^b d_{a^{-1}} y_{k,b}$. The two measure coefficients
for $x,y'$ are both supported on $e_2+p^b\mathbf Z_p^2$.

In the basis of cycles at $\tau$ and $-1/(R_b\tau)$ the
isogeny $z\mapsto z/\tau$ has matrix
$\left(\begin{smallmatrix}0&-R_b\\1&0\end{smallmatrix}\right)$.
The pullback on $\mathscr H=R^1\pi_*\mathbf Z_p(1)$ uses its
adjugate, since it is the dual isogeny on Tate vectors.
The inverse Fricke on the degree-$k$ system uses the same
base map and the $k$-th power of this adjugate divided
in degree one by $-R_b$. This follows from the square of
the Fricke isogeny, which is multiplication by $-R_b$.
Thus its degree-one coefficient map is
\[
           J_b=\begin{pmatrix}0&-1\\1/R_b&0\end{pmatrix}.
\]
For $v,u\in e_2+p^b\mathbf Z_p^2$ we obtain
\[
 J_b u\in\mathbf Z_p^2,\qquad
 \det(v,J_bu)= v_1u_1/R_b+v_2u_2\equiv 1\pmod {p^b}.
\]
Both first coordinates are multiples of $p^b$ and
$p\nmid N$. These statements hold in all compatible charts,
because the local transports at level $b$ preserve the marked
vector modulo $p^b$ and the determinant. In particular the
inverse Fricke is applied on the supported coefficient fibres
before reduction. It would be invalid to divide an arbitrary
reduced cohomology class by $R_b^k$.

In the cup product, evaluating the two measures on the
coefficient function $\det(v,J_bu)^k$ therefore agrees modulo
$p^b$ with evaluating on the constant one. More formally
pull back the second measure local system by the base Fricke
map and pair it with the first by this determinant function.
This pairing is an integral morphism of local systems and its
reduction factors through the two mass maps. Applying cup with
one compactly supported lift and the trace proves
\[
  \big\langle x_{k,b}, W_b^{-1}(U')^b d_{a^{-1}}y_{k,b}
                               \big\rangle_{k,b}
             \equiv a^{-k} M_b(a;x,y)\pmod{p^b}.
\]
After multiplying by $\varepsilon^{-1}(a)$ and summing, the
left side is independent of $b$ by exact trace compatibility.
The right side converges to the stated Iwasawa evaluation.
This proves \eqref{eq:kacup}.

Finally restrict to a nontrivial component for
$\mu_{p-1}\subset\mathbf Z_p^\times$. The module $H$ on this
component is finite free over the corresponding power series
ring and its reduction at the augmentation of $1+p\mathbf Z_p$
is the corresponding summand of $H_1$, by
\cite[Corollary~1.2.14]{CaII}. Indeed on the geometric curves
the model with rational infinity used there becomes the marked
point model by evaluating an embedding of $\mu_{R_r}$ on
$\exp(2\pi i/R_r)$. These roots are compatible under $p$-th
powers, and the map identifies the two analytic uniformizations,
preserving the analytic level maps and transposed correspondences
of \cite[\S1.4]{CaI} and \cite[\S\S2.3--2.4]{KLZ}.
An inverse convention on diamonds just inverts their labels.
The Tate twist has no effect on this geometric assertion.
At level one, Poincar\'e duality is perfect and restricts to
a perfect pairing between the transposed and usual ordinary
parts. Inverse Fricke and $U'$ in the formula give an
isomorphism from one to the other. The diamond sum on the
fixed component multiplies the resulting perfect form by
$p-1$, a unit. Thus $\mathcal C$ is perfect by Nakayama.
The last assertions follow by base change of this perfect
pairing and \eqref{eq:kacup}. More explicitly take the
characteristic-zero idempotent
\[
 P_\varepsilon=\frac1{\varphi(p^r)}\sum_{a\bmod p^r}^*
                  \varepsilon^{-1}(a)d_{a^{-1}} .
\]
The map $x\mapsto P_\varepsilon x_{k,r}$ factors through
the required fibre by \eqref{eq:kadiam}. Both variables
can be so projected on the right of \eqref{eq:kacup},
giving the twisted cup of the projections multiplied by
$\varphi(p^r)$. We use the idempotent only over a field.
\end{proof}

\section{Surjectivity and arithmetic control}
\label{sec:kacontrol}

Apply compact-support integral control
\cite[\S2.4, Theorem~2.6.2]{LRZ} to the tower
$\Gamma_1(Np^r)$, $r\ge1$. The levels admit Iwahori
decompositions and its anti-ordinary operator is our
$U'$ (Remark~2.5.5). Geometrically $H_c^0=0$ and
$U'$ on $H_c^2$ is multiplication by $p$ (the
pullback degree is $p$, trace preserves the top
class). Thus ordinary compactly supported cohomology
with constant coefficients is concentrated in degree one.
The spectral sequence has only this row, so its
degree-one moment edge map is surjective at every
weight.

\begin{lemma}\label{lem:katrace}
For every $r\ge1$, trace induces a surjection
\[
 e'H^1_c(Y_{r+1},\mathbf Z_p(1))
                  \longrightarrow e'H^1_c(Y_r,\mathbf Z_p(1)).
\]
\end{lemma}

\begin{proof}
At weight zero the surjective moment is trace from the
tower, which factors through trace from level $r+1$.
\end{proof}

\begin{proposition}\label{prop:kactsurj}
The moment map from $\varprojlim e'H^1_c(Y_b,\mathbf Z_p(1))$
onto
\[
            e'H^1_c(Y_r,\operatorname{TSym}^k\mathscr H(1))
\]
is surjective for every $k\ge0$. In particular the map of
Theorem~\ref{th:kacup} on a nontrivial tame $p$-diamond
component is an isomorphism from the arithmetic fibre of
$H$ onto $P_\varepsilon V_{k,r}$.
\end{proposition}

\begin{proof}
Use the surjective moment edge map just described.
The divided power lattice is the minimal admissible lattice
in \cite[Remark~2.3.2]{LRZ}; Proposition~2.5.6 of loc. cit.
identifies its ordinary cohomology with that for the maximal
lattice used in the control theorem. Under this identification
the moment is cup product with the normalized marked power
$e_2^{[k]}$ at each finite precision, followed by trace, as
in our definition in Section~\ref{sec:kacup} (cf.
\cite[\S2.7 and Definition~2.7.12]{LRZ}). This proves the
integral surjectivity, without a torsion hypothesis on the
top cohomology of the higher local system.

Map the compactly supported moments to the parabolic images.
Their images factor through $H$ since the moment in open
cohomology is functorial for forgetting supports at every level.
This proves surjectivity over a field after the diamond
projection. Equation \eqref{eq:kadiam} selects precisely the
component of $\mathcal I^k\varepsilon$ in the source. The
injectivity proved above gives the assertion.
\end{proof}

\begin{corollary}\label{cor:kafourier}
Fix a nontrivial tame $p$-diamond component. Use the
ordinary cuspidal Hecke algebra $\mathbb T$ in the convention
of \cite[\S4.2.2]{BSTW} at tame level $N$, over the
corresponding weight ring $\mathscr W$. Its Fourier dual
is $\mathscr S=\operatorname{Hom}_{\mathscr W}(\mathbb T,
\mathscr W)$ with the usual rather than transposed Fourier
operators on series. For the arithmetic character
$w=\mathcal I^k\varepsilon$ on this component, evaluation of
Fourier coefficients gives an isomorphism over any sufficiently
large finite coefficient field $E$
\[
    \mathscr S\otimes_{\mathscr W,w} E
       \ \simeq\ e S_{k+2}(\Gamma_1(R_r),E)[\varepsilon].
\]
Here $[\varepsilon]$ on Fourier forms is the usual diamond
eigenspace and $e$ is the ordinary projector for $U$.
The Fourier series of a functional $\ell$ has coefficients
$\ell(T'_n)$, where $T'_n$ denotes the compatible element
acting on cohomology. Finitely many such coefficients can be
used as free coordinates on $\mathscr S$ over $\mathscr W$.
\end{corollary}

\begin{proof}
Use Hida's Fourier duality in the transposed convention,
\cite[\S4.2.2, (4.6)]{BSTW}, and ordinary control as in
\cite[Corollary~1.2.14]{CaII}. To track the normalization,
the moment map of Proposition~\ref{prop:kactsurj} is
equivariant for the transposed prime operators and diamonds.
The recurrence at $\ell\nmid Np$ uses
$\ell[\ell]d_{\ell^{-1},N}$, specializing to
$\ell^{k+1}\varepsilon(\ell)d_{\ell^{-1},N}$; the bad-prime
operators use the corresponding $U'$ powers.
On the classical fibre inverse Fricke interchanges the two
Hecke conventions and converts inverse diamonds to the usual
ones. Thus specialization maps onto the classical Hecke
algebra. The rank formula of \cite[Theorem~4.1]{BSTW}
and Eichler--Shimura give equality of dimensions, hence
the isomorphism over $E$. Fourier duality identifies the
coefficients with $\ell(T'_n)$.

For the last assertion use weight two at $r=1$ and take
$\varepsilon$ to be the designated tame $p$-diamond character.
The integral specialization of $\mathbb T$ surjects onto this
finite-level integral Hecke algebra by the defining generators.
This is an isomorphism since it is one over the fraction
field by the preceding paragraph and the source is free over
the coefficient integers. In this step we project only by
diamonds of order dividing $p-1$.

At this level the integral Fourier lattice in the ordinary
cusp space is stable under the entire Hecke algebra, including
diamonds, by \cite[\S3.3, pp.~31--32]{CaI}. One can check
this after extending the coefficient integers to contain the
roots of unity and then descend by intersection. The ordinary
projector preserves the lattice by the Fourier formula for $U$.
The $\mathbf Z_p$-span of the usual $T_n$ on this component
has full rank by the characteristic-zero duality proved above.
Its integral dual lattice is exactly the lattice of forms with
all Fourier coefficients integral. Every element of the full
integral algebra pairs integrally with that lattice by stability
and evaluation at the first coefficient. Biduality of lattices
therefore gives equality with the span of the $T_n$.
In the transposed convention the generators are the $T'_n$.
Now use Nakayama on $\mathbb T$ and choose a subset giving
a basis modulo the maximal ideal. By freeness this is a basis,
and its dual provides the desired coefficients.
\end{proof}

\section{Descent of the pairing on the marked-point model}
\label{sec:kaadjoint}

Write $c=\chi_{\rm cyc}(g)$ and $c_N=\chi_N(g)$ for the
$p$-adic cyclotomic character and the action on $\mu_N$ of
$g\in G_{\mathbf Q}$. Denote a tame diamond pullback by
$d_{z,N}$. We use the two steps $F^+H$ and $F^-H=H/F^+H$
of \cite[Theorem~4.1]{BSTW} at $p$. These are unrelated to
the two eigenspaces of complex conjugation.

\begin{corollary}\label{cor:kaadjoint}
On each nontrivial tame $p$-diamond component the pairing
of Theorem~\ref{th:kacup} is alternating and all the
transposed Hecke operators are self-adjoint. In the chosen
scalar trace bases it satisfies
\begin{equation}\label{eq:kagalois}
 \mathcal C(gx,gy)
   =c[c]\,\mathcal C(x,d_{c_N^{-1},N}y).
\end{equation}
It induces a perfect $\mathscr W$-pairing of $F^+H$ and $F^-H$.
In particular on a component where $d_{z^{-1},N}$ acts by
$\delta(z)$, the twist in this pairing is
$\chi_{\rm cyc}[\chi_{\rm cyc}]\,\delta(\chi_N)$.
\end{corollary}

\begin{proof}
In degree zero on the coefficients, Fricke is an involution
on the curve. Thus $W_r^{-1}(U')^r d_{a^{-1}}$ is self-adjoint
for the untwisted geometric cup product, by the adjoint
identities and the Fricke conjugations already used. Hence
the twisted pairing is alternating. The same conjugations
$T_n W_r^{-1}=W_r^{-1}T'_n$ give self-adjointness of $T'_n$
for the twisted pairing. They can also be checked first on
the prime double cosets and diamonds and then on their algebra.
All actions here are on constant coefficients in the tower.

In the marked-point model the dual marking in the Fricke
map is specified by the Weil pairing with a primitive
$R_r$-th root of unity, as in \cite[Definition~2.5.4]{KLZ}.
Its Galois conjugate is obtained by multiplying the output
marking by $(c,c_N)$. Consequently
\[
 g W_r^{-1} g^{-1}=W_r^{-1} d_c d_{c_N,N}
\]
on cohomology with constant coefficients. This uses the
pullback order and the inversion of diamonds by Fricke.
The geometric trace pairing of two copies with twist one
has values in $\mathbf Z_p(1)$. It follows that
\[
  c M_r(a;x,y)=M_r(a/c;gx,d_{c_N,N}gy).
\]
Substituting and summing with $[a^{-1}]$ gives
\eqref{eq:kagalois}. No Galois-equivariant identification
between the two rational models of the curves is used here.

By \cite[Theorem~4.1 and (4.6)]{BSTW} both ordinary steps
are finite free of equal rank over $\mathscr W$ and inertia
acts on the positive step by $c[c]$. For inertia with
$c=1+p$, the tame character $c_N$ is trivial. Applying
\eqref{eq:kagalois} to two vectors in $F^+H$ shows that their
pairing is killed by $c[c]-1$, a nonzero divisor in the
power series ring. Thus $F^+H$ is isotropic. It is a direct
summand over $\mathscr W$ since $F^-H$ is free. The perfect
pairing on $H$ therefore gives a surjection from $F^-H$
onto the dual of $F^+H$, an isomorphism by equal ranks.
\end{proof}

\section{A conductor calculation for the ordinary comparison}
\label{sec:kafricke}

Fix an odd prime $p$, including $3$, and $N\ge5$ with $p\nmid N$.
Write $m=p^s$, $A=p^t$, $R=Np^r$, where $s,t\ge1$ and
$r\ge s+t$. Let $k\ge0$, $h=k+1$, and take integers $c,d>1$
prime to $6pN$. Characters on units at $p$ in finite sums are
extended by zero on nonunits, even if imprimitive. Let
$\chi,\nu$ be primitive of conductors $m,A$, respectively, and
$\varepsilon$ a character modulo $p^r$. Assume
\[
   \chi(-1)\nu(-1)=(-1)^h .
\]
We use $e(x)=\exp(2\pi i x)$, with compatible fixed algebraic
embeddings for the roots of unity, and
$G(\chi^{-1})=\sum_{b\bmod m}^*\chi^{-1}(b)e(b/m)$.
Put $\lambda=\varepsilon\nu\chi^{-1}$. We allow either parity
of $\varepsilon$.

Our section on $Y_1(R)$ uses the marked point $1/R$.
In weight $k+2$ the cohomological Fricke pullback is
\[
   W_R f(\tau)=R^{-1}\tau^{-k-2}f(-1/(R\tau)),\qquad
   W_R^2=(-R)^k .
\]
In fact the real analytic uniformization acts on the elliptic
coordinate by $z\mapsto z/\tau$ and on the base by
$\tau\mapsto-1/(R\tau)$, so the formula follows on
$f(\tau)(dz)^k d\tau$. For $\alpha\in(\mathbf Z/p^r)^\times$,
write $\langle\alpha\rangle_p$ for pullback by a determinant-one
matrix with lower left entry divisible by $R$ and lower right
entry $\alpha$ at $p^r$ and one at $N$. This is the convention of
\cite[\S\S2.5--2.6]{KLZ}. Write $U=U_p$ on Fourier series,
$a_n(Uf)=a_{pn}(f)$, including $n=0$, and
$V_b f(\tau)=f(b\tau)$ for positive integral $b$.

For $a$ a unit modulo $A$ put
\[
    z_a={}_{c,d}z_{1,R,m}(k+2,k+1,1,a(A),\{p\})
\]
in the notation for \emph{modular forms} in \cite[\S5.2]{Ka}.
Let $\sigma_b$ act on the cyclotomic coefficient by
$\zeta_m\mapsto\zeta_m^b$ and define
\[
  Z=\sum_{a\bmod A}^*\sum_{b\bmod m}^*
                  \nu^{-1}(a)\chi^{-1}(b)\sigma_b z_a .
\]
The diamond sum below is unnormalized.

For any positive integer $a$ prime to $Np$, write
$L_a(u)$ for the representative in $(0,R)$ of the integer
congruent to $a$ modulo $N$ and $u$ modulo $p^r$, for
$u\in(\mathbf Z/p^r)^\times$. Define
\[
\begin{split}
 B_a(\lambda)&=\sum_{u\bmod p^r}^*\lambda(u)
                       (1/2-L_a(u)/R)\\
 &\quad+
 \sum_{i,j\ge1}
 \big({\bf1}_{i\equiv a\bmod N}-\lambda(-1){\bf1}_{i\equiv -a\bmod N}\big)
               \lambda(i)q^{ij},\\
 B&=d^2 B_1(\lambda)-d\lambda^{-1}(d)B_d(\lambda),\\
 P&=(c^2-c^h\chi(c)\nu(c))\,
         2\sum_{\substack{i,j\ge1\\ N\mid i}}
                   \nu^{-1}(i)\chi(j)j^{h-1}q^{ij}.
\end{split}
\]
The use of $a$ in $B_a$ is independent of the index of $z_a$.

\begin{theorem}\label{th:kafricke}
With these definitions one has
\begin{align}
 \sum_{\alpha\bmod p^r}^*\varepsilon^{-1}(\alpha)
        \langle\alpha\rangle_p W_R^{-1} Z
     &=\frac{G(\chi^{-1})\nu(N)}{k!\,p^{hs}}
                 (V_{p^{r-s-t}}P) B ,
                     \label{eq:kabefore}\\
 \sum_{\alpha\bmod p^r}^*\varepsilon^{-1}(\alpha)
        \langle\alpha\rangle_p U^r W_R^{-1} Z
     &=\frac{G(\chi^{-1})\nu(N)}{k!\,p^{hs}}
                         U^{s+t}(P B).
                     \label{eq:kaafter}
\end{align}
The equalities hold before taking the ordinary projector.
\end{theorem}

\begin{proof}
Use the second formula of \cite[Proposition~5.8(2)]{Ka}.
Here $mA\mid R$ and $r'=1$ in that formula, so
\[
 z_a=-\frac{1}{k!\,m^hR}
            \sum_{mx=-a/A} {}_c E^{(h)}_{1/m,x}\,
                             {}_d E^{(1)}_{0,1/R}.
\]
When $k=0$ the two descriptions coincide by the weight-one
identity in Proposition~3.11. For weight $h$ the smoothing
operator replaces $E_{u,v}$ by $c^2E_{u,v}-c^h E_{cu,cv}$
with tilded series in weight two, by \cite[\S\S3.3--3.5]{Ka}.
All indices have denominators dividing $R$.

On the component $(\tau/R,1/R)$ the action of $\sigma_b$
is obtained by $1/m\mapsto b/m$ in the first coordinate.
Indeed the matrix $\operatorname{diag}(\tilde b,1)$, for a
unit lift to level $R$, fixes the marked second vector and
acts on the constants of level $m$ by its determinant $b$.
The torsion sections labeling Eisenstein series are row vectors,
so the pullback multiplies their labels on the right, as follows
also from the definitions in \cite[\S\S1.6--1.8,3.2]{Ka}.
This action changes neither $x$ nor the second factor. In the
term multiplied by $c^h$ make the substitutions $b'=cb$,
$a'=ca$, $x'=cx$. This is bijective on the indicated sums
and gives the scalar $\chi(c)\nu(c)$. We may thus extract the
whole smoothing factor of $P$ before the Fricke calculation.

Move the diamond through $W_R^{-1}$, replacing it by its
inverse. In what follows $\alpha$ is lifted to be one at $N$.
On labels before the Fricke transformation the result is
\[
          (\alpha b/m,\,x/\alpha),\qquad (0,\alpha^{-1}/R).
\]
For the first label there can also be an additive shift of
the second entry by a multiple of $b/m$. It permutes the
solutions of the displayed equation for $x$, hence has no
effect. Here and below division by $\alpha$ on torsion means
multiplication by a modular inverse. Replace the second label
by $(0,d\alpha^{-1}/R)$ when treating its translate.

Under $W_R^{-1}$ the labels become
$(x/\alpha,-\alpha b/m)$ and $(\alpha^{-1}/R,0)$, with
argument $R\tau$, and the total scalar is $(-1)^k R$.
Indeed the inversion matrix sends $(u,v)$ to $(v,-u)$ by
covariance of these Eisenstein series. The two factors of
weights $h$ and one contribute $(R\tau)^{k+2}$ and the
inverse Fricke contributes $(-R)^{-k}R^{-1}\tau^{-k-2}$.
For weight two this calculation uses the difference of tilded
series, which are modular. We shall drop the common extra
term in their positive coefficients since it is independent
of $b$ and the sum of $\chi^{-1}(b)$ is zero.

Apply \cite[Proposition~3.10]{Ka}. In the first factor the
positive fractional frequencies for the first sign have the
form $i/(mA)$ with $i>0$ and $i\equiv-\alpha^{-1}a\bmod A$.
As $x$ varies each such frequency occurs once. Its contribution
with second index $j>0$ has phase $e(-\alpha bj/m)$,
multiplier $j^{h-1}$ and exponent $Np^{r-s-t}ij$.
Summing over $a,b$ contributes
\[
  \nu^{-1}(-\alpha i)\chi(-\alpha j)G(\chi^{-1})
  =(-1)^h\nu^{-1}(\alpha)\chi(\alpha)
                 \nu^{-1}(i)\chi(j)G(\chi^{-1}).
\]
The vanishing for $p\mid j$ uses primitivity of $\chi$.
The opposite frequencies contribute the same expression,
since they have the factor $(-1)^h$ and both signs reverse.
There is no constant term. The first label $x/\alpha$ is
nonzero, and in weight one its constant depends on this
label alone and is killed by the $b$-sum. Replacing the
first index $i$ by $i'=Ni$ introduces $\nu(N)$ because
$\nu^{-1}(i)=\nu(N)\nu^{-1}(i')$.
With the initial scalar and the Fricke scalar the sign is
$-(-1)^k(-1)^h=1$. This accounts for the first factor
in \eqref{eq:kabefore}, leaving the character
$\lambda^{-1}(\alpha)$ for the second sum.

For an index $a=1,d$ in the second sum use
$u\equiv a\alpha^{-1}\bmod p^r$. Then
$\lambda^{-1}(\alpha)=\lambda^{-1}(a)\lambda(u)$.
The first label is $L_a(u)/R$. Its weight-one constant
is $1/2-L_a(u)/R$. The two signs of the nonconstant
coefficients give the two congruences of $B_a$. The second
has sign $-\lambda(-1)$, from the weight and $u\mapsto-u$.
Thus the second sum after smoothing is precisely $B$.
This proves \eqref{eq:kabefore}.

Finally $U B=B$ since the first index in its nonconstant
coefficients is prime to $p$, and $U$ fixes constants.
The identity $U((V_p f)g)=f\,Ug$ follows on coefficients.
Apply it $r-s-t$ times, then apply $U^{s+t}$. Diamonds
commute with $U$ at this level, which yields \eqref{eq:kaafter}.
\end{proof}

\section{The two variables and the ordinary projection}
\label{sec:kafamily}

Fix $\nu,c,d$ as above and take finite coefficient integers
$\mathcal O$ containing the values of $\nu$. Use two independent
characters $\mathcal W,\mathcal J$ of $\mathbf Z_p^\times$ with
values in the completed group ring of two copies of this group
over $\mathcal O$. Work on a tame component with
$\mathcal J(-1)=\nu(-1)$. Write $\mathcal I(z)=z$ and set
\[
         \mathcal B=\mathcal I\mathcal W\nu/\mathcal J .
\]
The specialization at
$\mathcal W=\mathcal I^k\varepsilon$,
$\mathcal J=\mathcal I^{k+1}\chi$ gives $\mathcal B=\lambda$.
In particular the finite part of the weight in the application
to the component $-1\bmod (p-1)$ gives $\lambda(-1)=1$.
The sign of the second summand in $B_a$ is then negative.

\begin{proposition}\label{prop:katwo}
The series $P,B$ specialize from integral Fourier series
$\mathcal P,\mathcal D$ over this two-variable component.
There is a unique integral Fourier series $\mathcal F_\nu$
over it whose specializations at all the indicated points are
\[
                     \nu(N)\,U^t e_{\rm ord}(P B).
\]
Here $e_{\rm ord}$ is the limit of $U^{j!}$ at a classical
point. The construction uses no control theorem for families.
It asserts the interpolation of coefficients, without a claim
that a given integral comparison map realizes the series.
\end{proposition}

\begin{proof}
In $P$ replace $c^h\chi(c)$ by $\mathcal J(c)$ and
$j^{h-1}\chi(j)$ by $\mathcal J(j)/j$ for $p\nmid j$,
omitting the other terms. Only units occur in the denominators.
In the positive coefficients of $B$ replace $\lambda$ on units
by $\mathcal B$, keeping zero on nonunits.

For the constant term let $L_{a,r}(u)=L_a(u)$ at level $r$.
At that level define
\[
 \begin{split}
 \beta_r(u)
    &=d^2\left(\frac12-\frac{L_{1,r}(u)}{Np^r}\right)
        -d\left(\frac12-\frac{L_{d,r}(du)}{Np^r}\right)\\
    &=\frac{d^2-d}{2}
                -d\left\lfloor\frac{d L_{1,r}(u)}{Np^r}\right\rfloor.
 \end{split}
\]
Indeed $d L_{1,r}(u)$ is a representative of $L_{d,r}(du)$.
Changing variables in the second sum for the constant shows that
it equals $\sum_u\lambda(u)\beta_r(u)$. These integer values
are compatible under addition over the $p$ lifts at the next
level, since $L_{a,r+1}$ on the lifts runs through
$L_{a,r}(u)+iNp^r$ for $0\le i<p$, and multiplication by $d$
permutes the corresponding lifts. Thus they give a bounded
measure on the units. Use its integral against $\mathcal B$
for the constant of $\mathcal D$. In particular no Euler
denominator at three has been dropped.

Each classical product $PB$ under consideration is holomorphic
at finite level. Indeed apply $U^{r-s-t}$ to
\eqref{eq:kabefore} and use $UB=B$. Its ordinary projection
exists by the finite-dimensional classical theory. Explicitly,
on a lattice of integral Fourier expansions $U$ acts integrally.
Such a lattice is full by bounded denominators in a classical
algebraic basis and by a finite list of separating coefficient
maps. Factorial powers stabilize modulo every power of the
uniformizer by finiteness of the matrix monoid. They tend to
zero on the nonunit eigenvalues and to the identity on the
generalized unit blocks.

The completed coefficient ring of a tame component is compact
and metrizable. Take any coefficientwise converging subsequence
of
\[
        \nu(N) U^{t+j!}(\mathcal P\mathcal D).
\]
Continuity gives the required specializations. To see uniqueness
it suffices to use $k=0$, all finite $\varepsilon$ in the
component and all sufficiently ramified $\chi$ in the specified
component. They vary independently since $r$ is allowed to grow.
In one variable over finite coefficient integers, a nonzero
bounded series has only finitely many zeros in the open unit
disc by Weierstrass preparation. Translation by a fixed integral
weight preserves this property. Fix $\varepsilon$ first and
vary $\chi$, then vary $\varepsilon$ in each resulting
coefficient. This proves uniqueness.
\end{proof}

\section{The exponent of the ordinary root}
\label{sec:kapower}

The arithmetic Frobenius convention is decisive here.
Let $M$ be a crystalline unramified representation over a
finite extension of $\mathbf Q_p$, on which arithmetic
Frobenius acts as the invertible operator $U'$. Use the
regulator and the comparison of period bases in
\cite[Propositions~2.3.2--2.3.3 and Theorem~3.1.1]{LVZ}.
Choose the compatible roots $\xi$ with
$\xi_s=e(1/p^s)$. Use a class in the domain
$H^1_{\rm Iw}(\mathbf Q_{p,\infty},M)_0$ there.
We always take a ramified character of conductor $p^s$.

\begin{proposition}\label{prop:kapower}
At the character $\mathcal I^k\chi$ the multiplier of the
dual exponential, with the finite-character and Tate basis
conventions of that theorem, is
\[
                  k!\frac{p^{(k+1)s}}{G(\chi^{-1})}(U')^{-s}.
\]
In particular, suppose the unramified quotient and dual
exponential are identified with the ordinary modular-form
calculation \eqref{eq:kaafter}, with $U'$ carried to $U$,
using the same finite-character basis. The product on that
ordinary part is
\[
                         \nu(N)\,U^t e_{\rm ord}(PB).
\]
The regulator variable here is $\mathcal J/\mathcal I$,
since the coefficient of the class has the extra Tate twist
one in the $\mathcal J$ notation. The second assertion
is a calculation of multipliers under the indicated
identifications.
\end{proposition}

\begin{proof}
The formula of \cite[Theorem~3.1.1(1)]{LVZ} gives
$k!\,\epsilon_L((\mathcal I^k\chi)^{-1},-\xi)\varphi^s$.
By Proposition~2.3.2 there, $\varphi=(U')^{-1}$ on
$D_{\rm cris}(M)$. By Proposition~2.3.3 the epsilon factor is
\[
  p^{ks}\sum_{b\bmod p^s}^*\chi(b)e(-b/p^s)
  =p^{ks}\chi(-1)G(\chi)=p^{(k+1)s}/G(\chi^{-1}).
\]
This proves the first assertion. The ordinary projector
commutes with $U$ and $U$ is invertible on its image.
Multiply \eqref{eq:kaafter} by the first multiplier there.
The powers $U^{-s}U^{s+t}$ give $U^t$, as claimed.
\end{proof}

For comparison, in the convention of
\cite[Theorem~4.1(ii)]{BSTW} the quotient has arithmetic
Frobenius $U'_p$. The positive exponent of $U'_p$ in the
ramified factor printed on p.~45 of \cite{KLZ} cannot be used
with this convention and the displayed LVZ regulator.
The tame factor in \eqref{eq:kaafter} agrees with division
by $\nu(N)^{-1}$ in \cite[Theorem~9.3.2]{KLZ}. It differs
from multiplication by $\nu(N)^{-1}$ as printed in
Corollary~9.3.4 there. For fixed $\nu$ this change is a
single unit $\nu(N)^2$ independent of the weight and the
varying character. It cancels when both comparisons use
the same formula and the same $\nu$. None of the assertions
here invoke a comparison theorem restricted to $p\ge5$.

\begin{lemma}\label{lem:kaconductor}
Let $A,B$ be nonzero fractions of bounded power series over
a finite extension of $\mathbf Q_p$ and $u$ a unit of that
field. If at one primitive root $\zeta_n$ of each sufficiently
large order $p^n$ we have
\[
             A(\zeta_n-1)=u^n B(\zeta_n-1),
\]
then $u=1$ and $A=B$. The same holds after a fixed integral
weight translation in the argument.
\end{lemma}

\begin{proof}
Clear denominators and scale the two series together to be
integral. Along a subsequence $u^n$ tends to a unit $a$ by
compactness. Hence $(A-aB)(\zeta_n-1)$ tends to zero along
that subsequence since the values of $B$ are bounded.
If $A-aB$ were nonzero, the valuations would instead tend to
the least valuation of its coefficients. Indeed the first
term attaining this least valuation dominates for all
sufficiently large $n$, by discreteness and
$v(\zeta_n-1)=1/((p-1)p^{n-1})$. Thus $A=aB$.
Since the nonzero series $B$ is nonvanishing at all sufficiently
large orders, $u^n=a$ for all those $n$. Taking consecutive
indices proves $u=1$. The translation claim follows by
precomposition with the corresponding automorphism.
\end{proof}

In particular an uncancelled factor $u^{2s}$ with $u^2\ne1$
cannot relate two nonzero bounded fractions on a full tail
of conductors. Thus the varying power and the fixed tame
factor play different roles in interpolation.

\section{Detection on one ordinary cuspidal line}
\label{sec:kapath}

We only require one simple system in the ordinary projection.
There is a direct nonvanishing argument at all sufficiently
large weights which avoids a spanning assertion at small weights.

Keep the notation of Theorem~\ref{th:kafricke}, now with
${\kappa}=k+2\ge5$, $\varepsilon=1$ and $c,d>1$ congruent to one
modulo $R$ and prime to $6pN$. These smoothing integers are
chosen for the detection at this one weight and conductor.
They remain fixed when using Proposition~\ref{prop:katwo}.
Let $f$ be a normalized cuspidal newform of weight $\kappa$ and
exact level $N$, ordinary at $p$, with nebentype $\psi_f$.
Write $\alpha$ for its unit root and $\beta$ for the other
root of its $p$-polynomial. Put
\[
      f_\alpha(\tau)=f(\tau)-\beta f(p\tau).
\]
We view $f_\alpha$ also at level $R$. Use the polynomial
operator algebra generated by the good Hecke operators away
from $Np$, the diamonds, and $U_p$. Write $e_{f,\alpha}$
for the characteristic-zero projector for this system in
holomorphic forms of weight $\kappa$ and level $\Gamma_1(R)$.
The full generalized summand is the line of $f_\alpha$.
Indeed the Eisenstein spectrum has no such cuspidal system
by the classical newform and Eisenstein descriptions. Strong
multiplicity one and exact tame level leave only the $p$-old
space generated by $f(p^i\tau)$, $0\le i\le r$. The $U_p$
polynomial there is $Z^{r-1}(Z-\alpha)(Z-\beta)$ by the
Fourier formula. The two nonzero roots have different slopes.
All these statements concern a field of characteristic zero.

\begin{theorem}\label{th:kapath}
For any primitive $\nu,\chi$ of the specified positive
conductors and matching parity one has
\[
           e_{f,\alpha}\bigl(\nu(N)\,U^t e_{\rm ord}(PB)\bigr)
                     \ne0 .
\]
In particular this holds for the unramified ordinary CM
theta newforms of weight $m_0+1\ge5$ and exact tame level $N$.
The conclusion concerns nonzero characteristic-zero values
and gives no lower bound for their reductions.
\end{theorem}

\begin{proof}
Use the unsmoothed modular forms $z_a^0$ with the same
indices as $z_a$. Their pair $({\kappa}-1,1)$ is permitted by
\cite[(5.2.3)]{Ka} since ${\kappa}\ge5$. The formula of
Proposition~5.8(2) and the conditions on $c,d$ give
\[
               z_a=(c^2-c^{{\kappa}-1})(d^2-d)z_a^0.
\]
Both factors are nonzero. This permits use of the first
formula of Theorem~5.6(2) without a smoothing computation
on Betti classes.

Let
\[
 \delta_\nu=\sum_{a\bmod A}^*
       \nu^{-1}(a)\,\delta_{1,R}({\kappa},1,a(A)),\qquad
 \eta=\chi(-1),\qquad v^\eta=(v+\eta\iota v)/2,
\]
where $\iota$ acts on Betti cohomology by complex conjugation,
extended linearly on the scalars. We claim
$\delta_\nu^\eta=\delta_\nu$. In the path model of
\cite[\S5.5]{Ka} we can take the level $R$ itself, since
$A\mid R$. The path goes from $a/A$ vertically to infinity,
with coefficient the $({\kappa}-2)$-nd power of the period $1$.
Conjugation sends $\tau$ to $-\bar\tau$ and the elliptic
coordinate to its conjugate, preserving the marking $1/R$
and this period. It takes the path to the one for $-a$.
In the cohomological realization there is the extra sign
$(-1)^{{\kappa}-1}$ as in \cite[\S7.19]{Ka}, from orientation
reversal and the ${\kappa}-2$ alternating identifications on the
fibre. Reindexing thus gives the eigenvalue
$(-1)^{{\kappa}-1}\nu(-1)=\eta$.

Let $\ell_f$ be pairing with the compactly supported cuspidal
class of the holomorphic differential of $f_\alpha$ in Betti
cohomology. We use the local system duality and Poincar\'e
pairing, not a choice of a primitive period. By the relative
path description, up to a common nonzero scalar the value
$\ell_f(\delta_\nu)$ is
\[
    \sum_{a\bmod A}^*\nu^{-1}(a)
                 \int_{a/A}^{i\infty} f_\alpha(z)\,dz.
\]
Indeed the horizontal fibre period $1$ evaluates the
differential tensor to one apart from its fixed normalization.
The sum is a nonzero constant times
\[
             G(\nu^{-1}) L(f\otimes \nu,1).
\]
To justify the evaluation, insert $y^{z_0-1}$ in the integral
on $a/A+iy$, initially with $\Re z_0$ large, and use additive
Gauss summation on the Fourier expansion. Since $\nu$ is
primitive with conductor divisible by $p$, all terms of
$f(p\tau)$ vanish and the remaining coefficients are those
of $f$ twisted by $\nu$. Cuspidality at the finitely many
endpoints gives exponential decay at both ends after the
usual polynomial factor, hence continuation to $z_0=1$.
The primitive twist has no Euler factor at $p$ because the
two unramified inducing characters have both been ramified.
Its value at one is nonzero by the functional equation
and absolute Euler convergence for the dual at ${\kappa}-1$.
Here ${\kappa}-1>({\kappa}+1)/2$, and the gamma factors at the two
positive integers are finite and nonzero.

Denote by $Z^0$ the sum $Z$ with $z_a^0$ in place of $z_a$.
The first equality of \cite[Theorem~5.6(2)]{Ka}, with character
$\chi^{-1}$ and $S=\{p\}$, gives
\[
  \operatorname{per}_{1,R}(Z^0)^\eta
    =\left(\sum_{p\nmid n}\chi^{-1}(n)T'(n)n^{1-{\kappa}}\right)
                         \delta_\nu .
\]
There is no power of $2\pi i$ left in this identity.
The $T'(n)$ are transposes of $T(n)$ under the cohomological
pairing. Pairing the displayed Dirichlet operator with
$f_\alpha$ therefore gives
$L(f\otimes\chi^{-1},{\kappa}-1)\ell_f(\delta_\nu)$, which is
nonzero by the same absolute convergence. We need the
Dirichlet series only on this cuspidal component, where the
termwise evaluation agrees with continuation. Thus
\[
                    \ell_f(\operatorname{per}_{1,R}(Z)^\eta)\ne0 .
\]

We give the passage to the ordinary system explicitly.
On holomorphic forms the functional
$g\mapsto\ell_f(\operatorname{per}_{1,R}(g)^\eta)$
is an eigenfunctional for the transposed operators with
the eigenvalues of $f_\alpha$ for the original operators.
Indeed the period map is compatible with correspondences,
the conjugation commutes with them, and the cusp class is
an eigenvector for the original operators. On diamonds
one uses the inverse diamond on the argument. In particular
the $p$-diamond acts trivially on this functional.
Conjugation by $W_R$ takes $T_l$ to $T'_l$ at good primes,
$U_p$ to $U'_p$ and diamonds to their inverses. For the
first two identities the matrix
$\left(\begin{smallmatrix}0&-1\\R&0\end{smallmatrix}\right)$
interchanges the two diagonal double cosets. The transposed
map uses the dual isogeny, so the cohomological normalization
is the same, as in \cite[\S2.4]{KLZ}. Equivalently for a
matrix $g$ of positive determinant the pullback on forms is
the slash operation with factor
$\det(g)^{{\kappa}-1}(c_g\tau+d_g)^{-{\kappa}}$.
Transposition replaces $g$ by its adjugate, with the same
determinant, by change of variables and fibre duality.
The two descriptions agree for the diagonal matrices.

Consequently precomposing the functional with $W_R$ gives
a functional supported on the usual $f_\alpha$ line and
nonzero on $W_R^{-1}Z$. Applying the unnormalized diamond
sum for $\varepsilon=1$ and $U^r$ scales this value by
$\varphi(p^r)\alpha^r\ne0$. The ordinary projection fixes
the functional. Formula \eqref{eq:kaafter} yields the
assertion since $U^s$ acts by the nonzero scalar $\alpha^s$
there. No division by the diamond order on an integral
lattice has been used.
\end{proof}

\section{The first graded piece on the multiplicative subgroup}
\label{sec:ktfirst}

We fix the normalization of the degree-one comparison. For a
finite extension $L/\mathbf Q_p$ write $C=\widehat{\bar L}$,
$R=\mathcal O_L$, $R^{\rm nr}=\mathcal O_{\widehat{L^{\rm nr}}}$.
Use the comparison from de Rham to \'etale cohomology, taking
$d\log z$ on $\mathbf G_m$ to the Kummer class times the
Fontaine period in compatible bases. We use the inverse when a
comparison in the opposite direction is given. In particular
we identify $\operatorname{Fil}^1 H^1_{\rm dR}$ with
$\operatorname{Fil}^0$ after twist by one using this period.
The following computation keeps track of the lattice in the
ordinary quotient.

\begin{lemma}\label{lem:ktfirst}
Let $\mathcal A/R$ be an abelian scheme with generic fibre $A$.
Let $\mathcal G$ be an ordinary direct factor of
$\mathcal A[p^\infty]$ and $\mathcal G^m$ its multiplicative
subgroup. Write $T=T_p\mathcal G^m$ and
$M=\operatorname{Hom}_{\mathbf Z_p}(T,\mathbf Z_p(1))$.
The rational de Rham comparison on invariant differentials,
twisted by one and followed by restriction to $T$, has image
in $D_{{\rm dR},L}(M[1/p])$. In the natural inclusion into
$M\otimes C$ it is the map given by pullback to
$\mathcal G^m$ in $d\log$ coordinates. It induces an
isomorphism of lattices
\[
    \omega_{\mathcal G}
       \ \xrightarrow{\ \sim\ }\
    (M\otimes_{\mathbf Z_p}R^{\rm nr})^{G_L}.
\]
Here $\omega$ denotes invariant differentials and we use the
direct summand of $\omega_{\mathcal A}$ associated to
$\mathcal G$. The assertion holds also after splitting a
further idempotent, compatibly with the action on both sides.
\end{lemma}

\begin{proof}
Take $L$ itself as the field relative to which the absolute
differentials of \cite[\S1.3]{BeilDer} are taken. Put
$\Omega=\Omega^1_{\mathcal O_{\bar L}/R}$. By
\cite[\S\S1.3--1.5, 3.2]{BeilDer}, $d\log$ gives the
rational identification
\[
 C(1)\simeq (T_p\Omega)[1/p]
       \simeq \operatorname{gr}^1 B_{\rm dR}^{+}.
\]
We use no equality of the full integral lattices here. In
particular the different of $L$ in the description of
$T_p\Omega$ must not be dropped in an integral assertion.

Let $\omega\in\omega_{\mathcal A}$ and let $(Q_n)\in T_p A$.
We claim that the first graded piece of the period of $\omega$
evaluated at $(Q_n)$ is
\begin{equation}\label{eq:ktpull}
                      (Q_n^*\omega)_n \in T_p\Omega
                                          \subset C(1).
\end{equation}
Here each $Q_n$ extends over the integers by properness and the
pullback is relative to $R$, so the differentials of the
coordinates of $Q_n$ are retained. The formulas
$[p]^*\omega=p\omega$ and $[p^n]Q_n=0$ give compatibility
and $p^n$-torsion, respectively.

We give the cochain argument for \eqref{eq:ktpull}. Use the
construction of $\rho=\beta^{-1}\alpha$ of
\cite[(3.5.2)--(3.5.5)]{BeilDer}. In the first graded piece
the complex on our arithmetic pair over $\mathcal O_{\bar L}$
is its absolute log differentials shifted by $[-1]$,
by \cite[\S4.1]{BeilDer}. The differential $\omega$
pulled back from $\mathcal A/R$ represents the indicated
generic class under (3.5.2). Use the \'etale cover $[p^n]$
of $A_{\bar L}$ and the finite translation group
$D_n=A[p^n](\bar L)$. In each degree of its \v Cech nerve
use a disjoint union of copies of
$\mathcal A_{\mathcal O_{\bar L}}$ indexed by the corresponding
tuples of elements of $D_n$. The maps extend to these models
by the group law and the extension of the sections. The
hypercover is on the generic fibre in the $h$-site.
There is no assertion that the integral kernel is constant,
or that this disjoint union is its scheme-theoretic nerve.

Thus, just as in the proof for $\mathbf G_m$ on
pp.~14--15 of \cite{BeilDer}, group cochains for $D_n$
with coefficients in global absolute log differentials of
the covering model, shifted by $[-1]$, map to the first
graded piece of the $h$-cohomology complex. This map uses
the maps from sections to derived sections on the pairs,
then sheafification and descent for the generic hypercover.
Tensor with $C_n=\operatorname{Cone}(p^n:\mathbf Z\to\mathbf Z)$
in degrees $-1,0$. On the covering model the pulled back
form is $p^n\omega$. For the translation action the other
differential of the degree-zero primitive $\omega$ in the
shifted tensor complex is given by
\[
             Q\longmapsto t_Q^*\omega-\omega=Q^*\omega .
\]
Indeed the addition pullback of an invariant differential
is the sum of the two pullbacks over $R$. The second term
on the right is regarded as a base differential. With the
cone and identity-cocycle conventions of loc.~cit., the
total boundary is the difference of the pulled back form
and the cocycle $Q\mapsto Q^*\omega$ in
$C^1(D_n,\Omega[p^n])$. This cocycle is precisely the image
of the identity cocycle of the torsor under the coefficient
homomorphism $Q\mapsto Q^*\omega$. The sign is fixed by the
same calculation with $[p^n]$ on $\mathbf G_m$, where the
identity cocycle goes to $d\log Q$.

By the filtered Poincar\'e lemma and the definition of $\beta$
in \cite[\S\S3.3, 3.5]{BeilDer}, this is the computation with
the constant coefficient $\operatorname{gr}^1 A_{\rm dR}
\otimes C_n=\Omega[-1]\otimes C_n$, quasi-isomorphic to
$\Omega[p^n]$ by divisibility. Evaluation on the Tate module
uses the natural map to $D_n$ given by the same torsor.
Pass to the limit. In degree zero the coefficient transition
$\Omega[p^{n+1}]\to\Omega[p^n]$ is multiplication by $p$
and surjective, so there is no degree-one ambiguity from a
derived inverse limit. This proves \eqref{eq:ktpull}.
The period normalization is exactly that of
\cite[\S3.6(a)]{BeilDer}, including its remark on the
Fontaine generator. For the Faltings or Tsuji comparison
the rational map is the same by
\cite[\S3.4]{BeilCr} and
\cite[Theorems~4.21(2), 4.36(2)]{NizPer}, applied to this
proper smooth pair with good reduction. One may first extend
the field to ensure split reduction and use compatibility
with base extension. No comparison for an arbitrary
construction of a period morphism is needed.

We now evaluate on $T$. The Cartier dual of $\mathcal G^m$
is \'etale. Choose a compatible trivialization over the
strict unramified extension, defined at each finite level
over a finite unramified extension. Then
$\mathcal G^m[p^n]$ has coordinates $z_i$ on
$\mu_{p^n}^{d}$, with $d=\operatorname{rank} T$.
The pullback of $\omega$ as an invariant differential is
\[
                  \sum_i b_{i,n}\,d\log z_i,\qquad
       b_{i,n}\in R^{\rm nr}/p^n,\qquad
       b_{i,n+1}\bmod p^n=b_{i,n}.
\]
These equalities may be computed at each finite unramified
level over $R$, since there are no relative differentials
from that extension. The invariant differential module of
$\mathcal A[p^n]$ is $\omega_{\mathcal A}/p^n$ by the
differential of multiplication. It splits for direct factors.
Restriction $\omega_{\mathcal G}\to\omega_{\mathcal G^m}$
is an isomorphism since the quotient is \'etale, as is seen
also on the formal completions at the identity.
Consequently $(\lim_n b_{i,n})_i$ gives integral coordinates
with integral inverse on this summand after unramified
base change. In \eqref{eq:ktpull}, taking the compatible
roots in the $i$-th factor and the identity in the other
factors gives exactly this $i$-th coordinate times the
$d\log$ of the compatible roots. The twist by one divides
by this same period, so the resulting coordinates are
$\lim_n b_{i,n}$, with no change of lattice.

Finally $M$ is unramified. The natural embedding of
$D_{{\rm dR},L}(M[1/p])$ in $M\otimes C$ by the zeroth
graded piece is injective, since all its weights are zero.
Thus the graded calculation determines the projected map
itself. The coordinate isomorphism after tensoring with
$R^{\rm nr}$ is independent of the trivialization, and
equivariant by functoriality. Taking invariants gives the
stated integral result, since $(R^{\rm nr})^{G_L}=R$.
All computations commute with endomorphisms and with
restriction to a further summand.
\end{proof}

\section{A normalized integral comparison at weight two}
\label{sec:ktordinary}

Retain the marked-point conventions of
Theorem~\ref{th:kacup} and Corollary~\ref{cor:kafourier}.
Take $p$ odd, $N\ge5$ prime to $p$, $R_r=Np^r$, and work
on one nontrivial component of $\mu_{p-1}$ in $\Lambda_D$,
with ring $\mathscr W$ and Fourier dual $\mathscr S$.
In particular $[a]$ acts by the inverse $p$-diamond
$d_{a^{-1}}$ on the cohomology tower. Always use $W_r$
for the full Fricke in the marked-point convention. Write
$M=F^-H$, the unramified quotient of the compact ordinary
tower. Put $\mathcal R=W(\overline{\mathbf F}_p)$ and
\[
             D(M)=(M\widehat\otimes_{\mathbf Z_p}
                             \mathcal R)^{G_{\mathbf Q_p}} .
\]
Here the completed tensor uses the maximal ideal of
$\mathscr W$. At finite level use the same notation with
the $p$-adic tensor. The group acts diagonally and acts
trivially on the coefficient ring of the representation.

\begin{lemma}\label{lem:ktlang}
For a finite free unramified representation $B$ over
$\mathscr W$, $D(B)$ is free of the same rank, and extending
coefficients to $\mathscr W\widehat\otimes\mathcal R$ gives
back the original module with diagonal action. Formation of
$D$ commutes with quotient base change of the coefficient
ring and with continuous local evaluations into finite
coefficient integers. The same statements hold over
$\mathbf Z_p$.
\end{lemma}

\begin{proof}
For finite unramified coefficient representations this
is the same period descent as in \cite[\S3.2, Proposition~3.8]{LZloc}.
For the completed coefficient ring, in a basis the invariants
solve $A\sigma(X)=X$, where $A$
is the invertible arithmetic Frobenius matrix and $\sigma$
is Witt Frobenius on the second factor. A fixed vector for
this topological generator is fixed by the whole quotient by
continuity. By Lang's theorem for $\mathrm{GL}_d$ over the
residue field there is an invertible solution modulo the
maximal ideal $\mathfrak m$ of $\mathscr W$. Lift a solution
matrix at precision $j$ to a matrix $X$ at precision $j+1$.
If $A\sigma(X)=X(1+E)$, replace $X$ by $X(1+Y)$ where
$Y-\sigma(Y)=E$ in the $\mathfrak m^j/\mathfrak m^{j+1}$
layer. This is solvable entrywise by the Artin--Schreier
equation over $\overline{\mathbf F}_p$. The limit is an
invariant basis over the extended ring. The invariants in
that ring are the original ring by Witt invariants
coefficientwise. For quotients this follows at each precision
by decomposing the finite coefficient module as a sum of
cyclic $\mathbf Z_p$-modules and passing to limits. The same
basis specializes to invariant bases. For a finite free
$\mathbf Z_p$-representation and a finite extension $L$
of $\mathbf Q_p$ one may extend the invariant basis to
$\mathcal O_L\otimes_{\mathbf Z_p}\mathcal R$ and project
to the factor $R^{\rm nr}$ for the chosen residue embedding.
The $G_L$-invariants on this factor have coefficients
$\mathcal O_L$ in that basis.
\end{proof}

Let $M_r$ be the specialization of $M$ by killing
$[a]-1$ for $a\in1+p^r\mathbf Z_p$. Write $H_r$ for the
corresponding tame component of the transposed ordinary
compact cohomology with twist one. Here $M_r$ denotes
a module, in distinction to the cup scalars $M_r(a;x,y)$.
We use the map
\begin{equation}\label{eq:ktmap}
  e'H^0(X_r,\Omega^1) \longrightarrow D(M_r)[1/p]
\end{equation}
over $\mathbf Q_p$ given by the de Rham comparison with
twist one and projection. The source is on the marked-point
model. Apply $e'$ on the fixed component. We first identify
the quotient in this formula and the integral inverse $h_r$.

\begin{proposition}\label{prop:ktfinite}
The map \eqref{eq:ktmap} is an isomorphism. Its inverse $h_r$
carries $D(M_r)$, after applying $W_r^{-1}$, isomorphically
onto the weight-two usual ordinary Fourier lattice at
infinity on the corresponding component. The Fourier lattice
is defined by all coefficients belonging to $\mathbf Z_p$.
The maps $h_r$ commute with trace in the tower, including
the maps on $D$ induced by specialization, and with the
transposed Hecke action before applying inverse Fricke.
\end{proposition}

\begin{proof}
First extend to $L=\mathbf Q_p(\mu_{Np^r})$. Choose compatible
roots as in Theorem~\ref{th:kacup}. Evaluation on the primitive
root identifies the model with rational infinity in
\cite{CaI,CaII} with the marked-point model over $L$.
In analytic coordinates both markings are the one represented by
$1/(Np^r)$ after evaluating, and the level and Hecke actions
are identified there. A change of primitive root is a diamond.
No identification over $\mathbf Q_p$ of the two rational
structures is being made.

By \cite[Corollary~1.2.14]{CaII}, $H_r$ is the indicated
quotient of $H$ integrally. By \cite[Theorem~4.1]{BSTW} the
two steps are finite free over $\mathscr W$, with $F^+$
of inertia character $c[c]$, $c=\chi_{\rm cyc}$, and $F^-$
unramified. Thus taking this quotient preserves exactness
and both finite-level steps are $\mathbf Z_p$-free. Over $L$,
on inertia these characters are $c$ and $1$, respectively.

Use the abelian scheme attached to $B_r^*$ of
\cite[Propositions~3.1.11, 3.1.13 and Definition~3.1.14]{CaII}.
Its $p$-divisible factor $\mathcal G_r$ is ordinary by
Corollary~3.1.21 there. Take the same further idempotent as
on cohomology. The calculation of (3.2.25)--(3.2.30)
there, or the connected--\'etale sequence on the generic fibre
and (3.1.12), identifies $H_r$ over $G_L$ with
$\operatorname{Hom}(T_p\mathcal G_r,\mathbf Z_p(1))$.
The submodule from the \'etale quotient of $\mathcal G_r$
has inertia character $c$, and the quotient
$\operatorname{Hom}(T_p\mathcal G_r^m,\mathbf Z_p(1))$ is
unramified. Each submodule of character $c$ maps to zero in
the other unramified quotient by torsion freeness and the
existence of inertia with $c\ne1$. Hence the two submodules
coincide integrally and $M_r$ is this last quotient over
$G_L$. This argument uses neither integral semisimplicity nor
an inertia element distinguishing these characters modulo $p$.

On differentials, \cite[Proposition~3.2.5, (3.2.13)--(3.2.18)]{CaII}
identifies $\omega_{\mathcal G_r}$ with the same transposed
summand of the regular differentials in the integral model
there, extended to $\mathcal O_L$. Both this identification
and the Tate-module identification come from the same
quotient $J_r\to B_r^*$ and the usual degree-one
identifications for a Jacobian. On the generic fibre these
are pullbacks by the quotient and the Abel--Jacobi map,
whose action on degree one is independent of the base point.
Thus naturality of the rational comparison gives exactly
the projection of Lemma~\ref{lem:ktfirst}. One may take
a further field extension for the base point. The projectors
from the completed Hecke algebra are limits of the same
correspondences on both realizations.
Lemma~\ref{lem:ktfirst} and unramified descent in
Lemma~\ref{lem:ktlang} now identify the differential lattice
over $\mathcal O_L$ with $D(M_r)\otimes\mathcal O_L$.
This proves rational invertibility as well.

By \cite[Proposition~3.3.3, (3.3.4b)]{CaI} the transposed
lattice just obtained is the lattice at cusp zero. The
descent twist there is forgotten after this scalar extension.
The lattice at zero is defined by the integral expansion
at infinity after the full Atkin--Lehner map
\cite[pp.~30--31]{CaI}. That map and the full Fricke
here agree up to diamonds over $L$. Indeed the underlying
quotient in both cases is by the group generated by the
marking, the product of its $N$ and $p^r$ parts. The two
generators of the dual cyclic subgroup differ by a unit
modulo $Np^r$ which is locally constant on the connected
generic curve, as is also seen from the two choices of
Weil-pairing roots in \cite[Appendix~B]{CaI}.
All diamonds preserve the infinity lattice. In weight two
Fricke on differentials is pullback including the derivative
of $\tau\mapsto-1/(R_r\tau)$, precisely the determinant
normalization of the weight-two slash action. Its inverse is
itself on the curve. Thus there is no omitted factor $R_r$.
The usual lattice at infinity after scalar extension is the
extension of the $\mathbf Z_p$ Fourier lattice, by the Fourier
rational structure or expansion in an integral basis of
$\mathcal O_L$.

For rational descent, write $\iota$ for evaluation from
the model with rational infinity to the marked-point model
and $d$ for the diamond determined by the action of
$g\in G_{\mathbf Q_p}$ on the chosen $Np^r$-th root. Then
\[
      {}^g\iota^*=\iota^*d,\qquad
      {}^g W_r^{-1}=W_r^{-1}d=d^{-1}W_r^{-1}.
\]
The second identity follows from the dual marking, as for
\eqref{eq:kagalois}. Hence $\iota^*W_r^{-1}$ has rational
descent on the differentials of the marked-point model.
Its expansion is rational over $\mathbf Q_p$ on rational
inputs. The lattice equality follows by faithful flatness.
Compatibility with Hecke and trace follows over the field
by naturality for the two legs of a correspondence and
trace duality. The finite quotients use trace transitions
on cohomology. Torsion freeness gives the integral claims.
\end{proof}

\begin{theorem}\label{th:kttwo}
There is a unique integral Hecke-equivariant
$\mathscr W$-linear isomorphism
\[
                   \Phi:D(M)\ \xrightarrow{\ \sim\ }\ \mathscr S
\]
with the following formula for every finite character
$\varepsilon$ of this component of conductor dividing $p^r$.
If $v_r$ denotes the image of $v$ at level $r$, then
\begin{equation}\label{eq:kttwo}
      \Phi(v)(\varepsilon)
       =\sum_{a\bmod p^r}^*\varepsilon^{-1}(a)
                   d_a U^r W_r^{-1}h_r(v_r).
\end{equation}
This is an unaveraged sum. Only the first level is used to
deduce invertibility integrally.
\end{theorem}

\begin{proof}
Set $f_r=U^rW_r^{-1}h_r(v_r)$. By
Proposition~\ref{prop:ktfinite} it has integral coefficients.
The trace identity in the proof of Theorem~\ref{th:kacup},
applied to the differential of $h_{r+1}(v_{r+1})$, gives
\[
        \rho^* f_r=\sum_{b\equiv 1\bmod p^r} d_b f_{r+1}.
\]
Indeed $U^r W_r^{-1}=W_r^{-1}(U')^r$ and projection of $v$
is compatible with trace. Here the sum is over the $p$
lifts at level $r+1$, and $\rho^*$ on Fourier expansions
is inclusion. Consequently
\[
          \sum_{a\bmod p^r}^* (d_a f_r)[a^{-1}]
\]
is a compatible system of integral Fourier series with
group-ring coefficients. Multiplying $v$ by $[u]$ replaces
$f_r$ by $d_u f_r$, so the system lies on the designated
component and is $\mathscr W$-linear. Evaluation gives
\eqref{eq:kttwo} and belongs to the correct ordinary cusp
space by the usual action of the diamonds.

Choose the free Fourier coordinates of
Corollary~\ref{cor:kafourier}. The corresponding coefficients
of the system determine an element of $\mathscr S$. Every
other coefficient agrees with that of the system at all
finite characters by the same corollary and the coordinate
isomorphism after specialization. Such evaluations separate
elements of $\mathscr W$ by finite Fourier inversion at
every level over a field and torsion freeness. This proves
existence and uniqueness. Hecke intertwining follows at
the same points by Fricke conjugation, hence on the tower.
At $r=1$ and on our component the sum is $p-1$ times
$UW_1^{-1}h_1(v_1)$. All these operations are integral
isomorphisms. For $U$ this follows from the ordinary
projector by taking limits of $U^{j!-1}$. The source
specializes integrally to $D(M_1)$ by
Lemma~\ref{lem:ktlang}, and the target to the ordinary
Fourier lattice by the level-one argument of
Corollary~\ref{cor:kafourier}. The modules are free over the
local ring $\mathscr W$ and the augmentation ideal of the
pro-$p$ part is contained in its maximal ideal. Nakayama,
or the determinant, proves invertibility.
\end{proof}

This theorem determines a map over the weight algebra.
Its agreement at positive moments with the comparison for
the higher local systems is a separate assertion.

\section{Moving the cyclotomic classes into compact cohomology}
\label{sec:kttower}

Use $H,H_r,V_{k,r}$ and the Tate and Fricke conventions of
Theorem~\ref{th:kacup}. In this section a superscript
$\mathrm o$ on $H_r$ or $V_{k,r}$ means that open
degree-one cohomology on $Y_r$ is used, still with the
transposed ordinary projector. Write $F_s=\mathbf Q_p(\mu_{p^s})$,
$\Gamma=\mathbf Z_p^\times$ via the cyclotomic character,
and use the roots $\xi_s=e(1/p^s)$ for the Tate bases.
Cyclotomic group elements in the action on Iwasawa
cohomology will be denoted by $[u]_{\rm cyc}$. As before
$[u]$ alone is in the weight ring and acts by
$d_{u^{-1}}$ on cohomology.

Choose a prime $l\nmid Np$ with $l\equiv1\bmod N$.
Put
\[
        B_l=T'_l-1-l[l],\qquad
        B_{l,k}=T'_l-1-l^{k+1}d_{l^{-1}},
\]
where $T'_l$ in each formula is in the corresponding
weight. On ordinary Fourier forms, after taking the
$w=\mathcal I^k\varepsilon$ fibre, write
\[
                 B_l(w)=T_l-1-l^{k+1}\varepsilon(l).
\]
The component restriction for $p$-diamonds will be made
after taking the boundary operator.

\begin{lemma}\label{lem:ktboundary}
The operator $B_l$ maps $H_r^{\mathrm o}$ into $H_r$
integrally, for every $r\ge1$. Its composite with inclusion
is the indicated Hecke polynomial. The maps are compatible
with trace and their degree-$k$ moment followed by inclusion
in open cohomology is the action of $B_{l,k}$ on the open
moment. On a cuspidal system with trivial $p$-diamond the
scalar of $B_l(w)$ is nonzero.
\end{lemma}

\begin{proof}
The quotient by the compact curve embeds by residues
into the free module on the geometric cusps, by the
localization sequence with constant coefficients. It
therefore suffices to check annihilation in characteristic
zero. In the usual rather than transposed convention this
quotient is realized by weight-two modular forms modulo
cuspforms, by residues of logarithmic differentials.
This follows also from the residue theorem and duality,
since any list of residues summing to zero occurs. Apply
inverse Fricke to pass to this convention, replacing
$d_{l^{-1}}$ by $d_l$.

Use the classical Eisenstein basis theorem for $\Gamma_1$.
The series for a pair of primitive characters $\psi_1,\psi_2$
and their degeneracies have good eigenvalue
$\psi_1(l)+l\psi_2(l)$ and diamond $\psi_1\psi_2$.
In the exceptional pair $(1,1)$ the weight-two modular
differences have the same good eigenvalue formula.
For completeness, the $p$-old strings have nonzero
$U$-roots among $\psi_1(p)$ and $p\psi_2(p)$ with primitive
characters extended by zero. Indeed for the initial
Fourier coefficients the recurrence has sum and product
of just these two roots, and subsequent $p$-dilates are
shifted back by $U$. Prime-to-$p$ dilates commute with $U$.
If both characters are ramified all these strings are
nilpotent, and if the first is ramified the only possible
nonzero root has positive slope. It follows that on the
ordinary part $\psi_1$ is unramified at $p$, hence
$\psi_1(l)=1$. Thus the good operator is exactly $1+l d_l$
on this whole quotient, including old spaces. This uses
the spanning series themselves, with scalar good action,
so no semisimplicity of the bad operators is required.
The integral assertion follows.

The operator commutes with trace, and the moment assertion
in open cohomology follows from the marking construction
and \eqref{eq:kadiam}. For the use of moments on open
cohomology one can apply the same finite-level transfer
as in Theorem~\ref{th:kacup}, without relative cochains.
Explicitly at precision $p^n$ trace from level $b\ge r+n$
after multiplying by the marked $k$-th divided power
modulo $p^n$. This construction is Galois equivariant and
commutes with $U'$ and the good transposed operators.
Finally $1+l^{k+1}>2l^{(k+1)/2}$ excludes equality with
a cuspidal eigenvalue in the trivial $p$-diamond case by
the Ramanujan bound.
\end{proof}

Fix $A=p^t$, $t\ge1$, a unit $a$ modulo $A$ with a fixed
integer representative, and $c,d>1$ prime to $6pN$.
The further symbols $m=p^s$, $R=R_r$ vary.
For ${\kappa}=k+2$ let
\[
  z^{(k)}_{a,r,s}={}_{c,d}z^{(p)}_{1,R,m}
                  ({\kappa},k+1,1,a(A),\{p\})
\]
denote the local restriction at $p$ of the class of
\cite[(8.1.2)]{Ka}. For $k=0$ this class is integral
with coefficient $H^1(Y_r,\mathbf Z_p(1))$ before
ordinary projection. For general $k$ its rational
coefficient is open cohomology with
$\operatorname{Sym}^k\mathscr H(1-k)$ by (8.4.2).
We use the rational map
$\operatorname{TSym}^k\mathscr H\to\operatorname{Sym}^k\mathscr H$
given by the inclusion in the tensor power followed by
projection. It carries each pure divided power to the
corresponding pure power, and is an isomorphism over the
field by polarization. In particular the map on the
holomorphic highest tensor in de Rham cohomology is the
identity with these conventions.

\begin{proposition}\label{prop:ktclass}
There exists an integral system
\[
        x_a\in\varprojlim_{r,s}H^1(F_s,H_r),
\]
using trace in $r$ and corestriction in $s$, which at $k=0$
is $B_l e'z^{(0)}_{a,r,s}$ with target restricted as in
Lemma~\ref{lem:ktboundary}. Take its degree-$k$ moment,
twist cyclotomically by $-k$ as an Iwasawa class, and
project to $r,s$. Over the field the resulting class in
$H^1(F_s,V_{k,r}(-k))$ has image in open cohomology
\begin{equation}\label{eq:ktmomentclass}
                          B_{l,k} e' z^{(k)}_{a,r,s}.
\end{equation}
All levels with $r\ge s+t$ suffice. The same assertion
holds upon projecting to compatible weight components.
\end{proposition}

\begin{proof}
The weight-two classes before applying $B_l$ are compatible
in $s$ by \cite[Proposition~8.10]{Ka} with unchanged
support. Compatibility in $r$ follows by composing the
traces of \S8.9 there, since one may choose a common source
level for the two target levels. It also follows from
Proposition~8.7(1). The classes thus give the stated
compact system by Lemma~\ref{lem:ktboundary}. This
construction applies a homomorphism from open to compact
coefficients before taking Galois cohomology.

Here are details of the specialization. A compatible
tower of classes with these coefficients can be pushed
through any of the continuous coefficient maps used
here. For fixed $s$ one may take cohomology of the
inverse-limit coefficient in degree one. Indeed on a
cofinal sequence the Milnor obstruction is
$\varprojlim^1 H^0$, zero for compact groups by the
finite intersection property applied to the difference
equations. Equivalently, in lifting compatible classes
choose cocycles at each level. Compatibility up to
coboundaries gives equations on degree-zero corrections.
Every finite subsystem is solved by pushing a top
representative down, and the degree-zero modules are
compact, so there are simultaneous corrections. The same
argument with primitives proves injectivity. The resulting
cocycle is continuous in the limit topology. This
description is compatible with corestriction. At precision
$p^n$ the cyclotomic twist to level $s$ is multiplication
at level $s+n$ by $\xi_n^{\otimes(-k)}$ and corestriction.
The moment to level $r$ at this precision uses the point
at level $r+n$, projecting its $p$-part to order $p^n$.
Both operations can therefore be performed by trace from a
common higher pair. Comparison at finite precision is first
made in the ordinary symmetric quotient, so no integral
inverse to symmetrization is used.

Write $M_0=mA$ and $L_0=R$, with $M_0\mid L_0$. On the
source of \cite[\S8.4]{Ka} at precision $p^n$ use
\[
                  Y(M_0p^n,L_0p^n).
\]
For the degree-zero weight moment, that is, total weight
two and indices $(1,1)$, the multiplying section of (8.4.3)
is $\zeta_{p^n}^{\otimes(-1)}$. At total weight $\kappa$ and
indices $(k+1,1)$ it is
\begin{equation}\label{eq:ktmultiply}
           e_{2,n}^{\otimes k}\otimes
                         \zeta_{p^n}^{\otimes(-k-1)} .
\end{equation}
Here $e_{2,n}$ is the second marking projected to order
$p^n$, so if $Q$ is the second point of order $L_0p^n$
it equals $L_0Q$. This is also the image modulo $p^n$
of the tower vector $NQ$ at level $r+n$.

We check the pullback of these sections through the
operator $t_{m,a(A)}$, using
\cite[\S\S1.6, 1.8, 2.8, 4.8, 5.1--5.2, 8.9]{Ka}.
At levels $(mp^n,Rp^n)$ its source can be precisely the
displayed cover. The shear adds $a$ times the compatible
second marking of order $M_0p^n$ to the first, leaving
$Q$ fixed. On passing through $\varphi_A^{-1}$ the
elliptic curve is divided by the order-$A$ subgroup in
the first direction. The second marking is sent to its
image. On the Tate coefficient the push is this same
isogeny. In fact on $R^1(1)$ the push is pullback by
the dual isogeny, so under Poincar\'e duality it is
the original isogeny on Tate vectors. On symmetric
powers the map is its symmetric power by \S4.8 there.
In particular $L_0Q$ maps to the required target vector,
without multiplication by $A$. The kernel at the high
level is the same as at the lower level, since the
generator in the first direction is multiplied by $p^n$
when forgetting, and the order-$A$ subgroup is obtained
by multiplication by $mp^n$ before forgetting. This
also proves commutativity of the level maps.

On constants the compatible primitive roots are unchanged
in this operation. To see this on every complex component,
write the initial pair at orders $mp^n A,L_0p^n$ as
$u\tau/(mp^n A),1/(L_0p^n)$ with $u$ a unit in the
first modulus. After the shear choose $b$ with
$ub\equiv a\bmod mp^n A$. On the quotient curve the
parameter is $(\tau+b)/A$ and the first point becomes
$u((\tau+b)/A)/(mp^n)$, while the second point still
has the same horizontal coordinate. The component at
order $mp^n$ is labelled by the reduction of $u$, as
required for $\zeta_{p^n}$. This verifies the pullback of
the cyclotomic twisting section as well.

In computing the higher-level weight-two class modulo
$p^n$ by (8.4.3), one initially has a still deeper
source for its Chern class. Norm it to the displayed
cover. The only multiplying section at weight two
already descends to that cover. Compatibility of the
Chern class with norm, Proposition~2.3 of \cite{Ka}
and the projection formula give exactly the Chern
class there with this section. The additional moment
and twist now give \eqref{eq:ktmultiply}, by the
preceding verifications. Traces, corestriction and the
Hochschild--Serre edge commute with these operations
by functoriality and the projection formula. This proves
the specialization before the boundary operator, in open
cohomology at all precisions. Apply the moment identity
of Lemma~\ref{lem:ktboundary} and pass to the field.
This proves \eqref{eq:ktmomentclass}. We need no
injectivity assertion on $H^1$ of the local Galois
group for the inclusion of the compact coefficients.
\end{proof}

\section{A bounded cyclotomic transform of the unramified quotient}
\label{sec:ktreg}

Let $p$ be odd and fix $u=1+p$. We use one operator
\[
                 \partial_u=[u]_{\rm cyc}-u^{-1}.
\]
Write $\mathcal Z$ for the tautological cyclotomic character
on the parameter space, so in the notation of
Proposition~\ref{prop:katwo} we have
$\mathcal Z=\mathcal J/\mathcal I$. The factor
$\partial_u(\mathcal Z)=(\mathcal J(u)-1)/u$ has nonzero
evaluation at every $\mathcal Z=\mathcal I^k\chi$ with $k\ge0$
and $\chi$ of finite order. We retain this factor on both
sides throughout.

\begin{proposition}\label{prop:ktreg}
For a finite free unramified representation $B$ over
$\mathscr W$ there is a natural linear map
\[
 \mathfrak R_B:\varprojlim_s H^1(F_s,B)
         \longrightarrow D(B)\widehat\otimes_{\mathbf Z_p}
                                      \mathbf Z_p[[\Gamma]]
\]
over the two coefficient algebras. At every arithmetic
weight specialization $w$ it gives the cyclotomic
regulator of \cite[Theorem~3.1.1]{LVZ} applied to
$\partial_u x_w$. In particular at
$\mathcal Z=\mathcal I^k\chi$, $k\ge0$ and $\chi$ primitive
of conductor $p^s$, $s\ge1$, it satisfies
\begin{align}
 \mathfrak R_B(x)(w,\mathcal Z)
   &=
    \partial_u(\mathcal Z)
    \frac{k!\,p^{(k+1)s}}{G(\chi^{-1})}\,
     \varphi^s
      \left(\sum_{b\bmod p^s}^*
      \chi^{-1}(b)\sigma_b
      \exp^*_{F_s,B_w(-k)}
               ((x_w)_{k,s})\right)_{\!0}.
                    \label{eq:ktreg}
\end{align}
Here $B_w$ is the specialized representation over a field,
$\varphi$ denotes crystalline Frobenius on the untwisted
$D(B_w)$, extended linearly on the other factors, and
$(x_w)_{k,s}$ is the finite projection after twisting the
Iwasawa class by $-k$. The subscript $0$ removes this Tate
twist by $t_{\rm dR}^{-k}e_k$ with
$t_{\rm dR}=\log[\xi]$. We denote the dual exponential on
classes of $V$ by $\exp^*_{F_s,V}$, with the target in
$\operatorname{Fil}^0D_{{\rm dR},F_s}(V)$. All quantities
with cyclotomic field coefficients are evaluated using the
same embedding as for the Gauss sum, or equivalently kept
in a tensor product until the Gauss factor is canceled.
\end{proposition}

\begin{proof}
For a finite free unramified $\mathbf Z_p$-representation $T$,
unramified descent (Lemma~\ref{lem:ktlang}) gives the
height-zero Wach lattice $\mathbf Z_p[[\pi]]\otimes D(T)$,
where $\varphi$ on $D(T)$ is inverse arithmetic Frobenius.
Use Fontaine's Iwasawa isomorphism and the bound
\cite[(2), Theorem~2.6]{LZloc}, which puts every integral
Iwasawa class in $\pi^{-1}\mathbf Z_p[[\pi]]\otimes D(T)$
fixed by $\psi$. The polar quotient has cyclotomic weight
$-1$, so $\partial_u x$ belongs to the Wach lattice even
in the presence of a trivial quotient.
The regulator formula of \cite[proof of Proposition~3.1.4]{LVZ}
is then
\[
 x\longmapsto \mathcal M^{-1}((1-\varphi)\partial_u x).
\]
It is integral by the integral Mellin isomorphism on the
$\psi=0$ submodule of the positive ring
\cite[\S2.3]{LZloc}, and functorial for extra endomorphisms
of $T$. Hence it works with finite free coefficient orders.

Choose the pro-$p$ variable $X=[1+p]-1$ of $\mathscr W$.
Use the finite free quotients by
$P_r=(1+X)^{p^{r-1}}-1$. Apply the preceding construction to
$B/P_r B$ and take the limit, using Lemma~\ref{lem:ktlang}.
This gives the map of the proposition. To verify its
specialization at $w$, let $f$ be the monic distinguished
minimal polynomial of $w(X)$ over $\mathbf Q_p$. Use also
the finite free quotients by $P_r f$. Each maps to both
the quotient by $P_r$ and the quotient by $f$, so by
functoriality the two images in the latter quotient agree
modulo $P_r(w(X))$, where the image from the tower is
computed by reducing its series. More precisely, lifts
of the two transforms from the common quotient and from
the tower differ by $P_r$ before reducing modulo $f$.
As $r$ tends to infinity $P_r(w(X))\to0$, which proves
equality by separatedness. This proves the assertion also
when $f$ divides a $P_r$. Extending the finite coefficient
order to a field gives the desired evaluation.

Finally, \cite[Lemma~B.4]{LZloc} applied after the
$-k$ twist expresses the dual exponential at the finite
character as the sum in \eqref{eq:ktreg}. Indeed
restriction after corestriction sums the translates,
and the twist supplies $\chi^{-1}(b)$ on the coefficient
basis. There is no character-order denominator. In this
tensor-valued formula, the sum is a $\chi$-eigenvector
on the field factor, as is $G(\chi^{-1})$. The quotient
is thus in the coefficient space. The ramified formula
of \cite[Theorem~3.1.1]{LVZ} now gives \eqref{eq:ktreg}
by the calculation in Proposition~\ref{prop:kapower}.
This also specifies the sign convention for the additive
character in the regulator.
\end{proof}

\section{Agreement on a simple ordinary line}
\label{sec:kthigh}

Let $p$ be odd, $N\ge5$ prime to $p$, and work on a fixed
nontrivial $\mu_{p-1}$ component. Denote by $M=F^-H$
the unramified quotient, and let $\Phi:D(M)\to\mathscr S$
be Theorem~\ref{th:kttwo}. For $w=\mathcal I^k\varepsilon$
on this component, $k\ge0$, fix $r\ge1$ with
$\varepsilon$ factoring modulo $p^r$. Take coefficients
in a sufficiently large finite extension of $\mathbf Q_p$.
Use the isomorphism
\[
       H_w\xrightarrow{\ \sim\ }P_\varepsilon V_{k,r}
\]
of Proposition~\ref{prop:kactsurj}, with $P_\varepsilon$
the inverse-diamond idempotent of Theorem~\ref{th:kacup}.
Transport the projection to $M_w$ across this isomorphism.
Define $h_{w,r}$ as the inverse of the map
\begin{equation}\label{eq:kthcomp}
 P_\varepsilon e'S_{k+2}(R_r)_{\rm marked}
       \xrightarrow{\ \mathrm{comp}\ }
 \operatorname{Fil}^0D_{\rm dR}(P_\varepsilon V_{k,r})
       \longrightarrow D(M_w).
\end{equation}
The subscript designates the de Rham space on the
marked-point model, using the comparison from modular
forms to \'etale periods and the twist $k+1$ of
$\operatorname{Sym}^k R^1$.

Indeed $V_{k,r}$ is de Rham and the first arrow is the
Hodge realization of parabolic cohomology. This follows
from the usual de Rham comparison for modular curves with
these coefficients, as in \cite[\S9.2, \S11]{Ka}: on the
parabolic image the holomorphic modular forms are precisely
the cuspforms, by the vanishing of residues at every cusp.
Equivalently, in a unipotent cusp chart the holomorphic
tensor restricts to a generator of the residue coinvariant
line times the constant coefficient in the cusp parameter.
This gives the kernel of the boundary inside the holomorphic
step. For the second arrow, the inertia action on the
positive step is $c^{k+1}\varepsilon(c)$ by
\cite[Theorem~4.1]{BSTW}. This step becomes unramified
after twisting by its inverse inertia character extended
cyclotomically. Its filtration in degree zero vanishes
while the quotient is unramified of weight zero.
Exactness and strictness of the de Rham functor give the
assertion. Here $D(M_w)$ after inverting $p$ is the usual
unramified $D_{\rm cris}=D_{\rm dR}$, as seen from the
invariant basis. The same holomorphic and quotient
identifications hold after twisting by $-k$, with the Tate
basis removed as in \eqref{eq:ktreg}: the positive step
then has weight one and the quotient weight $-k$.
For the open comparison one has
$\operatorname{Fil}^1=\operatorname{Fil}^{k+1}$ on the
untwisted $\operatorname{Sym}^k R^1$ cohomology.

Set $d_r=\varphi_{\rm Eul}(p^r)=(p-1)p^{r-1}$, where
$\varphi_{\rm Eul}$ is Euler's function, and put
\[
             \Psi_{w,r}=d_r\,U^r W_r^{-1}h_{w,r}.
\]
Thus both $\Phi_w$ and $\Psi_{w,r}$ are isomorphisms
over the field from $D(M_w)$ onto the usual ordinary
Fourier space on the $\varepsilon$ component. Both
intertwine primed operators with the corresponding
Fourier operators. We use the full cohomological inverse
Fricke as in Theorem~\ref{th:kafricke}. The factor $d_r$
converts the projected formula into an unaveraged sum.
Theorem~\ref{th:kttwo} implies $\Phi_w=\Psi_{w,r}$ for
$k=0$, since the moment map at $k=0$ is precisely projection
to level $r$ followed by $P_\varepsilon$.

\begin{theorem}\label{th:kthigh}
Suppose ${\kappa}=k+2\ge5$ and $\mathcal I^k$ belongs to the
fixed component. Let $f$ be an ordinary cuspidal newform
of weight $\kappa$ and exact level $N$, with arbitrary
nebentype, and let $\alpha$ be the unit root at $p$.
Then for $w=\mathcal I^k$ and every $r\ge1$,
\begin{equation}\label{eq:kthigh}
              \Phi_w=\Psi_{w,r}
               \quad\text{on the $(f,\alpha)$ line}.
\end{equation}
The left side is specialized from a single integral
isomorphism. On the right, the period is the rational
de Rham comparison with the specified moment and
diamond normalization. The theorem includes $p=3$ and
the unramified ordinary CM theta newforms on this
component. It asserts no integral splitting into
individual eigenspaces.
\end{theorem}

\begin{proof}
We work first at all $w=\mathcal I^k\varepsilon$ on
our component. Fix $p^t=A$, $t\ge1$, a primitive
character $\nu$ of conductor $A$, and $c,d$ as in
Theorem~\ref{th:kafricke}. Form the combination
$\sum_{a\bmod A}^*\nu^{-1}(a)x_a$ of
Proposition~\ref{prop:ktclass}. Project the compact
coefficients to the fixed tame component and then to
$M$. This gives $x_\nu\in\varprojlim_s H^1(F_s,M)$
after extending coefficients for $\nu$, by the
inverse-limit argument in that proposition. Write
$\mathcal Y=\mathfrak R_M(x_\nu)$. It is bounded in both
variables by Proposition~\ref{prop:ktreg}.

For $\mathcal Z=\mathcal I^k\chi$ with $\chi$ primitive of
conductor $m=p^s$, $s\ge1$, assume
$\chi(-1)\nu(-1)=(-1)^{k+1}$ and $r\ge s+t$.
At these points we claim
\begin{equation}\label{eq:ktkey}
 \Psi_{w,r}\big(\mathcal Y(w,\mathcal Z)\big)
     =\partial_u(\mathcal Z)\,B_l(w)\,
                         \nu(N)\,U^t e_{\rm ord}(PB)
\end{equation}
with $P,B$ as in Theorem~\ref{th:kafricke}. The operator
$B_l(w)$ is distinct from the Eisenstein factor $B$.

To see this, begin with the compact class before the
unramified projection and use its image in the open
cohomology in \eqref{eq:ktmomentclass}.
By \cite[Theorem~9.6]{Ka} with $({\kappa},k+1,1)$ and support
$\{p\}$, its dual exponential in the open coefficient,
identified with a modular form, is
$B_{l,k}e'z_a$ for each $a$, where $z_a$ now denotes
the modular form of Theorem~\ref{th:kafricke}. Indeed
$mA\mid R$, $p\mid m$, and the first index $k+1$
is ${\kappa}-1$ even at ${\kappa}=2$. We use the Bloch--Kato dual
exponential with the usual description by cup with
$\log\chi_{\rm cyc}$ as in \cite[\S9.3]{Ka}, consistently
for the finite field and its twists. The comparison is
functorial for the operators and the inclusion of
parabolic coefficients. In particular this modular form
is cuspidal: the image of the compact dual exponential
lies in the holomorphic parabolic step. Injectivity on
that step determines the compact dual exponential,
regardless of the kernel on local Galois cohomology.
Projection to $M_w$ gives the projection in
\eqref{eq:kthcomp}, using the remark there about $-k$.

Removing the Tate twist and applying the character sum
of \eqref{eq:ktreg} thus gives, after $h_{w,r}$, exactly
\[
                     P_\varepsilon B_{l,k} e' Z
\]
before the Frobenius and the scalar multiplier, where
$Z=\sum_{a,b}^*\nu^{-1}(a)\chi^{-1}(b)\sigma_b z_a$.
There is no extra symmetrizing scalar, since both
rational comparisons agree on the holomorphic pure tensor.
By \cite[Theorem~4.1(ii)]{BSTW}, arithmetic Frobenius is
$U'$ on $M$, hence $\varphi^s$ acts by $(U')^{-s}$.
Conjugating to the Fourier model takes this to $U^{-s}$.
In the same operation $d_r P_\varepsilon$ becomes the
sum $\sum_a^*\varepsilon^{-1}(a)d_a$ and $B_{l,k}$
becomes $B_l(w)$. Finally \eqref{eq:kaafter} and
Proposition~\ref{prop:kapower} cancel the factors
$k!$, $p^{(k+1)s}$ and $G(\chi^{-1})$, and leave
$U^{-s}U^{s+t}=U^t$. This proves \eqref{eq:ktkey}.

We compare bounded series. On a Fourier series
$\sum_{j\ge0}a_j q^j$ define $\mathcal B_l$ by its
$j$-th coefficient
\[
        a_{lj}+l[l]a_{j/l}-(1+l[l])a_j,
\]
taking $a_{j/l}=0$ for $l\nmid j$. Since $l\equiv1\bmod N$
this is $B_l(w)$ on the indicated classical forms.
The cyclotomic parameter for $\mathcal F_\nu$ in
Proposition~\ref{prop:katwo} is
$\mathcal J=\mathcal I\mathcal Z$. Work on any tame
cyclotomic component with $\mathcal J(-1)=\nu(-1)$.
In the ring of bounded series on the two components,
coefficient by coefficient, we have
\begin{equation}\label{eq:ktidentity}
          \Phi(\mathcal Y)
        = \partial_u\,\mathcal B_l \mathcal F_\nu .
\end{equation}
In fact, at $k=0$ take arbitrary finite $\varepsilon$
on the weight component and arbitrary finite $\chi$ of
positive conductor on the chosen cyclotomic component.
Enlarge $r$ to accommodate both conductors and $t$.
Now $\Phi_\varepsilon=\Psi_{\varepsilon,r}$ and
\eqref{eq:ktkey} gives the asserted equality at these
pairs. They separate bounded series, first by varying
$\chi$ and using Weierstrass preparation, then by varying
$\varepsilon$. Both characters vary independently. This
argument would fail for arbitrary distributions of
unbounded order.

At the weight of the theorem put $\varepsilon=1$.
Take any positive conductors and matching primitive
$\nu,\chi$, for instance of sufficiently large $p$-power
conductors with the required parity. Fix $r\ge s+t$ and
choose $c,d>1$ prime to $6pN$ congruent to one modulo
$R$. Use these fixed $c,d$ in the preceding argument.
At this specialization \eqref{eq:ktidentity} agrees
with \eqref{eq:ktkey}. The common output has nonzero
projection onto $f_\alpha$ by Theorem~\ref{th:kapath},
Lemma~\ref{lem:ktboundary} and nonvanishing of
$\partial_u(\mathcal Z)$. The two maps intertwine the
same Hecke operators, so they agree on a nonzero vector
of the corresponding one-dimensional summand, hence
on the line. Here the projector is used over a field.

Finally $\Psi_{w,r}$ is unchanged upon increasing $r$
under the ordinary inclusions of the Fourier spaces.
Indeed the moments are related by trace, comparison
respects trace. Apply the trace identity in the proof of
Theorem~\ref{th:kacup}. For the trivial $p$-diamond projection trace from the
higher projected moment is the lower projected moment,
and the sum on the higher projection is $p$ times the
identity. This gives precisely $d_{r+1}=p d_r$.
In detail, the unramified maps from the common fibre
are induced by the projected moments. Their inverses
on the holomorphic steps are therefore intertwined by
trace as well, by the isomorphism \eqref{eq:kthcomp}.
Since the pullback $\rho^*$ is injective on Fourier
forms, \eqref{eq:kthigh} holds at every level.
\end{proof}

\section{The auxiliary ordinary family}
\label{sec:ktfamily}

Let $p$ be odd, $-D_K$ an odd fundamental discriminant
with $D_K>4$, $p\nmid D_K\varphi(D_K)$ and $p=wv$ split in
$K=\mathbf Q(\sqrt{-D_K})$. Use the embedding at $w$.
Write $\Gamma_w$ for the maximal free pro-$p$ abelian
quotient of $G_K$ unramified outside $w$, and put
$\mathscr A=\mathcal O[[\Gamma_w]]=\mathcal O[[Y]]$, with
the origin at the trivial character. Here $\mathcal O$ is
a finite coefficient ring of integers. By class field
theory the principal local units map onto an open subgroup
in this rank-one group. We use arithmetic Frobenius for
the ideal character. In the notation of
\cite[\S4.1.6]{BSTW} order the places accordingly, inverting
the Galois parameter if changing from geometric to arithmetic
reciprocity. Explicitly, the family has expansion
\[
        \sum_{\mathfrak a\subset\mathcal O_K,\ w\nmid\mathfrak a}
             \theta(\operatorname{Fr}_{\mathfrak a})\,
                  q^{\mathrm N\mathfrak a}
\]
at $\theta$, the sum over nonzero integral ideals.
The weight character (weight minus two) is $z^{-1}$
times the character on the principal part of $z$ giving
$z^m$ at a crystalline point of exponent $m$ divisible
by $p-1$. More precisely, for the latter character use
local reciprocity taking the cyclotomic character on
principal units to the identity. It is trivial on the
Teichm\"uller units. Thus the weight component is $-1$
and the weight at the origin is $z^{-1}$.

At the crystalline points of interest the ideal values
come from an unramified algebraic Hecke character
$\Theta$ of infinity type $(-m,0)$ with
$\Theta|_{\mathbf A_{\mathbf Q}^\times}=|\cdot|_{\mathbf Q}^{-m}$.
In particular the corresponding newform $h_m^\circ$ has
weight $m+1$, level $D_K$, primitive character
$\delta=\epsilon_K$ and the two roots
$A=\Theta_v(p)$, $B=\Theta_w(p)=p^m/A$, with $A$ a unit.
These are the usual unramified CM theta series. We write
$S_m=(1-B/A)(1-B/(pA))$. We need only the dense set
of such points with $m\ge4$. For example choose the
exponents divisible by $p-1$ and by the index of the
local principal units in $\Gamma_w$. On a generator of
the rank-one quotient take the corresponding integral
power of $1+p$, adjusting for the unit in the choice of
generator. The relation on principal ideals gives the
algebraic character of the indicated type, with no
finite inertia character at $p$. At these points the
displayed series is the normalized $A$-stabilization,
by omission of $w$.

Here are details on the integral algebra implicit in this
description. Use the weight map just given on $\mathscr W$.
The series defines a cuspidal Fourier functional over
$\mathscr A$: use the free coefficients of
Corollary~\ref{cor:kafourier} and check every other
coefficient at the dense classical points by that
corollary. The same argument for the eigenvalue relations
gives the CM algebra homomorphism $\lambda$, with first
coefficient one. Tame diamonds can be projected integrally.
The generic idempotent $e_h$ of this homomorphism after
base change exists with a nonzero common clearing series $L$.
In fact choose an integral linear combination of Hecke
operators separating the simple system at one such
classical weight. Simplicity follows by the primitive
tame level, multiplicity one and the simple unit root.
For this element $T$, divide its characteristic polynomial
in the regular representation by $Z-\lambda(T)$ and
call the quotient $Q(Z)$. Then
\[
                   e_h=Q(T)/Q(\lambda(T)).
\]
Indeed the denominator is nonzero at the chosen weight,
and the eigensummand over the generic field has dimension
one and evaluation one on this projector. Take
$L=Q(\lambda(T))$, or any nonzero integral multiple.
The Hecke eigenrelations and normalization specialize off
$L=0$, giving the same projector at each such simple
system. All these arguments also work with completed
unramified coefficients. The cuspidal weight-one point
in what follows refers to this ordinary algebra at
$\theta=1$, without asserting classical cuspidality of
the weight-one Eisenstein series.

\section{A weight-one bound for the CM period}
\label{sec:ftcm}

Take $-D_K$ an odd fundamental discriminant with
$D_K>4$, $p$ odd and $p$ split and $p\nmid D_K\varphi(D_K)$.
Write $\delta=\epsilon_K$ and $w_K=2$ for the number
of roots of unity of $K$. Let $\mathbb T$ be the
ordinary cuspidal Hecke algebra of tame level $D_K$
in character $\delta$, on the finite weight component
containing the theta family, over $\mathbf Z_p$.
We include the level operators. The tame projection
is integral by the assumption on $\varphi(D_K)$.
Use its weight-one fibre localized at the residual
system of the ordinary stabilization of $E_1(1,\delta)$.
Denote this finite free $\mathbf Z_p$-order by $A_1$
and let
\[
  \pi:A_1\longrightarrow\mathbf Z_p,\qquad
  \mathfrak i=\ker\pi,\qquad
  e_1\in A_1[1/p]
\]
be the evaluation at that stabilization, its kernel
and the rational idempotent of the point. The evaluation
is supplied by the ideal expansion of the CM family
at $\theta=1$, where the $p$-terms omit multiples
of $w$ and the $U_p$ value is one. The point is
a simple rational factor. Indeed $\delta$ is primitive,
odd and $\delta(p)=1$. Apply \cite[Theorem A(i),
Remark 4.3 and Proposition 4.4]{BDP} to the full
ordinary cuspidal eigencurve. In particular
$A_1[1/p] e_1=\mathbf Q_p e_1$. This assertion is
only about the indicated cuspidal point. The other
Artin factors can be nonreduced.

At the embedding corresponding to $w$ put
\[
 \lambda_p(u)=\frac{\log_p u}{\log_p(1+p)},\qquad
 \log_p p=0,\qquad (\varrho)=w^{h_K}.
\]
We write $\sim_p$ for equality up to a $p$-unit.

\begin{theorem}\label{th:ftcm}
The denominator of the weight-one projection satisfies
\[
              h_K\lambda_p(\varrho)\,e_1\in A_1 .
\]
In particular the assertion applies to a composite
odd discriminant with the above hypotheses.
\end{theorem}

\begin{proof}
We construct the required scalar directly from the
ordinary trace. This avoids any freeness hypothesis
on the two signs of a specialized Galois lattice.

\smallskip\noindent
\emph{Trace identities.}
Let $\tau$ be complex conjugation and $G_{\mathbf Q,S}$
the Galois group for the places over $pD_K$ and infinity.
Use the arithmetic trace $\mathcal T$ over $A_1$.
For clarity this trace can first be constructed in
the big cuspidal algebra of the chosen component.
The ordinary classical fibres of weights $k>2$,
$k\equiv1\bmod p-1$, with trivial finite character
at $p$ detect equalities there. Indeed use finite
weight freeness and ordinary control
by \cite[(4.6)]{BSTW} and Corollary~\ref{cor:kafourier}. Tame level
is necessarily exact by primitivity of $\delta$.
A $p$-new system at Iwahori level has positive
slope $(k-2)/2$. Each ordinary old system contributes
its simple unit root. Hence the characteristic-zero
Hecke action on these fibres is semisimple.
The big algebra embeds as a compact subring of
the product of the corresponding classical
coefficient fields. The tuple of continuous traces
of the classical representations lies in this
subring at all good Frobenius elements. It therefore
lies there everywhere by Chebotarev and compactness,
with continuous dependence on the group element.
Now specialize to $A_1$.

For group elements $g,h$ put
\[
 a_g=\tfrac12(\mathcal T(g)-\mathcal T(\tau g)),\qquad
 d_g=\tfrac12(\mathcal T(g)+\mathcal T(\tau g)),\qquad
 R(g,h)=a_{gh}-a_ga_h .
\]
At every detecting system these are diagonal
entries in the signs $-,+$ and the product of
the upper-right entry of $g$ and the lower-left
entry of $h$, in a sign basis. Consequently
\begin{align*}
 d_{hg}-d_hd_g&=R(g,h),&
 R(gi,h)&=a_g R(i,h)+d_i R(g,h),\\
 R(g,ih)&=a_h R(g,i)+d_i R(g,h),&
 a_g d_g-R(g,g)&=\delta(g)
\end{align*}
in $A_1$, the last identity using the weight-one
determinant. Also $\pi(a_g)=\delta(g)$,
$\pi(d_g)=1$ by the trace $1+\delta$.

Let $\gamma_p,\phi$ lift local arithmetic
reciprocity of $1+p,p$ at $p$, respectively,
taking $\gamma_p$ in inertia. At the classical
systems the ordinary quotient is unramified
with arithmetic Frobenius $U_p$, and the other
character is given by the determinant divided
by that quotient. On this component the
cyclotomic power in the determinant is
$\epsilon^{k-1}$ at weight $k$, specializing
to one at weight one. Since $\delta(p)=1$,
\[
   \mathcal T(\gamma_p)=2,\qquad
   \mathcal T(\gamma_p\phi)=\mathcal T(\phi)=U_p+U_p^{-1}.
\]
In particular
\begin{equation}\label{eq:ftcmoff}
 R(\gamma_p,\phi)+R(\phi,\gamma_p)
              =(1-a_{\gamma_p})(a_\phi-d_\phi).
\end{equation}

Let $\mathfrak j$ be the ideal generated by the
$R(g,h)$. It is contained in $\mathfrak i$.
Modulo $\mathfrak j$ the functions $a,d$ are
characters, with $a/\delta,d$ taking values in the
pro-$p$ group of principal units of the local ring.
There is no abelian pro-$p$ ramification at any
$l\mid D_K$ over $\mathbf Q$ since $p\nmid l-1$.
By Kronecker--Weber the two characters after the
indicated twist factor through the cyclotomic
$\mathbf Z_p$-extension, where $\phi$ is trivial.
Thus $a_\phi-d_\phi\in\mathfrak j$.

Moreover $\pi$ is the only geometric point of
$A_1[1/p]$ killing $\mathfrak j$. At such a
point the sum and product on $\gamma_p$ force
both diagonal characters to have value one there.
It generates the cyclotomic pro-$p$ image, so the
characters are $\delta,1$. The formula at $\phi$
gives $U_p=1$. For $l\mid D_K$ choose $\sigma_l$
in inertia with $\delta(\sigma_l)=-1$. For a lift
$\Phi_l$ of arithmetic Frobenius one has
\[
 U_l=\tfrac12\big(\mathcal T(\Phi_l)+
                        \mathcal T(\sigma_l\Phi_l)\big).
\]
Indeed at the detecting systems the tame conductor
and central conductor exponents there are one.
The local representation has inertia $1\oplus\delta$
and the unramified parameter gives $U_l$ by local
compatibility. This proves the formula by the
invariant projector and specialization. It gives
$U_l=1$ at the point in question, determining all
the level operators. We have proved
\begin{equation}\label{eq:ftcmann}
  \operatorname{Ann}_{A_1[1/p]}(\mathfrak j)
                                   =\mathbf Q_p e_1 .
\end{equation}

\smallskip\noindent
\emph{The two modules of trace functions.}
Let $\mathcal B,\mathcal C$ be the closed
$A_1$-spans of $b_g=R(g,-)$ and $c_g=R(-,g)$
respectively in the product of copies of $A_1$
indexed by the group. They are compact. We claim
that their quotients by $\mathfrak i$ are quotients
of
\[
  \mathscr X=\operatorname{Gal}(K^{\rm ab,p}/K)^- ,
\]
where the extension is maximal abelian pro-$p$
unramified away from $p$ and the sign is for
conjugation. Indeed the displayed trace formulas
give
\[
   b_{gh}=a_g b_h+d_h b_g,\qquad
   c_{gh}=a_h c_g+d_g c_h .
\]
As $b_\tau=c_\tau=0$, both assignments restricted
to $G_K$ become additive and odd in the indicated
quotients, and supply the generators there. The
quotients are Hausdorff since $\mathfrak i$ is
finitely generated and the modules are compact.
The images are pro-$p$ and there is no abelian
pro-$p$ ramification above $l\mid D_K$ since its
residue size in $K$ is $l$. Thus the maps factor
as claimed, and are onto since their images are
closed additive subgroups and the coefficient
action on the quotients is via $\mathbf Z_p$.

Class field theory gives the exact sequence
\begin{equation}\label{eq:ftcmcft}
 0\longrightarrow
 \mathbf Z_p^2/\mathbf Z_p(x,y)
 \xrightarrow{\,(\gamma_p,\phi)\,}
 \mathscr X\longrightarrow A'_K\longrightarrow0 ,
\end{equation}
where $u$ generates the minus part of the
$p$-completion of the $p$-units of $K$,
$x=\lambda_p(u)$, $y=\operatorname{ord}_w(u)$,
and $A'_K=\operatorname{Cl}(K)[p^\infty]/
\langle[w]_p\rangle$ uses the $p$-primary ideal
class. Indeed in the idele description take the
two local multiplicative groups above $p$ modulo
the global $p$-units. The remaining quotient is
the class group with the classes of the two
places removed. On taking pro-$p$ completions and
the minus projector, the first term is supplied
by the local group at $w$ with logarithm and
valuation coordinates, with the relation from
the closed image of the minus $p$-units. Using
the projection of each local generator rescales
both coordinates of that relation by two, a unit.
The global units have order prime to $p$.
The valuation image of the minus $p$-units has
index the order of $[w]_p$ since $[v]=-[w]$ and
two is invertible. Comparing with
$\varrho/\bar\varrho$ gives
\[
    (\# A'_K)y\sim_p h_K,\qquad
     x/y=2\lambda_p(\varrho)/h_K .
\]
The logarithm is nonzero since $\bar\varrho$ is
a unit at $w$ with nontrivial divisor and
$\log_p(\varrho)=-\log_p(\bar\varrho)$.

In particular $\mathscr X$ is finitely generated.
Lifts of its generators generate the two modules
over $A_1$. Indeed their finite span is compact
and every element differs from this span by an
element in $\mathfrak i^r$ times the module for
each $r$, by iteration. These errors tend to
zero coordinatewise. We can take the lifts in
the algebraic spans of the original functions
since the maps from the group onto $\mathscr X$
and then onto the quotients are surjective.
Consequently there is a bilinear pairing
$r:\mathcal B\times\mathcal C\to A_1$ given by
$r(b_g,c_h)=R(g,h)$. The relations on each side
are respected simply by evaluation in the other
variable. Its image generates $\mathfrak j$.

\smallskip\noindent
\emph{An annihilator.}
Choose a presentation of the rank-one
$\mathbf Z_p$-module $\mathscr X$ by $n$ generators
and $n-1$ relation rows, allowing torsion.
Lift the generators to $b_i,c_j$ in the two
modules. Lift each relation to a relation in each
module by correcting its coefficients in
$\mathfrak i$, possible since the lifts generate.
Denote the matrices by $L_b,L_c$. For
$h=\gamma_p,\phi$ take one row representing its
minus image in the same presentation and correct
it modulo $\mathfrak i$ in each module to represent
$b_h,c_h$. Append the rows to $L_b,L_c$ to get
determinants $B_h,C_h$ with last-row cofactors
$u_i,v_j$ respectively. The adjugate identity
gives
\[
    B_h b_i=u_i b_h,\quad C_h c_j=v_j c_h,\qquad
    u_i b_k=u_k b_i,\quad v_j c_l=v_l c_j ,
\]
using appended coordinate rows for the last two.
The empty minor when $n=1$ is one. The images of
$B_h,C_h$ under $\pi$ are identical and give a
presentation determinant of $\mathscr X/(h)$.
By \eqref{eq:ftcmcft} their ideals for
$\gamma_p,\phi$ are respectively generated by
$(\# A'_K)y,(\# A'_K)x$. Thus for
$\Delta_1=B_{\gamma_p} C_\phi+B_\phi C_{\gamma_p}$
one has
\[
     \pi(\Delta_1)\sim_p h_K\lambda_p(\varrho).
\]
Write $r_{ij}=r(b_i,c_j)$ and
$a_\phi-d_\phi=\sum f_{kl}r_{kl}$ over $A_1$.
Then $u_i v_j r_{kl}=u_k v_l r_{ij}$, so
\eqref{eq:ftcmoff} shows that
\[
     \left(\Delta_1-(1-a_{\gamma_p})
                    \sum_{k,l}f_{kl}u_k v_l\right)r_{ij}=0
                   \qquad\text{for all }i,j .
\]
The parenthesis belongs to $A_1$, maps to
$\pi(\Delta_1)$, and equals $\pi(\Delta_1)e_1$
over $\mathbf Q_p$ by \eqref{eq:ftcmann}. This
proves the theorem.
\end{proof}

\subsection{The multiplier at the single point}
\label{sub:ftgross}

Write $\Omega_\infty,\Omega_p$ for the CM periods
$\Omega,c$ of \cite[p.~89]{Gross}, with the same
elliptic curve and differential at all weights.
Use ordinary reduction at $w$ and the periods for
the complex coordinate $dz$ and the formal
multiplicative differential respectively. In this
subsection write $\pi_{\mathbf R}$ for the circle
constant and let $d_K=\varphi(D_K)/2$.

\begin{proposition}\label{prop:ftgross}
There is an integral bounded series $H$ over $\mathcal O_{\mathbf C_p}$ with
values at the crystalline theta weights
\begin{equation}\label{eq:fthc}
  H(Y)=\frac{h_K}{2}\,S_m
     \left(\frac{\pi_{\mathbf R}}{\sqrt{D_K}}\right)^{m-1}
        m!\,L(1,\Theta/\Theta^c)
        \left(\frac{\Omega_p}{\Omega_\infty}\right)^{2m}.
\end{equation}
Here and below complex ratios are transported only
after period normalization. It has the properties
\begin{align}
  H(0)&\sim_p h_K\lambda_p(\varrho)\ne0 ,
                    \label{eq:fthc0}\\
 \frac{H(Y)}{S_m\langle h_m^\circ,h_m^\circ\rangle_{D_K}}
     &=\frac{w_K}{2d_K}\frac{(2\pi_{\mathbf R})^{2m}}
                {D_K^{m/2}}
          \left(\frac{\Omega_p}{\Omega_\infty}\right)^{2m}.
                    \label{eq:ftnormcm}
\end{align}
The second comparison uses the unnormalized integral
over the effective $\Gamma_1(D_K)$ domain.
\end{proposition}

\begin{proof}
Use the convention of \cite[\S0, \S1.1 and
\S2.4]{Gross}. In particular a prime-to-$p$ ideal
acts by arithmetic Frobenius, its norm character
is cyclotomic, and the group of integration is
$G(p^\infty)$, the Galois group over $K$ of the
union of the ray class fields of conductors $p^r$.
Theorem 2.3 on p.~89 there gives an actual measure
with values in the valuation ring of $\mathbf C_p$.
Take
the character on ideals
$(\Theta^c/\Theta)|\cdot|_K$. On an ideal away
from $p$ its argument in the measure is the ratio
$\theta^c/\theta$ on arithmetic Frobenius times
the inverse norm. Thus first twist the integral
measure by the unit-valued inverse norm, then push
it along $g\mapsto\operatorname{pr}_{\Gamma_w}
(g^c g^{-1})$. The group is abelian, and the
projection is defined since the extension at $w$
is unramified away from $p$. Both operations
preserve the ring of integral measures. Multiply the pullback by
$(h_K/w_K)2^{1-m}$, using for $2^{-m}$ the
evaluation of $\theta$ on the inverse principal
part of $2$ at $w$. This makes sense since
$p$ is odd and $m\equiv0\bmod p-1$.
By \cite[Theorem 2.3]{Gross} it is an integral
bounded series. In that theorem the algebraic
part is $a^{-k}(\bar a/a)^d$ with $k=2,d=m-1$.
The finite character is unramified at both places
over $p$. The local term in that theorem is
exactly one by \cite[Lemma (5.2.27), (5.2.28),
p.~272]{Katz78}. Indeed in (5.2.26) there take
$a=1$ and $\mathfrak B=(1)$. The first function
of (5.2.18) is identically one, so its normalized
partial Fourier transform is one on the integral
dual lattice. The second function is one at the
unit $1$. This gives value one at the required
pair, with no extra power of the conductor.
The character's value at $v$ is $B/(pA)$,
and the dual defined using conjugation and
inverse norm has value $B/A$ there. The archimedean
factor apart from the period is
$(2\pi_{\mathbf R}/\sqrt{D_K})^{m-1}m!$.
Conjugating ideals gives the indicated value at
one. This proves \eqref{eq:fthc}.

At the origin the argument is the inverse norm,
dual to the trivial character. With Gross's
$\sqrt{-D_K}/2$ the functional equation in
\cite[Notes to Theorem 2.3]{Gross} identifies their
integrals. Formula (2.4) and the last display on
p.~90 there give
\[
 \frac{8}{w_K}\langle1,\mu_\sigma\rangle=
            \frac4{w_K}(1-p^{-1})\log_p(\bar\varrho).
\]
Using $v_p(\log_p(1+p))=1$ proves
\eqref{eq:fthc0}, including the class number factor.

For the other formula put
$u_n=a_n(h_m^\circ)n^{-m/2}$. The identity of
Euler products
\[
 \sum_{n\ge1}|u_n|^2 n^{-s}=
  \frac{\zeta(s)L(s,\delta)L(s,\Theta/\Theta^c)}
       {\zeta(2s)}
       \prod_{l\mid D_K}(1+l^{-s})^{-1}
\]
follows at split primes from the two reciprocal
unitary roots and at inert primes by summing only
even powers. At a ramified prime the ideal
coefficient has unitary absolute value one in
every degree and the correction removes the
extra factor $1+l^{-s}$. Unfold the weight-zero
Eisenstein series at infinity for $\Gamma_0(D_K)$
against $|h_m^\circ|^2y^{m+1}$. Its residue is the
reciprocal of the volume
$\pi_{\mathbf R}D_K\prod_{l\mid D_K}(1+l^{-1})/3$.
The Mellin term at one is $m!/(4\pi_{\mathbf R})^{m+1}$.
Using $\zeta(2)=\pi_{\mathbf R}^2/6$ and
$L(1,\delta)=2\pi_{\mathbf R}h_K/(w_K\sqrt{D_K})$,
and multiplying by the effective index $d_K$, gives
\[
 \langle h_m^\circ,h_m^\circ\rangle_{D_K}=
 d_K\frac{\sqrt{D_K}\, h_K}{w_K}
   \frac{m!}{2^{2m}\pi_{\mathbf R}^{m+1}}
                   L(1,\Theta/\Theta^c).
\]
Substitute into \eqref{eq:fthc}. In particular
the volume factor $1/3$ and the factor $6$
from the reciprocal zeta value have product $2$,
a unit even at three. Also
the possibly nonunit factors $1+l^{-1}$ and
the class number have cancelled prior to the
$p$-adic comparison.
\end{proof}

\begin{corollary}\label{cor:ftcmperiod}
Take the cuspidal algebra extended to the CM
weight ring of \S\ref{sec:ktfamily}, allowing
unramified period coefficients. Let $s$ be
the value at $e_h$ of any integral linear
functional on this algebra over that ring.
Then $s$ is regular on a small disc about zero
and
\[
                      H(0)s(0)\in\mathcal O_{\mathbf C_p}.
\]
This applies in particular to the normalized
theta projection of an integral ordinary cusp
family in the Fourier duality.
\end{corollary}

\begin{proof}
In the completed localization at $Y=0$ lift the
idempotent $e_1$ of the weight-one fibre, extended
by zero on the other residual factors. The summand
has rank one over the complete local ring by
simplicity of the special factor. The CM section
identifies that summand with the base, so the
lift agrees with $e_h$ generically. In a finite
free basis the coordinates of $e_h$ are rational
functions of bounded series without a pole at
zero. They are analytic near zero by cancellation
of initial powers of $Y$. The specialization of
$s$ is evaluation of an integral functional at
$e_1$ after coefficient extension. Apply
Theorem~\ref{th:ftcm} and \eqref{eq:fthc0}.
\end{proof}

\section{Compact periods and stabilization at a split prime}
\label{sec:ktcm}

Let $-D$ be an odd fundamental discriminant, $D>4$,
$K=\mathbf Q(\sqrt{-D})$, $\delta=\epsilon_K$.
Let $p$ be odd and split in $K$ with $p\nmid D\varphi(D)$.
Use tame level $D$, tame character $\delta$, and the
weight component of $[z]$ equal to $z^{-1}$ on $\mu_{p-1}$.
It is nontrivial also at $3$. Write $\mathbb T$ for
the corresponding cuspidal ordinary algebra localized at
the residual system of the canonical CM family, and use
the same factor on the compact tower $H$ and its two
steps. We use componentwise Fourier duality as in
Corollary~\ref{cor:kafourier}. The localization is a
direct factor over the complete weight ring $\mathscr W$.

Set $\kappa_{\rm wt}(g)=c[c]$ with $c=\chi_{\rm cyc}(g)$.
Since $\delta(p)=1$, the tame factor in \eqref{eq:kagalois}
is trivial at $G_{\mathbf Q_p}$. Thus the perfect pairing
$\mathcal C$ identifies $F^+H(\kappa_{\rm wt}^{-1})$
on this group with the $\mathscr W$-linear dual of $M=F^-H$.
In particular the two are unramified, with arithmetic
Frobenius $(U')^{-1}$ and $U'$ by Hecke self-adjointness.
The pairing restricts perfectly to this local factor
because every Hecke idempotent is self-adjoint.
Lemma~\ref{lem:ktlang} and Theorem~\ref{th:kttwo} give
isomorphisms
\begin{equation}\label{eq:ktcmdual}
 \begin{split}
 \mathcal W^+:\ D(F^+H(\kappa_{\rm wt}^{-1}))
       &\ \simeq\ \mathbb T,\\
 \Phi:\ D(M)&\ \simeq\
         \operatorname{Hom}_{\mathscr W}(\mathbb T,\mathscr W).
 \end{split}
\end{equation}
The first map is the dual of the inverse of the second,
using $\mathcal C$ with the positive argument first.
Both use the same Tate bases. Choose the convention for
cup with a holomorphic differential to be evaluation in
this order. If the opposite pairing order is used for
this linear form, multiply the first map by the corresponding
fixed sign. Indeed the coefficient degree is always odd
at the points used here. With the symmetric tensor
identified with the symmetric quotient over the field,
the coefficient evaluation on pure powers is the $k$-th
power of the alternating pairing. This follows by
restricting the tensor product to the invariant tensors
in the first variable, so that it factors through the
coinvariants in the other. It also proves compatibility
with the duality for the ordinary differential, without
a factorial.

Let $\mathscr A=\mathcal O[[Y]]$ carry the CM eigenvalue
map $\lambda:\mathbb T\to\mathscr A$ and the weight map
$\mathscr W\to\mathscr A$. Use the family given by the ideal
expansion with the ideals divisible by $w\mid p$ omitted.
At the classical points in question the newform $h=h_m$
has weight $m+1$, character $\delta$, level $D$ and is
ordinary and unramified at $p$ before stabilization.
We take $m\ge4$ divisible by $p-1$. Write $k=m-1$ and
$A,B$ for the unit and nonunit roots, $AB=p^m$.
Use the Galois convention in which the positive line
at $w$ is the ramified inducing character. The newform
has real coefficients since conjugation of its ideal
character agrees with passing to the conjugate ideal.
This follows from its norm relation and purity. In
particular $h^*=h$. Write
\[
 \lambda_D=\lambda_D(h),\quad W_D\omega_h=\lambda_D\omega_{h^*},
 \qquad S_h=(1-B/A)(1-B/(pA)).
\]
Let $\eta_h^A$ be the Frobenius $A$-vector in cohomological
de Rham realization normalized to pair to one with
$\omega_{h^*}$ in the opposite realization, after removing
the Tate factors. Thus its functional evaluates to one
on the projection of this differential onto the dual
unramified quotient. The normalization is well defined:
on the ordinary system the positive line of the dual
has the other crystalline root after dualization,
the $A$-line pairs perfectly with the $A^{-1}$-quotient,
and the holomorphic differential projects isomorphically
as in \eqref{eq:kthcomp} or by the two weights at good
level. The distinct slopes give the two eigenlines.

At the intermediate level $\Gamma_1(D)\cap\Gamma_0(p)$
write $i_1,i_2$ for the pullbacks from tame level by
forgetting the subgroup and by quotient, with the fibre
isogeny included, and use $\vee$ for geometric adjoint
trace. Write $j$ for pullback from this intermediate
level to $\Gamma_1(Dp)$. Put
\[
     P_A^*=i_1-\frac{B}{p^{k+1}}i_2,\qquad
     P_{A*}=i_1^\vee-\frac{B}{p^{k+1}}i_2^\vee .
\]
Accordingly the two functionals at generator level are
given by pairing with
\begin{equation}\label{eq:ktcmtests}
                j P_A^*\omega_h,\qquad
             \frac{j P_A^*\eta_h^A}{\lambda_D S_h}
\end{equation}
on the positive line with twist removed and the
unramified quotient, respectively. In the second pairing
use the holomorphic lift of the quotient. Equivalently
push the vector by $P_{A*}j^\vee$ first and evaluate
$\omega_h$ and $\eta_h^A/(\lambda_D S_h)$ at good level.
Call these functionals $\mathfrak w_h,\mathfrak n_h$.
All the ordinary eigenprojections in this paragraph
are over a field.

\begin{proposition}\label{prop:ktcmtests}
At the indicated classical points the evaluation of
$\mathcal W^+$ on the CM system is $\mathfrak w_h$.
The coefficient on the normalized stabilized CM line
of the image by $\Phi$ is $\mathfrak n_h$. Here both
arguments are specialized by the moment to level $Dp$,
including projection to the trivial $p$-diamond and the
corresponding Hecke system. The assertions use full
trace from generator level.
\end{proposition}

\begin{proof}
Write $g=h_A$ for the normalized ordinary stabilization.
Since $i_2$ acts by $p^{k+1}V_p$ on the holomorphic
differentials, its differential is
$\omega_g=jP_A^*\omega_h$. In the Fourier dual, pairing
a functional corresponding to the normalized form $g$
against $T$ gives the eigenvalue of $T$. Take the image
of this functional by $\Phi_w^{-1}$,
$w=\mathcal I^k$. In the pairing of Theorem~\ref{th:kacup}
choose the holomorphic lift of this argument at level $Dp$.
This choice is permitted because the positive part is
isotropic, also after de Rham comparison. More explicitly,
one twists away the weight in the first argument, and
at the second argument one lifts the quotient in
$D_{\rm dR}$ before making the twisted cup product.
Base change of the pairing, the trace and the moment
isomorphism give the finite twisted cup with factor $d_1$.
By Theorem~\ref{th:kthigh} the differential in this
second slot after $d_1 W_1^{-1}U'$ is exactly $\omega_g$.
Here $W_1$ denotes the full Fricke at $Dp$. This proves
the assertion for $\mathcal W^+$. In particular no
choice of an integral Hecke projector to the CM line
enters this argument.

For the second assertion evaluate first at the holomorphic
vector
\[
                       W_{Dp}\omega_g .
\]
It spans the required transposed ordinary holomorphic
line by Fricke conjugation. Its quotient image under
\eqref{eq:kthcomp} maps by $\Phi_w$ to $d_1 A g$, with
$d_1=p-1$. We calculate its pairing in
\eqref{eq:ktcmtests} directly.

The map forgetting the generator has degree $p-1$, so
$j^\vee j=p-1$. Full Fricke on the trivial $p$-diamond
commutes with this pullback, using its descended action
on the subgroup curve. Any harmless change in the generator
is invisible there. In the chosen analytic coordinates
the two identities on the required differentials are
\[
 W_{Dp} j i_1=j i_2 W_D,\qquad
 W_{Dp} j i_2=p^k j i_1 W_D .
\]
Indeed substitute $f(\tau)$ and $p^{k+1} f(p\tau)$
in the full cohomological Fricke formula. On
$\omega_{h^*}$ the matrix of $i_s^\vee i_t$ is
\[
             \begin{pmatrix} p+1&a_p(h)\\
                           a_p(h)&p^k(p+1)\end{pmatrix}.
\]
For the diagonal terms use the degree $p+1$ of the
subgroup maps and the composition of a $p$-isogeny
with its dual. For the off-diagonal terms the two
correspondences are the two transpose Hecke operators
at $p$ by their moduli description. They have equal
eigenvalues here since $\delta(p)=1$. Consequently
with $b=B/p^{k+1}=1/A$ and $a_p(h)=A+B$ one gets
\begin{align*}
   P_{A*}j^\vee W_{Dp}\omega_g
      &=(p-1)\lambda_D\big(a_p(h)-2bp^k(p+1)
                                  +b^2p^k a_p(h)\big)\omega_{h^*}\\
      &=(p-1)\lambda_D A\,S_h\,\omega_{h^*}.
\end{align*}
The vector of the second test thus returns $(p-1)A$,
exactly the earlier coefficient. By linearity this proves
the claim on the line. On complementary systems the tests
are interpreted after Hecke projection, equivalently by
the adjoint eigenfunctional. The same formulas on vectors
transferred to subgroup level use $j^\vee$ on the vector,
not inverse pullback. This accounts for the entire factor
$p-1$.
\end{proof}

Let $e_h$ now denote the generic CM idempotent in the
cuspidal algebra over $\operatorname{Frac}\mathscr A$.
Let $L\ne0$ clear it in the finite free order, so that
at points under consideration with $L(Y)\ne0$ this
is the normalized projector. Let
$\widetilde{\mathscr A}=\widetilde{\mathcal O}[[Y]]$
allow completed unramified coefficients. Take a generator
$a$ of $F^+H$ over $\mathbb T$, with the same vector
used in both comparisons, and let $\tau$ be complex
conjugation. Choose invertible unramified period factors
$q_w,q_v$ for the positive term with weight removed and
the unramified quotient, respectively, acting through
$\mathbb T$ before passing to its CM system. Such factors
exist even when $U'\equiv1$ at the maximal ideal: apply
the lifting proof of Lemma~\ref{lem:ktlang} for a rank-one
module over the finite local algebra with Frobenius
$(U')^{-1}$ or $U'$. For a nontrivial finite residue
extension the reduction tensor with
$\overline{\mathbf F}_p$ is a product permuted transitively
by Frobenius. Solve on one factor for the corresponding
power of Frobenius and then on the others successively.
The same argument applies to the additive lifting equation.
This gives units, and the factor on the quotient acts on
the whole module since its Frobenius is the scalar $U'$
over the algebra. Existence of $a$ follows from
\cite[Theorem~4.1]{BSTW}. Any prescribed such frames,
including ones from an unramified resolvent, may be used.

\begin{corollary}\label{cor:ktcmcolumn}
There exist a unit $u_+$ and a fixed integral cuspidal Fourier
functional $\mathcal F_c$ over $\widetilde{\mathscr A}$ such
that, with $s=\mathcal F_c(e_h)$, at every indicated classical
point off $L=0$,
\[
 \mathfrak w_h(q_w a_w)=u_+(\theta),\qquad
 \mathfrak n_h(q_v\operatorname{pr}^-\tau a_w)=s(\theta),
 \qquad Ls\in\widetilde{\mathscr A}.
\]
Here $a_w$ is the image on the positive line, and one
takes $\tau$ on the specialized global vector before
introducing local periods. Moreover $\lambda_D(h_m)^2$
on these points is the value of a power series unit.
\end{corollary}

\begin{proof}
In the unramified frames $q_w a$ generates the positive
period module over $\mathbb T$, since dividing by $q_w$
leaves precisely the invariant scalar coefficients. Apply
the first map in \eqref{eq:ktcmdual} and the CM eigenvalue
map to obtain a unit. The vector
$q_v\operatorname{pr}^-(\tau a)$ belongs to the integral
period module of the compact quotient. Apply $\Phi$,
extend by zero on complementary factors and extend scalars
to get the stated functional. Generically its projection
is $\mathcal F_c(e_h)$ times the normalized CM family:
indeed $T e_h=\lambda(T)e_h$ and the first Fourier
coefficient is one. The same holds on specializations
off $L=0$. Proposition~\ref{prop:ktcmtests} gives both
equalities, and integrality of $L e_h$ gives that of $Ls$.
At these points the two inducing characters are distinct
since their inertia weights differ, so the conjugate of
the nonzero first vector generates the other inducing
line. The common moment, Hecke projection and stabilization
pushforwards on these vectors are Galois equivariant.
Only after passage to the field has this description of
the two lines been used. Finally the square of Fricke at
$D$ on $\omega_h$ is $(-D)^k$ and $h^*=h$. Thus the
square is obtained from $[-D]$ by the weight map and
is a unit.
\end{proof}

In particular Corollary~\ref{cor:ftcmperiod} applies to
the very functional of Corollary~\ref{cor:ktcmcolumn}.
Thus $s$ is regular near zero and $|H(0)s(0)|\le1$.
This uses neither an equality of congruence ideals of
the open and compact curves nor an integral induction
isomorphism for a specialized CM quotient.

\proofpart{VII}{The two Rankin orders and the central comparison}
The strict condition is at $v$. The analytic family uses
the other place $w$ for the weight. We retain the ramified
sign in Proposition~\ref{prop:ftendpoint}. Its proof uses
only the classical Fourier identities from
\S\S\ref{sec:krclass}--\ref{sec:krprimitive}, which are
proved without the interpolation theorem. Central
comparison uses the opposite order of the two inputs.
The regularity assertions in this part do not yet identify
the two projections with one class.

\section{Reflection with common tame support}
\label{sec:ftdual}

Let $T$ be a finite free $\mathcal O$-lattice for
$G_{\mathbf Q,S}$ and $T^\dagger=T^\vee(1)$.
Use the split imaginary quadratic field and group
ring $A$ of \S\ref{sec:ftlocal}. Let $\Sigma$ be
the finite rational primes in the support other
than $p$. Over $K$ write
\[
 T_A=T\otimes_{\mathcal O} A([\Psi_K]^{-1}),\qquad
 C_v^\Sigma(T)=\operatorname{fib}\big(
 R\Gamma(G_{K,S},T_A)\longrightarrow R\Gamma(K_v,T_A)\big)
\]
and let $\Delta_v^\Sigma(T)$ be the determinant of
the square differential in Proposition~\ref{prop:ftsquare}.
It generates the zeroth Fitting ideal there, and
can be zero. For a place $u\mid\Sigma$ use arithmetic
Frobenius $\Phi_u$ and put
\begin{align}
 E_u(T)&=\det\left(
   1-\frac{\Phi_u}{\mathrm Nu}[\Psi_K(\Phi_u)]^{-1}
            \ \middle|\ (T_{I_u})_{\rm tf}\otimes A\right),
                 \label{eq:fttame}\\
 E_\Sigma(T)&=\prod_{u\mid\Sigma}E_u(T).\notag
\end{align}
Here coinvariants are taken before passage to the
torsion-free quotient over $\mathcal O$.
Let $\iota$ invert group elements and let
$\jmath=\iota c$ with $c$ acting by conjugation.
Thus $\jmath$ inverts $1+X$ and fixes $Y$.

\begin{proposition}\label{prop:ftdual}
The two determinants for $T,T^\dagger$ vanish
simultaneously, and
\begin{equation}\label{eq:ftdual}
 \big(\jmath\Delta_v^\Sigma(T)\,E_\Sigma(T^\dagger)\big)
       =\big(\Delta_v^\Sigma(T^\dagger)\,
                                    \jmath E_\Sigma(T)\big).
\end{equation}
This is an equality of integral ideals, including
at the coefficient prime. Adding a rational prime
outside $S$ to the tame support multiplies
$\Delta_v^\Sigma(T)$ up to a unit by the product
of \eqref{eq:fttame} over the new places.
\end{proposition}

\begin{proof}
Put $P_u(T)=R\Gamma(K_u,T_A)$ and
$g_u=[\Psi_K(\Phi_u)]$. The projection of $g_u$
to the cyclotomic direction has infinite order
since $\mathrm Nu>1$ is prime to $p$.
Consequently a nonzero polynomial in $g_u$
over the coefficient field is nonzero in the
fraction field of $A$. The same holds over the
residue field with the reduced group ring, as
can be seen on the cyclotomic quotient. In
particular all the factors in \eqref{eq:fttame}
are nonzero.

For a generically acyclic perfect complex use
$\partial$ for the alternating length divisor,
with degree two counted positively. We claim
\begin{equation}\label{eq:ftlocaldiv}
          \partial P_u(T)=
                \operatorname{div}\big(E_u(T)/
                                           \iota E_u(T^\dagger)\big).
\end{equation}
For inertia the degree-zero and degree-one
cohomologies with compact coefficients are
$T^{I_u}\otimes A$ and $T_{I_u}(-1)\otimes A$
with the inverse universal action on Frobenius.
Indeed the kernel of the tame $p$-quotient of
inertia is pro-prime-to-$p$. Its invariants and
coinvariants agree by averaging at finite levels.
The remaining group $\mathbf Z_p(1)$ contributes
the coinvariants with the indicated twist, and
higher degrees vanish. These descriptions pass
to the compact limit by finiteness for finite
coefficients. On each free part, Frobenius minus
one is injective by the observation about $g_u$.
On the $\mathcal O$-torsion of the degree-one
term use its filtration by powers of $\varpi$.
On every successive quotient the same argument
over the residue field gives injectivity, and the
cokernel vanishes at all height-one primes of
$A$, including $(\varpi)$.

Inflation--restriction now gives zero degree zero,
degree two of divisor $\operatorname{div}(E_u(T))$
and degree one of divisor
\[
       \operatorname{div}\det(1-\Phi_u g_u^{-1}
                                   \mid T^{I_u}\otimes A).
\]
Over the coefficient field the dual of
$T^{I_u}$ identifies with
$(T^\dagger)_{I_u}(-1)$ after scalar extension.
Replacing the first matrix $\Phi_u g_u^{-1}$
by its inverse and transposing changes the
determinant of one minus the matrix by a unit,
since that matrix preserves its lattice.
This gives \eqref{eq:ftlocaldiv}.

Let $C_w^!(T^\dagger)$ impose the zero local
condition at $w$ and at every $u\mid\Sigma$.
Poitou--Tate and local Tate duality give
\[
 C_w^!(T^\dagger)\simeq
     R\operatorname{Hom}_A
        \big((C_v^\Sigma(T))^\iota,A\big)[-3].
\]
Indeed the two universal actions in the pairing
are inverse after the indicated change of scalars.
Dualizing the fibre at $v$ restores the full local
term at $v$ to compact support, leaving the other
finite places strict. Modified archimedean
cochains are acyclic here. Equivalently the cup
product morphism of perfect complexes becomes
the finite coefficient duality isomorphism on
derived reduction at the maximal ideal, hence
is an isomorphism by derived Nakayama.
Since the $P_u$ are generically acyclic, this
proves simultaneous vanishing after conjugation,
which interchanges the two $p$-places because
$T^\dagger$ extends to $\mathbf Q$.

Suppose now the determinants are nonzero.
Duality negates the alternating length divisor
over each height-one discrete valuation ring,
by $\operatorname{Ext}^1$ on torsion modules,
and the shift by $-3$ negates it again. Thus
\[
 \operatorname{div}(\iota\Delta_v^\Sigma(T))=
   \operatorname{div}(\Delta_w^\Sigma(T^\dagger))
                -\sum_{u\mid\Sigma}\partial P_u(T^\dagger).
\]
Apply \eqref{eq:ftlocaldiv} and conjugate.
Conjugation permutes the tame factors. The
result is \eqref{eq:ftdual} since the regular
local ring $A$ is factorial.

For an added unramified place the cone for
enlarging support is the singular local complex.
By the usual localization triangle it is
$R\Gamma(k_u,T_A(-1))[-1]$ with $k_u$ the
residue field. This description follows as
well by taking the quotient by unramified
cochains in the inertia calculation above.
It is generically acyclic, and its only
cohomology is the degree-two cokernel giving
\eqref{eq:fttame}. The condition at $v$ is
unchanged, so the same triangle applies to
the strict fibres. This proves the support
assertion, also for zero determinants.
\end{proof}

\subsection{Reflection using just two ramified endpoints}
\label{sub:ftreflection}

The functional
equation may be used separately at each weight, with
an arbitrary nonzero comparison constant for that
weight. This is useful when the form is ramified at
$p$ or has nontrivial central character.

Let $\pi$ be the unitary representation of a
weight-two newform, allowing finite order twists.
Let $\Theta$ be unramified at finite places of $K$
of type $(-m,0)$ in the order $(w,v)$, with
$m>4$ even and divisible by $p-1$. Assume
$\Theta|_{\mathbf A_{\mathbf Q}^\times}
=|\cdot|_{\mathbf Q}^{-m}$ and put
$\mathcal U=\Theta|\cdot|_K^{m/2}$.
Then $\mathcal U^c=\mathcal U^{-1}$.
Write $\theta$ for the inverse of the geometric
avatar of $\Theta$ and suppose that it factors
through $\Gamma_K$. Thus
$\theta\theta^c=\Psi^m$. Let $\psi$ vary over
finite characters of $\Gamma$, also pulled back
by $\Psi$. Put
\begin{align*}
 x&=\theta^{-1}\Psi^{m-1}\psi,\qquad
          x^\dagger=(x^c)^{-1}=\theta^{-1}\Psi\psi^{-1},\\
 \nu&=\omega^{1+e}\psi,\qquad
 \Pi=\pi_K\otimes\mathcal U\widetilde\nu,\qquad
 \Pi^\dagger=(\pi^\vee)_K\otimes\mathcal U\widetilde\nu^{-1},
                 \qquad r=(m-1)/2 .
\end{align*}
Here $\widetilde\nu$ is the Hecke character with
unit character $\nu$ at $p$, value one on $p$
there, pulled back to $K$ by the norm. Its ideal
values away from $p$ are $\nu(\mathrm N\mathfrak a)^{-1}$.
In particular $\Pi^\dagger=(\Pi^\vee)^c$.
Use the local gamma factors for the trace of a
fixed global additive character unramified at $p$.
The two normalized endpoints are
\begin{equation}\label{eq:ftend}
 \mathcal R_+(\psi)=
         \frac{L_f(r,\Pi)}{\gamma(r,\Pi_v)},\qquad
 \mathcal R_-(\psi^{-1})=
         \frac{L_f(1-r,\Pi^\dagger)}
                      {\gamma(1-r,\Pi^\dagger_v)} .
\end{equation}
Only ratios at two sufficiently ramified characters
will be used, so periods and gamma factors at infinity
are kept separate from these definitions.

\begin{lemma}\label{lem:ftend}
There are a constant $c_m\ne0$ independent of
$\psi$ and $b_m\in\mathbf Z_p$ such that
\[
     \mathcal R_+(\psi)
       =c_m\,\psi(\gamma)^{b_m}\mathcal R_-(\psi^{-1})
\]
for every sufficiently ramified $\psi$. The endpoints
are nonzero.
\end{lemma}

\begin{proof}
At both $p$-places the two local $L$-factors and
their duals are one for high ramification by
triviality of the fixed Weil inertia on a sufficiently
deep subgroup. This applies also to special
representations. The complete functional equation
of the standard $L$-function over $K$, followed
by conjugation, relates the two finite values.
At the complex place the angular absolute exponents
are $m+1,m-1$. The two complex gamma arguments
are $m,m-1$ on the first side and $2,1$ on the
second. Hence the archimedean contribution is
finite, nonzero and independent of $\psi$. The
upper finite value is nonzero by absolute
convergence, and so is the lower one by this
functional equation.

At each finite place away from $p$ the varying
character is unramified. The local epsilon factor
changes by this character on a fixed power of a
uniformizer, by the unramified twist formula.
Only finitely many powers are nonzero, including
any contribution of the different. Their product
is a fixed nonzero scalar times $\psi(\gamma)^{b_m}$.
At $p$ the epsilon factors in the global equation
are $\gamma(r,\Pi_v)\gamma(r,\Pi_w)$.
The first cancels the denominator in $\mathcal R_+$.
In the ratio of the two endpoints there remains
\[
       \gamma(r,\Pi_w)\gamma(1-r,\Pi_w^\vee)
                                   =\omega_{\Pi_w}(-1)
\]
by the local functional equation, identifying the
additive characters by conjugation. This is
constant in $\psi$. This proves the assertion.
\end{proof}

In the notation of \S\ref{sec:ftgerm} take
$m=m_j$, $\psi=\psi_\zeta^N$ with
$\psi_\zeta(\gamma)=\zeta$, and take $\theta$
on the sheet for which $x$ has coordinates
$(X_j(\zeta),y_j)$. Such a choice can be made by
taking $\theta$ on $g$ with $g^N=(u,v')$ in the
order $(w,v)$ to be $u^{m/N}$. It has the required
local powers and rational restriction, and removing
the avatar powers as in Proposition~\ref{prop:ftkatz}
gives the required algebraic character. In particular
$\theta$ on the plus generator is $\gamma^{m/2}$
and on the minus generator is
$\gamma^{-m/(2r_0)}$. The reflected character
has coordinates $(X_j(\zeta^\dagger_j),y_j)$.
In general $\zeta^\dagger_j$ itself is not torsion.

\begin{proposition}\label{prop:ftreflect}
Let $F^\Sigma,F^{\Sigma,\dagger}$ be nonzero
bounded analytic series in $X,Y$ with the indicated
common tame deletions. Put $E=E_\Sigma(T)$ and
$E'=E_\Sigma(T^\dagger)$ in the notation of
\eqref{eq:fttame}. Require that at each sufficiently
large $m_j$ the following interpolation holds at
all sufficiently high conductors.
\begin{enumerate}
\item After division by $E$ the values of
$F^\Sigma$ at $x$ agree with the upper endpoint
in \eqref{eq:ftend} up to a fixed nonzero factor
at that weight, a power of $\zeta$ and the values
of a bounded analytic unit on the disc.
\item After division by $E'$ the values of
$F^{\Sigma,\dagger}$ at $x^\dagger$ agree in the
same sense with the lower endpoint. The bounded
unit here may be taken in the reflected coordinate.
\end{enumerate}
Agreement means that the quotients at any two
permitted characters, after the indicated power
and unit are removed, equal the embedded algebraic
ratios of the complex values. One may exclude
zeros of finitely many nonzero bounded series
in the $\zeta$ coordinate. Suppose the two
specialized $F$ series and the Euler products are
nonzero series for all large $j$. Then
\begin{equation}\label{eq:ftqref}
 \frac{(\Delta_v^\Sigma(T))_j}{F^\Sigma_j}(z)
     =u_j^{\rm ref}(z)
        \frac{(\Delta_v^\Sigma(T^\dagger))_j}
             {F^{\Sigma,\dagger}_j}(z^\dagger_j)
\end{equation}
for an invertible bounded analytic function with
bounded inverse, possibly depending on $j$.
\end{proposition}

\begin{proof}
Work with one weight. By Lemma~\ref{lem:ftend}
divide the comparison at a variable character by
that at one permitted character. The factor $c_m$
cancels before applying the algebraic comparison.
The remaining phase is a $\mathbf Z_p$-power
of $\zeta$, since $\psi(\gamma)=\zeta^N$.
Such a power extends as a bounded unit $z^b$.
Thus, with $R$ denoting composition with
$z^\dagger_j$, we have
\[
      F^\Sigma_j R(E'_j)
             =u\, R(F^{\Sigma,\dagger}_j) E_j
\]
on the high characters with $u$ an invertible
bounded analytic function with bounded inverse.
Existence of permitted characters and equality as
series follow from Lemma~\ref{lem:ftnorm} by
multiplying through the exclusions. The reflection
is an analytic automorphism, so nonzero series
remain nonzero. By Proposition~\ref{prop:ftdual}
the same equation holds with the two $F$'s replaced
by the two corresponding $\Delta$'s and another
unit. Cancel the common Euler factors in the
meromorphic field to obtain \eqref{eq:ftqref}.
The case of two zero determinants is immediate.
\end{proof}

There is no assertion of a uniform norm bound for
$u_j^{\rm ref}$ here. In particular the lower
endpoint need not have an integral comparison of
periods with the upper one.

\subsection{The two endpoint periods}
\label{sub:ftendpoint}

We give the interpolation check in
Proposition~\ref{prop:ftreflect}. Let $p$ be odd, $-D_K$ odd fundamental and $D_K>4$.
We use the classical Fourier and Petersson conventions of
\cite{Loe}. We give our own verification of the ramified
constant including the sign, using the elementary first
projection and lattice identities proved independently in
\S\S\ref{sec:krclass}--\ref{sec:krprimitive} below.
These computations require no interpolation.

Take a weight-two normalized newform $G$ of exact
tame level $M$, of character $\chi_N\omega^{2a+d_0}$
on integers, with $\chi_N$ of conductor prime to $p$.
Allow good level at $p$ with a choice of stabilization
or conductor exponent one at $p$ with nonzero
$U_p$-eigenvalue. Use $G$ also for the chosen vector.
In the good and special cases $2a+d_0\equiv0\bmod p-1$.
Suppose the sole common prime of $M$ and the
absolute discriminant $D_K$ of $K$ is $q$, with
$G$ an unramified twist of Steinberg there. The
case of no common prime works too.

Take the unitary $\pi=\pi_G\otimes\widetilde{\omega^a}$
with the convention on ideal values above. Set
\[
 T=T_{G,\rm ar}\omega^{-a-e},\qquad
 (G',a',d'_0,e')=(G^c,a+d_0,-d_0,-e)
\]
where $G^c$ reverses just the tame character as in
\cite[Definition 2.4 and the following paragraph]{Loe}.
In particular its tame character is $\chi_N^{-1}$.
Away from the conductors, twisting $G$ by the
character with ideal values $\chi_N^{-1}$ gives
the eigenvalues of $G^c$. The central character
of $\pi_G$ has ideal values $\chi_N\omega^{2a+d_0}$.
Thus $\pi_{G'}\otimes\widetilde{\omega^{a'}}=\pi^\vee$
by multiplicity one. The determinant of the arithmetic
representation is $\epsilon\chi_N\omega^{2a+d_0}$,
with $\epsilon$ cyclotomic and the characters on
integers now evaluated at arithmetic Frobenius.
Thus $T^\dagger$ realizes the corresponding primed
representation. Use the dual lattice there.

Let $h_m$ be the ordinary stabilization of the
theta series $h_m^\circ$ of $\Theta$, with roots
$A=\Theta_v(p)$ and $B=\Theta_w(p)=p^m/A$.
Indeed the ideal coefficient at $v$ is a unit by
the avatar formula. This is a primitive cuspidal
theta series before stabilization, of level $D_K$
and character $\epsilon_K$, since $m>0$ and the
finite conductor of $\Theta$ is trivial.
The roots are distinct and $A$ is the unit root.
The dual stabilization in Definition 2.7 of
\cite{Loe} is $h_m$ itself, by the zero coefficients
at inert primes, triviality of $\epsilon_K$ at split
primes and the choice of the same root at $p$.

For $j=m$ or $2$ put
\begin{align*}
 r_j&=j-(m+1)/2,\qquad
 x_j=\theta^{-1}\Psi^{j-1}\psi,\qquad
 \nu_j=\omega^{1+e-j}\psi,\qquad
 \Pi_j=\pi_K\otimes\mathcal U\widetilde{\nu_j},\\
 \chi&=\nu_j\omega^a,\qquad
 \chi'=\nu_j\omega^{-a-d_0},\qquad
 S_m=(1-B/A)(1-B/(pA)).
\end{align*}
Here $j$ is the Rankin index, not the index of the
sequence of weights. At sufficiently high conductor
both finite characters $\chi,\chi'$ have the same
conductor $Q=p^n$. Define
\[
 P_{m,j}=
 \frac{(j-1)!(j-2)!\,i^{m-1}}
 {S_m\,\pi_{\mathbf R}^{\,2j-1}2^{2j+m-1}
            \langle h_m^\circ,h_m^\circ\rangle_{D_K}},
 \qquad \pi_{\mathbf R}=\arccos(-1)
\]
using the Petersson convention of \cite{Loe}.

\begin{proposition}\label{prop:ftendpoint}
For the functional of \cite[Definition 2.8]{Loe},
with tame level $M_*=\operatorname{lcm}(M,D_K)$, one has
\begin{align}
 I(h_m,G,j+\chi)
   &= \chi'(-1)\,P_{m,j}\,\mathfrak g(\chi)\mathfrak g(\chi')
     \left(\frac{p^{2j-3}}{A^2\chi_N(p)}\right)^n
                          L_f(r_j,\Pi_j) .\label{eq:ftendloe}
\end{align}
Here $\mathfrak g$ uses the positive additive sign.
The finite multiplier in front of $L_f$, apart from
$P_{m,j}$, is $\gamma(r_j,\Pi_{j,v})^{-1}$ up to
a fixed root of unity and evaluation of $\psi$ at a
fixed principal unit. Also $E_\Sigma(T)(x_j)$ is
exactly the polynomial deleting the factors over
$\Sigma$ in this finite $L$-value. All assertions
hold on the primed side.
\end{proposition}

\begin{proof}
Use the Fourier series of \cite[Lemma~2.6]{Loe} and
the projection and unfolding calculations of
\S\S\ref{sec:krclass}--\ref{sec:krprimitive}.
Write $N=M_*$, $K_1=m+1$, $\ell=m-1$,
$\rho=\omega^{2a+d_0}$,
$u=j-m$, $a_1=j-2$, $b_1=m-j$ and $D_1=\rho\chi^{-2}$.
Thus $a_1b_1=0$ and $\chi,\chi'=\chi/\rho,D_1$
are primitive of conductor $Q$ ($p$ odd, $n\ge2$).
The tame prefactor is $N^{m+1-2j}D_1(N)$.
Use $\widetilde E_{D_1}(z,u)$ of Lemma~\ref{lem:rpfricke};
its coefficients at $j=2$ are \eqref{eq:rpcoeff},
and at $j=m$ the same Mellin calculation at $u=0$
interchanges the two powers (negative and $c\ne0$
constant modes vanish since $\ell>2$). At index $cd$
the coefficient before twisting is proportional to
\[
 D_1(c)c^{b_1}d^{a_1}
 (\zeta_N^d+(-1)^\ell D_1(-1)\zeta_N^{-d}).
\]
The twist by $\chi'$ gives exactly the factors
$\chi(c)^{-1}\chi'(d)$ of Loeffler's product.
Transfer this twist to $G$ by \eqref{eq:rppull},
giving $\chi'(-1)$ (the indices are negatives modulo
$Q$ in the first projection, and both vanish on
multiples of $p$). Formula \eqref{eq:rpfirst}(a)
for the first newform $h_m^\circ$ gives
$Q^{m-1}A^{-2n}/(S_m\langle h_m^\circ,h_m^\circ\rangle)$.

The Fricke transform of the Eisenstein series by
\eqref{eq:rpw} contributes
$Q^{m+1-2j}D_1(-1)$ and the labels $1/N+x/Q^2$.
For the second slot the matrix identity
\eqref{eq:rph}, with $t\equiv-b^{-1}\bmod Q$,
contributes $\chi_N(Q)\rho(-t)$ on $G$.
Consequently finite Fourier inversion gives
\[
 (G\otimes\chi')|W=\chi_N(Q)\rho(-1)
 \frac{\mathfrak g(\chi)\mathfrak g(\chi')}{Q}
                              (G\otimes\chi^{-1}).
\]
The diamond calculation \eqref{eq:rpdiamond} gives
$\chi_N(Q)^{-2}D_1(N)^{-1}D_1(x)^{-1}$;
the labels cancel the index $\varphi(Q^2)$, leaving
the primitive label. The two signs $D_1(-1),\rho(-1)$
cancel, not the earlier twist-transfer sign.

Finally use the same primitive unfolding of
Lemma~\ref{lem:rpunfold} (Kato's Proposition~7.1 and
\S7.2, second form now of weight two).
For the normalizer there,
\[
 C_\ell(u)(NQ^2)^{\ell+2u}(4\pi_{\rm R})^{-j}\Gamma(j)
 =(NQ^2)^{2j-m-1}
 \frac{(j-1)!(j-2)!i^{m-1}}
 {\pi_{\rm R}^{2j-1}2^{2j+m-1}}.
\]
The first vector's difference from the primitive vector
is supported on $p$-multiples and does not contribute.
Multiplication cancels the factors of $N$; the
$Q$-exponent is $(m-1)+(m+1-2j)-1+2(2j-m-1)=2j-3$,
proving \eqref{eq:ftendloe}. This avoids the extra
$\chi(-1)$ in the transform printed in \cite[Appendix A,
Step~3]{Loe}; the lattice character is $\chi^{-2}$ if
$\rho=1$. At $p$ all high-twist tensor factors are
ramified; at the common special prime $q$ only the
unramified character in the ramified quadratic
induction contributes the degree-one factor. Elsewhere
use \cite[Remark~2.2]{Loe}. This gives the full finite value
with shift $(m+1)/2$.

For the local gamma factor the dual parameter at $v$
has unit characters $\chi^{-1},(\chi')^{-1}$ and
product of unramified values $p^m/(A^2\chi_N(p))$
by the central character and $\widetilde\nu_j(p)=1$.
There is no monodromy correction for the high twist.
Tate's ramified formula at $1-r_j$ gives the stated
Gauss sums and exponent $m-2(1-r_j)=2j-3$;
changes of additive sign or fixed unit contribute
only the stated phase.

At a tame place of norm $l$, the multiplier
in \eqref{eq:fttame} is
$l^{-1}\omega(l)^{-a-e}x_j(\Phi_u)^{-1}
=l^{-j}\Theta_u(\varpi_u)\chi(l)^{-1}$.
Local--global compatibility identifies the arithmetic
coinvariant polynomial with the classical Euler
factor (including the special quotient parameter).
This proves the deletion claim, also on the primed side.
\end{proof}

At $j=m$ we have $\nu_j=\omega^{1+e}\psi$.
At the primed $j=2$ with $\psi$ replaced by
$\psi^{-1}$ it is the inverse character, and
$r_2=1-r_m$. The two points are exactly
$x,x^\dagger$. The complex periods $P_{m,j}$
cancel in ratios at fixed $m,j$, and the ratios
are algebraic by the algebraic Fourier formula
and eigenprojection in Definition 2.8. Hence a
bounded interpolation of these periods times
the stated tame deletions and a nonzero scalar
at each weight meets the endpoint comparison in
Proposition~\ref{prop:ftreflect}.

\section{A common denominator for the CM projection}
\label{sec:ftrankin}

We construct the bounded series for the two endpoint
tests. The object interpolated before clearing the
denominator is a fraction. We will multiply the
Galois determinant by the same denominator. In
particular this step requires no integral formula
for the cuspidal congruence ideal.

Use the hypotheses of \S\ref{sub:ftendpoint}, with
$D_K>4$. Write $\Gamma_w$ for the maximal free
pro-$p$ quotient unramified away from $w$ over $K$.
We parameterize the character of $\Gamma_K$ by
\[
       x=\theta^{-1}\xi,\qquad
       \theta\in\widehat{\Gamma_w},\quad
       \xi\in\widehat\Gamma .
\]
Here the hats allow all continuous characters to
principal units. Indeed the image of principal units
at $v$ projects isomorphically to $\Gamma$. Quotienting
the free rank-two group by it gives the free
rank-one quotient $\Gamma_w$. This proves the
coordinate assertion even when $p$ divides the class
number. With the image of the inverse minus generator
as generator of $\Gamma_w$ its value under $\theta$
is $1+Y$. Consequently
\[
   \xi(\gamma)=(1+X)(1+Y)^{r_0},\qquad
   \theta(u_w)=(1+Y)^{2r_0}.
\]
In particular the following construction uses
exactly the variable of \S\ref{sec:ftgerm}. Let
$\rho_\theta$ be the restriction of $\theta$ to the
principal units at $w$ by geometric reciprocity,
trivial on the tame units. Use $\epsilon$ also for
the identity character of $\mathbf Z_p^\times$.

Write $G_0=G$ and set
\[
   \kappa_{2,0}=\epsilon^2\omega^{2a+d_0},\quad
   \sigma_0=\epsilon\omega^{a+e}\xi,\quad
   T_0=T_{G,\rm ar}\omega^{-a-e}.
\]
We allow a sequence of good comparison points
indexed by $i>0$, with $G_i$ a stabilization of
a newform $g_i$ of weight $k_i\ge2$, exact level
$M$ prime to $p$, and character $\chi_N$. Fix
integers $t_i$ and put
\[
   \kappa_{2,i}=\epsilon^{k_i},\qquad
   \sigma_i=\epsilon^{1+t_i}\omega^e\xi,\qquad
   T_i=T_{g_i,\rm ar}(-t_i)\omega^{-e}.
\]
Take the same rational support and one sufficiently
large finite coefficient field for the $p$-adic
eigenvalues and stable lattices, including the
chosen stabilizations and the $M_*$-th roots of
unity. The following are the convergence hypotheses
when using this sequence:
\begin{enumerate}
\item $k_i\to2$, $t_i\to0$ in $\mathbf Z_p$,
$k_i\equiv2+2a+d_0$ and $t_i\equiv a\bmod p-1$
for all large $i$.
\item The lattices $T_i,T_0$ are isomorphic modulo
$\varpi^{b_i}$ as Galois representations for
$b_i\to\infty$. The chosen $U_p$-eigenvalues of
$G_i$ converge to that of $G$.
\end{enumerate}
Use arithmetic Frobenius and write $E_i=E_\Sigma(T_i)$,
$\Delta_i=\Delta_v^\Sigma(T_i)$. Set $\kappa_1
=\epsilon\rho_\theta$. Fix any nonzero
$H(Y)\in\mathcal O_{\mathbf C_p}[[Y]]$.

\begin{theorem}\label{th:ftrankin}
There are one nonzero $L(Y)\in\mathcal O[[Y]]$ and
bounded integral series $D_i,F_i$ with
\[
   D_i=L\Delta_i,\qquad
   F_i=L E_i H\,\mathcal P_i,\qquad
      L\mathcal P_i\in\mathcal O[[X,Y]] .
\]
At classical $\theta$ as in \S\ref{sub:ftreflection}
with $m$ sufficiently large, and
$\sigma_i=j+\chi$ in the notation of \cite{Loe},
\[
       (L\mathcal P_i)(x)=L(Y)\, I(h_m,G_i,j+\chi)
       \qquad(k_i\le j\le m),
\]
where $k_0=2$ and the displayed formula is asserted
at weights with $L(Y)\ne0$. In particular $F_0\ne0$.
Applying this construction also to the primed data
gives the comparison \eqref{eq:ftqref} with the
fractions $D_0/F_0$ and $D'_0/F'_0$. The two
denominators $L,L'$ need not coincide.
With the two convergence hypotheses one can choose
the representatives so that
\[
 D_i\longrightarrow D_0,\qquad F_i\longrightarrow F_0
\]
uniformly in Gauss norm on each fixed smaller
closed bidisc.
\end{theorem}

\begin{proof}
Work first over the finite coefficient integers
$\mathcal O$. For the ordinary cuspidal module of
tame level $D_K$ use $\kappa_1-2$ as weight in
additive notation. Over the CM weight ring
$\mathcal O[[Y]]$ its Fourier dual is the base
change of the ordinary cuspidal Hecke algebra by
\cite[(4.6)]{BSTW} and Corollary~\ref{cor:kafourier}.
The component is $-1$ since the weight character in
this construction is $\epsilon^{-1}\rho_\theta$.
It is nontrivial on $\mu_2$. The same is true for
the ordinary target at the auxiliary tame level.
Use the whole finite weight component here. There
is a normalized ordinary CM family given by the
ideal expansion, omitting multiples of $w$, as in
\cite[\S4.1.6]{BSTW} with the places ordered as here.
Its specialization has at $v$ the root $A$, and
the family is cuspidal in the ordinary module by
classical control on the dense set of positive
theta weights. Its system of eigenvalues gives
an algebra homomorphism to $\mathcal O[[Y]]$.

At a positive classical weight with trivial $p$-character,
multiplicity one, exact tame level and distinct roots make
the ordinary theta summand simple. A Hecke operator separating
its eigenvalue from the other systems gives the corresponding
idempotent $e_h$ by polynomial interpolation over the generic
field; clear its coordinates in the finite free algebra by
$L(Y)\ne0$. Its Hecke relations and eigenvalue one
specialize wherever $L$ is nonzero. Evaluation at $Le_h$
is thus $L$ times the normalized theta coefficient.
First take the integral, unnormalized tame trace of
Lemma~\ref{lem:kttrace}, which specializes to
\cite[Definition~2.7]{Loe} without division by the index.

Use a Fourier variable $q_{\rm F}$, with $\zeta_*$
the chosen primitive $M_*$-th root corresponding
to the positive complex exponential. Form
\begin{align*}
  M_*^{\kappa_1+\kappa_{2,i}-2\sigma_i-2}G_i
   \sum_{\substack{n\ge1\\p\nmid n}}q_{\rm F}^n
    \sum_{d\mid n}d^{\sigma_i-\kappa_{2,i}}
       (n/d)^{\kappa_1-\sigma_i-1}
       \big(\zeta_*^d+(-1)^{\kappa_1-\kappa_{2,i}}
                                    \zeta_*^{-d}\big).
\end{align*}
All variable arguments are units at $p$. Coefficients
are in the compact ring $\mathcal O[[X,Y]]$.
Apply $U^{n!}$ on expansions, with $U$ taking the
coefficient at $pa$ to that at $a$, and take a
single coefficientwise converging subsequence for
all $i$ by compactness and diagonal extraction.

At the indicated classical points this limit is
the ordinary holomorphic projection. In fact by
\cite[Lemma 2.6]{Loe} the initial expansion is
the holomorphic part of a nearly holomorphic
cuspidal form of weight $m+1$ and degree at most
$\min(m-j,j-k_i)$. Subtract successively the
normalized Maass--Shimura raises of its highest
degree coefficients, dividing by the products of
weight factors. Those factors are nonzero since
the lowest starting weight is at least $k_i+1$.
This gives the holomorphic projection and a sum
of positive raises, orthogonal to holomorphic
cuspidal forms by adjunction. The holomorphic parts
of the latter are $(q_{\rm F}d/dq_{\rm F})^r f_r$
for $r>0$ and cusp forms $f_r$ of lower weights.
The forms in this decomposition have algebraic
coefficients with bounded $p$-denominators at each
fixed point. Indeed take algebraic bases in the
finitely many weights and use their holomorphic
parts. The holomorphic-part map is injective by
the polynomial transformation law for a nearly
holomorphic form, varying the lower row in a
congruence subgroup. Hence finitely many Fourier
coefficients solve for the coordinates, and
classical integral cusp lattices give bounded
denominators. The positive raises disappear under
$U^{n!}$ by the factor $p^{rn!}$. On the holomorphic
projection the limit is the ordinary projector.
The projected form has trivial $p$-character and
descends to Iwahori level by newform theory.
A newform of $p$-exponent at least two with that
character has $a_p=0$, and on oldforms $U_p$
decreases positive translation exponents.

To see that the limit belongs to the ordinary
cuspidal module extended to the two variables, take
finitely many coefficient functionals forming
a basis of the dual over the weight component at
$M_*$. Such a basis exists by Fourier duality
and Nakayama, since the $T_n$ span the Hecke
algebra under the Fourier pairing. Reconstruct the
element of the free module from these coefficients.
By Corollary~\ref{cor:kafourier} every
coefficient agrees with the limit at the classical
points just used. These detect equality. Indeed
fix $j=m$ and a classical $\theta$, and let the
finite part of $\xi$ run over all characters of
the pro-$p$ cyclotomic group. The permitted points
are a translate of all torsion characters in that
variable. One-variable bounded uniqueness gives
agreement on this fibre. Now use the accumulating
sequence of $\theta$ in \S\ref{sub:ftreflection}.
This proves membership and also independence of the
subsequence. Apply the tame trace and evaluation
at $L e_h$. This gives $L\mathcal P_i$ and the
interpolation claimed, since the normalized
functional kills complementary slopes and the
dual stabilization of $h_m$ is unchanged.

For $i=0$ the upper endpoint and its lower primed
counterpart have the finite characters in
Proposition~\ref{prop:ftendpoint}. Indeed
$\sigma_0=\epsilon^j\omega^{1+e-j+a}\psi$ at
$x_j$ there. All scalar factors $L(Y),H(Y)$ are
nonzero at $Y=y_j$ for sufficiently large indices
by isolatedness of zeros. The tame products are
nonzero series at these weights since each Frobenius
varies in the cyclotomic direction. The nonvanishing
of the endpoints gives $F_0\ne0$ and the required
interpolation for Proposition~\ref{prop:ftreflect}.
Multiplication of either determinant by its
corresponding nonzero $L(y_j)$ only changes the
unit in \eqref{eq:ftqref} by a scalar.

For convergence we include the tame compatibility
argument. At $l\ne p$ the rational Artin conductor
exponents of the untwisted representations are
fixed by exact level and classical local--global
compatibility. The Swan conductor is determined by
reduction here. Indeed the image of wild inertia is
a finite $l$-group acting faithfully after reduction
on its image, and invariants of every higher
ramification group commute with reduction by
averaging. Thus the dimensions of inertia
coinvariants are constant by the Artin conductor
formula, using equality of the dimensions of
invariants and coinvariants for these
representations. The latter follows by first
averaging away the pro-prime-to-$p$ kernel of
tame $p$-inertia and then taking kernel and
cokernel of one square matrix. Over $K$ the same
dimensions are constant at split and inert places.
At the common ramified prime the special type
has one coinvariant over $K$ as well, and at
other ramified places the representation is
unramified.

Lift the given congruences of bases, so the
matrices converge uniformly on the group. To
compute Frobenius on the rational coinvariants
choose columns of finitely many inertia differences
forming a basis of the limiting relation space,
and complete them to a basis by fixed vectors.
The determinant stays nonzero, and the rank
calculation shows that the moving columns still
span the full relation space. The resulting
Frobenius matrices on the quotients therefore
converge. This proves convergence of each local
polynomial, including for $E_i$ in the coefficient
norm. In the untwisted system over $\mathbf Q$ the
unramified twists used to define $T_i$ also converge
uniformly since $t_i\to0$ with the stated tame
residue. Thus the same argument works for the
bad coefficients of $g_i$. Outside the support
use the trace and determinant congruences. With
the $U_p$ hypothesis and the integral Euler
recursions this proves simultaneous convergence
of the coefficients of $G_i$ at all Fourier
indices, by multiplicativity and the ultrametric
inequality.

The two varying weight characters converge uniformly
on the units. Thus at any fixed precision in
$(\varpi,X,Y)$ all coefficients of the products
are simultaneously congruent for large $i$.
These congruences persist through $U^{n!}$, the
common limit, reconstruction by finitely many
coefficients and the fixed integral functional.
Multiplication by $H$ preserves convergence on
closed subdiscs. For the strict determinants apply
derived base change to the congruent coefficients
and use minimal square models from
Proposition~\ref{prop:ftsquare}. An isomorphism
in the derived category between their reductions
is a homotopy equivalence and an isomorphism
term by term by minimality and Nakayama. The
determinant units lift, so representatives agree
modulo $\varpi^{b_i}$. These congruences imply the
asserted Gauss convergence by truncation on
smaller closed bidiscs.
\end{proof}

\subsection{Producing the neighbouring good weights}
\label{sub:ftcoleman}

\begin{proposition}\label{prop:ftcoleman}
Assume $M>4$ and the arithmetic reduction of $G$
is absolutely irreducible. Suppose the chosen
$U_p$-slope of $G$ is less than one, with distinct
roots if $G$ is a stabilization. For an integer
$A_0\equiv a\bmod p-1$, with $A_0>0$, $A_0+d_0>0$,
put
\[
 s_i=p^i,\qquad t_i=A_0 s_i,\qquad
 t_i'=(A_0+d_0)s_i,\qquad
 k_i=2+(2A_0+d_0)s_i .
\]
For all large $i$ there are $G_i$ satisfying the
two convergence hypotheses of
Theorem~\ref{th:ftrankin}. Their normalized
eigenlines and those of $G_i^c$ belong to
rank-one analytic summands through $G,G^c$ over
a common small weight disc. The underlying
newform for $G_i^c$ is $g_i^*$, the primitive
contragredient of $g_i$, and the primed sequence
with $t_i'$ satisfies the corresponding convergence
hypotheses. In particular
\[
 \bar T_i\simeq\bar T_0,\qquad
 \bar T_i^\dagger\simeq\bar T_0^\dagger .
\]
Here and in the following the bar denotes reduction
of lattices over a common sufficiently large finite
coefficient field.
\end{proposition}

\begin{proof}
Use the ordinary weight coordinate of characters
of $\mathbf Z_p^\times$ for the finite-slope
construction, locally given by
\[
    \epsilon^2\omega^{2a+d_0}\Psi^{(2A_0+d_0)s},
                 \qquad s\text{ near zero}.
\]
The linear factor $2A_0+d_0$ is nonzero, so this is
a local coordinate in characteristic zero.

Use the Banach modules of \cite[\S\S6--7, in particular
Corollary~6.2]{Buz} at tame level $\Gamma_1(M)$.
Here $p$ is odd and $M>4$ is prime to $p$. In the notation
of that construction $q=p$. We take the fixed tame diamond
summand in characteristic zero. In the weight-zero model the
character on $\mathbf F_p^\times$ is the restriction of the
weight character. At weight $k$ the character of the modular
form is therefore this restriction times $\omega^{-k}$.
Multiplication by the nonvanishing Eisenstein series in
\cite[Proposition~6.1]{Buz} identifies the classical-weight
fibre with overconvergent forms of the specified character on
$\Gamma_1(Mp)$, preserving the normalized expansions.
The cuspidal version is obtained by requiring zero values at
the cusps of the chosen neighbourhood. In the weight-zero
model this is a fixed closed subspace before tensoring with
the weight algebra. Evaluation at the finite set of cusps
has finite-dimensional image and admits a continuous linear
section on that image. Thus its kernel commutes with base
change. The Hecke operators preserve it and $U_p$ is compact
there.

Choose a rational cut between the chosen slope and one,
avoiding the central slopes. The spectral factorization on a
smaller weight disc and the finite projective summand with
its canonical, Hecke-equivariant projector are
\cite[Lemmas~2.13, 4.5 and Theorem~3.3]{Buz}.
Write $Q$ for the factor defining this slope cut.
The projector commutes with base change by its defining
decomposition: $Q^*(U_p)$ is zero on one summand and
invertible on the other.

All generalized systems on the central
small-slope fibre are classical by
\cite[Corollary 4.2]{Kass}. The simultaneous
generalized space for the good Hecke operators
away from $Mp$ and $U_p$ at the system of $G$
is a line. Indeed strong multiplicity one and
exact tame level leave just its $p$-space, and
the chosen vector is simple there. Separate it
from the other finitely many systems by one
linear combination of those operators. Factoring
at its simple eigenvalue, over a smaller disc,
gives a rank-one summand. Indeed the simple linear factor
and the residual factor are coprime on that disc. Their
B\'ezout idempotent has rank one at the centre and hence
on the connected disc. Trivialize by the first
Fourier coefficient. Projection followed by this
coefficient gives the normalized analytic
functional. All choices are defined over a fixed
finite extension.

At $s_i$ the weight character is $\epsilon^{k_i}$
since $p^i\equiv1\bmod p-1$. The slope remains
constant after shrinking. Classicality again
applies. For large $i$ a $p$-new vector with trivial
$p$-character would have slope $(k_i-2)/2$, which
is too large. The stabilization is simple since
the other slope is $k_i-1$ minus the chosen slope.
Any loss of tame level would give at least two
independent old vectors with the same good Hecke
eigenvalues and $U_p$ eigenvalue by the two
degeneracy maps at a missing level step. They
would both belong to the small-slope part and to
the isolated summand of the separating operator.
This contradicts its rank one.

The corresponding argument at $G^c$ has the same
slope, since its $U_p$ eigenvalue is multiplied by
$\chi_N(p)^{-1}$. The forms $G_i^c$ specialize on
that summand for large $i$. Indeed the finitely
many separating eigenvalues are evaluated using
good Hecke operators and $U_p$, all of which are
changed by the fixed inverse tame character.
They converge to the required values, so the
separating projector selects these vectors.
At the good weights the primitive dual has the
indicated character and good eigenvalues, proving
the assertion about $g_i^*$. The two twists give
dual lattices up to homothety since
$t_i+t_i'=k_i-2$.

For clarity, the integral congruences do not use
an integral trivialization of a Coleman module.
The eigensystems give representations over the
same finite coefficient extension by the classical
newform construction, and one may take arbitrary
stable lattices. At every fixed good prime the
traces converge by analytic specialization. The
twists converge on the whole Galois group since
$\epsilon^{-t_i}\to\omega^{-a}$ uniformly.
Fix a precision $\varpi^b$. Only finitely many
finite representations of that precision and rank
are possible up to basis. Indeed the kernel fields
have bounded degree and fixed ramification set,
so this follows from Hermite--Minkowski and the
local bounds for the different. By Chebotarev the
traces at all good primes distinguish their trace
functions. A finite list suffices by finiteness.
Thus the traces of the twisted systems eventually
agree everywhere modulo $\varpi^b$.

Because $p$ is odd and the representations are two-dimensional,
their trace functions determine their characteristic polynomials
via $2\det(\rho(g))=\operatorname{tr}(\rho(g))^2-
\operatorname{tr}(\rho(g^2))$, and likewise the determinants
of elements of the group algebra. Apply
\cite[Theorem~2.22(i), Corollary~2.23(ii)]{Chenevier}
to the finite local coefficient ring $\mathcal O/\varpi^b$
and the common residually absolutely irreducible determinant.
It gives conjugacy at precision $b$. This gives the second
hypothesis with $b_i\to\infty$, and applies
also to the primed sequence. The first hypothesis
and the convergence of the $U_p$ eigenvalues
follow from the construction.
\end{proof}

This argument starts with the weight-two form.
It does not produce that form in a given residual
class.

\subsection{Tame trace on the ordinary Fourier dual}
\label{sub:kttrace}

We record a construction avoiding an assumption on ordinary
control of all modular forms. Let $D\mid D'$, $D\ge5$,
$p$ odd and prime to $D'$. Use one nontrivial weight
component for the ordinary cuspidal Fourier modules
$\mathscr S(D')$ and $\mathscr S(D)$ of
Corollary~\ref{cor:kafourier}. At weights $k+2\ge3$ with
$w=\mathcal I^k$ in that component the ordinary forms on
the trivial $p$-diamond can be viewed at
$\Gamma_1(D')\cap\Gamma_0(p)$, and similarly downstairs.

\begin{lemma}\label{lem:kttrace}
There is a unique integral linear map over the weight ring
from $\mathscr S(D')$ to $\mathscr S(D)$ specializing at
these weights to the unnormalized tame trace. It commutes
with $U_p$ and extends by base change. Its coefficients
may also be taken over a finite extension containing the
tame roots of unity.
\end{lemma}

\begin{proof}
Use Katz's moduli of trivialized elliptic curves with
tame marking and the canonical multiplicative subgroup at $p$.
The evaluation of classical forms in the canonical differential,
including the level-$p$ structure, is the construction of
\cite[\S1.5, Lemma~1.5.1]{Katz77}. The Igusa curves with our
$\mu_{D'}$-marking are geometrically irreducible by
\cite[\S2.2, Proposition~B.11]{CaI}; this applies for $p=3$
since $D'>4$ is prime to $p$.
Katz's saturated $q$-expansion principle
\cite[\S1.2]{Katz77} identifies integral divided congruences
with integral functions on the tower. It also applies after
extension of the coefficient integers: the flat cokernel
of expansion stays flat, and in particular detects
divisibility by the coefficient uniformizer. A fixed tame
root identifies the marking with the point convention of
loc.~cit.; the expansion uses the differential $d\log z$.
Consequently, for a finite linear combination of the
classical forms (of possibly different weights), an integral
expansion at this cusp implies integrality of its value as a
function on the ordinary tower. This is the input needed for
the unnormalized trace; we do not divide by the tame index.

Now forget the excess tame marking, keeping the same
subgroup and differential. This is a finite \'etale
cover on the interior and its additive trace preserves
integrality. Analytically, the cosets of the inclusion
of the two congruence groups enumerate precisely these
lifts. The trace of a form is thus the classical
unnormalized trace with the slash factor arising from
the differential. It preserves cusp forms and commutes
with $U_p$ by transport of tame markings under the
$p$-isogenies. On expansions this gives the following
congruence property: any finite linear combination
of the initial expansions which is integral gives an
integral combination with the same coefficients of the
traced expansions. One can evaluate the latter assertion
in the completed Laurent series ring above, since the
traces are themselves classical cusp forms.

Take $f$ in the Fourier dual upstairs. For any finite list
$k_i$ in the given residue class, $k_i\ge1$, and scalars
$b_i$ with $|\sum_i b_i z^{k_i}|\le1$ for every
$z\in1+p\mathbf Z_p$, we have
\[
        \left|\sum_i b_i\,a_n(f_{\mathcal I^{k_i}})\right|
             \le1\qquad (n\ge1)
\]
by the measure interpretation of each coefficient.
The same holds after trace by what we just proved.
On $1+p\mathbf Z_p$ the span of these powers over the
coefficient field is dense in continuous functions.
Indeed choose one $k_0\ge1$ in the residue class and
use $z^{k_0}$ times polynomials in $z^{p-1}$.
The latter argument is a coordinate on the same group
and polynomial density follows by Mahler's theorem.
The bound, with scaling, therefore defines for each
traced coefficient a unique integral measure representing
its values. Use the free Fourier coordinates downstairs
to reconstruct a cusp family. At each indicated weight
its full expansion is the trace by arithmetic control
and the coordinate isomorphism. The evaluations separate
series, proving uniqueness, linearity and compatibility
with $U_p$. This respects further scalar extension.
If no extension is desired, descend by uniqueness since
the trace at the chosen weights preserves the Fourier
rational structure. Indeed the forgetful map on the
model with rational infinity is defined over
$\mathbf Q$, and on that model the differential
evaluation gives this rational structure.
\end{proof}

\section{Comparison coordinates for the ramified calculation}
\label{sec:krsetup}

Use an odd $p$, an imaginary quadratic $K$ of odd fundamental
discriminant $-D_K$, $D_K>4$, $p\nmid D_K\varphi(D_K)$
and $p=vw$ split. Take the first side of
\S\S\ref{sec:ftdual}--\ref{sec:ftrankin}, with $M>4$,
a common special prime $q\Vert M$ ramified in $K$,
the other primes of $M$ split in $K$, and
the absolute irreducibility, simplicity and slope
hypotheses of Proposition~\ref{prop:ftcoleman}.
Throughout take the compatible good sequence of that
proposition, with $s_i=p^i$, $t_i=A_0s_i$ and
$k_i=2+(2A_0+d_0)s_i$. In particular $t_i\equiv a$
modulo $p-1$. Take common support, the two-place
variables, the clearing series $L$ for the ordinary
idempotent, a nonzero bounded integral $H(Y)$ and the
converging representatives as in Theorem~\ref{th:ftrankin}.
Whenever the projected cuspidal bound on $s$ is used
take the specific $H$ of Corollary~\ref{cor:ftcmperiod}.
Write $\gamma=1+p$. Our notation $g_0$ in the ramified
calculation means the underlying form before any finite
twist.

For a finite character $\psi$ of $\Gamma$ use
the following arcs, with $m$ in a sufficiently
small closed disc about zero:
\begin{align}
  A_i(m)&:\quad
  1+Y=\gamma^{m/(2r_0)},\qquad
  1+X=\gamma^{m/2-t_i}\psi(\gamma),\label{eq:ftarcs}\\
  A_\infty(m)&:\quad
  1+Y=\gamma^{m/(2r_0)},\qquad
  1+X=\gamma^{m/2}\psi(\gamma).\notag
\end{align}
The powers use the converging exponential on a
small enough disc. Thus
$\xi=\Psi^{m-t_i}\psi$ in the coordinates of
\S\ref{sec:ftrankin} and the Rankin character is
$\epsilon\Psi^m\omega^{a+e}\psi$ for large $i$.
These are precisely the degree-zero curves for
the opposite order, with the change in the
central twist already included.

\begin{lemma}\label{lem:krgerm}
For every sufficiently deep $\psi$ the limiting
restriction $F_0\circ A_\infty$ is a nonzero germ.
For each such $\psi$, the restrictions of $D_i,F_i$
to $A_i$ converge to those of $D_0,F_0$ to $A_\infty$
in Gauss norm on one sufficiently small closed $m$-disc.
\end{lemma}
\begin{proof}
$F_0=H\,E_0(L\mathcal P_0)$ is nonzero by
Theorem~\ref{th:ftrankin}. The factor other than
$H$ has coefficients integral over one finite
extension. In its first nonzero coefficient in $Y$,
a series in $X$, let $b$ be the least index of a
coefficient of minimal valuation. For $\zeta=\psi(\gamma)$
of order $p^n$ we have $v(\zeta-1)=1/((p-1)p^{n-1})$
with $v(p)=1$. For large $n$ the term of index $b$
uniquely minimizes the valuation there. Indeed the
finitely many earlier coefficients have strictly
larger valuation and the later powers have larger
exponents. As $Y$ on the arc vanishes simply and
$X(0)=\zeta-1$, the first term in $m$ obtained
from this coefficient cannot cancel. The nonzero
one-variable series $H$ also restricts to a nonzero
germ, with no discreteness requirement on it.
For fixed $\psi$, all the arcs for $i$ large lie
on one smaller closed bidisc after shrinking.
They converge in Gauss norm in both coordinates.
Apply Theorem~\ref{th:ftrankin} and approximate
the two limiting functions there by polynomials.
\end{proof}

Take the good forms of
Proposition~\ref{prop:ftcoleman} and denote the
primitive quadratic twist of $g_i$ by
$\widetilde g_i=g_i\otimes\delta$. This is distinct
notation from $g_i^*$ in the primed calculation.
Let $\mathcal U_i,\widetilde{\mathcal U}_i$ be
their cyclotomic determinant coordinates on branch
$t_i+e$ with primitive Betti inputs and common
support, in the variable translated by $\Psi^{t_i}$.
The two good-form coordinates are integral by
Corollary~\ref{cor:threeall} with $j=1$,
applied to each point and itself. Indeed both reductions
are absolutely irreducible. We translate by $\Psi^{t_i}$
on the variable, an integral automorphism.

Put
\[
        x_i=\gamma^{-t_i}\psi(\gamma)-1,\qquad
        u_i=\mathcal U_i(x_i),\qquad
        u'_i=\widetilde{\mathcal U}_i(x_i).
\]
After the translation the evaluation in the
original variable is at $\psi(\gamma)-1$. In
particular the full finite character at these
points is $\omega^{a+e}\psi$ for large $i$.

\section{Classical data and the formula}\label{sec:krclass}

Let $p$ be odd and let $\delta$ be the quadratic
character of a negative odd fundamental
discriminant $-D$, with $\delta(p)=1$.
Take a newform $g$ of weight $k\ge2$ of one
of the following types, always with $M\ge3$
prime to $p$.
\begin{enumerate}
\item[(a)] It has level $M$ and character $\chi$.
At $p$ choose distinct roots $\alpha,\beta$
with $\alpha\beta=p^{k-1}\chi(p)$, using
$g_\alpha=g-\beta V_pg$ as first form.
\item[(b)] It has level $Mp$, is new there and
has character $\chi\varrho$ with $\chi$ of
conductor dividing $M$ and $\varrho$ of conductor
dividing $p$. Take $a_p(g)\ne0$ and use $g$ as
first form.
\end{enumerate}
Put $\varrho=1$ in case (a).
At each prime common to $M,D$ suppose the
representation of $g$ is an unramified twist of
Steinberg. Put $N=\operatorname{lcm}(M,D)$ and
$h=E_1(1,\delta)$ normalized by
$a_n(h)=\sum_{d\mid n}\delta(d)$ for $n>0$.
Use $h_0=(1-V_p)h$ as second form. Here
$V_b H(z)=H(bz)$.
Let $\nu$ be primitive of conductor $Q=p^r$,
$r\ge2$. Extend characters of $p$-power
conductor by zero on multiples of $p$. Write
\[
 G(\nu)=\sum_{u\bmod Q}\nu(u)e^{2\pi i u/Q},
 \qquad
 \mathcal L_\nu(g)=
 L(g,\nu^{-1},1)L(g\otimes\delta,\nu^{-1},1).
\]
Use the primitive $L$-function of each twist. The critical
argument is $\sigma=\varepsilon\nu$, with
$\varepsilon(x)=x$ on $\mathbf Z_p^\times$.

Write $g^*(z)=\overline{g(-\bar z)}$. Let $F$
be the tame conjugate of the \emph{first form}
as in \cite[Definition~2.4]{Loe}. In (a) this is
the stabilization of $g^*$ with root
$\alpha/\chi(p)$. In (b) the tame character
is inverted and the character at $p$ is retained.
Write $\lambda_F$ for the normalized projection
of \cite[Definition~2.7]{Loe}, with trace from
tame level $N$ to $M$. Put $\ell=k-1$ and
$B=\varrho\nu^{-2}$. This is primitive of
conductor $Q$, since squaring is invertible
on the principal $p$-group. Use
$\zeta_b=\exp(2\pi i/b)$. Define
\begin{align}
  \mathcal E_\nu
  &=\sum_{n\ge1,\ p\nmid n}\nu(n)q^n
      \sum_{cd=n} B(c)c^{k-2}
       \big(\zeta_N^d+(-1)^\ell B(-1)\zeta_N^{-d}\big),
                 \label{eq:rpe}\\
  J_\nu&=N^{k-3} B(N)
                \lambda_F\big(h_0\mathcal E_\nu\big).
                 \label{eq:rpj}
\end{align}
Here $c,d>0$. This is exactly the degree-zero
expression of \cite[Lemma~2.6, Definition~2.8 and
Proposition~4.1]{Loe}, using the cuspidal first
projection on the space of all modular forms.
We prove the evaluation separately because the
second input need not be cuspidal. Only the first form
is projected. In (b) the same expression makes
sense by the classical functional without any
choice of family. We use the space of
$p$-character $\varrho$ in the sense that
a matrix with lower right entry $d$ acts
by $\varrho(d)$. This is the character of
the product by \cite[Lemma~2.6]{Loe} and
of $F$ by Definition~2.4 there. The bar on
the character in the displayed domain of
Definition~2.7 there should not be read as
reversing this action while keeping the
same product and eigenform.

\begin{theorem}\label{th:rp}
In case \textup{(a)}, with
$S_g=(1-\beta/\alpha)(1-\beta/(p\alpha))$,
one has
\begin{equation}\label{eq:rpanswer}
 S_g J_\nu =
 \nu(-1)\frac{2^{1-k}i^{k-1}}{(2\pi)^2}
       \frac{G(\nu)^2}{\alpha^{2r}}\,
       \frac{\mathcal L_\nu(g)}{\langle g,g\rangle_M}.
\end{equation}
In case \textup{(b)}, $J_\nu$ is nonzero if
and only if $\mathcal L_\nu(g)$ is nonzero.
In particular in weight two this holds for all
sufficiently ramified $\nu$ by the nonvanishing
theorem of Rohrlich. For $k\ge3$ the same
conclusion holds for every $\nu$ as above.
\end{theorem}

The sign in \eqref{eq:rpanswer} uses the
translation convention in \eqref{eq:rpe},
with inner products conjugate linear in the
first argument. In the integral application
only the constancy of this sign on each
component is needed. No $p$-unit hypothesis
on $\alpha$ or $S_g$ is made.

\section{The first functional}

Use the slash operator
$H|_k A=(\det A)^{k/2}(cz+d)^{-k}H(Az)$
for $A$ of positive determinant with last row
$(c,d)$. We omit the weight when clear. Write
\[
 \Gamma(b,n)=\Gamma_1(b)\cap\Gamma_0(p^n),\qquad
 \langle L,H\rangle_{b,n}=
     \int_{\Gamma(b,n)\backslash\mathfrak H}
          \overline{L(z)}H(z)y^k\,\frac{dx\,dy}{y^2}.
\]
The two entries have the same $p$-character.
We omit the second subscript when $n=0$.
One may extend the first cuspidal functional
to modular forms using the cuspidal Hecke
projection. Indeed the Petersson pairing against
a cusp form converges and represents its usual
cuspidal projection. It kills Eisenstein systems
by adjointness away from the level and separation
of eigensystems. Equivalently the holomorphic
cuspidal projector preserves these pairings.
In using a degree-zero product below, one
can therefore calculate before this projection.
We do not require a cuspidality assertion for
either individual Eisenstein series.

In case (a) set
\[
 f=g^*,\quad \epsilon=\chi^{-1},\quad
 A=\frac{\alpha}{\chi(p)},\quad A'=\frac{\beta}{\chi(p)},
 \qquad F=f-A' V_pf,\quad L=f-pA' V_pf .
\]
These are complex quantities for the integral,
so $\overline{A'}=A/\epsilon(p)$.
In case (b) take $A=a_p(F)$ and $L=F$.
Then $\lambda_F$ at $p$-level $p$ is
\[
                  H\longmapsto
           \frac{\langle L,H\rangle_{N,1}}
                {\langle L,F\rangle_{M,1}} .
\]
For (b) this is newform orthogonality. In (a)
the only other vector to kill in the oldspace
is $f-A V_pf$. In fact, dividing the Gram
matrix of $f,V_pf$ at $(M,1)$ by
$\langle f,f\rangle_M$ gives
\[
 \begin{pmatrix}
 p+1 &(A+A')/(AA')\\
 (A+A')/p^{k-1}& (p+1)p^{-k}
 \end{pmatrix}.
\]
The diagonal entries follow by the two
degeneracy maps of degree $p+1$. The trace
of $V_pf$ is $T_pf/(\epsilon(p)p^{k-1})$
by the $p+1$ cosets for $T_p$. This proves
the off-diagonal entries. Consequently
\begin{equation}\label{eq:rppair}
 \langle L,f-A V_pf\rangle_{M,1}=0,\qquad
 \langle L,F\rangle_{M,1}=
       -p(A/A') S_g\,\langle g,g\rangle_M.
\end{equation}
We used $\langle f,f\rangle_M=\langle g,g\rangle_M$
by reflection. In both cases the trace at the
extra tame level is adjoint to inclusion, with
no division by the index.

Let $n=2r$, $m=p^{n-1}=Q^2/p$. For a form $H$
at $(N,n)$ with character $\varrho$ at $p$,
\begin{equation}\label{eq:rptrace}
  \lambda_F(H)=
      A^{1-n}m^{k-1}
      \frac{\langle V_m L,H\rangle_{N,n}}
           {\langle L,F\rangle_{M,1}} .
\end{equation}
Indeed $U_p^{n-1}H=m^{-1}\sum_{b\bmod m} H((z+b)/m)$
has level $(N,1)$ since the $p$-character
has conductor dividing $p$, and the functional
is a $U_p$-eigenfunctional of eigenvalue $A$.
For the adjoint calculation conjugate
$\Gamma(N,n)$ by $\operatorname{diag}(m,1)$.
The resulting subgroup of $\Gamma(N,1)$
has upper right entry divisible by $m$.
Translations give representatives, since the
upper left entry is a unit modulo $m$. Changing
variables in the sum now gives $m^{k-1}$ in
\eqref{eq:rptrace}. These operations also
preserve the decomposition by cuspidal systems
away from the level.

Choose integers $a_0,c_0$ with $Q^2a_0+Nc_0=1$
and put
\[
 W=\begin{pmatrix}Q^2a_0&-1\\NQ^2c_0&Q^2\end{pmatrix},
 \qquad W'=\begin{pmatrix}Q^2a_0&-1\\Npc_0&p\end{pmatrix}.
\]
They are partial Fricke matrices, and
$(V_m L)| W=m^{-k/2} L|W'$.
The matrix $W$ normalizes $\Gamma(N,n)$
and inverts the $p$-character. In case (a),
\[
 f|W'=p^{k/2}\epsilon(p)V_pf,\qquad
 (V_pf)|W'=p^{-k/2}f .
\]
For the first equality factor off
$\operatorname{diag}(p,1)$ on the right.
For the second use
$\operatorname{diag}(p,1)W'/p\in\Gamma_1(M)$.
Thus $L|W'=-p^{1-k/2}A'(f-A V_pf)$.
In case (b), $L|W'$ is a nonzero multiple
of $g^*$. Indeed the partial Fricke operator
preserves newness and inverts the character
at $p$. Its good Hecke eigenvalues are those
of $F$ multiplied by $\varrho^{-1}$, hence
those of $g^*$. Use newform multiplicity one.
This uses the standard Atkin--Lehner theorem
on newforms with character.

Put $H_1=f-A V_pf$ in (a), $H_1=g^*$ in (b).
Combining \eqref{eq:rppair}--\eqref{eq:rptrace}
with the change of variables by $W$ gives
\begin{align}
 \lambda_F(H)&=c_1\langle H_1,H|W\rangle_{N,n},
                    \label{eq:rpfirst}\\
 c_1&=\frac{Q^{k-2}A^{-2r}}{S_g\langle g,g\rangle_M}
                           \quad\text{in (a)},\qquad
             c_1\ne0\quad\text{in (b)}. \notag
\end{align}
For clarity the scalar in (a) before division
by $S_g\langle g,g\rangle_M$ is
\[
 A^{1-2r}m^{k/2-1}
   \frac{-p^{1-k/2}A/\epsilon(p)}{-p A/A'}
        =Q^{k-2}A^{-2r}.
\]
The complex conjugation in the first slot is
essential for this equality.

\section{The two twists and their partial Fricke transforms}

For a nonzero label $\gamma\in\mathbf Q/\mathbf Z$ use the
series $E^{(\ell)}_\gamma(z,u)$ of
\cite[Definition~4.2.1]{LLZRS}. Thus for
$\ell+2\Re u>2$ this is
\[
 C_\ell(u)\sum_{c,d\in\mathbf Z}
       \frac{y^u}{(cz+d+\gamma)^\ell
                      |cz+d+\gamma|^{2u}},
 \qquad C_\ell(u)=\frac{\Gamma(\ell+u)}{(-2\pi i)^\ell\pi^u}.
\]
Here we use nonintegral labels. Write
$\widetilde E_B(z,u)$ for the same sum at
$\gamma=1/N$ with an additional factor $B(c)$,
and put $u_*=1-\ell=2-k$.

\begin{lemma}\label{lem:rpfricke}
For $R=NQ^2$ we have
\begin{equation}\label{eq:rpw}
 \widetilde E_B(\cdot,u)| W
    =Q^{-\ell-2u} B(-1)
     \sum_{x\in(\mathbf Z/Q^2)^\times}B(x)
                      E^{(\ell)}_{1/N+x/Q^2}(\cdot,u).
\end{equation}
In particular $\widetilde E_B$ is regular at
$u_*$ and at this point the power of $Q$ is
$Q^{k-3}$. Its value there is holomorphic in
$z$, with positive Fourier coefficients
\begin{equation}\label{eq:rpcoeff}
       \sum_{cd=n,\ c,d>0} B(c)c^{\ell-1}
                 \big(\zeta_N^d+(-1)^\ell B(-1)\zeta_N^{-d}\big).
\end{equation}
\end{lemma}

\begin{proof}
Multiplication of $(c,d+1/N)$ by $W$ gives
$(Q^2 c',d')$ with
\[
  c'=a_0 c+(Nd+1)c_0,\qquad
  d'=-c+Q^2(d+1/N).
\]
The inverse is $c=Q^2c'-Nc_0d'$,
$d+1/N=c'+a_0d'$. Thus $(c',d')$ ranges over
$\mathbf Z\times(\mathbf Z+Q^2/N)$.
Writing $d'=x+Q^2/N\bmod Q^2$ gives
$B(c)=B(-1)B(x)$, since $Nc_0\equiv1\bmod Q^2$.
Factor $Q^2$ out of the row, including the
absolute value, and include the determinant
factor $Q^{\ell+2u}$. This proves \eqref{eq:rpw}
in the convergence range. Continuation and
regularity follow from
\cite[Proposition~4.2.2(iv)]{LLZRS} since
$\ell\ge1$. The series has $p$-character $B$
before this transform, also seen directly on
$\Gamma(N,n)$ by changing the lattice row.

Here are Fourier details that also cover $\ell=1$.
For $c>0$ use Poisson summation in the second
lattice coordinate. With $Y=cy$, the Fourier
integral of $(x+iY)^{-\ell}|x+iY|^{-2u}$
at positive integer $d$ equals
\[
 \frac{2\pi i^{-\ell} e^{-2\pi dY}}
        {\Gamma(\ell+u)\Gamma(u)}
 \int_0^\infty
       (v+2\pi d)^{\ell+u-1}v^{u-1}e^{-2Yv}\,dv .
\]
This follows by the two Laplace integrals
for $(Y-ix)^{-\ell-u}(Y+ix)^{-u}$.
At $u_*$ the normalized Mellin integral
with $1/\Gamma(u)$ gives $(2Y)^{\ell-1}$.
Indeed at $u=-j$ it takes $(-1)^j$ times the
$j$-th derivative in $v$ at zero, by Taylor
subtraction. Here $j=\ell-1$ and the exponent
of $v+2\pi d$ becomes zero. Multiplication by
$C_\ell(u_*)y^{u_*}$ gives
$c^{\ell-1}e^{-2\pi dY}$, before the phase.
For negative frequency interchange the two
powers of $v$ and $v+2\pi |d|$. The integral
is regular at $u_*$ and $1/\Gamma(u_*)=0$.
For $c<0$ negate the row, which gives the
second term of \eqref{eq:rpcoeff}. At any
nonzero frequency of $z$ only finitely many
divisor pairs occur.

The row $c=0$ has coefficient zero. The zero
Fourier mode of the other rows in the convergence
range is a scalar depending on $u$ times
$y^{1-\ell-u}$, by scaling the integral in
$x$. Regularity from \eqref{eq:rpw} gives a
constant at $u_*$, since $1-\ell-u_*=0$.
We do not need it to vanish. These computations
give holomorphy and \eqref{eq:rpcoeff}. At other
cusps the Eisenstein series have moderate growth,
also by their lattice expansions and continuation.
\end{proof}

Write $\widetilde E_B=\widetilde E_B(\cdot,u_*)$.
By \eqref{eq:rpcoeff},
$\mathcal E_\nu=\widetilde E_B\otimes\nu$,
where a coefficientwise ramified twist deletes
the constant term. Formula \eqref{eq:rpe} defines
a form at $(N,n)$ by the usual translations
of conductor $Q$. Explicitly, if
$\gamma\in\Gamma(N,n)$ has last row $(c,d)$,
then translation by $b/Q$ followed by $\gamma$
can be written as a matrix in $\Gamma(N,n)$
followed by translation by $b'/Q$, with
$b'\equiv bd^2\bmod Q$. The new lower right
entry is $d-cb'/Q\equiv d\bmod Q$. Summing
with weights $\nu^{-1}(b)$ multiplies the
original $p$-character by $\nu^2$, as required.
In the first functional we can replace the
product by
\begin{equation}\label{eq:rppull}
        \lambda_F(h_0\mathcal E_\nu)=
           \nu(-1)\lambda_F((h\otimes\nu)\widetilde E_B).
\end{equation}
Indeed the coefficients at indices divisible
by $m$ in the two products agree up to this sign.
The summation indices are negatives of each
other modulo $Q$ since $Q\mid m$. If divisible
by $p$, both twist factors are zero. In particular
a possible constant term causes no problem,
and $h_0\otimes\nu=h\otimes\nu$. Now apply
$U_p^{n-1}$ as in \eqref{eq:rptrace}.

For $n(x)=\left(\begin{smallmatrix}1&x\\0&1\end{smallmatrix}\right)$
write the twist of $h$ as the sum of its
translates by $n(b/Q)$ with coefficients
$\nu^{-1}(b)/G(\nu^{-1})$. For $b$ a unit
modulo $Q$ take $d\equiv-b^{-1}\bmod Q$. Then
\[
 n(b/Q)W=Q\,\gamma_b n(d/Q),\qquad
 \gamma_b\in\Gamma_0(N),\quad
                 (\gamma_b)_{22}=Q-Nc_0d .
\]
In fact the lower left entry is $NQc_0$ and
the upper right is $b-a_0d-(1+bNc_0d)/Q$.
The scalar matrix acts trivially. Summing gives
\begin{equation}\label{eq:rph}
 (h\otimes\nu)|W
  =\delta(Q)\nu(-1)\frac{G(\nu)}{G(\nu^{-1})}
                                      (h\otimes\nu^{-1})
  =\frac{G(\nu)^2}{Q}(h\otimes\nu^{-1}).
\end{equation}
Here $\delta(Q)=1$ and
$G(\nu)G(\nu^{-1})=\nu(-1)Q$.

\section{The primitive label and the unfolded product}\label{sec:krprimitive}

Use $h^-=h\otimes\nu^{-1}$, $R=NQ^2$ and
$E_\gamma=E^{(\ell)}_\gamma(\cdot,u_*)$. Set
\[
           P_\gamma=\langle H_1,h^- E_\gamma\rangle_R .
\]
Here the subscript means the full $\Gamma_1(R)$
integral. The characters of $H_1$ and $h^-$
are $\chi^{-1}\varrho^{-1}$ and $\delta\nu^{-2}$
respectively. Thus for $t$ prime to $R$,
changing variables by a diamond and using
\cite[Proposition~4.2.2(i)]{LLZRS} gives
\begin{equation}\label{eq:rpdiamond}
        P_{t\gamma}=
        (\chi^{-1}\delta^{-1})(t) B^{-1}(t)\,P_\gamma .
\end{equation}
In particular $\gamma=1/N+x/Q^2$ has numerator
$Q^2+Nx$ at denominator $R$. For $x$ a unit,
$\delta(Q^2)=1$ gives
\[
   P_{1/N+x/Q^2}=\chi(Q^2)^{-1}
                    B(N)^{-1} B(x)^{-1} P_{1/R}.
\]
Passing from $\Gamma(N,n)$ to $\Gamma_1(R)$
multiplies the integral of the transformed
product by $\varphi(Q^2)$. Since $N\ge3$, both
groups omit $-1$ and this is the actual index.
It cancels the number of equal summands. Hence
\eqref{eq:rpfirst}, \eqref{eq:rpw},
\eqref{eq:rppull} and \eqref{eq:rph} give
\begin{equation}\label{eq:rpbefore}
 J_\nu=N^{k-3}\nu(-1) B(-1)c_1\,
            Q^{k-4}G(\nu)^2\,\chi(Q^2)^{-1}P_{1/R}.
\end{equation}
In particular the factor $B(N)$ in
\eqref{eq:rpj} has cancelled. It would be lost
by replacing the weight-characters by just
their integral weights.

\begin{lemma}\label{lem:rpunfold}
In either case,
\[
       P_{1/R}=
       \frac{2^{1-k}i^{k-1}}{(2\pi)^2}\,
                  R^{3-k}\mathcal L_\nu(g).
\]
\end{lemma}

\begin{proof}
Apply \cite[Proposition~7.1 and \S7.2]{Ka}
with $j=k-1$, first form $H_1$, second form
$h^-$ and variable $s$. This proposition
explicitly allows the second form to be in
$M_{k-j}$, including a weight-one Eisenstein
series. Both inputs are eigenforms at all
primes away from $R$. The Eisenstein series in
Kato's notation is
$E(\ell,z,1/R,2(s-k+1))$. Multiplication by
$C_\ell(s-k+1)y^{s-k+1}$ gives the series of
\cite[Definition~4.2.1]{LLZRS}, by \cite[\S3.8]{Ka}.
Thus the pairing with the latter series is
\[
       C_\ell(s-k+1)R^{\ell+2(s-k+1)}
                   (4\pi)^{-s}\Gamma(s) D(H_1,h^-,s).
\]
At $s=1$ the scalar is the one displayed in
the lemma. This is the normalization of
\cite[Theorem~4.2.3]{LLZRS}, here obtained using
the version that permits our second form.

Away from $R$, the conjugated first eigenvalues
are those of $g$ and the second system has
parameters $\nu^{-1},\delta\nu^{-1}$.
At the remaining primes Kato's formula uses
the series of products
$\overline{a_n(H_1)}a_n(h^-)$ supported on
integers with prime factors dividing $R$.
At $p$ the positive $p$-powers have zero
coefficient, and both primitive twists have
trivial local factor since $r\ge2$ and the
exponent of $p$ in the level of $g$ is at
most one. At a prime $b\mid M$, $b\nmid D$,
write $z=\nu^{-1}(b)b^{-s}$ and $a=a_b(g)$,
allowing $a=0$. The series is
\[
         \sum_{j\ge0}(az)^j\sum_{i=0}^j\delta(b)^i
            =\frac1{(1-az)(1-a\delta(b)z)} .
\]
This includes a degree-one factor at a prime
of higher level exponent. At $b\mid D$ only
the untwisted system contributes before the
common $\nu^{-1}$ twist. In fact $a_{b^j}(h)=1$
for $j\ge0$, and the $\delta$-twist of an
unramified or unramified special representation
at $b$ has trivial Euler factor. This proves
the primitive product identity in a half-plane,
hence at $s=1$ by continuation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rp}]
In case (a), $B(-1)=1$ and
\[
 A^{-2r}\chi(Q^2)^{-1}=\alpha^{-2r},\qquad
 N^{k-3}Q^{k-2}Q^{k-4}R^{3-k}=1.
\]
Substitute \eqref{eq:rpfirst} and
Lemma~\ref{lem:rpunfold} into \eqref{eq:rpbefore}.
In (b) every multiplier is nonzero. For $k=2$
use \cite[Theorem~13.5(2)]{Ka} with exceptional
set of primes $\{p\}$, first for $g$ and then
for its primitive quadratic twist. The omitted
local factor at $p$ is one. For $k\ge3$ the
functional equations of the primitive twists
reduce the assertion to nonvanishing at $k-1$,
which follows from \cite[Theorem~13.5(1)]{Ka}
since $k-1\ge(k+1)/2$. This includes equality
when $k=3$.
\end{proof}

\section{One nonvanishing disc for the opposite period}
\label{sec:frdiamond}

Adopt the hypotheses and notation for $G,G^c$ and
$g_i$ in \S\ref{sec:krsetup}. Thus
$D=D_K$, $\chi=\chi_N$, $N=\operatorname{lcm}(M,D)$
in the notation of this paper. We impose here only
the comparison data and the hypotheses of
Proposition~\ref{prop:ftcoleman}, without any unitary
group inputs. Write $\varepsilon=\omega\Psi$
on $\mathbf Z_p^\times$. Put
\begin{align*}
 \kappa_G(s)&=\varepsilon^2\omega^{2a+d_0}
                         \Psi^{(2A_0+d_0)s},&
 \kappa_h(m)&=\varepsilon\Psi^m,&
 \sigma(m)&=\kappa_h(m)\nu,\\
 s_i&=p^i,& k_i&=2+(2A_0+d_0)s_i,&
 \nu&=\omega^{a+e}\psi .
\end{align*}
Here $\psi$ is a finite character of the principal
units, extended trivially on the Teichm\"uller part.
Use $s$ and $m$ on small closed discs about zero
over a finite extension containing the character
values. At $s=s_i$ the stabilization is $G_i$ of
the good form $g_i$. The second form is the
ordinary CM family $\mathcal H(m)$, with parameter
$1+Y=(1+p)^{m/(2r_0)}$ as in \S\ref{sec:ftrankin}.
Take $h_0$ as above. Denote by $g_0$ the underlying
newform of $G$.

\begin{proposition}\label{prop:frdiamond}
For $\nu$ of conductor $p^r$, $r\ge2$, the expression
\begin{equation}\label{eq:frdiamond}
  \mathcal I(s,m)=N^{\,\kappa_G(s)-\kappa_h(m)-2\nu-2}
  \lambda_{G^c(s)}\left(
      \mathcal H(m)\,
      \theta^\nu F^{[p]}_{\kappa_G(s)-\kappa_h(m)-2\nu}
                    \right)
\end{equation}
is analytic near $(0,0)$. Characters in the
exponents are written additively as in \cite[\S4]{Loe}.
The symbol $\theta^\nu$ denotes the Fourier twist
by $\nu$, and $F^{[p]}$ is the second series of
\cite[Lemma~3.2]{Loe} at tame level $N$. We have
\[
        \mathcal I(0,0)=J_\nu(g_0),\qquad
        \mathcal I(s_i,0)=J_\nu(g_i)
\]
using the indicated first vectors. For every
sufficiently ramified fixed $\psi$ there is a
common closed $m$-disc of positive radius on which
all $\mathcal I_i=\mathcal I(s_i,\cdot)$ for
$i$ sufficiently large are invertible and
\[
       \|\mathcal I_i\|=|\mathcal I(0,0)|,\qquad
       \|\mathcal I_i^{-1}\|=|\mathcal I(0,0)|^{-1}.
\]
One may simultaneously require the nonzero limiting
germ of Lemma~\ref{lem:krgerm}.
\end{proposition}

\begin{proof}
We use the usual finite-slope decomposition with
base change and the expansion principle on the
canonical overconvergent neighbourhood, as in
Proposition~\ref{prop:ftcoleman}. We give details of the
two special fibres since they have different roles.

For the second form use the canonical ordinary CM family of
\cite[\S\S4.1.6 and 4.2.2]{BSTW} with the weight map of
\S\ref{sec:ktfamily}. Its specializations give locally
overconvergent forms, as in \cite[Introduction and \S1]{DR2}.
The analytic normalization is the ideal expansion of
\S\ref{sec:ktfamily}, with the prime $w$ omitted and the
first coefficient one.

At $m=0$ the expansion has $n$-th coefficient
the number of ideals of norm $n$ prime to $w$.
At primes different from $p$ the local series
are those of $\zeta(s)L(\delta,s)$, and at $p$
one of the two Euler factors has been removed.
Also $(1-V_p)$ annihilates the constant term.
This gives exactly $h_0$. No classicality theorem
in weight one is used.

For the first functional use Proposition~\ref{prop:ftcoleman}
in the full overconvergent space: an Eisenstein system cannot
agree with the good eigensystem of $G^c$ by irreducibility.
The same normalized rank-one projector therefore gives the
functional at $s$ and at the nearby $s_i$. Precompose with
unnormalized tame trace, analytic by sum over lifts of the
tame marking (Lemma~\ref{lem:kttrace} on the ordinary part).

By \cite[Lemmas~3.2 and 3.3]{Loe}, the second
factor of the product in \eqref{eq:frdiamond}
is overconvergent, of weight
$\kappa_G(s)-\kappa_h(m)$. We have fixed $\nu$,
so the radius can be decreased once for its
twist and for all the factors on a small product
of weight discs. The degree of near-overconvergence
is zero. This proves analyticity on applying the
first functional. At $m=0$ and $s=0$ or $s_i$
the expansion of that factor is \eqref{eq:rpe},
since $(-1)^{\kappa_G-\kappa_h-2\nu}=
(-1)^\ell B(-1)$. The power of $N$ is exactly
$N^{k-3}B(N)$ at these points. The functional
on the classical product agrees with the one
in \eqref{eq:rpj}. In fact after $U_p^{2r-1}$
the product is at $p$-level $p$ with character
$\varrho$, and on that space the two projections
agree by the normalized simple eigenline.
Before applying this power the eigenfunctional
property with nonzero $U_p$ eigenvalue gives
the same equality by \eqref{eq:rptrace}.
This proves both evaluations.

By Theorem~\ref{th:rp} the central value at
$s=m=0$ is nonzero for every sufficiently
ramified $\psi$. For a fixed such $\psi$ take
a smaller closed bidisc on which
$\|\mathcal I-\mathcal I(0,0)\|<|\mathcal I(0,0)|$.
Use the geometric series for the reciprocal
and specialize. Finally Lemma~\ref{lem:krgerm}
allows arbitrarily deep $\psi$, so the two
requirements can be imposed together.
\end{proof}

This supplies a choice of opposite analytic period
and the common disc for the arc comparison below. At $s_i$ the identity
$\sigma(m)=\varepsilon^{1+t_i}\omega^e\Psi^{m-t_i}\psi$
puts this expression on exactly the required arc.
The proposition does not identify this period
with a regulator of a Beilinson--Flach class.
That comparison must use the same class in the
two orders.

\section{The full crystalline row at the centre}
\label{sec:frreg}

Return to case \textup{(a)} with $M\ge5$ and
$v_p(\alpha)<k-1$. Write $g'=g\otimes\delta$
for the primitive twist. Use $V(g^*)$ for the
cohomological realization of Kato and
\[
                   V=V(g^*)(k-1)
\]
for the arithmetic realization of $g$. In local
regulator formulas the cyclotomic character has
Hodge--Tate weight one. We use compatible roots in
the complex and $p$-adic formulas, and compare only
algebraic period ratios. Normalize the form
$\omega_{g^*}$ by $a_1=1$ at the cusp used for
$q$-expansions. Extend coefficients to contain the
eigenvalues, the roots of the good Hecke polynomial
and the tame roots of unity used in these choices.

Take generators $\gamma^+,\gamma^-$ of the two
Betti sign lines of $V(g^*)$ before the Tate twist,
using the linear involution $\iota$ of
\cite[\S4.5]{Ka}. Use algebraic choices and put
\begin{equation}\label{eq:frper}
 \operatorname{per}(\omega_{g^*})=
 (2\pi i)^{k-1}(P^+\gamma^++P^-\gamma^-).
\end{equation}
Use primes for the analogous choices for $g'$.
For a chosen stable lattice, use generators of
its sign sublattices. Algebraic choices are possible
after coefficient extension. Indeed the signs are
defined over a number field by \cite[pp.~161--162]{Ka},
and we can scale an algebraic basis in either
one-dimensional space to the required valuation.
The formulas extend from Kato's coefficient field
by linearity in the selected sign and inverse
linearity under scaling of the differential, as
in \cite[Remark~16.3(2)]{Ka}. On a fixed sign the
other component of the input does not affect the
interpolated value.

Use the full cyclotomic regulator of
\cite[Theorems~4.7 and 4.15]{LZloc}. Take the
$\alpha^{-1}$-eigenprojection of its output, with
basis the projection of $\omega_{g^*}$ after
the Tate twist. Here the usual de Rham generator
$t^{-(k-1)}e_{k-1}$ of the twist is understood.
Write $\lambda$ for this row. Define $Z_\nu$ by
applying $\lambda$ at the finite character $\nu$
to the localization of the primitive class
$\mathbf z^{(p)}_{\gamma^++\gamma^-}(g^*)(k-1)$.
The class here has no extra tame Euler deletions.
The rows for $g'$ use the same root $\alpha$ since
$\delta(p)=1$. Put
\[
       \epsilon_\nu=(-1)^{k-2}\nu(-1),
       \qquad B_\nu=\frac{Q}{\alpha^r G(\nu^{-1})(2\pi i)}.
\]

\begin{lemma}\label{lem:frreg}
The projected bases are nonzero. The values are
the Kato scalar values at $\varepsilon\nu$ and satisfy
\begin{equation}\label{eq:frreg}
 Z_\nu=B_\nu L(g,\nu^{-1},1)/P^{\epsilon_\nu},
 \qquad
 Z'_\nu=B_\nu L(g',\nu^{-1},1)/P'^{\epsilon_\nu}.
\end{equation}
\end{lemma}

\begin{proof}
The two weights of $V$ are $0,k-1$, and it is
crystalline. Its Frobenius roots are
$\alpha^{-1},\beta^{-1}$. Neither equals one by
purity, so there is no trivial quotient in the
cyclotomic application of \cite[Theorem~4.7]{LZloc}.
Kato's $\eta$ in \cite[Theorem~16.6(1)]{Ka} is
a dual $\alpha$-eigenvector with pairing one
against the differential. Thus the projection used
in the definition of $\lambda$ is nonzero and
the functional on crystalline periods is exactly
pairing against this $\eta$ with twists removed.

In \cite[Theorem~16.2(i)]{Ka} take the critical
integer one, twisting character $\nu^{-1}$ and
level $r$. Its sign is $\epsilon_\nu$. We have
$\Omega_{\epsilon_\nu}=(2\pi i)^{k-1}P^{\epsilon_\nu}$.
The $p$-Euler factor is one by ramification.
This gives the right side of \eqref{eq:frreg} for
the scalar value. To compare with the full row,
in \cite[Theorems~16.4 and 16.6]{Ka} the original
class has twist $k$. Removing one Tate twist
and projecting gives exactly our level-$r$ class.
If its dual exponential is $c_{-1,r}\omega_{g^*}$
with the twist understood, the finite character
specialization uses
\[
  \sum_{\sigma\in\operatorname{Gal}(\mathbf Q_p(\mu_Q)/
                             \mathbf Q_p)}
             \nu^{-1}(\sigma)\sigma(c_{-1,r}).
\]
Indeed the specialized class is corestriction
of the level class tensored with the inverse
character generator. Restricting back gives the
sum of all conjugates with these weights. This
also follows from the finite Shapiro map with
group elements $[\sigma]^{-1}$. There is no
averaging denominator. In taking the dual
exponential we use naturality for restriction
and the finite twist, trivial over the level
field. Its de Rham coefficient is thereby read
in the field of roots of unity with the same
inverse-character basis.

In \cite[\S2.8 and Theorem~4.15]{LZloc} the
evaluating character has weight zero, conductor
exponent $r$ and value one on the unramified
lift fixing the roots. Both polynomials are one
and the epsilon factor is $Q/G(\nu^{-1})$.
Frobenius on the specified projection contributes
$\alpha^{-r}$. Thus the full row gives the same
multiplier of the same sum as the proof of
\cite[Theorem~16.6(2), pp.~271--272]{Ka}.
This proves the first equality, and the second
calculation is identical for the good primitive
twist. On branch $b$ with $\nu|_{\mu_{p-1}}=\omega^b$
the required sign is $(-1)^{k+b}$, as in
\S\ref{sec:sstatement}. This argument concerns the
full regulator, before comparison with a row
on a triangulated quotient.
\end{proof}

\section{The sign lattices and the central scalar}
\label{sec:frbetti}

Write $d=k-2$ and take Kato's rational coefficient
pairing of \cite[\S7.13]{Ka}. On products it is
the sum of the pairings over the $d!$ permutations,
divided by $d!$. On pure powers it is just
$[x^d,y^d]=[x,y]^d$. We use its cup product
$\langle\ ,\ \rangle_B$ on interior cohomology.
Via the characteristic-zero Hecke decomposition
we identify the new quotient with its summand.
Indeed the good eigensystem is cuspidal, so the
boundary contributes nothing. The exact new level
and multiplicity one give just the two complex
lines in \cite[(7.13.2)]{Ka} belonging to it.
This identification is rational over the
coefficient field. No claim of an integral
isomorphism of the subspace and quotient lattices
is needed.

On the second argument use the Fricke pullback
$W_M$ induced by the quotient by the cyclic
subgroup of order $M$ and the corresponding
isogeny on coefficients. Fix the target marking
so the map is $z\mapsto-1/(Mz)$ in the analytic
uniformization. Write
\[
  [x,y]_W=\langle x,W_M y\rangle_B,\qquad
                         C_B=[\gamma^+,\gamma^-]_W.
\]

\begin{lemma}\label{lem:frcup}
The scalar
\begin{equation}\label{eq:frcup}
        c_B=\frac{C_B P^+P^-}{\langle g,g\rangle_M}
\end{equation}
is an algebraic $p$-unit. In particular this
comparison does not require $d!$ to be a unit.
\end{lemma}

\begin{proof}
The Fricke map on the modular curve has degree
one and its isogeny has degree $M$. It has
similitude $M^d$ on the cup pairing. Its square
on coefficients is $(-M)^d$, since in elliptic
uniformization the fibre map $u\mapsto u/z$
applied twice is multiplication by $-M$.
Consequently its adjoint is $(-1)^dW_M$.
The original pairing has symmetry $(-1)^{d+1}$.
Thus $[\ ,\ ]_W$ is alternating.

We record the effect of the maps on periods.
Denote coefficient conjugation on complex Betti
cohomology by $\iota'$ as in \cite[\S7.11]{Ka}.
The linear geometric conjugation of the period
of $g^*$ is, up to a sign, $\iota'$ of the period
of $g$. Indeed pull back along $z\mapsto-\bar z$
and use $g^*(-\bar z)=\overline{g(z)}$.
The form on the upper half-plane in the period
map of \cite[(4.10.2)--(4.10.4)]{Ka} is a
constant times
\[
                g^*(z)\, dz\, (zX_1+X_2)^d .
\]
Here $X_1,X_2$ are the two dual cycles in the
lattice with generators $z,1$. This description
follows by integrating the invariant differential
on these cycles. In the Tate uniformization the
invariant differential and the base differential
are $2\pi i\,du$ and $2\pi i\,dz$, respectively.
The constant is thus $(2\pi i)^{k-1}$ up to sign.
On the cycles the reflection changes the sign
of one coordinate as in \cite[(7.19.1)]{Ka},
with a simultaneous negation if the other
representative of the marked curve is used.
It changes the displayed vector to the conjugate
one up to sign. This proves the assertion for
the linear involution.

The pullback $W_M$ commutes with $\iota'$ because
its Betti map is rational on the full cohomology.
It carries $\operatorname{per}(g)$ to the period
of $g^*$ times an algebraic $p$-unit. In fact
the base derivative contributes $1/(Mz^2)$
and the coefficient differential contributes
$z^{-d}$, giving the usual weight-$k$ slash
operator times $M^{k/2-1}$. Its pseudo-eigenvalue
is a $p$-unit. To see this use the smooth compact
$\Gamma_1(M)$ curve over the integers with the
required roots of unity, at good reduction.
The normalized forms are integral and primitive
by their expansions at the given cusp and
geometric irreducibility of the special fibre.
The quotient isogeny and its inverse up to $M$
act integrally on the sheaf of differentials,
including at the cusps. The same assertion
therefore holds for the slash operator and its
inverse. This proves the unit statement.

With $x=\operatorname{per}(\omega_{g^*})$ we get
$W_M\iota x=u\,\iota' x$ for such a unit $u$.
By \eqref{eq:frper} and alternation, and then by
\cite[(7.13.5)]{Ka},
\[
  -2(2\pi i)^{2k-2} C_B P^+P^-
      =[x,\iota x]_W
      =u\,(-8\pi^2 i)^{k-1}\langle g,g\rangle_M .
\]
Here $\langle g^*,g^*\rangle_M=\langle g,g\rangle_M$
by reflection. The effective quotient in the
integral is the one in \eqref{eq:rppair}.
The ratio of the two displayed archimedean
powers is $(2i)^{k-1}$. This proves the lemma
with precisely the rational pairing specified above.
\end{proof}

\subsection{Transport in both realizations}

\begin{lemma}\label{lem:frtwist}
Let $T$ be the lattice of the arithmetic realization
of $g$ used for the sign generators, and use its
twist by $\delta$ for $g'$, by the correspondence
below. Then there are algebraic $p$-units $c_\pm$
such that
\begin{equation}\label{eq:frtwist}
                        P'^\pm=c_\pm P^\mp.
\end{equation}
The local identification at $p$ on the differentials
is also by a $p$-unit.
\end{lemma}

\begin{proof}
The level of $g'$ is $M'=\operatorname{lcm}(M,D^2)$.
At primes of the squarefree $D$ the original
parameter is either unramified or unramified
special. The ramified quadratic twist has
conductor exponent two with trivial local
Euler factor, so the coefficientwise twist is
the primitive twist. We have $D^2\mid M'$ and
$MD\mid M'$.

Use the marked-point correspondence of
Lemma~\ref{lem:twist} with $(N,n,L)=(M,D,M')$;
its divisibility conditions hold as just checked.
It is multiplication by $D$ onto the curve of
argument $z+b/D$, marked at $1/M$, and its conjugation
law is \eqref{eq:conjugation}.

Write $\mathcal T_\delta$ for the sum of the
pullbacks on cohomology, including the isogenies
on coefficients, weighted by $\delta(b)$. Its
\'etale conjugate by $\sigma$ is
$\delta(\sigma)\mathcal T_\delta$. Hence it
intertwines the twist by $\delta$ and the target.
The Betti and \'etale maps agree under comparison
by functoriality for the displayed algebraic maps.
On the form $\omega_{g^*}$ the base derivative
is one and the isogeny contributes $D^d$.
The additive translation sum gives
\[
  \mathcal T_\delta\operatorname{per}(\omega_{g^*})
       =D^d G(\delta)\operatorname{per}(\omega_{(g')^*}).
\]
The constant is a $p$-unit since $G(\delta)^2=-D$.
The same calculation on the conjugate Hodge
line is nonzero. In detail, that line is
spanned by $\iota'\operatorname{per}(g)$ and
$\mathcal T_\delta$ commutes with $\iota'$.
Thus the two-dimensional summand maps
isomorphically onto the indicated summand at
level $M'$. Locally $\delta$ is trivial at $p$
and the summed correspondence is defined over
$\mathbf Q_p$. The same equality on differentials
holds by de Rham functoriality, using the
algebraic expansion identity with the chosen
embeddings.

Since $\delta(-1)=-1$, $\mathcal T_\delta$
interchanges the Betti signs. Take the images of
the two generators as generators of the opposite
signs, transporting the lattice by exactly this
map. They are primitive by construction.
Equation \eqref{eq:frper} now gives
\eqref{eq:frtwist}. A change by algebraic units in
the sign lattices preserves this assertion.
There is no use of surjectivity between the
integral modular cohomology groups at the two
levels. If the global reduction is absolutely
irreducible all stable lattices in the realization
are homothetic. Simultaneous homothety of a
lattice and its Betti input leaves the determinant
coordinate ideal unchanged, as in \S\ref{sec:sstatement}.
\end{proof}

\begin{theorem}\label{th:frscalar}
With the above transported sign lattices we have
\[
 C_B S_g J_\nu =
  -\nu(-1)2^{1-k} i^{k-1}c_B c_{\epsilon_\nu}
                          \,Z_\nu Z'_\nu .
\]
In particular $C_B S_g$ is the required scalar
for the opposite period at the centre, up to a
$p$-unit for the given component. Neither $C_B$
nor $S_g$ individually has to be a unit.
\end{theorem}

\begin{proof}
The Gauss identity gives
$B_\nu^2=-G(\nu)^2\alpha^{-2r}/(2\pi)^2$.
Substitute \eqref{eq:frreg}, \eqref{eq:frcup}
and \eqref{eq:frtwist} in \eqref{eq:rpanswer}.
The value at $-1$ and the sign are constant on
the finite component.
\end{proof}

\section{Using open support on the comparison arc}
\label{sec:frsupport}

We keep all tame deletions until after restriction
to the arc. This avoids imposing any condition on
the rank at the centre, and avoids constructing a
global analytic quotient by the tame Euler factors.

Fix one of the good weights in
Proposition~\ref{prop:frdiamond}. We suppress $i$
and use $g,k,t$ for $g_i,k_i,t_i$. The residual absolute irreducibility over $K$ follows
from Lemma~\ref{lem:ftprime} at the common special prime:
the twisted residual representations of the good forms
are the same as that of $G$ by
Proposition~\ref{prop:ftcoleman}.
Let $T_{\rm ar}\subset V$ correspond to the chosen
primitive sign generators and take
\[
   T=T_{\rm ar}(-t)\omega^{-e},\quad
   T'=T\otimes\delta,\quad
   R=\mathcal O[[\Gamma_K]],\quad
   \Lambda=\mathcal O[[\Gamma]],\quad
   \pi:R\to\Lambda .
\]
Here $\mathcal O$ is a sufficiently large finite
coefficient DVR. The variables $1+X,1+Y$ are the
plus and minus generators of \S\ref{sec:ftlocal}.
The map $\pi$ sets $Y=0$. Use the same support
$\Sigma$ and $\Sigma$ together with $p$ and
infinity for $S$, taking all places above them
over $K$. Set
\[
 C=R\Gamma(G_{K,S},T\otimes R([\Psi_K]^{-1})),
 \qquad
 P_z=R\Gamma(K_z,T\otimes R([\Psi_K]^{-1}))
                      \quad (z=v,w).
\]
Let $C_0,C_1$ be the corresponding complexes
over $\mathbf Q$ for $T,T'$ with $\Lambda$
and $\Psi$. We use the perfect continuous
cochains with derived base change as in
\S\ref{sec:ftstrict}. Write $E=E_\Sigma(T)$ for
\S\ref{sec:ftdual} and $E^{[0]},E^{[1]}$ for the
analogous rational Euler products for $T,T'$.
In particular at $b\in\Sigma$ the rational
polynomial for $T$ is
\[
 \det\left(1-b^{-1}[\Psi(\Phi_b)]^{-1}\Phi_b
             \mid (T_{I_b})_{\rm tf}\otimes\Lambda\right),
\]
with arithmetic Frobenius. These are the
deletions of \S\ref{sec:sstatement} after translation
by $\Psi^t$. Indeed the arithmetic twist contributes
$b^{-t}\omega(b)^{-e}$, which is exactly
$\omega(b)^{-(t+e)}\Psi(\Phi_b)^{-t}$.
Coinvariants are dual to the invariants of the
dual representation after inverting $p$.

\begin{lemma}\label{lem:freuler}
We have $\pi E=E^{[0]}E^{[1]}$. Restoring $i$,
for every sufficiently deep fixed $\psi$ the
functions $E_i\circ A_i$ of \eqref{eq:ftarcs}
are invertible on one closed $m$-disc for all
large $i$, with uniformly bounded inverses there.
\end{lemma}

\begin{proof}
At a split prime the two factors are equal.
At an inert prime use the square of Frobenius
and $\det(1-B^2)=\det(1-B)\det(1+B)$.
At a ramified prime first take coinvariants for
the inertia over $K$ in the rational coefficient
space. The remaining inertia of order two acts
there with its two eigenspaces. Choose an
arithmetic Frobenius in the local subgroup
over $K$, which is possible by residue degree
one. It preserves the two eigenspaces and
acts on the twisted representation with the
same matrix at that lift. Taking rational
inertia coinvariants for the two twists now
selects exactly the two complementary spaces.
This argument is an identity of characteristic
polynomials over the fraction field and hence
over the integers.

The polynomials $E_i$ converge in coefficient
norm to the weight-two product $E_0$ by the
tame calculation in Theorem~\ref{th:ftrankin}.
Each projected Frobenius has infinite order
in $\Gamma$. Evaluating a nonzero one-variable
polynomial with constant term one on its
images under $\psi$ therefore avoids all zeros
for sufficiently high order. In detail, the
order drops by at most a fixed power of $p$
for each of the finitely many nontrivial
elements. Thus $(E_0\circ A_\infty)(0)\ne0$.
On the fixed small disc the convergence after
composition is in Gauss norm, as in
Lemma~\ref{lem:krgerm}. Shrink once so that the
limiting function differs from its constant
term by strictly less than the norm of that
term, then use the same strict inequality for
large $i$ and invert geometrically.
\end{proof}

\subsection{Integral bases and analytic evaluation}

Use $\det^{-1}$ for the inverse determinant
line. Choose integral generators $w_C,w_P$
for $C,P_v$, and $w_0,w_1$ for $C_0,C_1$.
Denote the generic localizations by $A_v,A_w$,
using $A_z$ here only for these linear maps,
distinct from the arcs with numerical subscripts.
The global generators are viewed as rational
exterior vectors in degree one.

\begin{lemma}\label{lem:frbase}
Over the generic field of $R$ each of $C,P_v,P_w$
has cohomology only in degree one, of dimension
two. The determinant of $A_v$ in $w_C,w_P$
is a representative of the strict determinant
$\Delta^\Sigma_v(T)$ up to an integral unit,
with both zero allowed. At the generic point
of $Y=0$ the global vector specializes to
\begin{equation}\label{eq:frbase}
         w_C|_{Y=0}=u\,w_0\wedge w_1,
                                   \qquad u\in\Lambda^\times .
\end{equation}
If $\lambda_z$ are $R$-linear analytic rows on
$H^1(P_z)$ on the open bidisc, with coefficients
in a finite extension of the completed maximal
unramified field, the rational expression
\begin{equation}\label{eq:frM}
     M^\Sigma=(\lambda_v A_v\wedge\lambda_w A_w)(w_C)
\end{equation}
is analytic there, including at rank jumps.
\end{lemma}

\begin{proof}
The global complex has a two-term free model
in degrees one and two with two more generators
than relations. Indeed residual degree zero
vanishes, the higher degrees beyond two vanish
and the global Euler characteristic is $-2$.
Use cancellation of unit entries after reduction
to the residue field. Derived restriction to the
line gives $C_0\oplus C_1$ by Shapiro and the
two integral projectors for the quadratic
permutation representation. Each summand has
generic rank one in degree one and zero other
generic cohomology by Kato's theorem with common
deletions, as in \S\ref{sec:sstatement}. This applies
to both newforms and survives the translation.
A maximal minor of the differential is therefore
invertible over $R_{(Y)}$. This proves the global
rank and permits specialization of the kernel
there. On determinant lines the specialization
is over $\Lambda$ by perfect base change, so the
unit in \eqref{eq:frbase} is integral.

For $P_z$ the principal-inertia scalar varies on the
cyclotomic line, so $H^0$ and, by duality, $H^2$ vanish
generically. The Euler characteristic gives rank two.
Over the generic field the localization fibre is
$A_v$ in degrees one and two; the integral determinant
identification of Proposition~\ref{prop:ftsquare}
gives the stated determinant even in deficient rank.

Set $H=H^1(C)$ and $H^\vee=\operatorname{Hom}_R(H,R)$.
At every height-one DVR the elementary divisors
of the differential multiply the kernel
bivector by their product in the inverse
determinant convention. Thus $w_C$ evaluates
integrally on $\bigwedge^2 H^\vee$ by normality.
This step does not assume $H$ is free.

The smaller closed bidisc Tate algebra $B$ is flat over
$R$. Indeed extend the coefficient DVR (flatness of the
power series extension follows by the local criterion),
adjoin $X/a,Y/b$ for radii $|a|,|b|<1$ inside the
localization, and complete at the coefficient uniformizer.
The Noetherian completion is
$\mathcal O'\langle X/a,Y/b\rangle$ by reduction
modulo each power, and is flat; after inverting the
uniformizer the adjunction disappears. As $H$ is
finitely presented,
$\operatorname{Hom}_R(H,B)=H^\vee\otimes_R B$.
The integral bivector evaluation extends to the rows
on each disc, and agrees on overlaps, giving
\eqref{eq:frM}.
\end{proof}

\subsection{The two local rows}

Use the same $p$-adic embeddings at $v,w$ up to
complex conjugation $c$. Identify the local
coefficients using the action on the extending
representation over $\mathbf Q$. On both local
spaces take the full regulator followed by the
$\alpha^{-1}$ coordinate of \S\ref{sec:frreg}.
For the variable character $x$ of $\Gamma_K$
the regulator argument on the local group is
\begin{equation}\label{eq:frarg}
                 \varepsilon^t\omega^e x|_z .
\end{equation}
Denote the resulting rows by $\lambda_v,\lambda_w$.

Here is a precise construction. The local image
of the pro-$p$ abelian quotient of $\mathbf Q_p$
is open of rank two by \S\ref{sec:ftlocal}, using
the principalization of a power of the prime
to see the infinite unramified direction.
The free local quotient has rank two, so it
maps isomorphically to this open subgroup.
Inertia from the principal units splits the
cyclotomic projection and a local uniformizer
maps to the kernel. Adjoin the finite cyclotomic
part and use the tower of all roots of unity of
$p$-power order and the unramified $\mathbf Z_p$
tower. The levels here are over $\mathbf Q_p$.
By the inverse Shapiro description of the
cochains, take the finite component $t+e$ of
the Iwasawa cohomology for $T_{\rm ar}$ and
change group variables by \eqref{eq:frarg}.
Indeed the inverse universal character then
gives precisely $(-t)\omega^{-e}$ on the
coefficients. Extend scalars from the local
pro-$p$ group ring to $R$, a finite free
extension. Apply \cite[Theorem~4.7]{LZloc}
to the full lattice before this change of
variables. The conditions are as in
Lemma~\ref{lem:frreg}, here also with infinite
unramified direction. The resulting analytic
rows have coefficients as in
Lemma~\ref{lem:frbase}. We keep the unramified
coefficients of the regulator itself. No division
by a period series is required in this definition.

On the cyclotomic line the unramified variable
specializes to the trivial character, since
\eqref{eq:frarg} is there purely cyclotomic.
Part (1) of \cite[Theorem~4.7]{LZloc}, with
unramified base $\mathbf Q_p$, gives exactly
the cyclotomic regulator used above. These
statements concern the image of a local class
under projection. Surjectivity onto all classes
on the line is unnecessary.

\begin{theorem}\label{th:frcentral}
Let $\mathcal U,\widetilde{\mathcal U}$ be the
two translated coordinates of \S\ref{sec:krsetup}
in the integral bases $w_0,w_1$. At $x_i$ there
write $u_i=\mathcal U(x_i)$,
$u'_i=\widetilde{\mathcal U}(x_i)$. Then with
the rows just specified and the transported
lattices,
\begin{equation}\label{eq:frcentral}
   |M^\Sigma(x_i,0)u_i u'_i|
     =|E_i(x_i,0) Z_\nu Z'_\nu|
     =|E_i(x_i,0) C_B S_g\,\mathcal I_i(0)|.
\end{equation}
Consequently, for a sufficiently deep fixed
$\psi$ as in Proposition~\ref{prop:frdiamond},
on one fixed closed $m$-disc for all large $i$
the functions
\begin{equation}\label{eq:frchoice}
 \mathcal M_i=\frac{M_i^\Sigma\circ A_i}{E_i\circ A_i},
 \qquad C_i=C_{B,i}S_{g_i},\qquad
 \mathcal I_i=\mathcal I(s_i,\cdot)
\end{equation}
are analytic and satisfy
$|\mathcal M_i(0)u_i u'_i|=|C_i\mathcal I_i(0)|$.
In particular the three factors on the left
of \eqref{eq:frcentral} are then nonzero.
\end{theorem}

\begin{proof}
On restriction to the line the two prime
localizations under Shapiro have the form
\[
      (a_0,a_1)\longmapsto
   (L_0a_0+L_1a_1,\ L_0a_0-L_1a_1),
\]
where $L_j$ are rational localizations at $p$
and we identify the two local coefficient spaces.
Indeed $c$ exchanges the two cosets after
identifying coefficients by its action on $T$,
and $\Psi(c)=1$. The two vectors in the coset
coordinates are $(1,1)$ and $(1,-1)$. Changing
to the inverse normalization changes only powers
of two. In the second column identify the
twisted representation with $V$ locally by
the inverse of Lemma~\ref{lem:frtwist}.
The projected differential is then carried to
the first basis up to the same $p$-unit for
both entries. In particular the relative minus
sign is unchanged.

Let $z_0^\Sigma,z_1^\Sigma$ be the supported
rational Kato classes on this component. In
generic cohomology they are
$\mathcal U w_0,\widetilde{\mathcal U}w_1$
respectively. By the definition in \S\ref{sec:sstatement}
their row values are the primitive row values
times $E^{[0]},E^{[1]}$, with the indicated
translations. This claim is an identity of maps
on the classes. No division of a specialized
value by an Euler factor is used. At the point
$x_i=(1+p)^{-t}\psi(1+p)-1$ the argument
\eqref{eq:frarg} is exactly $\nu$, since
$t\equiv a\bmod p-1$.

For clarity, first compute the wedge on the
line away from a nonzero global maximal minor
as in Lemma~\ref{lem:frbase}. There the
specializations of the two row maps are the
ones just described. By \eqref{eq:frbase}
the product $(\pi M^\Sigma)\mathcal U
\widetilde{\mathcal U}$ is $-2u$ times the
product of the supported row values, up to
the fixed unit from the twisted basis.
This is an equality of analytic functions on
the whole line. In fact it can first be written
using global cycles over $R$ after clearing the
chosen minor. The inverse determinant vectors on
the one-dimensional summands are cofactor cycles,
and the supported classes and all rows are
analytic there. Cancel the nonzero minor by
analytic uniqueness. It is immaterial whether
the minor vanishes at $x_i$. The unit $u$ is
integral and invertible by \eqref{eq:frbase}.

Evaluate this identity and use
Lemma~\ref{lem:freuler} for the first equality
in \eqref{eq:frcentral}. The second follows from
Theorem~\ref{th:frscalar} and
Proposition~\ref{prop:frdiamond}. Invert the
single product only on the common arc disc by
Lemma~\ref{lem:freuler}. The assertion follows
since $\mathcal I_i$ is invertible there, the
Petersson comparison gives $C_B\ne0$, and
$S_g\ne0$ by distinctness of the roots and
purity. The root ratio cannot equal $p$.
\end{proof}

\subsection{The remaining equality on the arc}

We obtain the following version of the reduction.
Use the representatives $\Delta_i=\Delta_v^\Sigma(T_i)$,
$F_i=L E_i H\mathcal P_i$ and $D_i=L\Delta_i$ of
Theorem~\ref{th:ftrankin}, with the convergences
there. We use the notation $\Delta_i$ for the
strict determinant before multiplying by $L$.
The choice of a different integral basis of
the strict determinant is absorbed by a power
series unit in the comparison below. Such
units are bounded by one on the open bidisc,
also when the basis depends on $i$.

The following is the identity to be supplied on one disc:
\begin{equation}\label{eq:frtarget}
 \big(M_i^\Sigma H (L\mathcal P_i)\big)\circ A_i
      = (L\Delta_i)\circ A_i\,
                   b_i\, C_{B,i}S_{g_i}\,\mathcal I_i .
\end{equation}
Here $b_i$ should be analytic with $\sup_i\|b_i\|<\infty$
and $|b_i(0)|\le1$. The $E_i$ have cancelled by
inverting only their restrictions to this disc.
The central equality by itself does not give this
identity of analytic functions.

\section{Continuing a product to the required curve}
\label{sec:frspade}

There is a way to use \eqref{eq:frtarget} which
only requires reciprocity on small products
through crystalline weights. We detail the
continuation since a degree of projection can
exceed the first weight at the specialization.
It will suffice to compare squares, and only
for selected degrees.

We keep a good comparison weight, again suppressing
$i$. Write $\mathscr T$ for the open character
disc of $\Gamma_w$ used in \S\ref{sec:ftrankin}.
It has coordinate $Y$ and weight map
\[
    v(\theta)=\varepsilon\rho(\theta),\qquad
    \rho(\theta)(1+p)=(1+Y)^{2r_0},
\]
where $\rho$ is trivial on the Teichm\"uller
group. This is a finite \'etale surjection on
character discs in characteristic zero. Indeed
after a disc automorphism it is a $p$-power map
on principal units. All preimages of such a unit
are principal units and the derivative is
nonzero. In particular there are local inverse
branches over $\mathbf C_p$ at every point.

Write $\Omega$ for the component of characters
$\kappa$ with finite part $\omega^{a+e}$. We use
\[
  x=\theta^{-1}\xi,\qquad
  \kappa=\varepsilon^t\omega^e\xi,\qquad
  \sigma=\varepsilon\kappa .
\]
This identifies the open bidisc with
$\mathscr T\times\Omega$ since $t\equiv a\bmod p-1$.
The weight of the first form $g$ varies as $u$
near $u_0=\varepsilon^k$. Let $V_0\subset\mathscr T$
be a small disc through a crystalline ordinary
theta point of weight $m_0+1$, $m_0>1$ divisible
by $2(p-1)r_0$, on the branch of the positive
weights used in \S\ref{sec:ftrankin}. Take a sheet
on which the weight map is invertible. Use the
analytic first functionals of $G^c$ and of the
ordinary theta family near the respective points.
These are simple lines by the same slope
and exact-level argument as above. In the
theta case this uses the unit root and the
distinct nonunit root. The tame conjugate of
the stabilized theta form has the same ordinary
system, by the ideal expansion at every positive
crystalline weight and then by continuation.

\begin{lemma}\label{lem:frwhole}
The second-input theta family $\mathcal H$ of
\eqref{eq:frdiamond} extends as a locally
overconvergent family on $\mathscr T$. In
particular the two analytic constructions in
\cite[\S4]{Loe} with $g$ first can be made on
this whole disc, with possible denominators
in the first weight alone for each fixed degree.
\end{lemma}

\begin{proof}
The series of \S\ref{sec:ktfamily} is the canonical CM
Hida family over the rank-one Iwasawa algebra
$\mathcal O[[\Gamma_w]]$ of \cite[\S\S4.1.6 and 4.2.2]{BSTW}.
The weight map here is the one displayed above, with arithmetic
reciprocity and inverse diamonds as specified in
\S\ref{sec:ktfamily}. The usual realization of Hida families
as coherent families of overconvergent ordinary forms
\cite[Introduction, \S1]{DR2} gives its local realization
on the open character disc. At the trivial character this does
not assert classical cuspidality; the specialization is as
in Proposition~\ref{prop:frdiamond}.
On small affinoids of the first weight, and admissible
parts of the finite flat second-weight preimage, apply the
fixed-degree construction of \cite[\S4]{Loe}. Its possible
denominator in degree $d$ is
$\prod_{j=2}^{2d}(\nabla_1-j)$, where
$\nabla_1=\log(u(1+p))/\log(1+p)$; the product is empty
in degree zero. These constructions agree on overlaps.
\end{proof}

In the notation of \cite[\S4]{Loe} let
$\mathcal S_d^{(1,2)}$ denote the spade expression
with the indicated forms in order, of degree
$d\ge0$. For modular weights $u_1,u_2$ it uses
\begin{equation}\label{eq:frsp}
 N^{-u_1+u_2+2d}\lambda_{1^c}
     \left(\Pi^{\rm oc}\left(
      G_2 (q\,d/dq)^d E^{[p]}_{u_1-u_2-2d}
                            \right)\right)
 \quad\text{at }\kappa=u_1\varepsilon^{-2-d}.
\end{equation}
Here $\Pi^{\rm oc}$ is the fixed-degree
overconvergent projection. Trace at tame level
$N$ is included in the functional. Write
$\mathcal D_\nu(u,\theta)$ for \eqref{eq:frdiamond}
with first modular weight $u$ and second form
$\mathcal H(\theta)$. Now the good weight $u_0$
is fixed for the desired restriction. In this
notation
\[
  \mathcal D_\nu(u_0,\theta(m))=\mathcal I_i(m)
\]
on the small $m$-disc. Indeed the simple
projection is the one on that branch, also
on the intervening classical good fibres, and
the normalized expansion determines the second
family. The degree is zero.

\subsection{Two small-product hypotheses}

Suppose $\mathcal G_1(\theta,\kappa)$ and
$\mathcal G_2(u,\theta,\kappa)$ are analytic on
$V_0\times\Omega$ and $U\times V_0\times\Omega$
respectively, with $U$ a small first disc at
$u_0$. We require the following comparisons
as meromorphic identities:
\begin{align}
  (\mathcal S_d^{(h,g)}(\theta))^2 &=
  \mathcal G_1(\theta,\rho(\theta)\varepsilon^{-1-d})^2 ,
                           \label{eq:frs1}\\
  (\mathcal S_d^{(g,h)}(u,\theta))^2 &=
  \mathcal G_2(u,\theta,u\varepsilon^{-2-d})^2 .
                           \label{eq:frs2}
\end{align}
In \eqref{eq:frs1} use $-1-d\equiv a+e\bmod p-1$,
and in \eqref{eq:frs2} use
$k-2-d\equiv a+e\bmod p-1$.
In each congruence it suffices to use any
infinite set of distinct nonnegative degrees.
In \eqref{eq:frs2} an identity of germs in
$u$ about $u_0$ suffices for each degree.
We discuss a way to obtain \eqref{eq:frs1}
and \eqref{eq:frs2} separately from the following
analytic argument.

\begin{proposition}\label{prop:frsmall}
Under \eqref{eq:frs1}, on $V_0\times\Omega$,
\begin{equation}\label{eq:frP}
             (L\mathcal P_i)^2=(L\mathcal G_1)^2 .
\end{equation}
Under \eqref{eq:frs2}, if analytic functions
$P,Q$ on $\mathscr T\times\Omega$ satisfy
\begin{equation}\label{eq:fronV}
    P(\theta,\kappa)^2=Q(\theta,\kappa)^2
                        \mathcal G_2(u_0,\theta,\kappa)^2
       \qquad\text{on }V_0\times\Omega ,
\end{equation}
then on the whole of $\mathscr T$ we have
\begin{equation}\label{eq:fronD}
    P(\theta,\rho(\theta)\nu)^2=
    Q(\theta,\rho(\theta)\nu)^2\,\mathcal D_\nu(u_0,\theta)^2 .
\end{equation}
No nonzero restriction hypothesis on $Q$ is needed.
\end{proposition}

\begin{proof}
For \eqref{eq:frP} first fix $d$ in
\eqref{eq:frs1} and take arbitrarily large
crystalline $m$ on the chosen sheet with
$m-d\ge k$ and $m+1>2d$. We can use the
progression $m_0+2(p-1)r_0p^j$ for $j$ large,
omitting zeros of $L$. At these points
$\sigma=\varepsilon^{m-d}$. The Fourier weight
exponents and the normalization at $N$ in
\eqref{eq:frsp} are exactly those in
Theorem~\ref{th:ftrankin}, by
\cite[Proposition~4.1]{Loe}. Explicitly the
summand for the factorization $ab$ with
$p\nmid ab$ has powers $a^d b^{m-d-k}$,
phase $\zeta_N^b+(-1)^{m+1-k}\zeta_N^{-b}$
and prefactor $N^{2d-(m+1)+k}$.
Here $a,b$ are temporary divisor variables.
The ordinary projector in the CM construction
leaves its first functional unchanged. Thus
the left side of \eqref{eq:frP} at these points
is the square of $L$ times the spade expression
squared. Use \eqref{eq:frs1} and uniqueness in
$\theta$ for the cleared identity. For each
$\theta$ the infinitely many resulting $\kappa$
have a subsequence of distinct points accumulating
in $\Omega$, by compactness of $\mathbf Z_p$
applied to $d$. This proves \eqref{eq:frP}.

For the other order take a first-weight parameter
$z$ vanishing simply at $u_0$. For fixed $d$,
a power $z^j$ clears the pole of $\mathcal S_d$
along $u_0$ by Lemma~\ref{lem:frwhole}. On
$V_0$ that pole is removable by \eqref{eq:frs2},
since an analytic square has no polar divisor.
The first $j$ coefficients after clearing are
analytic in $\theta$ on $\mathscr T$ and vanish
on $V_0$. Therefore they vanish everywhere.
The specialized spade expression is analytic
on the whole disc. Set
$\kappa_d=\varepsilon^{k-2-d}$. By
\eqref{eq:fronV} and \eqref{eq:frs2}, continuing
in $\theta$ gives
\[
          P(\theta,\kappa_d)^2
              =Q(\theta,\kappa_d)^2
                  \mathcal S_d^{(g,h)}(u_0,\theta)^2 .
\]

Choose distinct degrees converging $p$-adically
on a subsequence. Since their finite parts
are fixed, $\kappa_d/\nu$ tends to a character
of the principal units. Choose a local inverse
of $\rho$ near one preimage of this limit.
It gives distinct convergent lifts $\theta_d$
of $\kappa_d/\nu$ for the subsequence after
discarding finitely many terms. On the branch
of the intersection through $(u_0,\theta_d)$
we have
\[
                    \rho(\theta)=u\varepsilon^{-2-d}/\nu .
\]
The meromorphic spade and diamond functions
coincide there by \cite[Lemma~5.2]{Loe}, taking
the second weight affinoid large enough for
the translated image of a sufficiently small
first affinoid. This also follows by equality
of their two Fourier expressions at all large
classical first weights on that branch. Both
normalizations of $N$ have exponent $d-\nu-1$
in additive notation. The diamond is analytic
by degree zero and the spade is now regular
at $u_0$. Evaluate at the intersection and
continue from the accumulating $\theta_d$ to
give \eqref{eq:fronD}. We only continued the
product, without taking the value of a fraction
at any intersection.
\end{proof}

\subsection{A common vector on the small product}

The following consequence specifies the remaining
local calculation at crystalline points. On the
bidisc put
\[
  J=L\mathcal P_i,\qquad
  c_i=C_{B,i}S_{g_i},\qquad M=M_i^\Sigma,\qquad
  \Delta=\Delta_i .
\]
In this subsection $M$ denotes the analytic
determinant. Let $s(Y)$ be the normalized theta
projection of one fixed integral cuspidal
functional as in Corollary~\ref{cor:ftcmperiod}.
Use the same clearing denominator $L$ as in
Theorem~\ref{th:ftrankin}, chosen for the coordinates
of the idempotent, so $L s$ is analytic on
$\mathscr T$. Let $U_i^*$ be integral power series
units on the bidisc, allowing the same unramified
coefficients. One may also use analytic functions
on the whole bidisc bounded by one. The symbol
$U_i^*$ here is independent of the Kato coordinates.

\begin{theorem}\label{th:frpair}
Take the data of \S\ref{sec:krsetup} and one
sufficiently deep $\psi$ as in Theorem~\ref{th:frcentral}.
For all sufficiently large $i$ assume
\eqref{eq:frs1} and \eqref{eq:frs2}, with the
small products allowed to depend on $i$. Assume
on the small product $V_0\times\Omega$ the
meromorphic identity
\begin{equation}\label{eq:frlocal}
     (M\mathcal G_1)^2
        =(\Delta\, c_i\,s\,U_i^*\,\mathcal G_2(u_0,\cdot))^2 .
\end{equation}
Then \eqref{eq:frtarget} holds on one closed disc
for all large $i$ with the asserted bounds and
$b_i=\pm(Hs U_i^*)\circ A_i$.
\end{theorem}

\begin{proof}
Take $P=M H J$ and
$Q=\Delta\, c_i H(Ls)U_i^*$. These are analytic
on the full bidisc. Equation \eqref{eq:frP} and
\eqref{eq:frlocal} give \eqref{eq:fronV}.
Therefore \eqref{eq:fronD} holds, and on
\eqref{eq:ftarcs} it is exactly the square of
\eqref{eq:frtarget} with $b_i=(Hs U_i^*)\circ A_i$.
Near zero $s$ is regular and $|H(0)s(0)|\le1$
by Corollary~\ref{cor:ftcmperiod}. Since $Y$ on the
arc is independent of $i$, this gives both
required bounds after shrinking the common disc.
Its analytic ring has no zero divisors, so
changing each $b_i$ by an individual sign gives
\eqref{eq:frtarget}. This also works when both
sides are identically zero.
\end{proof}

There is a useful sufficient condition for
\eqref{eq:frlocal}. On a dense set of crystalline
$\theta$ in the sense of analytic uniqueness
in $V_0$, work over the field of meromorphic
functions in $\kappa$. Suppose generically
the global and $v$-local spaces have dimension
two in the determinant conventions of
Lemma~\ref{lem:frbase}. Keep the two first
rows $\lambda_v,\lambda_w$ of \eqref{eq:frarg}.
Let $\mu_v$ be a second row and suppose a
column $b$ satisfies
\[
 \lambda_v A_v b=0,\qquad
 \mu_v A_v b=x_*\ne0,\qquad
 \lambda_w A_w b=y_*.
\]
Put $d_*=\det(\lambda_v,\mu_v)$ in the local
determinant generator. It suffices to have
\begin{equation}\label{eq:frrows}
     (d_* y_*\,\mathcal G_1)^2
           =(x_* c_i s\,U_i^*\,\mathcal G_2(u_0,\cdot))^2 .
\end{equation}
Here $\Delta$ is represented using the same
generators, with any change by an integral
unit absorbed in $U_i^*$. In fact, completing
$b$ to a basis gives $M x_*=\Delta d_* y_*$
without any assumption that $\Delta\ne0$.
Multiplication and cancellation of $x_*^2$
therefore give \eqref{eq:frlocal}. Clear the
meromorphic denominators and continue by
uniqueness. For this last step one can omit
the exceptional fibres of a nonzero global
maximal minor. Some coefficient in the other
variable is nonzero, so its zeros have no
interior accumulation. A set accumulating in
the small disc still suffices. This criterion
does not assert the existence or the normalizations
of the column.

One need not prove $x_*\ne0$ if the calculations
are made before multiplying the two row formulas.
More precisely, drop that inequality and suppose
instead of \eqref{eq:frrows} that
\begin{equation}\label{eq:frthree}
  d_*=\ell\,\frac{C_B}{C_D}u_D,\qquad
  \ell\mathcal G_1=C_D s\,u_v x_*,\qquad
  y_*=S_g u_w\mathcal G_2(u_0,\cdot)
\end{equation}
with $C_D\ne0$, $\ell$ a nonzero meromorphic
function and $(u_D u_v u_w)^2=(U_i^*)^2$.
All these identities can be made on each
of the indicated crystalline fibres separately.
The individual factors $u_D,u_v,u_w$ are only
required to have the stated product there.
Then multiplication of $M x_*=\Delta d_* y_*$
by $C_D s u_v$ and cancellation of $\ell$
give \eqref{eq:frlocal} after squaring and
continuing. The three identities are now
sufficient even on a fibre with zero column.
No cancellation of $\mathcal G_1$, $s$ or
$\Delta$ is used.

\addtocontents{toc}{\protect\newpage}

\proofpart{VIII}{One class and two leading coefficients}
Theorem~\ref{th:flcommon} uses one Beilinson--Flach class in both orders. Here $s$ is the fixed ordinary functional evaluated on the CM idempotent.

\section{Local calculations for the regulator rows}
\label{sec:rgformal}

Let $p$ be odd and let $E$ be a finite extension of
$\mathbf Q_p$. Write $\Gamma_p=\operatorname{Gal}
(\mathbf Q_p(\mu_{p^\infty})/\mathbf Q_p)$,
$\varepsilon$ for the cyclotomic character and
$\mathcal H=\mathcal H_E(\Gamma_p)$ for the algebra
of locally analytic distributions. Its elements
are functions on the union of the $p-1$ open
character discs. Use the Robba ring $\mathscr R$
in $Z$, the ring $\mathscr R^+$ of series converging
on the open unit disc, and the operators
\[
  t=\log(1+Z),\quad
  \partial=(1+Z)\frac{d}{dZ},\qquad
  \varphi Z=(1+Z)^p-1,\quad
  \sigma Z=(1+Z)^{\varepsilon(\sigma)}-1.
\]
Let $\psi$ be the usual left inverse, so that
$\varphi\psi$ averages the translations of
$1+Z$ by $\mu_p$. On a module use the semilinear
extension determined by $\psi(f\varphi(x))=\psi(f)x$.

\begin{lemma}\label{lem:rglau}
Suppose $b\in E^\times\setminus p^{\mathbf Z}$.
If $f\in\mathscr R$ and $\psi f=b^{-1}f$, then
$f\in\mathscr R^+$. If $f\in\mathscr R[1/t]$
satisfies the same identity, then
$f\in\mathscr R^+[1/t]$. In the latter case its
Laurent series at $t=0$ is well-defined.
\end{lemma}

\begin{proof}
For the first assertion put
\[
       h(x)=\operatorname{res}_Z f(Z)(1+Z)^x
                        \frac{dZ}{1+Z}\qquad(x\in\mathbf Z_p).
\]
This is analytic near zero. On a fixed circle of
convergence of $f$, use the exponential of $xt$
for sufficiently small $x$. With $d t=dZ/(1+Z)$
one has
\[
   \operatorname{res}_Z (\psi f)g\,d t
        =\operatorname{res}_Z f(\varphi g)\,d t .
\]
Indeed on a sufficiently far outer annulus the
substitution $\varphi Z$ has degree $p$ and
$\varphi^*d t=p\,d t$, so applying $\varphi$
to the two functions on the left does not
alter the residue. Each translation used to form
$\varphi\psi f$ has degree one, fixes $d t$ and
fixes $\varphi g$. This proves the equality.
Consequently $h(px)=b^{-1}h(x)$. Comparison of
Taylor coefficients gives $h=0$ near zero, and
iteration extends this to $\mathbf Z_p$.
Taking $x=1,2,\ldots$ tests against all
polynomials $(1+Z)^{x-1}$ and kills the entire
negative Laurent part of $f$. For the second
assertion choose $N\ge0$ with $t^N f\in\mathscr R$.
Then $\psi(t^N f)=p^{-N} b^{-1} t^N f$.
Apply the first assertion with $p^N b$.
The local coordinate $t$ at zero now gives the
asserted Laurent expansion.
\end{proof}

For an unramified rank-one module with basis $e$
and $\varphi e=b^{-1}e$, $\Gamma_p$ acting trivially
on $e$, a $\psi$-fixed vector has the form $fe$
of the lemma. In particular
\begin{equation}\label{eq:rglin}
 \mathcal L_b(fe)=\mathcal M^{-1}\big((1-b^{-1}\varphi)f\big)e
\end{equation}
is defined without a norm bound on $b$. Here
$\mathcal M:\mathcal H\to(\mathscr R^+)^{\psi=0}$
is the Mellin transform, $\mu\mapsto\mu(1+Z)$
in operator notation. The map in \eqref{eq:rglin}
is injective since $\varphi f=bf$ for an analytic
$f\ne0$ would give $b=p^i$ from its first nonzero
coefficient. This extends the part of
\cite[Lemma~6.2.2 and (6.2.1)]{LZ} needed here.
Over a reduced affinoid with $b$ an analytic unit
the same inclusion and injectivity hold if the
numerical condition holds on a Zariski dense set.
One specializes the Laurent coefficients and,
for injectivity, all the Taylor coefficients.

For a character $\nu$ set
$(\operatorname{Tw}_{\nu}F)(\kappa)=F(\nu\kappa)$.
Let $\nabla$ be the analytic weight, taking value
$j$ at $\varepsilon^j$, and put
$\ell_{[r]}=\prod_{i=0}^{r-1}(\nabla-i)$ for
$r\ge0$, including $\ell_{[0]}=1$.
We will use
\begin{equation}\label{eq:rgt}
 \mathcal M^{-1}(t^r f)
     =\ell_{[r]}\operatorname{Tw}_{\varepsilon^{-r}}
                          \mathcal M^{-1}(f),
       \qquad f\in(\mathscr R^+)^{\psi=0}.
\end{equation}
Indeed $\partial$ corresponds to
$\operatorname{Tw}_{\varepsilon}$ and $t\partial$
to $\nabla$. Apply $t\partial$ to
$\partial^{-1} f$ and iterate, using
$\operatorname{Tw}_{\varepsilon^{-1}}\nabla=\nabla-1$.
This is the calculation of
\cite[Proposition~3.1.4]{LVZ} on functions.
Equivalently $\mathcal M^{-1}(f)(\varepsilon^j)=
j![t^j]f$ for $j\ge0$. In particular
\eqref{eq:rgt} multiplies the value at $j-r$
by $j!/(j-r)!$ when $j\ge r$.

\section{The cohomological normalization}
\label{sec:rgcomparison}

Write $D(V)=D^\dagger_{\rm rig}(V)$ for a
$p$-adic representation of $G_{\mathbf Q_p}$.
In this section $D(V)$ always denotes the module
over the Robba ring. Let $D_{\rm et}(V)$ denote
the classical module over the field of norms
coefficient ring, with its $\psi$-fixed part
embedded in $D(V)$ by overconvergence.
We fix the same compatible roots of unity, the
same cyclotomic character and the action
$[\sigma]^{-1}$ on the variable coefficient in
each deformation. There are two descriptions
to compare:
\begin{enumerate}
\item The Fontaine isomorphism from
$D_{\rm et}(V)^{\psi=1}$ to classical cyclotomic
Iwasawa cohomology, used for the Wach regulator
in \cite[Theorem~2.5 and Appendix~B]{LZloc}.
\item The analytic Iwasawa complex
$[D(V)\xrightarrow{\psi-1}D(V)]$ in degrees
one and two, used in \cite[\S6.1]{LZ}.
The first group is $D(V)^{\psi=1}$.
\end{enumerate}
We need the specialization of the second description
on the image of the first. This is sensitive to
the generator when one writes down a Herr cocycle.

Choose $\gamma_1$ in the principal subgroup
$\Gamma_1$ with $\log_p\varepsilon(\gamma_1)=p$.
Choose a generator $\gamma$ of $\Gamma_p$ with
$\gamma^{p-1}=\gamma_1$, using a generator of the
finite factor. There is no $p$-torsion in
$\Gamma_p$. As in \cite[Definition~2.3.3]{KPX},
the two differentials of the Herr complex for
$\psi,\gamma$ are
\[
   u\longmapsto((\psi-1)u,(\gamma-1)u),\qquad
   (a,b)\longmapsto(\gamma-1)a+(1-\psi)b .
\]
The comparison from the $\varphi$-complex is
$(a,b)\mapsto(-\psi a,b)$ in degree one.

\begin{lemma}\label{lem:rgcmp}
For $y\in D(V)^{\psi=1}$ and a cyclotomic
character $\kappa$ of $\Gamma_p$, the analytic
specialization is represented by
\begin{equation}\label{eq:rgcoc}
              (0,y\otimes e_{\kappa^{-1}})
           \quad\text{in } C^1_{\psi,\gamma}(D(V)(\kappa^{-1})).
\end{equation}
Here $e_{\kappa^{-1}}$ is the standard twisting
basis. When $y$ comes from the classical
$\psi$-fixed module and $\kappa=\varepsilon^j$,
this represents precisely the specialization of
its Fontaine class at $\kappa$.
\end{lemma}

\begin{proof}
Use \cite[Proposition~4.2.3, Theorem~4.4.8 and
Corollary~4.4.11]{KPX}. In the Herr complex for
the cyclotomic deformation, projection to the
$\gamma$-coinvariants on the second coordinate
of a degree-one cochain is the map to the
$\psi$-complex. In the coinvariants the group
ring variable acts by the original $\Gamma_p$
action on the module. Explicitly, send $(a,b)$
to the image of $b$ and the degree-two term to
minus its image, with degree zero sent to zero.
These signs commute with the differentials.
Thus $(0,y\otimes 1)$ represents $y$ before
evaluation, giving \eqref{eq:rgcoc} afterwards.
Use the natural Galois comparison of
\cite[Proposition~2.3.7]{KPX} with this convention.

For the classical assertion start at
$K_1=\mathbf Q_p(\mu_p)$ and take $j=0$.
For $y$ as in the assertion choose
$x\in D(V)^{\psi=0}$ with
$(\gamma_1-1)x=(\varphi-1)y$ and choose $b$
in the period ring with $(\varphi-1)b=x$,
as in \cite[Proposition~I.5]{BerExp}.
The Herr pair $(x,y)$ represents the cocycle
\[
   \sigma\longmapsto
       \frac{\sigma-1}{\gamma_1-1}y-(\sigma-1)b .
\]
Indeed the first term is the inflated group
cocycle determined by its value $y$ on
$\gamma_1$ and subtracting the coboundary of
$b$ kills its $\varphi-1$ image. This is
Berger's formula, since the unit part of
$\log_p\varepsilon(\gamma_1)$ is one. Its
image in the $\psi$-complex is $(0,y)$.
By \cite[Theorem~II.8]{BerExp} this is the
level-one Fontaine class.

Restricting \eqref{eq:rgcoc} for the trivial
character from $\mathbf Q_p$ to $K_1$ replaces
the second coordinate by
$\sum_{i=0}^{p-2}\gamma^i y$, as follows by
summing the group cocycle from $\gamma$ to
$\gamma^{p-1}$. The same result follows from
restriction after corestriction of the level-one
Fontaine class. Restriction is injective over $E$
since the degree is $p-1$. Thus the two classes
agree over $\mathbf Q_p$. For the twist replace
$y$ by $y\otimes e_{-j}$ with its diagonal action,
using the compatibility of the Fontaine map with
cyclotomic twists in \cite[Appendix~B]{LZloc}.
In particular the sum in the restriction argument
acts on the twisting basis too.
\end{proof}

We next give a coefficient formula which avoids
any comparison of two choices of the analytic
Iwasawa isomorphism away from classical classes.
Let $V$ be crystalline of nonnegative Hodge--Tate
weights, with $\mathbf Q_p(1)$ of weight one.
Suppose the eigenvalues of $\varphi$ on
$D_{\rm cris}(V)$ are $\rho_i^{-1}$, distinct
with $\rho_i\notin p^{\mathbf Z}$. Enlarge $E$
to contain them. Use the crystalline comparison
\[
  \iota:D(V)\hookrightarrow
             \mathscr R[1/t]\otimes_E D_{\rm cris}(V)
\]
which is an isomorphism after inverting $t$,
with $\Gamma_p$ trivial on the crystalline factor.
For clarity, the invariants description of
\cite[\S I.4]{BerExp} gives the map in the
reverse direction before inversion of the
comparison matrix. Invariant vectors independent
over $E$ are independent over the Robba fraction
field, by the shortest relation argument since
that field has $\Gamma_p$-invariants $E$.
Indeed differentiating the invariance on an
annulus gives $t\partial f=0$ for an invariant
fraction. In the determinant, a crystalline
character is an unramified character times a
cyclotomic power, so any nonzero invariant
determinant vector is a scalar times a power
of $t$ in the corresponding basis. This makes the
matrix invertible over $\mathscr R[1/t]$.
It respects $\psi$, with $\varphi^{-1}$ on the
crystalline factor in the formula for $\psi$.
For $y\in D(V)^{\psi=1}$ every coordinate
$f_i$ of $\iota(y)$ therefore satisfies
$\psi f_i=\rho_i^{-1}f_i$. By
Lemma~\ref{lem:rglau} the expression
\begin{equation}\label{eq:rgmom}
  \mathcal E_j(y)=j!\,[t^j](1-\varphi)\iota(y)
             \in D_{\rm cris}(V),\qquad j\ge0,
\end{equation}
is defined even before proving regularity at
the other zeros of $t$.

\begin{proposition}\label{prop:rgeval}
Suppose $y\in D(V)^{\psi=1}$ and a classical
Iwasawa class $z\in H^1_{\rm Iw}
(\mathbf Q_p(\mu_{p^\infty}),V)$ have the same
specialized class at $\varepsilon^j$, $j\ge0$.
Then the full Perrin--Riou regulator satisfies
\[
              \mathcal L_V(z)(\varepsilon^j)=\mathcal E_j(y).
\]
It suffices that $z$ be a lift after scalar extension
and localization at the point.
\end{proposition}

\begin{proof}
Let $x$ be the classical $\psi$-fixed vector for
$z$. We first take an actual classical class. By
Lemma~\ref{lem:rgcmp}, the difference of the
two pairs \eqref{eq:rgcoc} is a coboundary.
It follows that
\[
   y-x=(\varepsilon(\gamma)^{-j}\gamma-1)u,\qquad
                         u\in D(V)^{\psi=1}.
\]
By Lemma~\ref{lem:rglau} the coordinates for $u$
have Laurent expansions in $t$. The operator
$\gamma$ acts on their coefficient of degree $j$
by $\varepsilon(\gamma)^j$, also after applying
$1-\varphi$. Thus $\mathcal E_j(y)=\mathcal E_j(x)$.

No eigenvalue is one, so $V$ has no trivial
quotient. By \cite[Theorem~2.6 and Appendix~B]{LZloc}
the classical class belongs to the Wach module.
The defining formula in \cite[proof of
Proposition~3.1.4]{LVZ} is
$\mathcal L_V(z)=\mathcal M^{-1}((1-\varphi)\iota(x))$,
with the argument of the inverse Mellin transform
regular on the open disc. The coefficient formula
now proves the equality. For a linear combination
of lifts use their evaluated coefficients in the
same argument. Inverting functions nonzero at the
point is permitted by clearing them first.
\end{proof}

At the points below such local lifts exist.
In fact the obstruction is a specialization of
local $H^2_{\rm Iw}$, and the specialized $H^2$
is dual to $H^0(\mathbf Q_p,V^\vee(1+j))$,
which vanishes by the excluded eigenvalues.
For example, apply derived base change to a local
perfect Iwasawa complex in degrees $0,1,2$.
Its top cohomology commutes with base change,
so vanishes in the local ring by Nakayama.
Ordinary specialization on $H^1$ is then
surjective by the two-term resolution at the
character on the cyclotomic component.

\section{The two line formulas}
\label{sec:rglines}

Suppose $V$ satisfies the assumptions before
\eqref{eq:rgmom} and has a triangulation of the
following form, writing $\mathscr R(b^{-1})$
for the module of \eqref{eq:rglin}:
\begin{equation}\label{eq:rgtri}
 0\longrightarrow
    \mathscr R(b^{-1})(r)\xrightarrow{i}D(V)
      \xrightarrow{q}\mathscr R(a^{-1})
         \longrightarrow0,\qquad r\ge1 .
\end{equation}
The crystalline eigenvalues are $a^{-1}$ and
$p^{-r}b^{-1}$. Choose a basis $e$ of the
untwisted submodule and $e'$ of the quotient.
Let $d_+$ be the image of $t^{-r}e\otimes e_r$
in the crystalline space, and $d_-$ the unique
eigenvector lifting $e'$. These are a basis,
since crystalline invariants after inverting
$t$ are left exact and the three dimensions are
$1,2,1$.

For $y\in D(V)^{\psi=1}$ let
$\mathcal L_V^{\rm an}(y)$ denote the full
regulator obtained by analytic extension on
Iwasawa cohomology, via \cite[Corollary~4.4.11]{KPX}.
Equivalently extend the ordinary regulator on
each affinoid of character space using the
deformation in \cite[Corollary~6.1.4]{LZ}.
Write $[\,\cdot\,]_\pm$ for the two coordinates.
Let $L_b$ and $L_a$ denote the scalar functions
of \eqref{eq:rglin} in the bases $e,e'$.

\begin{theorem}\label{th:rglines}
There are identities on the full cyclotomic
character space as follows.
\begin{enumerate}
\item For arbitrary $y$,
\[
       [\mathcal L_V^{\rm an}(y)]_- = L_a(q y).
\]
\item If $q y=0$, write $y=i(u\otimes e_r)$.
Then $u$ is $\psi$-fixed and
\[
 \mathcal L_V^{\rm an}(y)
       = \ell_{[r]}\operatorname{Tw}_{\varepsilon^{-r}}
                           L_b(u)\cdot d_+ .
\]
In particular the quotient by $\ell_{[r]}$ of
the positive coordinate in this case extends
analytically across every zero of $\ell_{[r]}$.
\end{enumerate}
\end{theorem}

\begin{proof}
The evaluation of the analytic extension at
$\varepsilon^j$, $j\ge0$, can be computed using
any lift of the specialized class, by the local
base change above and \cite[Theorem~4.4.8]{KPX}.
More explicitly the classical Iwasawa module
over the coefficient field is finitely generated
over $E\otimes\mathbf Z_p[[\Gamma_p]]$, and on
an affinoid its base change is generated by the
images of these generators. Take the evaluated
linear combination of them. Its specialized class
is \eqref{eq:rgcoc} by the base change in that
theorem. Thus Proposition~\ref{prop:rgeval}
computes the evaluation by $\mathcal E_j(y)$.

For the quotient, projection of $(1-\varphi)\iota(y)$
to the $d_-$ coordinate is exactly the coefficient
of $(1-\varphi)q y$ in $e'$. It is regular on
the whole disc by Lemma~\ref{lem:rglau}. Its
Mellin inverse therefore gives the first identity
at every such integer.

For the inclusion write $u=f e$. The basis
$e_r$ of the cyclotomic twist has trivial
$\varphi$ action in the Robba module, so
$\psi f=b^{-1}f$ and $f\in\mathscr R^+$.
In crystalline coordinates,
\[
       \iota(y)=t^r f d_+,\qquad
       (1-\varphi)\iota(y)=
          t^r(1-b^{-1}\varphi)f\,d_+ .
\]
The $p^r$ from $\varphi(t^r)$ cancels the
$p^{-r}$ on $d_+$. Apply \eqref{eq:rgt} and
\eqref{eq:rgmom}. The result agrees at every
$j\ge0$, including $0\le j<r$. On each finite
component these integers contain an infinite
sequence accumulating at an interior point.
Analytic uniqueness proves both identities,
and the extension assertion follows from the
explicit right-hand side.
\end{proof}

In particular the two formulas do not assert that
a Perrin--Riou logarithm of a general triangulated
module is exact on short exact sequences. They use
the quotient in the first identity and a vector
already lying in the submodule in the second.

\subsection{Removal of an external cyclotomic twist}

If the coefficient representation is $V(m)$ and
one wants the row for $V$ at $\kappa\varepsilon^{-m}$,
first remove the factor $e_m$ from the analytic
Iwasawa vector. Indeed $\psi$ is unchanged by
this operation, and \eqref{eq:rgcoc} for the
twisted vector at $\kappa$ is \eqref{eq:rgcoc}
for the original vector at $\kappa\varepsilon^{-m}$
under the natural identification of the two
coefficient representations. Thus the quotient
formula for $V$ gives exactly the reparametrized
untwisted rank-one logarithm. Taking a crystalline
regulator for $V(m)$ instead would change the
problem by introducing another product of
logarithms. This distinction is needed at the CM
prime of positive weight.

\section{The two split primes}
\label{sec:rgsplit}

Let $g$ be a newform of weight $k\ge2$, level $M$
prime to $p$ and character $\chi_N$. Set $r=k-1$.
Choose a simple root $\alpha$ of slope less than
$r$ and let $\beta$ be the other root, so
$\alpha\beta=\chi_N(p)p^r$. Write $V=M(g)^*$
in the conventions of \cite[Definition~3.4.1]{LZ}. We take $M\ge5$.
Here $r$ is a weight index, independent of the
conductor exponent in \S\ref{sec:frreg}. Both
the simplicity and strict slope conditions
of \cite[Definition~4.6.3]{LZ} hold.
The triangulation
for $g_\alpha$ in \cite[Theorem~6.3.2]{LZ}
has parameters
\[
                 a=\alpha,\qquad b=\beta/p^r
\]
in \eqref{eq:rgtri}. All comparisons are over the
coefficient field, transported by the same
stabilization isomorphism to $V$. The positive
submodule has crystalline eigenvalue $1/\beta$,
the quotient has eigenvalue $1/\alpha$. The
convention permits a nonordinary $g$ and does
not require $k<p$.

Let $K$ be imaginary quadratic of discriminant
$-D$ prime to $p$, with $p=wv$ split. We use
the canonical ordinary CM family of \S\ref{sec:frspade},
ramified at $w$. At one of its crystalline points of weight
$m+1$, $m>r$ a multiple of $p-1$, write $h_m$
for the underlying newform, $\theta$ for its
inducing Galois character, and $A,B$ for the
roots with $A$ a unit, $AB=p^m$. At the two
primes the restrictions are
\[
         \theta_v=\nu_v,\qquad
         \theta_w=\varepsilon^m\nu_w,\qquad
   \nu_v(\mathrm{Fr}_p)=A,\qquad
   \nu_w(\mathrm{Fr}_p)=B/p^m=A^{-1}
\]
in arithmetic reciprocity, with $\nu_z$
unramified. Use the two local identifications
transported by complex conjugation $\tau$, with
the same choice of roots of unity in the two
local fields. Set $V_z=V\otimes\nu_z$.

\begin{lemma}\label{lem:rgpure}
All the eigenvalues for $V_v,V_w$ and the
untwisted parameters of both rank-one pieces of
either module satisfy the exclusions above.
\end{lemma}

\begin{proof}
For $\rho=\alpha,\beta$ one has
$0\le v_p(\rho)\le r$. The parameters inverse
to the eigenvalues are $A\rho$ and $B\rho/p^m$.
Both valuations are in $[0,r]$, whereas their
complex absolute values are $p^{(m+r)/2}$ and
$p^{(r-m)/2}$, respectively, by purity. In the
first case the exponent is larger than $r$ and
in the second it is negative. Hence these numbers
are not integral powers of $p$. Multiplication
by a power of $p$ and inversion preserve this
property. This includes odd $k$.
\end{proof}

Let $\kappa$ be the variable in the cyclotomic
distribution of the Beilinson--Flach class,
before the shift by one in the Rankin argument.
After removing the CM twists, the two arguments
of the full regulators are
\begin{equation}\label{eq:rgargs}
              \kappa_v=\kappa,\qquad
              \kappa_w=\kappa\varepsilon^{-m}.
\end{equation}
Indeed the coefficient over $K$ is
$V|_{G_K}\otimes\theta\kappa^{-1}$. The CM
factor of the local tensor at $p$ splits into
the positive line at $w$ and the quotient at
$v$. Fix a vector on the first line and its
conjugate on the second. After the respective
unramified period identifications, write
$\lambda_z$ and $\mu_z$ for the coordinates of
the full regulator in the $\alpha^{-1}$ and
$\beta^{-1}$ directions of $V$, with the twist
by $\nu_z$ understood. Thus $\lambda_z$ is the
coordinate with sign $-$ in Theorem~\ref{th:rglines}.

\section{The lattice in the local determinant}
\label{sec:flscale}

We now fix the simultaneous normalizations. We
use the data of \S\S\ref{sec:frreg}--\ref{sec:frspade}. In particular,
take $\gamma^\pm$ primitive in the two Betti
sign lines for the lattice used there. Put
$\mathfrak t=\log([\xi_p])$ in the crystalline
period ring for the chosen system $\xi_p$ of
roots of unity. It corresponds to $t$ in
\S\ref{sec:rgformal}. In the rest of this
section $t_0$ denotes the integer called $t$
in \eqref{eq:frarg}. Write $\mathcal O$ for the
coefficient DVR and $\widetilde{\mathcal O}$
for its extension by the completed unramified
integers, choosing a factor when necessary.

The rational identification
\begin{equation}\label{eq:flpair}
              V(g^*)(r)\ \longrightarrow\ M(g)^*
\end{equation}
is made by the untwisted cup product between
opposite Hecke systems, with $r$ Tate twists
on the first space. More precisely we send $y$
to the functional $x\mapsto\langle x,y\rangle$
with the twists understood. We use the
normalized symmetric-power pairing of
\S\ref{sec:frbetti}. Indeed on the coefficient
system of degree $k-2$ its target is the
$-(k-2)$ twist, and integration on the curve
adds $-1$. On pure powers its value is the
$(k-2)$-nd power of the base pairing. Thus
this is the duality of \cite[Definition~3.4.1]{LZ}
using the rational map from symmetric tensors
to divided powers given by averaging. In
particular we compute the twist from the
coefficient system in that definition. We
do not use the parenthetical identification
with twist one following the definition in
arbitrary weight. Perfection over the field
on these two systems follows from Poincar\'e
duality and the characteristic-zero new
decomposition. We transport the lattice
$T_{\rm ar}$ with \eqref{eq:flpair}. No
identification of two integral modular
cohomology quotients is made.

Take as $e_\alpha$ the projection of
$\omega_{g^*}$ with its crystalline twist
as in \S\ref{sec:frreg}, and take any nonzero
$e_\beta$ in the other crystalline line.
Take the basis of the quotient and that of
the untwisted inclusion in \eqref{eq:rgtri}
so that $d_-=e_\alpha$ and $d_+=e_\beta$.
In particular the first of the full rows
is precisely the one in that reference.
Write $W_M$ for its Fricke correspondence.
The alternating form $[\ ,\ ]_W$ on the
untwisted realization has target the
$-r$ twist. On $V$ it has target the $r$
twist, over an unramified field containing
the tame roots used for the marking.
Use the Tate basis to read the value on
$\gamma^+\otimes e_r,\gamma^-\otimes e_r$
as $C_B$. On $D_{\rm cris}(V)$ read the
value in the basis $\mathfrak t^{-r}e_r$ of
the target as $[\ ,\ ]_{\rm dR}$, and set
\[
                 C_D=[e_\alpha,e_\beta]_{\rm dR}.
\]
This form has the same normalization by
functoriality of comparison for cup, trace
and the Fricke correspondence. Indeed that
correspondence is defined after adjoining
$\mu_M$, unramified at $p$. Equivalently to
evaluate $[\ ,\ ]_{\rm dR}$ on a determinant
vector, first apply $\mathfrak t^r\det(\mathrm{can})$,
where $\mathrm{can}$ maps crystalline to
Galois vectors over $B_{\rm cris}$, then
evaluate the Galois pairing in the Tate basis.
This also shows $C_D\ne0$. If $\omega$ is
the twisted differential, then
$[e_\beta,\omega]_{\rm dR}=-C_D$.

Use $R,P_v,w_P$ as in \S\ref{sec:frsupport}.
Take the two regulator rows $\lambda_v,\mu_v$
in this order, transported from $T_{\rm ar}$
by the character
\[
        x\longmapsto\varepsilon^{t_0}\omega_{\rm T}^e x|_v
\]
where $\omega_{\rm T}$ is the Teichm\"uller
character. Write $\ell_v$ for the pullback of
$\ell_{[r]}$ on principal cyclotomic inertia.
Use the full local determinant vector $w_P$
to measure $d_*=(\lambda_v\wedge\mu_v)(w_P)$
at generic rank.

\begin{theorem}\label{th:flscale}
With these choices there is a unit
$u_D\in\widetilde{\mathcal O}[[\Gamma_K]]^\times$
such that
\begin{equation}\label{eq:flscale}
              d_*=\ell_v\,\frac{C_B}{C_D}\,u_D .
\end{equation}
On each crystalline fibre of
\S\ref{sec:rgsplit}, in the variables of
\S\ref{sec:frspade}, the logarithmic factor is
$\ell_{[r]}(\kappa)$. This gives the first
identity of \eqref{eq:frthree} with a unit on
the whole bidisc.
\end{theorem}

\begin{proof}
First work on the full local tower of all
$p$-power roots and the unramified
$\mathbf Z_p$-extension, over $\mathbf Q_p$.
Write $\mathcal A$ for its integral Iwasawa
algebra. The representation $V$ is crystalline
of weights $0,r$. Apply \cite[Definitions
3.3.1 and 4.1.3, Theorem~4.2.1 and
Corollary~4.3.8]{LVZ} to $T_{\rm ar}$.
After extension to $\widetilde{\mathcal O}$,
the determinant of this full regulator divided
by $\ell_{[r]}$ induces an isomorphism
\[
 \det\nolimits_{\mathcal A}^{-1}
        R\Gamma_{\rm Iw}(\mathbf Q_p,T_{\rm ar})
    \ \xrightarrow{\ \sim\ }\
     \mathcal A\otimes_{\mathcal O}
             \det\nolimits_{\mathcal O}D_{\rm cris}(T_{\rm ar}).
\]
Here the right side uses the lattice in that
reference. The direction follows by moving the
cohomological determinant in the codomain of
their $\Theta$ to the domain. Generically
it sends the degree-one exterior vector by
the usual determinant of the regulator after
division. Thus passage to a free part of
degree one has introduced no missing factor
from degree two.

The de Rham determinant comparison of
\cite[Theorem~4.4.1]{LVZ} identifies the
right-hand lattice in this formula with
the corresponding determinant of $T_{\rm ar}$
after the same extension. In \cite[\S\S2.3--2.4]{LVZ}
the comparison is $\mathfrak t^r\det(\mathrm{can})$
in our setting. Indeed the Weil representation
is unramified with zero monodromy, so its
epsilon factor for the indicated character of
conductor zero is one. It follows that the
image of an integral generator under the two
successive maps is a unit times
$(\gamma^+\otimes e_r)\wedge(\gamma^-\otimes e_r)$.
This is a basis since $2$ is invertible.
Applying the alternating form now evaluates
the image as a unit times $C_B$. On the
crystalline side the same evaluation is
the corrected coordinate determinant times
$C_D$. This argument does not assert that
either alternating form is unimodular.

Take the component $t_0+e$, translate the
principal variable and extend the local
group ring to $R$ as in \S\ref{sec:frsupport}.
Projection to this component is a direct
summand over the integers. Translation is
an integral isomorphism, and the extension
from the open local image is finite free.
By inverse Shapiro and perfect base change,
the source generator becomes one for $P_v$,
differing from $w_P$ by a unit of $R$.
These operations preserve the corrected
isomorphism and give \eqref{eq:flscale}.
In the coordinates $x=\theta^{-1}\xi$,
$\kappa=\varepsilon^{t_0}\omega_{\rm T}^e\xi$,
the inducing character is unramified at $v$,
so only $\kappa$ occurs on principal inertia.
The change of coordinates preserves integral
power series units. This proves the last
assertion.
\end{proof}

\subsection{Specializing the rows}

For precision about the scalar in the rank-one
formulas, use a local vector $a_z$ of the
unramified twist $\nu_z$ and a crystalline
basis $q_z a_z$ of it. Thus $q_z$ is a nonzero
unramified period with arithmetic Frobenius
acting on the period coefficient by
$\nu_z(\mathrm{Fr}_p)^{-1}$. The period can
be chosen a unit. For instance take the
resolvent of a trace-compatible integral
normal basis, normalized at level zero by one,
and evaluate it with the character or inverse
giving the stated action, as in
\cite[\S3]{LZloc}. In fact the resolvent with
terms $\tau(d_n)[\tau^{-1}]$ transforms by
$[\mathrm{Fr}_p]$ under arithmetic Frobenius
and has augmentation one. Thus this convention
allows choices $q_z$ which are evaluations of
units on the entire character space when the
unramified parameter varies through pro-$p$
characters. One may also keep these periods
as explicit factors.

\begin{corollary}\label{cor:flrows}
On the above crystalline fibres let $y_v,y_w$
be the analytic local classes with unramified
coefficients $V_z$, the external $m$-twist at
$w$ having been removed. Use crystalline bases
$e_\alpha\otimes q_z a_z,e_\beta\otimes q_z a_z$
for the two line formulas. Suppose $q y_v=0$
in the quotient of \eqref{eq:rgtri} for $V_v$.
Write $R_v$ for the twisted-back scalar
$\operatorname{Tw}_{\varepsilon^{-r}} L_{A\beta/p^r}$
of the positive class with its $r$-twist removed,
and $R_w$ for the scalar $L_{\alpha B/p^m}$
of $q y_w$. In the latter scalar put the
argument $\kappa\varepsilon^{-m}$. The full
rows of \S\ref{sec:frsupport}, with their original
unramified coefficients, give
\begin{equation}\label{eq:flrows}
       \lambda_v(y_v)=0,\quad
       \mu_v(y_v)=q_v\ell_{[r]}(\kappa) R_v,\quad
       \lambda_w(y_w)=q_w R_w .
\end{equation}
Here the rows on a fibre are taken by analytic
base change wherever the degree-one groups
specialize, in particular at generic local
rank. The identities extend as identities of
the corresponding cyclotomic regulators.
\end{corollary}

\begin{proof}
Apply \cite[Theorem~4.13]{LZloc} or
\cite[Definition~3.2.2 and Proposition~3.2.3]{LVZ}
to the unramified character $\nu_z$ in
\eqref{eq:rgargs} and project to the cyclotomic tower.
The crystalline identification sends $e\otimes a_z$
to $q_z^{-1}(e\otimes q_za_z)$, so the original
coordinate is $q_z$ times the new one. Generic base
change holds by Lemma~\ref{lem:frbase} (the
degree-zero and degree-two terms split off).
Apply Lemma~\ref{lem:rgpure} and
Theorem~\ref{th:rglines}, using the inclusion at $v$
and the quotient at $w$ after the twist removal
\eqref{eq:rgargs}. Only the first contributes
$\ell_{[r]}$; analytic uniqueness extends the identities.
\end{proof}

\section{Transport from the ordinary tower}
\label{sec:flcm}

For the CM factor take $D=D_K$ and the hypotheses and
choices of \S\ref{sec:ktcm}. Restrict to $m\ge4$,
$m>r$, $p-1\mid m$, off the clearing denominator.
There are arbitrarily large such weights on every
sheet used below. We record the precise relationship
between the levels used by the ordinary projection and
by the finite-slope calculation.

On a subgroup-level vector the two tests are pairings with
\begin{equation}\label{eq:flcmdef}
       P_A^*\omega_{h_m},\qquad
        \frac{P_A^*\eta_{h_m}^{A}}{\lambda_D(h_m) S_h}
\end{equation}
with adjoints and the holomorphic lift understood
as in \eqref{eq:ktcmtests}. The second functional uses
the quotient of the dual. Projection to it from the
holomorphic lift is an isomorphism, since the positive
line of the dual has strictly positive weight and the
quotient has weight zero. Write $a_w$ for the first
classical vector of Corollary~\ref{cor:ktcmcolumn}
and $a_v=\tau a_w$, with $\tau$ complex conjugation,
before using the local frames. In the following, when
these vectors occur at subgroup level they are pushed
there by $j^\vee$. At good level they are pushed by
$P_{A*}j^\vee$. In particular this transports one
global isomorphism to both places. All these maps are
Galois equivariant and are isomorphisms on the chosen
eigenspaces over the coefficient field. For the first
map use $j^\vee j=p-1$ on the trivial diamond component,
and for the second use the stabilization isomorphism
of \cite[p.~13]{LZ} (or the nonzero pairing with the
stabilized differential and simplicity).

Thus \eqref{eq:flcmdef} on the images gives the
two exact valuations and scalars of
Corollary~\ref{cor:ktcmcolumn}. Explicitly, with
$\mathfrak w_h,\mathfrak n_h$ denoting the transported
functionals,
\begin{equation}\label{eq:flcm}
 \mathfrak w_h(q_w a_w)=u_+(\theta),\qquad
 \mathfrak n_h(q_v\operatorname{pr}^- a_v)=s(\theta).
\end{equation}
Here $s=\mathcal F_c(e_h)$ is the projection of
one fixed integral cuspidal functional, $Ls$ is
integral and $|H(0)s(0)|\le1$ with $s$ regular near
zero. Write $\mathfrak d$ for the power series unit
giving $\lambda_D(h_m)^2$. Use $q_w,q_v$ obtained
from the integral resolvent of \S\ref{sec:flscale}
by evaluating at $U'$ and $(U')^{-1}$ in the localized
cuspidal algebra. Indeed $U'-1$ belongs to the maximal
ideal by the weight-one specialization and the
normalized ordinary ideal expansion. These substitutions
therefore converge. They give the respective Frobenius
multipliers $A,A^{-1}$ on the CM system. Their images
and $u_+$ are power series units over the completed
unramified coefficient integers. This fixes the
frames used in Corollary~\ref{cor:flrows}.

In particular we never divide a pushed generator-level
class by $p-1$. There is a useful check on this rule.
On the generator-level Fricke differential the second
functional gives $(p-1)A$ by Proposition~\ref{prop:ktcmtests}.
On its trace it gives the same value by adjunction.
On the subgroup-level Fricke differential alone it gives
$A$. The factor between these last two arguments is
exactly the degree of the generator cover.

\section{Normalization of the finite-slope periods}
\label{sec:flperiod}

For this section use a good newform $f$ of
weight $d+2\ge2$, tame level $N>4$ and character
$\chi_f$. Write $\alpha,\beta$ for the distinct
roots and $v_p(\alpha)<d+1$. Put
\[
  S_f=(1-\beta/\alpha)(1-\beta/(p\alpha)).
\]
In particular $S_f\ne0$, by distinctness and
purity. We use small Coleman neighbourhoods of
the stabilizations in \S\ref{sec:frspade}, taking
$f=g$ or $h_m$ as appropriate. At classical
good points use the dual representations with
the pushforwards of \cite[p.~13]{LZ} and the
symmetry convention of \eqref{eq:flpair}.
Use $P_\alpha$ for stabilization. Define
$\mathfrak w_f,\mathfrak n_f$ by
\eqref{eq:flcmdef} with $f,\alpha,N$ in place
of $h_m,A,D$. Thus the first is used on the
untwisted positive line, the second on the
unramified quotient. All assertions on
periods allow unramified coefficients and
the compatible roots of unity. We take
the analytic differential of
\cite[Theorem~6.4.1]{LZ} as an input.

\begin{proposition}\label{prop:flperiod}
On a sufficiently small family disc there
are analytic linear forms on the two
corresponding lines with the above
specializations at good classical points.
The scalar $\lambda_N(f)$ also varies
analytically there. In particular, after
transport by $P_{\alpha*}$, the first
argument period in the geometric formula
including its tame pseudo-eigenvalue is
\begin{equation}\label{eq:flfirst}
             \lambda_N(f)\mathfrak n_f
                      =\frac{\eta_f^\alpha}{S_f}
\end{equation}
as a functional on the good-level quotient.
The second argument period after transport
is $\omega_f$ restricted to the positive
line, with the Tate shift removed.
\end{proposition}

\begin{proof}
Work at the intermediate level
$\Gamma_1(N)\cap\Gamma_0(p)$ of
\cite[Definition~4.4.6]{LZ}. Use $i_1,i_2$
for the two pullbacks, including the
isogeny on coefficients, and $i_j^\vee$
for their adjoint traces. Thus
\[
        P_\alpha^*=i_1-\frac{\beta}{p^{d+1}}i_2,\qquad
        P_{\alpha*}=i_1^\vee-\frac{\beta}{p^{d+1}}i_2^\vee .
\]
On holomorphic differentials $i_2$ acts
as $p^{d+1}V_p$ by the analytic
uniformization. Hence $P_\alpha^*\omega_f$
is the normalized stabilized differential.
This is exactly the second argument
interpolation by \cite[Theorem~6.4.1]{LZ}.
More explicitly, write $M(F)$ for the
cohomological family on the disc,
$\mathbf d$ for its weight minus two in
additive notation, and $M(F)^*$ for its
dual. The projection of the differential
in the theorem to the negative quotient of
the cohomological module, after its
$1+\mathbf d$ twist and the indicated tame
unramified identification, evaluates on
the positive line of the dual after removing
the twist. This is the ordinary duality of the
two triangulations. The tame character is
accounted for in the unramified coefficients
using the actual differential with $a_1=1$.

We explain the dual construction in
\cite[Corollary~6.4.3]{LZ} to specify the
level at which the conjugate differential
is used. The map $W$ in
\cite[Proposition~4.4.8(4)]{LZ} intertwines
the two Hecke actions and on classical
moments is the full Fricke operator
$W_{Np}$ with its fibre isogeny. Use the
pairings in parts (2)--(3) there and the
rank-two eigenspaces of Theorem~4.6.6.
The pairing of distribution moments on pure
powers is the $d$-th power of the alternating
pairing by Definition~4.3.1 there. Thus
the rational conversion between symmetric
powers and symmetric tensors in this use
of $W$ is the averaging of \eqref{eq:flpair}.
It introduces no factorial.

Here is the Galois compatibility needed to
apply this map to the differential on the
quotient. After the twist by $1+\mathbf d$
on $M(F)$, the additional character on
the source is the tame character $\chi_f$
at $p$. In fact at each classical point
the twists in Definition~4.4.6 differ by
$1+d$. The conjugate of the Fricke
correspondence by a Galois element changes
the target marking by the cyclotomic
diamond at $N$ by the Weil pairing,
as in \cite[Definition~2.5.4]{KLZ}.
There is no $p$-marking in this computation
since we have a subgroup at $p$. On the
cohomological eigenform the diamond acts
through $\chi_f$. Thus
$\sigma W \sigma^{-1}=
\varepsilon^{1+d}(\sigma)\chi_f(\sigma)W$
as a map from the untwisted $M(f_\alpha)$
to its dual. The equality extends to the
family by density on matrices. Equivalently
one can regard $W$ as equivariant on
$M(F)(1+\mathbf d)\otimes\chi_f$. This is
the source of the unramified identification
above. In particular the induced map on
quotient lines is an isomorphism. To see
the compatibility of the submodules, at a
good point the positive crystalline direction
of the source after twist has eigenvalue
$\alpha/(\chi_f(p)p^{d+1})=\beta^{-1}$,
that of the target submodule. After inverting
the Tate period the two submodules correspond,
hence also before inversion by saturation.
The map from the positive submodule to the
opposite quotient is zero on the family by
specializing its Robba coefficients on a
dense set. The induced quotient map is an
isomorphism after shrinking, or by applying
the same argument to the inverse. Here and
below the good points used for density can
be taken as the large classical weights on
the discs of \S\ref{sec:frspade}. The simple
finite slope stays bounded, a $p$-new
system with trivial $p$-character has slope
$d/2$, and exact tame level persists after
excluding the tame old subspaces through
the original new point. Equivalently use
the tame exact families there.

Apply $W$ to the projected differential just
constructed, with the indicated twists. This
gives an analytic basis on the unramified
quotient of the dual. At a good point it is
the projection of $W_{Np}\omega_{f_\alpha}$.
Define the first functional by assigning to
this basis the analytic value $\alpha$.
To check the normalization, write
$a_p=\alpha+\beta$. On $\omega_{f^*}$ the
matrix of $i_s^\vee i_t$ is
\[
             \begin{pmatrix}
              p+1 & a_p\\
              \chi_f(p)^{-1}a_p & p^d(p+1)
             \end{pmatrix}.
\]
Use the same degree and isogeny calculation as in the proof of
Proposition~\ref{prop:ktcmtests}, with no generator-level trace.
The off-diagonal operators are $T'_p,T_p$ by
\cite[Definitions~2.4.2--2.4.3]{KLZ}; on the opposite system
their eigenvalues are $a_p,\chi_f(p)^{-1}a_p$, respectively.
The same Fricke calculation at degree $d$ gives
\[
 W_{Np}i_1=i_2 W_N,\qquad W_{Np}i_2=p^d i_1 W_N.
\]
Consequently
\begin{align*}
 P_{\alpha*} W_{Np}\omega_{f_\alpha}
 &=\lambda_N(f)\left(a_p-2\frac{\beta}{p}(p+1)
                +\frac{\beta^2 a_p}{p^{d+2}\chi_f(p)}\right)
                   \omega_{f^*} \\
 &=\lambda_N(f)\,\alpha S_f\,\omega_{f^*}.
\end{align*}
By \eqref{eq:flpair} the dual quotient
functional taking the value one on the
projection of $\omega_{f^*}$ is represented
by the normalized Frobenius $\alpha$-vector
$\eta_f^\alpha$. For these identities the tame markings are chosen
as in the Fricke correspondence, and the $p$-level
is a subgroup. For instance writing an analytic
differential as $F(z)$, full Fricke sends it to
$(Np)^{-1}z^{-d-2}F(-1/(Np z))$ in cohomological
normalization, whereas $i_2$ sends it to
$p^{d+1}F(pz)$. This verifies both composite
identities without a formula at generator level.
Thus the stipulated value
$\alpha$ gives exactly $\mathfrak n_f$ and
\eqref{eq:flfirst}. In using this convention
with \cite[Definition~5.3.1]{LZ}, the map
from generator level to subgroup level is
a pushforward. Its transpose is pullback,
so the composite with $P_{\alpha*}$ uses
transitivity of trace, with no extra factor
$p-1$. For the ordinary period in
\S\ref{sec:flcm} one may equivalently work
at generator level throughout with those
composite pushforwards.

For the analytic tame scalar, act on the
overconvergent family by the tame Fricke
map alone, taking the first Fourier
coefficient afterwards. More explicitly,
transport the canonical $p$-subgroup along
the quotient isogeny of degree $N$, and
pull back in the weight sheaf. This operation
is analytic in weight since the isogeny
identifies the $p$-divisible groups and
their trivializations on the canonical
neighbourhoods. It preserves the radius
condition, and on the trivialization torsor
it commutes with the unit action defining
the weight sheaf. Normalize by $N^{-1}$
for differentials, since the two powers of
the invariant differential involved in
Kodaira--Spencer give $N$ times the
pullback on the base differential. Indeed
the analytic multiplier at weight $d+2$
is $N^{d+1}(cz+d')^{-d-2}$ for the matrix
of determinant $N$ and lower row $(c,d')$.
Choose the tame marking so that forgetting
the subgroup commutes with the good
Fricke map. The first degeneracy term then
gives $\lambda_N(f)$. The second is still
a second degeneracy term, possibly with
a tame diamond, since the two quotients
of coprime degrees commute and the markings
differ by a unit modulo $N$. Its first
coefficient is zero. Thus the analytic
coefficient gives $\lambda_N(f)$ with the
same normalization as above.
\end{proof}

\section{The same global class in the two orders}
\label{sec:flcolumn}

Fix a sufficiently large good comparison weight
of \S\ref{sec:frspade}. Write $k$ for the modular
weight of $g$ and $r=k-1$. Use the neighbourhoods
$U,V_0$ and component $\Omega$ there, moving
the theta centre in the indicated progression
and shrinking if necessary, so that $m_0>r$,
$m_0\ge4$ and $L$ is nonzero at the centre.
Use $k\ge5$ for our good comparison sequence,
which is permitted upon dropping finitely many terms.
Thus $m>r$ automatically suffices for the lower bound
in \S\ref{sec:flcm}. Write $u_0$
for the weight of $g$. We take the two small
Coleman families $G,\mathcal H$ through the
chosen stabilizations. The simple finite-slope
construction for $G$ agrees here with that
of \cite[Theorem~4.6.4]{LZ} by uniqueness.
Likewise the theta family on the chosen
sheet is the ordinary Coleman branch. For
example, equality is seen on the simple
summand by the normalized expansions on
accumulating classical weights. The two
stabilizations are noble since the roots
are distinct and their chosen slopes are
strictly less than the weights minus one.

We specify the analytic functions which will
be used in \eqref{eq:frs1}--\eqref{eq:frs2}. Use the
common tame level $N_*=\operatorname{lcm}(M,D)$
in the construction of the Rankin classes.
The characters $\chi_N,\delta$ have coprime
conductors. In fact all conductor primes of
$\chi_N$ are split by the comparison
hypotheses, including the condition that
the central character is unramified at
the common special prime. Take $c>1$
prime to $6pMD$, one modulo
$p\operatorname{cond}(\chi_N)$ and minus one
modulo $D$. Such $c$ exist by the Chinese
remainder theorem. Since $\delta$ is odd,
the common smoothing factor in
\cite[\S9.1]{LZ} is a unit, reducing to two
at every point. More precisely at $c$ the
variable principal characters are one
modulo the maximal ideal of the integral
weight rings. The constant characters give
$\chi_N(c)\delta(c)=-1$. The inverse of the
factor on the small products is analytic,
also on every cyclotomic component.

In either order $F_1,F_2$ take the family
class of \cite[Theorem~5.4.2]{LZ} at auxiliary
level and parameter one, divide out this
factor, and denote the result by $B_{1,2}$.
Use the analytic Iwasawa comparison of
\S\ref{sec:rgcomparison}. For the mixed
regulator project the first dual module to
its quotient and use the positive submodule
of the second. Remove its cyclotomic weight
and translate the argument back as in
\S\ref{sec:rglines}. Call the resulting
unramified-line valued function $\mathscr L_{1,2}$.
Define
\begin{equation}\label{eq:flgeom}
 \mathcal G_{1,2}=
 (-1)\kappa(-1)\lambda_{N_1}(F_1)
 (\mathfrak n_{F_1}\otimes\mathfrak w_{F_2})
                 \mathscr L_{1,2}(B_{1,2}).
\end{equation}
Here $N_1$ is the first tame level and the
class is localized at $p$. For the order compare
\cite[Definition~9.1.1]{LZ}. Our formula defines
the normalization, with the period conventions of
\S\ref{sec:flperiod}. In the notation of
\S\ref{sec:frspade}, take
\[
    \mathcal G_1=\mathcal G_{\mathcal H,G}|_{u=u_0},
                   \qquad
    \mathcal G_2=\mathcal G_{G,\mathcal H}.
\]
No critical-value reciprocity theorem is
needed for their definition.

\begin{lemma}\label{lem:flgeom}
The functions in \eqref{eq:flgeom} are
analytic on the small weight products times
the whole cyclotomic component. At the
fixed $g$ and all the crystalline theta
points there of weight $m+1$ with $m>r$,
the two classes agree after interchange of
factors up to sign on $\Omega$.
\end{lemma}

\begin{proof}
Use \cite[Theorem~7.1.2]{LZ} on the two
products. In the $\psi$-complex a degree-one
class is a vector without degree-one
boundaries. Vanishing in the double quotient
therefore places the projected vector in
the indicated submodule and gives its unique
lift. These operations commute with the
classical specializations. The universal
cyclotomic twist does not change $\psi$.

In an unramified frame for the resulting
line the parameter inverse to Frobenius at
a good pair of weights $d_1+2,d_2+2$ is
\[
      b=\alpha_1\beta_2/p^{d_2+1}
            =\alpha_1\chi_2(p)/\alpha_2 ,
\]
an analytic unit after shrinking the weight
discs. On a dense set it is outside
$p^{\mathbf Z}$. Indeed for fixed large first
weight choose arbitrarily large second
weights approaching the given centre.
Its valuation stays bounded while the
exponent of its complex absolute value
is $(d_1-d_2)/2$. These weights give
uniqueness first in the second and then
in the first variable. Use the relative
assertion following Lemma~\ref{lem:rglau}.
In particular each negative Laurent
coefficient is identically zero. The
remaining series converges on every
smaller closed disc about zero, by the
outer-radius bounds on the original
relative Robba series. The relative
Mellin transform of \cite[(6.2.1)]{LZ}
applies coefficientwise. This argument
avoids a norm restriction on $b$ in either
order. Translate back by the inverse of
the removed weight, and apply
Proposition~\ref{prop:flperiod}.

For the transposition one can work at the
two fixed classical forms. The Hodge weight
difference rules out twists, so there are
no invariants of the tensor over the
cyclotomic tower, as in \cite[Assumption~3.5.6
and Note~3.5.7]{LZ}. The total slope is
$v_p(\alpha)<k-1=1+\min(k-2,m-1)$.
On the family discs the slopes are constant.
The finite-level moments used in the proof
of \cite[Theorem~5.4.2]{LZ} specialize to
the moments of their Theorem~3.5.9. Indeed
at every level $p^n$, $n\ge1$, and
$0\le j\le k-2$, the two projectors in
Propositions~5.2.5 and 5.3.3 there contribute
the inverse binomials
$\binom{k-2}j^{-1}\binom{m-1}j^{-1}$.
The remaining multiplier for parameter $a'$
is $(\alpha A)^{-n}/((-a')^j j!)$.
One may compare the smoothed classes
before division. These moments determine
the restricted class by Proposition~2.3.3
there and the vanishing of invariants gives
uniqueness of the lift.

By \cite[Proposition~5.2.3(1),(4)]{KLZ}
switching factors in the Rankin--Iwasawa
class introduces $(-1)^j$ and replaces
$a'$ by $-a'$, which is Galois action by
$\sigma_{-1}$. All pushforwards and both
projections are interchanged, with just
a fixed sign from the two degree-one
K\"unneth factors. The multiplier at the
original parameter is symmetric in the
two forms. Thus on the finite-level moment
in the $-j$ twist we obtain
$(-1)^j\sigma_{-1}$ up to the fixed sign.
This is the action of the distribution
group element $[-1]$, since removing the
twist contributes $(-1)^j$. The comparison
holds at every level, giving equality up
to the fixed sign and $[-1]$ before division
by the common smoothing factor. On $\Omega$
this is a sign.
\end{proof}

\subsection{Shapiro and the two localizations}

We continue to suppress $i$. The
determinant $\Delta=\Delta_i$ is allowed
to differ from the determinant in the
bases $w_C,w_P$ by an integral unit.
Use $M^\Sigma$ of \eqref{eq:frM} with
its unmodified full regulator coefficients.

\begin{theorem}\label{th:flcommon}
For the geometric functions just defined,
the identity on the small product required
in \eqref{eq:frlocal} holds. More
precisely there is a power series unit
$U_i^*$ on the entire bidisc, allowing
unramified coefficients and a finite
coefficient extension, with
\begin{equation}\label{eq:flcommon}
 (M^\Sigma\mathcal G_1)^2
   =\left(\Delta C_B S_g\,s\,U_i^*
               \mathcal G_2(u_0,\cdot)\right)^2
\end{equation}
on $V_0\times\Omega$. The same $s$ works
for all good comparison weights. This
result uses the Beilinson--Flach
construction and double quotient vanishing,
and does not assume the two fixed-degree
identities of \S\ref{sec:frspade}.
\end{theorem}

\begin{proof}
Take a crystalline theta point with $m>r$ and $L(Y)\ne0$.
The common stabilization pushforwards identify $M(h_m)^*$
with the induction of $\theta$ via the two conjugate
vectors $a_w,a_v$ of \eqref{eq:flcm}.
By Shapiro $B_{G,\mathcal H}$ gives a class $b$ over $K$
with coefficient $V|_{G_K}\otimes\theta\kappa^{-1}$,
the specialization of \S\ref{sec:frsupport} at
$x=\theta^{-1}\xi$ since
$\kappa=\varepsilon^{t_0}\omega_{\rm T}^e\xi$.
Inflate to the common support. The passage to locally
analytic coefficients is \cite[Proposition~2.4.2 and
Corollary~2.4.3]{LZ}; perfect base change and flatness on
closed subdiscs are as in Lemma~\ref{lem:frbase}.
A nonzero maximal minor permits generic base change of
the kernel and determinant (all but discrete theta
fibres), similarly for the local groups.

Shapiro retains the $a_w$ component at $w$ and, by
conjugation and invariance of the restricted class under
simultaneous conjugation, the $a_v$ component at $v$.
No trace degree occurs; the external coefficient gives
at most the sign $\kappa(-1)^{-1}$. Double-quotient
vanishing and Lemma~\ref{lem:flgeom} then identify the
two mixed lifts with Corollary~\ref{cor:flrows}.
Writing $x_*=\mu_vA_vb$, $y_*=\lambda_wA_wb$, we obtain
\[
 \lambda_vA_vb=0,\qquad
 x_*=\pm q_v\ell_{[r]}(\kappa)R_v,\qquad y_*=\pm q_wR_w.
\]
The two period values for $g$ are
$\mathfrak w_g(e_\beta)=a_g C_D$, with $v(a_g)=0$
by Lemma~\ref{lem:frcup} and
$[e_\beta,\omega]_{\rm dR}=-C_D$, and
$\mathfrak n_g(e_\alpha)=1/(\lambda_M(g)S_g)$ by
\eqref{eq:flfirst}. Thus \eqref{eq:flcm} gives
\[
 \mathcal G_1=\pm\lambda_D(h_m)s a_g C_D R_v,
 \qquad \mathcal G_2(u_0,\cdot)=\pm u_+R_w/S_g.
\]
Put $\ell=\ell_{[r]}(\kappa)$ and
$\det A_v=u'_0\Delta$ with $u'_0$ an integral unit.
The two-dimensional alternating identity, since
$\lambda_vA_vb=0$, is
$M^\Sigma x_*=(\det A_v)d_*y_*$ (also for $b=0$).
Substitute Theorem~\ref{th:flscale} and the preceding
period values, cancel only the nonzero meromorphic
factor $\ell$, and square. This gives
\eqref{eq:flcommon} with
\[
 (U_i^*)^2=\mathfrak d
      \left(u'_0u_Da_g\frac{q_w}{q_vu_+}\right)^2.
\]
All factors are integral units on the bidisc by
\S\ref{sec:flcm}; $\mathfrak d$ has a square root after
a finite coefficient extension by Hensel's lemma
($p$ odd). The theta points accumulate as in
\S\ref{sec:frspade}, avoiding exceptional fibres and
zeros of $L$, so clearing meromorphic factors and
analytic uniqueness prove the equality on the product.
The functional $s$ depends only on the fixed CM branch.
No class column or strict determinant was cancelled.
\end{proof}

\section{A logarithmic specialization on a crystalline line}
\label{sec:fqlog}

Use the Robba rings, $\psi,\varphi,\Gamma_p$, the Mellin
transform and generator $\gamma$ of \S\ref{sec:rgformal}
and \S\ref{sec:rgcomparison}. For
$b\in E^\times\setminus p^{\mathbf Z}$ write $D_b$
for the unramified line with basis $e$,
$\varphi e=b^{-1}e$, and put
\[
 D_{b,h}=D_b(h),\qquad d_h=t^{-h}e\otimes e_h,
 \qquad c=p^{-h}b^{-1}\quad(h\ge1).
\]
Then $\varphi d_h=c d_h$ and $d_h$ is the crystalline
and de Rham basis. Write $L_b$ for the scalar in
\eqref{eq:rglin}. By Lemma~\ref{lem:rgcmp} the
specialization $\operatorname{sp}_{-h}$ is represented by
\begin{equation}\label{eq:nbsp}
                 (0,x\otimes e_h)
\end{equation}
in the same Herr convention, without an extra factor $p-1$.

\begin{theorem}\label{th:nb}
For every $h\ge1$, $b$ as above, and
$x\in D_b^{\psi=1}$ one has
\begin{equation}\label{eq:nb}
 \operatorname{sp}_{-h}(x)=
 (-1)^{h-1}(h-1)!\,
 \frac{1-p^{h-1}b}{1-p^{-h}b^{-1}}\,
       L_b(x)(\varepsilon^{-h})\,
                    \exp_{D_{b,h}}(d_h).
\end{equation}
The exponential identifies $E d_h$ with
$H^1(D_{b,h})$. Thus in logarithmic coordinates
the interpolation factor for $L_b$ is the
reciprocal of the scalar preceding its value
in \eqref{eq:nb}. The valuation of $b$ is
unrestricted.
\end{theorem}

Here $\exp_D$ is the exponential in
\cite[Definition~2.10]{NakExp}, compatible
with the classical map by
\cite[Theorem~2.21]{NakExp}. The excluded
parameters suffice for the application. We
make no interpolation claim at the exceptional
points.

\subsection{One generator as the parameter varies}
\label{sub:fqgen}

We use $b$ as coordinate on
$\mathscr B=\mathbf G_m^{\rm an}\setminus
p^{\mathbf Z}$. This is a smooth connected
rigid curve. Indeed exhaust it by closed
annuli containing the unit circle, removing
sufficiently small open discs around the
finitely many deleted points in each annulus.
One can choose the boundaries to avoid the
deleted points and the radii of the removed
discs to tend to zero. These are nested
geometrically connected rational domains in
the projective line, each the complement of
finitely many disjoint open discs. We may
make finite coefficient extensions to choose
rational radii.

\begin{lemma}\label{lem:nbgen}
On each affinoid in this exhaustion there
is an analytic family of solutions $f_b$
in the positive ring to
\[
                 (1-b^{-1}\varphi) f_b=1+Z .
\]
They are unique and give $x_b=f_b e\in
D_b^{\psi=1}$ with $L_b(x_b)=1$. At every
point of $\mathscr B$ and for $x$ as in
Theorem~\ref{th:nb} we have
$x=L_b(x)\,x_b$ under the distribution action.
\end{lemma}

\begin{proof}
On a given affinoid choose $a>0$ so large that
$p^{-a}\|b^{-1}\|<1$. Set
\[
 v_a=1+Z-\sum_{i=0}^{a-1}t^i/i!,
 \qquad
 f_b=\sum_{i=0}^{a-1}\frac{t^i}{i!(1-p^i/b)}
                    +\sum_{n\ge0}b^{-n}\varphi^n v_a .
\]
The series converges over the affinoid on every
closed subdisc of $|Z|<1$. Indeed for sufficiently large
$n$, $\varphi^n Z=\exp(p^n t)-1$, so the norm
of $\varphi^n v_a$ is $O(p^{-an})$ there. The
equation follows by cancellation, and applying
$\psi$ proves the fixed-vector assertion.
Uniqueness follows by comparing the first
nonzero coefficient in $t$ at zero.

For any fixed vector $x=f e$, Lemma~\ref{lem:rglau}
gives $f\in\mathscr R^+$, so the Mellin inverse defining
$L_b$ exists. Multiplication by a distribution on
$\mathscr R^+$ is defined by the locally
analytic $\Gamma_p$ action on every smaller
disc. It commutes with $\varphi$. Hence
$(1-b^{-1}\varphi)$ applied to the coefficient
of $L_b(x)x_b$ gives exactly
$\mathcal M(L_b(x))$. Uniqueness proves the
last assertion.
\end{proof}

\subsection{An analytic family of exponential classes}

Let $\mathcal A$ be the algebra of one of the
affinoids of \S\ref{sub:fqgen}. All Frobenius and cyclotomic
operators below are linear on $\mathcal A$.
We use \cite[Theorems~4.4.3 and 4.4.5]{KPX}
for the perfect relative Herr complex, its
derived fibres, duality and Euler characteristic.
On every fibre $H^0(D_{b,h})=0$. After inverting $t$,
a $\Gamma_p$-invariant vector is a constant
multiple of $d_h$, whose Frobenius is $c\ne1$.
For the invariants assertion, differentiating
a fixed coefficient in $\mathscr R[1/t]$
gives $t(1+Z)d/dZ$ applied to it equal to
zero, whence it is constant. The dual twist
has invariant-period eigenvalue $p^{h-1}b\ne1$,
so $H^2=0$. Thus $H^1$ is a line bundle with
the indicated fibres. Indeed one can cancel
unit minors locally in the perfect complex
until only one generator in degree one
remains. On each fibre the exponential is
injective by \cite[Theorem~2.8]{NakExp} since
$H^0(D_{b,h}[1/t])=0$ and
$\operatorname{Fil}^0D_{\rm dR}(D_{b,h})=0$.
It is therefore an isomorphism.

\begin{lemma}\label{lem:nbex}
On this affinoid the vectors
$\exp_{D_{b,h}}(d_h)$ are the fibres of a
section of the relative $H^1$.
\end{lemma}

\begin{proof}
Use the lift of \cite[Lemma~2.12]{NakExp}, uniformly in
$b$. Put $q(Z)=((1+Z)^p-1)/Z$, $q_n=\varphi^{n-1}q$.
Choose a polynomial $P$ divisible by $Z^M$ such that
$u=(t/q)^hP\equiv1\pmod{q^h}$, by interpolation at the
nonzero roots of $q$. The functions $u_n=\varphi^{n-1}u$
are one modulo $q_n^h$ and zero modulo all other $q_j^h$,
and vanish to order at least $h$ at zero.
For $M$ sufficiently large that $\|c\|p^{-M}<1$,
$F=\sum_{n\ge1}c^nu_n$ converges on every smaller
closed disc and satisfies $F\equiv c^n\pmod{q_n^h}$.
Thus $\widetilde d=Fd_h$ lifts $d_h$ modulo
$D^+_{\rm dif,n}$ for large $n$, since the level-$n$
embedding multiplies $d_h$ by $c^{-n}$ and the positive
lattice is generated by $t^hd_h$.
Its connecting cocycle is
\begin{equation}\label{eq:nbpair}
 ((\varphi-1)\widetilde d,(\gamma-1)\widetilde d)
       =(-c u_1 d_h,(\gamma F-F)d_h).
\end{equation}
Both entries lie in the relative Robba module:
$q$ is invertible on an outer annulus, and $\gamma F-F$
vanishes to order $h$ at all zeros of $t$ since $\gamma$
permutes the roots of each $q_n$. Division on smaller
closed discs shows analytic dependence on $b$.
This is Nakamura's connecting map, in the
$\varphi,\gamma$ order of \cite[Definition~2.3.3]{KPX}.
\end{proof}

\subsection{Calibration at unit parameters}

\begin{proof}[Proof of Theorem~\ref{th:nb}]
First take $x=x_b$ in Lemma~\ref{lem:nbgen}.
The left side of \eqref{eq:nb} is an analytic
section of the relative $H^1$ by \eqref{eq:nbsp}
and the natural quasi-isomorphism between
the two Herr complexes
\cite[Proposition~2.3.6]{KPX}. The right side
is also analytic by Lemma~\ref{lem:nbex}.
Sections constructed on overlapping affinoids
agree fibrewise, hence agree as sections over
the reduced base.

For $|b|=1$, $b\ne1$, this is an \'etale
unramified line. The solution in \S\ref{sub:fqgen} with
$a=1$ is
\[
          (1-b^{-1})^{-1}+
              \sum_{n\ge0} b^{-n}\big((1+Z)^{p^n}-1\big).
\]
Its coefficients are bounded. Thus $x_b$ is
in the classical positive module after
inverting $p$, and its regulator is $1$ in
the basis $e$. The hypothesis $(\dagger)$
of \cite[Appendix B]{LZloc} holds since the
line has no trivial quotient. Apply
\cite[Theorem~B.5(b)]{LZloc} with weight
$-h$ and conductor exponent zero. The required
invertibility is $1-p^{h-1}b\ne0$. In the
coordinate $d_h$ this gives
\[
  1=\frac{(-1)^{h-1}}{(h-1)!}
       \frac{1-p^{-h}b^{-1}}{1-p^{h-1}b}
          \,[\log_{D_{b,h}}(\operatorname{sp}_{-h} x_b)]_{d_h}.
\]
The specialization uses the compatibility
specified in \S\ref{sec:fqlog}. The exponential comparison
is the one in \cite[Theorem~2.21]{NakExp}.
We specify an order convention here since
on p.~29 of that preprint the two increments
in one display of the extension action are
interchanged. In the notation of that proof
the lift on the crystalline side is
$e_{\rm crys}+\widetilde a$. For an operator
$T=\varphi,\gamma$ its increment is
$(T-1)\widetilde a$, since $T$ fixes the
trivial crystalline summand. Indeed the
de Rham lift maps to $e_{\rm crys}+a$ and
the two differ by a positive period at
each sufficiently large level. This gives
the extension defined by the cocycle of
Lemma~2.12 there, in precisely the order
of \eqref{eq:nbpair}. It is also the
connecting cocycle for the difference
map $(x,y)\mapsto x-y$ on the two period
rings. This fixes the comparison with the
classical exponential for our conventions.
This proves equality of the two sections for
unit parameters. It holds everywhere by the
identity principle, since these parameters
contain a nonempty open subdisc of the
connected curve $\mathscr B$.

For general $x$, the specialization is linear
via evaluation of distributions at
$\varepsilon^{-h}$ by the cyclotomic
deformation. Apply the last assertion of
Lemma~\ref{lem:nbgen}.
\end{proof}

\begin{corollary}\label{cor:nbrankin}
Let $f,g$ be crystalline newforms of modular
weights $k+2,k'+2$ with chosen roots
$\alpha_f,\alpha_g$ and complementary roots
$\beta_f,\beta_g$. Assume simple
stabilizations of slopes below the
respective weights minus one.
Take the mixed line
$F^{-+}$ of \cite[\S7.1]{LZ}. Put
\[
       b=\alpha_f\beta_g/p^{k'+1},\qquad
       h=k'+1-j,\qquad 0\le j\le k'.
\]
If $b\notin p^{\mathbf Z}$, the specialization
of its reparametrized regulator at
$\varepsilon^j$ is given, in the indicated
de Rham period coordinate, by
\[
       \frac{(-1)^{k'-j}}{(k'-j)!}\,
       \frac{1-p^j/(\alpha_f\beta_g)}
            {1-\alpha_f\beta_g/p^{j+1}}
                      \log_{D_{b,h}} .
\]
\end{corollary}

\begin{proof}
By \cite[Theorem~6.3.2]{LZ} this module is
$D_b(k'+1)$, including the factor from the
tame character in $\beta_g$. The regulator
uses the argument $\varepsilon^{j-k'-1}$ on
$D_b$. Apply \eqref{eq:nb} in logarithmic form.
For fixed slopes and $k'$ sufficiently larger
than $k$, $b$ cannot be a power of $p$ since
its $p$-valuation is
$v_p(\alpha_f)-v_p(\alpha_g)$, whereas the
exponent of its complex absolute value is
$(k-k')/2$. Thus the exclusion is compatible
with the sets of uniqueness used for
fixed-degree Rankin projections.
\end{proof}

\section{The tangent space of a mixed line}
\label{sec:fpl}

In the preceding corollary write $l=k'$,
$\alpha=\alpha_f$, $\beta=\beta_f$, $A=\alpha_g$
and $B=\beta_g$. Use the period
$\eta_f^\alpha$ of \S\ref{sec:flperiod}, the
Frobenius $\alpha$-eigenvector normalized
by cup against $\omega_{f^*}$ to one.
Write $D_f,D_g$ for the Robba modules of the
\emph{dual} representations, identifying stabilized
and new representations by the pushforwards of
\cite[p.~13]{LZ}. We take all period maps over
the coefficient field. In particular no integral
identification under stabilization is claimed.
For $D$ de Rham put
$\mathfrak t(D)=D_{\rm dR}(D)/\operatorname{Fil}^0$.

\subsection{Specializing the mixed line}

The triangulations in \cite[Theorem~6.3.2]{LZ}
give maps
\[
 D=(D_f\otimes D_g)(-j)\xrightarrow{q}
 C=(F^-D_f\otimes D_g)(-j)
 \xleftarrow{i} L=(F^-D_f\otimes F^+D_g)(-j).
\]
Let $J=C/L$. Put $b=\alpha B/p^{l+1}$
and $h=l+1-j$. The module $L$ is the
unramified line of Frobenius $b^{-1}$ twisted
by $h$. Its crystalline eigenvalue is
$p^j/(\alpha B)$. That of $J$ is
$p^j/(\alpha A)$.

\begin{lemma}\label{lem:fptangent}
Suppose $l>k$ and $1\le j\le k$. If $z=\exp_D(x)$
and $y\in H^1(L)$ satisfies $i_* y=q_*z$, then
\[
          y=\exp_L(\mathfrak t(i)^{-1}\mathfrak t(q)x).
\]
The exponent on the right is unique. Evaluation
of $x$ against $\eta_f^\alpha\otimes\omega_g$
is its evaluation on this last tangent vector
using the induced pair of periods.
\end{lemma}

\begin{proof}
All modules in the display are crystalline.
The two Hodge--Tate weights of $C$, in the
convention where $\mathbf Q_p(1)$ has weight one,
are $h>0$ and $-j<0$. To see strictness here, project the
weight-zero filtration step of the dual
realization of $g$ to the $A^{-1}$ quotient.
This is an isomorphism, since vanishing
would put that step in the $B^{-1}$
eigenline of strictly negative slope,
contrary to weak admissibility. After
tensoring by the first unramified quotient
and twisting, the filtration step of $C$
at zero still projects isomorphically to
the one of $J$, since $0<j<l+1$.
Hence $\mathfrak t(i)$ is an isomorphism.
Purity gives $D_{\rm cris}(J)^{\varphi=1}=0$.
Thus $H^0(J)=0$ and $i_*$ on $H^1$ is injective.
Naturality of the exponential for de Rham
$(\varphi,\Gamma)$-modules now gives the formula.
The exponential on $L$ is injective because
$D_{\rm cris}(L)^{\varphi=1}=0$, again by purity.
The same holds for $D$ and $C$.
Here we use the exponential exact sequence of
\cite[Theorem~2.8 and Definition~2.10]{NakExp}.

The functional defined by $\eta_f^\alpha$
factors through the first quotient, since
its Frobenius eigenvalue is $\alpha$ and
the complementary line in the dual has
eigenvalue $\beta^{-1}$. The second period
is restricted to $F^+D_g$. The pairing on
the tangent spaces is defined since
$\omega_g\in\operatorname{Fil}^{l+1}$
and $j\le l$. The assertion follows by
pullback through $q$ and restriction through $i$.
\end{proof}

For $b\notin p^{\mathbf Z}$ this gives the
following evaluation rule. If a localized
analytic class projects to zero on the double
quotient and its specialization at
$\varepsilon^j$ is $z=\exp_D(x)$, the value
of the reparametrized mixed regulator there,
paired with the two induced periods, is
\begin{equation}\label{eq:fpmix}
  \frac{(-1)^{l-j}}{(l-j)!}
     \frac{1-p^j/(\alpha B)}{1-\alpha B/p^{j+1}}
          \,\langle x,\eta_f^\alpha\otimes\omega_g\rangle .
\end{equation}
Indeed the $\psi$-fixed vector after projection
already lies in the mixed submodule. The
corresponding specialized class maps to $q_*z$
by the naturality of \eqref{eq:nbsp} and
\cite[Theorem~4.4.8]{KPX}. Apply
Lemma~\ref{lem:fptangent} and
Corollary~\ref{cor:nbrankin}. No identity of
integral lattices is involved here.

\section{Crystalline data for the projection}\label{sec:fqdata}

We work over a sufficiently large finite extension
of $\mathbf Q_p$ with an odd prime $p$. Let $f,g$ be normalized
cuspidal newforms of levels $N_f,N_g\ge5$ prime to $p$,
characters $\chi_f,\chi_g$ and weights $k+2,l+2$.
We use the level $N=\operatorname{lcm}(N_f,N_g)$
and the point $\zeta_N$ of the Tate curve corresponding
to $\exp(2\pi i/N)$. We use these data in either order.
Assume that the roots of each Hecke polynomial are
distinct. Write them as $\alpha,\beta$ and $A,B$ with
\[
 \alpha\beta=p^{k+1}\chi_f(p),\qquad
 AB=p^{l+1}\chi_g(p),\qquad
 v_p(\alpha)<k+1,\qquad v_p(A)<l+1.
\]
For the calculation at a single point take
\[
 l>k,\qquad t\ge1,\qquad j=k-t\ge1,\qquad k+2>2t .
\]
The parameters $k,l$ are the symmetric powers.
Thus the weight character of the first form is
$\varepsilon^{k+2}$, where $\varepsilon(x)=x$
on $\mathbf Z_p^\times$. Put $\theta=q\,d/dq$.

Use the dual first functional of \cite[Definitions~2.4,
2.7 and \S4]{Loe}, with full trace from level $N$
to $N_f$. Use the projector there for the
\emph{fixed} degree $t$, defined by taking the
overconvergent term in the Gauss--Manin
decomposition. We only evaluate this decomposition
at weights with $k+2>2t$ here. The holomorphic
specialization in Proposition~4.1 of that paper
has a different weight range. It is not needed for
this calculation.

\section{The eigenfunctional and depletion}\label{sec:fpu}

We write $UH=\sum a_{pn}(H)q^n$ and $VH=H(q^p)$.
The identity $U((VC)H)=C\cdot UH$ includes constant terms.

\begin{lemma}\label{lem:fpu}
Suppose $Uf_2=a f_2-bVf_2$ and $UT=\nu T$ in a ring
of formal series. Put $T^\flat=(1-VU)T$. Then
\begin{equation}\label{eq:fpU2}
 U^2(f_2T^\flat)=(U^2-a\nu U+b\nu^2)(f_2T).
\end{equation}
Moreover $U((Vf_2)T^\flat)=0$.
\end{lemma}

\begin{proof}
After one application of $U$ the left product gives
\[
    U(f_2T^\flat)=U(f_2T)-a\nu f_2T+b\nu(Vf_2)T .
\]
Apply $U$ again. The last assertion follows from
$UT^\flat=0$.
\end{proof}

This also pinpoints the difficulty in reading
\cite[Lemma~6.5.8]{KLZmot} as a formal series identity.
For $R=f_2T^\flat-(1-a\nu V+b\nu^2 V^2)(f_2T)$,
\[
              UR=b\nu(Vf_2)T^\flat.
\]
The right side need not vanish. In the printed identity
$R$ is in the image of $1-VU$, which would imply $UR=0$.
For the application with $f_2=g$ and $T$ below,
$b\nu\ne0$ and both factors are nonzero in characteristic
zero. Indeed the first coefficient of $T^\flat$ is
$\zeta_N+(-1)^{k-l}\zeta_N^{-1}\ne0$ for $N\ge5$.
Equation~\eqref{eq:fpU2} gives exactly what finite
slope requires.

\subsection{The tame character in the first slot}

Let $\mathfrak g_i=G(\chi_i^{-1})$ denote the Gauss
sum at the conductor, with value one for the trivial
character. Use $\omega_g$ for the differential with
normalized Fourier expansion and
$\omega'_g=\mathfrak g_g\omega_g$ for the rational
one. Let $\eta_f^\alpha$ be the crystalline vector of
eigenvalue $\alpha$ dual to $\omega_{f^*}$ in the
pairing convention of \cite[p.~16]{KLZ}. Here $f^*$
is the coefficient conjugate of the \emph{unstabilized}
form. The rational vector of \cite[Definition~6.5.1]{KLZmot}
is $\mathfrak g_f\eta_f^\alpha$ in the corresponding
order of the pairing, by Proposition~6.1.3 there.
Use the ordinary-locus compact lift of that rational
vector in \cite[Proposition~6.4.1]{KLZmot}.
This lift exists for a form of good level at $p$
regardless of its slope.

Denote the functional given by pairing with this lift
by $\mathscr P$. We use it both on overconvergent
forms and on split expansions representing rigid classes,
as in \cite[pp.~28--29]{KLZmot}. Suppress the Tate
basis in its scalar value. Put
\[
    d=\chi_f(p)^{-1}\alpha,\qquad
    d'=\chi_f(p)^{-1}\beta,\qquad
    E_f=1-\frac{\beta}{p\alpha},\qquad
    E_f^*=1-\frac{\beta}{\alpha}.
\]

\begin{lemma}\label{lem:fpp}
On split expansions the functional satisfies
$\mathscr P(UH)=d\mathscr P(H)$. On nearly
overconvergent cusp forms of degree at most $t$
with $k+2>2t$ it is given by
\begin{equation}\label{eq:fpP}
    \mathscr P(H)=
        \mathfrak g_f E_f^*\,
              \lambda_{f_\alpha^c}(\Pi^{\rm oc}H).
\end{equation}
Orient the pairing as on p.~29 of \cite{KLZmot}.
On scalar overconvergent forms the formula uses
$\Pi^{\rm oc}=1$.
\end{lemma}

\begin{proof}
We recall the operator convention. In
$\operatorname{TSym}^k\mathscr H_{\rm rig}(2)$
the split coordinate of a differential is the
coefficient of $v^{[0,k]}\otimes dq/q$, with
the frame of \cite[Definition~4.5.4]{KLZmot}.
On this coordinate Frobenius is
$p^{-1}V\langle p\rangle$, since it takes the
level point to $\zeta_N^p$, acts trivially on
$v^{[0,k]}$, multiplies $dq/q$ by $p$ and
contributes $p^{-2}$ on the twist.
For clarity, the trace on a split expansion
is computed before passing to the quotient.
On the ordinary tube use the canonical subgroup
lift of Frobenius and let $\Psi$ be the trace
divided by the degree $p$, with the inverse
Frobenius identification on coefficients.
Work away from the cusps, restricting strict
neighbourhoods as needed. There this is a
finite \'etale trace, and its action at the cusp
is computed on Laurent series with logarithmic
differential. Horizontality makes this an
operator on the complex and $\Psi\varphi=1$.
On the stated coordinate its action is
$p\langle p\rangle^{-1}U$. Averaging the
$p$ branches of $q^{1/p}$ retains precisely
the terms of index divisible by $p$, and the
other factor inverts the multiplier and
level change of Frobenius. No other coordinate
can enter, by the diagonal action on the
Tate frame. The same computation preserves
logarithmic growth at the cusps.
Consequently $p^{-1}\langle p\rangle\Psi$
acts by $U$ on split expansions. This agrees
with the Hecke action in the rigid quotient
of \cite[pp.~28--29]{KLZmot}. We use here
the injectivity of splitting on the indicated
overconvergent differentials and the usual
Katz expansion principle after extending
the scalars at the cusp. Hence an identity of
these expansions between such representatives
can indeed be used in the pairing.

For a rigid class $z$ in these coordinates,
Frobenius compatibility of the trace pairing gives
\[
  \mathscr P(\varphi z)=\frac1{p\alpha}\mathscr P(z),
  \qquad
  \mathscr P(\langle p\rangle z)=
                  \chi_f(p)^{-1}\mathscr P(z).
\]
The target of the pairing is a Tate twist by one.
The compact lift is a Frobenius eigenvector
with eigenvalue $\alpha$ and has diamond
character $\chi_f$.
Invertibility of Frobenius on cohomology gives the
asserted eigenvalue $d$. The remaining prime-to-level
Hecke system is that of $f^*$ by adjunction, as
in the same reference.

At tame level $N_f$ this picks out the simple
noncritical stabilization
\[
               f_\alpha^c=f^*-d' V f^* .
\]
Indeed the small-slope subspace at this weight is
classical by \cite[Corollary~4.2]{Kass}, and
the away-from-level eigensystem has
exact conductor $N_f$. Strong multiplicity one and
the two distinct roots leave just one line at $d$.
Here compactness gives a decomposition at
the nonzero eigenvalue $d$. On the complement
of its generalized eigenspace $U-d$ is
invertible, so the functional kills that
complement. On the classical part away from
the level, Hecke operators are semisimple.
The value of $\mathscr P$ on $f^*$ is $\mathfrak g_f$.
Since $U V f^*=f^*$ its value on $f_\alpha^c$ is
$\mathfrak g_f(1-d'/d)$. At level $N$ use adjunction
between pullback of the compact class and trace of
the differential. In particular the value on a
pullback of $f^*$ includes the full index
$[\Gamma_1(N_f):\Gamma_1(N)]$.
This argument does not select a single old line at
the extra tame primes by its good Hecke eigenvalues.

Finally the rigid quotient identifies a split
differential with its overconvergent projection
modulo $\theta^{k+1}M^\dagger_{-k}$.
For the fixed-degree projector this identification
can also be seen from the filtration by degree.
Successively subtract the positive Gauss--Manin
raises of lower-weight overconvergent forms, starting
at the top degree. The leading factors for the
$i$-fold raise are, up to sign,
$\prod_{r=0}^{i-1}(k+2-2i+r)$, which is nonzero here.
Here the top-degree coefficient of a raise
of weight $w$ and degree $e$ is $w-e$
times the previous top coefficient, up to
the fixed sign, from the connection of
$\widetilde\omega^{w-e}\widetilde u^e$.
This proves the displayed product by iteration
from weight $k+2-2i$. The leading coefficients
are sections of $\omega^{k+2-2i}$ by the
Hodge filtration, so the subtractions are
global on a common strict neighbourhood.
The positive raises are exact in the rigid quotient.
In the frame of \cite[\S4.5]{KLZmot}, taking the
connection of a section with split coefficient $H_0$
gives split coefficient $\theta H_0$ since
$\nabla v^{[r,s]}$ raises the first index.
On the dual frame, projection of
a raise to the all-Hodge coefficient is also
$\theta$ of the all-Hodge coefficient by
Definition~4.5.4 there. For an $i$-fold raise
take the $(i-1)$-fold raise of
weight $k$ as primitive. Indeed, writing $\omega$
for the Hodge line, the multiplication
\[
 \operatorname{Sym}^{i-1}\mathscr H^\vee
     \otimes\omega^{k-i+1}
         \longrightarrow \operatorname{Sym}^k\mathscr H^\vee
\]
preserves the all-Hodge coefficient. The symplectic
identification with the divided-power frame over the
field, scaled on this coefficient, puts it in the
$v^{[0,k]}$ coordinate, with a constant Tate basis
understood. Thus taking the projection and taking
the rigid class agree. This is the quotient map
used in \cite[p.~28]{KLZmot}. The possible ambiguity
$\theta^{k+1}M^\dagger_{-k}$ has zero image under
the eigenfunctional, also by the slope bound since
$U\theta^{k+1}=p^{k+1}\theta^{k+1}U$.
\end{proof}

\subsection{The Euler multipliers}

Fix $j=k-t$ with $1\le j\le\min(k,l)$, $k+2>2t$.
Let $T=F^{(p)}_{k-l,l-j+1,1}$ in
\cite[Definition~4.5.2]{KLZmot}, namely
\[
    T=\sum_{\substack{a,b\ge1\\p\nmid b}}
      a^{k-j}b^{j-1-l}
      (\zeta_N^b+(-1)^{k-l}\zeta_N^{-b})q^{ab}.
\]
Then $UT=p^t T$ and
$T^\flat=\theta^t E^{[p]}_{k-l-2t}$.
For the first identity use $p\nmid b$ in the sum
and replace $a$ by $pa$.
The $p$-depleted identity follows coefficientwise
from \cite[Lemma~3.2]{Loe}. In particular $T$
has no constant term by the defining expansion,
with $t\ge1$ throughout.
The product $gT$ is, up to a nonzero scalar,
the split expansion in
\cite[Proposition~6.5.6]{KLZmot}. Both
$g T^\flat$ and $g_A T^\flat$ are split
expansions of degree at most $t$, by
\cite[\S4]{Loe}, taking the component containing the cusp
at infinity at level $p$ via the canonical subgroup.
Here and below $g_A=g-BVg$. Thus the required
products and their $U$-images represent classes
in the same quotient. Apply
Lemma~\ref{lem:fpu} with $a=A+B$, $b=AB$,
$\nu=p^t$. Since $d\ne0$, one obtains
\begin{equation}\label{eq:fpdep}
 \begin{split}
 \mathscr P(g_A T^\flat)
    &=\mathscr P(g T^\flat)\\
    &=(1-p^t A/d)(1-p^t B/d)\mathscr P(gT)\\
    &=\prod_{\rho=A,B}
           (1-\beta\rho/p^{j+1})\,\mathscr P(gT).
 \end{split}
\end{equation}
The first line uses $g_A=g-BVg$ and the last part
of Lemma~\ref{lem:fpu}. All applications may be made
to the identity with $U^2$ directly. No operation $V$
on a chosen primitive in rigid cohomology is required.

\section{The syntomic pairing before depletion}\label{sec:fpr}

Use the crystalline data of \S\ref{sec:fqdata},
in particular $1\le j=k-t<k<l$. Write
\[
 E_{f,g,j}=\prod_{\rho=A,B}
       \left(1-\frac{p^j}{\alpha\rho}\right)
       \left(1-\frac{\beta\rho}{p^{j+1}}\right).
\]
All four factors are nonzero since the absolute
values of the root products at infinity are
$p^{1+(k+l)/2}$, strictly larger than $p^{j+1}$.
Let $z_{f,g,j}$ be the \'etale Rankin--Eisenstein
class for the auxiliary index $1$ on $Y_1(N)^2$
projected to the two newforms by
\cite[Definition~3.3.2]{KLZ}. Its dual test
vectors are pulled back from the individual levels.
Put
\[
 L_j=\big\langle\log(\operatorname{loc}_p z_{f,g,j}),
                           \eta_f^\alpha\otimes\omega_g\big\rangle .
\]
Here $\log$ means the inverse of the exponential on
its image. We suppress the Tate comparison on the
$j$-twist. This value is defined by
\cite[Proposition~5.4.1]{KLZmot}, since none of the
eigenvalues of Frobenius on the twisted dual is one.
Write $x\doteq_{\pm}y$ for $x=y$ or $x=-y$.

\begin{proposition}\label{prop:fpr}
With the rationality factors removed as in
\cite[\S3.3]{KLZ}, one has
\begin{equation}\label{eq:fplog}
  L_j \doteq_{\pm}
    l!\binom{k}{j}\frac{E_f E_f^*}{E_{f,g,j}}\,
       N^{k+l-2j}
       \lambda_{f_\alpha^c}
                \left(\Pi^{\rm oc}(g_A T^\flat)\right).
\end{equation}
The equality is over the coefficient field.
Only its square will be used.
\end{proposition}

\begin{proof}
We calculate after pairing. In particular we need
no relation modulo exact differentials between
sections of degree zero as in the argument for
\cite[Corollary~6.4.7]{KLZmot}. By
\cite[Proposition~5.4.1]{KLZmot}, the de Rham
image of the syntomic Abel--Jacobi vector gives
the desired logarithm. Here the exponential is
injective by purity. The rational vectors in
the two slots multiply the answer by
$\mathfrak g_f\mathfrak g_g$ with a possible sign
from the order of the pairings.
The finite-polynomial lift uses
$\eta=\mathfrak g_f\eta_f^\alpha$ and
$\omega=\omega'_g(1+j)$. These belong to the
required filtration steps since $j\le l$,
and the roots attached to $\eta\otimes\omega$
are different from $p^{-1}$ by purity.
Use the notation of \cite[\S\S6.3--6.4]{KLZmot}.
In particular $\sigma_{\rm rig},\sigma_{\rm dR}$ are the
Clebsch--Gordan images of the two Eisenstein sections,
and we take
\[
 P(X)=(1-p^{1+j}X/A)(1-p^{1+j}X/B),\qquad
 c_2=\frac{p^{2+2j}}{AB}.
\]
Let $G_0$ be the overconvergent primitive in
Definition~6.4.2 there, $\nabla G_0=P(\varphi)\omega$.
We use brackets for the contraction followed by the
rigid class and evaluation by $\mathscr P$.
With the signs of Proposition~6.4.3 there, the lift
has pairing
\[
 [\Xi]=[G_0\cup\sigma_{\rm dR}]
    -\left[b(\varphi_1,\varphi_2)
                  (\omega\otimes\sigma_{\rm rig})\right],
 \qquad b(X,Y)=\frac{P(XY)-P(X)}{1-Y}.
\]
In the second term contraction is understood as well.
By Proposition~6.3.3 the paired Abel--Jacobi value
with rational vectors is $[\Xi]/P(p^{-1}\alpha^{-1})$,
with the chosen cup ordering. Here restriction to the ordinary locus uses
the compact lift adjoint to restriction on
the other factor. For $p=3$ see Appendix~\ref{sec:ordinarythree}. The denominator is
$\prod_{\rho=A,B}(1-p^j/(\alpha\rho))$.

\subsection*{The primitive at the cusp}
In this pairing we may replace $\sigma_{\rm dR}$
by $(1-\varphi)\sigma_{\rm dR}=\nabla\sigma_{\rm rig}$.
Here are details that also handle a possible constant
coefficient of $G_0$. At the Tate curve the right
side of $\nabla G_0=P(\varphi)\omega$ is the
$p$-depletion of $g$ times its fixed frame and
Gauss sum, by \cite[p.~26]{KLZmot}.
Indeed $\varphi$ on the differential replaces
$g$ by $p^{l-j}\chi_g(p)Vg$, with
$Vg=g(q^p)$. Using $AB=p^{l+1}\chi_g(p)$
the two nonconstant terms in $P(\varphi)$
therefore give $-(A+B)Vg+ABV^2g$. This
explains the depletion even at nonzero slope. On the $n$-th
coefficient the connection is $n+J$, with $J$
nilpotent sending $v^{(a,b)}$ to $a v^{(a-1,b+1)}$.
Thus all negative coefficients and all positive
coefficients at multiples of $p$ vanish, and the
constant coefficient is a multiple of $v^{(0,l)}$.
This argument only uses the expansion on
the annulus, where the primitive is a section
of the coefficient module and has a Laurent
expansion. The second factor $\varphi\sigma_{\rm dR}$ has only
indices divisible by $p$. Its contraction with the
possible constant contributes zero to the split
coordinate. Indeed extracting that coordinate also
tests against $v^{(0,k)}$ in the first factor, and
testing both factors solely against the unit-root
direction annihilates the alternating tensor in
the Clebsch--Gordan map since $j>0$. Indeed
both tests are powers of the same covector
$\widetilde u$, so the determinant vanishes. The split
expansion of $G_0\cup\varphi\sigma_{\rm dR}$ is
therefore killed by $U$. Lemma~\ref{lem:fpp} proves
the replacement without choosing the constant of
a primitive.

\subsection*{The second Frobenius term}
Integrate by parts using $\nabla(G_0\cup\sigma_{\rm rig})$.
The polynomial identity
\[
      P(X)+b(X,Y)=1-c_2 X^2Y
\]
and Frobenius compatibility of contraction give
\begin{equation}\label{eq:fpXi}
 [\Xi]=-[\omega\cup\sigma_{\rm rig}]
     +\frac{c_2}{p\alpha}[(\varphi\omega)\cup\sigma_{\rm rig}].
\end{equation}
Here we used the Frobenius adjunction in the proof of
Lemma~\ref{lem:fpp} on the \emph{outer} Frobenius.

The split expansion of $\omega\cup\sigma_{\rm rig}$ is
$C g T$, where
\[
        C\doteq_{\pm}N^{k+l-2j}l!\binom{k}{j}\mathfrak g_g .
\]
Indeed by \cite[Definition~4.5.6 and Proposition~5.1.2]{KLZmot}
only the term of index $k-j$ in $\alpha_{\rm rig}$
contributes. It gives $(l-j)!$ up to the sign and
the level power. The divided alternating tensor supplies
$j!\binom{k}{j}\binom{l}{j}$ up to sign. To see its
normalization directly, the extreme term in the
$j$-th divided power of $x\otimes y-y\otimes x$ is
$\pm j!\,y^{[j]}\otimes x^{[j]}$. Multiplication
into the remaining single-direction divided powers
contributes the two binomial coefficients. This uses
the divided-power normalization of
\cite[\S3.3, p.~10]{LZ} and agrees with
\cite[Proposition~5.1.2]{KLZmot}. More explicitly,
the pure extreme power in the two tensor
factors gives $(j!)^2$ in the shuffle algebra
and the divided power removes one $j!$.
The coproduct of the remaining divided powers
has coefficient one. Thus the $j!$ survives
exactly once.

In the second bracket the expansion is
$C p^{l-j}\chi_g(p)(Vg)T$. In fact the three
factors on the $g$-differential from the Hodge
frame, $dq/q$ and the twist are $p^l,p,p^{-1-j}$,
respectively. On the level point the Gauss sum
changes by $\chi_g(p)$, since $x\mapsto px$ in
$G(\chi_g^{-1})$ has this effect. This is the
cusp change for the rational differential.
There is no additional action on the coefficient
field. The Eisenstein
factor inside this bracket has no Frobenius.
Now $U((Vg)T)=p^t gT$, so
\[
  [(\varphi\omega)\cup\sigma_{\rm rig}]
     = p^{l-j}\chi_g(p)\frac{p^t}{d}
                              [\omega\cup\sigma_{\rm rig}].
\]
In particular the scalar of the second term in
\eqref{eq:fpXi} relative to the unsigned first bracket is
\[
  \frac{c_2}{p\alpha}\,p^{l-j}\chi_g(p)\frac{p^t}{d}
          =\frac{p^k\chi_f(p)}{\alpha^2}
          =\frac{\beta}{p\alpha}.
\]
No nonvanishing of a pairing is used. This recovers
$[\Xi]=-E_f C\mathscr P(gT)$ in this cup order.

\subsection*{Normalization}
Apply \eqref{eq:fpdep}, then \eqref{eq:fpP}.
Divide by $\mathfrak g_f\mathfrak g_g$ when replacing
the two rational vectors by the ones defining $L_j$.
The adjoint trace in Lemma~\ref{lem:fpp} already includes
the degree of tame pullback. We obtain \eqref{eq:fplog}.
This calculation only used the finite-polynomial
lift through Proposition~6.4.3, together with
the split pairing and explicit differential
computations. It uses no ordinary idempotent.
\end{proof}

\section{Fixed-degree identities in both orders}
\label{sec:fqspade}

Use one good comparison weight and the two
small Coleman discs of \S\ref{sec:flcolumn}. Fix an
order $F,G$ of the two families, and let $u,v$
be their respective \emph{modular} weight
characters. They specialize at the points
of \S\ref{sec:fqdata} to $\varepsilon^{k+2}$
and $\varepsilon^{l+2}$. In this section
$f,g$ refer to the good-level forms in that
order. The first slot can thus be either
the theta family or the comparison family.
Write $N$ for the same common tame level.
The classical good points have simple
noncritical stabilizations as above. In
using sets of uniqueness we take only
sufficiently large integer weights, with
the tame levels exact.

Let $\mathcal G_{F,G}(u,v,\kappa)$ be the function
of \S\ref{sec:flcolumn} on the small product, before
restricting either modular weight. Thus we
divide the family class at $m=a=1$ by its
smoothing factor. We evaluate the mixed
regulator with argument $\kappa$, also
multiplying by $-\kappa(-1)\lambda_{N_f}(F)$.
The two period functionals including the
tame scalar, transported to the good levels
at a crystalline point, are
\begin{equation}\label{eq:fqper}
             \frac{\eta_f^\alpha}{E_f E_f^*},
             \qquad \omega_g
\end{equation}
on the respective lines by Proposition~\ref{prop:flperiod}.
Here the second period is evaluated after
the prescribed translation of the weight.
Both $E_f$ and $E_f^*$ are nonzero by purity
and simplicity. The smoothing factor is an
analytic unit in either order by the choice
of $c$ there. In particular, at the characters
$(\varepsilon^{k+2},\varepsilon^{l+2},\varepsilon^j)$
it is
\[
            c^2-c^{2j-k-l}\chi_f(c)^{-1}\chi_g(c)^{-1}.
\]

For $t\ge1$ define the meromorphic function
\begin{equation}\label{eq:fpsp}
  \mathcal S_t(u,v)=N^{-u+v+2t}\,
    \lambda_{F^c}\left(\Pi^{\rm oc}
          \big(G\,\theta^t E^{[p]}_{u-v-2t}\big)\right)
\end{equation}
by \cite[\S4]{Loe}. Exponents here are
additive weight characters on units.
We use the Eisenstein series with the
divisor power on the same variable as
the root of unity in Lemma~3.2 there.
The Rankin argument is $\sigma=\varepsilon\kappa$.

\begin{theorem}\label{th:fp}
On these products and for every integer
$t\ge1$ such that $u\varepsilon^{-2-t}$
belongs to the chosen cyclotomic component,
\begin{equation}\label{eq:fpsq}
   \mathcal S_t(u,v)^2=
      \mathcal G_{F,G}(u,v,u\varepsilon^{-2-t})^2 .
\end{equation}
In particular all poles on this product
are removable. The germ at a first weight
where a projection denominator vanishes
is included.
\end{theorem}

\begin{proof}
Use first $l>k$, $j=k-t\ge1$, $k+2>2t$ and
$b=\alpha B/p^{l+1}\notin p^{\mathbf Z}$.
Here $u\varepsilon^{-2-t}=\varepsilon^j$.
For the unsmoothed family class,
\cite[Theorem~5.4.2, Definition~3.5.2 and
Remark~3.5.3]{LZ} give at this character
the stabilized Rankin--Eisenstein class
multiplied by
\[
        \frac{1-p^j/(\alpha A)}
           {(-1)^j j!\binom{k}{j}\binom{l}{j}} .
\]
Indeed the moment on the right of the
theorem carries the same factor of $c$
just divided out on the family, since
$\sigma_c=1$ at $m=1$. Apply the two
pushforwards $P_{\alpha*},P_{A*}$ of
\cite[Definition~5.7.5]{KLZ} at $\ell=p$.
Both correspondences at generator level
are the composites with $j^\vee$ in
\S\ref{sec:flcm}, with the appropriate tame level
in each slot. Indeed their two degeneracy maps
forget the generator entirely or quotient by the
associated subgroup, including the same isogeny on
the symmetric tensors. Thus the push from the common
generator level in \cite[Definition~5.3.1]{LZ},
followed by the two subgroup correspondences, is
exactly the pair of pushforwards here after the tame
traces, by transitivity. The label $j$ on a moment
is independent of the notation for that pullback.
There is no division by the order of the diamond
group on descending the given class. These
correspondences are defined since $p\nmid N$,
and the newform class $z_{f,g,j}$ results
with the above multiplier times
\[
    (1-\alpha B/p^{j+1})
    (1-\beta A/p^{j+1})
    (1-\beta B/p^{j+1}).
\]
This uses \cite[Theorem~5.7.6]{KLZ} on
the unsmoothed classes, so the positioning
of the smoothing subscript in
\cite[Proposition~3.5.5]{LZ} is immaterial.
The correspondence maps are the ones
used in \eqref{eq:fqper} and commute with
localization and the exponential.

By \cite[Theorem~7.1.2]{LZ} the class vanishes
in the double quotient. Its full local
specialization after transport belongs to
the exponential image by
Proposition~\ref{prop:fpr} and its proof.
Thus \eqref{eq:fpmix} applies with the
extra first-period divisor $E_fE_f^*$.
The denominator $1-\alpha B/p^{j+1}$
cancels with the first of the three
stabilization factors. This denominator
is nonzero by $l>k$ and purity. The other
two factors, the moment numerator and
the numerator of \eqref{eq:fpmix} give
exactly $E_{f,g,j}$. Since
$j!(l-j)!\binom lj=l!$, this proves
\[
  \mathcal G_{F,G}(u,v,\varepsilon^j)
      \doteq_\pm
       \frac{E_{f,g,j}}{l!\binom{k}{j}E_f E_f^*}\, L_j .
\]
By \eqref{eq:fplog} this is
$\mathcal S_t(u,v)$ up to sign, since
$k+l-2j=2t-k+l$. In particular there
has been no division by $L_j$.

For details on density, work on sufficiently
small discs of constant slopes. For the tame
levels one can choose slope cuts just above
the two chosen slopes, below the classicality
bounds at the centres and avoiding the spectra
at the finitely many divisors of the levels.
The finite projective slope summands commute
with specialization locally. An eigensystem
of smaller tame level cannot match the chosen
central eigenvalues away from $pN$, by
\cite[Corollary~4.2]{Kass} and strong multiplicity
one. A linear combination of finitely many
good Hecke operators separating the finitely
many systems at the centres continues to
separate them after shrinking, by evaluating
the respective characteristic polynomials on
the chosen eigenvalue. At sufficiently large
classical weights with trivial character at
$p$, newness at $p$ is also impossible by
the $p$-new slopes $k/2,l/2$ and coincident
roots are excluded by slopes $(k+1)/2,(l+1)/2$.
The normalized first functional specializes
to the one in Lemma~\ref{lem:fpp}, by
simplicity and normalization after trace.

For each sufficiently large $k$ in the first
disc take $l$ arbitrarily large in the second.
Since $v_p(b)=v_p(\alpha)-v_p(A)$ is bounded
while the exponent of the complex absolute
value of $b$ is $(k-l)/2$, all sufficiently
large $l$ work. Each such tail contains
distinct weights converging to an interior
point, by adding multiples of $(p-1)p^n$
to a central integer. The same holds for
the allowed $k$. After clearing the square
of $\prod_{r=2}^{2t}(\nabla_u-r)$, with
$\nabla_u=\log(u(1+p))/\log(1+p)$, both
expressions are analytic by \cite[\S4]{Loe}
and Lemma~\ref{lem:flgeom}. Apply uniqueness
first in the second weight and then in
the first. In the fraction field of a
connected product of discs two elements
of equal square differ by a sign. This
also covers the identically zero case
and proves removability.
\end{proof}

The classical calculation in this proof, including Proposition~\ref{prop:fpr}
and \eqref{eq:fpmix}, uses the stated crystalline hypotheses and the chosen
period and smoothing conventions, not residual absolute irreducibility.
It is used with ordinary comparison families in \cite{FWII}.

For clarity, the proof uses the family
class, its moment formula, its vanishing
in the double quotient and the analytic
period construction. It does not appeal
to the interpolation assertions of
\cite[Theorems~7.1.5 and 9.2.1]{LZ}.
No projector on an unbounded set of
degrees is required.

\section{The comparison on the ramified arc}
\label{sec:fqarc}

Return to the weight-two comparison data
of \S\ref{sec:krsetup}, with
the hypotheses on the comparison forms,
field, lattices, levels and support there.
In particular the odd prime $p$ splits in $K$ of odd
fundamental discriminant $-D_K$,
$D_K>4$ and $p\nmid D_K\varphi(D_K)$.
The weight-two form has globally absolutely
irreducible reduction and chosen slope
less than one. At the common special prime
$q\Vert M$ ramified in $K$ the component
is an unramified twist of Steinberg. All
other primes of $M$ split. Use the good
comparison sequence $g_i$ and the same
integral representatives and twists as in
Theorem~\ref{th:ftrankin} and \S\ref{sec:krsetup}.
We write $k_i$ for the modular weight of
$g_i$, so it includes the shift by two
in the previous section. Put
\[
  D_i=L\Delta_i,\qquad J_i=L\mathcal P_i,\qquad
  F_i=E_i H J_i
\]
with $H$ as in Corollary~\ref{cor:ftcmperiod}. In the
following statements $i=0$ refers to the
weight-two limit. The mixed determinant
$M_i^\Sigma$ uses the full local rows of
\S\ref{sec:frsupport}. The integral cuspidal
functional, its normalized projection $s$
and the two functions $\mathcal G_1,\mathcal G_2$
are exactly those in \S\S\ref{sec:flcm}--\ref{sec:flcolumn}.

\begin{theorem}\label{th:fqd}
For any sufficiently deep fixed $\psi$ as in
Proposition~\ref{prop:frdiamond} with the nonzero
limiting germ of Lemma~\ref{lem:krgerm},
on one closed disc
about $m=0$ of positive radius for all
sufficiently large $i$ we have
\begin{equation}\label{eq:fqarc}
 (M_i^\Sigma H J_i)\circ A_i
      =(D_i\circ A_i)\, b_i\, C_i\mathcal I_i,\qquad
 b_i=\pm(HsU_i^*)\circ A_i ,
\end{equation}
where $C_i=C_{B,i}S_{g_i}\ne0$ and $U_i^*$
is an integral power series unit. The signs
may depend on $i$. The analytic $\mathcal I_i$
are invertible there, the $b_i$ are uniformly
bounded and $|b_i(0)|\le1$. With
$\mathcal M_i=(M_i^\Sigma/E_i)\circ A_i$,
\begin{equation}\label{eq:fqcentre}
       |\mathcal M_i(0)u_i u'_i|
                       = |C_i\mathcal I_i(0)|.
\end{equation}
The scalars $u_i,u'_i$ here are the evaluations
of the integral supported Kato coordinates of
$g_i$ and its primitive quadratic twist.
This statement does not require a boundary inequality.
\end{theorem}

\begin{proof}
On the crystalline theta sheet of
\S\ref{sec:frspade} the modular weight is
$\varepsilon\rho(\theta)$. In the first
order take $F$ to be this family and
restrict the second family to $g_i$ with
its chosen stabilization. Use the positive
degrees $t$ satisfying
$-1-t\equiv a+e\bmod p-1$. Then
$u\varepsilon^{-2-t}=\rho(\theta)\varepsilon^{-1-t}$.
In the opposite order use $F$ through $g_i$
and $k_i-2-t\equiv a+e\bmod p-1$. Now keep
the first family variable. Both congruences
allow infinitely many positive degrees and
both arguments have the required finite part.
Theorem~\ref{th:fp} gives exactly
\eqref{eq:frs1}--\eqref{eq:frs2}, with the same trace
and the same power of the common tame level.
The meromorphic identities suffice even if
the disc for the first variable in the
second order is shrunk separately for each
degree. More explicitly, the third argument of
\eqref{eq:fpsq} in the first order is
$(\varepsilon\rho(\theta))\varepsilon^{-2-t}
=\rho(\theta)\varepsilon^{-1-t}$. In the second order
it is $u\varepsilon^{-2-t}$ before setting $u=u_0$.
These are exactly the two arguments in
\eqref{eq:frs1} and \eqref{eq:frs2}. We retain the
squares, so the two comparisons require no identification
of signs. No specialization at degree zero
of Theorem~\ref{th:fp} is required.

Here are the details of the passage to the
arc. Put
\[
 P=M_i^\Sigma H J_i,\qquad
 Q=\Delta_i C_i H(Ls)U_i^* .
\]
These are analytic on the bidisc, since the
same $L$ clears the coordinates of the
ordinary idempotent, including $s$.
By Proposition~\ref{prop:frsmall} the first
comparison gives $J_i^2=L^2\mathcal G_1^2$
on the small sheet times the chosen component.
By Theorem~\ref{th:flcommon} this implies
\[
        P^2=Q^2\mathcal G_2(u_0,\cdot)^2
\]
there, where $u_0$ is the weight of $g_i$.
The second part of Proposition~\ref{prop:frsmall}
continues this identity to the degree-zero
curve $\kappa=\rho(\theta)\nu$ with
$\nu=\omega^{a+e}\psi$. On $A_i$ the resulting
period is precisely $\mathcal I_i$. This proves
the square of \eqref{eq:fqarc}. The sign in
that formula is available since the analytic
ring of a disc is a domain. No restriction
of a denominator was cancelled.

By Corollary~\ref{cor:ktcmcolumn} and its closing observation, $s$ is regular
near zero and $|H(0)s(0)|\le1$. It is fixed
as $i$ varies and the $Y$ coordinate of the
arc is independent of $i$. This gives the
claimed bounds. Apply Proposition~\ref{prop:frdiamond}, Lemma~\ref{lem:freuler} and Theorem~\ref{th:frcentral} and shrink
the disc once for the invertibilities and
\eqref{eq:fqcentre}. Since $F_i=E_i H J_i$,
dividing by $E_i\circ A_i$ is permissible on
this disc. No division by $J_i$ at the centre
is needed.
\end{proof}

\section{Nonvanishing and a comparison of two leading coefficients}
\label{sec:fqleading}

We give a consequence of \eqref{eq:fqarc} which
uses neither unitary-group tests nor analytic
division in two variables. Work in the same
comparison setting, with
\[
    R_i=(Ls)\Delta_i,\qquad T_i^{\rm an}= E_i J_i .
\]
The superscript distinguishes this scalar from
the arithmetic lattice. The common denominator
$L$ in both expressions is essential. The
factor $H$ has disappeared. The coefficients
are integral in a discretely valued field,
since $J_i,\Delta_i,E_i$ are defined over
the given finite extension and $Ls$ uses
at most the completed unramified extension,
by Corollary~\ref{cor:ktcmcolumn}. Fix one embedding
if the coefficient tensor product is split.
In this section $v(p)=1$.

For a nonzero integral series $R(X,Y)$ write
$r(R)$ for its order in $Y$ and
$R^\circ(X)=[Y^{r(R)}]R$. For any nonzero
one-variable integral series $V=\sum V_n X^n$
over such a coefficient ring put
\[
    \mu(V)=\min_n v(V_n),\qquad
    \lambda(V)=\min\{n:v(V_n)=\mu(V)\}.
\]
Both are additive on products, by removing
a scalar of minimal valuation and reducing
modulo the maximal ideal.

\begin{theorem}\label{th:fqleading}
Under the comparison hypotheses of
Theorem~\ref{th:fqd}, $\Delta_0\ne0$, $Ls\ne0$,
and $r(R_0)=r(T_0^{\rm an})$. Put
\[
          R^\circ=R_0^\circ,\qquad
          T^\circ=(T_0^{\rm an})^\circ .
\]
For every sufficiently deep finite character
$\psi$ of $\Gamma$, with $\zeta=\psi(\gamma)$,
and all sufficiently large $i$ depending on
$\psi$, we have
\begin{equation}\label{eq:fqpsi}
 v(T^\circ(\zeta-1))-v(R^\circ(\zeta-1))
                 =v(u_i)+v(u'_i).
\end{equation}
There are separate inequalities
\begin{equation}\label{eq:fqdefects}
 \mu(T^\circ)\ge\mu(R^\circ),\qquad
 \lambda(T^\circ)\ge\lambda(R^\circ).
\end{equation}
Their simultaneous equality is equivalent
to both supported good coordinates being
units for all sufficiently large $i$.
\end{theorem}

\begin{proof}
Theorem~\ref{th:ftrankin} gives $T_0^{\rm an}\ne0$.
For primitive $\zeta$ of order $p^n$, discrete coefficients
give, for all sufficiently large $n$,
\begin{equation}\label{eq:fqtorsion}
 v(V(\zeta-1))=\mu(V)+\lambda(V)/d_n,
 \qquad d_n=(p-1)p^{n-1}.
\end{equation}
Indeed the minimum among coefficient valuations plus
index divided by $d_n$ is uniquely attained at
$\lambda(V)$. In \eqref{eq:ftarcs}, $Y$ has a simple zero
at $m=0$ and $X(0)=\zeta\gamma^{-t_i}-1$,
$t_\infty=0$. Thus for every deep fixed $\psi$
the limiting germ $T_0^{\rm an}\circ A_\infty$ is nonzero
by \eqref{eq:fqtorsion} on its first coefficient in $Y$.

On the common smaller closed disc of Theorem~\ref{th:fqd}
put $a_i=R_i\circ A_i$, $t_i^*=T_i^{\rm an}\circ A_i$,
and similarly for $i=\infty$. They converge in Gauss
norm by Theorem~\ref{th:ftrankin} and
Lemma~\ref{lem:krgerm}, multiplying $D_i$ by the
fixed $s$ and removing $H$ from $F_i$ by
multiplicativity of the norm. By \eqref{eq:fqarc},
after cancelling the nonzero function $H(Y)$,
\[
 a_i=t_i^*q_i,\qquad
 q_i=\frac{\pm\mathcal M_i}{C_i\mathcal I_i(U_i^*\circ A_i)},
 \qquad |q_i(0)|=|u_i u_i'|^{-1}\ge1
\]
using \eqref{eq:fqcentre} and integrality.
Since the norms of $t_i^*$ eventually equal
$\|t_\infty^*\|>0$, multiplicativity first bounds
$q_i$, then shows it is Cauchy. Thus
$a_\infty=t_\infty^*q_\infty$ with
$|q_\infty(0)|=|q_i(0)|\ge1$ eventually.
In particular $\Delta_0,Ls$ are nonzero.
For each sufficiently deep character
\eqref{eq:fqtorsion} also applies to $R_0^\circ$:
the simple parameter $Y$ identifies the orders of
the limiting germs with the $Y$-orders, equal since
$q_\infty(0)\ne0$. The common factor $Y'(0)$ cancels,
giving $q_\infty(0)=R^\circ(\zeta-1)/T^\circ(\zeta-1)$.
This proves \eqref{eq:fqpsi}.

For the separate inequalities take the product of the
integral, untranslated coordinate series $V_iV_i'$.
These use one finite coefficient extension by
Proposition~\ref{prop:ftcoleman} and the chosen primitive
bases; changes of bases affect only evaluated units.
Diagonal compactness gives a coefficientwise
convergent subsequence to an integral series $V$.
Only this product needs compactness, not the
unramified ring of $Ls$. Integral coefficient bounds
give convergence at each fixed open-disc point,
uniformly in the tail. Equation \eqref{eq:fqpsi}
implies
$|V(\zeta-1)|=|T^\circ(\zeta-1)/R^\circ(\zeta-1)|>0$
for every deep character (the threshold in $i$ may
depend on it). Apply \eqref{eq:fqtorsion} to all three
nonzero series and compare the constant term and
$1/d_n$ coefficient:
\begin{align}
 \mu(T^\circ)-\mu(R^\circ)&=\mu(V),&
 \lambda(T^\circ)-\lambda(R^\circ)&=\lambda(V).
 \label{eq:fqprofile}
\end{align}
Both are nonnegative. Equality in both is equivalent,
by \eqref{eq:fqpsi} at one fixed deep character,
to eventual $|u_i u_i'|=1$; integral coordinates have
unit value in the open disc exactly when they are units.
\end{proof}

\proofpart{IX}{Definite periods and the two scalar values}
We retain the central and projective volumes and distinguish the two Iwahori flags in the reference pairing.

\section{Primitive periods on the definite quaternion algebra}
\label{sec:fadefinite}

The definite period uses a finite character and
a different integral normalization from the
holomorphic CM test. We give the proof with
a finite central character. In particular, the
two dual vectors may be normalized separately.

Let $q>5$ be a prime congruent to $7$ modulo
eight, $K=\mathbf Q(\sqrt{-q})$ and $D$ the
definite rational quaternion algebra of
discriminant $q$. Fix $K\hookrightarrow D$ and
local identifications diagonalizing the split
torus at the split primes to be used. At nonsplit
unramified places use integral embeddings. Take
an odd prime $p$ split in $K$. Let $\pi$ be the unitary
representation of a weight-two cuspidal newform
$g_0$ with finite central character $\omega_\pi$,
absolutely irreducible residual representation at
$p$, only nonsplit level prime $q$, and
$\pi_q=\mathrm{St}\otimes\nu_q$ with $\nu_q$
unramified of square one. Put
$\epsilon_q=\nu_q(q)$. Denote the transfer
to $D^\times$ by $\pi^D$.

Let $l_0,\ell$ be distinct odd split primes of
spherical level away from $p$, with $l_0>3$
and $\ell\nmid h_K$. Let $A_0$ be a finite
order Hecke character of $K$ restricting to
$\omega_\pi$ on rational ideles, unramified
at $\ell$ and at every nonsplit place, with
\[
   A_{0,q}(\sqrt{-q})=\epsilon_q,\qquad
   A_{0,l_0}|_{\mathcal O_{K,l_0}^\times}
        =(\nu_0,\nu_0^{-1}),\qquad
             \mathrm{cond}(\nu_0)=l_0^s,\quad s\ge2 .
\]
Use a right vector $f$ of $\pi^D$, spherical
at both auxiliary places, transforming on torus
units elsewhere by $A_0$. Take $f'$ in the dual
with inverse unit types and the same spherical
conditions. Realize them as scalar functions
on $D^\times\backslash\widehat D^\times$ over
a number field, integral at the chosen prime
above $p$ and each having a unit value. Triviality
of the archimedean type follows from weight two.
For a split prime $l$ let $u_l(y)$ be the upper
unipotent with entry $y$, supported there.
Write
\[
           x_0=u_{l_0}(l_0^{-s}),\qquad
           x_n=u_\ell(\ell^{-n}),\quad n\ge2 .
\]
Let $\mathcal C_{s,n}$ be the quotient of
$\widehat K^\times$ by $K^\times$, finite rational
ideles, torus units off $l_0,\ell$, and units
whose ratios are one modulo $l_0^s,\ell^n$
respectively at these places. By a free twist
at $\ell$ we mean a character of the free
anticyclotomic $\mathbf Z_\ell$-quotient, with
its conductor measured at either split place.

\begin{theorem}\label{th:fadefinite}
For every sufficiently large $n$ and every free
twist $\varphi$ of conductor $\ell^n$, put
$A=A_0\varphi$. Both of the following sums are
$p$-units:
\begin{equation}\label{eq:fadefinite}
   \sum_{a\in\mathcal C_{s,n}} A(a)^{-1} f(a x_0 x_n),
   \qquad
   \sum_{a\in\mathcal C_{s,n}} A(a) f'(a x_0 x_n).
\end{equation}
No condition that $p$ be prime to the order
of the class group, the tame parts of the
character groups or the split level indices is
needed.
\end{theorem}

\begin{proof}
Treat the first sum with $\chi=A_0^{-1}$; the dual
case follows by dualizing, preserving residual
irreducibility. The stated quotient is the stabilizer
of the products, by conjugating diagonal units by the
two unipotents and cancelling rational ideles.

Let $\mathcal C_n$ be the corresponding quotient
with all units removed at $l_0$. The kernel of
$\mathcal C_{s,n}\to\mathcal C_n$ consists of
the unit ratios $(\mathbf Z/l_0^s)^\times$.
Indeed a global element with valuations those
of a rational idele is a rational number times
a global unit, hence rational. Summing over
this kernel replaces $f$ by
\[
       f_*=\sum_{a\in(\mathbf Z/l_0^s)^\times}
                      \nu_0(a)^{-1}R(u_{l_0}(a/l_0^s)) f .
\]
Here $R(g)$ is right translation. This follows
by moving the diagonal unit to the right,
and the resulting unit type at $l_0$ is
$(\nu_0,\nu_0^{-1})$. We are left with
\[
        \sum_{a\in\mathcal C_n}
                \chi(a)\varphi(a)^{-1} f_*(a x_n).
\]

\emph{The two additive projections.}
Bars denote reduction at the fixed prime.
We first show $\bar f_*\ne0$. For a primitive
character $\nu$ of conductor $l^s$ at $l=l_0$
write $S_\nu=\sum_{a\bmod l^s}^*\nu(a)
 R(u_l(a/l^s))$. On vectors fixed by
$u_l(\mathbf Z_l)$,
\[
 S_{\nu^{-1}}S_\nu
     =\nu(-1)l^s
         \left(1-\frac1l\sum_{a\bmod l}R(u_l(a/l))\right).
\]
Indeed additive Fourier transformation on
$\mathbf Z/l^s$ gives zero on nonprimitive
frequencies and on primitive ones the product
of the primitive Gauss sums. The identity
reduces since $l\ne p$, even if part of the
order of $\nu$ is lost. Thus vanishing of
$\bar f_*$ would imply invariance of $\bar f$
by $u_l(l^{-1}\mathbf Z_l)$.

Together with spherical invariance this implies
$\mathrm{SL}_2(\mathbf Q_l)$-invariance (the two root
groups and a diagonal dilation generate it). By
strong approximation for the norm-one group away
from $l,\infty$, any such function factors through
the finite abelian norm quotient
$\mathbf Q_{>0}^\times\backslash\widehat{\mathbf Q}^\times/
\operatorname{nr}(H)$ for an open compact stabilizer $H$.
The good double coset at $t$ acts on it by $t+1$
times uniformizer translation. A simple character
constituent of the translates of $\bar f$ would
give $\bar a_t(g_0)=(1+t)\lambda(t)$ at every good
prime, contradicting residual irreducibility by
class field theory and Chebotarev. Hence $\bar f_*\ne0$.

For any $b\ge1$ and primitive $\ell^b$-th
root $\xi$ in the residue algebraic closure put
\[
       F_\xi(g)=\sum_{y\bmod\ell^b}
                   \xi^y\bar f_*(g u_\ell(y/\ell^b)).
\]
If it vanished, unit diagonals would imply vanishing for
all primitive frequencies. Fourier inversion would give
invariance under $u_\ell(\ell^{-1}\mathbf Z_\ell)$,
and the preceding spherical/strong-approximation argument
would make $\bar f_*$ a function of reduced norm.
This contradicts its character $\bar\nu_0^2$ on
$\operatorname{diag}(a,a^{-1})$ at $l_0$, nontrivial on
principal units since $s\ge2$ and $l_0\ne p,2$.

\emph{Trace at the varying prime.}
The inverse limit of $\mathcal C_n$ is the
product of a finite group $\Delta$ of order
prime to $\ell$ and the principal ratios
$1+\ell\mathbf Z_\ell$. Indeed the ratio
subgroup $\mathbf Z_\ell^\times$ has quotient
the ideal class group by the same calculation
with global units, and $\ell\nmid h_K$.
The principal group is the free anticyclotomic
quotient, by the ray class description.
Choose a finite residue field containing the
values of $\bar f_*,\bar\chi$ and $\mu_\ell$.
The Galois image over this field on all
$\ell$-power roots is $1+\ell^b\mathbf Z_\ell$
for some $b\ge1$, by taking the closed subgroup
generated by its cardinality. The normalized
trace from finite layers of roots retains
roots of order dividing $\ell^b$ and kills
the rest, by a geometric sum. The degrees
are powers of $\ell$, hence invertible.

Suppose the sum vanishes on reduction and
$n>2b+1$. Reindex it by multiplication by any
$a\in\widehat K^\times$, divide by
$\bar\chi(a)\bar\varphi(a)^{-1}$ and take this
trace. The principal ratios left by the trace
are represented by
$d_y=\operatorname{diag}(1+\ell^{n-b}y,1)$
at $\ell$, for $y\bmod\ell^b$. By primitivity,
$\bar\varphi(d_y)^{-1}=\xi^y$ for a primitive
$\xi$, and $x_n^{-1} d_y x_n=u_\ell(y/\ell^b)d_y$.
The class in $\Delta$ supported at $q$ with
value $\sqrt{-q}$ has order dividing two.
The terms differing by that class agree since
$\chi_q(\sqrt{-q})=\epsilon_q^{-1}$ and
$\pi^D_q=\nu_q\circ\mathrm{nr}$. Combine
those terms, dividing by two only if the
class is nontrivial. With finite idele
representatives $\tau_i$ for $\Delta$ modulo
this class, including $\tau_1=1$, we get
\begin{equation}\label{eq:facv}
       \sum_i \bar\chi(\tau_i) F_\xi(a\tau_i x_n)=0
                         \qquad(a\in\widehat K^\times).
\end{equation}

\emph{Independent variation of one value.}
Apply \cite[Definition~2.8 and Corollary~2.10]{CV}
with the initial algebra $D$, varying prime
$\ell$ and the singleton collection whose
only member is the empty set. The parity
condition is $0+1+1$ even, and the reduction
is the map into the definite double quotient
for $D$ itself. The reciprocity images of the
$\tau_i$ are distinct modulo the $\ell$-rational
subgroup. Indeed if the ratio class had a
representative with $\ell$-component in
$K^\times\mathbf Q_\ell^\times$, normalize that
component to one. A power of the resulting
representative is a rational finite idele
times units off $\ell$ times a global element
of $K^\times$. This global element has scalar
$\ell$-component and is rational. Thus valuations
at split pairs away from $\ell$ agree. Removing
rational valuations leaves only the parity at
the ramified prime $q$, already combined above.

Take one sufficiently small open compact level
$H$ for the finitely many $F_\xi$, integral
at $\ell$. The CM points of $x_n$ are distinct
modulo $H$ and in a single $\ell$-isogeny class.
Indeed the order cut out by the conjugate
of $M_2(\mathbf Z_\ell)$ in the diagonal
algebra consists of pairs equal modulo
$\ell^n$, by direct conjugation. This order
is unchanged by left torus multiplication
and right integral invertible matrices.
Use the full abelian Galois group as the compact
open subgroup in the cited corollary. At all
sufficiently large $n$, the tuples
$(a\tau_i x_n)_i$ in the definite quotient
therefore fill the products of norm fibres over
each allowed simultaneous norm translate.
In particular we may vary the first entry alone
in a fibre whose norm is a norm from $K$.
Here $\mathrm{nr}(x_n)=1$ and $\tau_1=1$.
Equation \eqref{eq:facv} would make $F_\xi$
constant on every such fibre.

Some such fibre has a nonzero value. Indeed
$\mathbf Q_{>0}^\times N(\widehat K^\times)$
has index two in the finite rational ideles
by class field theory, and the local group
at the ramified prime $q$ meets both classes.
Right translation by $D_q^\times$ has all
local norms and acts by nonzero scalars on
$F_\xi$. On the other hand
\[
       F_\xi(g u_\ell(1/\ell^b))=\xi^{-1}F_\xi(g)
\]
in that same norm fibre, a contradiction.
The level and the finite list of $\xi$ are fixed,
so the exclusion is uniform in the primitive
character for every sufficiently large $n$.
\end{proof}

\begin{corollary}\label{cor:faflags}
Use the weight-two $g_0$ of Theorem~\ref{th:fichoice}.
At $p$ write $\tau_1,\tau_2$ for the two inducing
unit characters in the principal series case,
distinct if ramified. Use $1,1$ for a spherical
or unramified special representation. Fix either
ordering in the ramified case. One can arrange
the hypotheses of Theorem~\ref{th:fadefinite}
with $A_0$ of unit type $(\tau_1,\tau_2)$ at $p$
and type $(\omega_{\pi,l},1)$ on units at
the other old split primes. The first vector at
$p$ can be of upper Iwahori type
$\tau_1(k_{11})\tau_2(k_{22})$, and the second
a Weyl translate of upper type
$\tau_2^{-1}(k_{11})\tau_1^{-1}(k_{22})$
in the dual. Use spherical vectors at $p$ when
unramified. At the old split primes off $p$
one can use the newvectors in the two models
with the torus factors reversed in the diagonal
embedding.
\end{corollary}

\begin{proof}
The finite central character is even, and the
auxiliary special prime has the sign and the
unramified central character with value one
required above. Form $C$ with unit pairs
$(\omega_{\pi,l},1)$ at split conductor primes,
including $p$ if needed, and trivial units
elsewhere. The unit prescription descends by
evenness and extends over the finite class
quotient. On rational ideles the restriction
is determined by units since $\mathbf Q$ has
trivial narrow class group. Thus $C_q(\sqrt{-q})$
is a sign by unramifiedness and the rational
restriction. Multiply $C$ by an anticyclotomic
character of unit pairs $(\tau_2^{-1},\tau_2)$
at $p$ and $(\nu_0,\nu_0^{-1})$ at $l_0$, trivial
on the other units. Existence follows by the
same extension and the trivial rational
restriction. Evaluating on the principal element
$\sqrt{-q}$ shows that the resulting $q$-value is
\[
           C_q(\sqrt{-q})\tau_2^{-1}(-1)\nu_0(-1).
\]
Choose the tame parity of $\nu_0$ to give the
desired sign, keeping its primitive wild part.
This constructs $A_0$.

At $p$ the two distinct unit characters give
the indicated lines by the two Bruhat cells in
the finite induced model modulo $p$. For the
special representation use its Iwahori line.
The Weyl translation gives exactly the inverse
diagonal type and preserves primitivity of
function values. At the old tame split primes
the newvector transforms under $K_0$ by the
central character on the lower diagonal, giving
the indicated order of the embedding. At $q$
use the sign character of reduced norm.
These local specifications yield the two
global lines by Jacquet--Langlands and
multiplicity one. They can be realized over
number fields by the finite double quotient
and algebraic Hecke and type equations.
Divide each vector by a value of least
valuation. This proves the assertion.
\end{proof}

When the data also satisfy the hypotheses
of Theorem~\ref{th:fajoint}, its first free
twist can therefore be chosen so that both
sums in \eqref{eq:fadefinite} are units. This
uses the uniform conclusion at the definite
algebra. It is a statement about the raw sums.
The measure constants in a period formula
require a separate comparison.

\section{Cancellation of the definite adjoint period}
\label{sec:faadj}

Use Corollary~\ref{cor:faflags} with
$q\equiv-1\bmod p$ and with no extra ramification
of $A_0$ off $p,l_0$ and the old level. At the
old tame split primes use the unit pairs and
embedding order of that corollary. At the other
split primes off $p,l_0,\ell$ take unramified
characters and vectors. Put
\[
     \mathcal A=A/(\omega_\pi\circ N_{K/\mathbf Q}),
     \qquad L_A=L^{\rm fin}(1/2,\pi_K\otimes\mathcal A).
\]
Thus $\mathcal A^c=A^{-1}$, so the finite
central value with $A^{-1}$ is also $L_A$.
In a numerical constant write $\pi_{\rm R}$ for
the circle constant. Write $\sim_p$ for equality
up to an algebraic $p$-unit in a fixed comparison
of algebraic numbers. It is the ratio of complete
expressions which is compared, without assigning
a valuation individually to complex periods.

Let $\mathcal P=D^\times/\mathbf G_m$.
Use Haar measure of mass one at infinity and
of mass one on the images of maximal order units
away from $q$, with mass $1/(q-1)$ on the image
of maximal order units at $q$. Fix tensor
identifications of the two automorphic
realizations so the test tensors give the
two primitive forms of Corollary~\ref{cor:faflags}
before the translations by $x_0x_n$. Take
nonzero local reference pairings on these
vectors off $p$. At $p$ use \emph{any} reference
vectors with nonzero invariant pairing $b_p^0$.
Write $N_D^0$ for the integral of the product
of the corresponding two global reference
vectors over $[\mathcal P]$. In particular
the two test vectors at $p$ need not pair
nontrivially with each other. Write $f_p,f'_p$
for those test vectors, already including the
relative Weyl translation of the dual when
specified. Let
\begin{align}
 \mathcal W_p
   &=
  \frac{\zeta_p(1)L_p(1,\operatorname{Ad}\pi)}
   {\zeta_p(2)L_p(1/2,\pi_K\otimes\mathcal A)}
  \int_{\mathbf Q_p^\times}
    \frac{b_p(\pi_p(d(y))f_p,f'_p)}{b_p^0}
                     A_P(y)^{-1}\,d^\times y ,
                      \label{eq:fawp}
\end{align}
where $P$ is the first diagonal place above $p$,
$d(y)=\operatorname{diag}(y,1)$, $b_p$ is invariant,
and the units have measure one.

At a split prime $l\ne p$, take normalized
Whittaker newvectors $W,W'$ with equal standard
additive characters and set
\[
    b_l(W,W')=\int_{\mathbf Q_l^\times}
                  W(d(y))W'(d(-y))\,d^\times y,\qquad
    B_l=\frac{\zeta_l(2)b_l(W,W')}
             {\zeta_l(1)L_l(1,\operatorname{Ad}\pi)} .
\]
This is the invariant pairing between the
representation and its dual. The value is
nonzero by unitarity and normalized newvector
uniqueness, since after reversing the additive
character the dual vector can be realized by
complex conjugation. At spherical primes
$B_l=1$ by summing the spherical Whittaker
values, equivalently the generating identity
for the products of the two symmetric-power
traces with inverse Satake parameters.
Write $M^+$ for the prime-to-$pq$ level.

\begin{theorem}\label{th:faadj}
For the deep twists of Theorem~\ref{th:fadefinite},
\begin{equation}\label{eq:faadj}
     \frac{N_D^0 L_A}{L^{\rm fin}(1,\operatorname{Ad}\pi)}
                       \mathcal W_p
      \ \sim_p\ \pi_{\rm R}^{-1}\prod_{l\mid M^+}B_l .
\end{equation}
In particular both $\mathcal W_p$ and $L_A$ are
nonzero. This assertion concerns their product
with the specified reference norm. It makes no
unit assertion for $\mathcal W_p$ separately.
\end{theorem}

\begin{proof}
We first specify the use of Waldspurger's
bilinear identity. On the torus use the quotient
of the multiplicative measures $\zeta_v(1)
\,dx/|x|_v$ with self-dual additive measures
and standard trace characters on the two fields.
Write $P_1,P_2$ for the periods of the two
translated test vectors against $A^{-1},A$,
respectively, and $c_{\rm Tam}$ for the factor
from our measure on $[\mathcal P]$ to Tamagawa
measure. With completed global factors the
identity in our conventions is
\begin{equation}\label{eq:fawal}
 \frac{P_1 P_2}{c_{\rm Tam}N_D^0}
  =\frac{\zeta(2)L(1/2,\pi_K\otimes A^{-1})}
          {2L(1,\operatorname{Ad}\pi)}
               \prod_v \alpha_v .
\end{equation}
Here $\alpha_v$ is the integral of the matrix
coefficient between the two local test vectors
against $A_v^{-1}$ on the torus modulo scalars,
divided by the corresponding reference pairing,
and multiplied by
\[
      \frac{ L_v(1,\epsilon_K)L_v(1,\operatorname{Ad}\pi)}
           {\zeta_v(2)L_v(1/2,\pi_K\otimes A^{-1})}.
\]
The character $\epsilon_K$ is quadratic for $K$.

For general central character use
\cite[II.3--7, Propositions~4--5 and Lemmas~6--7]{Wal},
not Proposition~7 (trivial centre). The hypotheses
II.2(i),(ii) hold for a decomposable cuspidal transfer
by global Whittaker factorization and local uniqueness;
both division places are discrete series as in
Theorem~1 there. The second copy twisted by
$\omega_\pi^{-1}\circ\operatorname{nr}$ is the dual,
and $(A^c)^{-1}$ on the untwisted copy becomes $A$
on the dual. Surjectivity of the Shimizu maps allows
independent test and reference pairs. The global
multipliers of Propositions~4,5 are the completed
central value and $2\zeta(2)^{-1}L(1,\operatorname{Ad}\pi)$;
the local multipliers of II.3,5 and Lemmas~6,7 are
exactly the normalization in \eqref{eq:fawal}.
Thus the reference normalization cancels, including
a change of reference vector at $p$. The reference
pairing is nonzero and the adjoint value is nonzero
by Proposition~5.

\emph{The measures.}
First
\begin{equation}\label{eq:fatam}
          c_{\rm Tam}\zeta^{\rm fin}(2)
                            \sim_p\pi_{\rm R}^2.
\end{equation}
Use the rational differential $d^4x/\operatorname{nr}(x)^2$
modulo $dz/z$ in the basis of $D=(-1,-q)$.
At a split place the order-unit fraction
$(1-l^{-1})(1-l^{-2})$ divided by the central fraction
is $1-l^{-2}$; at $q$ the unit fraction is $1-q^{-2}$
and the chosen compact mass is $1/(q-1)$, giving
$q(1-q^{-2})$. Additive covolume corrections occur
only at $2,q$. At infinity the norm is diagonal
$(1,1,q,q)$, giving real factor $\pi_{\rm R}^2/q$.
This proves \eqref{eq:fatam} for Tamagawa measure,
in particular $c_{\rm Tam}\sim_p6$, retaining its
valuation at $p=3$.

The ratio units at a split place have mass one.
At an inert place the quotient has mass one.
At $q$ the compact unit quotient has mass
$q^{-1/2}$ with index two in the whole local
quotient. At infinity the mass is two by the
complex trace measure, as in \cite[\S2.2]{Hu}.
For $l=l_0,\ell$ put $j_l=s,n$ respectively
and $M_l=(l-1)l^{j_l-1}$. Each coset of the
finite torus sum therefore has volume
$\sim_p (M_{l_0}M_\ell)^{-1}$. Indeed its unit
stabilizer away from these indices is the full
unit quotient. The only global elements
identified inside this compact unit domain,
modulo rational ideles and with the infinite
factor included, come from global units by the
rational valuation argument of
Theorem~\ref{th:fadefinite}. They are just
rational signs. Thus
\[
                   P_1 P_2\sim_p
                     (M_{l_0}M_\ell)^{-2}
\]
by that theorem. In particular no class number
has been removed by averaging.

\emph{The local integrals.}
The factor at $p$ is precisely $\mathcal W_p$.
At an old split prime $l\ne p$ the torus is
ordered so that $A^{-1}$ on the first diagonal
entry is unramified. Call this character $\mu$.
The unnormalized integral of the numerator in
the Whittaker pairing separates, by the change
of variable $z\mapsto yz$ in its first factor,
into the two Mellin integrals giving
\[
        L_l(1/2,\pi\mu)L_l(1/2,\pi^\vee\mu^{-1})
           =L_l(1/2,\pi_K\otimes A^{-1}).
\]
Here the character on the second diagonal is
$\omega_{\pi,l}^{-1}\mu^{-1}$. We use the
normalized newvector zeta integral, valid for
unramified twists also with ramified central
character. Absolute convergence follows from
temperedness. This leaves $\alpha_l=B_l^{-1}$.
The same calculation gives one at good split
places outside the two translations.

At each translation prime the Mellin integrals
add the phases $\psi_l(\pm y/l^{j_l})$.
Only the unit shells survive since the character
is primitive of conductor $l^{j_l}$ and the
spherical newvectors are supported in nonnegative
valuation and constant on each shell.
The product of the Gauss sums with opposite
signs gives $l^{j_l}$, and each unit coset has
mass $1/M_l$. The twisted standard factors are
one. Thus $\alpha_l=l^{j_l}/M_l^2$.
At unramified inert $l$ the torus coefficient
after twisting is one. Indeed the units act
trivially and the uniformizer is rational.
If the Satake parameters are $z_1,z_2$, the
two parameters after restriction and twisting
are $z_1/z_2,z_2/z_1$. The normalizing ratio
is then one. At $q$ the sign match gives the
constant integrand one, the adjoint factor is
$\zeta_q(2)$, the base-change value is
$\zeta_q(1)$ and the quadratic factor is one.
The resulting number
$2q^{-1/2}(1-q^{-1})$ is a $p$-unit.

At infinity the adjoint, base-change and zeta
values are respectively
\[
 \Gamma_{\mathbf R}(2)\Gamma_{\mathbf C}(2)
   =\frac1{2\pi_{\rm R}^3},\qquad
 \Gamma_{\mathbf C}(1)^2=\frac1{\pi_{\rm R}^2},
 \qquad \Gamma_{\mathbf R}(2)=\frac1{\pi_{\rm R}} .
\]
Together with $L_\infty(1,\epsilon_K)=
\Gamma_{\mathbf R}(2)$ and torus mass two,
these give $\alpha_\infty=1/\pi_{\rm R}$.
The completed global quotient in
\eqref{eq:fawal} becomes the finite quotient
up to a power of two. Combining the formulas,
the two indices $M_l^2$ cancel before taking
valuations and the powers $l^{j_l}$ are units.
Equation \eqref{eq:fatam} now gives
\eqref{eq:faadj}. This comparison requires
no interpretation of $N_D^0$ as a modular
degree or a Manin constant.
\end{proof}

\section{Split trilinear integrals with the two Iwahori flags}
\label{sec:fasplit}

We compute the local integrals at the primes
where the Schwartz functions are changed.
All assertions in this section are local.
In particular we state the four rows, including
the scalar in the high shell, as data. Whether
these rows occur in a Fourier--Jacobi coefficient
is a separate question.

Put $F=\mathbf Q_l$, $O=\mathbf Z_l$,
$J_k=K_0(l^k)$ and $i_k=l^k(1+l^{-1})$ for
$k\ge1$. Use additive measure of mass one on
$O$, multiplicative measure of mass one on
$O^\times$ and projective measure of mass one
on the image of $\mathrm{GL}_2(O)$. Use
$\psi$ of conductor $O$ and the conventions
\[
 \begin{gathered}
  d(y)=\operatorname{diag}(y,1),\qquad
  n(x)=\begin{pmatrix}1&x\\0&1\end{pmatrix},
   \quad w=\begin{pmatrix}0&1\\-1&0\end{pmatrix},
   \quad w_k=w d(l^k),\\
  \mathfrak g(\xi)=\sum_{a\bmod l^k}^{*}
                  \xi(a)\psi(a/l^k)
                  \quad(a(\xi)=k>0).
 \end{gathered}
\]
Here $a(\xi)$ denotes the conductor exponent.
On a compact subgroup $J_k$ write $(a,b)$
for the character $a(k_{11})b(k_{22})$,
using the restrictions of the two characters
to units, of exponents at most $k$.

For unitary characters $a,b$ we use rows on $F^2$ with
action $F_0(y)\mapsto a(\det g)|\det g|^{1/2}
F_0(yg)$. The projection to the normalized
upper induction $I(a,b)$ is
\begin{equation}\label{eq:farow}
  a(\det g)|\det g|^{1/2}
   \int_{F^\times} F_0((0,z)g)(a/b)(z)|z|\,d^\times z .
\end{equation}
The opposite row has inverse parameters.
When the ratio is ramified put
\begin{equation}\label{eq:farallis}
 R(F_0,F_0')=\zeta_l(2)\int_{F^\times}
   \int_{F^2}F_0(zy)F_0'(y)\,dy\,
                              (a/b)(z)|z|\,d^\times z .
\end{equation}
This is the raw pairing with central projection
divided by $L_l(1,a/b)L_l(1,b/a)/\zeta_l(2)$.
It is invariant by simultaneous translation,
and factors through the projected rows. Indeed
\eqref{eq:farow} intertwines right translations
and has the required left law by substitution.
In the pairing split $y$ into a radial variable
and the direction of a primitive row. For radial
variable $z_0$, additive measure contributes
$(1-l^{-2})|z_0|^2 d^\times z_0$ times the
probability measure on primitive rows, by
unit invariance and summation over shells.
Changing $z$ to $zz_0$ then gives the compact
pairing of the two projections, since
$\zeta_l(2)(1-l^{-2})=1$. These integrals
converge absolutely for Schwartz rows.

Take two pairs $(u,v_h),(u_\theta,v_\theta)$
and a tempered generic third member
$\Pi=\pi_l\otimes(C_2^{-1}\circ\det)$,
where $C_2$ is unramified unitary. Write
$\omega=\omega_{\pi,l}=C_1 C_2$,
$Z_\Pi=C_1/C_2$. Use characters satisfying
\begin{align*}
 A_1 A_2&=\beta_1\beta_2=\omega,\\
 r=uu_\theta&=A_1/C_1,&
 t=v_hv_\theta&=A_2/C_1,\\
 b'=uv_\theta&=\beta_1/C_1,&
 v_hu_\theta&=\beta_2/C_1.
\end{align*}
Thus $rt=Z_\Pi^{-1}$ and the product of
the three central characters is trivial.
Let $\mathcal A_i=A_i/\omega$ and
$\mathcal B_i=\beta_i/\omega$, and put
\[
   L_{A,l}=\prod_{i=1,2}L_l(1/2,\pi_l\mathcal A_i)
\]
with the same convention for $L_{\beta,l}$
using $\mathcal B_i$. These products are
the two parts of the triple factor by the
four products of parameters. In our tests
both ratios have conductor exponent $k\ge2$
and $L_{\beta,l}=1$. Denote by $m_h,m_\theta$
the coefficients of the projected rows
against their paired rows divided by their
respective pairings, evaluated after any
indicated translations. For third vectors
$V,V'$ and nonzero reference value $b_l^0$
of an invariant pairing $b_l$ use
\begin{equation}\label{eq:fajnat}
 J_l^\natural=
 \frac{L_l(1,\operatorname{Ad}\pi_l)\zeta_l(1)^2}
      {\zeta_l(2)^2 L_{A,l}L_{\beta,l}}
 \int_{F^\times\backslash\mathrm{GL}_2(F)}
      m_h(g)m_\theta(g)
       \frac{b_l(\Pi(g)V,V')}{b_l^0}\,dg .
\end{equation}
The two factors $\zeta_l(1)$ are the adjoints
of the principal series.

\begin{lemma}\label{lem:fashell}
Suppose $a,b$ have unit exponents at most $k$
and $a/b$ has exponent $k\ge2$. The type
$(a,b)$ in $I(a,b)$ is a line. Its coefficient
against the inverse type, normalized to one
at identity, is supported modulo the centre
on $J_k d(l^j)J_k$ for $j\in\mathbf Z$ and
takes there at $d(l^j)$ the value
$a(l)^j l^{-|j|/2}$. The projective volumes
are $i_k^{-1}l^{|j|}$. For type $(b,a)$
the same assertions hold with $a,b$ interchanged.
\end{lemma}

\begin{proof}
Twist off $b$ on the determinant. For the compact
model the representatives of the upper Borel
and $J_k$ double quotient have bottom rows
$(1,0)$ and $(l^j,1)$ for $1\le j\le k$,
by unit scaling and the two unipotents.
The Weyl representative exchanges the two
characters. For the lower unipotent with entry
$l^j$, $1\le j<k$, conjugate the matrix
with rows $(1,x),(0,1-l^jx)$ by this lower
unipotent. It becomes upper triangular with
first diagonal entry $1-l^jx$. For a suitable
$x\in O$ the characters differ. Only the identity
cell remains. Its function equal to one at
identity exists since the two laws agree on
the intersection. Untwist and pair with the
inverse section.

A nonzero compact integral requires membership
in $J_k\,\mathcal B\,J_k$, where $\mathcal B$
is the upper Borel. Reduce to the matrix
$g$ with rows $(y,x),(0,1)$. An upper integral
unipotent on the left or right removes $x$
if $|x|\le\max(1,|y|)$. Otherwise take $z$
so that $1-xz$ is in $1+l^{k-1}O$ and the
ratio is nontrivial there. Then $z,zy\in l^kO$
and
\[
 M=\begin{pmatrix}1&0\\ z&1-xz\end{pmatrix},
       \qquad g^{-1}Mg=
                \begin{pmatrix}1-xz&0\\zy&1\end{pmatrix}
\]
give different values of the type on $J_k$.
Computing the coefficient at $Mg$ both ways
gives zero.

At $d(l^j)$ use upper times lower factorization
in $J_k$. The lower parameter must still lie in
$l^kO$ after multiplication by $l^j$, restricting
its measure by $\min(1,l^j)$. The inducing
multiplier is $a(l)^j l^{-j/2}$, proving the
value. The index of $J_k$ in the compact is
$i_k$ by the projective line modulo $l^k$.
The intersection with its diagonal conjugate
cuts one root group by index $l^{|j|}$.
Different absolute indices are distinguished
by elementary divisors, and for $j\ne0$ the
two signs by which diagonal entry of a primitive
integral representative vanishes modulo $l$.
Finally $I(a,b)\simeq I(b,a)$ by the irreducible
unitary principal series classification. This
interchanges the two descriptions of the lines,
preserving normalized coefficients.
\end{proof}

\subsection{The tame test}

Let $l\ne p$, $z_l=\omega|_{O^\times}$ and
$\nu$ a unit character of exponent $s\ge0$.
If $s>0$ suppose $\pi_l$ spherical. Choose
$\alpha$ of exact conductor exponent
$k\ge\max(2s,2a(\pi_l)+2,2)$ and impose
\[
    (u,v_h,u_\theta,v_\theta)|_{O^\times}
       =(\nu,\alpha\nu^{-1}z_l^{-1},1,\alpha^{-1}).
\]
Both ratios have exponent $k$. The two crossed
twists have standard factors one, since their
character exponents exceed the conductor of
$\pi_l$ and hence the last ramification break
plus one of any ramified character constituent
of the Weil parameter. The uncrossed factors
are one for $s>0$.
For each pair $(a,b)$ take
\[
 F_0(y)=1_{l^kO}(y_1)1_{O^\times}(y_2)(b/a)(y_2)
\]
and its inverse-character row. Let $W,W'$ be
Whittaker newvectors of $\pi_l,\pi_l^\vee$
for $\psi$, each one at identity. Use them
also in the determinant twists by the unramified
$C_2^{-1},C_2$, respectively. On the common
underlying vector spaces set
\[
 b_l(W_1,W_2)=\int_{F^\times}W_1(d(y))W_2(d(-y))\,d^\times y,
 \quad b_l^0=b_l(W,W'),\qquad
 B_l=\frac{\zeta_l(2)b_l^0}{\zeta_l(1)L_l(1,\operatorname{Ad}\pi_l)} .
\]
This invariant pairing is nonzero on the two
new lines by unitarity. Put
\[
 V=\begin{cases}
 \displaystyle\sum_{a\bmod l^s}^*\nu(a)\pi_l(n(a/l^s))W,&s>0,\\
 \displaystyle W-l^{-1}\sum_{a\bmod l}\pi_l(n(a/l))W,&s=0,
 \end{cases}
\]
and use $V'$ with $W',\pi_l^\vee,\nu^{-1}$.

\begin{proposition}\label{prop:fatame}
With $R_{h,l},R_{\theta,l}$ given by
\eqref{eq:farallis}, the three factors are
\[
 R_{h,l}=R_{\theta,l}=i_k^{-1},\qquad
 J_l^\natural=\frac{l^{s-k}}{B_l L_{A,l}} .
\]
The denominator $L_{A,l}$ is retained for
$s=0$ also at a spherical place.
\end{proposition}

\begin{proof}
The unit shell of the second coordinate forces
$z$ in \eqref{eq:farallis} to be a unit. The
characters cancel and the value is
$\zeta_l(2)l^{-k}(1-l^{-1})=i_k^{-1}$.
The rows have type $(a,b)$ by substitution and
project to value one at identity.

The restriction of $W$ to $d(y)$ is one on
units and zero for negative valuation by upper
unipotent invariance. For $s>0$ the restriction
of $V$ is therefore
$\mathfrak g(\nu)\nu^{-1}(y)1_{O^\times}(y)$
by primitivity, and for $s=0$ it is the unit
indicator by additive orthogonality. The dual
has the corresponding inverse character. The
Gauss sum product with the negative argument
in the second factor gives $b_l(V,V')=l^s$.
The type of $V$ is $(\nu^{-1},z_l\nu)$.
Indeed diagonal units give this by substitution
and upper integral unipotents fix the vector.
For $y\in l^kO$ and any translate used, with
$\operatorname{ord}_l x\ge-\max(1,s)$, one has
\[
 n(-x)\begin{pmatrix}1&0\\y&1\end{pmatrix}n(x)
     =\begin{pmatrix}1-xy&-x^2y\\y&1+xy\end{pmatrix}
                   \in K_0(l^{a(\pi_l)}).
\]
The bottom right character of the newvector
is trivial on $1+xy$ by the bound on $k$.
The dual type is inverse. Thus the integrand
is bi-$J_k$-invariant. By Lemma~\ref{lem:fashell}
and the disjoint Kirillov shells only the
identity coset contributes. The raw answer is
$l^s/(i_k b_l^0)$, giving the assertion by
\eqref{eq:fajnat}.
\end{proof}

\subsection{The test at the valuation prime}

Take $l=p$ odd, $k=n>1$. Here $\pi_p$ is
spherical, unramified special, or principal
series with distinct tame unit characters
$\tau_1,\tau_2$ of exponent at most one.
For the first two cases put $\tau_1=\tau_2=1$.
For $X_1$ of exponent $n$ set
\[
 X_-=X_1/\tau_1,\quad X_+=X_1/\tau_2,\qquad
 G_\pm=\mathfrak g(X_\pm^{-1}),\qquad
 (u,v_h,u_\theta,v_\theta)|_{O^\times}
        =(\tau_2^{-1},X_1^{-1},1,X_-).
\]
In particular $t|_{O^\times}=\tau_1^{-1}$,
$A_1|_{O^\times}=\tau_1$ and
$\beta_1|_{O^\times}=X_1$. Both $X_+$ and $X_-$ have exponent $n$ since
each $\tau_i$ is trivial on the top principal
units. This holds also when $p=3$, where the
distinct pair uses both tame characters. No
choice of a third tame character is made.
The two crossed
twists have no inertia invariants so
$L_{\beta,p}=1$. Write
$R_1(\chi)(y)=1_{O^\times}(y_1)\chi(y_1)1_O(y_2)$.
Use the following rows for the positive
and negative triples:
\begin{align*}
 h^+ &: R_1(X_+^{-1})(y),\\
 \theta^+ &:p^{-2n}G_-R_1(X_-)(p^ny),\\
 h^- &:p^{-n}G_+1_O(y_1)1_{p^{-n}O^\times}(y_2)
                                        X_+(-p^ny_2),\\
 \theta^- &:R_1(X_-^{-1})(y).
\end{align*}
In this display the last two entries use inverse
parameters. In the negative triple replace
$\theta^-$ by
$(p^{1/2}v_\theta(p)^{-1})^{-n}R(w_n)\theta^-$.
Translate that triple simultaneously by
$w_n^{-1}$ before forming the pairings and
\eqref{eq:fajnat}. All actions here are in the
isometry model with the indicated row multipliers.

Choose $\phi,\phi'$ in $\Pi,\Pi^\vee$ of upper
Iwahori types $(\tau_1,\tau_2)$ and
$(\tau_2^{-1},\tau_1^{-1})$, respectively.
Put $V=\phi$, $V'=\Pi^\vee(w_n^{-1})\phi'$,
$\phi^\dagger=\Pi^\vee(w^{-1})\phi'$. Use the
same invariant pairing $b_p$ and the same
nonzero reference value $b_p^0$ in
\eqref{eq:fajnat} and in
\begin{equation}\label{eq:fasplittor}
 \mathcal W_p=\frac{\zeta_p(1)L_p(1,\operatorname{Ad}\pi_p)}
  {\zeta_p(2)L_{A,p}}
 \int_{F^\times}
 \frac{b_p(\pi_p(d(y))\phi,\phi^\dagger)}{b_p^0}
                                        A_1(y)^{-1}d^\times y .
\end{equation}

\begin{theorem}\label{th:fasplit}
For the translated pairs,
\begin{align}
 i_n^2 R_{h,p}R_{\theta,p}
      &=G_+G_- b'(p)^{2n}r(p)^{-n},
                              \label{eq:farowprod}\\
 J_p^\natural&=p^{-n}t(p)^{-n}\mathcal W_p.
                              \label{eq:fasplitj}
\end{align}
In particular
\begin{equation}\label{eq:faspliteps}
 i_n^2R_{h,p}R_{\theta,p}J_p^\natural
     =\varepsilon(1/2,\pi_p\mathcal B_1,\psi)\mathcal W_p
\end{equation}
with the Tate convention using $\psi$ in the
primitive Gauss sums. A change of additive
character by a unit changes the epsilon factor
by a unit character evaluation.
\end{theorem}

\begin{proof}
Since $yw_n^{-1}=(y_2,-p^{-n}y_1)$, the
translated negative rows are
\[
 p^{-n/2}G_+u(p)^n R_1(X_+),\qquad
 p^{-n/2}v_\theta(p)^n R_1(X_-^{-1}).
\]
For the positive theta row the central integral
has $\operatorname{ord}_p z=-n$ against this
unit shell. Thus the high shell is equivalent
in the projection to
$p^{-n}G_-(v_\theta/u_\theta)(p)^n R_1(X_-)$
by substitution in \eqref{eq:farow}.
For either pair the remaining integral without
$\zeta_p(2)$ and the displayed scalars is
$1-p^{-1}$, since $z$ is then a unit and its
character cancels. In particular both projected
pairings are nonzero. Now
$i_n\zeta_p(2)(1-p^{-1})=p^n$, so the power
of the parameter left after multiplication
is $(uv_\theta^2/u_\theta)(p)^n$, giving
\eqref{eq:farowprod}.

The type of $R_1(b/a)$ under the action
with multiplier $a$ is $(b,a)$ on $J_n$.
Thus the positive rows have types
$(X_1^{-1},\tau_2^{-1})$ and $(X_-,1)$.
These cancel the type of $\phi$. On the other
side $w_n$ normalizes $J_n$ and switches
the diagonal entries, so all three types
are inverse to their positive counterparts.
By Lemma~\ref{lem:fashell} the product of the
first two normalized coefficients on $d(p^j)$
is $p^{-|j|}t(p)^j$. The full integrand is
bi-$J_n$-invariant. Using the volumes of the
lemma and $w_n^{-1}=d(p^{-n})w^{-1}$, the
integral in \eqref{eq:fajnat} is
\begin{align*}
 &\frac1{i_n}\sum_{j\in\mathbf Z} t(p)^j
     \frac{b_p(\Pi(d(p^{j+n}))\phi,\phi^\dagger)}{b_p^0}\\
 &=\frac{t(p)^{-n}}{i_n}
   \int_{F^\times}
       \frac{b_p(\Pi(d(y))\phi,\phi^\dagger)}{b_p^0}
                                             t(y)\,d^\times y .
\end{align*}
The sums converge absolutely by temperedness.
The last integrand is constant on unit shells
by the first flag. Since $t C_2^{-1}=A_1^{-1}$,
this is the toric integral in
\eqref{eq:fasplittor}. The ratio of the
normalizations is $\zeta_p(1)/\zeta_p(2)=1+p^{-1}$,
which proves \eqref{eq:fasplitj}.

Finally $\Pi b'=\pi_p\mathcal B_1$ has parameter
characters on units $X_+,X_-$ and determinant
$Z_\Pi\cdot (b')^2$ in multiplicative notation.
Both characters are ramified to exponent $n$.
The monodromy correction is one also for the
special case, since there are no inertia
invariants. The two ramified Tate formulas at
the centre give $p^{-n}G_+G_-Z_\Pi(p)^n b'(p)^{2n}$,
since the two real norm shifts in the special
parameter have sum zero. Use $rt=Z_\Pi^{-1}$
to conclude.
\end{proof}

\section{Raw theta pairings on the definite group}
\label{sec:fanorm}

Let $p$ be an odd prime split in $K=\mathbf Q(\sqrt{-q})$,
$q>5$ prime, $q\equiv7\bmod8$, $q\equiv-1\bmod p$.
Use $D=(-1,-q)$ with $K$ generated by the second
quaternion generator. Put
\[
 \mathcal P=D^\times/\mathbf G_m,\qquad
 U=\{[x,a]:\operatorname{nr}(x)N(a)=1\}
 \ \subset\
 (D^\times\times\operatorname{Res}_{K/\mathbf Q}
                    \mathbf G_m)/\mathbf G_m ,
\]
where the scalars act inversely, and $N=N_{K/\mathbf Q}$.
This is the isometry group of the definite binary
space. Indeed in $D=K+K i$ the norm is the sum of
two norms, and left multiplication and right
scalar multiplication give the displayed
similitudes. Their common kernel is precisely
the indicated scalar subgroup and the dimensions
agree. We use $[H]$ for a rational adelic quotient.
Let $Z=K^1$ denote the central norm-one torus.
The image of $U$ in $\mathcal P$ is the norm
subgroup, meaning that the reduced norm lies in
$N(K^\times)$ over the relevant field. Denote
its image in $[\mathcal P]$ by $\mathcal P^+$.

On $\mathcal P$ use mass one at infinity, mass
one on maximal order units at finite places
other than $q$, and mass $1/(q-1)$ on their
image at $q$. On $Z$ give the maximal compact
mass one at every place. On $U$ use the product
along the central fibres. Put
\[
 V_+=\operatorname{vol}(\mathcal P^+),\qquad
 H_Z=\operatorname{vol}[Z]=h_K/2,\qquad
 V_+=\operatorname{vol}[\mathcal P]/2 .
\]
For $H_Z$, the idele map $a\mapsto a/a^c$ is
surjective by Hilbert 90, also on local units
at the unramified places. Modulo the compact
subgroup it gives the ideal class group divided
by classes of invariant ideals. The latter are
generated modulo rationals by the ramified
prime, which is principal. The stabilizer has
order two. For $V_+$ use the quadratic norm
index, surjectivity of local reduced norms
at finite places and the fact that positive
rationals are global reduced norms. Rational
points in the adelic norm subgroup lift to
$U(\mathbf Q)$ by the Hasse norm theorem.
This also proves the disintegration over
$\mathcal P^+$ with fibres $[Z]$.

\subsection{The two projections}

Fix a finite order even idele class character
$\omega$ of $\mathbf Q$ unramified away from
split primes and trivial at $q$. Put
$\omega_K=\omega\circ N$. Choose finite order
characters $C,h_0,\theta_0$ of $K$, with
\[
 A=h_0\theta_0^c,\quad
 C|_{\mathbf A_{\mathbf Q}^\times}
      =A|_{\mathbf A_{\mathbf Q}^\times}=\omega,
 \qquad R_A=A/C .
\]
Assume $C,A$ unramified at nonsplit places and
$h_0,\theta_0$ unramified at inert places.
Let $\lambda$ restrict to $\epsilon_K$ on
rational ideles, have infinity character
$|z|/z$, be unramified away from $q$ at finite
places, and be tame at $q$. Thus
$\lambda^c=\lambda^{-1}$. Write
\begin{align*}
 \mu_h&=\lambda h_0/\omega_K,&
 \mu_\theta&=\lambda\theta_0,&
 \Delta_i&=\mu_i/\mu_i^c,\\
 \beta&=\lambda^2 h_0\theta_0,&
 \mathcal B&=\beta/\omega_K,&
 \mathcal A&=A/\omega_K .
\end{align*}
Here $i=h,\theta$. All characters entering
unitary induction have modulus one.

Use the skew form given by a signed
$\sqrt{-q}$ times the binary Hermitian form,
and the unitary Weil representations of this
space and its opposite with a line of index one, as in \cite[(7.1.2)--(7.1.7)]{CLW22}.
Use the standard trace character, the splittings
$\lambda^2$ for the binary spaces and $\lambda$
for the line, and dual Weil representations for
the paired tests. On an unprojected theta series
$F$ put
\[
     T_\kappa F(y)=\int_{[Z]}F(zy)\kappa(z)^{-1}\,dz .
\]
This is a raw integral. The $h$ test has
$\kappa=h_0^{-1}|_Z$ and is then multiplied by
$R_A(a)$ for $\det_K y=a/a^c$. The $\theta$
test has $\kappa=(\theta_0\lambda^2)|_Z$ and
is then multiplied by $\lambda^{-1}(\det_K y)$.
Use inverse characters and inverse multipliers
for the paired tests. The twists are well defined
and automorphic by Hilbert 90. The resulting
central characters on the positive side are
$(C\theta_0)^{-1}|_Z,\theta_0|_Z$ since on
$z1_2$ we can take $a=z$.
Compare \cite[(7.5.7)--(7.5.10)]{CLW22}.

The scalar action in $U$ coincides with the
inverse scalar action of the line for these
splittings. Here is one way to check the issue
of scalars in this assertion. They give the
same linear symplectic transformation, so their
ratio is a character by uniqueness of the
Heisenberg representation. It is automorphic
by the rational splitting. At a split place
the action of $g$ on the positive row is
$\lambda_1(\det g)|\det g|^{1/2}F_0(yg)$,
on either space. Indeed the row and the
conjugate column are complementary position
and momentum spaces. The Siegel Levi action
has half modulus and the splitting character
of the line on the determinant. For a scalar
$z=(t,t^{-1})$ this gives
$\lambda_1(t)^2|t| F_0(ty)$. The same formula
holds for the inverse line action by the
splitting $\lambda^2$ and inverse action on
the line coordinate. This is the split
polarization of \cite[(7.1.5)--(7.1.7)]{CLW22}.
A character of $[Z]$ trivial at every split
place is trivial. Its pullback along $a/a^c$
is a unitary Hecke character with all degree-one
Euler factors outside $q$ equal to the trivial
ones. The remaining unramified inert factors
agree as well since the uniformizer is rational.
The pole at one therefore forces triviality.
This identifies the projections with the two
line integrals for theta lifting.

At infinity use the Gaussian with value one at
zero. Assign to $h$ the space on which the
Gaussian has trivial $U(\mathbf R)$ character,
to $\theta$ the opposite space. Indeed in
the real oscillator representation the vacuum
on each coordinate plane has rotation weight
$1/2$ or $-1/2$ according to the sign of the
form, by the ground state of the harmonic
oscillator. The splitting adds the same shift
on the two spaces. The product of the two
characters is $\lambda_\infty(\det)$ by the
diagonal Levi action on the paired Gaussians
in \cite[(7.1.7)]{CLW22}. Hence on each
diagonal circle the two weights are $0,-1$.
Both tests are trivial at infinity after
the twists. In particular their central
projections agree with these characters there.

At a split prime write $C_i,A_i$ for the two
local components, indexed by the positive
place first, and assume $C_2$ unramified.
The two row actions after twisting and
projection have parameters
\begin{equation}\label{eq:faparam}
 (u,v_h)=\left(\lambda_1 A_1/C_1,
       \lambda_1^{-1}(h_0\theta_0)_2/C_1\right),
 \quad
 (u_\theta,v_\theta)=
       \left(\lambda_1^{-1},
             \lambda_1\theta_{0,1}/\theta_{0,2}\right).
\end{equation}
Indeed for the first twist take $a=(\det g,1)$.
The other multiplies the determinant character
by $\lambda_1^{-2}$. The second parameters are
determined by the central characters. These
pairs satisfy all four character products of
\S\ref{sec:fasplit} with $\beta$ as above.
The two ratios are $\Delta_{h,1}$ and
$\Delta_{\theta,1}^{-1}$ respectively.

Use the rows of \S\ref{sec:fasplit} at $p$ and
a finite set $S$ of tame split primes including
$2$ and all other ramified split primes, assuming
the unit characters there meet its hypotheses.
Include the specified translations in the
negative tests for the norm pairings. At
remaining split primes use standard lattice
rows with their duals, and at inert primes
the unramified self-dual lattice functions.
At split primes use dual changes of polarization
in a pair, so the contractions are computed
in the row model. At $q$ impose the following
condition. Choose in the $h$ space an occurring
central type $h_0^{-1}|_{Z_q}$ of sufficiently
large conductor. The restriction of $\theta_0$
to $Z_q$ agrees with that of $h_0$ since
$A_q$ is unramified. Take
$\theta_0$ trivial on $1+q\mathbf Z_q$.
Use a unit pair of Schwartz vectors on the
two opposite spaces as explained below and
reverse them under duality for the negative tests.

\begin{lemma}\label{lem:faqtype}
At $q$ the indicated types can be chosen at
arbitrarily large depth. The opposite tests
and the reversed tests may be taken integral
at $p$, with the two dual Schwartz pairings
units at $p$. Both inducing characters
$\mu_{i,q}$ have the same conductor exponent
$2a$, $a\ge2$, and both $\Delta_{i,q}$ are
ramified. The conductor statements apply to
these deep choices.
\end{lemma}

\begin{proof}
Bounded conductor of occurring $Z_q$-characters would make
an open subgroup act trivially on the entire Schwartz space.
Heisenberg covariance and the faithful scalar action rule this
out. Extend a deep character to the local units trivially
on rational principal units (their intersection with $Z_q$
is trivial).

By \cite[(7.1.7)]{CLW22} the diagonal Schwartz pairing
transforms by $\lambda_q(\det_K y)$, hence is invariant
on $Z_q$ since $\lambda_q^2|_{Z_q}=1$. It pairs each
type with its inverse on the opposite space. In rational
positions it is Fourier inversion, with volumes involving
only $2,q$. Projection onto a compact type uses denominators
dividing twice a power of $q$, and the Weil operators
preserve the $p$-integral Schwartz lattice (finite Fourier
summation at $q\ne p$). Normalize an occurring vector to
have a unit value on a small ball and pair it with the ball
indicator projected to the inverse type; the pairing is a
$p$-unit. Reverse the tests by duality.

On principal units the rational and norm-one parts give
the full group by taking the rational square root of the
norm. The even positive graded pieces for $\sqrt{-q}$
come from rational units; the highest nontrivial piece
therefore has odd index and is represented by norm-one
units. Both characters agree there, so their conductors
are $2a$ with arbitrarily large $a$, and conjugation
inverts the top character. Its square remains nontrivial
since $q$ is odd.
\end{proof}

\subsection{Projective pairings and automorphic tensors}

Write $H_i,H_i'$ for the two resulting
projected functions for $i=h,\theta$ and put
\[
 N_i=\int_{\mathcal P^+}H_i(y)H_i'(y)\,dy .
\]
The product is well defined by the central
characters. At each finite place $l$ let
$R_{i,l}$ be the local Schwartz pairing with
the central integration against the character
of the projection, divided by
$L_l(1,\Delta_i)/\zeta_l(2)$, grouping the
places of $K$ above $l$. At split places this
is the integral of \eqref{eq:farallis} divided
also by $L_l(1,\Delta_i)$ if unramified.
Use the notation $\sim_p$ for equality of
complete expressions up to an algebraic
$p$-unit with a fixed comparison of algebraic
numbers. Write $\pi_{\rm R}$ for the circle
constant. The central characters for extending
the positive functions to the similitude centre
$\mathbf A_K^\times$ are
\[
           \xi_h=(C\theta_0)^{-1},\qquad
           \xi_\theta=\theta_0 .
\]
Use the inverse characters for the paired
functions.

\begin{theorem}\label{th:fanorm}
The four functions are nonzero. On extension
by zero from the norm component, their
restrictions to $D^\times(\mathbf A)$ are
pure tensors in the transfers of
$\Pi_i=\operatorname{AI}_{K/\mathbf Q}(\mu_i)$
and the contragredients, respectively.
The global invariant pairings of these
extensions in our projective measure are
$N_i$, and
\begin{equation}\label{eq:fanorm}
 \frac{N_i}{L^{\rm fin}(1,\operatorname{Ad}\Pi_i)}
    \ \sim_p\ \frac{V_+}{\pi_{\rm R}\zeta^{\rm fin}(2)}
                          \prod_{l<\infty} R_{i,l}.
\end{equation}
All unmodified finite factors are one.
At $q$ one has $R_{i,q}\sim_p\zeta_q(2)$.
At the altered split places the factors are
precisely those of \S\ref{sec:fasplit}.
\end{theorem}

\begin{proof}
\emph{Pairing.}
Integrate first over $[U]$; the determinant twists cancel.
Apply the bilinear doubling seesaw of \cite[\S11.3]{GQT}
with $\chi_U=\lambda,\chi_V=\lambda^2,n=1,m=2,r=0,
\epsilon_0=0$. The opposite kernel is dual, with the
splitting correction of \cite[Proposition~11.1(ii)]{GQT};
evaluation at zero of the doubling section is the
bilinear Schwartz pairing (loc. cit., p.~52; cf.
\cite[(8-2)--(8-3)]{Wa20}). The line group is a torus.
The anisotropic Siegel--Weil formula
\cite[Theorem~7.1]{GQT} at $1/2$ has coefficient one
for probability measure, since $\tau(U)/[K:\mathbf Q]=1$.
Our measure on $[U]$ contributes $V_+H_Z$.
Unfold over the two central tori: isotropic lines in
opposite definite lines are graphs of norm-one scalars,
one orbit with diagonal stabilizer. The diagonal
integration contributes $H_Z$; the remaining integral
over $Z(\mathbf A)$ is the product of local Schwartz
pairings against the projection character. Dividing by
$H_Z$ for the passage to $N_i$ leaves $V_+H_Z$.

For the continuation from a right half-plane, the
unramified inert integral is one (compact norm-one
torus, $\Delta_i$ trivial on the rational uniformizer).
At a good split place the row action of \eqref{eq:farow}
gives
\[
 \sum_{j\in\mathbf Z}l^{-|j|(s+1/2)}(a/b)(l)^j
       =L_l(s+1/2,\Delta_i)/\zeta_l(2s+1).
\]
Indeed the lattice intersection at $1/2$ contributes
$l^{-|j|}$, and the graph of ratio $l^j$ has inducing
modulus $|l^j|/\max(1,|l^j|)^2=l^{-|j|}$; the extra
power is $s-1/2$. At changed split places the same
shell bound holds up to a constant near $1/2$;
nonsplit integrals are compact. This gives the
Hecke quotient continuation of \cite[\S\S11.5--11.6]{GQT}.
At infinity the compatible rational positions have
diagonal Gaussian matrix $\sqrt q$ up to powers of two
(the trace pairing uses the skew form and the opposite
complex structures). Its integral has only powers and
roots of $2,q$, hence is a $p$-unit. Apply
Lemma~\ref{lem:faqtype} at $q$ and
Proposition~\ref{prop:fatame}, \eqref{eq:farowprod} at
changed split places. All factors are nonzero, and
\[
 N_i\sim_p V_+H_Z\frac{L^{\rm fin}(1,\Delta_i)}
                         {\zeta^{\rm fin}(2)}\prod_l R_{i,l}.
\]
The character $\Delta_i$ has nonzero infinity weight;
the adjoint of the cuspidal induction is
$\epsilon_K\oplus\operatorname{Ind}(\Delta_i)$.
Using $H_Z=h_K/2$ and
$L^{\rm fin}(1,\epsilon_K)=\pi_{\rm R}h_K/\sqrt q$
proves \eqref{eq:fanorm} with cancellation of $h_K$
before taking valuations.

\emph{Representation and tensor.}
Extend by the centre using $\xi_i$ and by zero off the
norm component. This respects rational invariance by
the Hasse norm theorem, and yields the stated pairing
$N_i$. At a split place $[x,(1,\det(x)^{-1})]\in U$;
passing to $[x,1]$ multiplies the parameters in
\eqref{eq:faparam} by $\xi_{i,2}$, giving
$(\mu_{i,1},\mu_{i,2})$ up to order.
This is the split row calculation in
\cite[Proposition~7.10.1]{CLW22}: central coinvariants
on nonzero rows are the induction of \eqref{eq:farow}
(by integration in the radial variable), while the
origin has a different, nonunitary central modulus
and contributes no kernel or cokernel. The induction
is irreducible by unitarity. Hence the spherical
systems at good split places have the desired
parameters.

A constituent with these parameters is not a norm
character by temperedness. Jacquet--Langlands gives a
cuspidal weight-two representation. Over $K$ its
Galois representation has by Chebotarev the same
semisimplified restriction as $\operatorname{AI}(\mu_i)$:
degree-one Frobenius elements suffice. Induction of
either of the two distinct characters identifies the
original representation by Frobenius reciprocity.
Multiplicity one gives uniqueness, also for the duals.

To see purity of the selected vectors, the local
Schwartz maps are equivariant after the central
twists. The intertwining spaces are lines at split
places by the row calculation and at unchanged inert
places by the spherical line. At $q$ the relevant
compact isotypic theta quotient is irreducible by
\cite[Theorem~1.1(i)]{GT}. It extends to the local
norm subgroup by the central character. Restriction
from $D_q^\times$ to this index-two subgroup is
multiplicity-free: the commutant dimension is
$1+\dim\operatorname{Hom}(E,E\otimes
 (\epsilon_{K,q}\circ\operatorname{nr}))\le2$.
Thus the selected intertwining space is one-dimensional
there as well. Tensor the local lines (fixing the good
compact vectors); multiplicity one gives a simple
tensor up to a nonzero common scalar, by the pairing.
\end{proof}

\section{A product of two definite periods}
\label{sec:fatriple}

Use the data of \S\ref{sec:fanorm} and the
weight-two $\pi$ of \S\S\ref{sec:fadefinite}--\ref{sec:faadj} with
central character $\omega$. In particular
$\pi_q=\mathrm{St}\otimes\nu_q$ with $\nu_q$
an unramified sign, the only nonsplit level
prime is $q$ and
$A_q(\sqrt{-q})=\nu_q(q)$. Let
$S=S_0\cup\{l_0,\ell\}$ where $S_0$ includes
$2$ and all prime divisors of the tame level
$M^+$ off $q$. Use the orders of the split
embeddings, the two primitive vectors and the
deep twist $A$ of Theorem~\ref{th:faadj}.
Require $L_{A,l}$ of \S\ref{sec:fasplit} to
be a $p$-unit at each $l\in S_0$. This last
requirement is a finite list of the exclusions
of Theorem~\ref{th:fajoint}. Indeed after
fixing the unit characters, the two reciprocal
Euler polynomials are products of factors
$1-c Z^{\pm1}$ in the auxiliary twist value.
At such a prime the coefficients $c$ are
$p$-units by local--global compatibility on
a stable lattice, since the weight and norm
corrections involve only powers of $l$.
At $l_0,\ell$ take $s>0$ in the tame tests,
and at $S_0$ take $s=0$.

For the third member on $U$ use
$[x,a]\mapsto\pi^D(x)C(a)$, well defined by
the central restriction. Its isometry
representation at a split prime is the $\Pi$
of \S\ref{sec:fasplit}. Use the dual on the
other side. In the primitive lines of
Corollary~\ref{cor:faflags}, apply the tame
operations $W\mapsto V,W'\mapsto V'$ of
Proposition~\ref{prop:fatame} at every $l\in S$.
These are performed on the unshifted newvectors,
without the torus translations of the period
comparison. At $p$ use the two upper flags
$\phi,\phi'$ of Theorem~\ref{th:fasplit}, so the
second test in the toric comparison is
$\phi^\dagger$, before accounting for the
auxiliary translations at $l_0,\ell$.
Keep the same tensor identifications and the
same reference values everywhere in these
operations. Write $N_D^0$ for the global
reference pairing in Theorem~\ref{th:faadj}.

Take the two triples with the $h,\theta$
vectors of Theorem~\ref{th:fanorm} and the
third members just described. In the negative
triple use the normalized $w_n$ translate on
$\theta^-$ of \S\ref{sec:fasplit} and the
subsequent simultaneous $w_n^{-1}$ translate
at $p$, including the third member. These
translations are in the isometry group.
Denote by $T_+,T_-$ their product integrals
over $\mathcal P^+$, one integral for each
triple. Indeed the three central characters
multiply to one. The simultaneous translation
preserves the negative integral.
In the positive integral one can equivalently
omit the central projection on $\theta^+$
and integrate on $[U]$. The twist
$\lambda^{-1}(\det_K)$ stays in that integral.
This is exactly disintegration over $[Z]$,
since the other factors force the required
character. In this identity there is no
division by $H_Z$.

For conversion to finite sums, let $I_+$ and
$I_-$ be the reciprocal volumes for the
positive integral on $[U]$ in this last
description and the negative integral on
$\mathcal P^+$, respectively. At split primes
in $S$ and at $p$ use $J_k$ of
\S\ref{sec:fasplit} and its projective image
with the stated conductor exponent. At $q$
use sufficiently small principal congruence
subgroups, at the other primes use the
unramified maximal compacts. At infinity the
integrands are constant. The products of the
three types at the altered split primes are
trivial, also for the unprojected theta row
on the positive side by the row action.
The reciprocal volumes convert integrals to
sums weighted by inverse stabilizer orders.

\begin{theorem}\label{th:fatriple}
Write $L_{\mathcal B}=L^{\rm fin}(1/2,
\pi_K\otimes\mathcal B)$. If $L_{\mathcal B}\ne0$,
then
\begin{equation}\label{eq:fatriple}
 I_+ I_- T_+T_-\ \sim_p\ \pi_{\rm R}^{-3}
     \varepsilon(1/2,\pi_p\mathcal B_1,\psi_p)
                                         L_{\mathcal B}.
\end{equation}
The period product vanishes if $L_{\mathcal B}=0$.
This comparison uses no unit hypothesis on
$N_D^0$, $\mathcal W_p$, $q+1$ or $h_K$.
\end{theorem}

\begin{proof}
The extensions by zero on $D^\times$ of the
two theta vectors have product supported on
the norm component. The third member extends
without a support restriction. On the full
centre the three extensions multiply trivially
since $\xi_h\xi_\theta=C^{-1}$.
It follows that $T_\pm$ are exactly the
two full projective periods. The factors
induced from $K$ satisfy
\[
 \mu_h\mu_\theta^c=\mathcal A,\qquad
 \mu_h\mu_\theta=\mathcal B .
\]
Thus the tensor of the two two-dimensional
parameters is the sum of the inductions of
these two characters, by the index-two
tensor induction identity. The triple
$L$-function is the product of the two
twisted base-change $L$-functions. The
identities apply at all places, including
the monodromy of the third member, by
restriction and induction of Weil--Deligne
representations.

\emph{Local trilinear forms.}
Use the normalized local factor of
\cite[p.~12]{YZZ}, dividing each matrix
coefficient by its reference pairing and
writing $J_v^\natural$ for the result of
the integration and normalization.
The reference vectors in the two dihedral
pairings are the actual paired tests after
the translations. At a split place the
central multipliers taking the three local
representations from $U$ to $D^\times$
are $\xi_{h,2},\xi_{\theta,2},C_2$ on the
determinant. Their product is one. We may
therefore compute the full triple in the
isometry models, giving \eqref{eq:fajnat}.
Theorem~\ref{th:fanorm} identifies the local
theta arguments up to scalar. These scalars
cancel against their own pairings. At $p$
the toric integral in \eqref{eq:fasplittor}
is exactly the one of \eqref{eq:fawp},
since $w$ has determinant one and both
comparisons use the same reference pair.
By Theorem~\ref{th:faadj} it is nonzero.
Consequently the local trilinear forms at
the altered split primes are nonzero by
\S\ref{sec:fasplit}. At the good finite
places the normalized factors are one by
\cite[p.~12]{YZZ}. At infinity the raw
factor is one by triviality of all three
definite types.

\emph{The division prime.}
The two dihedral representations there are
dual up to the inverse of $\pi_q^D$, since
$\mathcal A_q=\nu_q\circ N$ and
$\mu_h\mu_\theta^c=\mathcal A$. Here the
norm of $\sqrt{-q}$ is $q$ and
$\nu_q^2=1$. They have dimension
\[
                        (q+1)q^{a-1}
\]
on the division algebra side. Indeed the
inducing characters have conductor $2a$
and are not fixed by conjugation by
Lemma~\ref{lem:faqtype}. Induction has
conductor $2a+1$ by the local different
exponent one and residue degree one.
No norm twist lowers the conductor. Apply
\cite[Lemma~2.1]{MarQ} to these minimal
representations of dimension greater than
one.

The paired positive vectors are matched by
the invariant form on the two representations
including the character $\pi_q^D$. To check
this at the level of the chosen summands, the
opposite Schwartz pairing transforms under
the two raw actions by $\lambda_q(\det_K y)$.
The second determinant twist cancels this.
For $y=[x,a_0]\in U$ one has
$\det_K y=a_0/a_0^c$. The remaining multiplier
on including the third representation is
\[
   R_{A,q}(a_0)\,C_q(a_0)\,\nu_q(\operatorname{nr}(x))
     =\nu_q(N(a_0)\operatorname{nr}(x))=1 .
\]
Thus the two chosen irreducible summands
for the norm subgroup are dual up to the
third character. The invariant form on the
full representations restricts nontrivially
to these summands by multiplicity freeness
of the restriction and perfect duality.
By Schur's lemma it restricts there to a
multiple of the opposite pairing.

Schur orthogonality now gives the projective
volume divided by the dimension for the raw
local triple. Explicitly identify the second
space, with the character included, with the
dual of the first by this form. Under this
identification the positive vectors are
$e,e^*$ and the paired negative vectors are
proportional to $e^*,e$ by the reverse choice
and uniqueness of the intertwiners on the
summands. Both contractions in the numerator
therefore give the same product as the two
reference pairings. This verifies cancellation
even if the scalar identifying a restriction
of a full pairing is not a unit.

The projective volume is $2/(q-1)$, by the
parity of the valuation of the norm. The
dihedral adjoints have factor one since
$\epsilon_{K,q}$ and both $\Delta_{i,q}$
are ramified. The Steinberg adjoint has
factor $\zeta_q(2)$, and the triple factor
is $\zeta_q(1)$ since the $\mathcal A$ twist
is matched and $\mathcal B_q$ is ramified
on the top norm-one piece. This gives
\begin{equation}\label{eq:fadiv}
 J_q^\natural=
   \frac{2}{(q-1)(q+1)q^{a-1}}
                       (1-q^{-2})(1-q^{-1})
   =\frac{2(q-1)}{q^{a+2}} .
\end{equation}

\emph{The global normalization.}
All the local forms are nonzero. By
\cite[Theorem~1.4.1]{YZZ} the local root
numbers give exactly the algebra $D$. Thus
the global sign is positive. Apply the
multilinear formula of \cite[Theorems~1.6.1,
2.4.4]{YZZ} for the split cubic algebra,
with $2^{-3}$ as its rational constant.
The three transfers are unitary cuspidal of
weight two, with product central character one
and tempered parameters. The tensors are pure
by Theorem~\ref{th:fanorm} and the choice of
the third member. The local denominators can
be taken on reference tensors because global
invariant pairings factor up to a scalar,
determined by evaluating at the reference
pair. Thus the third global pairing in the
formula is $N_D^0$, with the local numerators
using all specified translates.

Let $c_{\rm Tam}$ take our projective measure
to Tamagawa measure. Put the whole change at
infinity. The two global periods acquire its
square, the three global reference pairings
its cube and the local trilinear integral one
more factor. The completed archimedean
$L$-values in the global formula cancel the
normalization of the real local integral.
With $L_A=L^{\rm fin}(1/2,\pi_K\otimes\mathcal A)$
we get
\begin{align*}
 T_+T_-={}&
   \frac{c_{\rm Tam}^2\zeta^{\rm fin}(2)^2}{8}
   \frac{N_D^0 L_A L_{\mathcal B}}
           {L^{\rm fin}(1,\operatorname{Ad}\pi)}
    \prod_{i=h,\theta}
          \frac{N_i}{L^{\rm fin}(1,\operatorname{Ad}\Pi_i)}
    \prod_{l<\infty}J_l^\natural .
\end{align*}
In particular the asserted vanishing follows
without dividing by a central value.
Suppose now that $L_{\mathcal B}\ne0$.
Since the Tamagawa number of the projective
quaternion group is two, $c_{\rm Tam} V_+=1$.
Apply \eqref{eq:fanorm} twice and use
Theorem~\ref{th:faadj} in the form
\[
 \frac{N_D^0 L_A\mathcal W_p}
          {L^{\rm fin}(1,\operatorname{Ad}\pi)}
       \sim_p\pi_{\rm R}^{-1}\prod_{l\mid M^+}B_l .
\]
In particular the rational volume factors have
been cancelled by the equality
\[
 c_{\rm Tam}^{\,2}\zeta^{\rm fin}(2)^2
       \left(\frac{V_+}{\zeta^{\rm fin}(2)}\right)^2=1.
\]
This uses neither integrality of $V_+$ nor
invertibility of $H_Z$. Indeed the two class
number factors cancel separately in the two
uses of \eqref{eq:fanorm}. Only the power of
two from the split cubic constant remains
from the rational coefficient in this step.
After removal of $\pi_{\rm R}^{-3} L_{\mathcal B}$
we are left, up to a unit, with
\[
 \frac{I_+ I_-}{\mathcal W_p}
    \prod_{l\mid M^+}B_l\,
    \prod_{l<\infty}R_{h,l}R_{\theta,l}J_l^\natural .
\]

At $l\in S$ both level indices are $i_k$.
By Proposition~\ref{prop:fatame} the rows
cancel them and the remaining product with
$B_l$ is $l^{s-k}/L_{A,l}$, a unit. Here
$B_l=1$ at spherical places. At $q$ both
indices are $(q-1)(q+1)$ up to $p$-units:
the image of the maximal order units has
mass $1/(q-1)$ and reduction modulo the
radical modulo rational units has order
$q+1$. Further principal congruence indices
are powers of $q$, the norm subgroup changes
the index by at most two and the extra
central index divides twice a power of $q$.
Both factors $q+1$ cancel against the two
$\zeta_q(2)$ of Theorem~\ref{th:fanorm}.
Explicitly
\[
       ((q-1)(q+1))^2\zeta_q(2)^2=q^4 .
\]
Equation \eqref{eq:fadiv} contributes a unit
since $p$ is odd and $q\equiv-1\bmod p$.
At sufficiently deep principal level at $q$ the
matrix logarithm excludes torsion, hence all finite
rational stabilizers at the definite quotients are
trivial, including at $p=3$. Further indices are
powers of $q$.

At $p$ the two indices are $i_n$ and the
remaining toric denominator cancels by
\eqref{eq:faspliteps}. This proves the theorem.
\end{proof}

\section{One simultaneous choice and the value of the scalar quotient}
\label{sec:fascalars}

We now impose the character conditions of the
preceding sections on the weight-two comparison.
All $L$-functions below are finite unless a
place is indicated. A superscript $[S']$
deletes every place above the listed rational
primes. In this section $\omega$ denotes the
Teichm\"uller character, and we write
$\omega_\pi$ for the character called $\omega$
in \S\ref{sec:fanorm}. Use the geometric
reciprocity of \S\ref{sec:ftdual} for avatars,
$\epsilon$ for the cyclotomic character and
$\Psi=\epsilon/\omega$.

Take the comparison $G,a,d_0,e,q,K$ of
Theorem~\ref{th:fichoice} for a globally absolutely
irreducible residual twist, $p$ odd. Use the
choice with $a_q(g_0)=-(-1)^e$ where
$g_0=G\otimes\omega^{-a}$ primitively. We
take $G$ with slope below one as there and
$\pi=\pi_{g_0}$ in unitary normalization.
Its arithmetic character is
$\chi_N\omega^{d_0}$, with $\chi_N$ taken
at primitive conductor. The local unit
characters at $p$ are
\[
 \tau_1=\omega^a,\qquad \tau_2=\omega^{-a-d_0}.
\]
Indeed first untwist the arithmetic character
of $G$ on the two inducing characters, using
inversion from ideal values to local units.
At nonzero initial tame exponent at $p$ the
two characters are distinct since
$2a+d_0\ne0\bmod p-1$ also after the change
of stabilization in the proof of Theorem~\ref{th:fichoice}. At zero
exponent use the choice $a=d_0=0$ there.

Order the two places as $w=P,v=\bar P$. Let
$\Gamma_K$ be the free abelian pro-$p$ quotient
unramified outside $p$ and use the two local
principal groups in this order. Take $N$ a
power of $p$ sending $\Gamma_K$ by powering
into their product, divisible also by the
minus index $r_0$ of \S\ref{sec:threeblocks}. Put
\[
 \begin{gathered}
 m=2(p-1)N^2p^j,\quad d=m-2,\quad r=(m-1)/2,
 \quad \gamma=1+p,\\
 y_j=\gamma^{m/(2r_0)}-1,\qquad
 1+X_j(\zeta)=\gamma^{m/2-1}\zeta^N,\qquad
 x=(X_j(\zeta),y_j).
 \end{gathered}
\]
Write $\psi_\zeta(\gamma)=\zeta$ for $\zeta$
of order $p^n$, $\psi=\psi_\zeta^N$,
$\nu=\omega^{1+e}\psi$. The exponent of the
conductor at $p$ in \S\ref{sec:fasplit} is
$k_p=n-v_p(N)+1$ for $n>v_p(N)$.
It need not be $n$.
One can and will take $q\equiv-1\bmod 8Lp^2$
as in the proof of Theorem~\ref{th:fichoice}.
Here $L$ in the modulus denotes the level in
the weight reduction, distinct from the power
series $L(Y)$ used in the analytic comparison.
In particular $q-1$ and $2$ are units even for
$p=3$, whereas the factors $q+1$ have been
retained in Theorem~\ref{th:fatriple}.

For $g^N=(u,v')$ on the two principal groups,
use the characters
\[
        \theta(g)=u^{m/N},\qquad
        \sigma(g)=\psi_\zeta(u).
\]
In this section $u$ in a principal-unit pair
denotes a coordinate. The inducing character
$u$ of \eqref{eq:faparam} will be referred to
only in the inducing pairs. Use
$\Theta$ of \S\ref{sub:ftreflection} of type $(-m,0)$
with avatar $\theta^{-1}$. For a finite unit
character $\eta$ at $p$ write $\widetilde\eta$
for the rational Hecke character with that
unit part, unramified at every other finite
place, and value one at the uniformizer $p$
at $p$. Use the same symbol for its pullback
by $N_{K/\mathbf Q}$. Put
\[
 \begin{gathered}
 \chi_0=\Theta|\cdot|_K^{m}\widetilde\nu,\qquad
 \chi_0^\circ=\chi_0|\cdot|_K^{-m/2},\\
 \chi=C\chi_0,\qquad
 \chi^\circ=C\chi_0^\circ .
 \end{gathered}
\]
At infinity the norm has type $(1,1)$.
Thus the type of $\chi_0$ is
$(-m,0)+(m,m)=(0,m)$ and
$\chi_0^\circ=\mathcal U\widetilde\nu$ of
\S\ref{sub:ftreflection}, of type $(-m/2,m/2)$.
This last character restricts to
$\widetilde\nu^{\,2}$ on rational ideles.
In geometric reciprocity the avatar of the norm
is $\epsilon$. The avatar of $\widetilde\nu$
is $\omega^{1+e}\psi$ and $\epsilon^m=\Psi^m$.
In particular
\begin{equation}\label{eq:fascala}
  \widehat\chi\,\epsilon^{-1}
   =\widehat C\omega^e\theta^{-1}\Psi^{m-1}\psi
   =\mathsf a_x .
\end{equation}
Here $\mathsf a_x$ is the specialization of
$\widehat C\omega^e[\Psi_K]$ and $C$ is the finite Hecke character of
the prescribed split unit pairs in
\S\ref{sec:threeblocks}, and $\widehat C$ is the
character denoted there by $C$. The last
equality is the choice of sheet of
\S\ref{sub:ftreflection}.

Use two finite characters $\chi_h,\chi_\theta$
to be chosen. Set
\begin{align*}
 h_0&=\chi_h\sigma,& \theta_0&=\chi_\theta\sigma^{-c},&
 A&=\chi_h\chi_\theta^c,\\
 \beta_x&=\lambda^2 h_0\theta_0,&
 \mathcal B_x&=\beta_x/(\omega_\pi\circ N_{K/\mathbf Q}),&
 \Xi&=\chi^\circ/\lambda .
\end{align*}
Here $\beta_x$ denotes $\beta$ in
\S\ref{sec:fanorm}. Define
\[
 D_5=A\chi_0|\cdot|_K^{-1},\qquad
 D_6=\beta_x\chi_0^c|\cdot|_K^{-1}.
\]
For the tame set $S$ of \S\ref{sec:fatriple}
put $\Sigma=S\cup\{q\}$ and
$\Sigma_f=\Sigma\cup\{p\}$. Use this common
support for the comparison, with all the
original tame primes included in $S_0$.
One may put them among the split primes by
the choice of $L$ in Theorem~\ref{th:fichoice}.

\subsection{The two comparison expressions}

In the two CM types use the same elliptic
curve with the two actions identified by
precomposition with $c$. Use its lattice of
the principal class, a primitive invariant
differential at the valuation prime and one
ordinary multiplicative trivialization. Write
$\Omega_\infty,\Omega_p$ for the corresponding
periods and
$\rho_\Omega=2\pi\mathrm i\Omega_p/\Omega_\infty$.
These are the differential conventions in
\cite[after (5.9)]{Hsi}, \cite[pp.~1,17]{Hmu}
and Proposition~\ref{prop:ftgross}. In particular
the complex period $\Omega_K$ in
\cite[p.~754, after (5.9)]{Hsi} is $\Omega_\infty/(2\pi\mathrm i)$.
Transporting the action transports the ordered
idempotents and leaves the lattice in the
common complex embedding unchanged. Indeed the
conjugate embedding composed with the conjugate
action gives the original embedding on that
lattice. A change of primitive differential
or of compatible ordinary trivialization only
changes the comparison by units at $p$.
We evaluate powers of $\rho_\Omega$ with
complex scalars by first cancelling the complex
periods to give algebraic numbers and then
inserting $\Omega_p$. In particular no valuation
of a complex period by itself is used.

Take the Tate convention
$\gamma(s,D)=\varepsilon(s,D)L(1-s,D^\vee)/L(s,D)$
with additive characters unramified at $p$.
Use the same character in the two unitary
calculations. Multiplication of its argument
by a unit changes local gamma values by unit
character values. Define
\begin{align}
 \mathscr C_x&=
 \frac{\Gamma(m)\Gamma(m-1)\Gamma(d)}
             {(2\pi\mathrm i)^{3m-3}}
 \frac{L^{[\Sigma_f]}(r,\pi_K\chi_0^\circ)}
      {\gamma(r,\pi_p\chi_{0,v}^\circ)}
                                     \notag\\
 &\hspace{10mm}\cdot
  \gamma(1-d,(\chi^\circ_P\chi^\circ_{\bar P})^{-1})
          L^{[\Sigma_f]}(d,\omega_\pi\widetilde\nu^{\,2}),
                                      \label{eq:facx}\\
 \mathscr J_x&=
 \frac{\Gamma(m-1)\Gamma(d)}
             {(2\pi\mathrm i)^{2m-3}}
 \frac{L^{[\Sigma_f]}(0,D_5)L^{[\Sigma_f]}(0,D_6)
                             L(0,D_{6,v})}
      {\gamma(0,D_{5,v})\gamma(0,D_{6,w})}
                               I_+ I_- T_+T_- .
                                      \label{eq:fajx}
\end{align}
In the rational Dirichlet value the tilde
denotes the rational character. In
\eqref{eq:fajx} use the tests of
Theorem~\ref{th:fatriple} with the above
characters. The finite factors in the
denominator are at the actual ramified
characters.

\begin{theorem}\label{th:fascalars}
There are choices of the auxiliary characters,
places, levels and the fixed tests away from $p$
for which the above data satisfy
Theorem~\ref{th:fatriple} for all sufficiently
large $j,n$ and all primitive $\zeta$ of the
given order. At these points, with
$B_x=F_x Q_{\Sigma,x}/L(y_j)$ of the
finite ordinary criterion, where $F=L E_\Sigma(T) H\mathcal P_0$
and $H$ is as in \eqref{eq:fthc}, one has
\begin{equation}\label{eq:fascalarunits}
 v(\rho_\Omega^{2m}\mathscr C_x)=v(B_x),\qquad
 v(\rho_\Omega^{2m+2}\mathscr J_x)=0 .
\end{equation}
In particular $\mathscr J_x\ne0$ and
\[
          v\left(\rho_\Omega^{-2}
                    \frac{\mathscr C_x}{\mathscr J_x}\right)
                       =v(B_x).
\]
The unit in the second comparison concerns the
product of both trilinear periods. These are
comparisons of scalars, before any assertion
that the two scalars are obtained from a single
classical eigenvector.
\end{theorem}

\begin{proof}
\emph{Characters before the varying twists.}
Choose $\lambda$ of \S\ref{sec:fanorm} by taking
the quadratic residue character on the units
at $q$, trivial units elsewhere, and the
indicated infinity character. These data
give one on the global unit $-1$ since
$q\equiv3\bmod4$. Extend over the finite
ideal class quotient by extracting roots.
The restriction to rational ideles is
$\epsilon_K$ by its unit and infinity
restrictions. Take $C$ as above, and
$A_0$ of Corollary~\ref{cor:faflags} using
a fresh split prime $l_0>3$. Thus the unit
pair of $A_0$ at $p$ is $(\tau_1,\tau_2)$,
and its local value at $\sqrt{-q}$ is
$-(-1)^e$ at $q$. The unit pairs at the
old split primes are $(\omega_{\pi,l},1)$
in the order used for the Hecke characters.
For toric integration into the new lines
use the reversed embedding there, exactly
as in that corollary.

At $l\in S_0\cup\{l_0\}$ write the unit
pair of $A_0$ as $(z_l\nu_l,\nu_l^{-1})$,
$z_l=\omega_{\pi,l}|_{\mathbf Z_l^\times}$.
Here $\nu_l$ is trivial at $S_0$. Prescribe
for $\chi_{\theta,0}$ the following unit data:
\[
 \begin{array}{c|c}
 p &(1,\tau_1\omega^{d_0-1-e})\\
 l\in S_0\cup\{l_0\}& (1,\alpha_l)
 \end{array}
 \qquad
 a(\alpha_l)\ge
        \max(2a(\nu_l),2a(\pi_l)+2,2).
\]
At $q$ prescribe the restriction to $Z_q$
whose inverse occurs in the first Schwartz
space in Lemma~\ref{lem:faqtype}. Extend
to units as there. Elsewhere prescribe trivial
units. Adjust the parity of $\alpha_{l_0}$
to obtain one on $-1$, keeping its conductor.
Finite-order extension from the units gives
$\chi_{\theta,0}$. Set
\[
 \chi_{h,0}=A_0\chi_{\theta,0}^{-c},\qquad
 B_0=\chi_{h,0}\chi_{\theta,0},\qquad
 \xi=\widetilde{\omega^{1+e}} .
\]
Here inverse conjugation is denoted by
the exponent $-c$. Use an odd split prime
$\ell$ outside all fixed data, prime to
$h_K$. The initial characters for the three
tests of Theorem~\ref{th:fajoint} are
\[
 \mathcal B_0=\lambda^2 B_0/(\omega_\pi\circ N_{K/\mathbf Q}),
 \qquad
 D_{5,0}=A_0\xi|\cdot|_K^{-1},\qquad
 D_{6,0}=\lambda^2 B_0\xi^c|\cdot|_K^{-1}.
\]
The first has type $(-1,1)$ in the order
$(P,\bar P)$ and inverse central restriction.
It is ramified at $q$ since the two deep
characters agree on the top norm-one piece
and their product is their square there.
The two Katz characters are trivial on
rational units at $q$, and have no other
nonsplit conductor. All three are unramified
at $\ell$. The remaining hypotheses follow
from the split and prime-discriminant choice
and the special local type of $\pi_q$.

Take successively the two twists
$\varphi_A,\varphi_B$ in Theorem~\ref{th:fajoint} and Corollary~\ref{cor:faproduct} with conductor
exponents $n_B\ge2n_A$. For $\varphi_A$ take
$n_A$ also in the range of Theorem~\ref{th:fadefinite}.
Impose the exclusions for the old $L_{A,l}$
of \S\ref{sec:fatriple}, for any additional
split deletions in the two Katz values and
for the opposite unramified Euler denominator
at $v$ in the sixth value. These are finitely
many nonzero Laurent polynomials in the
individual twist values as in those results.
Use the corrected characters of
Corollary~\ref{cor:faproduct} so that
\[
  A=A_0\varphi_A,\qquad
  \chi_h\chi_\theta=B_0\varphi_B .
\]
At $\ell$ the unit pair of $\chi_\theta$ is
$(1,\alpha_\ell)$ with exponent $n_B$ in the
second entry, and the two entries of $A$
are inverse of exponent $n_A$. The twist
$\varphi_A$ is trivial at $q$ since it is
unramified of odd order and trivial on
rational ideles. In particular the local
sign is unchanged. At every $l\in S$ the
inducing unit pairs in \eqref{eq:faparam}
are precisely
$(\nu_l,\alpha_l\nu_l^{-1}z_l^{-1})$ and
$(1,\alpha_l^{-1})$. The variable $\sigma$
does not change these units or the deep
type at $q$. The finite data and required
tame levels can therefore be kept fixed.

\emph{The two places at $p$.}
The unit pairs for $\chi_0^\circ,C,\sigma$
are $(\nu,\nu),(\omega^{-d_0},1),(\psi,1)$,
respectively. Put $X_1=\omega^{-d_0}\nu$.
Consequently the pairs of $\theta_0,h_0,\beta_x$
on units are
\[
       (1,\tau_1/X_1),\qquad
       (X_1,\tau_2),\qquad
       (X_1,\nu^{-1}).
\]
The last identity uses $\tau_1\tau_2=\omega^{-d_0}$.
Thus \eqref{eq:faparam} has the four unit
parts of Theorem~\ref{th:fasplit}. The character
$D_5$ has type $(-1,m-1)$, ramified on both
sides. Indeed the norm shift subtracts $(1,1)$
from $(0,m)$. For $D_6$ the type is
$(-1,1)+(m,0)-(1,1)=(d,0)$ and its
unit pair is $(X_1\nu,1)$. The first component
has exponent $k_p$ since its restriction to the
last principal layer is the square of a character
of order $p$, thus still of order $p$ for every
odd $p$.

To check the variable maps, set
$\mathfrak x(u,v')=(v')^{m/N}\psi_\zeta(uv')$.
Then $\widehat\chi_0/\widehat\xi$ at $g$ is
$\mathfrak x(u,v')$, since $\Psi(g)^N=uv'$.
Relative to the three initial characters
with their two auxiliary twists, the variable
parts in $\mathcal B_x,D_5,D_6$ are
\[
     \psi_\zeta(u/v'),\qquad
     \mathfrak x(u,v'),\qquad
     \mathfrak x(v',u)\psi_\zeta(u/v')=\mathfrak x(u,u)
\]
respectively. The map $g\mapsto u/v'$ factors
through the free anticyclotomic quotient
and has open image by the local principal
subgroups. The two Katz substitutions are thus
the ones of \S\ref{sub:ftopposite}.

There is an additional deletion above $q$ for
$D_5$. Its unramified parameter at $\sqrt{-q}$
reduces to
\[
 A_q(\sqrt{-q})\,\bar\omega^e
      (\operatorname{Fr}_{\mathfrak q,\mathrm{geom}})
       =-(-1)^e(-1)^e=-1
\]
by \eqref{eq:fascala} after dividing by
$\widehat C$, since $\widehat{|\cdot|_K}=\epsilon$
and all principal variables have trivial
reduction. Thus this deletion gives a unit, reducing to
$1-(-1)=2$, also at three.
The sixth character is already ramified there.

\emph{The product with the Jacobi scalars.}
Apply \eqref{eq:faunit} to $\mathcal B_x$.
Equivalently this is the weight increment
zero formula in Theorem~\ref{th:fajoint}. We get
\[
 v\left(
 \frac{\rho_\Omega^4}{(2\pi\mathrm i)^3}
   \varepsilon(1/2,\pi_p\mathcal B_{x,1},\psi_p)
          L(1/2,\pi_K\mathcal B_x)\right)=0.
\]
In particular the second central value is
nonzero, and Theorem~\ref{th:fatriple} implies
$v(\rho_\Omega^4 I_+I_- T_+T_-)=0$, since
$(2\mathrm i)^3$ is a unit. For the two Katz
values use Proposition~\ref{prop:ftopposite} with
the units just chosen, or apply
\cite[(4.16) and Proposition~4.9]{Hmu} as
in its proof. The pairs $(k,\kappa)$ are
$(m-2,1)$ and $(m-2,0)$ for the two CM types.
In particular the factorials are
$\Gamma(m-1),\Gamma(d)$ and the powers of the
period ratio are $m,d$. On a tame split pair
of the modulus use the side of maximal conductor
for the gamma factor. Its Gauss sum and local
powers are units at $p$. The factors at $p$
are the indicated inverse gamma factors up
to evaluations at units. The extra factor
$L(0,D_{6,v})$ is a unit by the exclusion
at $v$ above. These comparisons give valuation
zero for the remaining factor of $\mathscr J_x$
multiplied by $\rho_\Omega^{m+d}$. The total
power is $4+m+d=2m+2$ as asserted.

\emph{The scalar on the boundary side.}
Use the starting projection of
Theorem~\ref{th:ftrankin}, so
$F_x/L(y_j)=H(y_j)E_\Sigma(T)(x)\mathcal P_0(x)$,
for $j$ large with $L(y_j)\ne0$. At Rankin
index $m$ the finite multiplier of
Proposition~\ref{prop:ftendpoint} gives
$\gamma(r,\pi_p\chi_{0,v}^\circ)^{-1}$ up
to a unit, and $E_\Sigma(T)(x)$ deletes precisely
the indicated tame factors. In particular at the
endpoint we keep $\chi'(-1)$ of \eqref{eq:ftendloe}
as part of the unit, with $\chi'$ as in that formula.
This sign has valuation zero on every branch.
Both standard
factors at $p$ are one for these highly
ramified twists. Use the ordinary stabilization
with the same root at $v$ as there. Inserting
\eqref{eq:ftnormcm}, the quotient of $F_x/L(y_j)$
by
\[
   \rho_\Omega^{2m}
   \frac{\Gamma(m)\Gamma(m-1)}{(2\pi\mathrm i)^{2m-1}}
   \frac{L^{[\Sigma_f]}(r,\pi_K\chi_0^\circ)}
        {\gamma(r,\pi_p\chi_{0,v}^\circ)}
\]
is, up to the unit just described,
\[
        \frac{2}{2d_K}\,\mathrm i^{m-2}\,2^{-m}q^{-m/2},
                      \qquad d_K=(q-1)/2 .
\]
Indeed the power of two in the denominator of
the Rankin period is $3m-1$ and the Petersson
comparison contributes $(2\pi_{\rm R})^{2m}$.
This ratio is a unit by the congruence on $q$.

Finally $\chi^\circ_P\chi^\circ_{\bar P}$
at $p$ has unit part $\vartheta=\omega^{-d_0}\nu^2$
and uniformizer value $\chi_N(p)$ by the
rational restriction. Its inverse has conductor
exponent $k_p$. In the Tate formula the
gamma factor at $1-d$ is therefore
\[
 \chi_N(p)^{-k_p}p^{k_p(d-1)}\mathfrak g(\vartheta)
\]
up to a unit from the additive sign. The
rational character in \eqref{eq:facx} has
ideal values $\chi_N\vartheta^{-1}$. This
is precisely the Dirichlet part of
\eqref{eq:ftbd}, with $k_p$ in place of the
local exponent there. In fact for the arithmetic
finite character $\zeta_{\rm ar}\omega^{-2e}$
of \S\ref{sec:threeblocks}, the associated character
on integers in geometric convention is
$\chi_N^{-1}\omega^{2e-d_0}$. It is even and
the tame deletion set is nonempty. The squaring
map on $\Gamma$ is invertible also for $p=3$.
By Lemma~\ref{lem:ftbd} the
factor including $\Gamma(d)/(2\pi\mathrm i)^d$
has valuation $v(Q_{\Sigma,x})$. This proves
the remaining assertion of \eqref{eq:fascalarunits}.
\end{proof}

\proofpart{X}{A simultaneous pullback and integral evaluations}
The local conductor exponent $k$ need not be the
exponent $n$ in the order of a root of unity.
The same lower vector occurs in the two unfoldings.
The first Jacobi pairing uses the even lattice test
with the position convention of \eqref{eq:spreflect}.
The calculation at every ordinary marking compares
the constant term with the first coefficient of
this single form. The integral estimates subsequently
apply to linear forms on the algebraic space of sections.

\section{A split section and its value on all ordinary markings}
\label{sec:spmark}

We use the positive projection of the split
group over $F=\mathbf Q_p$, $p$ odd, with
$O=\mathbf Z_p$. Write $|\cdot|$ for the absolute
value on $F$. Take $\psi_p$ of conductor $O$,
self-dual additive measures, and Haar measure
giving $\mathrm{GL}_j(O)$ volume one. Matrix
Fourier transform uses $\psi_p(-\operatorname{tr} MB)$
with inverse using the plus sign. In local
functional equations the additive character
in $\gamma$ is the one used in the transform
on the left of the functional equation.
We use $\doteq$ for equality up to products of
values of unitary characters in this calculation
on $O^\times$. These values are algebraic
$p$-units. We retain the powers of $p$, all
Gauss sums, and all character values on $p$.

\subsection{Normalization on the cell}

Write
$w_j^*=\left(\begin{smallmatrix}0&-1_j\\1_j&0\end{smallmatrix}\right)$
and let $n_j(M)$ be upper unipotent with
upper right block $M$. For unitary $X,Y$ of
$F^\times$ and $j=2,3$, take the Siegel
induction of \cite[\S5.5.2]{CLW22} with
parameter $s$ and split character $(X,Y)$.
On positive Levi matrices $\operatorname{diag}(A,D)$
of similitude $\mu$ the left law is
\[
 X(\det A)Y(\mu^j/\det D)
          |\det A/\det D|^{s+j/2}.
\]
Indeed the other projection on the first
space is $\mu\,{}^t D^{-1}$.
On the isometry group let the minus induction
have data $-s,Y^{-1},X^{-1}$.
For a Schwartz function $F_-$ on $M_j(F)$
let $f_-$ have this cell function at
$w_j^* n_j(M)$ and be zero off the cell.
The compact support in cell coordinates defines
a smooth section. Put $\eta=XY$ and suppose
$\eta$ ramified.

\begin{lemma}\label{lem:spmult}
There is a smooth plus section $f_+$ with cell
function $F_+$ given for $\operatorname{Re}s>0$ by
\begin{equation}\label{eq:spmult}
 \widehat F_+(B)=\eta(\det B)|\det B|^{2s}
                                  \widehat F_-(B).
\end{equation}
This prescription intertwines isometry
translations through the normalized standard
intertwiner. For $j=2$ let $H$ be a tempered
generic representation of $\mathrm{GL}_2(F)$,
$m_0$ a matrix coefficient, and
$m_0^\vee(A)=m_0(A^{-1})$. Write
\[
 Z(F_0,r,m_0,\xi)=\int_{\mathrm{GL}_2(F)}
 F_0(A)m_0(A)\xi(\det A)|\det A|^{r+1/2}\,d^\times A .
\]
With $r=s+1/2$ one has
\begin{equation}\label{eq:spgj}
 Z(F_+,r,m_0^\vee,Y)
  \doteq\frac{Z(F_-,1-r,m_0^\vee,X^{-1})}
   {\gamma(r,H^\vee Y)\gamma(r,H X)} .
\end{equation}
The left integral converges for $\operatorname{Re}s>0$,
and the right side uses continuation.
\end{lemma}

\begin{proof}
On the cell the standard intertwiner is convolution
with $K(T)=\eta^{-1}(\det T)|\det T|^{-2s-j}$:
the bottom blocks are $(T_0,T_0M-1_j)$ and inversion
costs $|\det T|^{-2j}$. Apply Godement--Jacquet in the
trivial representation with $u=-2s-(j-1)/2$ and
$\xi=\eta^{-1}$, using exponent $u+(j-1)/2$ and the
trivial-parameter exponents $(j-1)/2-i$.
As meromorphic distributions this gives
\[
 \left(\prod_{i=0}^{j-1}\gamma(-2s-i,\eta^{-1},\psi_p)\right)
 \widehat K(B)=\eta(\det B)|\det B|^{2s}.
\]
This is the normalization of \cite[(5.7.3)--(5.7.5)]{CLW22},
including the singular orbit. Compact support of
$\widehat F_-$ gives regularity on the cell for
$\Re s>0$. In the compact model finitely many cosets
of a common right stabilizer test regularity everywhere
since each meets the dense cell. Extension to
similitudes uses the stated plus Levi law.

For $j=2$ first take $0<\Re s<1/2$ and truncate
$F_+$ on $p^{-a}M_2(O)$. The transforms are convolution
with normalized measures on $p^aM_2(O)$, bounded on a
single compact set and pointwise convergent off
singular matrices. On elementary divisors $i\le l$
the volume is $O(p^{l-i})$, the tempered coefficient
is $O((1+l-i)p^{-(l-i)/2})$, and the Iwasawa bottom
minor gives $|F_+(A)|\ll
p^{-2(1+\Re s)(i^-+l^-)}$.
The absolute sum is bounded by
\[
 \sum_{i\le l}(1+l-i)
 p^{-(1+\Re s)(|i|+|l|)+(l-i)/2}.
\]
On the transformed side $i$ is bounded below and
$1-\Re s>1/2$ gives summability. Hence the functional
equation passes to the limit. With $r=s+1/2$ it gives
\[
 \gamma(r,H^\vee Y,\psi_p^{-1})Z(F_+,r,m_0^\vee,Y)
 =Z(\widehat F_+,1-r,m_0,Y^{-1})
 =Z(\widehat F_-,r,m_0,X).
\]
Apply the plus-transform functional equation to the
last Schwartz input. The sign change of $\psi_p$
contributes only a central value at $-1$, independent
of the matrix coefficient. The original bound is
locally uniform for $\Re s>0$, so continuation proves
\eqref{eq:spgj} in that half-plane.
\end{proof}

\subsection{The split pullback}

Take $m>6$ even, $z=(m-3)/2$,
$X=\chi^\circ_w$, $Y=\chi^\circ_v$, and
$\Pi=\pi_p\otimes(C_2^{-1}\circ\det)$ from
\S\S\ref{sec:fasplit}, \ref{sec:fascalars}. In particular $C_2$
is unramified, $Z_\Pi=C_1/C_2$ is the
central character and
\[
 X|_{O^\times}=X_1=\tau_1\tau_2\nu,\qquad
 Y|_{O^\times}=\nu,\qquad
 X_-=X_1/\tau_1,\quad X_+=X_1/\tau_2 .
\]
The $\tau_i$ have conductor exponent at most
one. The exponents of $X_1,\nu,X_\pm,XY$ are
all $k>1$ since $p$ is odd. Indeed $X_1,\nu,X_\pm$
agree on $1+p^{k-1}O$, and $XY$ is the square
of that character there. The square is nontrivial
on the last layer also at $p=3$. We use the
spherical, unramified special or distinct tame
principal series alternatives there.
For $J=K_0(p)$ and its lower version $J^-$
write $\kappa(k_0)=\tau_1((k_0)_{11})
\tau_2((k_0)_{22})$. Let $\phi$ be the chosen
upper vector of type $\kappa$, spherical in
the unramified principal series case.
Choose $\phi^-$ of lower type $\kappa$ such that
\begin{equation}\label{eq:spflag}
 \int_O \Pi(n(t))\phi^-dt=\phi,\qquad
 n(t)=\begin{pmatrix}1&t\\0&1\end{pmatrix}.
\end{equation}
For a spherical vector take $\phi^-=\phi$.
For distinct characters use the compact model
modulo $p$ induced in the order $(\tau_1,\tau_2)$.
The upper type has only the identity Bruhat
cell. The lower type function supported on
$B B^-$ with value one at identity, for the
two opposite Borels, is well defined by their
common torus. Its average has upper type by
torus normalization and value one at identity.
For an unramified special twist use the finite
Steinberg model of sum-zero functions on the
projective line. The two vectors taking value
$p$ at their respective fixed points and $-1$
elsewhere have averaging scalar $-1/p$, by
evaluation at the upper fixed point.
In particular one rescales the lower vector
by $-p$ relative to the upper one in those
coordinates. Equation~\eqref{eq:spflag} is used
only in characteristic zero. In either integral
below the operation goes from the same lower
vector to the same upper one. No assertion of
an isomorphism of integral types is made.

Use the rank-three plus section at $z$ with
\begin{equation}\label{eq:spminor}
 \begin{split}
 \widehat F_-(B)&=1_{M_3(O)}(B)\,P(B_0),\qquad
 B_0=B_{\{2,3\},\{1,2\}},\\
 P(H)&=1_{\mathrm{GL}_2(O)}(H)\,
 1_{O^\times}(H_{11})
 X_-^{-1}(H_{11})X_+^{-1}(\det H/H_{11}).
 \end{split}
\end{equation}
All characters on restricted supports are
evaluated only there. Put $\delta=\sqrt{-q}$
in the chosen projection, $\zeta_0=\delta1_2$,
and
\[
 S=\begin{pmatrix}
 1&0&0&0\\
 0&1_2&0&-\zeta_0/2\\
 0&0&1&0\\
 0&-1_2&0&-\zeta_0/2
 \end{pmatrix}.
\]
In the convention of \cite[(5.5.1)]{CLW22}
use the right translate by positive $S^{-1}$
of similitude one. Thus the argument of $f_+$
on the positive half is exactly
$S^{-1}\operatorname{diag}(g,h)$.
Here $g,h$ are the positive matrices of the
first and second groups. On the second group
use the representation of \S\ref{sec:fatriple}
whose isometry restriction is $\Pi$ and whose
central action on $(1,\mu)$ is $C_2(\mu)$.
For clarity the isometry value of the local
inducing function is
\begin{equation}\label{eq:sppull}
 \mathcal D(g)=\int_{\mathrm{GL}_2(F)}
 f_+(S^{-1}\operatorname{diag}(g,h))
 (Y/X)(\det h)\,\Pi(h)\phi^-\,d^\times h .
\end{equation}
For a similitude, use the common similitude
on both factors and multiply the second factor
by $C_2(\mu)Y^{-1}(\mu^2)$, as dictated by
$(\chi^\circ)^{-1}(\det_K h)$ and the indicated
central action. We also use the same action
on a global pullback with this local datum.
All statements on integrals with a vector are
read against smooth dual vectors.

\begin{theorem}\label{th:spmark}
On integral upper block triangular matrices
of sizes $(2,1,1)$ with first block $k_0\in J$,
last two diagonal entries $a_3,a_4$, and unit
similitude $\mu$, the right character is
\begin{equation}\label{eq:spchar}
         \kappa(k_0) X(a_3)Y(\mu/a_4).
\end{equation}
In particular the level contains the group
fixing the first three positive columns and
the negative frame modulo $p^b$ for some
large $b$, and the last-unit character at
similitude one is $\nu^{-1}$.
On the first variable take probability measures
on the integral radicals $N_{31},N_{22}$ of the
two indicated upper parabolics. The eigenvalues
are
\begin{align}
 p^m\int_{N_{31}}R(n\operatorname{diag}(1,1,1,p^{-1}))\,dn
     &:\quad p^{m/2}Y(p),\notag\\
 p^2\int_{N_{22}}R(n\operatorname{diag}(p,p,1,1))\,dn
     &:\quad Z_\Pi(p).
                                      \label{eq:spord}
\end{align}
The same compact and operator identities hold
for the global quotient pullback when defined.
For the data of \S\ref{sec:fascalars},
$p^{m/2}Y(p)=\mathsf a_x(F_v)$ and
$\nu=\mathsf a_x\epsilon^{1-m}$ on inertia
at $v$.

For $g\in P_{31}(O)$, the integral parabolic
preserving the first three directions, call
the marking good when the third coordinate
of $g^{-1}e_1$ is a unit. On every other such
marking $\mathcal D(g)=0$. Let $w_3$ have
positive columns $e_2,e_3,e_1,e_4$ and
similitude one. On good markings the answer
is a unit character value times a compact
middle translate of the following vector:
\begin{equation}\label{eq:spbp}
 \mathcal D(w_3)\ \doteq\
 \frac{p}{p+1}\,
 \frac{\gamma(-2z,(XY)^{-1})}
      {\gamma(z+1,\pi_p\chi_{0,v}^\circ)}
 \,\phi .
\end{equation}
In this assertion the similitude on $g$ can
be any unit.
\end{theorem}

\begin{proof}
The integrals in \eqref{eq:sppull} converge.
At $w_3$ the bottom rows, with $c=-1/\delta$,
are
\[
 \begin{pmatrix}0&0&1&0\\ c1_2&0&0&c h\end{pmatrix}
\]
in column sizes $(2,1,1,2)$. Thus the largest
bottom minor has absolute value
$p^{i^-+l^-}$ for the elementary divisors
$i\le l$ of $h$, and the determinant has
absolute value $|\det h|$. For general fixed
$g$ there is a fixed right translation on
these matrices. The same bound holds up to
constant factors, by applying the fixed matrix
and its inverse on exterior powers. Hence the
absolute value bound on the section is a
constant times $p^{-m(|i|+|l|)/2}$, summable
even with the group volumes. Smoothness holds
by a uniform right stabilizer. On the left
the radical of type $(1,2,1)$ fixes the
integral, the first diagonal unit acts by $X$
and the last by $Y^{-1}$. A middle isometry
$b_0$ acts by $\Pi(b_0)$. To verify these laws,
move the common middle matrix in the two groups
through $S$ and substitute $h=b_0h'$.
Its two equal blocks contribute
$(X/Y)(\det b_0)$, cancelled by the twist.
The radical conjugates into the Siegel
parabolic with unipotent diagonal blocks.
These computations also follow from the
inducing laws of \cite[\S5.5.1]{CLW22}.

\emph{Compact action.}
For right translation in the Siegel parabolic
by positive matrix $\operatorname{diag}(A,D)$
and similitude $\mu$, the cell on the Fourier
side uses $D^{-1}BA$. More explicitly, after
factoring out $\eta(\det B)|\det B|^{2z}$ the
new input is
\begin{equation}\label{eq:spright}
 X(\det A)Y(\mu^3/\det D)
   |\det D/\det A|^{-z-3/2}\,
                     \widehat F_-(D^{-1}BA).
\end{equation}
This follows by Fourier substitution in
$F_+(A^{-1}MD)$ including the plus Levi factor.
An upper right block written as left
multiplication by $n_3(T)$ in this translation
gives the extra phase $\psi_p(\operatorname{tr}TB)$.
For the compact action pair the right
translation with positive $1_2$ of similitude
$\mu$ on the second copy. Here $D$ has entries
$a_4,1,1$ and $A$ has blocks $k_0,a_3$.
Integral translations give trivial phase.
In the minor the right multiplication by
$k_0$ changes the test by
$X_1^{-1}(\det k_0)\kappa(k_0)$.
In fact the ratio of the new pivot to the old
is $(k_0)_{11}$ modulo $p$ and the two residual
characters after extracting the determinant
are tame. The second copy gives
$C_2(\mu)Y^{-1}(\mu^2)=Y^{-1}(\mu^2)$.
Substitution proves \eqref{eq:spchar}.
The assertion on level follows by removing
lower blocks congruent to zero at sufficiently
deep level by smoothness. In these coordinates
the negative frame condition is
$\mu/a_4\equiv1\bmod p^b$.

\emph{Two averages.}
For the first operator, $A=1$,
$D=\operatorname{diag}(p^{-1},1,1)$.
The phase integral imposes integrality of
the first row of $B$. On this set the new input
test in \eqref{eq:spright} is the old one.
The multiplier is $Y(p)p^{-m/2}$ before
normalizing. For the second operator set
\[
 A=\operatorname{diag}(p,p,1),\quad
 U_u=\begin{pmatrix}1_2&u\\0&1\end{pmatrix},
 \qquad D_*=\operatorname{diag}(1,p^{-1},p^{-1}).
\]
The two columns of the averaging variable
give $U_u$ and a phase averaging over the
first two entries of the first row of $B$.
After that phase average,
\[
 1_{O^2}(B_{11},B_{12})
   \int_{O^2}\widehat F_-(BU_u A)\,du
       =p^{-2}\widehat F_-(D_*^{-1}B).
\]
Indeed $p B_0$ must have the prescribed
invertible minor and unit pivot. The last
two entries of the third column must be in
$p^{-1}O$, in which case the lower condition
on that column cuts out one coset of $pO^2$
in $u$. The upper condition gives $B_{13}\in O$.
The modulus in \eqref{eq:spright} is the same
for $(A,1)$ and $(1,D_*)$. The remaining
ratio including the normalization is
$(X/Y)(p)^2$. The right translation by $D_*$
is on the second copy by $p^{-1}1_2$.
Substituting $h'=hp^{-1}1_2$ contributes
$Z_\Pi(p)(Y/X)(p)^2$. This proves
\eqref{eq:spord}, also on the global integral
by the same change of variable on the right
of the automorphic quotient. The calculations
are identities of sections: equality on the
cell gives equality everywhere by density.
For the first eigenvalue use
$\chi^\circ=\chi|\cdot|_K^{-m/2}$ of type
$(-m/2,m/2)$. At $v$ the avatar on
$\operatorname{rec}_v(p)$ is $Y(p)p^{m/2}$.
The norm avatar and $\epsilon$ are one there.
On units the type of $\chi$ at $v$ contributes
the power $m$. Thus \eqref{eq:fascala} gives
both assertions for $\mathsf a_x$.

\emph{Bad and good markings.}
Write $g^{-1}e_1=(r_1,r_2,r_3,0)^t$.
First let $g\in P_{31}(F)$ with $r_3=0$.
Write $g=b\operatorname{diag}(l_0,1,1)$ with
$l_0\in\mathrm{GL}_2(O)$ and $b$ of type
$(1,2,1)$, by taking the primitive direction
of the first pair to $e_1$. Conjugating
$\operatorname{diag}(a,1,1,1)$ by $b$ gives
the same Levi projection. Transport across
$g$ gives the conjugate by $l_0^{-1}$ on
the first block on the right. For $a\in1+pO$
the latter fixes the vector. Choosing $X(a)\ne1$
gives vanishing.

If $g$ is integral with $r_3\in pO$, iterate
the second average $j$ times. Without its
normalization it averages $R(n(B)d^j)$ with
$d=\operatorname{diag}(p,p,1,1)$ since $d$
contracts the radical. The inverse image of
$e_1$ for the new matrix, multiplied by $p^j$,
is
\[
 \big((r_1,r_2)^t-B(r_3,0)^t,\ p^j r_3,\ 0\big)^t .
\]
The first pair is primitive. A right lower
shear in the third row congruent to one modulo
$p^j$ makes the third entry zero. For large
$j$ this fixes the section uniformly, so all
terms vanish. The nonzero eigenvalue forces
vanishing at $g$. For a good marking a right
upper unipotent subtracts the first pair using
$r_3$, leaving a multiple of $e_3$. Thus the
resulting matrix is in $P_{121}(O)w_3$ by
preservation of both the first line and the
three-space after multiplication by $w_3^{-1}$.
A unit similitude can also be removed on the
right by \eqref{eq:spchar}. This proves the
assertion about good markings.

\emph{The good boundary value.}
We compute the section directly by approaching
the missing cell coordinate. Right multiply
the argument at $w_3,h$ by $1+t e_{43}$ in
positive coordinates with $t\ne0$ arbitrarily
small. For sufficiently small $t$ this fixes
the section. The bottom blocks $C,D$ now have
\[
 C=\begin{pmatrix}0&t\\c1_2&0\end{pmatrix},\quad
 D=\begin{pmatrix}1&0\\0&ch\end{pmatrix},\quad
 C^{-1}D=\begin{pmatrix}0&h\\t^{-1}&0\end{pmatrix}.
\]
Here the row and column partitions for $C$
are $(1,2)$ and $(2,1)$, respectively. For a
positive matrix $g_6$ in the cell the Levi
determinants at $w_3^* n_3(C^{-1}D)$ are
$\det(g_6)/\det C$ and $\det C$. Thus the
factor off the cell function is
\[
  \doteq\ X(\det h)\eta^{-1}(t)
              |\det h|^{m/2}|t|^{-m},
\]
since $\det S$ and $c$ are units.
In \eqref{eq:spmult} write
$B=\left(\begin{smallmatrix}v&b\\ H&u\end{smallmatrix}\right)$
in row sizes $(1,2)$ and column sizes $(2,1)$.
On the support $H$ is invertible integral.
The phase is
$\psi_p(\operatorname{tr}(hH)+b/t)$ and
$\det B=\det H\,(b-vH^{-1}u)$.
Replacing $b$ by the Schur complement gives
\[
 \int_{O^2\times O^2}
           \psi_p(vH^{-1}u/t)\,dv\,du=|t|^2
\]
and the other one-dimensional integral is
\[
 \int_O\eta(b)|b|^{2z}\psi_p(b/t)\,db
   =\eta(t)|t|^{1+2z}\gamma(-2z,\eta^{-1},\psi_p).
\]
Indeed after scaling by $t$ only the shell
of valuation $-k$ contributes by primitivity,
and for $v_p(t)\ge k$ this is exactly the
Tate transform. The power $1+2z+2=m$ cancels
all the powers of $t$.

Let $F^{\rm b}_-$ be the inverse Fourier
transform of $P$ in \eqref{eq:spminor} and
$F^{\rm b}_+$ its plus cell in rank two at
$s=z+1/2$. The remaining integral over $H$
is $F^{\rm b}_+(h)$ since $|\det H|=1$.
The determinant twist in \eqref{eq:sppull}
leaves $Y(\det h)$. Thus we can use
\eqref{eq:spgj} with $r=z+1$, $H$ there
equal to $\Pi^\vee$, and $m_0^\vee$ any
coefficient against $\Pi(h)\phi^-$.

For completeness put
$G_\pm=\sum^*_{a\bmod p^k}X_\pm^{-1}(a)
  \psi_p(a/p^k)$. The minus cell is supported
on $p^{-k}K$ with $K\in\mathrm{GL}_2(O)$,
$K_{22}$ a unit, and there equals
\begin{equation}\label{eq:spiv}
  p^{-3k}G_-G_+ X_-(\det K/K_{22}) X_+(K_{22}).
\end{equation}
In fact write the variable $H$ with rows
$(b,bt)$ and $(ab,d+abt)$ with $b,d$ units
and $a,t$ integral. The Jacobian is a unit.
In the inverse transform at $M$, integration
in $d$ forces $p^kM_{22}$ to be a unit.
Integration in $t$ imposes
$M_{21}+aM_{22}\in O$, so $M_{21}\in p^{-k}O$
and $a$ runs over one coset modulo $p^k$.
That integral forces $M_{12}\in p^{-k}O$.
The remaining primitive integral is at
$M_{11}-M_{12}M_{21}/M_{22}$, proving the
support and \eqref{eq:spiv}.

Write $K=n(t)\operatorname{diag}(a_1,a_2)L(b)$
where $L(b)$ is lower unipotent. After
multiplying by $X^{-1}(\det K)$ the unit
characters of \eqref{eq:spiv} give
$\tau_1^{-1}(a_1)\tau_2^{-1}(a_2)$, which
cancel by the lower type. The pushforward to
$t$ is uniform by translation. The total compact
volume is $p/(p+1)$ by counting nonzero bottom
rows modulo $p$. Therefore the numerator in
\eqref{eq:spgj} on the vector is
\[
 \frac p{p+1}p^{-2rk}G_-G_+
          X(p)^{2k}Z_\Pi(p)^{-k}\phi
     =\frac p{p+1}\gamma(r,\Pi^\vee X)\phi .
\]
Here \eqref{eq:spflag} gives the same $\phi$
as on the primitive upper line. For the gamma
identity the two inertia characters are
$X_-,X_+$, the determinant gives the stated
uniformizer value and both $L$-factors are
one. This includes the special case, since
there are no inertia invariants for the
monodromy correction. Cancelling and using
$\Pi Y=\pi_p\chi_{0,v}^\circ$ proves
\eqref{eq:spbp}. The computation retains the
compact mass even for spherical $\pi_p$.
\end{proof}

\section{The Jacobi coefficient at the split prime}
\label{sec:spjac}

Continue with \S\ref{sec:spmark}. The first
copy in the smaller doubling group is the
definite part of the group of signature $(3,1)$.
For positive $g_1,g_2\in\mathrm{GL}_2(F)$ set
\[
 S_2=\begin{pmatrix}1_2&-\zeta_0/2\\-1_2&-\zeta_0/2\end{pmatrix},
 \quad \iota_2(g_1,g_2)=S_2^{-1}\operatorname{diag}(g_1,g_2)S_2,
 \qquad A=g_1^{-1}g_2 .
\]
Write $\jmath$ for the embedding in
\cite[(7.2.4)]{CLW22}. Thus the translation
$S^{-1}$ of \S\ref{sec:spmark} is
$\jmath(S_2^{-1})$ in the positive projection.
Put
\[
 X'=X/\lambda_1,\quad Y'=Y/\lambda_2,\quad
 \Xi=(X',Y'),\qquad \lambda_2=\lambda_1^{-1},
\]
where $\lambda_i$ are the two local components
of $\lambda$ of \S\ref{sec:fanorm}.
Take the rank-two plus section $f_{2,+}$ of
parameter $z$, character $\Xi$, in
Lemma~\ref{lem:spmult}, with minus cell
\begin{equation}\label{eq:spalpha}
 \begin{split}
 \mathcal B_k&=\{M:M_{11},M_{21},M_{22}\in O,\quad
                               p^k M_{12}\in O^\times\},\\
 F_{2,-}(M)&=G_+\,1_{\mathcal B_k}(M)X_+(p^k M_{12}).
 \end{split}
\end{equation}
Use the right translate $f_2=R(S_2^{-1})f_{2,+}$.
Write $R_1(\xi)(y)=1_{O^\times}(y_1)
\xi(y_1)1_O(y_2)$ for a row $y$ with two
coordinates. On the two separate row spaces use
the Weil action
\[
 \omega_i(g)\Phi(y)=
       \lambda_1(\det g)|\det g|^{1/2}\Phi(yg).
\]
We use $y_1,y_2$ also for two separate rows
when both occur as arguments of a tensor.
These are the split row conventions of
\S\ref{sec:fanorm} before any central projection
or determinant twists.

\subsection{Direct Fourier calculation}

Use the Jacobi integral of index one of
\cite[Definition~7.4.1]{CLW22}, evaluated after
the above rank-three translation. Explicitly
for $g$ in the rank-two isometry group and
split row $x$ with conjugate transpose column
$t$ independent of it, use
\begin{align*}
 \mathcal J(g;x,t)
   =\int_F f_+\left((w_3^*)^{-1}
          n_3\begin{pmatrix} b&x\\t&0\end{pmatrix}
       \jmath((w_2^*)^{-1}g S_2^{-1})\right)
                  \psi_p(-b)\,db .
\end{align*}
In the displayed formula $n_3$ of a matrix
means the upper unipotent having that block.
Pass to the two row spaces by the map
\begin{equation}\label{eq:sppol}
 \mathcal R V(y_1,y_2)=
 \int_{F^2} V(y_2-y_1,-\delta^{-1}\alpha)
               \psi_p(-(y_1+y_2)\alpha/2)\,d\alpha .
\end{equation}
Here $\alpha$ is a column. This is the partial
Fourier change for the two opposite summands
in \cite[(7.1.5)--(7.2.6)]{CLW22}.
Indeed the embeddings in the doubled Heisenberg
group have first coordinates $x'$ and $-x'$
and second coordinate $-x'\zeta_0/2$.
In its Schr\"odinger action the translation by
the positive part of $x'$ shifts the argument
of $V$ by that part or its negative and gives
the phase $\psi_p(x'\alpha/2)$ in both cases.
After \eqref{eq:sppol} this translates $y_1$
or $y_2$ by $-x'$, respectively. For conjugate
column $t'$ the phase on the first copy becomes
$\psi_p(-y_1\delta t')$ and on the second
$\psi_p(y_2\delta t')$, by translating
$\alpha$ by $-\delta t'$ and $\delta t'$,
respectively. This verifies the change on
the generators. The standard lattice function
goes to the tensor of the two standard lattice
functions since $2,\delta$ are units. The
induced actions of the two isometries are
the row actions above. One can also check them
on the diagonal by the Levi formula and on
each copy by the split polarization with
the fixed splitting character.

\begin{theorem}\label{th:spjac}
Let
\[
 \Phi_1=1_{O^2},\qquad
 \Phi_2(y)=p^{-2k}G_-R_1(X_-)(p^k y),\qquad
 L(r)=\begin{pmatrix}1&0\\r&1\end{pmatrix}.
\]
With $\Omega$ the doubled Weil representation
in the row model, one has the identity of
Schwartz-valued functions
\begin{equation}\label{eq:spfj}
 \begin{split}
 \Omega(g)^{-1}\mathcal R\mathcal J(g)
  \ \doteq\ \int_O
  & f_2(g\,\iota_2(1,L(-r)))\\
  &\cdot\big(\Phi_1\otimes\omega_2(L(-r))\Phi_2\big)\,dr .
 \end{split}
\end{equation}
The unit is independent of $g$ and of the
Schwartz variables. The shear is simultaneous
on the second copy. In a pullback over that
copy against $\phi^-$ and the determinant
twist of \eqref{eq:sppull}, it can be omitted
by substitution. The right $J_k=K_0(p^k)$
type on the first copy in the Jacobi coefficient
is $(\tau_2,X_1)$.
\end{theorem}

\begin{proof}
By the Jacobi equivariance in
\cite[pp.~62--63]{CLW22}, after removal of
$\Omega(g)$ the left side has the rank-two
Siegel law with character $\Xi$ and parameter
$z$. To see this, the Levi multiplier has the
same exponent $z+3/2$ as in rank three.
The Weil action removes one half-power and
$\lambda$ from the character, and removes
the quadratic phase on a unipotent. The
integrals here give Schwartz functions:
the central integral converges by the bottom
minor estimate for large $|b|$, and right
invariance at a sufficiently small Heisenberg
level gives both compact support by modulations
and a period by translations. This holds locally
uniformly in $g$. Hence it suffices to evaluate
at $\iota_2(g_1,g_2)$. Indeed after the fixed
translation the quotient by the Siegel parabolic
has cell coordinate $A$ for these points,
running over the dense invertible set.

Set $c=-1/\delta$. After dropping the common
negative sign on the bottom blocks, direct
multiplication gives
\[
 C_3=\begin{pmatrix}1&-xg_1/2\\0&cg_1\end{pmatrix},
 \qquad
 D_3=\begin{pmatrix}b&xg_2/2\\t&cg_2\end{pmatrix},
\]
\[
 C_3^{-1}D_3=
 \begin{pmatrix}
 b-x\delta t/2&xg_2\\ -g_1^{-1}\delta t&A
 \end{pmatrix}.
\]
The factor outside $F_+$ is, up to a constant
unit,
\begin{equation}\label{eq:spjacdet}
     X(\det g_2)Y^{-1}(\det g_1)
                       |\det A|^{z+3/2}.
\end{equation}
Apply \eqref{eq:spmult} in rank three.
Central integration sets $B_{11}=1$.
For justification integrate over $p^{-a}O$
first. This takes the average in that coordinate
over $1+p^aO$. The compactly supported
multiplier is continuous, including at singular
matrices by $z>0$, so the averages converge
to the indicated restriction. On the original
side the central integral converges absolutely
as above.

Write $B=\left(\begin{smallmatrix}1&u\\v&D\end{smallmatrix}\right)$
with $u$ a row and $v$ a column. In the integral
of \eqref{eq:sppol} the total phase is
\[
 \psi_p\big((ug_1^{-1}-y_1)\alpha
       +(y_2-y_1)g_2v+\operatorname{tr}(AD)\big).
\]
Fourier inversion sets $u=y_1 g_1$, giving the
factor $|\det g_1|1_{O^2}(y_1g_1)$.
This follows by truncating the column integral
and taking compact averages as for $b$.
Set $H=D-vu$. Then $\det B=\det H$, the new
phase is
$\psi_p(y_2g_2v+\operatorname{tr}(AH))$, and
the test on the minor becomes
\[
  1_{O^\times}(v_1)X_-^{-1}(v_1)
  1_{O^\times}(H_{21}-v_2 H_{11}/v_1)
                X_+^{-1}(H_{21}-v_2 H_{11}/v_1)
\]
on integral $v,H$. This uses the pivot in
the first column, so the $vu$ shift drops out.

Substitute $v=(b_0,-rb_0)^t$ and replace $H$
by $L(r)H$ as new variable. Both Jacobians
are units on this set. Put $y=y_2g_2$.
For fixed $r$ the phase now uses the first
coordinate of $yL(-r)$ paired with $b_0$,
and $AL(-r)$ paired with the new $H$.
The remaining multiplier on $H$ is
\[
 1_{M_2(O)}(H)1_{O^\times}(H_{21})
 X_+^{-1}(H_{21})\,\eta(\det H)|\det H|^{2z}.
\]
Without the determinant multiplier, inverse
transformation gives exactly $p^{-k}F_{2,-}$
by the primitive Gauss integral in $H_{21}$.
With it we get $p^{-k}F_{2,+}$ by
\eqref{eq:spmult}, since $X'Y'=\eta$.
The $H$ integral is constant as $r$ varies by
$p^kO$ by a further lower shear in $H$.
Averaging first over these cosets in $r$
therefore forces the second coordinate of $y$
to belong to $p^{-k}O$, because $b_0$ is a
unit. The integral in $b_0$ gives the other
$p^{-k}$ and $G_-$ with $X_-$ evaluated at
$p^k$ times the first coordinate of $yL(-r)$,
required to be a unit. Thus with $G_+$ placed
in \eqref{eq:spalpha}, both powers $p^{-k}$
belong in $\Phi_2$. The remaining integral is
over all $r$ with its original probability
measure.

Dividing \eqref{eq:spjacdet} times $|\det g_1|$
by the rank-two factor
\[
 X'(\det g_2)Y'^{-1}(\det g_1)|\det A|^{z+1}
\]
leaves precisely
$\lambda_1(\det g_1\det g_2)|\det g_1\det g_2|^{1/2}$.
This proves \eqref{eq:spfj}. A change of variable
by $L(-r)$ on the second copy removes the
simultaneous translations since $\phi^-$ is
fixed by $L(O)$ and the determinant is unchanged.
For the first $J_k$ type evaluate on the
minus section before intertwining.
The argument of \eqref{eq:spalpha} changes
to $k_0^{-1}M$ for $k_0\in J_k$ and the
determinant contributes $X'(\det k_0)$.
The set $\mathcal B_k$ is preserved and the
new upper right entry is
$(k_0)_{11}^{-1}M_{12}$ modulo $O$.
The extra character is $X_+^{-1}((k_0)_{11})$.
The first row is fixed and the intertwiner
commutes with translation, giving the asserted
type since $\lambda_1$ is unramified.
\end{proof}

\subsection{The rank-two graph integral}

Take $H=I(u,v_h)$, the normalized unitary
principal series in \eqref{eq:faparam}. Let
$h^+$ be the projection of $R_1(X_+^{-1})$
in the row model of \eqref{eq:farow}.
Put
\[
 \begin{gathered}
 w=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 d(a)=\operatorname{diag}(a,1),\qquad w_k=w d(p^k),\\
 h_*=H(w_k)h^+,\qquad \alpha_h=p^{1/2}v_h(p).
 \end{gathered}
\]
The $J_k$ types of $h^+$ and $h_*$ are
$(X_1^{-1},\tau_2^{-1})$ and
$(\tau_2^{-1},X_1^{-1})$ respectively.
Indeed the first follows from the row action
and $u|_{O^\times}=\tau_2^{-1}$, the second
by conjugating by $w_k$. Thus the translated
type cancels the first type in
Theorem~\ref{th:spjac}.

\begin{theorem}\label{th:spgraph}
For the data of \S\ref{sec:fascalars}, at
$s_0=z+1/2=(m-2)/2$, one has
\begin{equation}\label{eq:spgraph}
 \begin{split}
 &\int_{\mathrm{GL}_2(F)}
   f_2(\iota_2(g,1))H(g)\alpha_h^{-k}h_*\,d^\times g\\
 &\hspace{10mm}\doteq\
 \frac{p}{p+1}\,
 \frac{L(0,D_{6,v})}{\gamma(0,D_{5,v})\gamma(0,D_{6,w})}
                       h^+ .
 \end{split}
\end{equation}
Here $v$ and $w$ in subscripts denote the two
places. Both $\alpha_h$ and
$\alpha_\theta=p^{1/2}v_\theta(p)^{-1}$
are units at $p$. In a resulting triple
integral with the second row $\Phi_2$ of
Theorem~\ref{th:spjac} and with the indicated
determinant twist, $\phi^-$ can be replaced
by $\phi$ without another volume factor.
\end{theorem}

\begin{proof}
The avatar of $\lambda^2$ at $w$ has weight
$-1$, hence $\lambda_1(p)^2 p^{-1}$ is a
$p$-unit. In the formulas
\[
 u=\lambda_1 A_1/C_1,\qquad
 v_h=\lambda_1^{-1}(h_0\theta_0)_2/C_1,\qquad
 v_\theta=\lambda_1\theta_{0,1}/\theta_{0,2}
\]
the other characters are finite. This proves
the two unit assertions.
By $A_1A_2=\beta_{x,1}\beta_{x,2}=C_1C_2$,
the four local identities are
\begin{equation}\label{eq:spfour}
 \begin{array}{ll}
 uX'|\cdot|^{s_0}=D_{5,w},&
 v_hX'|\cdot|^{s_0}=D_{6,v},\\
 u^{-1}Y'|\cdot|^{s_0}=D_{5,v},&
 v_h^{-1}Y'|\cdot|^{s_0}=D_{6,w}.
 \end{array}
\end{equation}
For example $v_h X'=\beta_{x,2}\chi_{0,w}^\circ$
and $\chi_0^\circ|\cdot|_K^{s_0}=\chi_0|\cdot|_K^{-1}$.
Only $D_{6,v}$ is unramified.

At $(g,1)$ put $A=g^{-1}$. For the rank-two
section before the cell factor the two
multipliers on the minus and plus sides are
\[
 X'^{-1}(\det A)|\det A|^{1-z},\qquad
 Y'(\det A)|\det A|^{1+z},
\]
up to constant units. This follows from
the bottom blocks $cg,c1_2$ as in
\eqref{eq:spjacdet}. We can therefore use
\eqref{eq:spgj} on the coefficients of $H$.
In using continuation we vary the induction
parameter $z$ with the characters fixed,
and return to the indicated value at the end.

We compute the numerator on the minus side.
Write
\[
 A=\begin{pmatrix}a&b\\c_0&d_0\end{pmatrix}
      \in\mathcal B_k,\qquad
 b=p^{-k}\beta,\quad y=c_0-ad_0/b=p^j\gamma,\quad
 \beta,\gamma\in O^\times .
\]
Here $j\ge0$ off a null set. Since $\det A=-by$,
each such shell with $j$ fixed has volume
\[
 \zeta_p(1)\zeta_p(2)
 p^{-2(k-j)}p^{k-j}(1-p^{-1})^2
       =\frac p{p+1}p^{j-k}.
\]
The change from $c_0$ to $y$ has Jacobian one
and $a,d_0$ are independent uniform integral
variables. Use
\[
 w^{-1}A^{-1}=n(a/b)\operatorname{diag}(-1/b,1/y)
                                     L(-d_0/b).
\]
The lower factor fixes $h_*$. Its diagonal
unit type on the preceding diagonal gives,
up to a fixed sign evaluation,
$\tau_2(\beta)X_1(\gamma)$, cancelled by
$X_+(\beta)X_1^{-1}(\beta\gamma)$ in the
integrand. The factor involving $a$ and the
two pure powers on the diagonal becomes
\[
   p^{-j}1_2\,d(p^k)n(a/\beta)d(p^j),
\]
where the first factor denotes a scalar
matrix. The normalized average
$\int_O H(n(t)d(p^j))h_*\,dt$ is
$p^{-j/2}u(p)^j h_*$. Indeed $h_*$ is of
type $(u,v_h)$ on $J_k$ in $I(u,v_h)$,
a line by Lemma~\ref{lem:fashell}, since
$u/v_h$ has exponent $k$. The average has
the same type: the double coset decomposes
with representatives $n(t)d(p^j)$ for
$t\bmod p^j$ and the diagonal types agree
on the compact intersection because conjugation
does not change the diagonal. Evaluating the
identity-cell function at these upper triangular
representatives gives the stated normalized
induction factor. Including the scalar matrix
leaves $p^{-j/2}v_h(p)^{-j}$.

The volume and the modulus together give
$\frac p{p+1}p^{z(j-k)}$.
Also $d(p^k)w_k=p^k w$ and the outer $w$
in $A^{-1}$ leaves only the central action
of $-1$ after this product. The value at $j=0$,
apart from $p/(p+1)$, on $h^+$ is
\[
 G_+p^{-zk}X'(p)^k(uv_h)(p)^k\alpha_h^{-k}
     =G_+p^{-(z+1/2)k}(uX')(p)^k
     =\gamma(z+1/2,uX').
\]
The successive ratio is
$p^{z-1/2}(X'v_h)(p)^{-1}$. The sum converges
for $\operatorname{Re}z<1/2$ and gives
$L(1-z-1/2,(X'v_h)^{-1})$ by continuation.
At the required point this is $L(1,D_{6,v}^{-1})$.
Dividing by the two standard gammas of
\eqref{eq:spgj}, using \eqref{eq:spfour} and
the unramified Tate formula, gives
\eqref{eq:spgraph}. The unramified parameter
has complex modulus $p^{-s_0}$ at $p$, so no
pole at this point is involved. The convergence
on the plus side was proved in
Lemma~\ref{lem:spmult}.

Finally $h^+$ and the unprojected second row
$\Phi_2$ are fixed by $n(O)$. Simultaneous
right translation in the triple integral and
averaging now replace the last vector by
\eqref{eq:spflag}. This argument never inverts
a flag average on an integral lattice.
\end{proof}

\section{Finite places away from the valuation prime}
\label{sec:sptame}

Use the common data and the sets $S,\Sigma,\Sigma_f$
of \S\S\ref{sec:fatriple}--\ref{sec:fascalars}, with $p$ odd. Thus
$\Sigma=S\cup\{q\}$ is tame, $2\in S$ and all
of $S$ splits. We write $U$ for the definite
isometry group with skew form $\zeta_0=\delta1_2$,
$\delta=\sqrt{-q}$. We use the matrices $S,S_2$
of the preceding local calculations for the
embeddings $\iota,\iota_2$ in
\cite[(5.5.1),(7.2.6)]{CLW22}. In a matrix
expression $S$ means the embedding matrix.
Here we use the full embeddings with no right
translate. Let
\[
 \chi^\circ=C\chi_0^\circ,\qquad \Xi=\chi^\circ/\lambda,\qquad
    z=(m-3)/2,\quad s_0=z+1/2,\quad d=m-2 .
\]
We take $m$ sufficiently large. Write $h^+$
for the first projected theta vector of
\S\ref{sec:fanorm} after its twist, $\Phi_{\theta,l}$
for the unprojected second test there and
$\phi_l$ for the third vector of the positive
triple of \S\ref{sec:fatriple}. In particular at
$l\in S$ the third vector is the modified
newvector $V$ of Proposition~\ref{prop:fatame}.
At a tame place all rational powers of the
residue cardinality occurring here are
algebraic $p$-units.

\subsection{Prescribing the Jacobi test on the open cell}

Fix $l\in\Sigma$, $F_l=\mathbf Q_l$,
$E_l=K\otimes F_l$. On $U(F_l)$ take the
measure of \S\ref{sec:fanorm}. Let $J_l$ be the
level used in the positive sum there, namely
$K_0(l^{k_l})$ in positive coordinates at the
split places, and a sufficiently small
principal subgroup at $q$.
The determinant twist on the second row is
$\lambda^{-1}(\det_K)$. At $q$ shrink $J_q$
in advance to fix all the indicated tests.
On the first oscillator space choose an
integral Schwartz test $\Phi_{1,l}$ with
an integral dual functional taking value one.
One may take the indicator of the standard
rational position lattice with the dual
indicator scaled by its inverse volume. The
letter integral in this section refers to the
valuation at $p$.

\begin{proposition}\label{prop:spopen}
There exist a compact open pro-$l$ subgroup
$H_l\subset J_l$, a scalar $r_l\in U(F_l)$,
and a smooth rank-three Siegel section $f_{3,l}$
of data $z,\chi^\circ$ with the following
properties.
\begin{enumerate}
\item Its index-one Jacobi coefficient, after
removing the Weil action, is the tensor
\[
        f_{2,l}\otimes\Phi_{1,l}\otimes\Phi_{\theta,l},
\]
where $f_{2,l}$ has data $z,\Xi$ and
\begin{equation}\label{eq:spopen}
 f_{2,l}(\iota_2(g_1,g_2))
       =\Xi_l(\det_K g_2)\,1_{r_l H_l}(g_2^{-1}g_1).
\end{equation}
The smaller integral on $h^+$ at $(g,1)$
therefore acts by $\operatorname{vol}H_l$.
The support in \eqref{eq:spopen} is invariant
under simultaneous right translation by $J_l$.
\item For any first-group argument, the local
inducing integral on the second group with
its determinant twist, divided by
$\operatorname{vol}H_l$, sends $\phi_l$ into
the integral span of translates of $\phi_l$.
This holds on similitude fibres as well.
\item The subgroups and an open compact right
stabilizer of $f_{3,l}$ can be fixed independently
of the weights and finite characters on the ray.
\end{enumerate}
\end{proposition}

\begin{proof}
Choose $r_l$ of norm one sufficiently close to
one to fix $h^+$ and distinct from one on both
components in the split case. Such scalars are
obtained from $(1+\delta t)/(1-\delta t)$ for
small nonzero $t\in F_l$. Choose $H_l$ deep
enough to fix $h^+$, normal in $J_l$, and with
$g-1$ invertible over $E_l$ for all $g\in r_lH_l$.
One may use congruence subgroups in a faithful
lattice model of this compact group. At split
places use the prescribed positive coordinates.
All these choices are uniform: the rows at
these places are fixed and the varying
characters are unramified twists. In particular
no assertion about the $p$-part of
$[\mathrm{GL}_2(\mathbf Z_l):J_l]$ is needed.

The graph of $g$ in the smaller doubled space
at $(g,1)$ has lower blocks
\[
       C_0=-\delta^{-1}(g-1),\qquad D_0=(g+1)/2 .
\]
On this open set the coordinate
$W=C_0^{-1}D_0$ is Hermitian and
\[
             g=(W-\delta/2)(W+\delta/2)^{-1}.
\]
This is a homeomorphism onto the locus of
Hermitian $W$ with $W\pm\delta/2$ invertible,
by the unitary equation. The image of $r_lH_l$
is compact open there. Prescribe
$f_{2,l}(\iota_2(g,1))=1$ on the given coset
and extend the corresponding cell function
by zero elsewhere. The diagonal pair $(g_2,g_2)$
is a Levi element with first matrix $g_2$,
so \eqref{eq:spopen} follows. Normality and
centrality give the asserted support invariance.
The values of $f_{2,l}$ are integral: all
inducing factors and their inverses are
units at $p$. Indeed away from $p$ the
finite characters have finite image and
the algebraic characters here have integral
unit-valued avatars on the compact Galois
group, up to norm powers in their unitary
normalization. For $\lambda$ use its square.

Denote the rank-two Weil action in the doubled
position model by $\Omega_l$. Let $\Phi_l$
be the inverse image of
$\Phi_{1,l}\otimes\Phi_{\theta,l}$ under
the change to the two opposite spaces.
The test $\Phi_l$ and all its Weil translates
are integral in the position coordinates.
In fact changes of linear coordinates, translations,
modulations and local Fourier transforms on
lattice cosets involve $l$-power volumes,
roots of unity and powers of $l^{1/2}$.
The same holds for the inverses, including
at $2$ and at the different, with self-dual
measures. For the local splitting characters
use the preceding unit argument. These
observations apply to the rational polarizations
and to the split row polarizations of
\cite[(7.1.3)--(7.1.7)]{CLW22}. At $q$ use
the integral tests of Lemma~\ref{lem:faqtype}.

On the big cell define $f_{3,l}$ by
\begin{align}
 &f_{3,l}\left((w_3^*)^{-1}n_3
       \begin{pmatrix}b&x\\ {}^t\bar x&W\end{pmatrix}\right)
                                      \notag\\
 &\qquad=1_{\mathbf Z_l}(b)\psi_l(b)
     f_{2,l}(w_2^*n_2(W))
               \big(\Omega_l(w_2^*n_2(W))\Phi_l\big)(x).
                                      \label{eq:spinvjac}
\end{align}
As in \cite[Definition~7.4.1]{CLW22},
$\psi_l$ is the local additive character of
conductor $\mathbf Z_l$, and $db$ gives that
lattice mass one. Here $x\in E_l^2$ and
$W$ ranges over Hermitian matrices. Use zero
off this cell. The compact set for $W$ acts
through finitely many translates on $\Phi_l$
by smoothness, so the prescribed cell function
is Schwartz and integral. It defines the
section by the inducing law, also on
similitudes. In the Jacobi integral at
$g=w_2^* n_2(W)$ the two Weyl matrices in rank
two cancel and the two upper unipotents in
rank three add. Integration in $b$ now yields
precisely the right side without its first
two factors $1_{\mathbf Z_l}(b)\psi_l(b)$.
After removal of the Weil action this gives
the desired tensor on the cell. The equivariance
on \cite[pp.~62--63]{CLW22} and density give
it everywhere.

For uniformity, on this compact set for $W$
both the graph representatives and their
Levi factors relative to the cell are compact
families. The inducing factors there are locally
constant on a common finite partition, since
unit characters are fixed and valuations are
locally constant on invertible matrices.
The same holds in rank three for the finitely
many fixed cell supports just constructed.
Equivalently take the restriction to a fixed
compact model, cover the support by finitely
many open sets in the cell with these properties,
and use its open complement. Right invariance
by a common open subgroup follows.

We check the entire boundary, allowing an
arbitrary first argument $g$ with the required
similitude. Let $h$ be the second argument and
write the last three rows of $g$ as
$\left(\begin{smallmatrix}d_1&B&f\\a&b&c_1
\end{smallmatrix}\right)$ in sizes $(1,2,1)$.
If the section is nonzero, the two bottom
blocks $C,D$ of $\iota(g,h)$ have $C$ invertible
and
\[
     C^{-1}D=\begin{pmatrix}\tau&x\\ {}^t\bar x&W\end{pmatrix}
\]
with $W$ in the compact set above. Directly
the first rows of $C,D$ are $(a,b)$ and
$(c_1,-b\delta/2)$ and the last two rows are
$-\delta^{-1}(d_1,B-h)$ and
$-\delta^{-1}(f,-(B+h)\delta/2)$.
Consequently
\[
    ax=-b(W+\delta/2),\qquad
    h=(B-d_1a^{-1}b)(W+\delta/2)(W-\delta/2)^{-1}.
\]
If $a$ vanished on any component, $b$ would
vanish there as well, contradicting
invertibility of $C$. Thus the entire support
in $h$, if nonempty, is contained in a single
coset of $H_l$ in the similitude fibre by the
Cayley formula and centrality of $r_l$.
The inducing factors, the determinant twist
and the values of $f_{3,l}$ are integral.
Partition this coset using a sufficiently
small open subgroup of $H_l$ fixing the
section on the second copy, the determinant
twist on that subgroup and $\phi_l$. Every
volume divided by $\operatorname{vol}H_l$ is
an inverse power of $l$. The integral therefore
has the asserted expression in translates,
even if additional support conditions cut
out only part of the coset. The same subgroup
works in a translated fibre by right invariance
and invariance of Haar measure under the
inner action of a similitude (its determinant
on the unitary Lie algebra is one).
\end{proof}

\subsection{Good spherical integrals and the split trace}

Let $l\notin\Sigma_f$. All data are unramified
and $2,\delta$ are units. Put
\[
 d_{j,l}(s,\xi)=
      \prod_{i=1}^j L_l(2s+i,\xi|_{F_l^\times}
                                        \epsilon_{K,l}^{\,j-i}).
\]
Use the spherical Siegel section of value one
in rank three. Denote by $C_l^{\rm b}$ the
scalar in its inducing integral at the identity,
with $\phi_l$ spherical and determinant twist
$(\chi_l^\circ)^{-1}(\det_K)$ on the second
copy. Denote by $C_l^{\rm j}$ the scalar
from its index-one Jacobi coefficient and
the ensuing rank-two integration on $h^+$
in the first variable at $(g,1)$.
The two oscillator tests are the standard
lattice vectors. Use normalized Haar measure
of mass one on maximal compacts.

\begin{proposition}\label{prop:spsph}
One has
\begin{align}
 d_{3,l}(z,\chi^\circ)C_l^{\rm b}
  &= L_l(z+1,\pi_K\chi_0^\circ)
           L_l(d,\omega_\pi\widetilde\nu^{\,2}),\notag\\
 d_{3,l}(z,\chi^\circ)C_l^{\rm j}
  &= L_l(0,D_5)L_l(0,D_6).
                                      \label{eq:spsph}
\end{align}
For $L$-functions over $K$ the notation at
$l$ includes both factors in the split case.
At a good split place in either orientation,
the similitude-one operator $l^{-2}T_1$ of
\S\ref{sec:faclass} on this Klingen induction at
spherical level acts by the trace of geometric
Frobenius on
\begin{equation}\label{eq:spsum}
 \epsilon(\mathsf a_x^c)^{-1}
       \oplus \widehat C\,V_{g_0,\mathrm{ar}}|_{G_K}
       \oplus\mathsf a_x .
\end{equation}
Here $V_{g_0,\mathrm{ar}}$ is the arithmetic
representation of the primitive comparison form.
\end{proposition}

\begin{proof}
Restricting to the middle hyperbolic summands
of rank two gives the spherical section at
$z+1/2,\chi^\circ$: the exponent on the Levi
is $z+3/2$ and the compact embedding is integral.
In the inducing integral the diagonal pair
$(h,h)$ can be removed on the left, cancelling
the determinant twist. The variable at $(g,1)$
therefore has the inverse spherical coefficient
of the definite representation.

For the Jacobi coefficient the unramified formula
of \cite[p.~63]{CLW22} gives the spherical
section at $z,\Xi$ times
$L_l(2z+3,\chi^\circ|_{F_l^\times})^{-1}$.
Indeed the integral Heisenberg translations
and modulations force the standard Schwartz
line since the local lattices are self-dual.
After the Weil action is removed there is
compact invariance on the rank-two group.
At the inverse cancelling pair of Weyl
elements as in \eqref{eq:spinvjac}, with $x=0$,
the centre on $|b|_l=l^a$, $a>0$, contributes
the spherical value
$\chi^\circ(l)^a l^{-(2z+3)a}$
by the rank-one Iwasawa decomposition.
The additive integral over the shell is $-1$
for $a=1$, zero for $a>1$, while the integral
over $\mathbf Z_l$ is one. This gives the
stated factor. The standard lattice vector
is the product of the two standard vectors,
by integral change of polarization.

Here are the two rank-two spherical integrations.
Take first a split prime, parameters $s,\xi$ and
an isometry representation with normalized
Satake pair $(\alpha,\beta)$. Set
\[
 \begin{gathered}
 R=\alpha\beta,\quad D(T)=(1-\sqrt l\,\alpha T)
                              (1-\sqrt l\,\beta T),\\
 a=\xi_1(l)l^{-s-1},\quad b=\xi_2(l)l^{-s-1}.
 \end{gathered}
\]
Let $m_j$ be the spherical coefficient at
$\operatorname{diag}(l^j,1)$, $m_0=1$.
The elementary tree recurrence gives
\[
 U(T)=1+\sum_{j\ge1}(1+l^{-1})l^j m_jT^j
                 =\frac{1-RT^2}{D(T)} .
\]
In fact the first adjacency eigenvalue is
$\sqrt l(\alpha+\beta)=(l+1)m_1$.
For $j\ge1$ the same eigenvalue times $m_j$
equals $l m_{j+1}+R m_{j-1}$, by the $l$
outgoing and one returning edge.
On divisors $i\le j$ the spherical section at
$(g,1)$ has value $a^{i^++j^+} b^{i^-+j^-}$,
where $i^\pm=\max(\pm i,0)$. In the positive
projection the last two rows are equivalent
to $(g,1)$ by integral changes of basis,
so the lower determinant valuation is
$-i^--j^-$ and the upper valuation $i^++j^+$.
The coefficient is $R^i m_{j-i}$.

Put $u_0=b/R$. The regions $0\le i\le j$ and
$i\le j\le0$ give $U(a)/(1-Ra^2)$ and
$U(u_0)/(1-Ru_0^2)$. Subtract the overlap
and sum $i<0<j$ by a finite geometric sum
for each $j-i$. The answer is
\begin{align}
 &\frac1{D(a)}+\frac1{D(u_0)}-1
 +\frac{u_0(U(a)-1)-a(U(u_0)-1)}{a-u_0}
       =\frac{(1-ab)(1-lab)}{D(a)D(u_0)} .
                                   \label{eq:spsplit}
\end{align}
The value at equality of the variables is
by continuity. This is the product of the
two standard factors at $s+1/2$, for the
given pair twisted by $\xi_1$ and its inverse
pair twisted by $\xi_2$, divided by $d_{2,l}(s,\xi)$.

At an inert prime take the pair for the
unramified extension to the quaternion group,
split over $F_l$. The projective image of $U$
is the even distance subgroup since the
unramified norm group has even valuations,
and the compact centre has mass one.
Represent distance $2j$ by
$\operatorname{diag}(l^j,l^{-j})$ in an
integral hyperbolic basis of the binary space.
Such a basis exists since the norm on units
is onto and two is invertible.
Its section value is
$(\xi(l)l^{-2s-2})^j$ by the same lower
lattice calculation over the quadratic ring,
and the coefficient is $R^{-j}m_{2j}$.
The volume for $j>0$ is $(1+l^{-1})l^{2j}$
by the projective tree. Thus the answer is
the even part of $U(T)$ at
$T^2=\xi(l)l^{-2s-2}/R$, namely
\[
       \frac{(1-RT^2)(1+l RT^2)}
            {(1-l\alpha^2 T^2)(1-l\beta^2 T^2)} .
\]
It is the standard factor over $K$ with pair
$(\alpha^2/R,\beta^2/R)$ twisted by $\xi$,
again divided by $d_{2,l}(s,\xi)$.
Inverting the isometry argument makes no
change to this pair. These summations converge
absolutely in the range in use. The compact
invariance on both sides of each kernel reduces
the vector integration to its spherical
coefficient, since the spherical lines have
multiplicity one. At the inert places the
quaternion compact comes from the isometry
compact and the local scalar group by the
norm on units, with unramified central action.

For the boundary at a split prime the pair is
that of $\Pi^\vee=\pi_l C_1^{-1}$, the inverse
of the isometry representation
$\Pi=\pi_l C_2^{-1}$. The two twists give
$\pi_l\chi_{0,1}^\circ$ and
$\pi_l\chi_{0,2}^\circ$. At an inert prime
$C_l(l)=\omega_{\pi,l}(l)=R$, giving the
same cancellation. For the graph at a split
prime use the four character products of
\eqref{eq:faparam}. With the norm shift
$s_0$ these are
\[
 \begin{array}{ll}
 u\Xi_1|\cdot|^{s_0}=D_{5,1},&
 v_h\Xi_1|\cdot|^{s_0}=D_{6,2},\\
 u^{-1}\Xi_2|\cdot|^{s_0}=D_{5,2},&
 v_h^{-1}\Xi_2|\cdot|^{s_0}=D_{6,1}.
 \end{array}
\]
At a good inert place the dihedral Satake
parameters of the extension are opposites by
quadratic induction. Hence both normalized
squares are $-1$. Since $\lambda_l(l)=-1$
and $A_l(l)=\beta_{x,l}(l)=C_l(l)$, this
gives the same two Hecke factors.
Finally $\Xi|_{F_l^\times}=
\chi^\circ|_{F_l^\times}\epsilon_{K,l}$.
Consequently $d_{3,l}(z,\chi^\circ)$ is
$d_{2,l}(z,\Xi)L_l(2z+3,\chi^\circ|_{F_l^\times})$
and is also $d_{2,l}(z+1/2,\chi^\circ)$ times
$L_l(2z+1,\chi^\circ|_{F_l^\times})$.
Now $2z+1=d$ and the restriction is
$\omega_\pi\widetilde\nu^{\,2}$, proving
\eqref{eq:spsph}.

For the trace take a good split place with the
first projection in the chosen orientation.
The inducing law on the outer entries $a_1,a_4$
is
\[
 \chi_1^\circ(a_1)\chi_2^\circ(a_4^{-1})
                       |a_1/a_4|^{z+3/2}
\]
with the middle representation $\Pi$.
This follows by moving the two outer entries
through the embedding and using the diagonal
pair in the middle, as in
\cite[\S5.5.1]{CLW22}. The square root of the
parabolic modulus contributes $|a_1/a_4|^{3/2}$
since the block sizes are $(1,2,1)$.
In normalized Satake parameters $T_1$ is
$l^{3/2}$ times the sum by the minuscule
Satake formula. Thus after multiplying by
$l^{-2}$, the outer entries are
\[
   l^{-z-1/2}\chi_1^\circ(l)=l\chi_1(l),
   \qquad l^{z-1/2}\chi_2^\circ(l)^{-1}
                         =l^{-2}\chi_2(l)^{-1}.
\]
These are the last and first characters of
\eqref{eq:spsum} at geometric Frobenius by
$\mathsf a_x=\widehat\chi\epsilon^{-1}$.
If $\alpha_1,\alpha_2$ are the arithmetic
roots for $g_0$, the remaining entries are
\[
        \frac{\alpha_i}{l C_2(l)}
              =\frac{C_1(l)}{\alpha_{3-i}}
\]
by $\alpha_1\alpha_2=l C_1(l) C_2(l)$.
This is the required middle trace.
Interchange the two projections to get the
other orientation: the middle pair becomes
$\pi_l C_1^{-1}$ by inverse transpose, and
the same computation applies.
\end{proof}

\section{One classical pullback for the two expressions}
\label{sec:spglobal}

We use $\delta=\mathrm i\sqrt q$ at the complex
place in the embedding inducing the first
projection. Put
\[
 Z_0=\delta1_2/2,\quad Z_3=\operatorname{diag}(\mathrm i,Z_0),
 \qquad c_\Sigma=\frac{p}{p+1}
           \prod_{l\in\Sigma}\operatorname{vol}(H_l).
\]
The Haar measures on $U$ and its projective
image are those of \S\S\ref{sec:fanorm}--\ref{sec:fatriple}, also
when a group is used twice. Write $[U]$ for
$U(\mathbf Q)\backslash U(\mathbf A)$. In
particular the real compact has mass one.
Unipotent quotients have rational covolume
one, with the usual rational additive character
$\psi$ of real part $t\mapsto\exp(2\pi\mathrm i t)$.
We write $\sim_p$ for equality up to a nonzero
algebraic factor of valuation zero, and
$v(p)=1$.

\subsection{Construction and statement}

Use the data of Theorem~\ref{th:fascalars} at
a point in its range. Work with $m$ large
enough for absolute convergence. In rank
three let $f_3$ have the finite components of
\S\S\ref{sec:spmark}--\ref{sec:sptame}:
the right translate in rank three occurs
only at $p$, at $\Sigma$ use
\eqref{eq:spinvjac}, and elsewhere take
the standard spherical section.
At every $l\in\Sigma$ we specify the first test
in Proposition~\ref{prop:spopen} already in the
construction of \eqref{eq:spinvjac}. In rational
positions take $1_{\mathbf Z_l^2}$ and its dual
$1_{\mathbf Z_l^2}/\operatorname{vol}(\mathbf Z_l^2)$.
Both are even and integral at $p$. The volume is
a power of $l$ in the fixed rational coordinates.
Their images under changes of polarization
remain even by change of sign in Fourier inversion.
At $p$ the first row is the standard lattice
function of Theorem~\ref{th:spjac}. At the remaining
places the first inputs are standard lattices
or the Gaussian. This choice places no parity
condition on the second tests.
For $g=\left(\begin{smallmatrix}A&B\\ C_3&D\end{smallmatrix}\right)$
at infinity of positive similitude $\mu$ take
\begin{equation}\label{eq:spinf}
 f_{3,\infty}(g)=\mu^{3m/2}\det(C_3 Z_3+D)^{-m}.
\end{equation}
Use the definite form $\phi_{\rm in}$ on
the similitude group given by the third
member of the positive triple in
\S\ref{sec:fatriple}, with the single change
$\phi\mapsto\phi^-$ at $p$ as in
\eqref{eq:spflag}. Keep the same primitive
normalization of that member. Set
\begin{align}
 A_m&=d_3^{[\Sigma_f]}(z,\chi^\circ)
       \frac{\Gamma(m)\Gamma(m-1)\Gamma(d)}
                        {(2\pi\mathrm i)^{3m-3}},\notag\\
 E_x(g)&=A_m\int_{[U]}
 E^{\rm Sieg}_3(\iota(g,yt);f_3)
  \phi_{\rm in}(yt)(\chi^\circ)^{-1}(\det_K(yt))\,dy .
                                      \label{eq:speis}
\end{align}
Here $d_3^{[\Sigma_f]}$ is the product of
the good finite normalizers, $\mu(t)=\mu(g)$
with $t$ in the definite similitude group,
and the Siegel series uses the full rational
Siegel parabolic. Such $t$ exist by the
quaternionic description and surjectivity of
the local reduced norms at the finite places.
We use the positive component at infinity.
Right invariance of the quotient measure gives
independence of $t$.

For the second calculation take the index-one
Fourier--Jacobi coefficient on the first group
at the identity cusp, including the Heisenberg
variable. Contract against the dual of the first
oscillator in the positive translation model
specified below. At $\Sigma$ use the even duals
just fixed, at $p$
and the remaining finite places the dual
standard lattice, and at infinity the dual
Gaussian paired to one. Equivalently pair over
the Heisenberg quotient with the corresponding
dual Jacobi theta function. Denote this function
of $g_1\in U(\mathbf A)$ after contraction by
$J(E_x)(g_1)$, removing the real exponential
$e^{-2\pi}$ of the index, as for extraction of
a Fourier coefficient in the Tate variable.
The normalization of this contraction is
specified below. Write
\[
    H_x(g_1)=\alpha_h^{-k} h^+(g_1 w_k),\qquad
    P_- = I_- T_- ,\qquad
    P_+(E_x)=I_+\int_{[U]}J(E_x)(g_1)H_x(g_1)\,dg_1 .
\]
Here $k$ is the local conductor exponent,
$w_k$ is inserted only at $p$, and
$I_\pm,T_\pm$ have exactly the meaning of
Theorem~\ref{th:fatriple}. In particular
$P_-$ already includes the normalized
translation of the negative theta test at
$p$ and is a projective sum.

\begin{theorem}\label{th:spglobal}
The pullback $E_x$ is a nonzero holomorphic
classical form of weight $(0,0,0;m)$ on the
group of signature $(3,1)$. It has a common
neat tame level, some level $K_b$ at $p$
in the frame convention of \S\ref{sec:falift},
right character $\nu^{-1}$ on the last
positive diagonal at similitude one, and
the eigenrelations of \S\ref{sec:fafinal}.
For its constant term along the Klingen
parabolic at the real base point and any
finite argument $g_f$ whose $p$-component is
in $P_{31}(O)$ with unit similitude, one has
\begin{equation}\label{eq:spct}
       E_{x,0}(1,g_f)=c_\Sigma\mathscr C_x b(g_f)
\end{equation}
with $b(g_f)$ algebraic integral at $p$,
zero on bad markings. The Jacobi contraction
gives
\begin{equation}\label{eq:spjprod}
       P_+(E_x)P_-\ \sim_p\ c_\Sigma\mathscr J_x .
\end{equation}
The two expressions on the right are those of
\eqref{eq:facx}--\eqref{eq:fajx}. The integral defining
$P_+(E_x)$ is a finite sum with the indicated
conversion factor $I_+$. The equalities here
are classical identities. We have yet to
compare their evaluations with an integral
lattice of sections.
\end{theorem}

\subsection{The constant term and the operators}

\begin{proof}[Proof of Theorem~\ref{th:spglobal},
first part]
The section \eqref{eq:spinf} has real Levi character
$\mu^{-3m/2}\overline{\det A}^{,m}$ for
$\chi^\circ$ of type $(-m/2,m/2)$ and $z=(m-3)/2$,
as in \cite[\S5.5.2]{CLW22}. In the column model use
$B^{-1}$ for the pairing ($B$ as on p.~35 of loc. cit.),
with the positive Riemann sign. The hyperbolic complex
structure has rows $(0,1),(-1,0)$, the definite
directions use $\delta/\sqrt q$, and the lattice is
self-dual at $p$. The image of the graph of $Z_3$
under $S$ has flag line $(\mathrm i,0,0,1)^t$ and
opposite definite block $-\delta1_2$. The negative
differential therefore transforms as the dual flag
line times similitude. At the definite factor
$\det(CZ_0+D)=\det h$ and $|\det h|=\mu$; its twist
by $(\chi^\circ_\infty)^{-1}$ leaves the factor
$\mu^{-m}$. The remaining real factor in
\eqref{eq:spinf} is exactly the negative-line
weight $m$ of \S\ref{sec:fatrace}.

Absolute convergence at large $m$ and compactness of
the definite quotient give holomorphicity, with
algebraic extension by Koecher and classical comparison.
The doubling identity \cite[Theorem~5.5.1]{CLW22}
identifies \eqref{eq:speis} with the Klingen series
of the corresponding inducing integral (replace
$E_3^{\rm Sieg}$ by $f_3$ and $[U]$ by $U(\mathbf A)$).
The input character is unitary and the definite form
cuspidal. The similitude model is \cite[(5.4.3)]{CLW22},
extended by $C$ on its second factor, so the split
middle law is $\pi_l C_2^{-1}$. There is no extra
determinant twist or measure constant in this
rational unfolding. Proposition~\ref{prop:spsph}
gives the required good-prime trace, since
$V_{g_0,\rm ar}=V_{G,\rm ar}\omega^{-a}$.
Theorem~\ref{th:spmark}, with right translation
commuting with the series, gives the required $p$
operator and last character.

The rank-one constant term formula
\cite[(6.1.3)--(6.1.4)]{CLW22} is the inducing
function plus a Weyl integral. The latter vanishes:
the central real variable $b$ in the rank-one Weyl
cell has factor $(b+Z'_{11})^{-m}$ with
$\Im Z'_{11}>0$, whose integral is zero by its
antiderivative (absolute convergence for large $m$).
The determinant twist on the definite group is
independent of $b$.

The real inducing integral in the identity frame
has factor one by the cancelled definite determinant
above. At a good finite place Iwasawa decomposition
and the substitution $h=b_0h'$ on the second group
for Levi $\operatorname{diag}(a_1,b_0,\mu\bar a_1^{-1})$
leave the middle translate and the $p$-unit
$\chi_l^\circ(a_1)|N(a_1)/\mu|_l^{z+3/2}$.
Apply \eqref{eq:spsph} there, Proposition~\ref{prop:spopen}
at $\Sigma$, and \eqref{eq:spbp} at $p$ (including
bad marking vanishing). The remaining translated definite
values are integral by their primitive normalization
in \S\ref{sec:fadefinite}; extension by $C$ is by roots
of unity, and Proposition~\ref{prop:fatame} uses integral
coefficients. Thus the result is \eqref{eq:spct},
with $z+1=(m-1)/2$ and $-2z=1-d$.
\end{proof}

\subsection{The two opposite spaces and the real coefficient}

We distinguish the position in the integral from
the positive translation model of the oscillator.
For a row $z$ put $z^*={}^t\bar z$, and write
$\operatorname{Tr}$ for the quadratic trace.
Let $\mathcal J(g;X)$ be the local index-one
integral before any change of polarization, with
the two inverse Weyl elements of
\S\ref{sec:spjac}. This notation also allows a
fixed right translate of the section. Define
\begin{align*}
 (\rho_+(a,b,\sigma)V)(X)
   &=\psi\big(\sigma+\operatorname{Tr}((X+a/2)b^*)\big)
                                         V(X+a),\\
 (P V)(X)&=V(-X).
\end{align*}
Here the characters and integrals are local.
In the position $X$ used to define the section
in \eqref{eq:spinvjac} one has
\begin{equation}\label{eq:spreflect}
 \mathcal J(u(a,b,\sigma)g;\cdot)
          =P\rho_+(a,b,\sigma)P\,\mathcal J(g;\cdot).
\end{equation}
Indeed use \cite[(7.2.3) and Definition~7.4.1]{CLW22}.
Write $t$ for the variable integrated against
$\psi(-t)$. After right multiplication by the
Heisenberg element, the bottom rows preceding $g$,
up to the common sign, are
\[
 \begin{pmatrix}
  1&a-X&t+\sigma+(ab^*-ba^*)/2-Xb^*&b\\
  0&0&X^*-a^*&1_2
 \end{pmatrix}.
\]
Subtract $b$ times the last two rows from the first
by a determinant-one Levi operation. The position is
now $X-a$, and $t$ becomes
$t+\sigma+\operatorname{Tr}((a/2-X)b^*)$.
Translation in the integral proves
\eqref{eq:spreflect}. This derivation fixes the
Heisenberg convention independently of a choice
of sign for the rational summation variable in
\cite[Proposition~7.4.2]{CLW22}. Reflection commutes
with the isometry action since it is, up to scalar,
the action of the central $-1$. In particular neither
the Siegel transformation law nor the isometry
identities \eqref{eq:spfj} and \eqref{eq:spinvjac}
are changed.

We use $\rho_+$ to describe the changes of polarization
and the dual theta in our contraction.
In rational positions write a doubled variable as
$u+\delta v$ with $u,v$ rational rows of length
two. The map to two separate positions can be taken
adelically as
\begin{equation}\label{eq:spchange}
 \Phi\longmapsto
 \int_{\mathbf A^2}\Phi(y_1-y_2+\delta v)
             \psi(-q(y_1+y_2)\,{}^t v)\,dv.
\end{equation}
Here $v$ is a rational position coordinate,
with measure giving rational covolume one.
Indeed the two Heisenberg embeddings in the
doubled coordinates are $(x,-x\delta/2)$ and
$(-x,-x\delta/2)$ with the same centre.
For $x=a$ rational in the first position
coordinate their action translates $u$ by
$a,-a$ respectively and multiplies by
$\psi(-q a\,{}^t v)$. For $x=\delta b$ the
translation on $v$ is by $b,-b$ with multiplication
by $\psi(q u\,{}^t b)$. These assertions concern $\rho_+$.
They follow by substituting the embeddings in
\cite[(7.2.5)--(7.2.6)]{CLW22} into its formula above.
Thus \eqref{eq:spchange} gives the separate
translations and modulations with frequencies
$2q b,-2q b$. With the splittings
$\lambda^2,\lambda^2,\lambda$ of
\cite[(7.1.2)]{CLW22} these are the opposite
oscillators of \S\ref{sec:fanorm}.
More explicitly, the separate actions on the
isometries after the change agree up to
characters by Heisenberg uniqueness. They
agree at the split places by the row action,
or by Fourier transformation in the second
split position as in \eqref{eq:sppol}.
At $p$ both changes send the lattice to the
lattice, so there is no change of scalar.
The character discrepancy is automorphic by rational
splittings and Poisson summation. It is trivial on the
special unitary group by strong approximation away from a
split place, where the actions agree. It therefore factors
through $K^1$ and is trivial by the split-place argument
of \S\ref{sec:fanorm}.

On rational Schwartz sums \eqref{eq:spchange}
has no global scalar. The sum over $y_1,y_2$
is the sum over two independent rational
arguments $y_1-y_2,y_1+y_2$, and Poisson
summation on the latter gives the sum over
rational $v$, since $q$ is rational nonzero.
We take the rational self-dual measures in
these coordinates. Alternate choices of dual
bases supported at $2,q$ change local
normalizations by $p$-units.

At the real place let
$g=\left(\begin{smallmatrix}A&B\\ C&D\end{smallmatrix}\right)$
be an isometry in rank two. In the Jacobi
integral of \cite[Definition~7.4.1]{CLW22}
the denominator determinant in
\eqref{eq:spinf}, up to sign, is
\[
 \det(CZ_0+D)
       \left(b+\mathrm i+x(g\cdot Z_0){}^t\bar x\right).
\]
Indeed the lower blocks after evaluating on
the graph of $Z_3$ give, up to the common sign,
the matrix with rows of blocks
$(b+\mathrm i,-x(AZ_0+B))$ and
$({}^t\bar x,CZ_0+D)$. Use the integral
\[
 \int_{\mathbf R}(b+w)^{-m}e^{-2\pi\mathrm i b}db
        =\frac{(-2\pi\mathrm i)^m}{\Gamma(m)}
                               e^{2\pi\mathrm i w},
                   \qquad \operatorname{Im} w>0 ,
\]
by closing below. On the real compact
$\iota_2(g_1,g_2)$ the point $Z_0$ is fixed
and $C Z_0+D=g_2$. The doubled Gaussian
$\exp(-\pi\sqrt q\,x\,{}^t\bar x)$ goes by
\eqref{eq:spchange} to
\[
  q^{-3/2}\,
  \exp(-2\pi\sqrt q\,(y_1{}^t y_1+y_2{}^t y_2)).
\]
This follows from the Fourier integral on
two real coordinates, with the coefficient of
$v{}^t v$ equal to $q^{3/2}$. In particular
the two one-space Gaussians have value one
at zero, up to a common unit at $p$.

The first Gaussian has trivial real isometry character
and the second has $\det^{-1}$ by the oscillator
weight calculation of \S\ref{sec:fanorm}: the opposite
signs contribute $1/2,-1/2$, and the common splitting
shift gives weights $0,-1$. In \eqref{eq:spchange}
the first copy is the positive oscillator (its
modulation is $+2q b$); the second is the opposite
one. Hence the order of the two characters is the
one in that section.

After the exponential $e^{-2\pi}$ is removed,
the real smaller section on this compact is
therefore
\[
       \frac{(2\pi\mathrm i)^m}{\Gamma(m)}
                  \det(g_2)^{-(m-1)}
\]
up to the displayed $p$-unit. It is one times
the scalar at $(g,1)$. The Levi law determines
the section from these compact values.
For the real dual Gaussian in the first pairing
choose the inverse of its squared integral
as multiplier. This is a $p$-unit since that
integral is $1/(4\sqrt q)$.

\subsection{Unfolding the index-one coefficient}

\begin{proof}[Completion of the proof of Theorem~\ref{th:spglobal}]
Apply \cite[Proposition~7.4.2]{CLW22} at index one
before the definite integration. The local integral of
Definition~7.4.1 has the rank-two law with character
$\Xi$ and parameter $z$ after removing the Weil
action. The preceding local calculations give a
finite sum of rank-two sections times Schwartz tensors
(the shear integral at $p$ is finite by smoothness).
Rational theta invariance, by Poisson summation, separates
the smaller Siegel series. On the two groups use
\eqref{eq:spchange}.

The outer reflection of \eqref{eq:spreflect} disappears
in the rational sum; the inner reflection becomes
$P_1\otimes P_2$ under \eqref{eq:spchange} and
\eqref{eq:sppol}. It commutes with the isometry actions.
On the second theta, negate the rational index; on the
first, the input is even by construction, so the dual
test gives the same pairing. This evenness is essential
when the dual is kept fixed (otherwise the pairing is
with $P_1\Phi_1$). Integrating the Heisenberg central
and modulation characters identifies the two rational
indices (the frequency scalar is $2q\ne0$);
unfolding translations leaves the Schwartz pairing,
normalized to one. In particular before contraction
the first Schwartz vector is the fixed test acted on
by $g_1$, times the contracted coefficient. The second
theta remains unprojected. At $p$ substitute $g_2L(-r)$
in the second integral of Theorem~\ref{th:spjac} to
remove the two shears, giving the positive high row
of \S\ref{sec:fasplit} with $p^{-2k}G_-$.

Every rational maximal isotropic plane in
the two opposite definite spaces is a graph:
its projection to either summand has zero
kernel by definiteness, and isotropy then
gives an isometry. The stabilizer of the
standard plane in $U\times U$ is diagonal.
Unfold the rank-two series on the two
quotients using this orbit, and put
$g_1=yg$, $g_2=y$. The diagonal pair $(y,y)$
in $\iota_2$ contributes $\Xi(\det_K y)$
by the rank-two Levi law. With the original
determinant twist the factor left over is
$\lambda^{-1}(\det_K y)$. The integral in
$P_+(E_x)$ is thus, with $A_m$, $I_+$ and
the above local Jacobi multipliers extracted,
\begin{equation}\label{eq:spunfold}
 \int_{[U]}
  \Theta_2(y)\,\phi_{\rm in}(y)\lambda^{-1}(\det_K y)
         \int_{U(\mathbf A)} f_2(\iota_2(g,1))
                         H_x(yg)\,dg\,dy .
\end{equation}
Here $\Theta_2$ is the unprojected theta, and
$f_2$ is the product of the smaller sections
after extracting those multipliers.
These are product measures on the quotient by the
diagonal rational group, with no extra centre volume.
Absolute convergence for large $m$ follows from the
Siegel series on compact sets and the local Cartan
bounds (Proposition~\ref{prop:spsph} and
Lemma~\ref{lem:spmult}); the changed tame supports
are compact and the good-place absolute sums are
$1+O(l^{-\Re z})$.

Now integrate on $H_x$. In \eqref{eq:spunfold}
the first vector returned is $h^+$ times the
product of the local scalars by the tensor
realization of Theorem~\ref{th:fanorm}.
At $p$ this is \eqref{eq:spgraph}, and
$\phi_{\rm in}$ can now be replaced by the
upper vector in the triple. At $\Sigma$ the
local scalars are $\operatorname{vol}(H_l)$
by \eqref{eq:spopen}. The remaining integral
is precisely $T_+$ by the unprojected
description in \S\ref{sec:fatriple}. The good
places, including the extracted Jacobi
multipliers, give \eqref{eq:spsph} with
$d_{3,l}$ from $A_m$. At infinity
$\lambda_\infty^{-1}(\det y)$ cancels the
second Gaussian character. The factorial and
power of $2\pi\mathrm i$ left from $A_m$ are
\[
           \frac{\Gamma(m-1)\Gamma(d)}
                      {(2\pi\mathrm i)^{2m-3}} .
\]
Multiplying by $P_-$ gives exactly
\eqref{eq:spjprod}, with the same $c_\Sigma$
as before. In particular $E_x\ne0$ by
Theorem~\ref{th:fascalars}.

For the finite-sum conversion the integrand has the
coarse level: at $p$ use the last type assertion of
Theorem~\ref{th:spjac} and the exchanged type of $H_x$.
At $l\in S$ simultaneous right translation by $j\in J_l$
on the two graph factors contributes $\Xi_l(\det_K j)$
by \eqref{eq:spopen}; after the twist the second theta
is multiplied by $\lambda_l^{-1}(\det_K j)$.
The three types from \S\ref{sec:fasplit},
$(1,\alpha_l^{-1})$, $(\nu_l,\alpha_l\nu_l^{-1}z_l^{-1})$,
$(\nu_l^{-1},z_l\nu_l)$, have trivial product.
At other places use compact invariance, and at $q$
shrink inside a pro-$q$ principal level with no
projective torsion (local logarithm). Thus the finite
sum has exactly the factor $I_+$ and trivial stabilizers,
as for $I_-$ in Theorem~\ref{th:fatriple}; further
indices are units at $p\ne q$.
\end{proof}

\section{Integral theta values and recovery of the first coefficient}
\label{sec:sptheta}

In this section keep the theta data of
\S\S\ref{sec:fasplit}--\ref{sec:fascalars}, at the actual conductor
exponent $k=k_p$, and the row actions of
\S\ref{sec:spjac}. Put
\[
             R_\Omega=2\pi\mathrm i/\Omega_\infty .
\]
Thus $\rho_\Omega=R_\Omega\Omega_p$ with
$\Omega_p$ a unit. The term integral means
algebraic and integral in the fixed embedding
at $p$. All integrals over the centre use
the raw measure of \S\ref{sec:fanorm}.

\begin{proposition}\label{prop:sptheta}
At every finite argument the values of
\[
        R_\Omega h^+,\qquad R_\Omega h^-,
                  \qquad R_\Omega\theta^-
\]
are integral. The assertion includes arbitrary
right translations of these functions. In particular
$R_\Omega\alpha_h^{-k} h^+(\,\cdot\, w_k)$ is
integral, and so is $R_\Omega^2 I_-T_-$ for
the negative trilinear test, with the prescribed
translations and stabilizers trivial at sufficiently
deep level at $q$.
\end{proposition}

\begin{proof}
First use the theta functions before central
projection, including the determinant twists.
For the dual tests we use the dual Weil action
on the rational position model. Thus the Gaussian
of value one at zero is unchanged under complex
conjugation. For all three tests the real compact
acts trivially after the indicated twists, as in
\S\ref{sec:fanorm}. The scalar in the real sum is
$R_\Omega$, and the two factors of the Gaussian
are $\exp(\pi\mathrm i\tau y_i^2)$ with
$\tau=2\delta$. Here $\delta=\mathrm i\sqrt q$.
For the elliptic theta lemma of Lemma~\ref{lem:fttheta}
we use the elliptic lattice
$\Omega_\infty(\mathbf Z+2\delta\mathbf Z)$.
Indeed $\mathbf Z+2\delta\mathbf Z$ has index
four in $\mathcal O_K$ since $q\equiv3\bmod4$.
The isogeny to the principal lattice has degree
four. It is algebraic after choosing the subgroup
of order four in the dual description, and extends
over the good model after finite extension by
the prime-to-$p$ quotient. Pullback of the
primitive differential is primitive, since
the composite with the dual is multiplication
by four. In particular this lattice change
is an isomorphism on the line of invariant
differentials at $p=3$. The choice of a
generator is made on the marked curve, with
no average over its automorphisms.
Thus the scalar used here differs from
$\pi/\Omega_\infty$ only by a unit.

We verify the two row hypotheses in the
lattice coset argument of Proposition~\ref{prop:ftcoset}.
At places away from $p$ all test functions
and their translates have integral values.
For the split tests this follows from the unit
shell formulas and for $q$ it is included in
Lemma~\ref{lem:faqtype}. In rational positions
one can also use the generators of the
symplectic action. Changes of variables have
modulus a power of the local prime to a
half-integral exponent, phase factors are roots
of unity and Fourier transformation on compact
open functions introduces only powers of the
local prime and the measure of the basic
lattice. That measure is a unit here, including
at $2,q$. The Weil indices are roots of unity.
The splitting factors and their inverses are
units at these places by the algebraic avatars
of the characters. This proves the assertion
for arbitrary finite tame arguments, with the
standard lattice at almost every place.

At $p$ passage from either row model to rational
positions takes the standard vector to the
standard lattice function, in the common lattice
normalization. Indeed the rational lattice in
translation and modulation is the split lattice
because $2,q$ are units, the invariant line is
the lattice function line and we take its indicated
generator. The dual convention agrees with this
choice since contraction has mass one. In
particular every Heisenberg translate becomes
a standard translate with modulation, up to
a root of unity. These are the two polarizations
in \cite[(7.1.3)--(7.1.6)]{CLW22}.

Write $\lambda_1$ for the positive split
character at $p$. It is unramified and
$v(\lambda_1(p))=1/2$ by the avatar calculation
in Theorem~\ref{th:spgraph}. With the twists
included, the multipliers of $|\det g|^{1/2}$
on rows for $h^+,h^-,\theta^-$ are respectively
\[
              u,\quad u^{-1},\quad
                   u_\theta^{-1}=\lambda_1
\]
on $\det g$, with $u/\lambda_1$ finite order.
This follows from \eqref{eq:faparam} already
before projection by applying the determinant
twists to the split Weil action. In particular
a finite order factor in moving any translation
is a unit. The positive $h$ row and the negative
$\theta$ row have the first form
\[
             1_{O^\times}(y_1)\xi(y_1)1_O(y_2)
\]
of the coset argument. On the negative $h$
row we have the second form. It is the Fourier
transform of
\[
           1_O(y_1)1_{O^\times}(y_2)X_+^{-1}(y_2)
\]
up to a character at $-1$, with the sign of the
transform chosen accordingly. Indeed integration
over the units is zero off the shell
$p^{-k}O^\times$ by primitivity. On this shell
it gives $p^{-k}G_+X_+(-p^ky_2)$ for the
negative transform. In particular the Gauss
sum is retained.

Explicitly, split a unit character into cosets
$a+p^k O$. In the first case act by
$\operatorname{diag}(p^{-k},1)$ on the
standard lattice shifted by $(a/p^k,0)$.
In the second case before transformation use
$\operatorname{diag}(1,p^k)$ and the shift
$(0,a/p^k)$. Indeed the action before the
transform is
\[
    u^{-1}(\det g)|\det g|^{-1/2}
                         f(y\,{}^tg^{-1}).
\]
After transformation it has half modulus
with positive exponent and argument $yg$.
Both multipliers on the displayed diagonals
have valuation zero. We can thus move the
diagonal to the group argument leaving a
standard shift or modulation. The left
rational invariance and trivial real type
hold for each modified finite test. By weak
approximation we can make the new argument
at $p$ fix the remaining test. Indeed the
Cayley map on the rational skew-adjoint
space gives a dense open in the split group,
and rational matrices in this space are
dense locally. The change at other places
is allowed by the preceding tame calculation.
This verifies the lattice coset argument of
\S\ref{sec:fttest} for these precise actions.
It gives the integral bound since tame
Fourier inversion uses only prime-to-$p$
denominators, and a product of two elliptic
theta constants with rational characteristics
multiplied by $R_\Omega$ is integral by the
elliptic calculation above.

For passage to the centre, let $D(y)$ be the
determinant multiplier of a test, $\kappa$
the character of its raw projection and $F$
the theta function before twisting. Then
\[
 D(y)T_\kappa F(y)=
 \int_{[Z]} (D F)(zy)
          \big(\kappa(z)D(z1_2)\big)^{-1}\,dz.
\]
The combined character is finite order by
\S\ref{sec:fanorm}. On each maximal compact
of the centre the row is already an eigenvector
for the required character. At split primes
this follows from the single unit shell and
its character, since scaling both coordinates
by a unit preserves the other support. It
holds also for the Fourier row, whose shell
character is inverted relative to its input.
At $q$ it is the prescribed central type, at
the remaining nonsplit places it follows from
the unramified lattice and at infinity from
the Gaussian. Equivalently the compact
eigencharacters must be the projected ones,
since these projections are nonzero by
Theorem~\ref{th:fanorm}. Consequently the
integrand is constant on each compact orbit.
The result is a sum over the $h_K$ classes
with factor $1/2$ by the measure calculation
of \S\ref{sec:fanorm}. There is no division by
$h_K$ or by a principal unit index. This proves
the bound for the three functions.

Finally $\alpha_h,\alpha_\theta$ are units by
Theorem~\ref{th:spgraph}. The translated
quaternionic factor of the negative test is
integral by the primitive normalization of
\S\ref{sec:fadefinite} and the integral tame operations
of Proposition~\ref{prop:fatame}. Its translations
only change its evaluation point. With the
specified $I_-$ the integral is a finite sum
with trivial stabilizers, proving the assertion.
\end{proof}

\begin{lemma}\label{lem:spdetect}
On the first oscillator take the standard lattice
at $p$, the Gaussian of value one at infinity
and the even tame tests specified in
\S\ref{sec:spglobal} with their integral duals,
standard elsewhere. Use the positive translation
convention of that section.
Write $\Theta_1(u,g)$ for its Jacobi theta sum
at a Heisenberg element $u$ and a definite
isometry $g$ with $g_\infty=1$. If $g_p$
is integral, there are finitely many Heisenberg
elements $u_i$ supported at finite places away
from $p$ and integral numbers $a_i$ such that
\begin{equation}\label{eq:spdetect}
           \sum_i a_i R_\Omega\Theta_1(u_i,g)=1 .
\end{equation}
The $u_i$ and $a_i$ may depend on $g$.
\end{lemma}

\begin{proof}
The compact split action at $p$ fixes the
lattice function. At every tame place the
acted-on function in rational positions is
integral and primitive: its dual pairing is
one with integral dual and the action in both
directions preserves the lattice of integral
Schwartz functions. For each of the finitely
many nonstandard tame places put the function
on $l^{-b}\mathbf Z_l^2/l^b\mathbf Z_l^2$
for $b$ sufficiently large. Isolate a value
of valuation zero by modulation and the
finite character projector, divide by this
unit and translate its coset to any coset
inside $\mathbf Z_l^2$. Summing recovers the
standard lattice function. All denominators
in the projector are $l$-powers and all the
required modulations and translations are
available by nondegeneracy of the rational
Heisenberg coordinates over $\mathbf Q_l$.
This applies also at the primes dividing $2q$.
Taking products yields an integral combination
whose theta sum is the square of the theta
constant with zero characteristics at
$\tau=2\delta$. Its product with $R_\Omega$
is an algebraic unit by the half-period
calculation in Lemma~\ref{lem:fttheta}, with the
same prime-to-$p$ isogeny as above. Divide
by this unit to get \eqref{eq:spdetect}.
\end{proof}

\section{Tate curves at the ordinary markings}
\label{sec:sptate}

We prove the integral comparison on the full frame
cover of \S\ref{sec:falift}. In particular we do not
use an integral projection onto a chosen part
of the Fourier--Jacobi space. Keep the column
pairing, sign, complex structure and split conventions
of \S\ref{sec:spglobal}. Put $G=\mathrm{GU}(3,1)$
and take a neat tame level and level $K_b$ at $p$
as in that cover, with $p$ odd and split. We use a
lattice self-dual at $p$ with integral coordinates
there. We allow finite extensions of the field of
definition, in particular to choose generators
of the roots of unity in the level. Fix even
$m>0$ and let $s$ be a classical section of
$\mathcal L_{0,m}=(\omega^-)^m$ with adelization $F$.
At the real base point use the negative tangent
vector given by the negative projection of $e_1$,
and its real translates at other arguments, with
the scalar convention of \S\ref{sec:fatrace}. A common
change of the reference vector just multiplies
all the complex comparison factors by one scalar.

For $j=0,1$, let $a_j(F,g)$ be the central
Fourier integral at finite argument $g\in G(\mathbf A_f)$,
multiplied by the inverse real exponential. With
$n(t)$ having only off-diagonal entry $t$ in
position $(1,4)$, put
\[
   a_j(F,g)=e^{2\pi j}\int_{\mathbf Q\backslash\mathbf A}
        F\big(n(t)(1,g)\big)\psi(-jt)\,dt.
\]
Here $dt$ has rational covolume one. Write
\[
 \mathcal M=\{g\in G(\mathbf A_f):
       g_p\in P_{31}(\mathbf Z_p),\ \mu(g_p)\in\mathbf Z_p^\times\},
 \qquad A_m^{\rm Tate}=(2\pi\mathrm i)^{-m}.
\]
In these coordinates $P_{31}$ is on the positive
projection and preserves the first three directions.
We write $c(s)$ and $c(\partial s)$ for the
contents on the ordinary formal factor and on its
entire boundary as in \S\ref{sec:fafinal}. We also use
contents before clearing denominators, by subtracting
the valuation of the clearing scalar.

\begin{theorem}\label{th:sptate}
For every $g\in\mathcal M$ the linear forms
\[
                 l_{j,g}(s)=A_m^{\rm Tate}a_j(F,g)
                                      \qquad(j=0,1)
\]
are defined over the algebraic numbers on the
classical space. They take values integral at $p$
on sections integral on the ordinary formal
factor. The assertion extends to coefficients in
finite extensions of the local field by scalar extension.
The value $a_0(F,g)$ equals the full Klingen
constant term at $(1,g)$ with the same volume
convention. There is a finite set $\mathcal M_0
\subset\mathcal M$, independent of $s$, with
\begin{equation}\label{eq:spcontents}
    c(\partial s)=\min_{g\in\mathcal M_0} v(l_{0,g}(s)),
    \qquad c(s)\le v(l_{1,g'}(s))
                       \quad(g'\in\mathcal M).
\end{equation}
The valuation of zero is $+\infty$.
\end{theorem}

\begin{proof}
\emph{The coefficients.}
On the hyperbolic plane put
$g_z=y^{-1/2}\left(\begin{smallmatrix}y&x\\0&1\end{smallmatrix}\right)$,
$z=x+\mathrm i y$, and $f_g(z)=y^{-m/2}F(g_z,g)$.
This is the holomorphic restriction in the negative tangent
coordinate $t_1-zt_4$; the reference vector $g_ze_1=\sqrt y e_1$
accounts for the factor. Choose a positive period $M$ prime
to $p$ sufficiently divisible at tame places for this
restriction. At $p$, $n(\mathbf Z_p)$ fixes pointwise
the marked multiplicative sublattice $g_pD_0$:
$D_0$ consists of the first three positive directions
and their negative annihilator. Integrate on
$[0,M)\times M\widehat{\mathbf Z}$ with finite mass $1/M$.
Then $a_j(F,g)$ is the coefficient of $T^{Mj}$ in
$f_g$, for $T=\exp(2\pi\mathrm i z/M)$.
In the flag chart $(z,w,1)^t$ the zero coefficient
is holomorphic and periodic in the two middle variables
under the rational Heisenberg lattice (the negative
trivialization is unchanged). It is constant by
compactness of that complex torus. Thus integrating also
over the noncentral unipotent coordinates gives the
full constant term, by additive approximation and our
covolume-one measure.

\emph{Integral comparison.}
The hyperbolic curve is the product
$(E_z\otimes_{\mathbf Z}\mathcal O_K)\times B_0$
of the elliptic factor and the fixed positive CM binary
factor. Its rational polarization is the elliptic trace
pairing plus the definite form. The marked lattice at
$g$ agrees at $p$ with the direct sum, so a
prime-to-$p$ integer $D$ bounds it between $D$ and
$D^{-1}$ times that sum. Multiplication by $D$
realizes the change by an $\mathcal O_K$-stable
$D^2$-torsion quotient with polarization of degree prime
to $p$. The rational identification transports the
integral Hodge lattices at $p$.

Over $A=\mathcal O[[T]][1/T]$ use the Tate curve of
parameter $T^M$ and the good CM model. Enlarge $M$
prime to $p$ and the finite coefficient field to
trivialize all required tame torsion (generators
$\zeta_a,T^{M/a}$ for $a\mid M$). This realizes the
quotient and tame marking algebraically. The completion
of $A$ is ordinary: the Tate multiplicative subgroup is
$\mu_{p^b}$, and the CM factor has positive multiplicative
and negative 'etale part. The product multiplicative
frames from $D_0$ are transported by the prime-to-$p$
isogeny and the permitted $g_p$ preserving $D_0$;
this is the frame cover of \S\ref{sec:falift},
independent of the remaining basis.

The negative differential is $d\log u$, with
$u=\exp(2\pi\mathrm i(t_1-zt_4))$ on this projection.
It is a basis over $A$ (the CM factor has no negative
differentials), and its complex reference value is
$2\pi\mathrm i$. The rational identification thus gives
the Tate expansion
\begin{equation}\label{eq:spexp}
 c(g)^{m/2}A_m^{\rm Tate} f_g(z),\qquad
 c(g)=\prod_l l^{-v_l(\mu(g_l))}.
\end{equation}
The finite multiplier is the one in \S\ref{sec:fatrace}
and is a $p$-unit. This is the expansion of an algebraic
pullback at the marked Tate cusp, so the coefficients
are algebraic linear forms. On a finite local
coefficient extension the value is in $A[1/p]$.
If the section is integral on the ordinary factor,
the frame evaluations on all thickenings put it also in
$\widehat A$. The equality $A[1/p]\cap\widehat A=A$
follows by clearing denominators and reduction modulo
$p^a$. This proves integrality of the indicated two
coefficients and $c(s)\le v(l_{1,g}(s))$.

\emph{Boundary detection.}
Use the rank-one toroidal description of
\cite[\S\S2,4.1--4.2]{CLW22} as in
\S\ref{sec:falift}. At neat hyperspecial level each
boundary component over a finite extension is a proper
smooth abelian torsor over a point of the definite
scheme, ordinary since the abelian part has signature
$(2,0)$. Its negative differential is exactly the toric
differential (integrally, by the signature), hence
constant after splitting the torus data. The finite
'etale frame cover algebraizes on the proper boundary;
its connected components still have constant sections
in that basis. One primitive value on each suffices
for content.

The hyperspecial components are represented by rational
isotropic lines and finite Levi markings
(\cite[(4.1.2), (4.2.1)--(4.2.2)]{CLW22}), hence by
the above hyperbolic curves with middle variable zero.
We can arrange $g_p=1$ using parabolic Iwasawa
decomposition and weak approximation in the rational
cusp parabolic (unipotents, restriction of scalars of
$\mathbf G_m$, and the definite quaternion similitude
model of \S\ref{sec:fanorm}); discard the integral
compact at hyperspecial level.

Choose a cusp value and lift to each desired component
of the frame cover. The normalization at level $K_b$
is 'etale there: the formal frame factor is 'etale
on the ordinary boundary, which is proper, so faithful
flatness of completion gives 'etaleness at the lifted
special point and its generic point (classical
comparison in \S\ref{sec:fatrace}). Thus a small complex
disc through the base cusp lifts unramified.
On the punctured disc the lift is represented by
$k_p\in G(\mathbf Z_p)$, with marked columns fixed
modulo $p^b$ by the monodromy $n(M)$, $p\nmid M$.
Its kernel on positive columns is precisely the first
three directions. Hence the last row of $k_p^+$ has
first three entries zero modulo $p^b$ and fourth entry
a unit. Zeroing those entries preserves the full frame
modulo $p^b$ (the negative marking by duality), giving
a representative in $P_{31}(\mathbf Z_p)$.
The chosen lifted cusp is therefore tested by $g\in\mathcal M$.

Finally $d\log u$ in \eqref{eq:spexp} is primitive in the
integral torus basis at the cusp: the isotropic-line
intersection of the Betti lattice is identified at $p$
by the prime-to-$p$ change (equivalently by the
isogeny and its inverse up to $D^2$ on the degeneration
tori). Since $c(g)$ is a unit, the constant coefficient
measures the full content on that component. Taking one
test per component gives the first part of
\eqref{eq:spcontents}.
\end{proof}

\proofpart{XI}{The reverse inclusion}

\section{Proof of Theorem A}\label{sec:spfinish}

Fix $b$ and write $W=\bar\rho_{f,\mathrm{ar}}\bar\omega^{-b}$.
We use the common support and primitive input of
\S\ref{sec:sstatement} at $j=1$. The comparison below uses
the target only through $W$ and its tame support. In particular
it applies unchanged to CM forms and to every local type at $p$.

\begin{proof}
\emph{Common choices.}
Apply Theorem~\ref{th:fichoice} to $W$ with all initial
tame primes in the support. Take its weight-two form $G$,
$g_0=G\otimes\omega^{-a}$, $K$ and sign
$a_q(g_0)=-(-1)^e$. In particular $D_K=q>5$,
$p\nmid q(q-1)$, $q\Vert M$, and $p$ and the remaining
tame level primes split in $K$. Use the auxiliary choices
of Theorem~\ref{th:fascalars} and the common tame level of
Theorem~\ref{th:spglobal}, neat at $q$ by a sufficiently
deep principal congruence. These choices involve only the
weight-two data and the joint tests, before the analytic
comparison. Set $S=\Sigma\cup\{p,\infty\}$, $w=P,v=\bar P$.

Theorem~\ref{th:fichoice} also gives the slope and simplicity
conditions of Proposition~\ref{prop:ftcoleman}. Use its sequence,
the same CM family and ordinary trivialization (transported by
$c$), and one $L(Y)$ as in Theorem~\ref{th:ftrankin}
with $H$ from Proposition~\ref{prop:ftgross}.
In particular the tests of Corollary~\ref{cor:ktcmcolumn}
and the two rows of Theorem~\ref{th:flcommon} use the same
projected functional $s$. Write, as in \S\ref{sec:fqarc},
\[
 D=L\Delta_0,\quad T^{\rm an}=E_0J_0,\quad F=HT^{\rm an},
 \quad R=sD,\quad J_0=L\mathcal P_0,\quad
 B_x=F_xQ_x/L(y_j).
\]
Here the strict determinant is that of \S\ref{sec:threeblocks}
for $T_{G,\rm ar}\omega^{-a-e}$ with inverse tautological twist.
Use $Q=Q_\Sigma$ of Proposition~\ref{prop:ftdir} with the even
character $\zeta_{\rm ar}\omega^{-2e}$ and the deletion
factors of Lemma~\ref{lem:ftbd}.

\emph{Analytic comparison.}
By Theorems~\ref{th:fqd} and \ref{th:fqleading}
(at deep fixed characters as in Lemma~\ref{lem:krgerm}),
$R,T^{\rm an}$ are nonzero, have the same $Y$-order, and
\[
 m_*=\mu((T^{\rm an})^\circ)-\mu(R^\circ)\ge0,
 \qquad
 l_*=\lambda((T^{\rm an})^\circ)-\lambda(R^\circ)\ge0.
\]
The circle denotes the first nonzero $Y$-coefficient.
Moreover $s$ is regular at zero, $H(0)\ne0$ and
$v(H(0)s(0))\ge0$ by Proposition~\ref{prop:ftgross}
and Corollary~\ref{cor:ftcmperiod}. Apply
Proposition~\ref{prop:threebudget} on its ray
\[
 m=2(p-1)N^2p^j,\quad y_j=\gamma^{m/(2r_0)}-1,\quad
 x=(\gamma^{m/2-1}\zeta^N-1,y_j),\quad \gamma=1+p,
 \quad \operatorname{ord}(\zeta)=p^n.
\]
Here $N$ is the power of $p$ in \S\ref{sec:fascalars};
$j,n$ are independently large, the actual local conductor is
$n-v_p(N)+1$, and $d_n=(p-1)p^{n-1}$. In particular
$B_x,\Delta_{0,x}Q_x\ne0$. The fixed character for the
analytic lower bounds need not lie on this ray.

\emph{Integral measurements.}
For the complex section $s_E$ of the single form $E_x$,
Theorems~\ref{th:spglobal} and \ref{th:sptate} give in the
real reference frame
\begin{equation}\label{eq:spboundary}
 l_{0,g}(s_E)=A_m^{\rm Tate}c_\Sigma\mathscr C_x b(g),
 \qquad v(b(g))\ge0
\end{equation}
for every detecting argument. We construct the second measurement
using the finite sum $P_+$ of Theorem~\ref{th:spglobal}, with
trivial stabilizers. Choose its representatives $g_1$ integral
at $p$ by weak approximation, and use the $u_i,a_i$ in
Lemma~\ref{lem:spdetect}; put
$g_{1,i}=u_i\operatorname{diag}(1,g_1,1)\in\mathcal M$.
The factorization before contraction in \S\ref{sec:spglobal}
gives $a_1(E_x,g_{1,i})=J(E_x)(g_1)\Theta_1(u_i,g_1)$:
the first test is even, its dual pairing is one, and the
index exponential is removed on both sides. Define
\[
 \mathcal D_x(s)=(R_\Omega^2P_-)
       \sum_{g_1}(R_\Omega H_x(g_1))\sum_i a_i l_{1,g_{1,i}}(s).
\]
By Proposition~\ref{prop:sptheta} and Theorem~\ref{th:sptate}
this is algebraic and integral on ordinary restrictions.
Equation \eqref{eq:spdetect} gives
\begin{equation}\label{eq:sptotal}
 \mathcal D_x(s_E)=A_m^{\rm Tate} R_\Omega^2 P_+(E_x)P_-\ne0.
\end{equation}
The finite-sum conversion factors are already included.
From \eqref{eq:spjprod}, \eqref{eq:spboundary} and
\eqref{eq:sptotal} we obtain
\begin{equation}\label{eq:spquot}
 \frac{l_{0,g}(s_E)}{\mathcal D_x(s_E)}
  =\varepsilon_x b(g)R_\Omega^{-2}\frac{\mathscr C_x}{\mathscr J_x},
 \qquad v(\varepsilon_x)=0.
\end{equation}
The common frame factor and $c_\Sigma$ cancel in characteristic
zero; the mass $p/(p+1)$ need not be a unit. The actual conductor
indices $i_k=(p+1)p^{k-1}$ are included in \eqref{eq:faspliteps}
and the two $q+1$ factors cancel as in Theorem~\ref{th:fatriple}.
Thus \eqref{eq:fascalarunits}, not unitness of an individual
period, gives the required normalization. The algebraic normalized
periods $R_\Omega^{2m}\mathscr C_x$ and
$R_\Omega^{2m+2}\mathscr J_x$ in Theorem~\ref{th:fascalars}
show that \eqref{eq:spquot} is algebraic of valuation at least
$v(B_x)$.

\emph{Descent and limit.}
Impose the Hecke eigenrelations and last-unit character of $E_x$,
$\mathcal D_x(s)=1$ and all constant-term values
\eqref{eq:spquot}. These are algebraic linear equations by the
classical comparison and \S\S\ref{sec:faclass}, \ref{sec:fatrace};
the complex solution is $s_E/\mathcal D_x(s_E)$.
The augmented rows span a finite-dimensional space, so there
is a solution $s_x$ over a finite extension at $p$.
Its ordinary restriction is nonzero since $\mathcal D_x$
factors through that restriction. By \eqref{eq:spcontents},
$c(s_x)\le0$ and $c(\partial s_x)\ge v(B_x)$.
Making it primitive preserves their difference.
The fixed tame level, last-unit character, $U^-$ eigenvalue
and trace of the prescribed sum in Theorems~\ref{th:spmark}
and Proposition~\ref{prop:spsph} verify
Corollary~\ref{cor:fabound}. Consequently
\[
 v(\Delta_{0,x}Q_x)\ge c(\partial s_x)-c(s_x)\ge v(B_x).
\]
Proposition~\ref{prop:threebudget}, with
$t=\operatorname{ord}_Y s$, $s_t=[Y^t]s$, now gives
\begin{equation}\label{eq:threesqueeze}
 t v(y_j)+v(H(0)s_t)+m_*+\frac{N l_*}{d_n}
 \le v(B_x)-(c(\partial s_x)-c(s_x))\le0.
\end{equation}
Fix sufficiently deep $n$ and let $j\to\infty$.
Since $v(y_j)\to\infty$ and $t\ge0$, first $t=0$.
All remaining terms are nonnegative, so
$v(H(0)s(0))=m_*=l_*=0$. The valuation formula in the
same proposition therefore gives
\begin{equation}\label{eq:spexact}
 c(\partial s_x)-c(s_x)=v(B_x)=v(\Delta_{0,x}Q_x),
 \qquad v(D_x/F_x)=0.
\end{equation}
Keeping $n$ fixed is essential for the positive coefficient
$N/d_n$ of $l_*$.

\emph{Return to Kato's class.}
Theorem~\ref{th:fqleading} makes both supported good coordinates
units for large $i$. The branch of the first is $t_i+e$:
\[
 \bar\rho_{g_i,\rm ar}\bar\omega^{-t_i-e}
 \simeq\bar T_0\simeq\bar\rho_{f,\rm ar}\bar\omega^{-b}
\]
by Proposition~\ref{prop:ftcoleman} and Theorem~\ref{th:fichoice}.
Apply Theorem B on common coefficients and support to
$(g_i,1,t_i+e)$ and $(f,1,b)$. The support change of
\S\ref{sec:kato} and faithful flatness give
$U_{f,b}\in\Lambda^\times$ over the original coefficients.
The characteristic ideal equality is \eqref{eq:smc}.
\end{proof}

\proofpart{XII}{The \texorpdfstring{$p$}{p}-adic Birch--Swinnerton-Dyer formula}
We prove the formula for newforms and specialize to elliptic
curves. Throughout this part $\kappa=2c\ge2$ and $a=c-1$.

\section{The central twist and the Selmer lattices}\label{sec:hw-integral}

\subsection{The determinant coordinate}
Retain the notation of Theorem D. Set $V=T[1/p]$,
$V^\dagger=T^\dagger[1/p]$, $A^\dagger=V^\dagger/T^\dagger$.
Write $S_f$ for the finite places of $S$.
In the conventions of \S\ref{sec:sstatement} and
\cite[(14.10.1)]{Ka} we have
\[
 V=V_1(f^*)(c),\qquad V^\dagger=V_1(f)(c).
\]
Use $j=c$, $b=0$ and the support $S$ of Theorem A. Put
$\gamma=\exp(p)$, $X=[\gamma]-1$,
$\Lambda=\mathcal O[[\Gamma]]$ and $R=E[[X]]$. This
coordinate satisfies $[1+p]=(1+X)^{\log(1+p)/p}$. In particular
\[
 [\Psi(g)]^{-1}\equiv1+X\xi(g)\pmod{X^2},
       \qquad \xi=-\log\chi_{\rm cyc}/p,\qquad\chi_{\rm cyc}=\epsilon .
\]
Theorem A on the branch $b=a$ at $j=1$ gives, at our new index,
\begin{equation}\label{eq:hw-unit}
 z^S=U(X)w(A(X)),\qquad U\in\Lambda^\times .
\end{equation}
Here $A(X):\Lambda^{d+1}\to\Lambda^d$ represents $C(T)$ in
degrees one and two. Indeed the change $[u]\mapsto u^a[u]$
for $u\in\Gamma$ is an integral automorphism. It adds the factor
$\Psi^{-a}$ to the inverse tautological action and hence gives
$\omega^{-a}\Psi^{-a}=\epsilon^{1-c}$. The sign before Tate
transport in \S\ref{sec:kato} is
$\sigma=(-1)^a=(-1)^{\kappa-c+1}$ on both sides. Transport
the primitive input as well. The Euler polynomial at $q\ne p$
now has argument $q^{-c}[\Psi(\operatorname{Fr}_q)]^{-1}$.
Thus the change of rings carries the determinant identity,
including its unit, to \eqref{eq:hw-unit}.

The primitive Betti generator of sign $\sigma$ in \eqref{eq:hw-unit}
is the one used for the period in \cite{FWI}. By
\cite[(2.4)]{FWI},
\begin{equation}\label{eq:hw-euler}
 z_p=E_S(X)^{-1}\operatorname{loc}_p z^S,\qquad
 E_S(0)=\prod_{q\in S_f\setminus\{p\}}P_{f,q}(q^{-c})\ne0 .
\end{equation}
We retain the valuation of this product. By
\cite[(2.2)--(2.3)]{FWI}, $P_{f,p}(p^{-c})\ne0$ and the
rational local $H^0,H^2$ vanish for $V$ and $V^\dagger$
at every finite place. Away from $p$ the rational complexes
are therefore acyclic. At $p$ the completed local complex is
$\mathcal H[-1]$ with $\mathcal H$ free of rank two over $R$.

\subsection{Local conditions and the global height}
At each finite place $q$ take $H^1_f(\mathbf Q_q,T)$ to be
the inverse image of the rational finite condition, and
likewise for $T^\dagger$. Let $y_0$ generate the free quotient of
$H^1_f(\mathbf Q_p,T^\dagger)$. We use the admissible rows
$J$ of \cite[\S2.6]{FWI}. By (2.10) there, the reduction of
$d_\alpha J$ at $X=0$ is
$L_0(x)=\operatorname{inv}_p(x\cup y_0)$, which identifies
$H^1(\mathbf Q_p,T)/H^1_f(\mathbf Q_p,T)$ with $\mathcal O$.
Here $\alpha$ is the de Rham basis used for the period in
Theorem D.

For $x\in M[1/p]$ and $y\in M^\dagger[1/p]$ write the
mixed extension in triangular coordinates $db=-x\cup y$
as in \cite[\S\S4.3--4.10]{Nek}. At $p$ take the preferred
lift $b_p^0$ of \cite[(2.9)]{FWI}. Elsewhere at finite
places take the split lift $b_q^0$ after trivializing both
local classes. For any other lift the difference is a Kummer class.
With the common choice of orientation its contribution is
$\operatorname{inv}_q(\xi\cup(b_q-b_q^0))$. For a global
primitive $b$ the sum of these contributions is the height
$h_{\mathfrak s,\xi}(y,x)$ up to sign. Indeed, for a global
finite lift, which exists by \cite[Lemma~6.1.2(ii)]{Ben}, the
contributions away from $p$ vanish since $H^1_f(\mathbf Q_q,E(1))=0$
there. At $p$ the expression is the difference of the two
lifts in \cite[\S6.2.1]{Ben} evaluated by the local logarithm.
Changing the global lift adds a global Kummer class and the sum
is unchanged by reciprocity. This also gives
$h_{\mathfrak s,\xi}=\pm p^{-1}h_{\mathfrak s,\log}$ for the
logarithm of the cyclotomic character.

\subsection{The finite quotient and the local ideals}
Use $\operatorname{Sel}(A^\dagger)$ for the discrete group
with local conditions the images of $H_f^1(\mathbf Q_q,V^\dagger)$,
as in \cite[\S14.1]{Ka}. Both discrete global invariant groups
vanish by residual absolute irreducibility, so $M$ and $M^\dagger$
are torsion free. There is an exact sequence
\begin{equation}\label{eq:hw-finite}
 0\longrightarrow M^\dagger\otimes_{\mathcal O} E/\mathcal O
 \longrightarrow\operatorname{Sel}(A^\dagger)
 \longrightarrow\mathcal X^\dagger\longrightarrow0
\end{equation}
with finite last term. To see this, let
$G=H^1(G_{\mathbf Q,S},T^\dagger)$ and let $B$ be the direct
sum of the quotients of local integral $H^1$ by the saturated
conditions. The module $G$ is free of finite rank by global finite
generation and $H^0(\mathbf Q,A^\dagger)=0$. The module $B$
is free of finite rank by saturation. For the map
$g:G\to B$ we have $\ker g=M^\dagger$. The sequence of
$T^\dagger\subset V^\dagger$ embeds $G[1/p]/G$ in the
discrete global $H^1$ with finite cokernel
$H^2(G_{\mathbf Q,S},T^\dagger)_{\rm tors}$. The Selmer
condition on this image is $g(x)\in B$ for $x\in G[1/p]$.
Modulo the first term of \eqref{eq:hw-finite} it therefore
gives $(g(G)[1/p]\cap B)/g(G)$, which is finite. Outside
$S$ the local condition is unramified and is zero since
Frobenius minus one is surjective on the unramified divisible
module. This proves the assertion and identifies the first
term with the maximal divisible subgroup.

Write $\mathfrak f(D)=\operatorname{Fitt}_{\mathcal O}(D)$
for a finite module $D$, so $\mathfrak f(D)=(\varpi^{\operatorname{length}_{\mathcal O}D})$.
With $I_q$ the inertia group, define
\begin{equation}\label{eq:hw-tam}
 \mathfrak c_q=\mathfrak f\big((H^1(I_q,T^\dagger)_{\rm tors})
                                      ^{\operatorname{Fr}_q=1}\big)
 \quad(q\ne p),\qquad
 \mathfrak c_{p,\alpha}
   =d_\alpha^{-1}\mathfrak f\big(H^0(\mathbf Q_p,A^\dagger)\big).
\end{equation}
The first ideals are the unramified Tamagawa factors and
are trivial at good primes away from $p$. The second records
the local volume in the chosen de Rham basis. For $q\ne p$,
\begin{equation}\label{eq:hw-tame}
 \mathfrak f\big(H^0(\mathbf Q_q,A^\dagger)\big)
       =\big(P_{f,q}(q^{-c})\big)\mathfrak c_q .
\end{equation}
Indeed the inertia sequence has the form
\[
 0\to (V^\dagger)^{I_q}/(T^\dagger)^{I_q}
   \to (A^\dagger)^{I_q}\to H^1(I_q,T^\dagger)_{\rm tors}\to0 .
\]
Geometric Frobenius minus one is onto on the left term, with
kernel of Fitting ideal $(P_{f,q}(q^{-c}))$ by Smith reduction
and \eqref{eq:hw-euler}. Taking invariants gives
\eqref{eq:hw-tame}. The group $H^1(I_q,T^\dagger)$ is finitely generated
by the tame inertia calculation of \S\ref{sec:kato}. For
unramified $T^\dagger$ it is torsion free. At $p$ we keep the entire
local volume since the interpolation uses $L^{(p)}$.

\section{Integral descent and the proof of Theorem D}\label{sec:hw-descent}

\subsection{The constant matrix}
For an admissible $J$ append a row representing
$d_\alpha J\circ\operatorname{loc}_p$ over $R$ to $A(X)$ in
\eqref{eq:hw-unit}. Denote the square matrix by $P_J(X)$.
Expansion by this row gives
\begin{equation}\label{eq:hw-det}
        d_\alpha E_S(X) J(z_p)=\pm U(X)\det P_J(X).
\end{equation}
A change by a combination of the original rows preserves
the determinant. The following diagram records the row
extension (the upper row is the original two-term model):
\[
\begin{tikzcd}[column sep=large]
 R^{d+1} \arrow[r,"A(X)"] \arrow[d,equal] & R^d\\
 R^{d+1} \arrow[r,"P_J(X)"'] & R^d\oplus R \arrow[u,"\operatorname{pr}_1"']
\end{tikzcd}
\]
The last coordinate in the target is $d_\alpha J\circ\operatorname{loc}_p$.

We specify the integral bases at zero. Write
$\mathscr B=\operatorname{Hom}_{\mathcal O}
(\operatorname{Sel}(A^\dagger),E/\mathcal O)$,
$D_{\rm loc}=\bigoplus_{q\in S_f} H^2(\mathbf Q_q,T)$,
and use subscript $\rm fr$ for the quotient by torsion.
One can arrange that $P_J(0)$ is integral and that
\begin{equation}\label{eq:hw-latt}
 \ker P_J(0)=M,\qquad
 0\longrightarrow\mathscr B\longrightarrow
 N:=\operatorname{coker}P_J(0)\longrightarrow D_{\rm loc}
 \longrightarrow0.
\end{equation}
We give the argument to track the dual lattice explicitly.
Specialize the global complex
to $\mathcal O$ and form
\[
 K_s=\operatorname{Cone}\left(
 \bigoplus_{q\in S_f}H^1_f(\mathbf Q_q,T)[-1]
 \longrightarrow\bigoplus_{q\in S_f}R\Gamma(\mathbf Q_q,T)\right).
\]
The map uses truncation since the local $H^0$ vanish.
Its cone has $H^1$ equal to $\mathcal O$ via $L_0$ at $p$,
$H^2=D_{\rm loc}$ and no other cohomology. Indeed all
integral $H^1$ away from $p$ in this sum is torsion and
therefore finite in the sense of the local condition.
Retract $K_s$ onto $\mathcal O[-1]$ using
$\operatorname{Ext}^2_{\mathcal O}(D_{\rm loc},\mathcal O)=0$.

The fibre of the global map to $K_s$ has $H^1=M$,
$H^2=\mathscr B$ and $H^3=0$. For the latter two assertions
use compact support duality \cite[Theorem~5.4.5]{SelC}
and \cite[\S14.9]{Ka}. The image of the local finite
lattices in compactly supported $H^2$ imposes their exact
annihilators in discrete $H^1$. These are the finite images
at $p$ and zero at the other finite places. The last group
is dual to $H^0(\mathbf Q,A^\dagger)=0$. The modified terms
at infinity vanish since $p$ is odd. These dualities use
$\operatorname{Hom}_{\mathcal O}(-,E/\mathcal O)$, equivalently
ordinary Pontryagin duality after choosing a generator of the
inverse different in the trace pairing.

On projecting to $\mathcal O[-1]$ the triangle of fibres has
third term $D_{\rm loc}[-2]$. This gives \eqref{eq:hw-latt}
for the integral projection row. Over $E$ the projection and
the last row of $P_J(0)$ agree on $\ker A(0)$ by
\cite[(2.10)]{FWI}. Subtract their difference using the
same linear combination of the rows of $A(X)$ as at zero.
This operation is a change of target basis over $R$.
It leaves the row on global cohomology unchanged, including
the induced map on the fibre up to isomorphism. We have used
no integrality of derivatives.

By \eqref{eq:hw-finite} the free quotient
$\mathscr B_{\rm fr}$ is the $\mathcal O$-dual of $M^\dagger$
and $\mathfrak f(\mathscr B_{\rm tors})=\mathfrak f(\mathcal X^\dagger)$.
Since the matrix is square and $D_{\rm loc}$ is finite, both
$M$ and $M^\dagger$ have rank $r$. Moreover
\begin{equation}\label{eq:hw-index}
 \mathfrak f(N_{\rm tors})\,
 \mathfrak f(N_{\rm fr}/\mathscr B_{\rm fr})
  =\mathfrak f(\mathcal X^\dagger)
       \prod_{q\in S_f}\mathfrak f\big(H^0(\mathbf Q_q,A^\dagger)\big).
\end{equation}
This follows by taking torsion and free quotients in
\eqref{eq:hw-latt} and applying local Tate duality.
Thus even for torsion-free $N$ the calculation must retain
the index of the two free lattices.

\subsection{The height matrix}
Under $N[1/p]=\operatorname{Hom}_E(M^\dagger[1/p],E)$ the map
\[
 \beta_J:M[1/p]\longrightarrow N[1/p],\qquad
                x\longmapsto [P'_J(0)x]
\]
is the height $h_{\mathfrak s,\xi}(-,x)$ up to one sign.
This is the Bockstein description of heights and determinant
descent in \cite[\S11.5]{SelC}. We must still identify
the specific local condition imposed by $J$ and its
normalization. Indeed the rational complex with the appended row is the
fibre of localization followed by $d_\alpha J$, since the
completed local complex at $p$ has only $\mathcal H$ in
degree one. Its Bockstein for $R/(X^2)$ is the displayed map.
For clarity, take local first-order lifts $x_q+Xt_q$, the one
at $p$ in the kernel of $J\bmod X^2$. They exist by
local $H^2=0$ over $E$ and surjectivity of $L_0$.
With the compact support differential
$d(c,l)=(dc,\operatorname{loc} c-dl)$ the representative is
$(\xi\cup x,(-t_q)_q)$ modulo finite classes. Indeed the
constant lift of the global cocycle has differential $X\xi\cup x$
and differs from the local lifts by $-Xt_q$.
For $y\in M^\dagger[1/p]$ choose a global primitive
$db=-x\cup y$ by \cite[Lemma~6.1.2(i)]{Ben}.
Taking the compact trace with primitive $\xi\cup b$ gives
\[
       -\sum_{q\in S_f}\operatorname{inv}_q
                    (t_q\cup y_q+\xi\cup b_q).
\]
At $p$ write $y_p$ as a multiple of $y_0$ in cohomology.
By \cite[(2.11)]{FWI} the term with $t_p$ subtracts the
contribution of $b_p^0$ for this multiple. At the other
places take zero local representatives and the split lift.
The resulting sum is the height by \S\ref{sec:hw-integral}.

Choose integral bases $(x_i)$ and $(y_i)$ of $M$ and
$M^\dagger$. Complete the first by columns $u_j$ to an
integral basis $B_1=(u_j,x_i)$ of the source of $P_J(0)$.
This is possible because its kernel is saturated. Lift the
basis dual to $(y_i)$ from $\mathscr B_{\rm fr}$ to integral
columns $b_i$ in the target using \eqref{eq:hw-latt}. Put
\[
 B_2=(P_J(0)u_j,b_i),\qquad
 W(X)=B_2^{-1}P_J(X)B_1=
  \begin{pmatrix}W_{11}&W_{12}\\W_{21}&W_{22}\end{pmatrix},
 \qquad W(0)=\begin{pmatrix}1&0\\0&0_r\end{pmatrix}.
\]
The first diagonal block denotes the identity at zero.
The columns of $B_2$ form a basis over $E$. Their cokernel
over $\mathcal O$ has length
$\operatorname{length}N_{\rm tors}+
\operatorname{length}(N_{\rm fr}/\mathscr B_{\rm fr})$,
since the images of the $b_i$ are independent in $N_{\rm fr}$.
Define the $r$ by $r$ matrix
\begin{equation}\label{eq:hw-schur}
 B_J(X)=W_{22}-W_{21}W_{11}^{-1}W_{12},\qquad
 \det P_J=\frac{\det B_2}{\det B_1}\det W_{11}\det B_J .
\end{equation}
Empty blocks have the usual convention of determinant one.
Then $B_J(0)=0$ and $B'_J(0)$ is the matrix of $\beta_J$ on
the chosen bases, since both off-diagonal blocks vanish at
zero. Consequently
\begin{equation}\label{eq:hw-rad}
 \det B_J\in X^{r+\rho}R,\qquad
 p^r[X^r]\det B_J=\pm R_{\mathfrak s,\log}.
\end{equation}
Indeed after extracting $X$ from each row the constant matrix
has rank $r-\rho$. Constant row operations over $E$ then
give $\rho$ more factors of $X$. The determinant in degree
$r$ uses $h_{\mathfrak s,\xi}=\pm p^{-1}h_{\mathfrak s,\log}$.

\begin{proof}[Proof of Theorem D]
For any admissible row, \eqref{eq:hw-det} and
\eqref{eq:hw-schur}--\eqref{eq:hw-rad} give
$J(z_p)\in X^{r+\rho}R$. Moreover, by \eqref{eq:hw-det},
\eqref{eq:hw-index} and
\eqref{eq:hw-schur}, for any $i$ such that $\det B_J\in X^iR$,
\begin{equation}\label{eq:hw-transfer}
 \big(p^i a![X^i]J(z_p)\big)
  =\big(a!\,p^i[X^i]\det B_J\big)
      \mathfrak f(\mathcal X^\dagger)\,
      \mathfrak c_{p,\alpha}\prod_{q\ne p}\mathfrak c_q .
\end{equation}
Here $\det W_{11}(0)=1$, $U(0)$ is a unit and
\eqref{eq:hw-tame} cancels $E_S(0)$ with its full valuation.

By the image statement of \cite[Theorem~2.1]{FWI}, choose
an admissible $J$ with $a!J(z_p)=F_{\min}$ in $R$.
This is a formal identity at the centre, not an equality
obtained by evaluating a local regulator at other characters.
The growth and Fourier conditions of \cite{FWI} choose
$F_{\min}$ among analytic interpolants; the determinant
calculation applies to every formal admissible row.
This proves the order bound. Since $X=p(s-c)+O((s-c)^2)$,
\[
 [(s-c)^r]L^{\min}_{p,\mathfrak s}(f,s)=p^r a![X^r]J(z_p).
\]
Taking $i=r$ in \eqref{eq:hw-transfer} and applying
\eqref{eq:hw-rad} proves the coefficient formula.

All the local ideals are nonzero. Thus the order is $r$
exactly when the height is perfect. In that case every
admissible $J$ has $\operatorname{ord}_X J(z_p)=r$ by the same
calculation. By \cite[(2.12) and (2.16)]{FWI} this forces
$h=r$. Indeed a zero common Taylor polynomial would allow
a row with $J(z_p)=0$, and otherwise every row has order $h$
on $z_p$. Since $h=m$ or $h=m+1$ for
$m=\operatorname{ord}_X z_p$ by \cite[(2.12)]{FWI},
perfectness therefore gives $m\in\{r-1,r\}$ (and $m=0$
if $r=0$). The integer $m$ is independent of the section,
and every section with perfect height has $h=r$.
When $m=r$ the central polynomial and minimal interpolation
are independent of the splitting; when $m=r-1$ the
prescribed coefficient may depend on it.
In rank zero the empty regulator is one; in positive rank
the central value vanishes. This proves the assertion about
$L(f,c)$ by \cite[(2.6)--(2.7)]{FWI} and
$P_{f,p}(p^{-c})\ne0$.
\end{proof}

If the height is degenerate, let $n$ be the actual order of
vanishing and retain the row provided by \cite[Theorem~2.1]{FWI}.
Then $n=\operatorname{ord}_X\det B_J$ by \eqref{eq:hw-det}
and \eqref{eq:hw-schur}. Equation~\eqref{eq:hw-transfer} also
gives the leading ideal in degree $n$, with
$p^n[X^n]\det B_J$ in place of $R_{\mathfrak s,\log}$.
For the dependence on higher Taylor coefficients see
\cite[\S2.8]{FWI}.

\section{Elliptic curves and the proof of Theorem C}\label{sec:curve}

Use $T=T_pE$ with the principal polarization. With the
N\'eron differential $\alpha$ and the primitive real period
of \cite[\S3.1]{FWI} we have $d_\alpha=\pm p^l$, where
$\log_\alpha E(\mathbf Q_p)=p^l\mathbf Z_p$.

\begin{proof}[Proof of Theorem C]
The finiteness theorem \cite[Theorem~1.1]{Sha26} and Kummer
theory give $M=M^\dagger=E(\mathbf Q)\otimes\mathbf Z_p$
and $\mathcal X^\dagger=\mathrm{Sha}(E/\mathbf Q)[p^\infty]$.
Global residual irreducibility gives $p\nmid\#E(\mathbf Q)_{\rm tors}$.
It remains to identify the local ideals in Theorem D.

At $q\ne p$ the formal group is pro-$q$ and the connected
special fibre has $qP_{E,q}(q^{-1})$ points. Thus
$\#E(\mathbf Q_q)[p^\infty]$ and $c_q P_{E,q}(q^{-1})$ have
the same valuation, giving $\mathfrak c_q=(c_q)$ by
\eqref{eq:hw-tame}. At $p$ the formal logarithm preserves
the measure from $\alpha$ on a sufficiently small subgroup.
Its kernel on $E(\mathbf Q_p)$ is the torsion subgroup.
Computing the volume by logarithm and by reduction gives
\[
 \#E(\mathbf Q_p)_{\rm tors}\,p^{-l}=c_pP_{E,p}(p^{-1}),
 \qquad \mathfrak c_{p,\alpha}=(c_pP_{E,p}(p^{-1})).
\]
This proves the formula. For supercuspidal type $P_{E,p}=1$.
The representation is odd with filtration jumps $-1,0$ and
is unramified outside finitely many places. Hence
\cite[Theorem~1.1(b)]{Height} gives perfectness for the polar
section. The same argument applies to all weight-two
supercuspidal newforms in Theorem D.
\end{proof}

\appendix

\section{The ordinary restriction at three}
\label{sec:ordinarythree}

We justify the ordinary restriction used in \S\ref{sec:fpr}, including its use for the residually reducible case in \cite{FWII}. The opening of \cite[Sections~4.5 and 6.4]{KLZmot}
uses the open where $E_{p-1}$ is invertible. At $p=3$ a
holomorphic level-one Eisenstein series of weight two is
unavailable. We give the smooth pair at fine level and compute
the part of the syntomic representative needed for the
pairing directly from the class on the full curve.

In this appendix $p=3$, $N\ge5$ and $p\nmid N$.
Use $X=X_1(N)_{\mathbf Z_p}$, $Y=Y_1(N)_{\mathbf Z_p}$,
the cusp divisor $C$ and the Hodge bundle $\omega_X$.
For the two good forms $f,g$ use the notation of
\S\ref{sec:fqdata}, so $k,l$ count the symmetric powers,
the weights are $k+2,l+2$, and
\[
        l>k,\qquad 1\le j=k-t,\qquad
        t\ge1,\qquad k+2>2t,\qquad m=k+l-2j .
\]
In particular $m>0$. The common level is the least common
multiple of the two fine tame levels. All computations with
differential forms take place over a coefficient field.

\begin{lemma}\label{lem:ordinarythree}
There is a smooth pair with ordinary special fibre obtained
by removing a finite \'etale divisor from $Y$. In the
finite-polynomial computation of Proposition~\ref{prop:fpr}
on this pair the split expansion of
$\omega'_g(1+j)\cup\sigma_{\rm rig}$, with contraction
understood, is
\begin{equation}\label{eq:threecg}
 \pm N^m l!\binom{k}{j}G(\chi_g^{-1})\,g\,
            F^{(p)}_{k-l,l-j+1,1}.
\end{equation}
The restricted pairing uses the same Frobenius, trace and
polynomial $P$ as in that proposition. No correction factor
at three is required.
\end{lemma}

\begin{proof}
\emph{The open.}
The fine curve has good reduction and the cusps are finite
\'etale. The Hasse invariant on the special fibre is a
section of $\omega_X^2$ at this prime, nonzero at the cusps.
Its zeros are simple. Indeed after an \'etale choice of
ordered two-torsion and a local change of coordinates one
may use the Legendre equation. In characteristic three the
Hasse coefficient of $x^2$ in $x(x-1)(x-\lambda)$ is
$-(1+\lambda)$. Here $\lambda$ is an \'etale parameter on
the fine chart. To see this, prime-to-three markings lift
uniquely across nilpotent thickenings, and the three ordered
roots can be normalized to $0,1,\lambda$ after an \'etale
choice of square root. The cusp expansion of the invariant
is one. The Kodaira--Spencer isomorphism and Serre duality
give on the special fibre
\[
 H^1(X_{\mathbf F_3},\omega_X^2)
     =H^0(X_{\mathbf F_3},\mathcal O(-C))^\vee=0 .
\]
Thus the Hasse invariant lifts to a section of $\omega_X^2$
over $\mathbf Z_3$, by proper cohomology and Nakayama.
Its zero divisor $D$ is disjoint from $C$ and finite
\'etale over the base. Indeed the fibrewise derivative is
nonzero at every special zero, and properness excludes any
additional non-\'etale locus. Put $U=Y\setminus D$.
Then $(U,X)$ is a smooth pair in the sense of
\cite[Section~2.2]{KLZmot}. Its rigid special-fibre cohomology
and the ordinary tube depend only on the special open.
The construction is available also at each individual level.

\emph{Restriction of the two classes.}
Use the syntomic class on $(Y,X)$ of
\cite[Section~4.2]{KLZmot}, which assumes $p\nmid N$, and
its de Rham differential in Proposition~4.3.3 there. Write
$\mathscr H$ for the relative homology coefficient and
$D_m=\operatorname{TSym}^m\mathscr H(1)$. On the ordinary
tube the class has a representative
\[
            (\alpha_{\rm rig},\alpha_{\rm dR}),\qquad
       \nabla\alpha_{\rm rig}=(1-\varphi)\alpha_{\rm dR}.
\]
Here $\alpha_{\rm dR}$ is the restriction of the original
logarithmic form. Indeed in the finite-polynomial cone of
\cite[Section~2.5]{KLZmot} the right hand side has trivial
rigid class. Rigid cohomology of the smooth affine special
open is computed by the overconvergent de Rham complex on
strict neighbourhoods, using a cofinal affinoid system
obtained by cutting out smaller discs at the missing points.
Thus there is an overconvergent primitive. Frobenius here
is the canonical subgroup map on strict neighbourhoods
after shrinking the source. On the ordinary formal scheme
it is quotient by the connected subgroup of order $p$.
For overconvergence one can lift the ordinary section of
the finite correspondence by the implicit function theorem.
Indeed over the ordinary special open the connected-subgroup
component of the forgetful map is \'etale and maps
isomorphically to the base. The section therefore lifts
over the weak completion by Hensel's lemma. This construction
and the quotient isogeny preserve the tame marking and give
the usual Frobenius on the coefficient. At the Tate cusp
they act by $q\mapsto q^p$ and $\zeta_N\mapsto\zeta_N^p$.

There is no degree-zero rigid ambiguity for this coefficient.
By \cite[(2.2.2)]{KLZmot} on the smooth pair it suffices
to compute horizontal sections on $U$ in characteristic zero.
The monodromy on $Y$ contains a principal congruence group,
hence is Zariski dense in $\mathrm{SL}_2$ on the standard
two-dimensional system. Removing finitely many further points
surjects on the original topological fundamental group over
$\mathbf C$. There are no invariants in degree $m>0$.
This also applies to the second symmetric power coefficient
of degree $l>0$ with its indicated twist. Thus the primitive
for the given differential represents the restriction of
the actual class. Similarly, for $\omega=\omega'_g(1+j)$
write $A,B$ for the roots of $g$ at $p$ and use
\[
   P(Z)=(1-p^{1+j}Z/A)(1-p^{1+j}Z/B),\qquad
                        \nabla G_0=P(\varphi)\omega .
\]
Here $P$ annihilates the twisted cohomology of $g$.
We take the ordinary image of the compactly supported lift
in \cite[Section~6.3]{KLZmot} after forgetting supports.

\emph{The cup product.}
We explain which preimage in Proposition~6.3.3 of
\cite{KLZmot} is computed by the restricted forms. In its
mapping fibre replace the rigid complex on $Y$ by that on
$U$, leaving the filtered de Rham complex on $Y$ unchanged.
In other words use
\[
 \operatorname{fib}\left(\operatorname{Fil}^0
 R\Gamma_{\rm dR}(Y_{\mathbf Q_p},\mathscr F)
 \xrightarrow{P(\varphi)\,\mathrm{res}\,\mathrm{comp}}
 R\Gamma_{\rm rig}(U_{\mathbf F_p},\mathscr F)\right)
\]
with the appropriate coefficient and polynomial for each
slot. This is just the map of cones given by rigid
restriction on the second term. The polynomial cup rule
commutes with this map by functoriality of the comparison,
Frobenius and products. One may use the multiplicative
complexes of the finite-polynomial construction, mapping
logarithmic forms to their restrictions on the strict
neighbourhoods. The product of the two global de Rham
one-forms on the curve is zero. Write
$(\sigma_{\rm rig},\sigma_{\rm dR})$ for the
Clebsch--Gordan image of the Eisenstein representative.
With $b(X_1,X_2)=(P(X_1X_2)-P(X_1))/(1-X_2)$,
the rigid representative of the cup in this cone is
\[
 G_0\cup\sigma_{\rm dR}
   -\cup\big[b(\varphi_1,\varphi_2)
                  (\omega\otimes\sigma_{\rm rig})\big]
\]
in the order of \cite[Proposition~6.4.3]{KLZmot}. This
formula uses precisely
$P(X_1X_2)=P(X_1)+b(X_1,X_2)(1-X_2)$.
By exactness any difference from the restriction of a
preimage on $Y$ lies in the image of
$P(\varphi)\operatorname{res}\operatorname{Fil}^0
 H^1_{\rm dR}(Y_{\mathbf Q_p},\operatorname{TSym}^k\mathscr H(2))$.

The compact lift $\eta^{\rm ord}$ exists by the proof of
\cite[Proposition~6.4.1]{KLZmot}. Its exact sequence and
Hecke separation use only the supersingular special set
and the original tame level. In particular this does not
ask that the chosen lift of that set be Hecke invariant.
Equivalently, the boundary term has Frobenius weight $k$
and the cuspidal term weight $k+1$, giving the unique
Frobenius-equivariant lift by separation of eigenvalues.
The lift is adjoint to restriction in the sense that it
pairs on restricted classes as $\eta$ does on $Y$.
Consequently the difference just described pairs to
zero against $P(p^{-1}\varphi^{-1})^{-1}\eta^{\rm ord}$.
Moving $P$ across the pairing leaves the original pairing
of $\eta$ with a filtered class on $Y$, zero since both
are in $\operatorname{Fil}^0$ and the target is
$\mathbf Q_p(1)$. The inverse exists by the root exclusions
in \S\ref{sec:fpr}. This proves the required cup
identity without imposing a condition on residues at the
added horizontal divisor.

\emph{The one coefficient that enters the split expansion.}
At the standard cusp write $v_h=v^{[h,m-h]}$ in the divided
basis of \cite[Section~4.5]{KLZmot}. In that basis
$\nabla=(q\,d/dq+J)\,dq/q$ and
$Jv_h=\epsilon_0(h+1)v_{h+1}$, with $Jv_m=0$.
Here $\epsilon_0=\pm1$ records the convention for the
dual frame. In a strictly dual frame the connection is the
negative transpose. The sign only contributes a common
sign to the term selected below. Frobenius on $v_0$ before
the twist has factor one, and the factors on the differential
and twist cancel. Proposition~4.3.3 and Definition~4.3.1 of
\cite{KLZmot} therefore give
\[
 (1-\varphi)\alpha_{\rm dR}
  =-N^m \sum_{\substack{a,c>0\\p\nmid c}}
       a^{m+1}(\zeta_N^c+(-1)^m\zeta_N^{-c})q^{ac}
                                    v_0\,dq/q .
\]
Indeed the second series has label $p$ and argument $q^p$.
It removes precisely the terms with $p\mid c$ and the
constant. The auxiliary index here is one.

On each nonzero Laurent coefficient of index $n$ the
operator $n+J$ is invertible, with inverse
$\sum_{h=0}^m(-J)^h/n^{h+1}$. Thus there are no negative
terms and the positive part of the $v_h$ coordinate is
\[
 -N^m(-\epsilon_0)^h h!
 \sum_{\substack{a,c>0\\p\nmid c}}
 a^{m-h}c^{-h-1}(\zeta_N^c+(-1)^m\zeta_N^{-c})q^{ac}.
\]
A possible constant is in the span of $v_m$. These are
expansions of the existing overconvergent primitive, so no
convergence assertion about formal integration is needed.

The split test on the first factor and contraction against
the Hodge power on the second select precisely
$h=l-j$, by \cite[Proposition~5.1.2]{KLZmot}.
Indeed the two indices retained before inserting the
alternating tensor are $l-j,k-j$. In particular $h<m$,
and the possible constant is invisible. The exponents
are $k-j,j-1-l$. The divided alternating tensor and shuffle
product contribute $j!\binom{k}{j}\binom{l}{j}$ up to
sign. Multiplication by $(l-j)!$ gives
$l!\binom{k}{j}$, proving \eqref{eq:threecg}.
The identical coefficient is selected for the Frobenius
translate of $\omega$, with the extra factor
$p^{l-j}\chi_g(p)$ and $g(q^p)$ in place of $g(q)$.

For the other possible constant, the cusp form calculation
gives $P(\varphi)\omega$ supported on indices prime to
$p$ by $AB=p^{l+1}\chi_g(p)$. Hence $G_0$ has no nonzero
indices divisible by $p$ and its constant lies on the
horizontal line of the dual symmetric power. Testing this
constant and the first split coordinate uses the same
covector twice, killing the alternating tensor since $j>0$.
The split expansion of $G_0\cup\varphi\sigma_{\rm dR}$
is therefore killed by $U_p$. The trace on this tube
uses the $p$ branches of $q^{1/p}$, exactly the trace of
Lemma~\ref{lem:fpp}. The split projection and rigid
quotient of \cite[pp.~28--29]{KLZmot} are on the same
ordinary special open. The compact functional has nonzero
$U_p$ eigenvalue there, so the discarded term pairs to zero.
This gives all the ordinary restriction inputs of
\S\ref{sec:fpr}. The subsequent two applications of
$U_p$ and the scalar calculation in that section retain the
factorials in \eqref{eq:threecg}. They require no change
of tame trace or of stabilization.
\end{proof}

\begin{remark}\label{rem:polyweight}
For every odd $p$, use the explicit polynomial on p.~26
of \cite{KLZmot}. The two Frobenius eigenvalues on the
second twisted slot are $A/p^{1+j}$ and $B/p^{1+j}$.
Their weight is $l-1-2j$. The weight $l+1-2j$ printed
for the polynomial on p.~25 would miss one Tate twist.
For clarity the trace in Proposition~6.3.3 there follows
directly from the polynomial rule. With the first compact
vector of eigenvalue $\alpha$, take
$P_\eta(Z)=1-Z/\alpha$. The product polynomial is
$S(Z)=P(Z/\alpha)$, and
\[
        S(XY)=P(Y)+P_\eta(X)
                       \frac{S(XY)-P(Y)}{1-X/\alpha}.
\]
The quotient is polynomial by substitution $X=\alpha$.
In the cup with a rigid preimage in the second slot its
de Rham part is zero. Thus only the term with coefficient
one on $P(Y)$ contributes, giving the rigid pairing up
to cup order sign. The finite-polynomial trace divides it
by $S(p^{-1})=P(p^{-1}/\alpha)$, which is nonzero
by purity. This is the inverse factor used in the preceding calculation and in
Proposition~\ref{prop:fpr}.
\end{remark}

\end{document}